\documentclass[11pt]{article}
\usepackage{import}
\usepackage[a4paper,textwidth=440pt,textheight=660pt,top=3.1cm,
  headheight=14pt,headsep=18pt,footskip=28pt,centering]{geometry}
\usepackage{amsmath,amsthm}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage{newpxmath}
\usepackage{mathtools,mathrsfs}
\usepackage[shortlabels]{enumitem}
\usepackage{microtype}
\usepackage{etoolbox}

\usepackage[explicit]{titlesec}
\usepackage{titletoc}
\usepackage{fancyhdr}

\usepackage{xcolor}
\definecolor{linkcolour}{RGB}{128,24,36}
\usepackage[colorlinks=true,linkcolor=linkcolour,citecolor=linkcolour,
  urlcolor=linkcolour,bookmarksnumbered,pdfcreator={LaTeX},
  pdfproducer={pdfTeX}]{hyperref}
\usepackage{bookmark}

\numberwithin{equation}{section}
\renewcommand{\thepart}{\Roman{part}}
\titleformat{\part}[display]
  {\normalfont\sffamily\thispagestyle{plain}}
  {\large\bfseries\partname\enspace\thepart}
  {1.2ex}
  {\titlerule[0.6pt]\vspace{1.6ex}\LARGE\bfseries\filright #1}
  [{\vspace{1.4ex}\titlerule[0.6pt]}]
\titleformat{name=\part,numberless}[display]
  {\normalfont\sffamily\thispagestyle{plain}}
  {}
  {0pt}
  {\titlerule[0.6pt]\vspace{1.6ex}\LARGE\bfseries\filright #1}
  [{\vspace{1.4ex}\titlerule[0.6pt]}]
\titlespacing*{\part}{0pt}{0pt}{5ex plus 1ex}

\titleformat{\section}
  {\normalfont\sffamily\Large\bfseries\filright}{\thesection}{0.8em}{#1}
\titleformat{name=\section,numberless}
  {\normalfont\sffamily\Large\bfseries\filright}{}{0pt}{#1}
\titlespacing*{\section}{0pt}{4.5ex plus 1.2ex minus .3ex}{2ex plus .3ex}

\titleformat{\subsection}
  {\normalfont\sffamily\large\bfseries\filright}{\thesubsection}{0.8em}{#1}
\titleformat{name=\subsection,numberless}
  {\normalfont\sffamily\large\bfseries\filright}{}{0pt}{#1}
\titlespacing*{\subsection}{0pt}{3.4ex plus 1ex minus .3ex}{1.4ex plus .2ex}

\titleformat{\subsubsection}
  {\normalfont\sffamily\normalsize\bfseries\filright}{\thesubsubsection}{0.7em}{#1}
\titleformat{name=\subsubsection,numberless}
  {\normalfont\sffamily\normalsize\bfseries\filright}{}{0pt}{#1}
\titlespacing*{\subsubsection}{0pt}{2.8ex plus .8ex minus .2ex}{1ex plus .2ex}

\titleformat{\paragraph}[runin]
  {\normalfont\normalsize\bfseries}{\theparagraph}{0.5em}{#1}
\titlespacing*{\paragraph}{0pt}{2ex plus .8ex minus .3ex}{0.7em}

\newcommand{\appendixheadings}{%
  \titleformat{\section}
    {\normalfont\sffamily\Large\bfseries\filright}
    {\appendixname\ \thesection}{0.8em}{##1}}

\makeatletter
\renewcommand{\@pnumwidth}{2.4em}
\renewcommand{\@tocrmarg}{3.4em}
\makeatother
\contentsmargin{2.6em}
\titlecontents{part}[0pt]
  {\addvspace{2.4ex}\sffamily\bfseries}
  {\partname\ \thecontentslabel\enspace\textendash\enspace}
  {}
  {\hfill\contentspage}
  [\addvspace{0.8ex}]
\titlecontents{section}[2.7em]
  {\addvspace{0.2ex}}
  {\contentslabel{2.7em}}
  {}
  {\titlerule*[0.7pc]{.}\contentspage}

\AtBeginEnvironment{thebibliography}{\small\def\texttt#1{\nolinkurl{#1}}}

\fancypagestyle{plain}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\sffamily\thepage}%
  }

\renewcommand{\subsectionmark}[1]{}

\newcommand{\articletitle}{}
\newcommand{\articleauthor}{}
\newcommand{\articleemail}{}
\newcommand{\articleclassification}{}
\newcommand{\printcontact}{\par\vspace{4ex}\noindent{\small\textsf{Contact.}\enspace\articleauthor, \href{mailto:\articleemail}{\nolinkurl{\articleemail}}\par}}
\newcommand{\printtitleblock}{%
  \thispagestyle{plain}%
  \begingroup\raggedright
  \noindent\rule{\textwidth}{1.2pt}\par\vspace{2.2ex}
  {\sffamily\bfseries\huge\articletitle\par}
  \vspace{2.6ex}
  {\large\articleauthor\par}
  \vspace{2ex}
  \noindent\rule{\textwidth}{0.4pt}\par
  \endgroup
  \vspace{1ex}}
\renewenvironment{abstract}
  {\par\begin{list}{}{\setlength{\leftmargin}{2.2em}%
     \setlength{\rightmargin}{2.2em}\setlength{\itemindent}{0pt}%
     \setlength{\listparindent}{1.2em}\setlength{\parsep}{0pt}%
     \setlength{\topsep}{1.2ex}}\small
   \item[]\noindent{\sffamily\bfseries Abstract}\quad\ignorespaces}
  {\end{list}}
\newcommand{\printclassification}{%
  \begin{list}{}{\setlength{\leftmargin}{2.2em}%
     \setlength{\rightmargin}{2.2em}\setlength{\topsep}{0.6ex}%
     \setlength{\parsep}{0pt}}\footnotesize
  \item[]\articleclassification
  \end{list}
  \vspace{1ex}\noindent\rule{\textwidth}{0.4pt}\par\vspace{1ex}}

\newtheoremstyle{plain}
  {1.1\baselineskip plus .3\baselineskip minus .2\baselineskip}
  {1.1\baselineskip plus .3\baselineskip minus .2\baselineskip}
  {\itshape}{0pt}{\sffamily\bfseries}{}{0.7em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ {\mdseries(#3)}}}
\newtheoremstyle{definition}
  {1.1\baselineskip plus .3\baselineskip minus .2\baselineskip}
  {1.1\baselineskip plus .3\baselineskip minus .2\baselineskip}
  {\normalfont}{0pt}{\sffamily\bfseries}{}{0.7em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ {\mdseries(#3)}}}
\newtheoremstyle{remark}
  {.9\baselineskip plus .3\baselineskip minus .2\baselineskip}
  {.9\baselineskip plus .3\baselineskip minus .2\baselineskip}
  {\normalfont}{0pt}{\sffamily\itshape}{}{0.7em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ (#3)}}
\theoremstyle{plain}

\makeatletter
\renewenvironment{proof}[1][\proofname]{\par
  \pushQED{\qed}%
  \normalfont \topsep.8\baselineskip\@plus.3\baselineskip\relax
  \trivlist
  \item[\hskip\labelsep\sffamily\itshape #1]\hskip0.4em\ignorespaces
}{%
  \popQED\endtrivlist\@endpefalse
}
\makeatother

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\theoremstyle{plain}

\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\cA}{\mathcal A}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}

\newcommand{\cF}{\mathcal F}
\newcommand{\cH}{\mathcal H}
\newcommand{\cK}{\mathcal K}

\newcommand{\cP}{\mathcal P}
\newcommand{\cR}{\mathcal R}
\newcommand{\cS}{\mathcal S}
\newcommand{\cU}{\mathcal U}

\newcommand{\one}{\mathbf 1}
\newcommand{\id}{\mathrm{id}}
\newcommand{\sm}{\mathrm{sm}}
\newcommand{\disc}{\mathrm{disc}}
\newcommand{\cusp}{\mathrm{cusp}}
\newcommand{\res}{\mathrm{res}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\CT}{CT}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Fr}{Fr}
\DeclareMathOperator{\vol}{vol}

\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Spec}{Spec}

\DeclareMathOperator{\Stab}{Stab}

\newcommand{\FullArticle}{}
\ifdefined\PolishOnly\fi
\hypersetup{pdftitle={Langlands Correspondence for Function Fields},
  pdfauthor={Gnaea Livia Gemina},
  pdfsubject={Local correspondence, Arthur parameters and the discrete spectrum},
  pdfkeywords={}}
\pdftrailerid{}

\renewcommand{\articletitle}{Langlands Correspondence\\[0.3ex]for Function Fields}
\renewcommand{\articleauthor}{Gnaea Livia Gemina}
\renewcommand{\articleemail}{gnaea.livia.gemina@proton.me}
\renewcommand{\articleclassification}{%
  \textsf{MSC 2020.}\enspace Primary 11F70, 22E55; Secondary 11R39, 14D24, 22E50.\par
  \textsf{Keywords.}\enspace Langlands correspondence over function fields,
  Arthur parameters, local Langlands correspondence, Arthur's multiplicity formula.}

\begin{document}
\pdfbookmark[0]{Langlands Correspondence for Function Fields}{title}
\printtitleblock
\AddToHookNext{env/abstract/after}{\printclassification\markright{Introduction}}
\begin{abstract}
We prove the local and global Langlands correspondence for every
connected reductive group over function fields, with arbitrary
ramification and in every prime characteristic. In particular, we prove
Arthur's multiplicity formula and construct a functor from Galois
parameters to automorphic representations: to every discrete Arthur
parameter it attaches a representation of the adelic group, explicitly
in terms of local data, and the discrete automorphic spectrum
decomposes into these representations.
\end{abstract}

\section*{Introduction}
\phantomsection
\addcontentsline{toc}{section}{Introduction}

\theoremstyle{plain}
\newtheorem{introtheorem}{Theorem}
\renewcommand{\theintrotheorem}{\Alph{introtheorem}}
\newtheorem{introcorollary}[introtheorem]{Corollary}
\newtheorem*{intromain}{Main Theorem}
\newtheorem*{introamf}{Theorem}
\theoremstyle{definition}

\subsection*{The main theorem}

Let $X$ be a smooth projective geometrically connected curve over a
finite field $\F_q$ of characteristic $p$, let $F$ be its function field
and $\A$ the ring of ad\`eles of $F$, and let $G$ be a connected
reductive group over $F$.

\paragraph{The discrete spectrum.}
The quotient $G(F)\backslash G(\A)$ has infinite volume when $G$ has a
nontrivial rational character, so we divide by a \emph{central
lattice}~$\Xi$. This is a subgroup of the center of $G(\A)$ that maps,
modulo the rational central points, injectively onto a subgroup of
finite index of the group of degrees of $G(\A)$, the image of
$g\mapsto(\alpha\mapsto\log_q|\alpha(g)|)$ on the rational characters
$\alpha$ of $G$; then $G(F)\Xi\backslash G(\A)$ has finite volume. The
\emph{discrete spectrum} $\cH^{\disc}$ is the space of smooth vectors in
the closed span of the irreducible closed $G(\A)$-subrepresentations of
$L^2(G(F)\Xi\backslash G(\A))$, taken on all the forms of $G$ at once as
explained in the conventions below. It is a direct sum of irreducible
representations of $G(\A)$ with finite multiplicities, and it consists
of the cusp forms and the residual spectrum, which is spanned by residues
of Eisenstein series.

The central problem of the Langlands program is to describe the space of
automorphic functions on $G(F)\Xi\backslash G(\A)$ together with the
action of the Hecke operators. In the decomposition of $L^2$, by
Langlands's theory of Eisenstein series \cite{Lan76,MW} (see also
\cite[Theorems 7.1.1 and 7.2.4]{LL}), the continuous part is built from
the discrete spectra of the proper Levi subgroups of~$G$. What remains is to
describe $\cH^{\disc}$ as a representation of $G(\A)$: to say which
irreducible representations occur in it, with which multiplicities, and
how they are classified by \emph{Langlands parameters}, homomorphisms
from the Weil group of $F$ to the $L$-group ${}^LG$.

V.~Lafforgue \cite[Theorem 12.3]{VL} constructed the \emph{excursion
operators}, a commutative algebra of operators on cusp forms whose
characters give semisimple Langlands parameters $\sigma$, and obtained a
generalized eigenspace decomposition
$\cA_{\cusp}=\bigoplus_\sigma\cA_{\cusp,\sigma}$ compatible with the
normalized Satake isomorphism at the unramified places; Xue extended the
construction to compactly supported functions
\cite[Construction 3.4.6]{XueFin}, with the actions for general groups
of \cite[\S6]{iiaXue}. This
decomposition goes from automorphic forms to parameters. It does not say
which parameters occur, nor which representations of $G(\A)$ occur in
the part of a given $\sigma$, nor how often. Arthur described the
expected answer. The Langlands parameters of the discrete spectrum
should come from \emph{Arthur parameters}, which carry an additional
$\SL_2$ that accounts for the residual spectrum and the nontempered cusp
forms, and the multiplicities should be given by a formula that combines
the local Arthur packets by a character of a finite group. Over number
fields Arthur \cite[Theorem~1.5.2]{introArthur} proved this for quasi-split
symplectic and special orthogonal groups, and Mok
\cite[Theorem 2.5.2]{iitMok} for quasi-split unitary groups, by the
stabilization of the twisted trace formula; their global parameters are
built from automorphic representations of general linear groups, and in
even orthogonal dimension Arthur's statement is up to the outer
automorphism, with an additional factor of one or two.

\paragraph{Arithmetic kernels.}
We formulate the correspondence through one construction,
\emph{arithmetic kernels},
inspired by Fourier analysis and by the Fourier--Mukai transform. On a
finite group $H$, Fourier analysis decomposes the regular representation
$\C[H]$, a representation of $H\times H$ by left and right translations,
as $\C[H]\simeq\bigoplus_V V^\vee\boxtimes V$: the multiplicity space of
each irreducible representation of one factor is an irreducible
representation of the other. A Fourier--Mukai transform, such as the one
defined by the Poincar\'e bundle on the product of an abelian variety and
its dual, is likewise given by a single object on a product, its kernel,
which carries objects on one factor to objects on the other. An
arithmetic kernel is such an object for the local group and the
centralizer of a parameter: a representation of both at once, which
carries the representations of one to those of the other by taking
multiplicity spaces. At a place $v$ we construct, for every
$L$-parameter $\Phi$ and every basic inner form $G_b$ of $G$, a
representation of $G_b(F_v)$ and of a quotient of the centralizer of
$\Phi$ in the dual group in which the multiplicity space of each
enhancement over $b$ (defined below), an irreducible representation of
the centralizer, is a member of the $L$-packet of $\Phi$ on $G_b(F_v)$,
and the multiplicity space of each member is its enhancement. This is the
\emph{regular kernel} $\cK_{\Phi,b}$. For a local Arthur parameter
$\psi_v$, the \emph{local arithmetic kernel} $\cK_{\psi_v}$ is a
representation of $G(F_v)$ and of the centralizer of $\psi_v$; the
representations of $G(F_v)$ that occur in it form the Arthur packet of
$\psi_v$, and their multiplicity spaces are the duals of the
\emph{joint fibers}, genuine representations of the centralizer (of a
cover of it on a rigid inner twist); when the Arthur $\SL_2$ of
$\psi_v$ is trivial, $\cK_{\psi_v}$ is the regular kernel of the
$L$-parameter of $\psi_v$. The Main Theorem is stated in terms of the \emph{global arithmetic
kernel}, the restricted tensor product, with
respect to spherical vectors specified below,
\[
  \cK_\psi=\bigotimes\nolimits'_v\cK_{\psi_v}.
\]
It is a representation of $G(\A)$
on which a finite group $S_\psi$ attached to the global Arthur parameter
acts, and the Main Theorem identifies its part on which $S_\psi$ acts by
Arthur's character with the part of the discrete spectrum attached
to~$\psi$.

\paragraph{Arthur parameters.}
A \emph{Langlands parameter} is a continuous homomorphism
$\sigma\colon W_F\to{}^LG(\overline{\Q}_\ell)$ compatible with the
projections to $W_F$, unramified on a dense open subset of $X$, taken up
to $\widehat G$-conjugacy; it is \emph{semisimple} if the identity
component of the Zariski closure of its image is reductive, the Weil
group being replaced by a finite quotient through which it acts on
$\widehat G$ (see the conventions below). A \emph{global Arthur parameter} is a pair
$\psi=(\tau,\phi)$ of a semisimple Langlands parameter $\tau$ and an
algebraic homomorphism $\phi\colon\SL_2\to\widehat G$ commuting with
$\tau$, up to $\widehat G$-conjugacy. Its corresponding \emph{Langlands
parameter} is
\[
   \sigma_\psi(w)=\tau(w)\,\phi\bigl(\diag(q^{\deg w/2},q^{-\deg w/2})\bigr).
\]
The parameter $\psi$ is \emph{pure} if, in a faithful algebraic
representation, the eigenvalues of $\tau(\Fr_v)$ at the places where
$\tau$ is unramified are algebraic of absolute value one under $\iota$,
and \emph{elliptic} if the group
$S_\psi=Z_{\widehat G}(\psi)/Z(\widehat G)^{\Gamma_F}$ is finite; the
pure elliptic parameters are the \emph{discrete} Arthur parameters.
\emph{Arthur's character} $\epsilon_\psi$ is a character of $S_\psi$
with values $\pm1$, defined by the root numbers of the symplectic
irreducible representations $\rho$ of the Weil group that occur in the
adjoint representation of $\psi$ tensored with an even-dimensional
irreducible representation of the Arthur $\SL_2$ (\S\ref{iia:sign});
over $F$ it is the
determinant of $S_\psi$ on a Frobenius eigenspace of the cohomology of
the curve with coefficients in the adjoint representation
(Proposition~\ref{iia:character}, recalled below). The excursion operators act on $\cH^{\disc}$, and for
a semisimple Langlands parameter $\sigma$ we write $\cH^{\disc}_\sigma$ for their
generalized eigenspace with the character given by $\sigma$, and put
$\cH^{\disc}_\psi=\cH^{\disc}_{\sigma_\psi}$. At each place $v$ the
semisimple parameter $(\sigma_\psi|_{W_{F_v}})^{\rm ss}$ determines a
character $\omega_{\psi,v}$ of the center of $G(F_v)$
(Theorem~\ref{intro:A}(iii) below), and $\omega_\psi=\prod_v\omega_{\psi,v}$
is the \emph{central character} of $\psi$; the center of $G(\A)$ acts
on $\cK_\psi$ by $\omega_\psi$. Since the functions in $\cH^{\disc}$ are
invariant under $\Xi$, only parameters whose central character is
trivial on $\Xi$ contribute.

\begin{intromain}
Let $G$ be a connected reductive group over $F$ and $\Xi$ a central
lattice.
\begin{enumerate}[(i)]
\item \emph{Lifting.} Every semisimple Langlands parameter $\sigma$ with
$\cH^{\disc}_\sigma\ne0$ is the Langlands parameter $\sigma_\psi$ of a
pure elliptic Arthur parameter $\psi$, and $\psi$ is unique up to
$\widehat G$-conjugacy.
\item \emph{Galois to automorphic.} For every pure elliptic Arthur
parameter $\psi$ whose central character is trivial on $\Xi$ there is an
isomorphism of smooth $G(\A)$-representations
\begin{equation*}\label{intro:formula}\tag{$\ast$}
  \cH^{\disc}_\psi\ \simeq\ \Hom_{S_\psi}\bigl(\epsilon_\psi,\cK_\psi\bigr),
\end{equation*}
compatible with change of level and intertwining the excursion operators
with their values at $\sigma_\psi$.
\item \emph{Spectral decomposition.} Consequently
\[
  \cH^{\disc}=\bigoplus_\psi\cH^{\disc}_\psi\ \simeq\
    \bigoplus_\psi\Hom_{S_\psi}\bigl(\epsilon_\psi,\cK_\psi\bigr),
\]
the sums running over the $\widehat G$-conjugacy classes of pure
elliptic Arthur parameters whose central character is trivial on~$\Xi$.
\end{enumerate}
\end{intromain}

Part (i) is the lifting theorem of Part~III (Theorem~\ref{iia:forward}),
part (ii) the Main Theorem of Part~IV
(Theorem~\ref{iib:main}), and part (iii) is \eqref{iib:discretesum} in
Theorem~\ref{iib:conditional}: by \S\ref{iib:setting}, $\omega_\psi$ is
a character of $Z(G)(F)\backslash Z(G)(\A)$, every smooth vector of
$\cH^{\disc}$ lies in a finite sum of central character spaces, since
the quotient of $Z(G)(F)\backslash Z(G)(\A)$ by $\Xi$ is compact and
totally disconnected, and (iii) is the sum of (ii) over the
central characters trivial on $\Xi$, without repetitions by the
uniqueness in (i). Cusp forms and residual forms are treated alike. Part (ii) includes the zeros: $\cH^{\disc}_\psi=0$ exactly when
the right side of \eqref{intro:formula} is zero, so
\eqref{intro:formula} also decides which Arthur parameters occur.

The right side of \eqref{intro:formula} is functorial in $\psi$. On the
groupoid whose objects are the pure elliptic Arthur parameters with
central character trivial on $\Xi$ and whose arrows are the
$\widehat G$-conjugations, $\psi\mapsto\Hom_{S_\psi}(\epsilon_\psi,\cK_\psi)$
is a functor to smooth representations of $G(\A)$. To define it, choose
in each conjugacy class a parameter $\psi_0$ and, for every $\psi$ in the
class, a conjugation $h_\psi$ from $\psi_0$ to $\psi$, with
$h_{\psi_0}=1$, and use at $\psi$ the local frames
(\S\ref{iia:localpoint}), covers, rigid data and paired spherical
generators transported from $\psi_0$ by $h_\psi$. Then $h_\psi$ carries
the line of $\epsilon_{\psi_0}$, the determinant line
$\mathscr E_{\psi_0}$ of \eqref{iia:line}, to that of $\epsilon_\psi$,
and the local kernels with their centralizer actions to those of
$\psi$, intertwining the calibrated actions of $S_{\psi_0}$ on
$\cK_{\psi_0}$ and of $S_\psi$ on $\cK_\psi$; let $J_\psi$ be an
isomorphism of the spaces of equivariant maps so obtained. An arrow
$g\colon\psi\to\psi'$ acts by $J_{\psi'}\circ s\circ J_\psi^{-1}$, where
the automorphism $s=h_{\psi'}^{-1}gh_\psi$ of $\psi_0$ acts on both the
source and the target of the Hom. This is compatible with composition,
and an automorphism of $\psi$ acts trivially, because the maps are
equivariant. By \eqref{intro:formula} its values are the parts of the
discrete spectrum.

The group $S_\psi$ acts on the multiplicity space
$\Hom_{G(\A)}(\pi,\cK_\psi)$ of each irreducible representation $\pi$
of $G(\A)$ in $\cK_\psi$; write $\langle s,\pi\rangle_\psi$ for its
character, and $h_{\psi,\pi}$ for the multiplicity of $\pi$ in
$\Hom_{S_\psi}(\epsilon_\psi,\cK_\psi)$, which by the character theory of
finite groups is the right side of the formula below. Taking the
multiplicity of $\pi$ on both sides of (ii) and~(iii) gives Arthur's
multiplicity formula.

\begin{introamf}[Arthur's multiplicity formula]
Let $\psi$ be a pure elliptic Arthur parameter whose central character
is trivial on $\Xi$. For every irreducible representation $\pi$ of
$G(\A)$, the multiplicity of $\pi$ in $\cH^{\disc}_\psi$ is
\[
  m_{\psi,\pi}=\frac1{|S_\psi|}\sum_{s\in S_\psi}
      \epsilon_\psi(s)\,\langle s,\pi\rangle_\psi ,
\]
and the multiplicity of $\pi$ in $\cH^{\disc}$ is
$\sum_\psi m_{\psi,\pi}$, the sum over the parameters in~(iii), with only
finitely many nonzero terms.
\end{introamf}

The sum over $\psi$ is finite because at a level $K$ with $\pi^K\ne0$
only finitely many $\cH^{\disc}_\sigma$ have nonzero $K$-invariants
(Theorem~\ref{iia:forward}(i)). The character $\langle s,\pi\rangle_\psi$ is a product of the
characters of the duals of local joint fibers, corrected by a
calibration character; it is
computed explicitly in \eqref{intro:mult} below.

The rest of this introduction explains the objects in the theorem and
its consequences: the local Langlands correspondence and the local
Arthur packets defined by the kernels (Theorems~\ref{intro:A}
and~\ref{intro:B}); the action of $S_\psi$ on $\cK_\psi$, which requires
a calibration character, and the explicit formula \eqref{intro:mult} for
the character $\langle s,\pi\rangle_\psi$; and the compatibilities of the
Main Theorem, including local--global compatibility at every place,
multiplicity one for generic members (Corollary~\ref{intro:C}) and
independence of the coefficient prime (Corollary~\ref{intro:D}). It ends
with the ideas of the proofs and the relation to previous work.

\paragraph{Conventions.}
Coefficients are $\overline{\Q}_\ell$ for a prime $\ell\ne p$,
transported to $\C$ by a fixed isomorphism
$\iota\colon\overline{\Q}_\ell\simeq\C$; the global results take
$\ell\ge3$, and the local ones do not depend on $\ell$ or $\iota$. We use
geometric Frobenius elements, so that $|\Fr_v|=q_v^{-1}$, and the square
roots of $q$ and of the $q_v$ that are positive under $\iota$;
boundedness of local Weil parts is tested in $\C$ through $\iota$.
Representations of the local and adelic groups are smooth, and the
irreducible representations of $G(\A)$ are taken as restricted tensor
products. The dual
group $\widehat G$ is taken over $\C$ with the pinned action of the
Galois group, and ${}^LG=\widehat G\rtimes W_F$; in taking images,
Zariski closures, algebraic representations and bounds for
homomorphisms into ${}^LG$, the Weil group is replaced by a finite
quotient through which it acts on $\widehat G$. As in \cite{VL},
automorphic functions are taken on all the forms of $G$ that are locally
isomorphic to $G$ at once: in the definition of $\cH^{\disc}$ the
quotient $G(F)\Xi\backslash G(\A)$ is replaced by the disjoint union of
the quotients $\Gamma_\xi\Xi\backslash G(\A)$, where $\xi$ runs over the
finite set $\ker^1(F,G)$ of classes of locally trivial $G$-torsors,
distinct classes counted separately even when their inner twists are
isomorphic, and $\Gamma_\xi$ is the image in $G(\A)$ of the rational
points of the inner twist by $\xi$ under local trivializations that are
integral at almost every place (\S\ref{iia:space}).
The quotient $G(F)\Xi\backslash G(\A)$ itself is one of them; its
discrete spectrum is described in item (e) of the compatibilities
below. In the body of the article the
discrete spectrum is written $\cD^{\sm}$.

\subsection*{The local Langlands correspondence}

Let $F_v$ be a local field of characteristic $p$, and let $G$ be a
quasi-split connected reductive group over $F_v$ with a fixed Whittaker
datum. For a basic class $b$ in Kottwitz's set $B(G)$ let $G_b$ be the
corresponding inner form; thus $G_1=G$.

An \emph{$L$-parameter} $\Phi=(r,\gamma)$ consists of a continuous
Frobenius-semisimple $L$-homomorphism $r\colon W_{F_v}\to{}^LG$ with
finite image on inertia and an algebraic homomorphism
$\gamma\colon\SL_2\to\widehat G$ commuting with $r$; it is taken up to
$\widehat G$-conjugacy, and it need not be tame. Its \emph{semisimple
parameter} $\theta_\Phi(w)=r(w)\gamma(\diag(|w|^{1/2},|w|^{-1/2}))$ is
its semisimplification. The parameter is \emph{bounded} if $r$ has
relatively compact image, and \emph{discrete} if its centralizer
$C_\Phi$ in $\widehat G$ is finite modulo $Z(\widehat G)^\Gamma$. Put
$B_\Phi=C_\Phi/(C_\Phi\cap\widehat G_{\rm der})^\circ$, the group
$S_\Phi^\natural$ of Kottwitz and Kaletha \cite{piKal}. An \emph{enhancement} of
$\Phi$ over $b$ is an irreducible algebraic representation $\lambda$ of
$B_\Phi$ whose pullback to $Z(\widehat G)^\Gamma$ is a multiple of the
Kottwitz character of $b$.

\paragraph{The regular kernel.}
Fargues and Scholze \cite{iiaFS} attach to every irreducible smooth
representation of every $G_b(F_v)$ a semisimple $L$-parameter, its
\emph{Fargues--Scholze parameter}. Their construction is geometric. For
basic $b$, the smooth representations of $G_b(F_v)$ are the sheaves on
the stratum of $b$ of the stack $\operatorname{Bun}_G$ of $G$-bundles on
the Fargues--Fontaine curve, and perfect complexes on the stack of
$L$-parameters act on sheaves on $\operatorname{Bun}_G$; this is the
\emph{spectral action}. On the affine charts with reductive quotient
groups used here it extends continuously to quasi-coherent sheaves
\cite[Corollary X.1.3]{iiaFS}. Let $\Phi$ be bounded, with semisimple parameter
$\theta$. The \emph{generic member} $p_\theta$ is the socle of the part
of the smooth Whittaker induction of $G(F_v)$ on which the functions on
the stack of $L$-parameters act through $\theta$; it is irreducible and
tempered. The regular kernel is obtained from $p_\theta$ by letting the
regular representation of $B_\Phi$ act through the spectral action:
\[
  \cK_{\Phi,b}=u_b^*\,\mathcal H_{R_b}\,L\,u_{0!}\,p_\theta .
\]
Here $u_{0!}$ extends $p_\theta$ by zero from the stratum of $b=1$ to
$\operatorname{Bun}_G$; $L$ completes the stack of $L$-parameters at
$\theta$ and localizes it to the open orbit of the monodromy operator of
$\Phi$, keeping the commuting variation of Frobenius; $R_b$ is the space of regular functions on $B_\Phi$ on which
$Z(\widehat G)^\Gamma$, through its image in $B_\Phi$, acts from the right
by the Kottwitz character of $b$, on which $C_\Phi\times
B_\Phi$ acts by left and right translations, the first factor through the
spectral action $\mathcal H$ while the action of the second survives; and
$u_b^*$ restricts to the stratum of $b$. Thus $\cK_{\Phi,b}$ is a representation
of $G_b(F_v)\times B_\Phi$ (\S\ref{pi:construction}). For general $\Phi$,
the real part of $\Phi$ singles out a Levi subgroup and a bounded
parameter of it, and $\cK_{\Phi,b}$ is the image of the standard
intertwining map between the normalized parabolic inductions, from the
parabolic subgroups positive and negative for the real part, of the
regular kernel of that bounded parameter at the basic lift of $b$ to the
Levi subgroup whose Newton point is central in $G$, twisted by the real
part, as in the Langlands
classification; it is zero if there is no such lift.

\begin{introtheorem}[Local Langlands correspondence]\label{intro:A}
Let $\Phi$ be an $L$-parameter and $b$ a basic class.
\begin{enumerate}[(i)]
\item $\cK_{\Phi,b}\simeq\bigoplus_\lambda\pi_{\Phi,b,\lambda}\boxtimes\lambda$,
the sum over the enhancements $\lambda$ of $\Phi$ over $b$, with each
$\pi_{\Phi,b,\lambda}$ irreducible. Each factor is the multiplicity
space of the other: $\pi_{\Phi,b,\lambda}=\Hom_{B_\Phi}(\lambda,\cK_{\Phi,b})$
and $\lambda=\Hom_{G_b(F_v)}(\pi_{\Phi,b,\lambda},\cK_{\Phi,b})$.
\item As $(\Phi,\lambda)$ runs over the pairs of an $L$-parameter and an
enhancement over $b$, up to $\widehat G$-conjugacy, $\pi_{\Phi,b,\lambda}$
runs exactly once over the irreducible smooth representations of
$G_b(F_v)$. The sum in (i) is nonzero if and only if $\Phi$ is relevant
to $G_b$, that is, $G_b$ has a parabolic subgroup whose Levi factor has
the type of a minimal Levi subgroup through which $\Phi$ factors.
\item The Fargues--Scholze parameter of $\pi_{\Phi,b,\lambda}$ is
$\theta_\Phi$, and its central character is the character attached to
$\Phi$, which depends only on $\theta_\Phi$. It is tempered if and only
if $\Phi$ is bounded, and essentially square integrable if and only if
$\Phi$ is discrete.
\item For bounded $\Phi$, exactly one member $\pi_{\Phi,1,\lambda}$ of
$G$ is generic for the Whittaker datum, namely the one with
$\lambda=1$.
\item Assertions (i)--(iii) hold on every rigid inner twist $x$ of
Kaletha \cite{piKal} and Dillery \cite{iibDil} whose band is a finite
central subgroup $D$, smooth or not, with $B_\Phi$ replaced by
$\pi_0(p_D^{-1}C_\Phi)$ for the dual isogeny
$p_D\colon\widehat{G/D}\to\widehat G$, and the Kottwitz character of $b$
by the character $\chi_x$ of $\pi_0(p_D^{-1}Z(\widehat G)^\Gamma)$
attached to $x$. Every inner form of $G$ arises in this way.
\item Over $\C$, with the square roots of the residue cardinalities
positive, and with the tame coordinates, the Whittaker datum and the
identifications of the forms and their rigidifications fixed, the
correspondence does not depend on $\ell$ or on $\iota$.
\end{enumerate}
\end{introtheorem}

This is Theorem~\ref{pi:ordinary} with Corollary~\ref{pi:inverse}, and
(vi) is Theorem~\ref{pi:coefficients-result1}, which also covers the
local arithmetic kernels below and, for $p\ne2$, the prime $\ell=2$. For
$\GL_n$ the correspondence has the normalization of Laumon, Rapoport and
Stuhler \cite{piLRS} with its usual extension, and on its inner forms it is obtained by the
Jacquet--Langlands correspondence on essentially square integrable
representations followed by the Langlands classification
(Proposition~\ref{pi:linear-result1}). For bounded $\Phi$ the sum of the
characters of the $L$-packet, each weighted by the dimension of its
enhancement, is stable, and at matching strongly regular semisimple
elements the corresponding sum on $G_b$ is multiplied by the Kottwitz
sign $e_b=(-1)^{\operatorname{rk}_{F_v}G-\operatorname{rk}_{F_v}G_b}$
(Theorem~\ref{pi:stability-result1}). Every elliptic semisimple
parameter is the Fargues--Scholze parameter of a generic supercuspidal
representation (Theorem~\ref{pi:central-descent-result1}).

\subsection*{Local Arthur packets}

A \emph{local Arthur parameter} $\psi=(r,\gamma_D,\gamma_A)$ consists of
a bounded Weil part $r$ as above and two commuting algebraic homomorphisms
$\gamma_D,\gamma_A\colon\SL_2\to\widehat G$ commuting with $r$, the
Deligne and the Arthur $\SL_2$. Let $C_\psi$ be its centralizer in
$\widehat G$, let $N$ and $e$ be the images under $\gamma_D$ and
$\gamma_A$ of the standard upper nilpotent, and put
$h_A(t)=\gamma_A(\diag(t,t^{-1}))$. The $L$-parameter of $\psi$ is
$\Phi_\psi=(r\,h_A(|\cdot|^{-1/2}),\gamma_D)$, and $\theta$ denotes its
semisimple parameter.

\paragraph{Joint fibers.}
Let $K$ be the centralizer of $\theta$ in $\widehat G$, and let $V$ and
$V^*$ be the subspaces of $\Lie\widehat G$ on which $\theta$ acts by the
norm and by its inverse. The monodromy operators of the $L$-parameters
with semisimple parameter $\theta$ lie in $V$, on which $K$ has finitely
many orbits, and the Killing form of the derived algebra identifies
$V^*$ with the dual of $V$, so that $V\times V^*$ is the cotangent
bundle $T^*V$. By Theorem~\ref{intro:A}, an irreducible representation
$\pi$ of $G_b(F_v)$ with semisimple parameter $\theta$ is the same as a
$K$-orbit $O_\pi$ in $V$, that of its monodromy operator, together with
an enhancement $\lambda$ (Lemma~\ref{pi:orbits-lemma}); the stabilizer
in $K$ of a point of $O_\pi$ retracts onto the centralizer of the
corresponding $L$-parameter, through which it acts by $\lambda^\vee$. To
make $\lambda^\vee$ a local system when $b$ has infinite order, choose a character $\mu$ of
$\widehat G$ and $l\ge1$ with $\mu=b^l$ on $Z(\widehat G)^{\Gamma,\circ}$
(for torsion $b$ take $\mu=1$, $l=1$), and let $K'\subset K\times\C^\times$
be the cover defined by $z^l=\mu(k)$, with the character $\kappa(k,z)=z$.
Then $\lambda^\vee\otimes\kappa$ defines a $K'$-equivariant local
system on $O_\pi$. Let
$\mathcal I_\pi$ be the intersection cohomology module of this pair,
taken as a right $\mathcal D_V$-module, with its Hodge filtration $F$ in
the sense of Saito \cite{Saito88}, the local system being of type
$(0,0)$. Its associated
graded $\operatorname{gr}^F\mathcal I_\pi$ is a coherent sheaf on $T^*V$,
supported on the conormal bundles of the orbits in the closure of
$O_\pi$. Since $N$ and $e$ commute, $(N,e)$ is a point of the conormal
bundle of the orbit $O_N$ of $N$, and the \emph{joint fiber} of $\pi$
is the underived fiber there, twisted by the inverse determinant of the cotangent
space of $O_N$ and untwisted by $\kappa$:
\[
  E_{\pi,\psi}=(\det T^*_NO_N)^{-1}\otimes
      \bigl(\operatorname{gr}^F\mathcal I_\pi\bigr)_{(N,e)}\otimes\kappa^{-1}
\]
(Definition~\ref{pi:joint-fiber-def}), and $E_{\pi,\psi}=0$ for an
irreducible $\pi$ whose semisimple parameter is not $\theta$. The preimage of $C_\psi$ in $K'$
acts on it, the kernel of the cover trivially, so $E_{\pi,\psi}$ is a
finite-dimensional representation of $C_\psi$, and the \emph{local arithmetic kernel} is
\[
  \cK_{\psi,b}=\bigoplus_\pi \pi\boxtimes E_{\pi,\psi}^\vee ,
\]
the sum over the irreducible representations $\pi$ of $G_b(F_v)$ with
semisimple parameter $\theta$, a representation of
$G_b(F_v)\times C_\psi$. Because of the conormal
bundles of the smaller orbits, $E_{\pi,\psi}$ can be nonzero when $N$
lies in a smaller orbit than $O_\pi$. This allows $\cK_{\psi,b}$ to
contain representations outside the $L$-packet of $\Phi_\psi$, also on
other basic classes, as Arthur packets must.

\begin{introtheorem}[Local Arthur packets]\label{intro:B}
Let $\psi$ be a local Arthur parameter and $b$ a basic class.
\begin{enumerate}[(i)]
\item \emph{Positivity.} Only finitely many $\pi$ have $E_{\pi,\psi}\ne0$,
and each $E_{\pi,\psi}$ is a genuine representation of $C_\psi$, so that
$\cK_{\psi,b}$ has nonnegative integral multiplicities.
\item For each enhancement $\lambda$ of $\Phi_\psi$ over $b$ and
$\pi=\pi_{\Phi_\psi,b,\lambda}$, $E_{\pi,\psi}^\vee$ is the pullback of
$\lambda$ to $C_\psi$, which is irreducible; thus
$\pi\boxtimes E_{\pi,\psi}^\vee$ occurs once in $\cK_{\psi,b}$, and $\pi$
occurs in it with multiplicity $\dim\lambda$ as a representation of
$G_b(F_v)$. If
$\gamma_A$ is trivial, then $\cK_{\psi,b}$ is the regular kernel
$\cK_{\Phi_\psi,b}$.
\item If $G$ is unramified and $H$ is a hyperspecial subgroup compatible
with the Whittaker datum, then the $H$-invariants of $\cK_{\psi,1}$ are
the trivial line if $r$ is unramified and $\gamma_D$ is trivial, and
zero otherwise.
\item \emph{Stability.} Let $\delta_\psi$ act on the summand of $\pi$ by
the relative sign $(-1)^{\dim O_\pi-\dim O_N}$. The character of
$\delta_\psi$ on $\cK_{\psi,1}$ is a stable distribution on $G(F_v)$,
and at matching strongly regular semisimple elements the character of $\delta_\psi$
on $\cK_{\psi,b}$ is $e_b$ times it. If every simple ideal of the
centralizer of $r$ in $\Lie\widehat G$ is classical or of type $G_2$,
then $\delta_\psi$ is the action of $h_A(-1)$.
\item For the split symplectic and special orthogonal groups, the local
arithmetic kernels on the quasi-split group satisfy the standard
endoscopic character identities, for the endoscopic data given by
elements with eigenvalues $\pm1$, and the twisted identity for the
standard embedding into a general linear group with its pinned
transpose-inverse automorphism, with the Whittaker
normalizations of these comparisons; the twisted identity holds also
for the quasi-split even special orthogonal groups. For the split
groups and a fixed $\psi$, $\cK_{\psi,1}$, with the action of $C_\psi$
on the dual joint fibers and all its enhancement multiplicities, is the
packet of Arthur and
M\oe glin \cite{introArthur,piMoe} of the corresponding parameter over
every sufficiently close local field of
characteristic zero. In even orthogonal dimension the test functions
are invariant under the outer automorphism, and the comparison is made
for each of its orbits.
\end{enumerate}
\end{introtheorem}

Items (i)--(iii) are Theorem~\ref{pi:joint-result} and
Proposition~\ref{pi:spherical-prop}, (iv) is \eqref{pi:inner-stability-3}
with Theorem~\ref{pi:arthur-sign-result1}, and (v) is
Theorems~\ref{pi:classical}, \ref{pi:twisted}
and~\ref{pi:classical-arthur-result1}.

\subsection*{The global arithmetic kernel}

We return to the global field $F$. Let $\psi=(\tau,\phi)$ be a pure
elliptic Arthur parameter. At each place $v$ its restriction is a local
Arthur parameter $\psi_v$: the Deligne $\SL_2$ comes from the monodromy
of $\tau$ at $v$, by Grothendieck's monodromy theorem; the Weil part is
obtained from the Weil--Deligne representation of $\tau|_{W_{F_v}}$ by
Frobenius semisimplification and removal of the diagonal of the Deligne
$\SL_2$, and it is bounded by purity; and the
Arthur $\SL_2$ is $\phi$. The semisimple parameter of $\psi_v$ is
$(\sigma_\psi|_{W_{F_v}})^{\rm ss}$, and the centralizer
$D_\psi=Z_{\widehat G}(\psi)$ maps to the centralizer of $\psi_v$ and of
the logarithm $z_v$ of the unipotent part of the local Frobenius
(\S\ref{iia:localpoint}). The local group $G(F_v)$ is fixed by the
global group: we fix an inner twist from the quasi-split inner form of
$G$ to $G$, and $G_{F_v}$ is described by a rigid inner twist lifting its
localization (Theorem~\ref{intro:A}(v)); $\cK_{\psi_v}$ denotes the
local arithmetic kernel on this form (Theorem~\ref{pi:rigid-joint}). On
a basic inner form $D_\psi$ acts on the local joint fibers through the
map above; in general they are representations of a finite central
extension of the local centralizer, and it is a fiber product of
$D_\psi$ with these extensions that acts (see the calibration character
below). The inner form is not summed over, and
its index is suppressed from the notation. At almost every place
$\psi_v$ is unramified with trivial Deligne $\SL_2$, and $\cK_{\psi_v}$
has a spherical line by
Theorem~\ref{intro:B}(iii). The global arithmetic kernel is the
restricted tensor product with respect to compatibly chosen generators
of these lines, paired with dual generators,
\[
  \cK_\psi=\bigotimes\nolimits'_v\cK_{\psi_v}.
\]
By Theorem~\ref{intro:A}(iii), the center of $G(\A)$ acts on it by the
central character $\omega_\psi$ of $\psi$.

\paragraph{The calibration character.}
To let $S_\psi$ act on $\cK_\psi$ one must make a choice, and the choice
can change the multiplicities. The joint fibers at $v$ are representations
not of the local centralizer itself but of a finite central extension of
it, its rigid cover in the sense of Kaletha (and of Dillery
\cite{iibDil,iibGlobal} over function fields), which is what allows all
inner forms to be treated at once. Fix a finite set $P$ of places such
that at every place outside $P$ the group $G$ is quasi-split and
unramified with the chosen identification, trivial rigid data and
compatible Whittaker and hyperspecial data, $\psi_v$ is unramified with
trivial Deligne $\SL_2$, and
$\pi_v$ is the spherical member of $\cK_{\psi_v}$ for the chosen
hyperspecial subgroup (Theorem~\ref{intro:B}(iii)), whose joint fiber is
the trivial line; if there is no such finite set, $\pi$ does not occur
in $\cK_\psi$, and its multiplicities are zero. The
tensor product of the joint fibers at the
places of $P$ is then a representation of
\[
  \widetilde S_P=\pi_0\Bigl(D_\psi\times_{\prod_{v\in P}A_v}
      \prod\nolimits_{v\in P}A_v^r\Bigr),
\]
where $A_v^r\to A_v$ is the rigid cover of the local component group.
This is a central extension of $S_\psi$, and the tensor product has a
single character $c_P$ on its kernel $L_P$
(Proposition~\ref{iib:descent}). Each extension of $c_P$ to
$\widetilde S_P$ turns the tensor product into a representation of
$S_\psi$, and the extensions form a torsor under the characters of
$S_\psi$. The \emph{calibration character} $\Lambda_P$ is the extension
fixed by enlarging the center of the simply connected cover of $G$ until
the given inner twist becomes pure (Lemma~\ref{iib:norm}). Take
auxiliary local rigid inner twists of the simply connected cover,
lifting the local adjoint inner twists, such that the central
characters of their joint fibers have product one. In these auxiliary
coordinates $\Lambda_P$ is the extension of $c_P$ that is
trivial on the lifts of $S_\psi$ chosen once for all places, times the
inverse of the character of $S_\psi$ given by a torus pairing that
compares a pure lift on the enlargement with the auxiliary twists
\eqref{iib:calib}, and it is transported from there to the given rigid
coordinates. It does not depend on the enlargement, and the choices are
compatible as $P$ grows. The \emph{global joint fiber} is the $S_\psi$-module
\[
  E_{\psi,\pi}=\Bigl(\bigotimes\nolimits_{v\in P}E_{\pi_v,\psi_v}\Bigr)
     \otimes\Lambda_P^{-1},
\]
and $\cK_\psi\simeq\bigoplus_\pi\pi\boxtimes E_{\psi,\pi}^\vee$ as a
representation of $G(\A)\times S_\psi$, the sum over the irreducible
representations $\pi$ of $G(\A)$. If
$G$ is quasi-split, with the identity as the fixed inner twist, the
trivial rigid inner twist at every place and
the local correspondences normalized by a global Whittaker datum, then
$\Lambda_P=1$ for every $P$ (Proposition~\ref{iib:whittaker}); we call
these the \emph{Whittaker normalizations}.

\paragraph{The explicit formula.}
The multiplicity space $\Hom_{G(\A)}(\pi,\cK_\psi)$ of $\pi$ is the dual
of the global joint fiber $E_{\psi,\pi}$. Hence the character in Arthur's
multiplicity formula is, for any lift $\tilde s$ of $s$ to
$\widetilde S_P$,
\begin{equation*}\label{intro:mult}\tag{$\ast\ast$}
  \langle s,\pi\rangle_\psi=\Lambda_P(\tilde s)\prod_{v\in P}
      \tr\bigl(\tilde s\mid E_{\pi_v,\psi_v}^\vee\bigr),
\end{equation*}
and $\langle s,\pi\rangle_\psi=0$ if there is no set $P$ as above;
with this character the formula is \eqref{iib:hformula}. The
calibration character cannot be omitted: for a nonzero tensor product,
unless $L_P$ acts trivially, the product of the local traces is not a
function on $S_\psi$, and replacing $\Lambda_P$ by another extension
$\Lambda_P\zeta$ multiplies $\langle s,\pi\rangle_\psi$ by $\zeta(s)$
and can change the multiplicities. Arthur's character is computed in
Proposition~\ref{iia:character}: for $s\in S_\psi$,
\[
  \epsilon_\psi(s)=\det\Bigl(s\ \Big|\ \ker\bigl(\Fr_q-1\mid
     H^1(X_{\overline{\F}_q},j_*\Ad\sigma_\psi)\bigr)\Bigr),
\]
where $j$ is the inclusion of an open set on which $\psi$ is unramified
and $j_*$ is underived. Only the constituents of $\Ad\psi$ on which the
Arthur $\SL_2$ acts through an even-dimensional irreducible
representation contribute, and $\epsilon_\psi=1$ if $\phi$ is
trivial. In the body of the article the
$\epsilon_\psi$-isotypic part is written
$\Hom_{S_\psi}(\mathscr E_\psi,\cK_\psi)$, where $\mathscr E_\psi$ is the
determinant of the generalized eigenspace of $\Fr_q$ with eigenvalue~$1$
in the same cohomology \eqref{iia:line}, a line on which, by the same
proposition, $S_\psi$ acts by $\epsilon_\psi$ and which requires no choice of
generator.

\subsection*{Compatibilities}

We record the main consequences of \eqref{intro:formula}. Let $\psi=(\tau,\phi)$ be a pure elliptic Arthur
parameter whose central character is trivial on $\Xi$, and let $\pi$ be
an irreducible representation of $G(\A)$ that occurs in
$\cH^{\disc}_\psi$.
\begin{enumerate}[(a)]
\item \emph{Hecke algebras.} For every compact open subgroup
$K=\prod_vK_v$ of $G(\A)$, \eqref{intro:formula} restricts to an
isomorphism of modules over the Hecke algebra of $(G(\A),K)$, including
the noncommutative Hecke algebras at the ramified places,
\[
  (\cH^{\disc}_\psi)^K\simeq
  \Hom_{S_\psi}\Bigl(\epsilon_\psi,\bigotimes\nolimits'_v\cK_{\psi_v}^{K_v}\Bigr),
\]
and these isomorphisms are compatible with the inclusions of fixed
vectors and the normalized averages.
\item \emph{Excursion operators and Satake parameters.} Every excursion
operator acts on $\cH^{\disc}_\psi$ by its value at $\sigma_\psi$. In
particular, at a place $v$ where $\psi$ and $\pi_v$ are unramified, the
Satake parameter of $\pi_v$ is the semisimple part of
$\sigma_\psi(\Fr_v)$.
\item \emph{Central characters.} The central character of $\pi$ is that
of $\psi$.
\item \emph{Local--global compatibility at every place.} At every place
$v$, ramified or not, the Fargues--Scholze parameter of $\pi_v$ is the
semisimplification of $\sigma_\psi|_{W_{F_v}}$, and $\pi_v$ occurs in the
local arithmetic kernel $\cK_{\psi_v}$, that is, it belongs to the local
Arthur packet of $\psi_v$. If $\phi$ is trivial, $\pi_v$ belongs to the
$L$-packet of the $L$-parameter of $\psi_v$, monodromy included, and is
tempered.
\item \emph{One rational quotient.} The set $\Omega=\ker^1(F,G)$ is a
finite abelian group, and its character group $\mathscr X=\Omega^\vee$
acts on the Arthur parameters by locally trivial central twists
(\S\ref{iib:origins}). Let $\mathscr X_\psi$ be the stabilizer of $\psi$
and put $V_\psi=\Hom_{S_\psi}(\epsilon_\psi,\cK_\psi)$. Then
$\mathscr X_\psi$ acts on $V_\psi$ by operators built from the local
arithmetic kernels, and
\[
  L^2_{\disc}\bigl(G(F)\Xi\backslash G(\A)\bigr)^{\sm}
    \simeq\bigoplus_{\psi\bmod\mathscr X}V_\psi^{\mathscr X_\psi},
\]
the sum over the $\mathscr X$-orbits of the parameters in the Main
Theorem~(iii), each orbit counted once (Corollary~\ref{iib:oneorigin},
which also gives the multiplicity of each $\pi$ as an explicit character
sum).
\end{enumerate}

Items (a) and (c) follow from \eqref{intro:formula} and the definition
of $\cK_\psi$. Item (b) and the first assertion of (d) are
Theorem~\ref{iia:forward}(i), since the Fargues--Scholze parameter of an
unramified representation is its Satake parameter. For the rest of (d): if
$\pi$ occurs, then $h_{\psi,\pi}=m_{\psi,\pi}>0$, so the summand of $\pi$
in $\cK_\psi$ is nonzero and every $E_{\pi_v,\psi_v}$ is nonzero. If
$\phi$ is trivial, $\cK_{\psi_v}$ is the regular kernel of the
$L$-parameter of $\psi_v$ by Theorem~\ref{intro:B}(ii) and its rigid
version, Theorem~\ref{pi:joint-result}(iv), and this
$L$-parameter is bounded because the Weil part of a local Arthur
parameter is; so $\pi_v$ belongs to its $L$-packet and is tempered by
Theorem~\ref{intro:A}(iii). For nontrivial $\phi$ the local Arthur
packet is the correct statement, since one Arthur packet can contain
representations with different $L$-parameters.

On a quasi-split group the Main Theorem also decides the multiplicity of the
generic members.

\begin{introcorollary}[Generic members]\label{intro:C}
Let $G$ be quasi-split, with the Whittaker normalizations, and let
$\psi=(\tau,1)$ be a pure elliptic Arthur parameter with trivial Arthur
$\SL_2$, whose central character is trivial on $\Xi$. The restricted
tensor product $\pi_\tau$ of the generic members of the local
$L$-packets of the $\psi_v$ occurs in $\cH^{\disc}_\psi$ exactly once.
\end{introcorollary}

Indeed, the generic members have trivial joint fibers by
Theorems~\ref{intro:A}(iv) and~\ref{intro:B}(ii); at almost every place
the spherical member of Theorem~\ref{intro:B}(iii) has the trivial joint
fiber, so it is the generic member, and $\pi_\tau$ is defined. Since
$\Lambda_P=1$ and $\epsilon_\psi=1$, $h_{\psi,\pi_\tau}=1$
(Corollary~\ref{iib:generic}), and $m_{\psi,\pi_\tau}=h_{\psi,\pi_\tau}$
by the Main Theorem.

With the normalizations of Theorem~\ref{intro:A}(vi), the local
factors in \eqref{intro:mult} do not depend, up to isomorphism, on $\ell$
or $\iota$ (Theorem~\ref{pi:coefficients-result1}). Globally, the Main
Theorem at two coefficient primes compares the Langlands parameters
attached to one automorphic representation.

\begin{introcorollary}[Independence of $\ell$]\label{intro:D}
Let $G$, $\psi=(\tau,1)$ and $\pi_\tau$ be as in Corollary~\ref{intro:C},
where $\tau$ has coefficients in $\overline\Q_\ell$. Let $\ell'\ne p$ be a
second prime, with $\ell,\ell'\ge3$, and identify $\overline\Q_\ell$ and
$\overline\Q_{\ell'}$ with $\C$ so that the chosen square roots of $q$ go
to the positive one.
\begin{enumerate}[(i)]
\item There is a semisimple Langlands parameter $\tau'$ with coefficients
in $\overline\Q_{\ell'}$, such that $(\tau',1)$ is pure elliptic with the
same central character, for which $\pi_\tau$ occurs exactly once in the
discrete spectrum attached to $(\tau',1)$ with coefficients in
$\overline\Q_{\ell'}$.
\item For every such $\tau'$, the local $L$-parameters of $(\tau,1)$ and
$(\tau',1)$ agree up to $\widehat G$-conjugacy at every place. In
particular $\tau$ and $\tau'$ are unramified at the same places, with
the same semisimple Frobenius classes there.
\item The number of such $\tau'$, up to conjugacy, is the multiplicity
of $\pi_\tau$ in the discrete spectrum.
\end{enumerate}
\end{introcorollary}

This is Corollary~\ref{iib:companions}. The parameter $\tau'$ need not be
unique up to conjugacy: two Langlands parameters can be conjugate at
every place without being conjugate (Example~\ref{iia:collision}), and
both can occur in (i). Indeed take $G=\SL_3$ over $\F_3(t)$, $\Xi=1$,
and the two projective parameters of that example. They have finite
image, so they are pure, and they are elliptic, since a trace-zero
matrix commuting with the diagonal generator, which has distinct
eigenvalues, is diagonal, and one commuting also with the cyclic
permutation is scalar, hence zero. Their
central characters agree, since $\mu_3(F_v)=1$ at every place. Realize
both at $\ell'$, and one of them at $\ell$, with the same primitive cube
root of unity in $\C$. Their local $L$-parameters agree at every place,
so by Theorem~\ref{intro:A}(ii), (iv) and~(vi) they have the same
$\pi_\tau$, and by Corollary~\ref{intro:C} it occurs exactly once in
each of the two summands at $\ell'$, which are distinct.

\subsection*{Ideas of the proofs}

\paragraph{Part I}
The proof of Theorem~\ref{intro:A} has two steps. The first reduces to
tempered representations by a form of the Langlands classification that
is available before any parameter is assigned. The trivial and the
Steinberg representation of $\GL_2$ have the same semisimple parameter,
but the largest exponent in an opposite Jacquet module, the group itself
allowed, is positive for the first and zero for the second; this
exponent separates off the nontempered part (\S\ref{pi:exponents}). The
second step shows that for bounded $\Phi$ the translates $F_Wp_\theta$
of the generic member by the irreducible representations $W$ of $B_\Phi$
on which $Z(\widehat G)^\Gamma$ acts by the inverse of the Kottwitz
character of $b$
are tempered, satisfy
$\Hom_{G_b(F_v)}(F_Wp_\theta,F_{W'}p_\theta)\simeq\Hom_{B_\Phi}(W,W')$,
and exhaust the tempered irreducible representations with semisimple
parameter $\theta$ (Theorem~\ref{pi:bounded-translation}). At a discrete
parameter this comes down to two estimates, which come from cyclic base
change used only through sums of traces. They need a supply of generic
discrete series, which we construct by descent through a tower of global
fields from a spherical multiplicity bound: for a split simply connected
absolutely simple group and an everywhere unramified parameter with Zariski dense image,
the everywhere unramified cusp forms with its Satake parameters span at
most a line (Theorem~\ref{pi:spherical-line-result2}). This bound comes
from the restricted geometric Langlands equivalence in characteristic
zero, through the work of Gaitsgory and Raskin \cite{piGR}.

\paragraph{Part II}
The essential step for Theorem~\ref{intro:B} is to compute all derived
maps between completed projective covers of the representations with
semisimple parameter $\theta$, with coefficients in representations of
$K$, over the Koszul complex of the equation $[z,w]=0$ of commuting
pairs $(z,w)$ in $\Lie K\times V$ (Theorem~\ref{pi:compact});
taking the fiber of the cohomology of these maps, summed over degrees,
at $w=N$, at the cotangent direction $e$ and at a nilpotent
$z_0$ commuting with the Weil part and both $\SL_2$'s gives all linear
maps between the joint fibers, with the parities of their orbits
(Theorem~\ref{pi:matrices}). Before the untwisting by $\kappa$, the
joint fiber is also a space of
vanishing cycles of the linear function defined by $e$ on a transversal
slice to $O_N$ at $N$ (Theorem~\ref{pi:equivariant-symbol}), the
microlocal invariant of Vogan's approach to Arthur packets pursued by
Cunningham and his collaborators \cite{piCun}. On the quasi-split group
and on Grothendieck groups, the Aubert involution is, up to a sign and
the determinant character of $K$ on its Lie algebra, the transpose of
the Fourier transform from $V$ to $V^*$, pulled back to $V$ by an
invariant antilinear identification of $V$ with $V^*$
(Theorem~\ref{pi:aubert}). This
transform exchanges the two $\SL_2$'s: it gives a bijection
$\pi\mapsto\pi^*$ under which the joint fibers of
$(r,\gamma_D,\gamma_A)$ become those of $(r,\gamma_A,\gamma_D)$, up to a
determinant character of $C_\psi$ (Proposition~\ref{pi:swap}).

\paragraph{Part III}
The lifting theorem starts from the local $\SL_2$'s: for a fixed level
and a fixed splitting field, at almost all places split in that field
the Satake parameters of the discrete spectrum are of Arthur type
(Theorem~\ref{iia:splitvalue}), by a comparison of a Lefschetz trace
formula on iterated paths of shtukas with the discrete spectrum. On the
open orbit of Proposition~\ref{iia:matrix} these local $\SL_2$'s
assemble into one matrix-valued parameter
$\sigma_\psi(w)\exp((\deg w)X_0)$, with $X_0$ in the intersection
$\mathfrak d$ of the Lie algebra of the centralizer of $\psi$ with that
of the derived group, and ellipticity means $\mathfrak d=0$. A nonzero discrete vector produces a cohomology class of
shtukas that is annihilated by the quadratic form $(X_0,X_0)$ but not
divisible by it, while two variations along a moving leg on the curve
make it divisible whenever $\mathfrak d\ne0$. At the bad places the
variations are computed by the local results of Parts~I and~II, through
an identification, after restriction to cyclic cochains, of the diagram
of the moving fiber over one disc with its local counterpart
(Proposition~\ref{iia:enhanceddisc}).

\paragraph{Part IV}
Part (ii) of the Main Theorem is proved in two steps. First, the automorphic
multiplicities are linear in the global joint fibers: there is a
finite-dimensional representation $W_\psi$ of $S_\psi$ with
$m_{\psi,\pi}=\dim\Hom_{S_\psi}(E_{\psi,\pi},W_\psi)$ for every $\pi$
(Theorem~\ref{iib:main}(i)). This step uses no calculation on individual
simple factors. Second, one can take for $W_\psi$ the dual of the line
of $\epsilon_\psi$. Descent along central graphs reduces $G$ to
z-extensions of its simple factors (\S\ref{iib:centres} and
Appendix~D), keeping the actions of the multiplier groups, since a
central character can constrain several simple factors at once; the
calibration character is what makes the local data at the places of $P$
glue, and Appendix~M compares measurements on the discrete spectrum. The
simple factors are then treated type by type: tori by class field
theory; split $\GL_n$ by the theorem of L.~Lafforgue \cite{Laff} and
the residual spectrum of M\oe glin and Waldspurger \cite{MWGL}, and
$\SL_n$ by restriction; the inner forms of type~A by comparison with split linear
groups; outer type~A, types~B and~C, type~D other than the trialitarian
forms, and $G_2$ by identities in the twisted trace formula of Labesse
and Lemaire \cite{LL} (Appendix~T); and the groups of types ${}^3D_4$,
${}^6D_4$, $F_4$, $E_6$, ${}^2E_6$, $E_7$ and $E_8$ by a calculation at
trivial Arthur homomorphism followed by a graded calculation
(Appendix~S).

\subsection*{Relation to previous work}

For $\GL_n$ the global correspondence is due to Drinfeld \cite{Dri77,Dri83,Dri84} for $n=2$ and to
L.~Lafforgue \cite{Laff} in general; together with the residual spectrum
of M\oe glin and Waldspurger \cite{MWGL} it gives the Main Theorem for $\GL_n$, and
we use it in this way (\S\ref{iib:linear}). For recent work on the
Langlands correspondence for $\GL_n$ over number fields see
\cite{OpenAI}; see also \cite{Anon}. The local correspondence for
$\GL_n$ has the normalization of Laumon, Rapoport and Stuhler
\cite{piLRS} and its usual extension (Proposition~\ref{pi:linear-result1}). In the
direction from automorphic forms to parameters, the decomposition of
V.~Lafforgue \cite{VL}, its local counterpart by Genestier and
V.~Lafforgue \cite{introGenLaf}, its extension by Xue \cite{XueFin,iiaXue}, the transpose
identity of W.-W.~Li \cite{iiaLi}, and the local--global compatibility of Li-Huerta
\cite{iiaLHold,iiaLH} with the parametrization of Fargues and Scholze
\cite{iiaFS} are the starting point of Part~III; the lifting theorem
refines their semisimple parameter to an Arthur parameter on the whole
discrete spectrum. For split semisimple groups at full level, the
cuspidal results of \cite{iiaRA} and their enhancement in \cite{iiaGAE}
motivate Part~III; we use local spherical results of the first and the
argument of one lemma of the second. In the everywhere unramified case
and for $p$ large, Gaitsgory and Raskin
\cite[Theorems 0.1.4 and 0.2.2]{piGR} deduced from the geometric
Langlands equivalence in characteristic zero a Hecke-equivariant
isomorphism between the compactly supported functions on
$\operatorname{Bun}_G(\F_q)$ and the global sections of the dualizing
sheaf on the Frobenius-fixed points of their union of components of the
stack of restricted local systems, and
for semisimple $G$ Gaitsgory, V.~Lafforgue and Raskin \cite{introGLR}
proved the everywhere unramified cuspidal Arthur--Ramanujan conjecture. Our spherical bound uses
\cite{piGR} in a similar way, with the work of Arinkin, Gaitsgory,
Kazhdan, Raskin, Rozenblyum and Varshavsky \cite{piAGK1,piAGK2,piAGK3},
and with a proof of the specialization of the diagonal of
$\operatorname{Bun}_G$ that uses no bound on the characteristic.

The regular kernel is a variant of the automorphic complex
$E_\varphi\star\mathcal W$ of Fargues and Scholze \cite[\S X.1]{iiaFS},
obtained by acting with the pushforward of the structure sheaf of the
framed point $\varphi$ of the stack of $L$-parameters on the Whittaker
sheaf, and of the construction
of Hansen \cite[\S3.1]{piHan}, who acts with the regular representation
of the centralizer and expects, for generic Frobenius-semisimple
parameters with reductive centralizer, the stalk of the object attached
to each irreducible representation of the centralizer to realize the
local Langlands correspondence. We act on the single generic member $p_\theta$ instead of
the Whittaker sheaf, and localize to the open orbit of the monodromy
operator. For supercuspidal $\Phi$, that is, $\Phi=(r,1)$ with $r$
elliptic, Proposition~\ref{pi:whittaker-point} identifies the
restriction of $E_\varphi\star\mathcal W$ to every basic stratum with
$\cK_{\Phi,b}$, in degree zero and with the right action of the
centralizer. That the restrictions of the regular kernel to the basic
strata give the correspondence, through their multiplicity spaces, is
proved in Theorems~\ref{pi:ordinary} and~\ref{pi:bounded-translation}
(see Remark~\ref{pi:attribution}).

Unlike the proofs of Arthur \cite{introArthur} and Mok \cite{iitMok} over number fields, which rest on
the stabilization of the twisted trace formula, the proof of the Main
Theorem reduces every group to its simple factors by the calibration
character and central descent. Twisted trace formulas enter only on
simple factors: in the cyclic base change of Part~I, in the endoscopic
comparisons of Appendix~T for the classical groups and $G_2$, and in the
cyclic base change comparisons of Appendix~S
(Proposition~\ref{iib:traceinput}).

The proofs also use the following recent works: results of Li-Huerta \cite{iiaLHold,iiaLH} and
Scholze's motivic geometrization of the local correspondence and his
Berkovich motives \cite{iiaMS,iiaBerk}, for the comparison at the bad
places in Part~III; the central motives of Cass, van den Hove and
Scholbach \cite{iiaCHS}, for Theorem~\ref{iia:splitvalue}; and the work
of Cunningham et al.\ \cite{piCun}, for the split classical groups in
Part~II. Remark~\ref{iia:inputs} lists the comparisons used in the proof
of the lifting theorem, with their sources.

The research for this article, including the kernel method and most of
its main ideas and main results, was carried out before the preprint of
Liu \cite{iibLiu} appeared, and independently of it. What we had not
settled was occurrence at trivial Arthur homomorphism, namely that the
relevant Langlands parameters occur in the cuspidal spectrum, for the
groups of types $F_4$, $E_6$ and ${}^2E_6$ in characteristic~$2$, and
for the groups of types $E_7$ and $E_8$ in characteristics~$2$ and~$3$. After Liu's preprint appeared, we
chose to cite his existence theorem \cite[Theorem 25.7]{iibLiu} instead,
which also shortens the article. We apply it at trivial Arthur
homomorphism on the quasi-split simply connected group, for all the types
${}^3D_4$, ${}^6D_4$, $F_4$, $E_6$, ${}^2E_6$, $E_7$ and $E_8$, in every
characteristic and with arbitrary ramification
(Corollary~\ref{iis:occurrence}).

\subsection*{Organization}

Each part begins with its own introduction. Part~\ref{pi:part} constructs
the regular kernel and proves Theorem~\ref{intro:A};
Part~\ref{part:local-arthur} constructs the local arithmetic kernels and
proves Theorem~\ref{intro:B}; Part~\ref{part:parameters} proves the
lifting theorem and computes Arthur's character;
and Part~\ref{part:discrete} proves parts (ii) and~(iii) of the Main
Theorem. The four appendices to
Part~IV, placed after it, prove the central comparisons
(Appendix~\ref{iid:main}), the comparison of measurements
(Appendix~\ref{iim:main}), the starting traces for the classical
groups and $G_2$ (Appendix~\ref{iit:main}) and the comparison for the groups of types
${}^3D_4$, ${}^6D_4$, $F_4$, $E_6$, ${}^2E_6$, $E_7$ and $E_8$ (Appendix~\ref{iis:main}). Part~II uses Part~I.
Part~III uses Parts~I and~II, in particular the local comparisons of
Remark~\ref{iia:localinput} and the local finiteness results of
\S\ref{pi:finite}. Part~III ends with Fourier inversion for the ordinary spectrum and the
comparison of excursion operators with constant terms. Part~IV and its
appendices use Parts~I--III, in particular Theorem~\ref{thm:ordinary},
Corollary~\ref{cor:stabilizer} and Propositions~\ref{in:levi}
and~\ref{prop:induced}. A reader interested in the global theory can
start with Part~III after the statements of \S\ref{pi:start}
and~\S\ref{pi:joint}.

\clearpage
\pdfbookmark[0]{Contents}{contents}
\tableofcontents
\clearpage

\part{The Local Langlands Correspondence}\label{pi:part}
\section{The local Langlands correspondence}\label{pi:start}

This part constructs the local Langlands correspondence for every
connected reductive group $G$ over a local function field $F$. For
each $L$-parameter $\Phi$ and each basic $b\in B(G)$ we define a
representation $\cK_{\Phi,b}$ of $G_b(F)\times B_\Phi$, the
\emph{regular kernel}, where $B_\Phi$ is a quotient of the centralizer
of $\Phi$ in the dual group. Theorem~\ref{pi:ordinary} states that
$\cK_{\Phi,b}$ is a finite direct sum $\bigoplus_\lambda
\pi_{\Phi,b,\lambda}\boxtimes\lambda$ over the enhancements $\lambda$ of
$\Phi$ relevant to $b$, that the $\pi_{\Phi,b,\lambda}$ are irreducible, and
that every irreducible smooth representation of every $G_b(F)$ occurs
exactly once. The Fargues--Scholze parameter of $\pi_{\Phi,b,\lambda}$ is
the semisimplification of $\Phi$, tempered and essentially square
integrable representations correspond to bounded and discrete
parameters, and the generic member is normalized by the Whittaker
datum. The inverse is given by taking multiplicity spaces
(Corollary~\ref{pi:inverse}). The same holds on rigid inner twists.

The construction has two steps. First, a representation of $G_b(F)$ is
reduced to a tempered one by the Langlands classification. We use the
following form of it. Consider the trivial and the Steinberg
representation of $\GL_2(F)$. The same unordered pair
$\{\abs{\cdot}^{1/2},\abs{\cdot}^{-1/2}\}$ occurs in both semisimple
parameters. For Steinberg these powers come from a Deligne
$\SL_2$, for the trivial representation they are the real exponents of a
proper parabolic induction. The distinction can be made on the group of
points, before any parameter is assigned: the largest exponent in an
opposite Jacquet module, the group itself allowed, is zero for
Steinberg and strictly positive for the trivial representation. In
going from a representation to a parameter, this exponent leaves only
the tempered case, where the semisimple parameter determines the
monodromy operator up to conjugacy (Lemma~\ref{pi:unique-open}). In
going back, it specifies a map between two parabolic inductions
(\S\ref{pi:positive-quotient}).

Second, the tempered representations with a given semisimple parameter
must be distinguished from each other. For bounded $\Phi$ the regular
kernel is obtained from one generic irreducible representation, the
generic member $p_\theta$, by the spectral action of Fargues and
Scholze with the regular functions on $B_\Phi$. It carries two commuting
actions, one smooth and one algebraic, and taking multiplicities for
either action recovers the other. The proof that this works occupies
\S\S\ref{pi:exponents}--\ref{pi:exhaustion}; \S\ref{pi:order} outlines
it. Section~\ref{pi:rigid-section} passes to rigid inner twists (Theorem~\ref{pi:rigid}).

\subsection{Notation and statement}\label{pi:three}

Let $F$ be a local function field with residue field of cardinality $q$
and characteristic $p>0$. When a global field is present, its
completions are written $F_v$. Let $G/F$ be a quasi-split connected
reductive group with a pinning and a Whittaker datum $(U,\psi_U)$. Write
$\widehat G$ for the dual group and ${}^LG=\widehat G\rtimes W_F$ for the
$L$-group formed with the pinned action of $\Gamma=\Gamma_F$; all
centralizers below are taken in $\widehat G$. We use the geometric Frobenius $f$,
the reciprocity map sending a uniformizer to $f$, the norm with
$\abs f=q^{-1}$, and positive square roots. Parabolic induction and
Jacquet modules are normalized. We fix Haar measures, product measures on
successive unipotent radicals, and the normalized averages over compact
open subgroups. Smooth representations are complex. In the geometric
arguments we use coefficients $k=\overline{\Q}_\ell\simeq\C$ with
$\ell\ne p$ and $\ell\ge3$, and one fixed coordinate on tame inertia for
all of them. The proofs in this part use one fixed such $\ell$;
Theorem~\ref{pi:coefficients-result1} in Part~II compares the
enhancements obtained for different primes $\ell$, under the
identifications of coefficients specified there.

The pinned action of $W_F$ on $\widehat G$ factors through a finite
quotient $\Gamma_0$ of $W_F$. When we speak of the image of a
homomorphism $r:W_F\to{}^LG$, of its boundedness, of the finiteness of
its image on inertia, of its Zariski closure, or of a faithful algebraic
representation of ${}^LG$, we project the factor $W_F$ of ${}^LG$ to
such a quotient $\Gamma_0$, so that $\widehat G\rtimes\Gamma_0$ is an
algebraic group; the homomorphism itself is still defined on $W_F$.
We fix the finite quotient when we specify an image, its closure or a
faithful representation. On passing to a larger finite quotient, the
projection maps the new image onto the old one, and the new Zariski
closure onto the old one with finite kernel, since this projection is
finite. The extra kernel acts trivially on the adjoint Lie algebra. Thus
boundedness, finiteness on inertia, the centralizer in $\widehat G$ and
the invariant spaces used below do not depend on this choice. For
ramification breaks we fix the quotient and a faithful representation,
as in Theorem~\ref{pi:breaks}. On enlarging the quotient, a uniform upper
bound remains a bound after taking its maximum with the last positive
break of the new fixed finite quotient, taken to be zero if there is
none: above this maximum both the old projection and the added finite
projection are trivial.

An \emph{$L$-parameter} $\Phi=(r,\gamma)$ consists of a continuous
Frobenius-semisimple $L$-homomorphism $r:W_F\to{}^LG$, the \emph{Weil
part}, whose restriction to inertia has finite image, and an algebraic
homomorphism $\gamma:\SL_2\to \widehat G$ commuting with the image of $r$.
The finiteness on inertia is a condition on $r$ itself, not on the
$\ell$-adic parameter in which the exponential of the monodromy on tame
inertia is restored (\S\ref{pi:one-leg-s1}). There is no tameness
assumption. $L$-parameters are taken up to $\widehat G$-conjugacy. Write $h(t)=\gamma(\diag(t,t^{-1}))$ and
$e=d\gamma(E_{12})$, and put
\begin{equation}\label{pi:notation}
 \begin{split}
 \theta_\Phi(w)&=r(w)h(\abs w^{1/2}),\qquad C=Z_{\widehat G}(r,\gamma),\\
 Z&=Z(\widehat G)^\Gamma,\qquad
 C_d=(C\cap \widehat G_{\rm der})^\circ,\qquad B_\Phi=C/C_d .
 \end{split}
\end{equation}
We call $\theta_\Phi$ the \emph{semisimple parameter} of $\Phi$; it is the
semisimplification of $\Phi$. The parameter $\Phi$ is \emph{bounded} if
the image of $r$ is relatively compact, and \emph{discrete} if $C/Z$ is
finite. A \emph{minimal Levi of $\Phi$} is a Levi subgroup $M$ of $G$,
minimal among those through whose $L$-group $\Phi$ factors up to
$\widehat G$-conjugacy; Lemma~\ref{pi:weight} shows that it is unique up to
conjugacy.

For basic $b\in B(G)$ let $G_b$ be the corresponding inner form of $G$;
thus $G_1=G$. We use $b$ also for its Kottwitz character on $Z$. An
\emph{enhancement of $\Phi$ over $b$} is an irreducible algebraic
representation $\lambda$ of $B_\Phi$ whose restriction to the image of
$Z$ is a multiple of this character. We write
$\operatorname{Irr}(B_\Phi,b)$ for the set of enhancements. The group
$B_\Phi$ is the group $S_\Phi^\natural$ of Kottwitz and Kaletha
\cite[\S4.1]{piKal}. Kaletha divides $C$ by the image of the identity
component of the subgroup of $\widehat G_{\rm sc}$, the simply connected
cover of $\widehat G_{\rm der}$, fixed by the action of $\Phi$ by
conjugation. This image is $C_d$: it is a closed connected subgroup of $C\cap\widehat G_{\rm der}$, and
its dimension is that of $C_d$, because the central isogeny $\widehat G_{\rm
sc}\to\widehat G_{\rm der}$ induces an equivariant isomorphism of Lie
algebras in characteristic zero.

\begin{theorem}[Local Langlands correspondence]\label{pi:ordinary}
Let $\Phi$ be an $L$-parameter and $b\in B(G)$ basic. The regular
kernel $\cK_{\Phi,b}$, defined in \S\ref{pi:construction}, has the
following properties.
\begin{enumerate}[(i)]
\item It is a semisimple representation of finite length of
$G_b(F)\times B_\Phi$, of the form
\begin{equation}\label{pi:regular}
 \cK_{\Phi,b}\simeq
 \bigoplus_{\lambda\in\operatorname{Irr}(B_\Phi,b)}
        \pi_{\Phi,b,\lambda}\boxtimes\lambda ,
\end{equation}
with each $\pi_{\Phi,b,\lambda}$ an irreducible smooth representation of
$G_b(F)$.
\item As $(\Phi,\lambda)$ runs over pairs of an $L$-parameter and an
enhancement over $b$, up to simultaneous $\widehat G$-conjugacy, the
representations $\pi_{\Phi,b,\lambda}$ run exactly once through the
irreducible smooth representations of $G_b(F)$.
\item The Fargues--Scholze parameter of $\pi_{\Phi,b,\lambda}$ is
$\theta_\Phi$, and its central character is the character attached to
$\Phi$.
\item $\pi_{\Phi,b,\lambda}$ is tempered if and only if $\Phi$ is bounded,
and essentially square integrable if and only if $\Phi$ is discrete. For
general $\Phi$, written as $\Phi_0\chi_y$ with $\Phi_0$ bounded as in
\eqref{pi:image}, $\pi_{\Phi,b,\lambda}$ is the Langlands quotient of the
standard module induced from the parabolic subgroup positive for $y$ and the
member of $\cK^L_{\Phi_0,c}\chi_y$ with enhancement $\lambda$ (the
enhancements of $\Phi_0$ over $c$ are those of $\Phi$ over $b$, by
\S\ref{pi:ordinary-kernel-s2}).
\item The sum \eqref{pi:regular} is nonzero if and only if $G_b$ has a
parabolic subgroup of type $M$, for a minimal Levi $M$ of $\Phi$.
\item On $G$ itself ($b=1$): if $\Phi$ is bounded, exactly one
$\pi_{\Phi,1,\lambda}$ is generic for $(U,\psi_U)$, namely the one with
$\lambda=1$; for every $\Phi$, a generic $\pi_{\Phi,1,\lambda}$ has
$\lambda=1$.
\item Let $x$ be a rigid inner twist of $G$ whose band is a finite central
subgroup scheme $D$, smooth or not, and let $p_D:\widehat{G/D}\to \widehat G$ be
the dual isogeny. Then (i)--(v) hold for $G_x$, with the regular kernel
$\cK_{\Phi,x}$ of \S\ref{pi:rigid-kernels}, with $B_\Phi$ replaced by
$\pi_0(p_D^{-1}C)$, and with the Kottwitz character of $b$ replaced by
the character $\chi_x$ of $\pi_0(p_D^{-1}Z)$ attached to $x$. In (iv) on
a rigid form, the Levi member and its enhancement are taken on the
reduction of $x$ to the rational parabolic and Levi pair, with the same
band, as in \S\ref{pi:rigid-kernels-s5}. Every inner
form of $G$ is a $G_x$ for some such $x$. The normalization (vi) refers to
the trivial rigid inner twist, that is, to $G$ itself.
\end{enumerate}
\end{theorem}

Part~II proves further properties of the correspondence. It gives the
formula \eqref{pi:basic-duality-4} for the contragredient, with the
inverse Whittaker datum. For bounded parameters it proves the stability of
the sums of characters weighted by the dimensions of the enhancements, and
the signed comparison of these sums between inner forms, also after a
common real central twist (Theorem~\ref{pi:stability-result1}). For
$\GL_n$ and its inner forms see Proposition~\ref{pi:linear-result1}. For
the split symplectic and special orthogonal groups,
Theorem~\ref{pi:classical-fields-result1} compares any fixed finite list of
bounded packets of the quasi-split group, as sets, over sufficiently close
local fields, preserving the Whittaker normalization and using orbits of
the outer automorphism in the even orthogonal case; the comparison of the
enhancements is Theorem~\ref{pi:classical-fields-result2}.

\subsection{The regular kernel}\label{pi:construction}

\paragraph{The semisimple parameter of a representation.}
For every inner form $G_b$, Fargues and Scholze attach to each
irreducible smooth representation a semisimple $L$-parameter
\cite[Theorem I.9.6 and \S IX.6]{iiaFS}. Equivalently, the invariant
functions on the stack of $L$-parameters act on the representation by
the scalars of a closed orbit $\theta$, including the action of inertia.
We use that this assignment is compatible with normalized parabolic
induction and with twists. Put
\[
 K=Z_{\widehat G}(\theta),\qquad
 V=\{u\in\Lie \widehat G\mid\Ad(\theta(w))u=\abs w\,u\quad(w\in W_F)\}.
\]
Thus $V$ is the space in which the monodromy operator of an $L$-parameter
with semisimple parameter $\theta$ must lie.

\begin{lemma}\label{pi:unique-open}
If $\theta=\theta_\Phi$ for a bounded $\Phi$, then the orbit $Ke$ is
open in $V$, its stabilizer is $C$, and $\Phi$ is, up to $K$, the only
bounded $L$-parameter with semisimple parameter $\theta$.
\end{lemma}
\begin{proof}
On the inertia invariants of the adjoint representation the commuting
bounded Frobenius has eigenvalues of absolute value one. Thus $\Lie K$
and $V$ are the weight spaces of weights zero and two of $h$ on the
trivial Weil summands for $r$. Raising by $e$ maps the first onto the
second on each $\mathfrak{sl}_2$-string, so the orbit $Ke$ is open. The
centralizer of the raising operator in weight zero centralizes the whole
$\mathfrak{sl}_2$-triple; this also holds for component groups, by the
same calculation in a faithful linear realization of the pinned
semidirect product with its finite diagram group. Hence the stabilizer
is $C$.

For uniqueness, let $\Phi'$ be a second bounded $L$-parameter with
semisimple parameter $\theta$. The groups $K$ and $V$ depend only on
$\theta$, so the argument just given, applied to $\Phi'$, shows that the
$K$-orbit of its monodromy operator is also open in $V$. Since the affine
space $V$ is irreducible, the two open orbits meet; after conjugation by $K$ the two
parameters have the same monodromy operator $e$. Two triples with the
same $e$ differ by a unique element
of the unipotent radical of $Z_{\widehat G}(e)$, by the $\mathfrak{sl}_2$
decomposition. Conjugation by $\theta(w)$, combined with the inverse
scaling of the raising operator and the reciprocal scaling of the
lowering operator, fixes both triples. By uniqueness the conjugating
element lies in $K$. Dividing out the grading now recovers $r$.
\end{proof}

\paragraph{The generic member.}
For bounded $\Phi$, with $\theta=\theta_\Phi$, we start on $G$ with
\begin{equation}\label{pi:seed}
 p_\theta=\operatorname{soc}
 \bigl((\Ind_{U(F)}^{G(F)}\psi_U)[\mathfrak m_\theta]\bigr) .
\end{equation}
Here $\Ind$ is smooth induction with unrestricted support, $\mathfrak
m_\theta$ is the maximal ideal of $\theta$ in the invariant functions,
and the brackets denote the subspace annihilated by $\mathfrak m_\theta$.
Evaluation at $1$ identifies maps from an irreducible $X$ into this
induction with $\Hom_U(X,\psi_U)$. Theorem~\ref{pi:bounded-translation}
shows that $p_\theta$ is irreducible and tempered; we call it the
\emph{generic member} of $\theta$.

\paragraph{The regular kernel of a bounded parameter.}
Write $u_b$ for the inclusion of the basic stratum of $b$ in the stack
$\operatorname{Bun}_G$ of $G$-bundles on the Fargues--Fontaine curve, and
$u_0$ for the inclusion of the stratum of the trivial class $b=1$. We
use extension by zero $u_{0!}$ from that stratum and restriction
$u_b^*$ to the stratum of $b$, so that both ends of the following
construction are smooth representations. The spectral action of
Fargues and Scholze, with coefficients of characteristic zero
\cite[Chapter X, in particular Corollary X.1.3, p.~343]{iiaFS}, lets
perfect complexes on the stack of $L$-parameters act on sheaves on
$\operatorname{Bun}_G$; on the affine charts with reductive quotient
groups it extends continuously to quasi-coherent sheaves. We use it
after completing and localizing, as follows; the proofs of the assertions
below are in \S\ref{pi:monodromy-open}. Let $X$ be an affine framed
component of the stack of $L$-parameters containing $\theta$, with
universal $\ell$-adic $L$-parameter $\rho^{\rm univ}$, let $R=k[X]^{\widehat G}$ be its
invariant functions, $\mathfrak m_\theta$ the maximal ideal of $\theta$ in
$R$, and
\[
 \widehat X=X\times_{\Spec R}\Spec\widehat R_{\mathfrak m_\theta}.
\]
Let $V_{\rm ext}$ be the representation of $\widehat G$ called $V$ in
\S\ref{pi:one-leg-s1}, a tensor product of exterior powers of the adjoint
representation, let $\mathrm{ht}\ge0$ be the weight of $h$ on its top
weight line, and let $s=f^a$ and $u$ be the Frobenius and inertia elements
chosen there. If $\mathrm{ht}>0$, the two extreme eigenvalues of
$V_{\rm ext}(\rho^{\rm univ}(s))$ lift by Hensel's lemma to eigenlines $E_\pm$ on
$\widehat X$, and we put
\[
 \Delta=E_+\otimes E_-^\vee,\qquad
 w=\operatorname{pr}_+\bigl(V_{\rm ext}(\rho^{\rm univ}(u))-1\bigr)^{\mathrm{ht}}\big|_{E_-}
 \in\Gamma(\widehat X,\Delta)^{\widehat G};
\]
if $\mathrm{ht}=0$, put $\Delta=\mathcal O$ and $w=1$. This is
\eqref{pi:monodromy-open-1}: the coefficient, between the two extremal
Frobenius eigenlines, of a Hecke operator with one leg. Let $j:D(w)\hookrightarrow
\widehat X$ be the open subscheme where $w$ does not vanish. For an
arbitrary object, first take the summand cut out by the open-and-closed
component of $\theta$, and write $A$ for this summand; the following
operation is zero on all other components. On this summand put
$\widehat A=\widehat R_{\mathfrak m_\theta}\otimes_R A$ and
\[
 L A=(j_*\mathcal O_{D(w)})\star\widehat A
 =\operatorname*{colim}_{n\ge0}\,\Delta^{\otimes n}\star\widehat A ,
\]
with transition maps given by $w$. These operations are equivariant, and
on the completed chart the second step is the localization to the open
subscheme $D(w)$. For the tensor action we work on the full subcategory of
objects on which inverting any generator of $\mathfrak m_\theta$ gives
zero. It contains every object annihilated by a power of $\mathfrak
m_\theta$, in particular $u_{0!}p_\theta$: by full faithfulness of
extension by zero, the invariant functions act on $u_{0!}p_\theta$ as they
act on $p_\theta$, that is, through $\theta$, by \eqref{pi:seed}. On this
subcategory base change to $\widehat R_{\mathfrak m_\theta}$ has invertible
unit. For a representation $W$ of $C$ we write $\mathcal H_W$ for the
action on the localized objects of the constant $C$-bundle attached to $W$
in the presentation \eqref{pi:monodromy-open-4}; this action and its
compatibility with maps of representations are established at every
finite order in $\mathfrak m_\theta$, on the subcategory above, in
\S\ref{pi:monodromy-open-s3}.

The open subscheme $D(w)$ selects the open orbit $Ke$ of
Lemma~\ref{pi:unique-open} in the monodromy variable and keeps the
commuting variation of Frobenius. Indeed, up to conjugacy, the values of
the universal parameter at the geometric points of $D(w)$ over $\theta$
are exactly
\[
 \rho^{\rm univ}(i)=r(i)\exp\bigl(t_\ell(i)e\bigr)\quad(i\in I_F),\qquad
 \rho^{\rm univ}(f)=x\,\theta(f),\qquad x\in C^\circ\ \text{unipotent},
\]
by \eqref{pi:monodromy-open-2}, where $t_\ell$ is the fixed coordinate on
tame inertia. Two comparisons with localizations used later are proved in
\S\ref{pi:monodromy-open-s2}. For a discrete parameter with finite
centralizer, as in \S\ref{pi:one-leg-s3}, $L$ agrees with the localization
$\mathcal L$ to the orbit of $\Phi$. For a parameter that is discrete
modulo the center, let $\mathcal L^\omega$ be the localization at a fixed
character $\omega$ of the central lattice, on the category $\mathscr
D^\omega$ of objects with this character (\S\ref{pi:central-period-s1}).
For $\mathcal M\in\mathscr D^\omega$ whose underlying object ${\rm
For}(\mathcal M)$, obtained by forgetting the module structure, lies in
the subcategory above,
\[
 L\,{\rm For}(\mathcal M)\simeq{\rm For}(\mathcal L^\omega\mathcal M);
\]
acting instead by the orbit coefficient itself on an object that already
carries the character $\omega$ introduces the exterior terms of
\eqref{pi:central-period-2}.

Let $R_b$ be the space of regular functions on $B_\Phi$ on which the
image of $Z$ acts from the right by the character $b$. The group
$C\times B_\Phi$ acts on it by $((g_1,g_2)a)(t)=a(g_1^{-1}tg_2)$. We let the
first factor act through the spectral action and keep the action of
the second, and put
\begin{equation}\label{pi:bounded}
 \cK_{\Phi,b}=u_b^*\mathcal H_{R_b}L u_{0!}p_\theta .
\end{equation}
By Lemma~\ref{pi:weight}, $R_b\simeq\bigoplus_\lambda\lambda^\vee
\boxtimes\lambda$; so the summand of \eqref{pi:bounded} for the
enhancement $\lambda$ is obtained by acting with the dual $\lambda^\vee$.

\begin{remark}[Relation to the automorphic complex]\label{pi:attribution}
For an $L$-parameter $\varphi$, Fargues and Scholze form the
pushforward $E_\varphi$ of the structure sheaf of the point $\varphi$ of
the stack of $L$-parameters, and act with it on the Whittaker sheaf
$\mathcal W$; the result $\mathrm{Aut}_\varphi=E_\varphi\star\mathcal W$
is their automorphic complex, a Hecke eigensheaf with eigenvalue
$\varphi$ \cite[\S X.1, pp.~345--346]{iiaFS}. The point factors as
$*\to BZ_{\widehat G}(\varphi)\to\operatorname{Par}_G$, and the
pushforward of the unit along the first map is already the regular
representation of the stabilizer $Z_{\widehat G}(\varphi)$; this is the
description of Hansen \cite[\S3.1, pp.~50--51]{piHan}. For a
Frobenius-semisimple generic $\varphi$ whose stabilizer
$S_\varphi=Z_{\widehat G}(\varphi)$ has reductive identity component, the
object attached in Hansen's notation to one irreducible
$S_\varphi$-coefficient $\chi$ occurs in the regular object with
multiplicity $\dim\chi$. Hansen expects that the renormalized restriction of
this single object to the stratum of a class $b_{\varphi,\chi}\in B(G)$
determined by $(\varphi,\chi)$ is the irreducible representation attached
to $(\varphi,\chi)$ by the local Langlands correspondence for $B(G)$. The regular kernel \eqref{pi:bounded}
is a variant of this construction. It acts on the generic member
\eqref{pi:seed} at the prescribed semisimple parameter instead of on the
whole Whittaker sheaf, it acts with the functions $R_b$ of weight $b$ on
$B_\Phi$, it uses the open localization $L$, which keeps the commuting
variation of Frobenius, and it takes the restriction $u_b^*$ to the basic
stratum of $b$. Theorem~\ref{pi:ordinary} identifies the multiplicity
spaces of the resulting smooth representation; for a supercuspidal
parameter, Proposition~\ref{pi:whittaker-point} identifies its
restrictions to the basic strata, with the right action of the
centralizer, with those of the point construction.
\end{remark}

\paragraph{General parameters.}
For general $\Phi$ let $y$ be the real part of $r$, taken \emph{before}
$h$ is inserted (\S\ref{pi:ordinary-kernel-s2}). In dominant position its
centralizer is a dual Levi subgroup $\widehat L$, and
$\Phi=\Phi_0\chi_y$ with $\Phi_0$ a bounded $L$-parameter of $L$. Let
$c$ be the unique lift of $b$ to a basic class of $L$ whose Newton point
is central in $G$; if there is no such lift, put $\cK_{\Phi,b}=0$. Put
$T=\cK^L_{\Phi_0,c}\chi_y$ and
\begin{equation}\label{pi:image}
 \cK_{\Phi,b}=\im\bigl(i_{P_b}T\longrightarrow i_{\bar P_b}T\bigr).
\end{equation}
Here $P_b$ is the parabolic subgroup of $G_b$ with Levi $L_c$ that is
positive for $y$, and the map corresponds by adjunction to the identity
on the extremal summand of the opposite Jacquet module.

\begin{corollary}[Inversion]\label{pi:inverse}
For an irreducible smooth representation $X$ of $G_b(F)$, take the
maximum in \eqref{pi:positive-quotient-1} and the tempered summand
$T_X$ of \eqref{pi:positive-quotient-2}. Complete the semisimple
parameter of $T_X$ to its unique bounded $L$-parameter of the Levi
subgroup (Lemma~\ref{pi:unique-open}), and multiply by $\chi_y$; this
gives $\Phi$. Then
\[
 \pi_{\Phi,b,\lambda}=\Hom_{B_\Phi}(\lambda,\cK_{\Phi,b}),\qquad
 \lambda_X=\Hom_{G_b(F)}(X,\cK_{\Phi,b}),
\]
and $\lambda_X$ is the enhancement of $X$.
\end{corollary}

In integral form, the first operation takes the image in
$\lambda^\vee\otimes\cK_{\Phi,b}$ of
\[
 \int_{B_\Phi/\bar Z}\lambda^\vee(t)\otimes \cK_{\Phi,b}(1,t)\,dt,
 \qquad \bar Z=\im(Z\longrightarrow B_\Phi).
\]
Here $dt$ is the probability measure on the finite group
$B_\Phi/\bar Z$ (Lemma~\ref{pi:weight}). The central characters cancel,
so the integrand does not depend on the choice of lifts. In the other
direction one first finds the parameter by Jacquet restriction, as in
the corollary. Taking the multiplicity spaces for $G_b(F)$ then gives
back \eqref{pi:regular}, with the action of the whole group $B_\Phi$.

\subsection{L-parameters with a given semisimple parameter}\label{pi:orbits}

For later use we record the situation without boundedness. Let $\theta$
be any semisimple parameter and let $K$ and $V$ be as in
\S\ref{pi:construction}. One semisimple parameter can be the
semisimplification of several $L$-parameters, although at most one of
them is bounded (Lemma~\ref{pi:unique-open}).

\begin{lemma}\label{pi:orbits-lemma}
\begin{enumerate}[(i)]
\item Every $w\in V$ is nilpotent, and $K$ has finitely many orbits on
$V$.
\item Sending $\Psi$ to its monodromy operator $e_\Psi$ is a bijection
from the $L$-parameters $\Psi$ with $\theta_\Psi=\theta$, up to
$K$-conjugacy, onto the $K$-orbits in $V$.
\item For $w=e_\Psi$ the centralizer $C_\Psi$ is a Levi factor of the
stabilizer $K_w$, and the kernel of the limit retraction $K_w\to C_\Psi$
along the grading is unipotent. In particular $\pi_0(C_\Psi)=\pi_0(K_w)$
canonically, and a representation of $C_\Psi$ extends to $K_w$ through
this retraction.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $H_\theta$ be the Zariski closure of the image of $W_F$ under
$(\theta,\abs{\cdot})$ in $(\widehat G\rtimes\Gamma_0)\times\mathbb G_m$,
with $\Gamma_0$ as in \S\ref{pi:three}. It is linearly reductive: a
power of Frobenius commutes with the finite image of inertia and is
semisimple, so $H_\theta$ is an extension of a finite group by a
diagonalizable one. It acts on $\widehat{\mathfrak g}$ in two ways,
through $\Ad$ and through $t^{-1}\Ad$; the invariants are $\mathfrak
k=\Lie K$ and $V$ respectively.

(i) Conjugation by $\theta(f)$ scales $w$ by $q^{-1}$, and the central
component of $w$ is zero. Hence the closure of the conjugacy class of
$w$ contains zero, and $w$ is nilpotent. There are finitely many
nilpotent orbits of $\widehat G$, so it suffices to see that each $K$-orbit is
open in the intersection of its $\widehat G$-orbit with $V$. At a point
$w$ of this intersection, the tangent space of the intersection is
contained in the subspace of $[\widehat{\mathfrak g},w]$ fixed by
$H_\theta$ under $t^{-1}\Ad$, that is, the subspace on which $\theta$ acts
through the norm. The bracket $x\mapsto[x,w]$ is
equivariant from the first action to the second, because $w\in V$, so by
exactness of invariants for $H_\theta$ this subspace is $[\mathfrak k,w]$.
The orbit $Kw$ is smooth with tangent space $[\mathfrak k,w]$, so by this
bound it is open in the intersection, and Noetherianity gives finiteness.

(ii) Complete $w$ to an $\mathfrak{sl}_2$-triple by Jacobson--Morozov,
using the trivial triple for $w=0$. There is a completion on which
$\theta$ acts by the indicated scaling on the two off-diagonal generators
and trivially on the grading. Indeed, the space of triples with given
raising element is a torsor under the unipotent radical of its
centralizer, by the string decomposition. The linearly reductive group
$H_\theta$ acts on this torsor, by $\Ad$ on the grading element and by
$t^{\mp1}\Ad$ on the raising and lowering elements. The successive vector
quotients of the unipotent group have vanishing first rational
cohomology by averaging, so there is a fixed point. Two fixed choices
differ by an invariant unipotent element. Removing the grading factor from
$\theta$ now gives a commuting Weil part with semisimple Frobenius and
finite inertia image. Conversely, the Weil part obtained by dividing out
the grading determines the $L$-parameter together with the triple. This
proves the bijection.

(iii) The centralizer of the raising element preserves the weight
filtration in any faithful representation, and the grading on the
commuting endomorphisms is nonnegative. The limit along the grading
commutes with the grading and with the raising element, hence with the
triple, by the string decomposition. For the triple chosen in (ii) the
grading is fixed by $\theta$, so it lies in $K$; restricting to $K$ gives
the retraction $K_w\to C_\Psi$ with unipotent kernel, and hence the
identification of component groups. A representation of $C_\Psi$ extends
to $K_w$ by inflation along the retraction, with the unipotent kernel
acting trivially. In particular, contraction onto a chosen triple does not
depend on the choice, on component groups.
\end{proof}

The real part in \eqref{pi:image} is what chooses among these orbits,
starting from a smooth representation.

\subsection{Outline of the proof}\label{pi:order}

Section~\ref{pi:exponents} reduces Theorem~\ref{pi:ordinary} and
Corollary~\ref{pi:inverse}, for basic $b$, to one statement about bounded
parameters, Theorem~\ref{pi:bounded-translation}. It asserts that for a
bounded $\Phi$ the generic member $p_\theta$ is irreducible, that the
representations $F_Wp_\theta=u_b^*\mathcal H_WLu_{0!}p_\theta$,
for irreducible $B_\Phi$-modules $W$ on which $Z$ acts by $b^{-1}$, are semisimple tempered
representations in degree zero with
$\Hom(F_Wp_\theta,F_{W'}p_\theta)\simeq\Hom_{B_\Phi}(W,W')$, and that they
exhaust the tempered irreducible representations with semisimple
parameter $\theta$. The rest of the part proves this theorem.

At a discrete parameter the argument rests on two numerical estimates.
One starts from the sum of all generic basis vectors, not from a single
generic member. The trivial representation occurs in the regular
representation, and a Whittaker estimate then shows that this sum is one irreducible representation, the
generic member, which occurs exactly once in its regular translate.
Adjunction gives all the inner products between its translates. A
second estimate, on the rank of an elliptic pairing, excludes a discrete
series orthogonal to all of them.
Both estimates come from cyclic base change, but only through sums, so
that no individual transfer has to be prescribed. The short argument that
combines them is in \S\ref{pi:generation-s4}.

The ingredients are proved as follows. Section~\ref{pi:cusps} provides the
trace-formula results at finite level: a globalization with prescribed discrete members,
Euler--Poincaré functions on elliptic elements, and a common level for all
representations whose parameters have bounded ramification breaks.
Section~\ref{pi:open-action} studies the orbit of a discrete parameter,
first for semisimple groups and then, for groups with split center, at a
fixed character of the central lattice. It proves that the localization
detects every discrete series with the given semisimple parameter and that
the $F_Wp_\theta$ are concentrated in degree zero; it computes the regular
sum on the strongly regular elliptic set of the quasi-split semisimple
group; and it compares restriction to the simply connected cover.
Section~\ref{pi:spherical-bound} supplies a spherical upper bound at the top
of a tower of global fields, and Section~\ref{pi:weil} the descent through
that tower, which gives occurrence of generic discrete series;
Theorem~\ref{pi:central-descent-result1} states the precise occurrence
theorem and extends it to all groups. Section~\ref{pi:discrete-start}
treats changes of the center and the unramified case, and
Section~\ref{pi:comparison-fields} proves the two estimates.
Section~\ref{pi:bounded-induction} treats bounded parameters that are not
discrete, by induction from a minimal Levi.

Section~\ref{pi:exhaustion} assembles the proof. It is an induction on
the absolute semisimple rank of $G$, proper Levi subgroups having smaller
rank (\S\ref{pi:generation-s1}), and, at a fixed rank, on the order of the
image of inertia in the $L$-group, diagram action included
(\S\ref{pi:generation-s7}); descent along central isogenies closes the
rank step in \S\ref{pi:generation-s9}. At a fixed rank the induction on
inertia runs simultaneously over all local function fields. At trivial
inertia one treats split groups first and then descends along a splitting
unramified extension. Otherwise one passes to a totally ramified cyclic
extension $E$ of an unramified extension $K$ of $F$, over which the
image of inertia is smaller. Descent along $E/K$ gives the assertion at
the restricted parameter over $K$, whose image of inertia has the same
order as over $F$, and descent along $K/F$ then gives it over $F$. The
converse for discrete series on inner forms follows from
Corollary~\ref{pi:generation-vanishing}, which is proved after the rank
step is closed.
\space
\section{Reduction to bounded parameters}\label{pi:exponents}

This section reduces Theorem~\ref{pi:ordinary} and
Corollary~\ref{pi:inverse}, for basic $b$, to a statement about bounded
parameters, Theorem~\ref{pi:bounded-translation}.
Section~\ref{pi:positive-quotient} proves the form of the Langlands
classification that we use: the real exponent of an irreducible
representation is the maximum of the real parts of the exponents of its
opposite Jacquet modules, and the representation is the unique
irreducible quotient of the corresponding standard module.
Section~\ref{pi:ordinary-kernel} identifies the enhancements relevant to
$b$ (Lemma~\ref{pi:weight}), states
Theorem~\ref{pi:bounded-translation}, and deduces
Theorem~\ref{pi:ordinary} from it.

\subsection{The Langlands classification by opposite exponents}\label{pi:positive-quotient}

Let \(G\) be a connected reductive group over a nonarchimedean local field.
The Langlands classification writes every irreducible representation as the
unique irreducible quotient of a standard module \(i_Q(T\chi_y)\), with \(T\)
tempered and \(y\) strictly positive for \(Q\). We need a form of it in which
\(y\) and \(T\) are read off directly from the real parts of the exponents of
the opposite Jacquet modules, together with the inequality
\eqref{pi:positive-quotient-3}, which is used later for subtraction of
standard modules in cyclic base change (\S\ref{pi:cyclic-pairs}). We prove it
from the standard properties of Jacquet modules.

\subsubsection{The maximal exponent}\label{pi:positive-quotient-s1}

Fix a minimal rational parabolic subgroup and a maximal split torus in its
Levi factor, and a Weyl-invariant positive definite inner product on the real
apartment \(\mathfrak a\), the split center \emph{included}. For a standard
parabolic \(P=MU\) let \(\mathfrak a_M\) be the space of real cocharacters of
the split center of \(M\), \(\overline C_P\subset\mathfrak a_M\) the closed
dominant cone, and \(C_P\) its relative interior, where the inequalities for
all roots in \(U\) are strict. There is no condition in the direction of the
split center of \(G\). We identify real characters with vectors by the inner
product. For \(y\in\mathfrak a_M\), \(\chi_y\) is the positive real unramified
character of \(M(F)\) with \(\chi_y(u(\varpi))=q^{-(y,u)}\) for cocharacters
\(u\) of the split center; it is well defined because the rational characters
of \(M\) and the cocharacters of its split center pair nondegenerately up to
finite index. The real part \(\nu\) of a generalized central exponent is
taken in the same convention.

For a nonzero admissible representation \(X\) of finite length put
\begin{equation}\label{pi:positive-quotient-1}
m(X)=\max_{P,\ \nu\in{\rm Exp}(r_{\bar P}X)}
\ \max_{\substack{v\in\overline C_P\\\|v\|\le1}}(\nu,v),
\end{equation}
where \(P\) runs over the standard parabolic subgroups, \(P=G\) included,
\(r_{\bar P}\) is the normalized Jacquet module for the opposite parabolic,
and \(\nu\) runs over the real parts of its central exponents. This is a
maximum over a finite nonempty set of maximizations on compact sets, and
\(m(X)\ge0\) because the term \(P=G\), \(v=0\) contributes zero.

\begin{proposition}\label{pi:positive-quotient-prop}
Let \(X\) be irreducible. If \(m(X)>0\), let \(v\) be a unit vector at which
the maximum is attained and \(y=m(X)v\); if \(m(X)=0\), let \(y=0\). Let
\(Q=LN\) be the standard parabolic subgroup with \(y\in C_Q\), so that
\(L=Z_G(y)\), and put
\begin{equation}\label{pi:positive-quotient-2}
T=J_y X=(r_{\bar Q}X)_{[y]}\otimes\chi_y^{-1},
\end{equation}
where \([y]\) denotes the summand on which the split center of \(L\) acts with
generalized exponent of real part \(y\). Then:
\begin{enumerate}[(i)]
\item \(y\) does not depend on the choice of \(v\);
\item \(T\) is irreducible and tempered;
\item \(X\) is the unique irreducible quotient of \(i_Q(T\chi_y)\) and the
unique irreducible submodule of \(i_{\bar Q}(T\chi_y)\), each with
multiplicity one;
\item no other constituent of \(i_Q(T\chi_y)\) or \(i_{\bar Q}(T\chi_y)\)
has the value \(m=\|y\|\).
\end{enumerate}
\end{proposition}

We use exactness, finite length and transitivity of Jacquet modules, the
geometric lemma, and Casselman's criteria for square integrability and
temperedness in terms of exponents \cite[Propositions III.1.1 and III.2.2,
pp.~263--265]{Wal}; transitivity is always applied to opposite radicals. Projection to the summand with a given real exponent
is exact on representations of finite length, because each irreducible
representation has a central character.

\begin{proof}[Proof that the constituents of \(T\) are tempered]
Let \(m=m(X)>0\), attained at \(P\) and \(\nu\), and let \(Q\supset P\) be
as in the proposition. By transitivity the restriction of \(\nu\) to
\(\mathfrak a_L\) is an exponent of \(r_{\bar Q}X\). It equals \(y\): the
vector \(v\) is interior to the cone of \(Q\), so the first variation of the
linear function \((\nu,\cdot)\) on the unit sphere vanishes at \(v\), and
the value is \(m\). (This includes the case of a one-dimensional face.)
Hence \(T\ne0\).

Let \(\nu'\) be an opposite exponent of \((r_{\bar Q}X)_{[y]}\) for a
standard parabolic subgroup of \(L\). By transitivity it is an exponent of
\(X\) for the corresponding refinement of \(Q\), and \((\nu',y)=\|y\|^2\).
For \(u\) in the closed dominant cone of that parabolic of \(L\), the vector
\(y+\epsilon u\) lies in the cone of the refinement for small
\(\epsilon>0\), so by the definition of \(m\)
\[
(\nu',y+\epsilon u)\le m\|y+\epsilon u\|.
\]
Differentiating at \(\epsilon=0\) gives \((\nu'-y,u)\le0\). These are all the
inequalities of the temperedness criterion for the opposite exponents of
\(T\), so every constituent of \(T\) is tempered. If \(m=0\), testing both
signs in the split center shows that the central exponent is zero, the same
inequalities hold directly by \eqref{pi:positive-quotient-1}, and \(Q=G\).
\end{proof}

\subsubsection{The map between the two standard modules}\label{pi:positive-quotient-s2}

Let \(T\) be a representation of \(L(F)\) of finite length with tempered
constituents, and put \(I_!T=i_Q(T\chi_y)\) and \(I_*T=i_{\bar Q}(T\chi_y)\).
For either induction, a standard parabolic \(P\) and a real exponent
\(\nu\) of \(r_{\bar P}\) contributed by the double coset \(w\) of the
geometric lemma, we have
\begin{equation}\label{pi:positive-quotient-3}
(\nu,u)\le(wy,u)\quad (u\in\overline C_P).
\end{equation}
Indeed, for \(u\) in the interior, the relevant Jacquet module inside \(L\)
is the one for the parabolic subgroup cut out by \(-w^{-1}u\), and its
untwisted exponent evaluated on \(w^{-1}u\) is nonpositive because \(T\) is
tempered. Induction inside the Levi subgroup of \(P\) does not change the
value on \(u\); this gives \eqref{pi:positive-quotient-3} in the interior,
and the boundary follows by continuity. The argument is the same for both
inductions. For \(P=Q\) and \(\nu=y\), Cauchy--Schwarz forces \(wy=y\) when
\(y\ne0\), so only the identity double coset contributes, and it contributes
\(T\chi_y\) once. When \(y\) is central, zero included, both inductions are
the twist by \(\chi_y\).

Frobenius reciprocity and second adjointness give
\begin{equation}\label{pi:positive-quotient-4}
\operatorname{Hom}(I_!T,X)=\operatorname{Hom}(T,J_yX),\qquad
\operatorname{Hom}(X,I_*T)=\operatorname{Hom}(J_yX,T);
\end{equation}
for second adjointness we use \cite[Corollary 1.3]{DHKM}, with the
normalization that cancels its modulus character, and the summands of
other real exponents contribute no homomorphisms. By the statement about
the identity double coset, the natural maps \(T\to J_y I_!T\) and
\(J_y I_*T\to T\) are isomorphisms: they are nonzero on irreducible \(T\) by
\eqref{pi:positive-quotient-4}, and exactness and a length count finish the
argument.

Define \(a_T:I_!T\to I_*T\) as the map corresponding to the identity of
\(T\) under these isomorphisms and \eqref{pi:positive-quotient-4}, and let
\(M_yT\) be its image. Then \(J_yM_yT=T\), and by the two adjunctions
\(M_yT\) has no nonzero quotient and no nonzero submodule killed by \(J_y\).
Hence \(T\mapsto M_yT\) is fully faithful on homomorphisms (maps are detected
by \(J_y\), and every map of the \(T\)'s induces one of the images), and it
takes irreducible \(T\) to irreducible representations. Every irreducible
quotient of \(I_!T\), for irreducible \(T\), has nonzero \(J_y\) and so uses
up the single copy of \(T\chi_y\) in the Jacquet module. Thus \(I_!T\) has
exactly one irreducible quotient, with multiplicity one, and dually \(I_*T\)
has exactly one irreducible submodule; both are \(M_yT\).

\begin{proof}[End of the proof of Proposition~\ref{pi:positive-quotient-prop}]
Let \(X\) be irreducible and \(y\), \(Q\) as in the proposition. An
irreducible submodule \(T_0\subset J_yX\) gives a surjection
\(I_!T_0\to X\) by \eqref{pi:positive-quotient-4}. By the multiplicity-one
statement just proved, \(J_yX=T_0\) and \(X=M_yT_0\); this proves (ii) and
(iii). When \(m(X)=0\), \(y=0\) by definition and there is no direction to
determine. Suppose \(m(X)>0\). If \(v'\) is another maximizing unit vector
for \(X\), then it is also
maximizing for \(I_!T_0\), so by \eqref{pi:positive-quotient-3} equality
forces \(v'=wy/\|y\|\) for some \(w\); as both lie in the closed dominant
chamber, \(v'=y/\|y\|\). This is (i). Conversely \(m(M_yT)=\|y\|\), by
\eqref{pi:positive-quotient-3} and the nonzero summand at \(y\). If another
constituent of either induction had the value \(\|y\|>0\), equality in
\eqref{pi:positive-quotient-3} would force the same direction, hence by the
first part a nonzero \(J_y\), but the single copy of \(T\chi_y\) is already
used by \(M_yT\); if \(y\) is central, both inductions are twists. This is
(iv).
\end{proof}

Statement (iv) is the triangular rule used for subtracting standard modules.
The maximum \eqref{pi:positive-quotient-1} involves only the finitely many
opposite exponents of \(X\). If a group of automorphisms of \(F\) acts
preserving the chosen based data, take the inner product invariant under it;
then the uniqueness in (i) and the adjunctions transport \(y\), \(Q\), \(T\)
and the map \(a_T\) along the action.

\subsubsection{Tempered representations in two positions}\label{pi:positive-quotient-s3}

Let \(T\) and \(T'\) be irreducible tempered representations for standard
positions \(y\) and \(y'\), possibly different, and write the corresponding
inductions with subscripts. Then
\begin{equation}\label{pi:positive-quotient-5}
\operatorname{Hom}_G(I_{!,y}T,I_{*,y'}T')
=
\begin{cases}
\operatorname{Hom}_L(T,T'), & y=y',\\
0,&y\ne y'.
\end{cases}
\end{equation}
Indeed, by \eqref{pi:positive-quotient-4} a nonzero map forces \(J_y\) of
the target and \(J_{y'}\) of the source to be nonzero. The two bounds
\eqref{pi:positive-quotient-3} then force \(\|y\|=\|y'\|\) and, by
dominance, the same direction; the case \(y=0\) is automatic. Now
\eqref{pi:positive-quotient-4} gives the displayed formula. Consequently,
the image of the evaluation map from \(I_{!,y}T\) into \(I_{*,y}T\otimes
\operatorname{Hom}(I_{!,y}T,I_{*,y}T)^\vee\) is the same irreducible
representation \(M_yT\), with no choice of intertwining scalar.
\space
\subsection{Relevance and the reduction to bounded parameters}\label{pi:ordinary-kernel}

This subsection reduces Theorem~\ref{pi:ordinary}, for basic $b$, to
Theorem~\ref{pi:bounded-translation} below, a statement about bounded
parameters. We first identify the enhancements over $b$ and the relevance
condition in terms of the centralizer (Lemma~\ref{pi:weight}); the same
calculation applies verbatim to parameters with two commuting
$\SL_2$-triples, which occur in later parts.

\begin{lemma}[Central weight and relevance]\label{pi:weight}
Let $T$ be a maximal torus of $C^\circ$, put $\widehat M=Z_{\widehat G}(T)$,
$T_d=(T\cap \widehat G_{\rm der})^\circ$ and $Z_M=Z(\widehat M)^\Gamma$, and
conjugate a generic cocharacter of $T$ into the dominant chamber, taking
$\widehat M$ in this position. Then $M$ is a
minimal Levi of $\Phi$, and $Z_M=ZT_d$. The following conditions are
equivalent:
\begin{enumerate}[(i)]
\item $G_b$ has a parabolic subgroup of type $M$;
\item the Kottwitz character $b$ of $Z$ extends to a character of $Z_M$
trivial on $T_d$;
\item $b$ is trivial on $Z\cap C_d$.
\end{enumerate}
The extension in (ii), when it exists, is the unique basic reduction of $b$
to $M$ whose Newton point is central in $G$. In this case, writing $\bar Z$
for the image of $Z$ in $B=B_\Phi$,
\begin{equation}\label{pi:relevance}
 R_b=\bigoplus_{\lambda\in\operatorname{Irr}(B,b)}
                  \lambda^\vee\boxtimes\lambda,\qquad
 \dim R_b=[B:\bar Z].
\end{equation}
Otherwise $R_b=0$.
\end{lemma}
\begin{proof}
\emph{Minimality.} Choose a generic cocharacter of $T$ and conjugate it to
be dominant. The Weil part $r$ fixes it, because $T\subset C$; hence the
pinned action fixes its dominant representative, and $r$ takes values in
the $L$-group of the standard Levi subgroup $\widehat M$ it defines. The
triple $\gamma$ also centralizes $T$. It follows that $T=Z_M^\circ$.
Conversely, the connected fixed center of any Levi subgroup through whose
$L$-group $\Phi$ factors is a torus in $C^\circ$, so it extends to a
maximal torus of $C^\circ$. Taking centralizers proves that $M$ is minimal
and unique up to conjugacy.

\emph{Centers.} For a standard Levi subgroup $L$ write
$Z_L=Z(\widehat L)^\Gamma$ and $D_L=(Z_L\cap \widehat G_{\rm der})^\circ$. Then
$Z_L=ZD_L$. Indeed, the quotient of the center of $\widehat L$ by the
center of $\widehat G$ is a torus whose character group has as basis the
simple roots omitted by $L$, permuted by the diagram action; so its fixed
part is connected, and it is reached from the fixed connected center by
averaging over the finite image of $\Gamma$. Splitting the Lie algebra into
its central and derived parts gives $Z_L^\circ=Z^\circ D_L$. In particular
$D_M=T_d$. In the same way $C^\circ=Z^\circ C_d$, and $T_d$ is a maximal
torus of $C_d$, so that $Z\cap C_d=Z\cap T_d$. This proves $Z_M=ZT_d$ and
the equivalence of (ii) and (iii).

\emph{Relevance.} Let $L$ be a standard Levi subgroup. A rational
parabolic subgroup of $G_b$ of type $L$, with a Levi factor, is conjugate
over $\breve F$ to the standard pair by some $g\in G(\breve F)$, because
parabolic subgroups of a given type are rationally conjugate and their
unipotent radicals are split. Descent along $\operatorname{Int}(\dot
b)\sigma$ shows that $g^{-1}\dot b\,\sigma(g)$ lies in $L(\breve F)$, the
normalizer of the pair, and its Newton point is central in $G$. Conversely,
such a representative descends the standard pair to $G_b$, and two choices
differ by a rational automorphism. Under the Kottwitz isomorphism for basic
elements, the map to the class $b$ of $G$ is restriction of characters to
$Z$, and the condition on the Newton point is triviality on $D_L$. Indeed,
the Newton point pairs with rational characters through the rationalized
Kottwitz map, and its component outside the center of $G$ is detected by the
connected derived directions $D_L$ in $Z_L$; see \cite[Proposition 13.1(1)
and \S15]{piKot2}, and \cite[\S\S III.2--III.4]{iiaFS} over local function
fields. Since
$Z_L=ZD_L$, an extension of $b$ to $Z_L$ trivial on $D_L$ exists, and is
then unique, exactly when $b$ is trivial on $Z\cap D_L$. Taking $L=M$
proves the equivalence of (i) and (ii), and the uniqueness of the
extension.

\emph{The space $R_b$.} The group $B/\bar Z$ is finite, since
$C^\circ=Z^\circ C_d$. Suppose that $b$ is trivial on $Z\cap C_d$, so that
it is a character of $\bar Z$, and choose lifts $\dot x\in B$ of the
elements $x\in B/\bar Z$, with $\dot 1=1$. The irreducible representations
of $B$ on which $\bar Z$ acts by $b$ are the simple modules of the twisted
group algebra with basis $(u_x)_{x\in B/\bar Z}$ and product
\[
 u_xu_y=b\bigl(\dot x\,\dot y\,\dot{(xy)}^{-1}\bigr)\,u_{xy}.
\]
Indeed, on such a representation $u_x$ acts by $\dot x$; conversely, a
module of the algebra becomes a representation of $B$ on which $z\dot x$,
for $z\in\bar Z$, acts by $b(z)u_x$. The algebra is semisimple: average a
projection onto a submodule by conjugation with the $u_x$, whose scalar
factors cancel. Evaluation on the lifts identifies $R_b$ with the linear
dual of this algebra. The blocks of the dual of a semisimple algebra are
the spaces of matrix coefficients $a(t)=\xi(\lambda(t)v)$, with the two
translations acting on $\xi\in\lambda^\vee$ through $\lambda^\vee$ and on
$v\in\lambda$ through $\lambda$. This gives \eqref{pi:relevance}, including
the dimension, which is the dimension $[B:\bar Z]$ of the algebra. If $b$ is
nontrivial on $Z\cap C_d$, the equivariance condition forces every function
in $R_b$ to vanish.
\end{proof}

We form the regular kernel one basic class $b$ at a time. By
\eqref{pi:relevance} the nonzero regular coefficients are indexed by
$X^*(Z/(Z\cap C_d))$, and each has dimension $[B_\Phi:\bar Z]$. The
intersection $Z\cap C_d$ is finite, since it lies in the intersection of the
center and the derived group of $\widehat G$. Thus only finitely many basic
classes contribute exactly when $Z^\circ=1$, and by \eqref{pi:regular} the
same criterion gives finite length for the sum of the kernels over the basic
classes.

\begin{theorem}[Bounded translation]\label{pi:bounded-translation}
Let $b\in B(G)$ be basic.
\begin{enumerate}[(i)]
\item The semisimple parameter of every tempered irreducible
representation of $G_b(F)$ is the semisimple parameter of a bounded
$L$-parameter.
\end{enumerate}
Let $\Phi$ be a bounded $L$-parameter and $\theta=\theta_\Phi$.
\begin{enumerate}[(i)]\setcounter{enumi}{1}
\item The socle $p_\theta$ of \eqref{pi:seed} is irreducible and tempered.
\item For irreducible representations $W$ of $B_\Phi$ of $Z$-weight $-b$,
that is, on which $Z$ acts by $b^{-1}$, put
\[
 F_Wp_\theta=u_b^*\mathcal H_W L u_{0!}p_\theta .
\]
These are semisimple tempered representations of $G_b(F)$, concentrated
in degree zero, with semisimple parameter $\theta$, and
\[
 \Hom_{G_b(F)}(F_Wp_\theta,F_{W'}p_\theta)
       \simeq \Hom_{B_\Phi}(W,W').
\]
For $b=1$ the unit of the localization induces an isomorphism
$p_\theta\xrightarrow{\sim}F_{\mathbf 1}p_\theta$.
\item The $F_Wp_\theta$ exhaust the tempered irreducible representations of
$G_b(F)$ with semisimple parameter $\theta$. These are essentially square
integrable exactly when $C/Z$ is finite.
\end{enumerate}
\end{theorem}

The proof is completed in \S\ref{pi:bounded-finish}. By (iii), each
$F_Wp_\theta$ with $W$ irreducible is irreducible, in particular nonzero,
and for $b=1$ and $W$ trivial it is the generic member $p_\theta$. By
\eqref{pi:relevance}, the definition \eqref{pi:bounded} then gives
\eqref{pi:regular} for bounded $\Phi$.

\subsubsection{The real part of a parameter}\label{pi:ordinary-kernel-s2}

Let $\Phi=(r,\gamma)$ be an $L$-parameter. Choose a power $f^a$ of
Frobenius that acts trivially on the diagram and centralizes the finite
image of inertia under $r$. In the diagonalizable closure of the group
generated by $r(f^a)$, let $y$ be the real cocharacter whose pairing with a
character $\eta$ is $-\log_q|\eta(r(f^a))|/a$. Passing to a further power
does not change $y$, and two lifts of Frobenius have the same image under
$r$ after such a power, so $y$ depends only on $\Phi$. The Weil part, the
triple and $C$ fix $y$. As in the proof of Lemma~\ref{pi:weight}, the
centralizer of the dominant conjugate of $y$ is the dual $\widehat L$ of a
standard Levi subgroup $L$ over $F$, and
\begin{equation}\label{pi:ordinary-kernel-3}
 \Phi=\Phi_0\chi_y,\qquad \chi_y(w)=q^{-\deg(w)y},\qquad
 Z_{\widehat L}(\Phi_0)=C ,
\end{equation}
with $\Phi_0$ a bounded $L$-parameter of $L$: its Frobenius power has
eigenvalues of absolute value one. The twist $\chi_y$ is central in
$\widehat L$, and the stabilizer of the dominant vector $y$ is exactly
$\widehat L$; this proves the assertion on centralizers, and the uniqueness
of $(L,\Phi_0)$ up to conjugacy in $L$.

Put $B_L=C/(C\cap\widehat L_{\rm der})^\circ$, the group $B_{\Phi_0}$ for
$L$. The kernel of $B_L\to B_\Phi$ is the image of $D_L$: the invariant
splitting of $\Lie\widehat L$ into center and derived algebra gives
\[
 C_d=D_L(C\cap\widehat L_{\rm der})^\circ
\]
by connectedness. If $b$ is nontrivial on $Z\cap D_L$, then $b$ has no
lift to a basic class of $L$ whose Newton point is central in $G$, and
$\Phi$ has no enhancement over $b$, because $D_L\subset C_d$; the regular
kernel is then zero by definition. Otherwise the proof of
Lemma~\ref{pi:weight}, applied to $L$, gives a unique such lift $c$. A
representation of $B_L$ on which $Z_L$ acts by $c$ is trivial on the
kernel of $B_L\to B_\Phi$, because $c$ is trivial on $D_L$. Conversely, the
inflation of a representation of $B_\Phi$ on which $Z$ acts by $b$ has
weight $c$, because $Z_L=ZD_L$. Thus inflation identifies the enhancements
of $\Phi_0$ over $c$ with those of $\Phi$ over $b$, including when both
sets are empty. In particular relevance for $L_c$ is the same as relevance
for $G_b$.

The real character of $L_c(F)$ corresponding to $y$ under reciprocity for
tori is also denoted $\chi_y$. The real split center of $L_c$ is identified
with that of $L$, and the weights of the unipotent radical on it do not
change under the inner twist. So the strict inequalities defining the
standard position, and hence the parabolic subgroup $P_b$ of $G_b$ positive
for $y$, agree on the two forms. Conversely, the type of a rational
parabolic subgroup and a strictly positive character of its Levi factor
determine the same dominant vector, because the vector is orthogonal to the
coroots of the Levi factor and every omitted positive root restricts to a
weight of the unipotent radical. This checks the convention for the cones
also on their walls.

\subsubsection{Proof of Theorem~\ref{pi:ordinary} for basic forms}\label{pi:ordinary-kernel-s3}

\begin{proof}[Proof of Theorem~\ref{pi:ordinary} and Corollary~\ref{pi:inverse} for basic $b$]
If $b$ has no lift $c$ as in \S\ref{pi:ordinary-kernel-s2}, both sides of
\eqref{pi:regular} vanish, by \S\ref{pi:ordinary-kernel-s2}. We now work
with the unique lift $c$. Apply Theorem~\ref{pi:bounded-translation} to $L_c$ and
$T=\cK^L_{\Phi_0,c}$, also when $L=G$. The action of $B_L$ on $T$ factors
through $B_L\twoheadrightarrow B_\Phi$, because $c$ is trivial on $D_L$; we
keep this action. The construction \eqref{pi:image} reads
\begin{equation}\label{pi:ordinary-kernel-4}
 I_!T=i_{P_b}(T\chi_y),\qquad I_*T=i_{\bar P_b}(T\chi_y),
 \qquad \cK_{\Phi,b}=\im(I_!T\xrightarrow{a_T} I_*T),
\end{equation}
with $a_T$ as in \S\ref{pi:positive-quotient-s2}. By the adjunctions
\eqref{pi:positive-quotient-4} the map $a_T$ is functorial in $T$, so the
action of the enhancements passes to the image. On the summand of an
enhancement the image is the irreducible quotient of the standard module,
whose opposite Jacquet summand at $y$ is the inducing representation after
untwisting (Proposition~\ref{pi:positive-quotient-prop}). This gives (i),
and the description of $\pi_{\Phi,b,\lambda}$ as a Langlands quotient in
(iv). The Fargues--Scholze parameter is $\theta_\Phi$ by its compatibility
with parabolic induction and twists. By \cite[Theorem I.9.6(iii)]{iiaFS}
the central character is then the character attached to $\theta_\Phi$,
which is the character attached to $\Phi$, because $\gamma$ has trivial
image in the abelian quotient of $\widehat G$. This gives (iii).

The image in \eqref{pi:ordinary-kernel-4} can equivalently be described
without choosing $a_T$. Put
\[
 H=\Hom_{G_b(F)\times B_\Phi}(I_!T,I_*T).
\]
The kernel of the evaluation map $I_!T\to I_*T\otimes H^\vee$ is the
intersection of the kernels of the maps in $H$. By
\eqref{pi:positive-quotient-4} each map in $H$ corresponds to an
equivariant endomorphism of $T$, so it factors through $a_T$ by
functoriality; since $a_T$ itself lies in $H$, the intersection is exactly
$\ker a_T$. Hence both descriptions give the same quotient of $I_!T$, with
its two actions.

Conversely, for an irreducible $X$ of $G_b(F)$,
Proposition~\ref{pi:positive-quotient-prop} recovers $y$ and a tempered
$T_X$ on the unique reduction $L_c$. Its semisimple parameter admits a
bounded completion, by Theorem~\ref{pi:bounded-translation}(i), which is
unique by Lemma~\ref{pi:unique-open}, and
\eqref{pi:ordinary-kernel-3} then recovers the $L$-parameter $\Phi$, even
when several $L$-parameters share the semisimple parameter $\theta_\Phi$.
Schur's lemma applied to \eqref{pi:regular} gives both formulas of
Corollary~\ref{pi:inverse}; in particular
\[
 \Hom_{G_b(F)}(X,\cK_{\Phi,b})
       \simeq\Hom_{L_c(F)}(T_X,\cK^L_{\Phi_0,c}) .
\]
This proves that every irreducible representation occurs exactly once,
which is (ii). By (i) the sum \eqref{pi:regular} is nonzero exactly when
$\operatorname{Irr}(B_\Phi,b)$ is nonempty, that is, when $b$ is trivial on
$Z\cap C_d$; by Lemma~\ref{pi:weight} this is the relevance condition (v).

For (iv): $\pi_{\Phi,b,\lambda}$ is tempered exactly when $y=0$, that is,
when $\Phi$ is bounded. If $\Phi$ is discrete, then $y$ is central, since
it lies in the real cocharacters of $C$; if $\pi_{\Phi,b,\lambda}$ is
essentially square integrable, the real twist is again central. In both
cases the criterion reduces to the bounded case,
Theorem~\ref{pi:bounded-translation}(iv).

For (vi), let $X$ be a generic irreducible quotient of a standard module,
with tempered inducing representation $T$ on the standard Levi subgroup $L$
of $Q$. By Proposition~\ref{pi:positive-quotient-prop}(iii) also
$X\hookrightarrow i_{\bar Q}(T\chi_y)$. The functor of Whittaker
coinvariants is exact. For this opposite induction the open cell $\bar QU$
has representative $1$, with stabilizer $U\cap L$, so heredity gives the
Whittaker coinvariants of $T$ for $\psi_U|_{U\cap L}$; the modulus character
and the real twist are trivial on this stabilizer. To use the convention of
the open-cell formula for standard parabolic subgroups, conjugate $\bar Q$
and its inducing representation by a representative $\dot w_0$ of the
longest element of the Weyl group. The stabilizer becomes $\dot w_0(U\cap
L)\dot w_0^{-1}$, with the character $n\mapsto\psi_U(\dot w_0^{-1}n\dot
w_0)$, and transporting back gives the asserted restriction \cite[Lemma 2.2,
Theorems 4.1 and 4.5, Remark 4.6]{MT}; equivalently, one can use the based
transport of \S\ref{pi:chambers-s1}. Hence $T$ is generic for the restricted
datum. It is tempered, with the semisimple parameter $\theta_0$ of $\Phi_0$.
By evaluation at $1$, such a representation embeds into the
Whittaker induction of $L$ annihilated by $\mathfrak m_{\theta_0}$, hence
into its socle, the generic member $p_{\theta_0}$ of $L$, which is
irreducible by Theorem~\ref{pi:bounded-translation}(ii); so it equals
$p_{\theta_0}$. By the last assertion of
Theorem~\ref{pi:bounded-translation}(iii), $p_{\theta_0}$ is the member
with trivial enhancement. Conversely, for bounded $\Phi$ the member
$\pi_{\Phi,1,1}=F_{\mathbf 1}p_\theta\simeq p_\theta$ is generic: $p_\theta$ is
a nonzero subrepresentation of $\Ind_{U(F)}^{G(F)}\psi_U$, so
Frobenius reciprocity gives it a nonzero Whittaker functional. This proves (vi). The case of rigid inner
twists, (vii), is Theorem~\ref{pi:rigid}.
\end{proof}
\space

\section{Test functions and the trace formula}\label{pi:cusps}

Besides the spectral action, the proof of
Theorem~\ref{pi:bounded-translation} needs information about smooth
representations at finite level, which comes from the trace formula. This
section provides it. Section~\ref{pi:discrete-globalization} realizes
finitely many prescribed discrete series of a local group as local
components of cuspidal automorphic representations, by shrinking the level
at one auxiliary place. Section~\ref{pi:elliptic-tests} constructs
Euler--Poincaré functions and computes their orbital integrals; it follows
that a nonzero positive combination of discrete series has a nonzero stable
elliptic character average. Section~\ref{pi:elliptic-decay} proves that the
elliptic characters of discrete series are orthonormal, and that, for an
absolutely simple simply connected group, a supercuspidal character at a
fixed regular elliptic element is small compared with the formal degree
when the level grows. Section~\ref{pi:finite-fibres} shows
that the irreducible representations whose semisimple parameters have
bounded positive ramification breaks all have fixed vectors at one common
level; this is also used later at the ramified places of a global
parameter, which is why the dependence on the breaks is kept explicit.

\subsection{Globalization of discrete series}\label{pi:discrete-globalization}

\begin{theorem}\label{pi:discrete-globalization-result1}
Let \(K\) be a global function field with field of constants \(\mathbb F_q\),
and \(G/K\) a connected semisimple group. Let \(S\) be a finite set of
places, and for every \(v\in S\) let \(\delta_v\) be an irreducible unitary
discrete series of \(G(K_v)\). Fix also a supercuspidal representation
\(\tau\) of \(G(K_w)\) at a further place \(w\). Then there is a cuspidal
automorphic representation of \(G\) whose local components are
\emph{exactly} \(\delta_v\) at \(v\in S\) and \(\tau\) at \(w\). It can be
taken with a fixed compact open level away from \(S\), \(w\) and one further
good place \(z\), and with any sufficiently deep principal congruence level
at \(z\). More precisely, the automorphic multiplicity of such
representations, weighted by the dimensions of their invariants at these
levels and normalized by \(\vol(K_z(n))\), has the strictly positive limit
\eqref{pi:discrete-globalization-9}.
\end{theorem}

Here \(\tau\) is prescribed. Where the applications need
one auxiliary representation with elliptic semisimple parameter,
Proposition~\ref{pi:discrete-globalization-result2}(i) constructs such a
representation at every sufficiently large split place.

The proof is the limit multiplicity argument at one place. The supercuspidal
matrix coefficient at \(w\) makes the trace formula cuspidal, so that only
the identity term survives as the level at \(z\) shrinks
(\S\ref{pi:discrete-globalization-s1}); Euler--Poincaré functions at the
places of \(S\) then isolate the prescribed discrete series, once the
non-tempered contributions are shown to die out
(\S\ref{pi:discrete-globalization-s2}). We give the geometric estimates in
detail, because both the escape of mass into the cusps and the normalization
at \(z\) matter for the limit.

\subsubsection{A limit of traces}\label{pi:discrete-globalization-s1}

Take product Haar measures. Write \(H=G(\mathbb A_K)\), \(Y=G(K)\backslash H\),
\(V_Y=\operatorname{vol}(Y)\), and let \(K_z(n)\) be the principal congruence
subgroup of level \(n\) in a good integral model at \(z\). Let \(f^z\) be a
fixed compactly supported locally constant function on the adelic points away
from \(z\), whose factor at \(w\) is an inverse matrix coefficient
\(g\mapsto\langle\tau(g^{-1})v,v'\rangle\) of \(\tau\); all
that is used of this factor is that its integrals along every translate of
every proper unipotent radical vanish. With the unnormalized characteristic
function of \(K_z(n)\) at \(z\) we claim
\begin{equation}\label{pi:discrete-globalization-1}
\operatorname{Tr} R(f^z\otimes 1_{K_z(n)})
= V_Y f^z(1)+O_{f^z}\big((1+n)^r q^{-\epsilon n}\big),
\qquad r=\operatorname{rank}_K G,\quad \epsilon>0,
\end{equation}
where \(R\) is the right regular representation on \(L^2(Y)\). The operator
has cuspidal image, so the trace is a trace on cusp forms. No condition is
imposed on the ramification of \(G\) at other places.

\paragraph{Reduction theory and measure.}
Fix a minimal rational parabolic subgroup \(P=MU\), a maximal \(K\)-split torus
\(S_0\) in the center of \(M\), the simple relative roots \(\Delta\), and a
maximal compact subgroup \(K_0\) of product form with the Iwasawa
decomposition \(H=P(\mathbb A_K)K_0\). We use the adelic fundamental set and
compactness theorems in the form of
\cite[Theorems 5 and 8]{piCon2}; for function fields see also \cite[\S2,
Theorem A and Corollary A']{piBeh}. The consequence we need is this. In the
convention of left quotients, \(H\) is covered modulo \(G(K)\) by the products
\(pk\) with \(p\in P(\mathbb A_K)\) and \(k\in K_0\) for which the logarithms
of the norms of all simple roots at \(p\) are bounded \emph{below} by a fixed
constant. (Norms on \(P\) are read through rational multiples of the relative
characters of \(M\). To pass from the statement for right quotients, invert,
and absorb a fixed compact error on the right by the Iwasawa decomposition;
this changes the norms by bounded amounts.) The derived group of \(M\) is
anisotropic, so \(M(K)\backslash M(\mathbb A_K)^1\) is compact, where the
superscript \(1\) denotes the common kernel of the norms of the rational
characters; the same holds for \(P\), because \(U(K)\backslash U(\mathbb
A_K)\) is compact, by successive additive quotients.

Choose a second good place \(t\ne z\) that splits in a finite splitting
extension and at which \(S_0\) lies in a split torus of an integral split
model; such places exist by Chebotarev's theorem applied to the data spread
out over the splitting field. Put \(Q=q_t\) and \(a_\lambda=\lambda(\varpi_t^{-1})\),
supported at \(t\), for dominant \(\lambda\in X_*(S_0)\). The set just
described is covered by the sectors
\begin{equation}\label{pi:discrete-globalization-2}
g=b a_\lambda k,\qquad
b\in C_P\subset P(\mathbb A_K)\ \text{compact},\
k\in K_0 .
\end{equation}
Indeed, the image of the norm map is a lattice in the real split apartment,
and the values of the \(a_\lambda\) span a sublattice of finite index. Write
a point of the chamber in a basis of \emph{integral multiples} of the
fundamental coweights and round the nonnegative coordinates down; the
bounded errors, and the bounded negative coordinates, take finitely many norm
values, and on each fiber of the norm map the quotient by \(P(K)\) is
compact. Moreover \(a_\lambda^{-1}C_P a_\lambda\) stays bounded, because
\(M\) centralizes \(S_0\) and conjugation by \(a_\lambda^{-1}\) contracts or
preserves \(U\). So each representative can also be written \(a_\lambda k'\)
with \(k'\) in a \emph{fixed} compact subset of \(H\).

Write
\[
D_\lambda=\delta_P(a_\lambda)
= Q^{\sum_{\beta>0} m_\beta\langle\beta,\lambda\rangle}
\]
with the relative root multiplicities \(m_\beta\). The integral over \(Y\) of a
nonnegative function is bounded by the sum of its suprema on the sectors
\eqref{pi:discrete-globalization-2} weighted by \(O(D_\lambda^{-1})\). To see
this, integrate first over \(P(K)\backslash H\) against the indicator of the
chamber in Iwasawa coordinates; by the covering and by unfolding the counting
measure on \(P(K)\backslash G(K)\), this dominates the integral over \(Y\).
The indicator is right \(K_0\)-invariant because \(P\cap K_0\) has trivial
norms, and the Iwasawa measure is, up to a constant, left Haar measure on
\(P\) times the measure of \(K_0\). Right translation of the compact fibers
by \(a_\lambda\) multiplies this left measure by \(D_\lambda^{-1}\), as one
sees from the form \(\delta_P(m)^{-1}du\,dm\) in coordinates \(um\). This
proves the bound, however much the sectors overlap. For \(r=0\) the quotient
is compact and one sector suffices.

\paragraph{Support of cusp forms.}
Every cusp form of fixed level away from \(z\) and principal level \(n\) at
\(z\) vanishes on the sector \eqref{pi:discrete-globalization-2} if
\begin{equation}\label{pi:discrete-globalization-3}
\max_{\alpha\in\Delta}\langle\alpha,\lambda\rangle
> C(n+1) ,
\end{equation}
with \(C\) depending on the fixed level; the argument is valid in every
characteristic. Let \(\alpha\) attain the maximum, let \(N\) be the unipotent
radical of the maximal parabolic subgroup containing \(P\) determined by
\(\alpha\), and let \(L(n)\) be the level. We show
\begin{equation}\label{pi:discrete-globalization-4}
N(\mathbb A_K)=N(K)\big(N(\mathbb A_K)\cap
gL(n)g^{-1}\big).
\end{equation}
Write \(g=a_\lambda k'\). At all places other than \(z\) and \(t\), the
conjugate of the level by \(k'\) contains a fixed neighborhood of the
identity, integral at almost all places. At \(z\) it contains a congruence
subgroup of depth \(n+O(1)\), by compactness, or by conjugating in a faithful
matrix representation over the good model. At \(t\) the weights of \(S_0\) on
\(\operatorname{Lie} N\) have \(\alpha\)-coefficient at least one, so
conjugation by \(a_\lambda\) enlarges a fixed small ball of coordinates to one
containing all coordinates with poles of order at most
\(\langle\alpha,\lambda\rangle-O(1)\).

The coordinates used here are the following. A cocharacter that is positive
on \(\operatorname{Lie}N\) contracts \(N\) to the identity, so the coordinate
ring of \(N\) is positively graded with the constants in degree zero (use
\(u\mapsto a(s)ua(s)^{-1}\)). Lift a basis of the cotangent space at the
identity to eigenfunctions of the split torus. By induction on the degree
modulo the square of the augmentation ideal these lifts generate the
coordinate ring, and the resulting polynomial presentation is an isomorphism:
its kernel is a prime ideal, and a nonzero one would lower the dimension. The
weights of conjugation on the coordinates are the weights on the tangent
space, and in a coordinate of degree \(i\) the group law is the sum of the
two coordinates plus a polynomial in coordinates of smaller degree, by
homogeneity and the identity axioms. These coordinates and their inverses
are integral outside finitely many places.

For \(u\in N(\mathbb A_K)\), choose the coordinates of \(\gamma\in N(K)\) one
degree at a time so that \(\gamma^{-1}u\) lies in the boxes just described.
Each step approximates one adele modulo integrality conditions with bounded
fixed losses, depth \(n+O(1)\) at \(z\), and poles of order up to
\(\langle\alpha,\lambda\rangle-O(1)\) at \(t\). By Riemann--Roch this is
possible: the obstruction is \(H^1\) of the corresponding divisor, which
vanishes once its degree exceeds \(2g_K-2\), and the degree is at least
\(\deg(t)\langle\alpha,\lambda\rangle-\deg(z)n-O(1)\). This proves
\eqref{pi:discrete-globalization-4}. Hence the constant term along \(N\) at
\(g\) equals the value at \(g\) times the nonzero volume of
\(N(K)\backslash N(\mathbb A_K)\), and it vanishes for a cusp form, which
gives \eqref{pi:discrete-globalization-3}. The argument needs neither
smoothness of a central isogeny nor an exponential map for \(N\).

\paragraph{Counting the nonidentity terms.}
Let \(C^z\) be the support of \(f^z\). For \(g=a_\lambda k'\) as above put
\[
\mathcal N_n(g)=\#\{\gamma\in G(K)\setminus\{1\}:
g^{-1}\gamma g\in C^z\times K_z(n)\}.
\]
Then, uniformly on the sector,
\begin{equation}\label{pi:discrete-globalization-5}
\mathcal N_n(g)\ll D_\lambda q^{-\epsilon n}.
\end{equation}
To prove this, fix a faithful rational matrix representation integral at the
good places. At all places other than \(z\) and \(t\), the matrices of any
two elements \(\gamma\) counted in \(\mathcal N_n(g)\), and of their inverses,
are bounded uniformly, and integral almost everywhere. At \(z\) their quotient
differs from the identity by entries of valuation at least \(n-O(1)\).

Choose a dominant \(\mu\) with \(\lambda-\mu\) dominant and \(\|\mu\|\le cn\)
for a small constant \(c>0\), let \(K_t\) be a hyperspecial subgroup at \(t\)
in the split position above, and put \(h_\gamma=a_\lambda^{-1}\gamma a_\lambda\)
at \(t\), which lies in a fixed compact set. If two elements have
\(h_\gamma\) in the same left coset of
\[
L_\mu=K_t\cap a_{\lambda-\mu}^{-1} K_t a_{\lambda-\mu},
\]
then their quotient at \(t\) lies in \(a_\mu K_t a_\mu^{-1}\), so the entries
of the quotient minus the identity have poles of order \(O(1)+O(\|\mu\|)\) at
\(t\). By the product formula applied to \emph{each nonzero entry}, the gain
of order \(n\) at \(z\) makes this impossible for \(c\) small and \(n\)
large. The argument applies as well to the element \(1\) adjoined to the
list. If \(\|\lambda\|\le cn\), compare every element directly with \(1\),
using the bounds given by \(a_\lambda\); then the count is zero.

Otherwise choose \(\mu\) of norm comparable to \(n\) on the ray of \(\lambda\),
rounded down in the integral basis of the chamber used above; both
dominance conditions are preserved. The fixed compact set meets at most
\[
O([K_t:L_\mu])\ll D_{\lambda-\mu}
\]
cosets. For the last estimate, refine the relative positive system at \(t\)
to an absolute split one and pass to an Iwahori subgroup of finite index; in
the Iwahori factorization it suffices to deepen each expanding root
coordinate by its nonnegative pairing with \(\lambda-\mu\), leaving the other
coordinates unchanged, and the product of these indices is \(D_{\lambda-\mu}\),
multiplicities included. This uses only the split big cell over the residue
ring. Since \(G\) is semisimple, the exponent defining \(D_\mu\) is bounded
below on nonzero dominant directions by a positive constant times the norm,
and \eqref{pi:discrete-globalization-5} follows. In the case of a compact
quotient the argument with \(\lambda=0\) applies.

\paragraph{The trace.}
By unfolding constant terms against the factor at \(w\), the convolution
operator has cuspidal image. For fixed \(n\) the image consists of cusp
forms of a fixed open level, which are supported in the region of
\eqref{pi:discrete-globalization-3}; so it is finite-dimensional. The
integral kernel \(\mathbb K(x,y)=\sum_{\gamma}f(x^{-1}\gamma y)\) of the
operator is locally constant, and the trace is its integral over the
diagonal, as one also sees from the orthonormal basis of indicator
functions on the discrete double quotient at a common level. The kernel
vanishes on the diagonal wherever every such cusp form vanishes, so we may
integrate over the image of the sectors with all simple coordinates at most
\(C(n+1)\). To handle overlaps, restrict in the unfolded measure estimate
the counting indicator to the union of the bounded norm fibers represented
by these sectors; its sum over \(P(K)\backslash G(K)\) is at least one on
their image. So for the absolute value of the sum over nonidentity elements
on this image only the bounded fibers are needed. The complement of the
image is covered by the remaining sectors and has volume
\[
O\Bigl(\sum_{\max_\alpha\langle\alpha,\lambda\rangle>C(n+1)}
 D_\lambda^{-1}\Bigr)=O(q^{-\epsilon'n})
\]
for some \(\epsilon'>0\), by the measure estimate, and the whole integral
kernel vanishes there. The identity term contributes \(f^z(1)\) times the
volume of the image, which differs from \(V_Y\) by \(O(q^{-\epsilon'n})\).
For the other terms,
\eqref{pi:discrete-globalization-5} cancels the factor \(D_\lambda^{-1}\) of
the measure, and there are \(O((1+n)^r)\) sectors. This proves
\eqref{pi:discrete-globalization-1}, with a possibly smaller \(\epsilon\).
The measure estimate is applied only to a nonnegative function on a compact
truncation on which the full integral kernel computes the trace, so no
absolute integrability of an individual nontrivial unipotent term is
needed.

\subsubsection{Isolating the prescribed discrete series}\label{pi:discrete-globalization-s2}

Put \(G_S=\prod_{v\in S}G(K_v)\) and \(\delta=\boxtimes_{v\in S}\delta_v\). At
\(w\) let \(e_\tau\) be the orthogonal rank-one convolution projector attached
to a smooth unit vector of \(\tau\), normalized by Schur orthogonality and the
formal degree. Explicitly, with \(\pi(f)=\int f(g)\pi(g)\,dg\), a unit vector
\(v\in\tau\), an inner product linear in its first entry, and the formal
degree \(d_\tau\), put \(e_\tau(g)=d_\tau\langle\tau(g^{-1})v,v\rangle\). By
Schur orthogonality \(\tau(e_\tau)\) is the orthogonal projector onto
\(\mathbb Cv\), and left translation acts on the argument \(v\) in the first
entry, so the left ideal generated by \(e_\tau\) in the Hecke algebra is a
copy of \(\tau\). The function \(e_\tau\) is compactly supported because
the center is finite, it is
cuspidal because the proper Jacquet modules of \(\tau\) vanish, and
\(e_\tau(1)>0\). Away from \(S\), \(w\) and \(z\) let \(e^0\) be the normalized
idempotent of the fixed compact level. For any test function \(h\) on
\(G_S\), \eqref{pi:discrete-globalization-1} gives
\begin{equation}\label{pi:discrete-globalization-6}
\sum_{\pi} m_n(\pi)\operatorname{tr}\pi(h)\longrightarrow
c_0 h(1),\qquad
c_0=V_Y e_\tau(1)e^0(1)>0 .
\end{equation}
Here, with \(K^0\) the fixed compact open subgroup away from \(S\), \(w\) and
\(z\) that defines \(e^0\),
\[
 m_n(\pi)=\vol(K_z(n))
 \sum_{\substack{\Pi_S\simeq\pi\\ \Pi_w\simeq\tau}}
 m_{\rm cusp}(\Pi)\,
 \dim\Pi_z^{K_z(n)}\,
 \dim\bigl(\Pi^{S,w,z}\bigr)^{K^0},
\]
the sum running over the irreducible constituents \(\Pi\) of the cuspidal
spectrum, with multiplicity \(m_{\rm cusp}(\Pi)\), and \(\Pi^{S,w,z}\) the
component of \(\Pi\) away from \(S\), \(w\) and \(z\). (The operator
\(\Pi_w(e_\tau)\) is zero unless \(\Pi_w\simeq\tau\), because the left ideal
generated by \(e_\tau\) is a copy of \(\tau\), and it then has rank one; the
characteristic function of \(K_z(n)\) is not normalized, so the weight
contains exactly one factor \(\vol(K_z(n))\), and it contains no dimension at
the places of \(S\).) All the weights
\(m_n(\pi)\) are nonnegative, and for \(h\) of a fixed level only finitely many
\(\pi\) contribute for each \(n\), by finiteness of cusp forms of fixed level.
The decomposition into irreducible representations is legitimate, because the
unitary cuspidal spectrum is a direct sum of irreducibles, its spaces of
invariants under compact open subgroups being finite-dimensional.

Let \(e_\delta\) be the exterior product of compactly supported
Euler--Poincaré functions for the \(\delta_v\). We use
\begin{equation}\label{pi:discrete-globalization-7}
\begin{aligned}
e_\delta(1)&>0, \qquad \operatorname{tr}\delta(e_\delta)=1,\\
\operatorname{tr}\pi(e_\delta)&=0
\quad\text{for all other tempered irreducible }\pi,\\
\#\{\pi:\operatorname{tr}\pi(e_\delta)\ne0\}&<\infty .
\end{aligned}
\end{equation}
For the first two lines see \cite[\S\S7.6--7.7, Proposition 38 and
Theorem 39]{piMey}: the Euler class of a projective resolution on the
building maps to the class of the discrete series over the Schwartz algebra,
and its value at \(1\) is the formal degree, which is positive. (With a finite
center, the summand of a fixed central character is a direct summand, with
the probability Haar measure on the center and the quotient measure; or use
the whole group with the matching normalization.) A tempered irreducible
representation extends to the reduced group algebra and so acts on Schwartz
functions, and pairing its trace with this projective class gives one on the
given discrete series and zero otherwise: the projective module of the
discrete series is represented by a rank-one idempotent matrix coefficient in
the Schwartz algebra, and a nonzero image gives a nonzero map from the
corresponding minimal left ideal to the smooth vectors, which is an
isomorphism by irreducibility. All these traces of idempotents can be
computed on spaces of invariants under compact open subgroups.

For the finiteness in \eqref{pi:discrete-globalization-7}: the trace on an
admissible irreducible representation is the Euler characteristic of the
\(\operatorname{Ext}\) groups from the given discrete series, computed by the
projective resolution. Representations with different Bernstein central
characters have zero \(\operatorname{Ext}\), since a separating central
element acts on \(\operatorname{Ext}\) by two different scalars. A fixed
cuspidal support gives finitely many irreducible representations: there are
finitely many parabolic subgroups up to conjugacy for this datum, and each
parabolic induction has finite length. This uses the Bernstein center and
the theory of cuspidal support. For the
product over \(S\) the assertions follow factor by factor; in particular
weak containment in the regular representation of \(G_S\) implies it for
every factor, by restriction of the regular representation.

We record the facts from Bernstein theory used here and later, for a
connected reductive group over a local field and smooth representations
with coefficients in an algebraically closed field of characteristic
zero. The category of smooth representations is the product of its
Bernstein blocks; each block has a finitely generated projective
generator, and its center is the ring of invariants of a finite group
acting on the coordinate ring of the torus of unramified twists of a
cuspidal support \cite[Theorem 4.11]{iibDHKMbanal}. In particular this
center is a finitely generated reduced algebra. Every smooth
representation is the direct sum of its components in the blocks, so a
finitely generated one, such as a compact induction from a compact open
subgroup, meets only finitely many blocks. A block
generator is a direct summand of a finite sum of copies of such a compact
induction, taken for a common stabilizer of a finite set of generators.
Its endomorphism algebra is therefore a corner of a matrix algebra over a
Hecke algebra of some level. By \cite[Theorem 1.1]{DHKM} that Hecke
algebra is a finitely generated module over its center, which is a
finitely generated algebra; hence the endomorphism algebra of a block
generator is a finitely generated module over the image of this center,
which is central, and so over its own center.

It remains to see that non-tempered representations do not contribute in the
limit. Let \(\pi\) be a fixed irreducible unitary representation of
\(G_S\), admissible like every representation in the spectral sum, that is
not weakly contained in the regular representation \(\lambda\). By the norm criterion and density of
compactly supported smooth functions in \(L^1\), there is such an \(a\) with
\(\|\pi(a)\|>\|\lambda(a)\|\). Put \(h=a^{\ast}*a\), so that
\(b=\|\pi(h)\|>b_0=\|\lambda(h)\|\). For every integer \(j\ge1\),
\begin{equation}\label{pi:discrete-globalization-8}
\limsup_n m_n(\pi)\, b^j
\le c_0 h^{*j}(1)
\le c_0\,\operatorname{vol}(L)^{-1}b_0^j,
\end{equation}
where \(h^{*j}\) is the \(j\)-th convolution power and \(L\) is a compact open
subgroup under which \(h\) is bi-invariant. The first inequality follows from
\eqref{pi:discrete-globalization-6} and positivity, because the positive
finite-rank operator \(\pi(h)\) has eigenvalue \(b\); the second uses the unit
vector \(1_L/\sqrt{\operatorname{vol}(L)}\) of the regular representation.
Letting \(j\to\infty\) \emph{after} taking the \(\limsup\) shows that
\(m_n(\pi)\to0\).

Now apply \eqref{pi:discrete-globalization-6} to \(e_\delta\). By
\eqref{pi:discrete-globalization-7} only finitely many non-tempered \(\pi\) can
contribute, and \eqref{pi:discrete-globalization-8} removes all of them.
Therefore
\begin{equation}\label{pi:discrete-globalization-9}
m_n(\delta)\ \longrightarrow\
c_0 e_\delta(1)>0 ,
\end{equation}
which proves Theorem~\ref{pi:discrete-globalization-result1}; it applies
also when several places of \(S\) have isomorphic completions. If the fixed
level away from \(S\), \(w\) and \(z\) is not of product form, one can use its
normalized idempotent as \(e^0\) directly. The argument imposes no condition
on the central character beyond those of the prescribed local components.

\subsubsection{A depth-zero type at the auxiliary place}\label{pi:discrete-globalization-s3}

\begin{proposition}\label{pi:discrete-globalization-result2}
\begin{enumerate}[(i)]
\item At every sufficiently large split place, the auxiliary supercuspidal
\(\tau\) of Theorem~\ref{pi:discrete-globalization-result1} can be chosen
with elliptic Fargues--Scholze parameter.
\item For semisimple \(G\) this gives a globalization of the prescribed
discrete series whose Langlands parameter has finite centralizer in the
dual group, and all local semisimplifications of this Langlands parameter
are semisimple parameters of bounded \(L\)-parameters.
\item In particular, for every connected reductive group over a local
function field, the Fargues--Scholze parameter of every unitary discrete
series modulo center, and of every tempered irreducible representation, is
the semisimple parameter of a bounded \(L\)-parameter.
\end{enumerate}
\end{proposition}

This gives Theorem~\ref{pi:bounded-translation}(i); for bounded completions
see also \cite[\S7.1]{iiaLHold}. We use the local-global compatibility of
cuspidal representations and the comparison of the Fargues--Scholze and
Genestier--Lafforgue assignments \cite[Theorem C]{iiaLHold},
\cite{introGenLaf}.

\paragraph{One depth-zero type suffices.}
Let the auxiliary split semisimple group have dual group \(\widehat G\) of rank
\(m>0\), of any isogeny type. Let \(Q\) be the residue cardinality at the
place, and \(c\) a Coxeter element (in each simple factor) acting on a split
maximal torus \(T\) of the dual group. We choose \(s\in T\) with
\(s^Q=c(s)\) and trivial stabilizer in the Weyl group. There are
\(|\det(Q-c)|\) solutions of \(s^Q=c(s)\), of order prime to the residue
characteristic. For \(w\ne1\) in the Weyl group take a nonzero character
\(\chi\) in the image of \(1-w^*\); its order on the group of solutions is at
least a constant times \(Q-1\), since \(l\chi=(Q-c^*)\mu\) with \(l>0\)
implies \(l\|\chi\|\ge(Q-1)\|\mu\|\) in an invariant norm, and nonzero lattice
vectors have norm bounded below. So the solutions fixed by some \(w\ne1\)
number \(O(Q^{m-1})\), and for \(Q\) large a regular \(s\) exists.

Take the corresponding character of the finite torus of a split hyperspecial
quotient, and its signed Deligne--Lusztig induction. Its geometric
conjugacy class is \(s\), by duality for finite tori in the convention of the
chosen tame generator. The character is in general position, since \(s\)
has trivial Weyl stabilizer; so it is nonsingular, and the induced
character is irreducible and cuspidal by ellipticity,
\cite[Corollary 5.18 and Theorems 6.8 and 8.3]{piDL}, as in
\S\ref{pi:coxeter-test-s1}. Inflate it to the hyperspecial subgroup and
induce compactly to the group. Its intertwining is exactly the hyperspecial
subgroup: the apartment argument of \S\ref{pi:coxeter-test-s2} excludes every
other vertex by cuspidality, and at the base vertex the stabilizer in the
extended affine Weyl group is the finite Weyl group, because the translation
lattice is torsion-free and fixing the vertex forces the translation to be
zero (equivalently, use the Cartan decomposition for the hyperspecial
subgroup). So the projection onto the unique inducing copy shows that the
compact induction is irreducible; it is a unitary supercuspidal
representation because its matrix coefficients are compactly supported.

By \cite[(4.12)--(4.13), Theorem 4.3.7 and Corollary 4.8.4]{piEt} and \cite[Theorem C]{iiaLHold}, the Fargues--Scholze
parameter of this depth-zero supercuspidal representation is tame with the
prescribed geometric inertial class.
In the chosen frame \(Z_{\widehat G}(s)=T\), since a root with value one at
\(s\) would give a reflection fixing \(s\), and the Weyl stabilizer of \(s\) is
trivial. (This also shows the nonsingularity directly: for a coroot of the
finite group, its restriction along the norm from a splitting field pairs,
under duality for finite tori, with the value at \(s\) of the corresponding
root of the dual group, which is not one.) Arithmetic Frobenius conjugates
the tame generator to its \(Q\)-th power, so it normalizes \(T\) and acts on it
by \(c\), because \(s^Q=c(s)\) and the Weyl position with this property is
unique; our geometric Frobenius therefore acts by \(c^{-1}\). The common
centralizer of the parameter is \(T^c=T^{c^{-1}}\), which is finite. More
precisely, the parameter lies in no proper parabolic subgroup: a proper
parabolic subgroup containing the semisimple generator of inertia contains
\(T\), by regularity, and then the Weyl position of Frobenius would lie in a
proper parabolic subgroup of the Weyl group, which has a nonzero fixed
direction, whereas the two mutually inverse Coxeter elements \(c\) and
\(c^{-1}\) have none. This proves (i).

\paragraph{Purity.}
Globalize by Theorem~\ref{pi:discrete-globalization-result1}, after first
globalizing the local semisimple group by approximation of torsors, as in the
first paragraph of \S\ref{pi:elliptic-tests-s3}, and choosing a large split
place by Chebotarev's theorem. That approximation uses only the smoothness of
the automorphism group of the split form, so it applies to every isogeny
type. If the group is trivial there is nothing to prove.

We use V.~Lafforgue's decomposition of cusp forms \cite[Th\'eor\`eme 12.3,
(12.3) and Remarque 12.4]{VL}, with the trivial lattice \(\Xi\), since the
center of \(G\) is finite. At each level \(N\) the space of cuspidal
functions on \({\rm Bun}_{G,N}(\mathbb F_q)\), which is the direct sum over
\(\ker^1(K,G)\) of the spaces of cusp forms of level \(N\) on the
corresponding forms of \(G\), is the direct sum of the generalized
eigenspaces of the commutative algebra generated by the excursion
operators. This decomposition is equivariant for the Hecke algebra of level
\(N\) and compatible with the limit over \(N\). Its summands are indexed by
semisimple global Langlands parameters \(\sigma\), which are continuous,
unramified outside \(N\) and have reductive Zariski closure; at a place
\(v\) outside \(N\) the spherical function attached to a representation
\(V\) of the local \(L\)-group acts by the scalar \({\rm
tr}\,V(\sigma({\rm Frob}_v))\). On cusp forms the excursion operators are
the restrictions of the operators on all compactly supported functions
defined by creation, action of the Weil group and annihilation
\cite[Theorem 6.10 and \S6.11]{iiaLHold}; these are the global operators in
the comparison with the local ones below. We work throughout on the full sum
over \(\ker^1(K,G)\).

Embed an irreducible
cuspidal representation with the prescribed components into the cuspidal
part of the full sum over the locally trivial rational classes. Take a
nonzero vector of this copy at a finite level. In the whole space of cusp
forms of that level, choose a generalized eigenspace of the excursion
operators on which the projection of the vector is nonzero. The excursion
operators generate a finite-dimensional commutative algebra there, which is
the product of its local Artin factors, so the projector onto this
generalized eigenspace is a polynomial in finitely many excursion operators.
Apply the same polynomial on the whole smooth space. It commutes with the
adelic translations, so on the irreducible representation it gives a
nonzero intertwiner, necessarily injective. For each excursion operator, a
power of its difference from its eigenvalue kills the projected vector, and
therefore all its translates. So the whole projected copy lies in the
generalized eigenspace, also at finer levels; it keeps both prescribed
local components. Let \(\sigma\) be the semisimple Langlands parameter of
this generalized eigenspace.

At each prescribed place, shrink the open set of good reduction so that it
omits the place. By \cite[Corollary 5.12 and Remarks 5.13(1)--(2),
pp.~40--41]{iiaLH}, on the full sum over \(\ker^1(K,G)\) the local excursion
operator acts as the global excursion operator with the same
representation and functions, and with the local elements of the Weil group
mapped to the global Weil group. On the projected copy the local operator
acts by the scalar attached to the prescribed local irreducible
representation, and the global operator has the generalized eigenvalue
obtained by evaluating at \(\sigma\). A scalar with a given generalized
eigenvalue equals it. Varying the representations, functions and tuples of
elements, the semisimple parameter of the prescribed local component equals
the semisimplification of the restriction of \(\sigma\) to the decomposition
group, by the description of closed orbits by excursion functions
\cite[Proposition 6.9, p.~45, and proof of Theorem 6.16, p.~49]{iiaLHold}.
It suffices here to use restrictions of global dual-group data. Indeed, take
a common finite quotient for the pinned action, and let the image of the
local diagram group be the decomposition subgroup in it. Any algebraic
representation of the semidirect product of the dual group with this
subgroup occurs as the summand of the identity coset in its induction to the
semidirect product with the global diagram group, and likewise for several
legs. The inclusion and the
projection of this summand commute with the dual group and with the local
subgroup. Use the given invariant vector in the summand, and extend the
covector by zero on the other summands; evaluation on the local tuple then
gives exactly the original excursion. Equivalently, a regular invariant
function on the prescribed diagram components extends by zero to the other
open and closed components, since the two diagonal actions of the dual group
preserve them. Thus these tests separate all the required closed local
orbits. This works simultaneously at all prescribed places and at the auxiliary
place. At the auxiliary place, a parameter with the
elliptic semisimplification of (i) is already conjugate to it: a closed orbit
with finite stabilizer has the maximal possible dimension, and every orbit in
its boundary has strictly smaller dimension. Since the auxiliary semisimple
parameter lies in no proper parabolic subgroup, neither does the restriction
of \(\sigma\) to the decomposition group there, and so \(\sigma\) has finite
centralizer in the connected dual group.

We make the weight argument explicit, so that it also covers nonsplit
groups. Work in a faithful linear representation of the semidirect product
of the dual group with the finite image of the pinned Galois action, and let
\(R\) be the Zariski closure of the image of \(\sigma\); it is reductive, since
\(\sigma\) is semisimple. The torus \(Z(R^\circ)^\circ\) has no nonzero
rational cocharacter invariant under the components of \(R\), since its image
would be a torus of positive dimension centralizing the image of the
decomposition group at the auxiliary place. The same holds for rational
characters, by averaging over the finite group of components. Hence every
algebraic character of \(R\) has finite image: it is trivial on the connected
center and on the connected derived group. This applies in particular to the
determinant of \emph{each} irreducible summand of the linear representation,
with the finite diagram action retained. These irreducible lisse Weil sheaves
on the open set of good reduction are therefore étale and pure of weight zero,
by \cite[Proposition 4.3 and Theorem 4.4(ii)]{EK}, which rest on
\cite[Théorème VII.6]{Laff}; and the graded pieces of their local
monodromy filtrations are pure of the corresponding weights at every omitted
point, by \cite[Théorème 1.8.4]{iiaWII}.

To read off boundedness, let \(N\) be the logarithm of the unipotent part in
the local Weil--Deligne representation at a place \(v\), and \(\theta\) its
Frobenius-semisimple Weil part, so that \({\rm Ad}(\theta(w))N=|w|N\). This
\(\theta\) is the local semisimplification: one recovers the original
representation from the Weil part with finite inertia by restoring the
exponential on inertia and the commuting unipotent part of Frobenius.
Complete \(N\) to a triple \(\gamma\) adapted to \(\theta\) by the torsor
argument of Lemma~\ref{pi:orbits-lemma}, which uses only the Weil part and the
nilpotent. Contracting along the grading kills the exponential on inertia,
and the commuting unipotent part of Frobenius has a limit since it
centralizes \(N\); the limit commutes with the triple and with \(\theta\), and
can be removed inside their reductive centralizer by Jacobson--Morozov. The
remaining Weil part has reductive closure, so it is the closed orbit. (This is
also why one cannot conclude from purity alone that the unipotent part of
Frobenius vanishes.)

Write \(\theta(w)=r(w)\gamma({\rm diag}(|w|^{1/2},|w|^{-1/2}))\). On the
representation of the triple, the weight \(j\) corresponds to degree \(-j\) of
the monodromy filtration, since \(N\) raises the weight by two and lowers the
monodromy degree by two. For geometric Frobenius the eigenvalues on this
graded piece have absolute value \(q_v^{-j/2}\), by the purity just recalled.
So the Frobenius of \(r\) has all eigenvalues of absolute value one on every
weight space of the triple. It is semisimple, and inertia acts through a finite
group, so \(r\) is bounded in the faithful representation. This is the
semisimple case of the argument of \cite[Lemmas 3.5--3.6 and
Remark 3.7]{piGHS}, with the determinants checked before restricting to
a place. This proves (ii).

\paragraph{Removing the restriction on the center.}
Let \(\pi\) be a unitary discrete series modulo center of a connected reductive
group. By Lemma~\ref{pi:central-descent-result3}, whose proof for this step
uses only smooth restriction and square integrability, it has a discrete
series constituent over the simply connected cover of the derived group. By \cite[Theorem IX.6.1 and
\S~IX.6]{iiaFS} the semisimple parameter of that constituent is the
projection of the semisimple parameter of \(\pi\) to the adjoint dual group.
Apply (ii) on the cover, and lift the resulting triple to \(\widehat G_{\rm
der}\), using that \({\rm SL}_2\) is simply connected. The semisimple parameter
of \(\pi\) scales the lifted triple correctly, since a central discrepancy
would be a character of \({\rm SL}_2\). Removing the grading gives a commuting
semisimple Weil part, bounded on the adjoint quotient. What remains of the
absolute value of a Frobenius power that kills the diagram is a central
invariant real cocharacter; the central character of \(\pi\) is unitary, and
the split center of the group pairs with these directions up to isogeny, so
this cocharacter is zero. Hence the completion is bounded. The same argument
covers a torus, where the projected group is trivial.

Finally, a tempered irreducible representation is a summand of the
normalized induction of a unitary discrete series modulo center of a Levi
subgroup, the group itself allowed. Indeed, \cite[Proposition III.4.1,
p.~269]{Wal} gives it as a subquotient of such an induction, and a unitary
induction of finite length is semisimple: on the invariants under each
compact open subgroup, the orthogonal projection onto a closed invariant
subspace preserves the smooth vectors and recovers the original
submodule. Apply the result
just proved to that Levi subgroup and compose the bounded completion with
the \(L\)-embedding of the Levi subgroup. Its Weil part stays bounded, and
its semisimplification is the Fargues--Scholze parameter of the tempered
representation, by \cite[Theorem I.9.6(viii)]{iiaFS}; it is unique by
Lemma~\ref{pi:unique-open}. This gives (iii).
\space
\subsection{Euler--Poincaré functions and stable elliptic classes}\label{pi:elliptic-tests}

Let \(G\) be a connected, simply connected semisimple group over a local
function field \(F\), any inner form, and use complex coefficients. Let
\(E/F\) be a finite cyclic extension with generator \(\sigma\), the case
\(E=F\) included, put \(h=[E:F]\), and let \(J=G(E)\) and
\(J^+=J\rtimes\langle\sigma\rangle\). A \emph{transported} representation is
an admissible representation \(X\) of \(J\) of finite length with an
isomorphism \(A_X:X\to X\circ\sigma\) such that \(A_X^h=1\); equivalently, a
representation of \(J^+\). For \(\delta\in J\), regularity and ellipticity of
\(\delta\sigma\) refer to its norm, the ordered product
\(N\delta=\delta\,\sigma(\delta)\cdots\sigma^{h-1}(\delta)\): \(\delta\sigma\)
is regular if \(N\delta\) is regular semisimple, and its norm is elliptic if
the torus over \(F\) descended from the centralizer of \(N\delta\) is
anisotropic. This subsection proves the following two statements.

\begin{proposition}[Euler--Poincaré functions]\label{pi:elliptic-tests-prop1}
For every transported representation \(X\) there is a compactly supported
smooth function \(e_X\) on \(J\), its \emph{Euler--Poincaré function}, such
that:
\begin{enumerate}[(i)]
\item for every transported representation \(Y\),
\(\operatorname{tr}(Y(e_X)A_Y)=\sum_j(-1)^j\operatorname{tr}(\sigma\mid
\operatorname{Ext}^j_J(X,Y))\), see \eqref{pi:elliptic-tests-1};
\item the twisted orbital integrals of \(e_X\) vanish at regular
\(\delta\sigma\) whose norm is not elliptic;
\item at regular \(\delta\sigma\) with elliptic norm, the twisted orbital
integral of \(e_X\), with the centralizer given volume one, is the complex
conjugate of the twisted character of \(X\) at \(\delta\sigma\);
\item let \(X_F=\sum_ia_i\Theta_{\pi_i}\) be a finite combination of
characters of irreducible representations of \(G(F)\), and
\(Y_E=\sum_jb_j\Theta_{\tau_j,A_j}\) a finite combination of twisted
characters of transported representations of \(G(E)\), and extend
Euler--Poincaré functions conjugate-linearly:
\(e_{X_F}=\sum_i\overline{a_i}\,e_{\pi_i}\) and
\(e_{Y_E}=\sum_j\overline{b_j}\,e_{\tau_j,A_j}\). Suppose that both
combinations are stable on the regular elliptic sets, and that
\(X_F(t)=Y_E(\delta\sigma)\) whenever \(t\) represents the stable class of
\(N\delta\). Then, with corresponding measures on the tori, \(e_{X_F}\) and
\(e_{Y_E}\) have equal stable orbital integrals on every such stable class
that has rational representatives on both sides, with equally many rational
conjugacy classes on the two sides.
\end{enumerate}
In (iv), a stable class without rational representatives on one side
contributes zero on that side, so matching there requires the vanishing of
the other side.
\end{proposition}

\begin{proposition}[Stable elliptic averages]\label{pi:elliptic-tests-prop2}\label{pi:elliptic-visibility}
Let \(f\) be a compactly supported smooth function on \(G(F)\) whose stable
orbital integrals vanish at all regular semisimple elements in a
neighborhood of the image of \(1\) in the adjoint quotient \(G/\!\!/G\).
Then \(f(1)=0\). Consequently, for
every nonzero combination of discrete series with positive coefficients, the
average of its character over the rational classes in a stable regular
elliptic class is not identically zero on any neighborhood of the image of
\(1\) in \(G/\!\!/G\).
\end{proposition}

The proof of Proposition~\ref{pi:elliptic-tests-prop1} uses the equivariant
resolution of Meyer and Solleveld \cite{piMS2} on the building and, at nonelliptic
elements, a contraction in a Levi subgroup; only regular elements are needed
in the twisted case. The proof of Proposition~\ref{pi:elliptic-tests-prop2}
uses the limit of traces \eqref{pi:discrete-globalization-1} in place of an
exact cancellation of unipotent terms, which removes any restriction to split
groups or to rational curves.

\subsubsection{The cellular trace}\label{pi:elliptic-tests-s1}

Use a left Haar measure on \(J\) and its translates on the components of
\(J^+\). The trace of a finitely generated projective module over the Hecke
algebra, represented by an idempotent matrix, is the trace of that matrix
modulo commutators of convolution; it is additive and independent of the
presentation, since \(AB\) and \(BA\) have the same trace there. For the
compact induction of a finite-dimensional representation \(V\) of a compact
open subgroup \(K^+\), this trace is the character of \(V\) at the inverse
argument on \(K^+\), divided by the volume of the subgroup and extended by
zero, as one sees from the averaging idempotent. The orbital integral on
\(J^+\) at \(y=\delta\sigma\) agrees with the orbital integral on \(J\) if
the centralizer is measured on each component by the translate of the
measure on the torus, because the powers of \(y\) meet all components. So
commutators have vanishing orbital integrals as well.

Use the oriented resolution on the building at a common sufficiently high
level, \cite[Theorem 5.6 and formula (48)]{piMS1}, with the usual
equivariance of the filtration subgroups. The cyclic action of \(\sigma\)
acts on the building and permutes these subgroups, since it preserves the
valued root datum, so the resolution is equivariant. Its terms are sums,
over the \(J^+\)-orbits of faces, of the compact inductions just described
from the \emph{setwise} stabilizers, with coefficient space the invariants
tensored with the orientation line. There are finitely many orbits, the
stabilizers are compact open, and the coefficient spaces are
finite-dimensional, because the group is semisimple and \(X\) is admissible.
Define \(e_X\) as the restriction to \(J\sigma\) of the alternating sum of the
traces of these terms, multiplied by \(h\) and viewed as a function on \(J\).

For another transported representation \(Y\) we obtain
\begin{equation}\label{pi:elliptic-tests-1}
\operatorname{tr}\big(Y(e_X) A_Y\big)
=\sum_j(-1)^j\operatorname{tr}
(\sigma\mid\operatorname{Ext}^j_J(X,Y)).
\end{equation}
Indeed, a cycle of \(J\)-orbits of faces that is not stable under \(\sigma\)
contributes zero to the trace and has no stabilizer meeting the component
of \(\sigma\). For a stable cycle, the factor \(h\) converts the reciprocal
volume to that of the stabilizer in \(J\), and averaging over this stabilizer
with any lift of \(\sigma\) computes the trace on the space of homomorphisms
out of its coefficient space, with the inverse acting on the source. The
resolution then gives \eqref{pi:elliptic-tests-1}. At a common level the
homomorphisms can be taken between the two finite-dimensional coefficient
spaces, with orientations, since the inducing filtration subgroup acts
trivially on the source. Exchanging \(X\) and \(Y\) conjugates the traces, by
the composition pairing and unitarity on the compact stabilizer, so the
pairing is Hermitian. This gives the symmetry without a twisted Plancherel
formula, and proves (i).

Now let the norm of \(y\) be elliptic regular, so that the descended
centralizer is an anisotropic torus \(T/F\). The powers of \(y\) have compact
closure, since \(y^h\in T(F)\) under the transported identification, so the
fixed set of \(y\) on the building is nonempty. It is also bounded:
otherwise it would contain a ray, by convexity and local finiteness, and the
point at infinity would define a proper parabolic subgroup preserved by
\(y\) and containing the regular element and its maximal torus. In the
apartment at infinity of that torus over a splitting field, the face of this
parabolic subgroup is stable under the Galois action and under \(y\), and the
sum of its primitive cocharacter rays is a nonzero invariant direction in the
descended torus, which is impossible. (Conjugation by the regular element is
trivial on its own torus, so on cocharacters this is a genuine cyclic
descent.)

Hence only finitely many setwise fixed faces contribute, and the list of them
stays the same on a small neighborhood of \(y\). (Subdivide barycentrically,
keep a fixed barycenter, and consider the action on a finite ball containing
a shell around the fixed set; by convexity there are no new fixed points
beyond that shell.) The traces on the finitely many coefficient spaces are
constant near \(y\), by smoothness. The alternating trace on these faces is
the character on this neighborhood: integrate against a test function
there, and take invariant finite convex exhaustions around the fixed point,
as in the proof of \cite[formula (48)]{piMS1} (convex hulls of invariant
combinatorial balls, bounded by the finitely many wall directions in
apartments through the center). By generation, the averaged operator has
finite-dimensional image in the span of the vertex spaces of a large
exhaustion; on that span the finite exact complex of \cite[Theorem
5.6]{piMS1} gives the alternating trace. This works with \(y\) acting on the
complex, including the orientation character of its permutation of faces.
Finally, integrating the compact projective traces over \(T(F)\backslash J\)
counts the same fixed faces, with the traces at inverse arguments, which are
conjugates by compactness; here \(\operatorname{vol}(T(F))=1\). This proves
(iii), and local constancy of the twisted character on this neighborhood.

\subsubsection{Vanishing at regular nonelliptic norms}\label{pi:elliptic-tests-s2}

Let the norm of \(y\) be regular and not elliptic. A nonzero split
cocharacter of the descended torus determines a proper parabolic subgroup
over \(E\). In the quasi-split case, move it to the dominant standard
chamber; the new cocharacter is fixed by \(\sigma\) itself, since it is fixed
up to conjugacy and the chamber is stable. So \(y\) lies in
\(L^+=L\rtimes\langle\sigma\rangle\) for the corresponding Levi subgroup, and
\(P=LU\) is stable under \(\sigma\). For a general inner form, where no
\(\sigma\)-stable chamber over \(E\) need be chosen, one uses the following
intrinsic version, which also covers the quasi-split case.

Take the parabolic subgroup and the Levi subgroup defined by the cocharacter
itself, which are preserved by conjugation by \(y\). Let \(L^+\subset J^+\) be
generated by \(L\) and \(y\); it is a cyclic extension of order \(h\) of \(L\),
since \(y^h\) centralizes the cocharacter. Put \(P^+=L^+U\); the full
centralizer of \(y\) lies in \(L^+\). For the projective module induced from
\(K^+\), decompose according to the finite set \(P^+\backslash J^+/K^+\). In
the cell of \(g\) write
\[
H=P^+\cap gK^+g^{-1},\qquad H_U=H\cap U,\qquad
H_L=\operatorname{pr}_{L^+} H .
\]
The summand of the unnormalized \(U\)-coinvariants is the compact induction to
\(L^+\) from \(H_L\) of the \(H_U\)-invariants of the transported coefficient
space: group the fibers over the discrete cosets by their \(U\)-orbits and
average over the compact stabilizer of a fiber. Since taking coinvariants is
exact, the resulting Jacquet complex is again perfect.

In the orbital integral on this cell, integration over \(K^+\) cancels the
normalizing volume. Use left Haar measure on \(P^+\) in the order \(mu\); the
divisor that remains is \(\operatorname{vol}(H)=\operatorname{vol}(H_L)
\operatorname{vol}(H_U)\), also when the projection of \(H\) is not split.

For \(z=m^{-1}ym\) the condition \(u^{-1}zu\in H\) requires \(z\in H_L\); in
this case choose \(h_0\in H\) projecting to \(z\). The fiber of \(H\to H_L\)
over \(z\) is \(H_Uh_0\), so the domain in \(U\) of the integral is
\[
L_z^{-1}\bigl(H_Uh_0z^{-1}\bigr),\qquad L_z(u)=u^{-1}zuz^{-1};
\]
note that the translate of \(H_U\) occurs in the target of \(L_z\), not in
its domain. The map \(L_z:U\to U\) is bijective with constant absolute
Jacobian
\[
D=|\det(1-\operatorname{Ad}y\mid
\operatorname{Lie}U)|_F .
\]
Indeed, filter \(U\), after restriction of scalars, by the positive weights
of the defining cocharacter; commutators increase the weights. On each
successive vector quotient, changing a lift by \(v\) changes the value of
\(L_z\) by \((\operatorname{Ad}z-1)v\). This map is invertible, since a fixed
vector would be fixed by \(z^h\), a regular semisimple element of the Levi
subgroup whose centralizing torus lies in that Levi subgroup. Induction on
the filtration proves bijectivity, and multiplying the absolute
determinants of the successive quotients gives \(D\). The argument does not
divide by \(h\), so it also applies when \(p\mid h\).

For the transported coefficient space \(V\) of the cell the integral is
therefore
\[
\begin{aligned}
 \int_{\{u\,:\,u^{-1}zu\in H\}}
      {\rm tr}\,V\bigl((u^{-1}zu)^{-1}\bigr)\,du
 &=D^{-1}\int_{H_U}{\rm tr}\,V(h_0^{-1}v^{-1})\,dv\\
 &=D^{-1}\operatorname{vol}(H_U)\,
              {\rm tr}\bigl(h_0^{-1}\mid V^{H_U}\bigr),
\end{aligned}
\]
where we use that \(U\) is unimodular and that \(h_0\) normalizes \(H_U\); the
last trace depends only on \(z\in H_L\). Dividing by
\(\operatorname{vol}(H)=\operatorname{vol}(H_L)\operatorname{vol}(H_U)\) gives
exactly \(D^{-1}\) times the projective trace of the Levi cell at \(z\).
Summing over the cells and integrating over \(m\) shows that the orbital
integral is \(D^{-1}\) times the orbital integral on the Levi subgroup of the
trace of the projective coinvariants. This computation is for the
\emph{full} projective traces, before the final factor \(h\).

\paragraph{The proper induction radical.}\label{pi:proper-radical}
We show that the class of this Jacquet complex $Z$ in the Grothendieck group
of projective representations of $L^+$ is zero. This also proves the
vanishing used for subtraction of induced representations in cyclic base
change: there, take $y$ to be the field automorphism and any field-fixed
defining cocharacter of the parabolic subgroup; the same compact induction
calculation applies. Let $d:L^+\to\Z$ be the valuation of the modulus
character on $U$, divided by its positive generator. The defining
cocharacter evaluated at a uniformizer of $F$ gives an element $a$ central in
$L^+$ with $d(a)\ne0$, since $y$ fixes that cocharacter. For
$L_0^+=\ker d$, the subgroup $L_0^+\times\langle a\rangle$ has finite index
in $L^+$.

The restriction of \(Z\) to \(L_0^+\) is still perfect. To see this, restrict
its finite projective resolution first to the subgroup of finite index just
described. Choose a nonzero Laurent polynomial \(f\) killing the action of
\(a\) on \(Z\), by finite length and centrality, tensor in the derived sense
over \(k[a,a^{-1}]\) with its quotient by \(f\), and forget the cyclic factor.
Compactly induced projectives of the product become finite sums of compactly
induced projectives of \(L_0^+\), because compact subgroups project to zero
in the infinite cyclic group and the quotient ring is finite-dimensional. On
the other hand, the two-term computation with \(f\) gives \(Z\oplus Z[1]\) on
\(L_0^+\); so \(Z|_{L_0^+}\) is a retract of a perfect complex. (This avoids
a further triangulation in the central directions.)

Now the resolution
\[
0\longrightarrow Q\xrightarrow{\mathrm{shift}-1}Q
\longrightarrow Z\longrightarrow0,\qquad
Q=\mathrm{c\!-\!Ind}_{L_0^+}^{L^+} Z|_{L_0^+}
\simeq Z\otimes k[\mathbb Z],
\]
with the diagonal action and the augmentation, has two perfect terms, so
\([Z]=0\) in the Grothendieck group of equivariant projectives. The
alternating trace of the field automorphism on \(\operatorname{Ext}\) over
\(L\) into a fixed representation of finite length is additive on these
classes, by finite resolutions by compactly induced projectives. Hence, by
Jacquet adjunction, the twisted Euler pairing with a properly induced
representation in the second variable vanishes, and the orbital computation
gives zero, since the traces of projectives at inverse arguments are
additive on this group. This proves (ii) of
Proposition~\ref{pi:elliptic-tests-prop1}. For induction in the other variable
of the pairing use the Hermitian symmetry: in a common equivariant oriented
resolution on the building \cite{piMS2}, a \(\sigma\)-stable orbit of faces
contributes the trace on the invariant homomorphisms between the two
finite-dimensional spaces of invariants at the level, with orientation, and
exchanging them conjugates the trace by the dual composition pairing; orbits
that are not \(\sigma\)-stable contribute zero. The argument also applies when
\(p\mid h\).

Finally, (iv) follows from (ii) and (iii). On a regular elliptic stable class
with \(n_T\) rational conjugacy classes on either side, (iii) and the
stability of the two combinations show that both stable orbital integrals
equal \(n_T\,\overline{X_F(t)}\). For the quasi-split groups of
\S\ref{pi:cyclic-pairs-s1}, every regular elliptic stable class has rational
representatives on both sides, and \(n_T=|H^1(F,T)|\) on both: the
obstruction to a twisted rational representative lies in \(H^2(F,T)\), which
vanishes by local duality because \(T\) is anisotropic. So in that
application no stable class is missing on one side. This proves
Proposition~\ref{pi:elliptic-tests-prop1}.

\subsubsection{Stable orbital integrals near the identity}\label{pi:elliptic-tests-s3}

We prove Proposition~\ref{pi:elliptic-tests-prop2}. First we realize \(G/F\) as
a completion of a global group. Write \(F=\mathbb F_q((t_0))\). The split group
of the same absolute type is defined over \(\mathbb F_q\), and its automorphism group \(A\)
(the adjoint group extended by the constant group of pinned automorphisms)
is smooth and affine; embed \(A\) in \(\mathrm{GL}_m\). By Hilbert's Theorem 90
the torsor defining \(G\) is represented by an \(F\)-point of the smooth
quotient \(\mathrm{GL}_m/A\), whose \(\mathrm{GL}_m(F)\)-orbit is open since the
orbit map is smooth. In étale coordinates defined over \(\mathbb F_q(t_0)\),
approximate it by the preimage of a nearby \(\mathbb F_q(t_0)\)-point on the local
inverse branch. Its field of definition is a finite separable extension
\(K\subset F\) with completion \(F\) at a place \(v\), and twisting the split
global group by it gives a global form of \(G\) at \(v\). There are
arbitrarily large places split in a common finite splitting extension.

Let \(f\) be as in the proposition. Multiply it by a cutoff in invariant
coordinates, supported in the given neighborhood, that forces the
characteristic polynomial in a faithful global representation to have
integral coefficients and unit constant term; this does not change
\(f(1)\), and it keeps the stable orbital integrals zero. Every element in the
support is then compact, in the sense that all its integral powers lie in a
compact subgroup: all eigenvalues have absolute value one, and Jordan blocks
have bounded powers in both directions. Choose distinct split auxiliary places
\(w\), \(s\), \(x\) and a good place \(z\) for the level. Away from
\(v,z,w,s,x\) use the characteristic functions of fixed compact open subgroups, at
\(z\) the shrinking characteristic functions of
\eqref{pi:discrete-globalization-1}, and at \(w\), \(s\), \(x\) the following
functions.

\begin{itemize}
\item At \(w\), a cuspidal function supported on compact elements with
nonzero value at \(1\). Take the pro-unipotent radical of a split Iwahori
subgroup. Its simple affine root coordinates modulo the next filtration step are
additive groups of the residue field. Choose a character nontrivial on each
of them and trivial on all other positive affine root groups and on the
first congruence subgroup of the torus; the Iwahori factorization and the
commutator relations show that it exists, because every commutator of
positive affine root groups has strictly larger height, and commutators of
opposite root groups also produce the congruence torus. Extend it by zero.
For any conjugate of a proper parabolic radical, reduce by Iwahori
conjugation to a Weyl position, by the finite Bruhat decomposition. Its
defining noncentral cocharacter pairs positively with the gradient of some
simple affine root, since in each irreducible factor these gradients span
with a strictly positive relation; the corresponding affine root subgroup lies
in the radical and the character is nontrivial on it. Iwahori conjugation
preserves nontriviality on each simple quotient, so the integral along every
translate of the radical vanishes. This is the only property of the factor
at \(w\) that is used.
\item At \(s\), the Euler--Poincaré function of the trivial representation.
By Proposition~\ref{pi:elliptic-tests-prop1} its regular orbital integrals are
\(1\) on elliptic tori with the probability measure and \(0\) otherwise. It is
supported in a finite union of compact subgroups, and its value at \(1\) is
nonzero for large residue cardinality: in units of the reciprocal Iwahori
volume, the alcove contributes its sign, each proper face contributes the
reciprocal of a parahoric index, which is at least \(q_s+1\), up to sign, and
there are boundedly many faces. This uses that the split simply connected
group preserves types.
\item At \(x\), initially the characteristic function of an Iwahori subgroup
\(I\) of volume one. Choose a strictly dominant integral cocharacter \(\lambda\)
outside the kernels of the Weyl translates of the finitely many nonzero
characters \(\det(\operatorname{Ad}\mid\operatorname{Lie}N_P)\), for \emph{all}
proper standard parabolic subgroups \(P=M_PN_P\) of the absolute split group;
these characters are nonzero, as one sees on a defining cocharacter. This
choice handles parabolic subgroups of every relative type. Put
\(a=\lambda(\varpi_x)\) and \(U=1_{IaI}\). By the length and quadratic
relations of Iwahori--Matsumoto \cite[\S7.2, after Lemma 7.2.1]{iiaHKP},
\(U\) is invertible in the Iwahori--Hecke algebra and \(U^j=1_{Ia^jI}\) for
\(j>0\).
\end{itemize}

For \(j>0\) replace the function at \(x\) by \(U^j\). Every element of its
support is split regular semisimple with valuation \(j\lambda\) up to Weyl
conjugacy. Indeed, conjugate it to \(a^j i\) with \(i\in I\), factor \(i\) in
the order positive, torus, negative of the Iwahori factorization, and conjugate
the negative factor around to the front. Moving it through \(a^j\) in this
direction puts it one congruence step deeper, and moving it back across the
integral positive and torus factors keeps the improved depth, by normality of
the congruence subgroup and the coordinates of the big cell. By compactness of
the conjugators there is a conjugate \(a^j u d\) in the limit, with \(u\)
positive unipotent and \(d\) in the units of the torus; \(u\) can be removed
along the filtration by root height, since no positive root takes the value
one at \(a^j d\).

Every rational element that contributes is therefore regular semisimple and
elliptic. Indeed, if it lay in a rational proper parabolic subgroup, the
rational character given by the determinant on its unipotent radical would be
a unit at every place other than \(x\), by compactness, and have nonzero
valuation at \(x\) by the choice of \(\lambda\), contradicting the product
formula; and a split direction in the centralizer would give such a parabolic
subgroup.

For fixed \(j\) and \(n\), unfolding the regular terms is justified, because
the geometric side has compact support modulo conjugation. To see this, use
the sectors \eqref{pi:discrete-globalization-2} in a faithful global
representation diagonalizing the global split torus. If the representatives
of contributing elements escaped to infinity, take, at a place \(v_1\) chosen
as the place \(t\) of \eqref{pi:discrete-globalization-2}, an unbounded
sequence of dominant \(\lambda'\) and normalize to a nonzero limit direction.
Away from \(v_1\) the
matrix entries of the rational
elements are bounded uniformly, and integral almost everywhere. At that place
the entries whose weight difference is strictly contracted by conjugation by
\(a_{\lambda'}\) have valuations tending to infinity, because
\(a_{\lambda'}^{-1}\gamma a_{\lambda'}\) stays bounded; so they vanish by the
product formula. This puts \(\gamma\) in the rational parabolic subgroup
defined by the limit direction (replaced by a rational direction with the same
strict signs and zero pairings on the finite list of weights; the parabolic
subgroup defined by a one-parameter subgroup in the faithful representation
agrees with its intersection with \(G\), by closedness), which contradicts
ellipticity. On a compact set of representatives only finitely many rational
elements meet the support, by discreteness.

\paragraph{Grouping by rational conjugacy classes.}
Fix a contributing regular geometric conjugacy class with a rational
representative and rational centralizer \(T\), a torus. The rational conjugacy
classes in it are indexed by \(H^1(K,T)\), and at each place \(v'\) by
\(H^1(K_{v'},T)\). This follows from the exact sequence of the transporter and
the vanishing of \(H^1\) for \(G\). Indeed, \(G\) is semisimple and simply
connected over a global function field, so \(H^1(K,G)=1\) and
\(H^1(K_{v'},G)=1\) at every place \(v'\) \cite[Theorem 5.1.1(i),
pp.~28--29]{Conrad}; see also
Harder \cite{piHar} for the global vanishing. The centralizers of all rational classes are identified by
geometric conjugation, since conjugation by the torus on itself is trivial,
and we use the transported measures. At almost all places only one rational
class can meet the integral function: outside a finite set the representative
has regular semisimple reduction with smooth torus centralizer, and the
integral regular fiber is a single integral conjugacy class, by Lang's
theorem and smooth lifting. This holds for every integral representative of
the geometric class, since the regular discriminant is a unit.

If \(T\) is not elliptic at \(s\), each term vanishes there. Otherwise
localization from \(H^1(K,T)\) to the \emph{direct sum over the places other
than \(s\)} is surjective with finite fibers of constant size. Indeed,
the exact middle row \cite[Theorem 5.10, (45)]{piDHt}, applied to the
complex \(C=[0\to T]\), for which \(H^0(K,\widehat C)=H^1(K,X^*(T))\),
identifies the full image of \(H^1(K,T)\) with the kernel of the sum of the
local pairings with \(H^1(K,X^*(T))\), and the localization of the latter at
\(s\) is injective. To see this, compute in the finite splitting group,
passing there by inflation (the character lattice is torsion-free): the
global group and the decomposition group at \(s\) both have no invariants in
the complexified lattice, since \(T\) is anisotropic at \(s\), so the
exponential sequence identifies both first cohomology groups with fixed
points on the complex dual torus, and the map is an inclusion. Local duality
for tori now lets the component at \(s\) correct every obstruction. The
kernel of localization is finite, by finiteness of the Tate--Shafarevich group
of the torus \cite[Theorem 5.2]{piDHt}, and the local group at \(s\) is
finite.

Each rational class at \(s\) has orbital integral \(1\). So the sum of the
unfolded rational terms in this geometric class is a common finite
multiplicity times \(\operatorname{vol}(T(K)\backslash T(\mathbb A_K))\) times
the product of the stable orbital integrals at the places other than \(s\).
The factor at \(v\) is zero, so this sum vanishes, and the trace with \(U^j\)
at \(x\) vanishes for every \(j>0\).

For fixed \(n\) all these operators act on the same finite-dimensional space of
cusp forms of a fixed level, because the factor at \(w\) remains cuspidal. The
identity of that space is a linear combination of positive powers of \(U\), by
invertibility and the Cayley--Hamilton theorem. So the trace with the Iwahori
characteristic function at \(x\) vanishes for \emph{every} \(n\). Now apply
\eqref{pi:discrete-globalization-1} to this function: the limit is a nonzero
constant times \(f(1)\), so \(f(1)=0\). No uniformity in \(n\) of the
polynomials, nor in \(j\) of the geometric bounds, is used. For the trivial
group the statement is immediate, without auxiliary places.

Finally apply this to the Euler--Poincaré function of a nonzero positive
combination of discrete series of \(G(F)\), with character \(\Theta\). Its
value at \(1\) is the positive weighted sum of the formal degrees, by
\cite[Theorem 39]{piMey}. By Proposition~\ref{pi:elliptic-tests-prop1}, its
stable orbital integrals vanish at nonelliptic regular elements, and at a
regular elliptic \(t\), with probability measures on the centralizers, they
are
\[
 \sum_{[t']\subset[t]_{\rm st}}\overline{\Theta(t')}
 =\#\{[t']\subset[t]_{\rm st}\}\,\overline{(P_{\rm st}\Theta)(t)},
\]
where \([t']\) runs over the rational conjugacy classes in the stable class
\([t]_{\rm st}\) of \(t\), and \(P_{\rm st}\Theta\) is the arithmetic mean of
\(\Theta\) over them. So the averages \(P_{\rm st}\Theta\) cannot all vanish
near \(1\). This is the test function used in the rank estimate of
\S\ref{pi:generation-s3}.
\space
\subsection{Elliptic characters and formal degrees}\label{pi:elliptic-decay}

This subsection proves three local facts, directly over the local function
field. First, the characters of discrete series are orthonormal for the
elliptic inner product (\S\ref{pi:stable-action-s3}); in particular they are
linearly independent on the elliptic set, which is used in the rank argument
of \S\ref{pi:generation}. Second, for a simply connected group, the
character of a supercuspidal representation at a fixed regular elliptic
element grows at most like \(q^{nm/2}\), where \(n\) is the absolute rank and
\(m\) the level (Theorem~\ref{pi:elliptic-decay-result1}). Third, for an
absolutely simple simply connected group, the formal degree grows strictly
faster (Proposition~\ref{pi:elliptic-decay-prop}). Together they show that
supercuspidal characters divided by formal degrees tend to zero on a fixed
finite set of regular elliptic elements, as used in
\S\ref{pi:finite-fibres}.

\subsubsection{Elliptic orthogonality by truncation}\label{pi:stable-action-s3}

Let \(G\) be a connected reductive group over a local function field \(F\).
To compare the Euler--Poincaré pairing with an integral of characters one
integrates the Euler--Poincaré function against a character away from a
small neighborhood of the singular set, and lets the neighborhood shrink. We
give an argument with finite complexes, which avoids integrating a character
across the singular set, and which works in every characteristic.

Let \(D_0\) be a nonzero invariant regular function on \(G\) whose
nonvanishing locus is contained in the strongly regular semisimple locus. It
exists: start from the discriminant and remove the nontrivial fixed loci of
the finite Weyl action on a torus by an invariant product and descent. The
following estimate also serves for reductive groups with center.

\begin{lemma}\label{pi:compact-cutoff}
Let $Y$ be a representation of $G(F)$ of finite length, $K$ a compact open
subgroup, and $a$ an element normalizing $K$ with $a^d\in A(F)K$ for some
$d>0$, where $A$ is the split center. For every compactly supported smooth
function $f$ supported in $aK$,
\begin{equation}\label{pi:stable-action-5}
 {\rm tr}\,Y(f\,{\bf1}_{|D_0|\le q^{-n}})\longrightarrow0
 \qquad(n\to\infty).
\end{equation}
\end{lemma}

\begin{proof}
We may assume that \(Y\) is irreducible. The group \(B\) generated by \(a\) and
\(K\) has bounded orbits on the reduced building. Choose a level \(e\) at which
the coefficient system of \cite{piMS1} generates \(Y\).

\emph{Step 1: a finite complex of radius \(O(1+n)\).} The truncated function
\(f{\bf1}_{|D_0|\le q^{-n}}\) is left invariant under the subgroup of level
\(r=O_f(1+n)\) at a special vertex, by the congruence bounds of a fixed
filtration and a polynomial Lipschitz bound for \(D_0\) on the compact
support. So the image of its operator lies in the sum of the vertex spaces of
level \(e\) on a \(B\)-stable finite convex subcomplex of radius
\(O_f(1+n)\). Indeed, by \cite[Theorem 8.1, Lemma 8.2 and p.~31]{piMS1} the
sum over the region \(B_{r-e}\) contains these invariants, and the bounded
polyhedra defining that region have radius \(O(1+r)\), by scaling. To make the
region \(B\)-stable and convex, take a \(B\)-fixed point and a large ball
around it, and intersect all convex sublevel sets of Busemann functions in
wall-normal directions that are cut at affine walls and contain the ball.
These are subcomplexes, as one sees in apartments containing a given alcove
and the direction at infinity; the spacing of walls is bounded, since there
are finitely many types; and in an apartment through the center and a given
point the root directions span, which gives the same linear bound on the
radius of the intersection.

\emph{Step 2: reduction to a volume estimate.} By \cite[Theorem 5.6]{piMS1}
the trace on this sum is computed on the oriented face spaces of the finite
complex. For a face \(\sigma\), only \(E_\sigma=aK\cap{\rm Stab}(\sigma)\)
contributes; if it is nonempty it is a coset of \(K_\sigma=K\cap{\rm
Stab}(\sigma)\), and the \(d\)-th power of each of its elements lies in one
fixed central translate of \(K\). So the traces on the coefficient spaces are
bounded uniformly, by the central character, admissibility and the finite
number of types of faces. We claim that
\begin{equation}\label{pi:stable-action-6}
\frac{{\rm vol}\{y\in E_\sigma: |D_0(y)|\le q^{-n}\}}
{{\rm vol}(K_\sigma)}\ \ll q^{-\epsilon n}
\end{equation}
for some \(\epsilon>0\), uniformly in \(\sigma\).

\emph{Step 3: proof of \eqref{pi:stable-action-6}.} Suppose the uniform
estimate fails; then there is a sequence of faces on which it fails with
constants \(i\) and exponents \(1/i\). Up to conjugation by a fixed compact
set, pass to a subsequence \(t_i\sigma_0\) in one apartment, with
\(t_i=\lambda_i(\varpi)\) in the split torus; this uses transitivity at a
special vertex on the apartments through it and the finite number of
translation types. The conjugated groups \(K_i\) lie in a fixed compact set and
contain a common neighborhood of the identity. In a weight basis for the split
torus of a closed faithful embedding, pass to a subsequence on which each
difference of matrix weights, evaluated on \(\lambda_i\), is constant or tends
to \(+\infty\) or to \(-\infty\). The entries that are not expanded without
bound by \(t_i^{-1}(-)t_i\) define the parabolic subgroup \(Q\) of the
corresponding weight filtration, possibly \(Q=G\); for example, take the
difference of two sufficiently separated cocharacters of the sequence, with
the sign that gives the bounded directions. By the bounded expansion on these
entries, a single compact open subgroup \(B_0\) of \(Q(F)\) lies in every
\(K_i\cap t_i{\rm Stab}(\sigma_0)t_i^{-1}\) along the subsequence, and it acts
on the corresponding conjugates of \(E_\sigma\) by right multiplication. Every
limit of elements of these cosets lies in \(Q(F)\). Indeed, in the frame of
\(\sigma_0\) their stabilizer is compact modulo \(A(F)\); the valuations of
rational characters are bounded on the original coset and unchanged by
conjugation, and their restrictions span the rational characters of \(A\), so
the elements in the fixed frame stay in a compact set. This forces all
expanding entries to tend to zero in the frame of the apartment.

For every such limit \(y\), the function \(z\mapsto D_0(yz)\) on \(Q\) is
nonzero, because \(Q\) contains a geometric maximal torus; by openness, the
same holds on the compact closure of a late tail of the cosets. On \(B_0\) the
sublevel estimate is uniform over this compact set of parameters. Indeed,
near each parameter, in analytic coordinates, some Taylor coefficient of some
order \(m\) along a line is nonzero, because every open subset of the smooth
connected group over the infinite field is dense. Shrink and rescale a box so
that this coefficient is bounded below and dominates all higher
coefficients. For \(m>0\), the divided difference of order \(m\) at any \(m+1\)
distinct points of the sublevel set on a line has the same absolute value, so
by interpolation two of the points are at distance \(O(q^{-n/m})\); hence at most
\(m\) balls of this radius cover the sublevel set on each line. The case
\(m=0\) is immediate. Integrate over the lines and use a finite cover by
boxes. Averaging each coset on the right over \(B_0\) now proves
\eqref{pi:stable-action-6} on a tail of the subsequence, contradicting the
choice of the sequence.

\emph{Step 4: counting faces.} Each \(K\)-orbit of faces in the finite complex
contributes at most the volume \({\rm vol}(K)\) of the total stabilizer times
the bound \eqref{pi:stable-action-6}. There are polynomially many such orbits
within the radius \(O(1+n)\), by counting in an apartment for a special
stabilizer and passing to its intersection with \(K\), which has finite index.
This proves \eqref{pi:stable-action-5}.
\end{proof}

Now let \(G\) be semisimple. The elliptic inner product of two class functions
is computed by the Weyl integration formula on the elliptic set, with the
probability measure on each elliptic torus, and we may use the strongly
regular elliptic locus. Indeed, in the regular part of a torus the
complement of the strongly regular locus is contained in the finite union
of the fixed loci of the nonidentity Weyl elements; each is a proper closed
subset and has measure zero, by local coordinates on the torus. In the untwisted
case the proofs of Proposition~\ref{pi:elliptic-tests-prop1}(i)--(iii) in
\S\S\ref{pi:elliptic-tests-s1}--\ref{pi:elliptic-tests-s2} apply on this
locus to every semisimple group, with oriented cells and their setwise
compact stabilizers, the split direction of a proper Levi subgroup and exact
unipotent coinvariants; for a product of irreducible buildings one uses
products of cells, with the orientation action. The visibility argument of
Proposition~\ref{pi:elliptic-tests-prop2} needs in addition that \(G\) be
simply connected.

\begin{proposition}[Elliptic orthogonality]\label{pi:elliptic-orthogonality}
The characters of the irreducible unitary discrete series of \(G(F)\) are
orthonormal for the elliptic inner product, and \(\langle \Theta_Y,
\Theta_X\rangle_{\rm ell}={\rm EP}(X,Y)\) for discrete series \(X\) and \(Y\).
In particular a finite combination of discrete series is determined by the
restriction of its character to the regular elliptic set.
\end{proposition}

\begin{proof}
The Euler--Poincaré function \(e_X\) of \S\ref{pi:elliptic-tests-s1} is a
finite sum of functions supported on compact face stabilizers, so
Lemma~\ref{pi:compact-cutoff} applies to it. Hence \({\rm EP}(X,Y)={\rm
tr}\,Y(e_X)\) is the limit of \({\rm tr}\,Y(e_X{\bf1}_{|D_0|>q^{-n}})\). On
the compact regular set \(\operatorname{supp}(e_X)\cap\{|D_0|>q^{-n}\}\), use
the locally constant character of \(Y\) on the regular semisimple locus (only this local regularity is needed,
as in \cite[\S\S6--7]{piMS1}) and the Weyl integration formula. The
nonelliptic terms vanish, and the elliptic orbital integrals of \(e_X\) are
\(\overline{\Theta_X}\), by Proposition~\ref{pi:elliptic-tests-prop1}. For
\(Y=X\), monotone convergence gives the full elliptic square integral of
\(\Theta_X\), since the omitted zero set of \(D_0\) in the regular tori has
measure zero; it equals \({\rm EP}(X,X)\). For \(X\ne Y\) the integrals
converge absolutely by the Cauchy--Schwarz inequality, and the limit is
\({\rm EP}(X,Y)\). Finally \({\rm EP}(X,Y)\) is \(1\) if \(X\cong Y\) and \(0\)
otherwise, by \cite[Theorem 3 and \S7, (85)]{piOS1}: here the inducing group
is the whole group, its unramified tangent space is zero, and different unitary
discrete supports are orthogonal. This computation of \(\operatorname{Ext}\)
groups is valid in every characteristic. Since \(D_0\) vanishes off the
strongly regular locus, the same argument shows that the restriction of the
character to the strongly regular elliptic set already determines a finite
combination of discrete series.
\end{proof}

\subsubsection{A fixed elliptic torus}\label{pi:elliptic-decay-s4}

Let \(F=\mathbb F_q((t))\), and let \(G/F\) be a simply connected
semisimple group, any form, of absolute rank \(n\). Fix a Haar measure, a
smooth parahoric subgroup and its principal congruence subgroups \(K_j\). For
an irreducible representation \(\pi\), let \(m+1\) be the least positive index
with \(\pi^{K_{m+1}}\ne0\); we call \(m\) the \emph{level} of \(\pi\).

\begin{theorem}\label{pi:elliptic-decay-result1}
For every compact open subset \(C\) of the regular elliptic set there is a
constant \(A_C\) such that every irreducible complex supercuspidal
representation \(\pi\) satisfies
\[
\int_C|\Theta_\pi|^2\,dg\le A_C.
\]
At each fixed regular elliptic element $\gamma$,
\begin{equation}\label{pi:elliptic-decay-1}
|\Theta_\pi(\gamma)|\ll_\gamma q^{nm/2}.
\end{equation}
\end{theorem}

\begin{proof}
First, Proposition~\ref{pi:elliptic-orthogonality} applies to \(\pi\). For
a nonzero smooth vector \(\ell_0\) of the smooth dual, the form
\[
 (v,w)=\int_{G(F)}\ell_0(\pi(g)v)\,
                \overline{\ell_0(\pi(g)w)}\,dg
\]
converges, because the matrix coefficients of a supercuspidal representation
are compactly supported modulo the center, which is finite. It is invariant
and nonzero, hence positive definite by irreducibility; so \(\pi\) is a
unitary discrete series.

A compact subset of the regular elliptic set is covered by finitely many small
conjugation charts: in each, the torus element varies in a compact open subset
of the regular locus of its torus, and the conjugator in a fixed compact
transverse box. These are coordinates, since \(1-\operatorname{Ad}\) is
invertible on the root spaces. With the probability measure on the torus and
the quotient Haar measure on the box, the Jacobian is a fixed factor times the
absolute Weyl discriminant. So the integral over each chart is at most the
volume of the box times the order of the rational Weyl group times the
elliptic square norm of \(\Theta_\pi\), which is one by
Proposition~\ref{pi:elliptic-orthogonality}.

Now fix a regular elliptic \(\gamma\) with torus \(T\). The level \(e'\) of
\(\pi\) in the sense of \cite[(33) and Definition 5.7]{piMS1} can be taken
\(\le m+O(1)\). Only one inclusion is needed: at a single fixed vertex,
\(U_x^{(e')}\subset K_{m+1}\) for \(e'\ge m+c\). Indeed, the root subgroups and
the subgroup of the torus that generate \(U_x^{(e')}\) have valuations at least
\(e'+O(1)\) in split coordinates, with the normalized valuation extended to
the splitting field, by (10), (12) and (33) there; the bound for a doubled root
inside the root group of an indivisible root can only be stronger.
Coordinates near the identity over the splitting field and in the chosen
smooth chart differ by a bounded loss of valuation, from their linear terms
and analytic expansions. So every generator lies in \(K_{m+1}\), and
irreducibility gives the generation required.

By \cite[Theorem 7.2(a)]{piMS1} the character is constant on the conjugates of
\(\gamma\) times a neighborhood of precision \(m+c_\gamma\) in the torus, in
splitting coordinates; the constant \(c_\gamma\) absorbs the singular depth,
the fixed displacement in the building and strict inequalities. In the
\(F\)-torus this neighborhood contains an analytic ball of dimension \(n\) and
volume \(\gg_\gamma q^{-nm}\), by the same comparison of coordinates, and
after shrinking it by a fixed amount the discriminant is bounded below on it.
Fix one conjugation chart about \(\gamma\) as above, with compact open image
\(C\), and shrink the ball by a fixed amount, if necessary, so that it lies in
the torus coordinate of the chart; keep the transverse box fixed. The image of
the box times the ball has measure \(\gg_\gamma q^{-nm}\), by the formula for
the Jacobian, and the character is constant on it, equal to
\(\Theta_\pi(\gamma)\). Hence the first assertion gives
\[
 |\Theta_\pi(\gamma)|^2 q^{-nm}\ll_\gamma \int_C|\Theta_\pi|^2\,dg\le A_C .
\]
\end{proof}

\subsubsection{The formal-degree estimate}\label{pi:elliptic-decay-s5}

\begin{proposition}\label{pi:elliptic-decay-prop}
Let \(G\) be \emph{absolutely simple} and simply connected, with \(n\) and the
level \(m\) as in \S\ref{pi:elliptic-decay-s4}. For discrete series \(\pi\),
\begin{equation}\label{pi:elliptic-decay-5}
d_\pi/q^{nm/2}\longrightarrow\infty
\qquad(m\longrightarrow\infty).
\end{equation}
Consequently, on every fixed finite set of regular elliptic elements,
\(\Theta_\pi(\gamma)/d_\pi\to0\) for supercuspidal representations \(\pi\)
leaving every fixed principal level.
\end{proposition}

The second assertion follows from the first and \eqref{pi:elliptic-decay-1}.
The proof of \eqref{pi:elliptic-decay-5} needs no numerical surplus in the
exponent. A small formal degree forces a small type at a fixed deep level;
the character of the abelian quotient of that type is a linear form \(X\) on
the Lie lattice with a small orbit; and a lower bound for the size of
coadjoint orbits, from the rank of the orbit map, gives the contradiction.
The orbit estimate uses two scales and the separation of pairs of points,
rather than losses on successive steps of the filtration; this gives a short
compactness proof in the exceptional case of symplectic groups in
characteristic two.

\begin{proof}[Proof of \eqref{pi:elliptic-decay-5}]
\emph{A small type.} Suppose that \(d_\pi\ll q^{nm/2}\) along a sequence with
\(m\to\infty\). In the split case choose hyperspecial levels; this changes
\(m\) by a bounded amount, since any two fixed smooth charts at the identity are
comparable up to bounded shifts. In general write \(\Lambda\) for the integral
Lie lattice of the chosen model. Fix \(K_c\) deep enough to fix a closed alcove
pointwise. The oriented resolution on the building at any generating level
gives
\[
d_\pi=\sum_\sigma (-1)^{\dim\sigma}
\frac{\dim\pi^{U_\sigma^{(e)}}}
{\operatorname{vol}(M_\sigma)} ,
\]
where the sum runs over the faces \(\sigma\) of that alcove and \(M_\sigma\) is
the stabilizer of \(\sigma\). This is the value at \(1\) of the Euler class,
\cite[Lemma 37, Proposition 38 and Theorem 39]{piMey}; with a finite center one
passes from the measure for a fixed central character to the full group by the
same scaling on both sides. Each numerator is the dimension of a
finite-dimensional representation of \(K_c\). Multiply by
\(\operatorname{vol}(K_c)\operatorname{lcm}_\sigma[M_\sigma:K_c]\): the result is a
positive integer, divisible by the smallest dimension of an irreducible
representation of \(K_c\) occurring in the chain spaces, since all these
dimensions are powers of \(p\). Hence some irreducible representation
\(\lambda\) of \(K_c\) occurring in \(\pi\) satisfies
\begin{equation}\label{pi:elliptic-decay-6}
\dim\lambda\ll q^{nm/2}.
\end{equation}

\emph{A linear form with a small orbit.} Let \(M+1\) be the least index with
\(\lambda\) trivial on \(K_{M+1}\); then \(M\ge m\). Put \(s=\lfloor
M/2\rfloor+1\) and \(L=M+1-s=\lceil M/2\rceil\). Since \(2s>M\), the quotient
\(K_s/K_{M+1}\) is, equivariantly for \(K_c\), the additive group
\(\Lambda/t^L\Lambda\), via tangent coordinates divided by \(t^s\). Take a
character of this quotient occurring in \(\lambda\) and nontrivial at level
\(M\). Via the coefficient of \(t^{L-1}\) and a fixed nontrivial additive
character of \(\mathbb F_q\), it is given by a primitive \(X\in\Lambda^*\) modulo
\(t^L\). The whole \(K_c\)-orbit of this character occurs in \(\lambda\), so the
size of the orbit is bounded by \eqref{pi:elliptic-decay-6}. Pass to a
subsequence on which \(X\) converges to a primitive \(X_\infty\).

\emph{The two ranks.} Write \(\mathfrak g=\operatorname{Lie}G\) and \(W=[\mathfrak
g,\mathfrak g]^\perp\). For \(X\notin W\) the differential of the coadjoint orbit
map has rank at least \(2n\); outside type \(C\) only the strict inequality
\(>n\) is needed. To verify this, consider over the algebraic closure the
alternating form \(X([Y,Z])\) on the Lie algebra. If the locus of rank below
\(2n\) in the projectivized dual of the derived Lie algebra were nonempty, it
would contain a Borel-fixed line, by the Borel fixed point theorem, and this
line is an eigenline of the torus. For a root coordinate, each unordered pair
of roots with sum the given root and nonzero bracket contributes two to the
rank; these pairs are disjoint, and the differential of the root adds two more
if it is nonzero. The structure constants are the root-string constants, of
absolute value one plus the length of the string in the negative direction.

\begin{itemize}
\item In a simply laced system of rank at least two, move the root to a
simple root \(\alpha_1\). For each other node, the sum of the simple roots
along the path from \(\alpha_1\) to that node, and the negative of the same sum
with \(\alpha_1\) removed, form a pair with constant one; and a single bond
gives a nonzero differential. For \(A_1\) use the differential, away from
characteristic two.
\item In \(B_n\), \(n\ge3\), use the long subsystem \(D_n\) for long roots; for
the short root \(e_1\), the \(2(n-1)\) pairs \(e_1\pm e_i,\mp e_i\) have constant
one. In \(C_n\), a long root \(2e_1\) has the \(n-1\) pairs
\(e_1+e_i,e_1-e_i\) with constant two, and a nonzero differential away from
characteristic two. For a short root \(e_1+e_2\) use the \(2(n-2)\) pairs through
the other indices and two pairs consisting of a long root and a difference,
all with constant one. Treat \(B_2\) as \(C_2\).
\item For \(F_4\) use the long subsystem \(D_4\), and at a short root the six
signed pairs of the computation for \(B_4\). For \(G_2\) the long subsystem
\(A_2\) gives the bound; at the short simple root \(\alpha\) use the pair
\(\alpha+\beta,-\beta\), with \(\beta\) the long neighbor, and the nonzero
differential.
\end{itemize}

All simple coroot directions are brackets, and they span the Lie algebra of
the torus because the group is simply connected. The computations above show
that the derived algebra contains every root direction except the long ones
for \(C_n\) in characteristic two, including \(C_1=A_1\), and by the same
constants no nonzero bracket lands in those missing directions. At weight zero,
a Borel-fixed linear form on the derived algebra annihilates the coroot of
every positive root whose opposite root line lies in that algebra, as one sees
by letting the unipotent radical act on the opposite line. This kills the
linear form, except possibly for \(C_n\) in characteristic two; there the short
coroots force equal values on all long coroots, and a nonzero common value
gives rank at least \(2n\) on the pairs of opposite long roots. This proves the
bound on the rank, and shows that \(W\ne0\) only for \(C_n\) in characteristic
two.

In this exceptional case, let \(X^0\in W\) be nonzero. Under the formal group
coordinates \(z\) at the identity the first nonzero change of \(X^0\) is
quadratic, of the form \(Q_{X^0}(z)\), and linear over \(F^2\) in the
\emph{squared} coordinates. Its rank over \(F^2\), with the target regarded over
\(F^2\), is at least \(2n\); it is \(4n-1\) unless the group is split and the
linear form corresponds to a scalar multiple of a single square.

Indeed, pass to a finite separable Galois splitting field \(E\). The basis
\(1,t\) over the squares remains a basis, so extension from \(F^2\) to \(E^2\)
does not change the rank. In the symplectic model a linear form on the Lie
algebra is a quadratic form in a vector \(u\), obtained by evaluating on
\(y\mapsto\omega(u,y)u\); this identifies the dual with the diagonal and
off-diagonal entries of a symmetric matrix, also integrally for the split
hyperspecial model, and by the description of the roots the annihilator \(W\)
consists exactly of the forms with zero polar form. Write such a form as
\(l_1^2+t l_2^2\) with linear forms \(l_1,l_2\) over \(E\). Its quadratic change in
the tangent direction \(Y\) is
\[
(l_1Y)^2+t(l_2Y)^2 ,
\]
and the two components cannot cancel over the subfield of squares.
Prescribing one nonzero row on the symplectic Lie algebra has rank \(2n\), and
prescribing two independent rows has rank \(4n-1\), since in the coordinates of
symmetric matrices the two columns share one entry. Changes of higher order do
not affect this quadratic term.

If \(l_1\) and \(l_2\) are dependent, there is a unique underlying projective
line of forms. The group has no diagram twist, and its descent is given by
projective symplectic similitudes; lift them to similitudes over \(E\) by
Hilbert's Theorem 90 for scalars. The line is stable under the semilinear
descent, because a similitude transforms the quadratic form by substitution
up to a scalar. Rescale each lift so that it fixes one generator exactly; the
scalar discrepancy of any product must fix this generator, so it is one. This
gives a cocycle of similitudes, whose class is trivial by Hilbert's Theorem 90
for the multiplier and the existence of symplectic bases for descended
nondegenerate alternating forms. So the group is split, and in a split model
the unique line is defined over \(F\) (or decompose directly over \(F^2\)).

\emph{Counting separated cosets.} Use integral formal coordinates at the
identity with respect to a basis of \(\Lambda\); for \(j\) large the subgroup
\(K_j\) is the box \(t^j\Lambda\). If two such coordinate vectors have difference
\(z\), the coordinate of the quotient \(g'^{-1}g\) is
\[
z+O(t^j z),
\]
meaning a gain in valuation of at least \(j\) over the minimum valuation of the
entries of \(z\); this follows by subtracting the specialization of the integral
formal group law at equal inputs. Increase the fixed starting depth as needed.
For a family of integral linear maps with some minor of size \(d\) of valuation
at most \(b\), restrict to the corresponding \(d\) input coordinates: a difference
of minimum valuation \(j'\) then has image of minimum valuation at most
\(j'+b\), by the adjugate. For the quadratic map with independent squared
columns, separate each output in the basis \(1,t\) over \(F^2\) and argue in the
same way over the subfield of squares; the upper bound becomes \(2j'+b\) for a
fixed larger \(b\). These estimates survive the above errors in the quotients
if the starting depth exceeds \(b+1\), and all constants can be fixed along a
convergent sequence whose limit has the chosen minor nonzero.

If \(X_\infty\notin W\), the linear term separates representatives in \(2n\)
input coordinates from a fixed depth up to depth \(L-b-1\), since the higher
terms have valuation at least \(2j'\). So the orbit has size at least
\(q^{2nL-O(1)}\), which contradicts \eqref{pi:elliptic-decay-6}. Hence
\(X_\infty\in W\). Split the lattice by a complement of \(W\cap\Lambda^*\) and write
\[
X=X^0+t^h X^1 \pmod {t^L},
\]
with \(X^1\) primitive in the complement if \(h<L\); otherwise put \(h=L\) and
omit the linear term. Then \(h\to\infty\). Let \(d_2\) be the quadratic rank at
\(X_\infty\). The quadratic minor for \(X^0\) has uniformly bounded valuation;
likewise, the lower bound \(2n\) for the rank of the linear term of every
possible \(X^1\) gives a uniform bound for a minor, by compactness of the
primitive vectors of the complement, although the chosen columns may depend
on \(X^1\).

Write \(S_X\) for the stabilizer of \(X\) modulo \(t^L\) in \(K_c\). Fix a large
integer \(b'\), and consider a difference of minimum valuation \(j'\) in the
chosen quadratic coordinates, with
\[
b'\le j'<\min(h,L/2)-b'.
\]
The quadratic change has minimum valuation at most \(2j'+b<L\), the term coming
from the complement has valuation at least \(h+j'\), and the terms of order
three have valuation at least \(3j'\); so they cannot cancel the detected change.
A box of representatives in these \(d_2\) coordinates therefore gives distinct
cosets, even modulo \(S_X K_{h+b'}\). Indeed, a perturbation on the right at depth
\(h+b'\) changes the image of \(X\) only at precision at least
\(\min(2h+2b',2h+b')\), strictly beyond the detected change: if \(g'^{-1}g=s_0 g_0\)
with \(s_0\in S_X\) and \(g_0\in K_{h+b'}\), then \(s_0\) preserves the lattice and
fixes \(X\) modulo \(t^L\), which contradicts the change. (The product of
subgroups is defined since \(K_{h+b'}\) is normal in \(K_c\).)

Inside \(K_{h+b'}\), use the \(2n\) linear columns of \(X^1\) for differences with
\[
h+b'\le j'< L-h-b'.
\]
Here the linear change is detected at depth \(h+j'+b<L\), before the quadratic
terms, and this gives distinct cosets modulo \(S_X\cap K_{h+b'}\). Empty ranges
give the trivial estimate. The two sets of representatives are counted in
successive quotients: since \(K_{h+b'}\) is normal in \(K_c\),
\[
 [K_c:S_X]=[K_c:S_X K_{h+b'}]\,
           [K_{h+b'}:S_X\cap K_{h+b'}],
\]
and the quadratic coordinates bound the first index from below, the linear
ones the second. Taking logarithms gives
\begin{equation}\label{pi:elliptic-decay-7}
\log_q[K_c:S_X]\ \ge\
d_2\min(h,L/2)+2n\max(L-2h,0)-O(1).
\end{equation}
Up to a bounded loss the right side is \(2nL+(d_2-4n)h\) for \(h\le L/2\) and
\(d_2L/2\) for \(h\ge L/2\), so its minimum over \(h\) is \(d_2L/2\). By the
rank computation above, \(d_2\) is \(4n-1\) or \(2n\). For \(d_2=4n-1\) the
minimum is \((2n-\tfrac12)L\), which contradicts \eqref{pi:elliptic-decay-6};
for \(d_2=2n\) it is \(nL\). Hence \(M-m=O(1)\), the group is split symplectic
in characteristic two, and \(X_\infty\) is a scalar times a single square.

\emph{The remaining case.} Make a fixed integral symplectic change of basis
after which \(X_\infty\) is a multiple of the coordinate dual to a single long
root: take a primitive generator of the line of forms and complete it to a
symplectic basis. This preserves the chosen levels. For any \emph{fixed}
positive integer \(j\), eventually \(X\equiv X_\infty\bmod t^{4j}\). Then a
vector of \(\pi\) in the isotypic space of this character is fixed by all torus
and root coordinates at depth \(M+1-4j\), except the single long root, and by
that one at depth \(M+1\); for large \(M\) these depths lie in the abelian range.
Translate the vector by the cocharacter of that symplectic coordinate by
\(j\), with the sign that lowers the exceptional threshold by \(2j\). Every other
threshold rises by at most \(2j\), so the translated vector is fixed by
\(K_{M+1-2j}\), by the decomposition of the principal congruence subgroup into
root and torus parts. Choosing \(2j\) larger than the fixed upper bound for
\(M-m\) contradicts the minimality of \(m\). This proves
\eqref{pi:elliptic-decay-5}.
\end{proof}
\space
\subsection{A common level for bounded ramification breaks}\label{pi:finite-fibres}

We use the Fargues--Scholze assignment with complex coefficients, through a
fixed isomorphism \(\overline{\mathbb Q}_\ell\cong\mathbb C\) and a compatible
square root of \(q\).

\begin{theorem}\label{pi:breaks}
Let \(H\) be a connected reductive group over a local function field \(F\).
Fix a faithful algebraic representation of \({}^LH\), in the sense of
\S\ref{pi:three} (the Weil group projected to a finite quotient through
which the pinned action factors), and an upper bound for the positive upper-numbering
ramification breaks of semisimple parameters in this representation.
\begin{enumerate}[(i)]
\item All smooth irreducible representations of \(H(F)\) whose
Fargues--Scholze parameter satisfies this bound have nonzero invariants
under \emph{one common compact open subgroup} of \(H(F)\), and they belong to
finitely many Bernstein components.
\item Every semisimple parameter is the Fargues--Scholze parameter of only
finitely many irreducible representations.
\end{enumerate}
\end{theorem}

The proof rests on a single identity of trace formulas, with
Euler--Poincaré functions fixed at the auxiliary places, together with
\eqref{pi:elliptic-decay-1} and \eqref{pi:elliptic-decay-5}
(\S\ref{pi:elliptic-decay}). The global group and the levels away from the
varying local representation are fixed.

The results on the Fargues--Scholze assignment used here are \cite[Theorem I.9.6 and
\S~IX.6]{iiaFS}, the usual spherical computation at good places, V.~Lafforgue's
decomposition of cusp forms as recalled in
\S\ref{pi:discrete-globalization-s3}, and the
local-global compatibility of cuspidal representations, \cite[Theorems
6.15--6.16]{iiaLHold} together with \cite[Corollary 5.12 and Remark
5.13(2)]{iiaLH}, applied to generalized eigenspaces of the excursion
operators as in \S\ref{pi:discrete-globalization-s3}. In
\S\S\ref{pi:finite-fibres-s1}--\ref{pi:finite-fibres-s2} the global group is
simply connected, so the sum over \(\ker^1(K,G)\) has just one term, by
\cite[Theorem 5.1.1(i)]{Conrad}. In the general argument of
\S\ref{pi:discrete-globalization-s3} we use the operator equality on the
entire sum. We use the Bernstein theory of smooth
representations with complex coefficients recalled in
\S\ref{pi:discrete-globalization-s2}, in particular the finiteness of the
Bernstein components meeting a fixed level and the finite generation of a
projective generator of a component, together with the finite length of
parabolic induction.

\subsubsection{A trace formula with only the identity term}\label{pi:finite-fibres-s1}

Let \(G/K\) be an absolutely simple simply connected group over a global
function field, and write \(r=\operatorname{rank}_K G\). Take \(l>r\) distinct
split places, and at each of them fix an alcove and the function
\[
E=\sum_{\emptyset\ne \sigma\ \text{face of the closed alcove}}
(-1)^{\dim\sigma}\,1_{J_\sigma}/\operatorname{vol}(J_\sigma),
\]
where \(J_\sigma\) is the stabilizer of \(\sigma\), which fixes it pointwise.
Since the group is simply connected, one face of each type suffices. At
split places of sufficiently large residue cardinality \(E(1)\ne0\): in units
of the reciprocal Iwahori volume, the alcove contributes its sign, while every
proper face contributes at most \(1/(q_v+1)\) in absolute value, by the
rank-one quotient of a panel.

\begin{lemma}\label{pi:finite-fibres-lemma}
Let \(f\) be the product of these functions \(E\) at the \(l\) places with
any compactly supported smooth function at the other places. Suppose that
the integral kernel \(\mathbb K_f(x,y)=\sum_{\gamma\in G(K)}f(x^{-1}\gamma y)\)
is integrable on the diagonal, and that every rational element with an adelic
conjugate in the support of \(f\) is unipotent. Then
\begin{equation}\label{pi:finite-fibres-1}
\int_Y\sum_{\gamma\in G(K)} f(g^{-1}\gamma g)\,dg
=\operatorname{vol}(Y) f(1),
\qquad Y=G(K)\backslash G(\mathbb A_K).
\end{equation}
\end{lemma}

The cutoff below is applied to the full diagonal kernel. The idea of the proof
is that every nonidentity unipotent element fixes, at each of the \(l\) places, a canonical
direction at infinity of the building; pairing faces along this direction
makes the alternating sums of the functions \(E\) cancel to order \(R^{-1}\) at
each place, against a cutoff at height \(R\) with controlled differences, while
the integrated absolute count of contributing rational elements on the
enlarged cutoff region is bounded by a constant times \(R^r\).

\paragraph{A cutoff with controlled mixed differences.}
We use the reduction theory of \eqref{pi:discrete-globalization-2}:
representatives have the form \(a_\lambda\kappa\), with \(\lambda\) in the dominant
integral cone of a maximal rational split torus, supported at one place, and
\(\kappa\) in a fixed compact subset of the adelic group. Fix a faithful
representation in \(\mathrm{SL}_d\) and a rational weight basis for this torus.
For \(0<i<d\) let \(\mu_i(g)\) be the largest degree of the saturated subbundle of
a rational \(i\)-plane in the lattice bundle defined by \(g\), and put
\(\mu_0=\mu_d=0\). These functions are invariant on the left under rational
points, and on the right under a fixed compact open subgroup \(K_0\) of product
form preserving the lattices. Any fixed compact modification on the right
changes every degree of a plane by a bounded amount, uniformly in \(g\) and in
the plane, as one sees by sandwiching the lattices between scalar multiples
and taking determinants on the intersection. At \(a_\lambda\) the bundle is a
sum of lines; if their degrees in descending order are \(b_1,\ldots,b_d\),
then the maximum is \(\sum_{j\le i}b_j\), by considering the exterior power. So
at every \(g\) the maximum is finite and attained, by integrality and the
bounded comparison.

Put \(y_i=i(d-i)\), choose \(0<\epsilon<1/4\), and take smooth functions
\(\chi_i\) with values in \([0,1]\), equal to one up to \(y_i-\epsilon\) and to
zero from \(y_i+\epsilon\) on. Put
\[
D_R(g)=\prod_{0<i<d}\chi_i(\mu_i(g)/R),\qquad R\ge1.
\]
It tends to one pointwise as \(R\to\infty\). Its support, enlarged by any fixed
compact modifications on the right, lies over \(O((1+R)^r)\) double cosets
modulo \(K_0\). Indeed, the bounds on the first and the last maximum bound
the largest line degree and minus the smallest one by \(O(R+1)\); since the
weights span the split characters over \(\mathbb Q\), this leaves at most
\(O((1+R)^r)\) values of \(\lambda\), each with a bounded list of right factors
modulo \(K_0\). For any fixed compact subset \(C\) of the adelic group, the
integral over this enlarged region of \(\sum_{\gamma\in
G(K)}1_C(g^{-1}\gamma g)\) is also \(O_C((1+R)^r)\): at a double coset represented
by \(z\), cover \(K_0 C K_0\) by a bounded number of cosets of \(K_0\); the number
of rational points in each conjugated coset is at most \(|G(K)\cap zK_0
z^{-1}|\), which cancels against the denominator of the volume of the double
coset.

For modifications \(h_1,\dots,h_l\) in fixed compact sets at distinct places,
the mixed difference of order \(l\) satisfies
\begin{equation}\label{pi:finite-fibres-2}
\left|\sum_{A\subset\{1,\ldots,l\}}(-1)^{|A|}
D_R\left(g\prod_{j\in A} h_j\right)\right|
\ll R^{-l}.
\end{equation}
For bounded \(R\) this is clear, and if all the values vanish there is nothing
to prove. At any index \(i\) at which the factor \(\chi_i\) is not identically
one on the cube, the corresponding maximum at \(a_\lambda\) is at least
\((y_i-\epsilon)R-O(1)\), and the two adjacent maxima are at most
\((y_{i\pm1}+\epsilon)R+O(1)\); hence
\[
b_i-b_{i+1}\ge (2-4\epsilon)R-O(1).
\]
For large \(R\) this forces the same maximizing plane at all vertices of the
cube: at \(a_\lambda\) any other plane has a nonzero exterior projection to a
summand of degree at least this gap \emph{below} the top degree, while the
degrees of planes change only by bounded amounts. The changes of degree of the
one maximizing plane add over the distinct places. So the arguments of the
nonconstant factors of the product change by additive increments \(O(1/R)\),
and the other factors are one; integrating the mixed derivative proves
\eqref{pi:finite-fibres-2}.

\paragraph{The fixed faces.}
Let \(\gamma\ne1\) be unipotent. At each of the \(l\) places there is a direction
at infinity fixed by the whole centralizer of \(\gamma\) and chosen
equivariantly. Indeed, \([K_v:K_v^p]=p\) at each place, by the description
of \(K_v\) as a field of Laurent series, and the group is semisimple and
simply connected; so Gille's theorem \cite[Théorème 2, p.~1127]{piGil2},
applied over \(K_v\) to the cyclic subgroup generated by \(\gamma\), puts
\(\gamma\) in the unipotent radical of a rational parabolic subgroup. This
parabolic subgroup is proper, since \(\gamma\ne1\) and a reductive group has
trivial unipotent radical. For a unit
direction in the spherical building, take the minimum weight of the nonzero
components of \(\gamma-1\) in the endomorphisms of a faithful representation,
for conjugation by the direction with the sign that contracts the radical.
This depends only on the direction, since the parabolic subgroup preserves the
associated filtration. It has a positive maximum, which is attained since,
after identifying the spheres of the apartments, there are finitely many
subsets of weights. Two distinct maximizing directions lie in a common
apartment; they cannot be antipodal, and normalizing their midpoint strictly
increases the minimum, which is impossible. The unique maximizer is the
required direction.

From an interior point of a fixed face \(\tau\), move a small positive
distance along the ray toward this direction. The open face \(F(\tau)\) so
reached is fixed, contains \(\tau\) in its closure, and does not depend on the
interior point; one computes in an apartment containing the face and a sector
toward the direction, using the apartment axiom for a subsector, and the ray
is unique. At a face \(F_0\) in the image, the direction is tangent to the span
of \(F_0\) and the derivatives of the barycentric coordinates sum to zero, so
the set of vertices with positive derivative is nonempty and proper. The
inverse image of \(F_0\) consists exactly of the faces obtained by deleting
\emph{any subset} of those vertices from \(F_0\), since precisely the
coordinates of the omitted vertices must become strictly positive at once.
These subfaces lie in the same apartment as \(F_0\). The stabilizers in the
centralizer of all faces in this list agree: the stabilizer of a subface
preserves the top face by equivariance, and conversely the action preserves
types and so fixes every subface. Pair the faces of the list by adding or
removing one fixed vertex of positive derivative.

\paragraph{The truncated orbital computation.}
First multiply the sum over nonidentity elements by \(D_R\); then all integrals
are absolutely convergent. Keep only the unipotent elements before expanding
the functions \(E\). Let \(S\) be the set of the \(l\) places of the functions
\(E\), and choose a compact open subgroup \(U^S\subset K_0^S\) away from \(S\) under
which the factor \(f^S\) of \(f\) away from \(S\) is bi-invariant. In the
expansion, group the terms by rational orbits of the data
\[
(\gamma,g^S U^S,(\tau_w)_{w\in S}),
\]
where each face \(\tau_w\) is fixed by the component \(\gamma_w\). For a
representative the contribution is
\[
\frac{\operatorname{vol}(U^S)}{|\operatorname{Stab}|}
f^S((g^S)^{-1}\gamma g^S)\,
(-1)^{\sum_w\dim\tau_w}\ \overline D_R ,
\]
where \(\overline D_R\) is the average of \(D_R\) for the product of the
probability measures on the local transporter cosets from the standard faces
to the given ones and on the coset away from \(S\). To see this, divide first
by the product of the compact stabilizers and of \(U^S\), and then apply the
orbit-stabilizer formula to the finite rational list over each
representative; the volumes of the local subgroups cancel the denominators of
the functions \(E\).

Now replace all local faces by their top faces \(F(\tau_w)\). Over each orbit of
top data, the list of preimages is the product of the lists at the single
places, with identical stabilizers, since the stabilizer of the top face acts
trivially on its subfaces. Representatives of paired transporter cosets
differ on the right by elements of a fixed compact set, since a common
transporter of the top face also transports each subface. So, for any
choice of representatives in the paired cosets, the signed sum is a bounded
number of mixed differences \eqref{pi:finite-fibres-2}, and integrating gives
\(O(R^{-l})\) times the common unsigned weight. Only top data with a nonzero
truncated value somewhere are needed, and all their representative cosets lie
in a fixed compact enlargement of the support of the cutoff. The sum of the
absolute weights is bounded by the count of rational points above, with the
absolute value of the factor away from \(S\) and the finite union of compact
stabilizers of faces at \(S\); this follows from the same coset formula for the
top data, with all representatives allowed in the enlarged region. Hence the
truncated integral over nonidentity elements is \(O_f(R^{-l}(1+R)^r)\), which
tends to zero since \(l>r\). Dominated convergence, on the \emph{whole}
diagonal (integrable by assumption) and for the identity term, proves
\eqref{pi:finite-fibres-1}.

\subsubsection{The trace relation for supercuspidal representations}\label{pi:finite-fibres-s2}

We prove Theorem~\ref{pi:breaks}(i) for supercuspidal representations when
\(H\) is absolutely simple and simply connected. Realize \(H\) as the
completion \(G/K\) at a place \(v\) with \(K_v=F\) of a global group, by
\cite[Lemma 3.2 and its proof]{piGL}, and take enough distinct split
auxiliary places, by Chebotarev's theorem. Let \(\pi\) be a supercuspidal
representation of \(H(F)\) satisfying the bound.

At \(v\) use the untwisted Euler--Poincaré function \(e_\pi\) of \(\pi\)
(\S\ref{pi:elliptic-tests-s1}). Its support lies in the union of the compact
stabilizers of the faces of one alcove, independently of the level of \(\pi\).
Its value at \(1\) is \(d_\pi\), and its trace on an irreducible representation
\(\sigma\) is \(1\) if \(\sigma\simeq\pi\) and \(0\) otherwise, since the
supercuspidal representation is projective. We use this function, and not
a compact idempotent of \(\pi\), because its support lies in a fixed finite
union of compact subgroups whatever the level of \(\pi\); this gives one
compact region for the positive powers below. At a regular semisimple
element its orbital integral vanishes if the element is not elliptic, and
equals \(\overline{\Theta_\pi}\) at elliptic elements, with the probability
measure on the centralizer, by Proposition~\ref{pi:elliptic-tests-prop1}.

Use \(l>r\) split places of large residue cardinality with the functions \(E\)
of \eqref{pi:finite-fibres-1}. At a further split place \(w\) take a rank-one
matrix coefficient of a fixed supercuspidal \(\tau\), supported in a compact
subgroup and normalized as an idempotent. To see that it exists, take an
affine generic character of the pro-unipotent radical of an Iwahori subgroup,
as in the proof of Proposition~\ref{pi:elliptic-tests-prop2}. Any intertwiner
between Iwahori conjugates fixes the point at which all simple affine roots
take the same positive value. Indeed, in an apartment through the two points,
the gradients of the simple affine roots take both signs on any nonzero
displacement; a direction of strictly positive change gives a root subgroup on
which the starting character is nontrivial and which at the other point lies
deeper than the first step of the common filtration. The fixer of that point
is the Iwahori subgroup, since the group is simply connected. So an
irreducible representation of the Iwahori subgroup lying over this character
intertwines only inside the Iwahori subgroup, and its compact induction is an
irreducible supercuspidal representation, by compactness of the intertwining
(or by the scalar corner argument applied to a rank-one matrix idempotent). In
particular this function is cuspidal, together with all its translates.

At one split place \(x\) take the characteristic function of an Iwahori
subgroup \(I\) of volume one. At a further good place \(z\) take the
characteristic function of a small congruence subgroup which forces the
characteristic polynomial, in a fixed faithful global representation, to
reduce to that of the identity. At all other places take characteristic
functions of compact open subgroups, hyperspecial at the other good places.
For this function every contributing rational element is unipotent: at each
place the local support consists of compact elements, so the coefficients of
the characteristic polynomial are integral everywhere and hence constant, and
reduction at \(z\) shows that they are those of the identity. By unfolding, the
factor at \(w\) makes the integral kernel cuspidal, of finite rank at each of
the levels in question, so its trace is the integral over the diagonal, as in
\S\ref{pi:discrete-globalization-s1}. With the characteristic function of \(I\)
at \(x\), \eqref{pi:finite-fibres-1} therefore gives \emph{exactly} \(c\,d_\pi\)
for the trace, with a fixed constant \(c\ne0\), possibly negative.

\paragraph{A uniform polynomial at \(x\).}
At the fixed levels away from \(v\), consider only the cuspidal automorphic
representations whose component at \(v\) satisfies the given bound and whose
component at \(w\) is \(\tau\). By V.~Lafforgue's decomposition
(\S\ref{pi:discrete-globalization-s3}) and the local-global compatibility
recalled above, each of them has a Langlands parameter whose
Frobenius values at the good places are its Satake parameters and whose
local semisimplifications are the Fargues--Scholze parameters of its local
components; it suffices to treat one character of the excursion algebra on
the multiplicity space. Compose with a faithful representation of the dual
group extended by its global finite pinned action, of fixed dimension. At
\(v\) the wild ramification subgroups act trivially beyond the given bound,
after increasing it for the fixed outer action if necessary. At every other
place that is not good, the \emph{fixed level} meets only finitely many Bernstein
components, and the same statement for some fixed bound follows there from the
compatibility with parabolic induction and unramified twists. At good places
use the spherical comparison. The Langlands parameter itself, not only its
local semisimplifications, satisfies the same bounds on wild ramification,
because wild inertia has finite image in the representation, and
semisimplification preserves the characters of this finite group and the
dimensions of the invariants of all higher ramification groups.

The resulting lisse sheaves on this one punctured curve therefore have a
common bound for their Swan divisors. By \cite[Theorem 2.1 (Deligne)]{EK},
applied in each rank of the irreducible constituents, there are finitely many
of them up to twists by characters of the constant field. Each twist has only
finitely many possibilities, because an eigenvalue of a fixed Frobenius lift
at \(w\) on the \emph{whole Weil representation} must lie in the fixed list for
\(\tau\), and the degree of \(w\) is positive. Consequently the semisimple
classes at \(x\) form a finite list, since the weights of a faithful
representation separate the points of a torus and there are finitely many ways
to order the eigenvalues. This argument does not need \(x\) to be unramified for
the automorphic representation.

At \(x\) choose the strictly dominant translation \(a=\lambda(\varpi_x)\) outside
the hyperplanes given by the determinants of all proper standard parabolic
subgroups and their Weyl translates, as in the proof of
Proposition~\ref{pi:elliptic-tests-prop2}, and put
\(U=q_x^{-\langle\rho,\lambda\rangle}1_{IaI}\). We claim that its eigenvalues on
all the relevant spaces of Iwahori invariants are nonzero and lie in one
finite list. The powers of \(U\) are the normalized characteristic functions of
the single cosets \(Ia^jI\), and they are invertible, by the Iwahori--Matsumoto
relations \cite[\S7.2, after Lemma 7.2.1]{iiaHKP}. Projection to the
normalized Jacquet module for the positive parabolic subgroup intertwines \(U\) on \(I\)-invariants with \(a\), since the index
of the contracted integral radical is \(q_x^{2\langle\rho,\lambda\rangle}\). The
projection is injective on \(I\)-invariants: a vector killed by it is killed by
the average over some \(a^{-j}N(\mathcal O_x)a^j\), hence by \(U^j\), as one sees
with the positive coset representatives, which is impossible. The nonzero
image lies in the summand of the normalized Jacquet module fixed by
\(T(\mathcal O_x)\), which is a direct summand as a representation of
\(T(F_x)\), by averaging over the units, since the torus is abelian. A simple
quotient of that summand is an unramified character, and it is also a
quotient of the whole Jacquet module. By adjunction the irreducible
representation embeds into the corresponding unramified principal series,
and exactness and the geometric lemma put every exponent of its Jacquet
module in the Weyl orbit of that character. The semisimple parameter at
\(x\) determines this orbit, by the compatibility with normalized
induction. This proves the claim.

Choose a polynomial \(P(Z)=1+\sum_{j>0}p_j Z^j\) vanishing on that finite list.
Put \(P(U)\) at \(x\), the constant term meaning the characteristic function of
\(I\). Then the global trace is zero. Indeed, on the finite-dimensional space of
Iwahori invariants of each contribution selected at \(v\) and \(w\) by the two
fixed functions, all eigenvalues of \(P(U)\) are zero; so \(P(U)\) is nilpotent
there and has trace zero, whatever the sizes of the Jordan blocks of \(U\).

\paragraph{The positive powers.}
For \(j>0\), every element of \(Ia^jI\) is split regular semisimple with valuation
\(j\lambda\) up to the Weyl group, as shown in the proof of
Proposition~\ref{pi:elliptic-tests-prop2}. Hence every contributing rational
element is regular semisimple and elliptic over \(K\): if it lay in a proper
rational parabolic subgroup \(P=M_PN_P\), the character
\(\det(\operatorname{Ad}\mid\operatorname{Lie}N_P)\) would have valuation zero at
all places other than \(x\), by compactness, and nonzero valuation at \(x\), by
the choice of \(\lambda\), contradicting the product formula.

For each of the finitely many powers involved, the support of the geometric
side is bounded independently of \(\pi\): the contributing cosets in \(Y\) stay in
a fixed compact set. To see this with the reduction theory above, suppose
that some \(a_{\lambda_i}\) escape with contributing rational elements
\(\gamma_i\). In the faithful representation with a weight basis, the entries of
\(a_{\lambda_i}^{-1}\gamma_i a_{\lambda_i}\) have fixed bounds on their divisors.
So the permitted degrees of the rational entries before conjugation shift by
the pairings of the weight differences with \(\lambda_i\), times the degree of the
auxiliary place, with the sign determined by \(a_\lambda=\lambda(\varpi^{-1})\).
Pass to a subsequence on which all these pairings are constant or diverge with
fixed signs. Every entry expanded without bound by the conjugation is then
eventually zero, since its permitted degree becomes negative. The difference
of two sufficiently separated cocharacters of the sequence gives a nonzero
rational cocharacter which vanishes on the bounded differences and has the
prescribed other signs; the vanishing entries put the elements in its proper
parabolic subgroup, by the criterion of the weight filtration, which is
impossible. This proves the compactness. By discreteness only finitely many
rational conjugacy classes contribute, and unfolding is absolutely justified;
for instance, choose compact representatives of that compact region and bound
the count there by the finite intersection of the rational points with the
corresponding compact conjugates of the support. Each unfolded class has an
anisotropic rational centralizer, with adelic quotient of finite volume.

Keeping the functions \(E\) throughout, and using the orbital integrals of
\(e_\pi\) at \(v\), the vanishing of the trace with \(P(U)\) therefore reads
\[
0=c\,d_\pi+\sum_{\gamma\in C} a_\gamma
\overline{\Theta_\pi(\gamma)},
\]
for a fixed finite set \(C\) of regular elliptic elements of \(H(F)\) and fixed
coefficients \(a_\gamma\). By Proposition~\ref{pi:elliptic-decay-prop} the level
\(m\) of \(\pi\) is bounded. This proves the common level for the supercuspidal
representations of the absolutely simple simply connected group; there are
finitely many of them, by Bernstein finiteness and the absence of unramified
twists.

\subsubsection{General reductive groups}\label{pi:finite-fibres-s3}

A simply connected semisimple group is a product of restrictions of scalars of
absolutely simple simply connected groups. By \cite[Theorem
I.9.6(vi)--(vii) and Proposition IX.6.3]{iiaFS}, the Fargues--Scholze parameter
for each factor is obtained by restriction to the subgroup of the field and
projection to the corresponding factor of the dual group. A fixed
sufficiently deep upper-numbering ramification subgroup of the smaller Weil
group lies in the original one, by Herbrand's formula, also when the factors
are permuted by wild inertia. The previous result gives one level on every
factor, hence on the product, since a supercuspidal representation
restricts in these coordinates to a tensor product of supercuspidal
representations.

Now let \(H\) be general, let \(M\) be a standard Levi subgroup of \(H\), and let
\((M,\sigma)\) be the supercuspidal support of a representation satisfying the
bound. By \cite[Theorem I.9.6(viii)]{iiaFS} its semisimple parameter is the
image of that of \(\sigma\) in the ambient dual group; since the inclusion of
the Levi subgroup is injective beyond the fixed pinned actions, the parameter
of \(\sigma\) satisfies a uniform bound on wild ramification. Take a
z-extension \(M'\to M\), that is, a central extension by an induced torus with
simply connected derived group \(M'_{\rm der}\). To construct one, take the
central cover of \(M\) by the product of the simply connected cover of its
derived group with its maximal central torus; embed the kernel of this cover,
which is finite of multiplicative type, into an induced torus, by a surjection
from a permutation lattice onto its characters; and divide the product of the
cover with the induced torus by the graph of the embedding, with the inverse
sign. The simply connected derived cover embeds, since the kernel embeds into
the added torus. The map \(M'(F)\to M(F)\) is surjective, by Hilbert's
Theorem 90, and open, by smoothness, so the pullback \(\sigma'\) of \(\sigma\) is
an irreducible supercuspidal representation; the unipotent radicals of
corresponding parabolic subgroups are identified.

We next restrict \(\sigma'\) to \(M'_{\rm der}(F)\), allowing an inseparable
central isogeny. Write \(T=M'/M'_{\rm der}\) and let \(Z'\) be the maximal
central torus of \(M'\). The image of \(M'(F)\to T(F)\) is open, by smoothness,
and its quotient by the image of \(Z'(F)M'_{\rm der}(F)\) is compact. Indeed,
\(Z'\to T\) is an isogeny of tori, so the image contains a multiple of \(T(F)\),
in additive notation, by factoring a multiplication map through the isogeny.
Valuations over a splitting field put \(T(F)\) modulo its maximal compact
subgroup into a lattice of finite rank. The image of \(Z'(F)\) is closed, since
the morphism is finite, and hence has compact quotient; the intermediate open
subgroup coming from \(M'(F)\) is closed as well.

A single smooth vector generating \(\sigma'\) gives finitely many generators of
its restriction to \(M'_{\rm der}(F)\), by this compactness and the central
character. So an irreducible quotient exists, by finite generation; it is
supercuspidal, by right exactness of Jacquet coinvariants and the
identification of the radicals. This quotient splits off, since it is
projective for the semisimple group with finite center, by its compact
idempotent matrix coefficient. The translates of the resulting irreducible
subrepresentation span \(\sigma'\), by irreducibility; they are irreducible for
\(M'_{\rm der}(F)\), by normality, and a finite sum of them suffices, by finite
generation. So the restriction is semisimple of finite length, and every
constituent has the projected parameter, by \cite[Theorem IX.6.1]{iiaFS}. (The
same argument gives a semisimple restriction of finite length to the simply
connected cover of \(M\) itself, since \(\sigma'\) is a pullback.) Applying the
case already proved to \(M'_{\rm der}\) gives one compact open subgroup
\(U_{\rm der}\subset M'_{\rm der}(F)\) with \((\sigma')^{U_{\rm der}}\ne0\).

Choose a compact open subgroup \(U\subset M'(F)\) with \(U\cap M'_{\rm
der}(F)\subset U_{\rm der}\); this is possible since the embedding is closed.
The invariants of \(U\cap M'_{\rm der}(F)\) are \(U\)-stable and nonzero. The
quotient of \(U\) by that intersection is compact abelian and embeds as an open
subgroup of \(T(F)\), so some vector transforms under \(U\) by a smooth
character of this subgroup. Extend its inverse to a smooth character \(\chi\) of
\(T(F)\), using divisibility of the circle group and openness of the subgroup.
Then \(\sigma'\chi\) has nonzero invariants at the fixed level \(U\), hence a
uniform bound on wild ramification, by Bernstein finiteness at \(U\) and the
compatibilities of the Fargues--Scholze assignment. The representation
\(\sigma'\) itself has such a bound, by \cite[Theorem I.9.6(v)]{iiaFS}
applied to \(M'\to M\), which induces an isomorphism of adjoint groups.
By \cite[Theorem I.9.6(i),(ii),(v)]{iiaFS} the two parameters differ by the
cocycle of \(\chi\) with values in the central torus. On one sufficiently deep
ramification subgroup the pinned actions are trivial and both parameters have
trivial coordinates in the dual group; conjugation does not change this
property, and since \(\widehat T\to\widehat {M'}\) is injective, the cocycle of
\(\chi\) is trivial there as well.

Split \(T\) over a fixed finite separable Galois extension. Restriction,
Herbrand's formula and local class field theory for the split torus give a
common principal level for the split torus on which the character composed with
the norm is trivial. The image of this level under the norm contains a
neighborhood of one, since the norm has surjective differential, the trace on
the Lie algebra, for a separable extension; this holds also when \(p\) divides
the degree of the extension. So a fixed smaller open subgroup of \(U\) fixes a
vector of \(\sigma'\) itself, and its projection to \(M(F)\) gives one common
compact open subgroup for \(\sigma\). (For a torus no argument on the derived
group is needed.)

There are only finitely many standard Levi subgroups. Fixed levels on them give
finitely many inertial classes, hence finitely many Bernstein components for
the constituents of the induced representations. A finitely generated
projective generator of each of these components gives a common compact open
subgroup fixing generators, and every irreducible representation in the
component receives a nonzero image of some generator under a map from that
projective. This proves (i) for all the irreducible representations at once.

For (ii), vary only the unramified twist in a fixed supercuspidal inertial
class. Up to a finite isogeny its parameter torus is
\(A=(Z(\widehat M)^{W_F})^\circ\), by the pairing of the valuations of rational
characters with the invariant central torus; equivalently, characters of the
valuation lattice are products of complex powers of rational characters, with
a finite ambiguity in passing to the full lattice. Raise Frobenius to a fixed
power \(d\) that kills the diagram action. In a faithful ambient representation
the multiset of eigenvalues is
\[
\{\lambda_j\,\omega_j(t)^d\}_j,\qquad t\in A,
\]
with fixed nonzero \(\lambda_j\) and the weights \(\omega_j\) of \(A\), because the
invariant central torus commutes with the parameter of the Levi subgroup. A
prescribed ambient parameter fixes this multiset, and each ordering gives only
finitely many \(t\), since the weights separate the points of the torus. For each
such twist the parabolic induction has finite length. This proves (ii) and
completes the proof of Theorem~\ref{pi:breaks}.
\space

\section{Degree zero and stability of the spectral action}\label{pi:open-action}

This section proves the geometric properties of the representations
$F_Wp_\theta$ at a discrete parameter. We first take a quasi-split
semisimple group and a discrete parameter with finite centralizer.
Section~\ref{pi:one-leg} detects the open orbit of the parameter by one
matrix coefficient of a Hecke operator with a single leg, taken between the
two extremal Frobenius eigenlines, and deduces that restriction to the
basic strata is fully faithful on the localized category; its support
theorem, which allows any bounded parameter, is stated for the action of
the orbit coefficients $j_*W$. Section~\ref{pi:discrete-detection} proves
that the localization detects every discrete series with the given
semisimple parameter, and that the $F_WX$ are concentrated in degree zero.
Section~\ref{pi:stable-action} shows that on the quasi-split group the
normalized action of $k[C/Z]$ on the characters of these discrete series is
the arithmetic mean over the rational classes in each strongly regular
elliptic stable class. Section~\ref{pi:central-period} proves concentration
in degree zero at a fixed character of the central lattice, for a discrete
parameter of a reductive group, and compares the regular action with the
one on the simply connected cover.

\subsection{Detection of the localization by one Hecke leg}\label{pi:one-leg}

We begin with a quasi-split semisimple group and a bounded discrete
\(L\)-parameter \(\Phi\) with finite centralizer. The orbit of its
\(\ell\)-adic \(L\)-parameter \(\rho\) in the stack of \(L\)-parameters is
open, and its inclusion \(j:BC\hookrightarrow{\rm Par}_G\) is affine; write
\(\mathcal L\) for the action of \(j_*\mathcal O_{BC}\) on \(D({\rm Bun}_G)\)
(\S\ref{pi:one-leg-s3}). Proposition~\ref{pi:one-leg-ff} shows that
restriction to the basic strata is fully faithful on the image of
\(\mathcal L\). Theorem~\ref{pi:one-leg-result2} allows any connected
reductive group and any bounded \(\Phi\); it concerns the basic restrictions
of \((j_*W)\star Y\), where \(j\) is now the inclusion of the orbit, which
need not be open. Their irreducible subquotients are tempered, and square
integrable modulo center when \(\Phi\) is discrete.

Both proofs use the extremal coefficient of \S\ref{pi:one-leg-s1}: the
coefficient, between the two extremal Frobenius eigenlines, of a power of the
monodromy, on a sufficiently large tensor power at a single leg. It is an
isomorphism on the orbit of \(\Phi\). For a Levi parameter mapping to
\(\theta\), the filtration gives \eqref{pi:one-leg-3} on the side of strictly
positive extremal height. For a parameter that is discrete modulo the center,
the vanishing of \S\ref{pi:one-leg-s2}, with the adjustment for the center in
\S\ref{pi:one-leg-s6}, gives this identity also at height zero. Thus in the
case of a finite centralizer \(\mathcal L\) kills at least one of the two
extensions in \eqref{pi:one-leg-2}, and both if the semisimple parameters do
not match, in that case by invariant functions
(Theorem~\ref{pi:one-leg-result1}). For a general bounded parameter the
support proof tests maps into the object obtained from the framed point, and
uses only the strict inequality to deduce temperedness. We use a
filtration (F) of the Hecke operator applied to an Eisenstein series,
compatible with the Weil action, which we state in \S\ref{pi:one-leg-s3} and
prove directly on the Hecke correspondence in \S\ref{pi:one-leg-s5}.

\subsubsection{The extremal coefficient}\label{pi:one-leg-s1}

Let \(G\) be a quasi-split semisimple group over a local function field with
residue cardinality \(q\), with dual group \(\widehat G\). Put
\(k=\overline{\mathbb Q}_\ell\), \(\ell\ne p\), with a fixed isomorphism to
\(\mathbb C\). Let \(f\) be a geometric Frobenius, of norm \(q^{-1}\), and
\(t_\ell\) a tame logarithm (an \(\ell\)-adic tame character of inertia,
extended to the Weil group) with \(t_\ell(f)=0\). Let \(\Phi=(r,\gamma)\) be an
\(L\)-parameter with bounded Weil part \(r\) and commuting Deligne \({\rm
SL}_2\) \(\gamma\), whose common centralizer \(C\) in \(\widehat G\) is finite.
Write \(h\) for the cocharacter \(t\mapsto\gamma({\rm diag}(t,t^{-1}))\),
\(e=d\gamma(E_{12})\) for the nilpotent, and \(\theta(w)=r(w)h(|w|^{1/2})\) for the
semisimple parameter. The \(\ell\)-adic \(L\)-parameter \(\rho\) of \(\Phi\),
a point of the stack of \(L\)-parameters, is given by \(\rho(f)=\theta(f)\) and
\(\rho(i)=r(i)\exp(t_\ell(i)e)\) for \(i\) in inertia.

Take \(s=f^a\) with \(a>0\), acting trivially on the Dynkin diagram and
centralizing \(r\) on inertia. Fix \(u\) in inertia, in the kernel of \(r\) and
acting trivially on the diagram, with \(t_\ell(u)\ne0\); for example a
sufficiently divisible power of a chosen lift of a tame generator in the
discretized Weil group.

Use the adjoint representation \(\widehat{\mathfrak g}\), with the diagram
action. Grade it by the weights of \(h\), put \(d_i=\dim\widehat{\mathfrak
g}_{\ge i}\), and put
\[
V=\bigotimes_{i\ge1,\ d_i>0}\bigwedge^{d_i}\widehat{\mathfrak g},\qquad
\mathrm{ht}=\sum_{m>0}m^2\dim\widehat{\mathfrak g}_m,\qquad V_n=V^{\otimes n}.
\]
The top and the bottom weight spaces of \(h\) on \(V\) are lines, of weights
\(\mathrm{ht}\) and \(-\mathrm{ht}\). In any torus containing \(h\) their weights
are \(\lambda\) and \(-\lambda\), where
\[
\lambda=\sum_{\alpha(h)>0}\alpha(h)\alpha,\qquad
2\lambda(x)={\rm Tr}_{\widehat{\mathfrak g}}({\rm ad}(dh)\,{\rm ad}(dx)).
\]
Indeed, the top weight line of \(\bigwedge^{d_i}\widehat{\mathfrak g}\) is the
top exterior power of \(\widehat{\mathfrak g}_{\ge i}\), and a root of positive
height \(m\) is counted once for each \(i\le m\), that is, \(m\) times. Write
\(z_+\) and \(z_-\) for the eigenvalues of \(\rho(s)\) on the top and the bottom
line. Their absolute values are \(q^{-a\,\mathrm{ht}/2}\) and
\(q^{a\,\mathrm{ht}/2}\), and, since \(r\) is bounded, each occurs on no other
weight space; the same holds for \(V_n\) and \(z_\pm^n\). The operator
\begin{equation}\label{pi:one-leg-1}
(V_n(\rho(u))-1)^{n\,\mathrm{ht}}
\end{equation}
maps the bottom line isomorphically onto the top line. Indeed, in the
exponential \(V_n(\rho(u))=\exp(t_\ell(u)\,dV_n(e))\) only the leading power of
\(dV_n(e)\) contributes to this entry, and the two lines are the two ends of
the same irreducible string of the Deligne \({\rm SL}_2\). If \(h=0\), the
tensor product is empty, \(V\) is the unit, and \eqref{pi:one-leg-1} is the
identity.

\subsubsection{Vanishing on a proper Levi subgroup, scheme-theoretically}\label{pi:one-leg-s2}

Let \(M\) be a proper rational standard Levi subgroup, and \(\eta\) a
semisimple \(\ell\)-adic \(L\)-parameter of \(M\) (one with closed orbit) whose
image in \({}^LG\) has semisimple class \(\theta\). Work on the \emph{framed}
affine invariant fiber \(S_\eta\): the fiber over the image of \(\eta\) of the
map from the framed stack of \(L\)-parameters of \(M\), on an affine
component, to its invariant-theoretic quotient. We claim: \emph{for all
sufficiently large \(n\), the operator \eqref{pi:one-leg-1}, evaluated at the
universal \(L\)-parameter of \(M\) instead of \(\rho\), vanishes identically on
the scheme \(S_\eta\).}

\paragraph{Framed components.}
For the present local field we use \cite[Theorem VIII.1.3 and its proof,
Definition VIII.3.1 and Proposition VIII.3.2]{iiaFS}, for \(G\) and for its
Levi subgroups. The framed stack of \(L\)-parameters is the disjoint union of
the open and closed subschemes on which the kernel on wild inertia is
prescribed. By the proof of Theorem VIII.1.3, such a subscheme is the scheme
of cocycles of the finitely generated discrete group generated by the finite
image of wild inertia, a lift of a tame generator and a lift of Frobenius;
evaluation on these generators embeds it as a closed subscheme of a finite
product of copies of the dual group. So every framed component is affine of
finite type, its coordinate algebra is generated by the matrix coefficients,
duals included, of the values at finitely many elements of the Weil group, and
evaluation at \(u\) is a morphism. By Proposition VIII.3.2 a point has closed
orbit if and only if its image is completely reducible, in the sense of
Definition VIII.3.1 there. A parameter with finite image on inertia and
semisimple Frobenius has this property. Indeed, the Zariski closure of its
image in the finite pinned extension of the dual group is linearly reductive,
since a power of Frobenius centralizes the finite image of inertia and the
closure of the group it generates is diagonalizable; and if the image lies in
a parabolic subgroup, it is conjugate into a Levi subgroup by the unipotent
radical, because the first rational cohomology of a linearly reductive group
vanishes on the successive vector quotients of the radical.

\paragraph{Aligned position.}
After conjugation in \(\widehat G\), the absolute-value cocharacter of
\(\eta(s)\), normalized by \(q^{-a/2}\), is \(h\), inside \(\widehat M\). To see
this, compute in a maximal torus of \(\widehat M\) containing the semisimple
element \(\eta(s)\), applying the normalized logarithm of the absolute value to
each character; the inclusion of this torus in \(\widehat G\) and boundedness
of \(r\) give the integral cocharacter \(h\). In this position \(r\) also takes
values in \({}^LM\). If \(h=0\), then \(\Phi=r\) factors through \({}^LM\), and
the positive-dimensional connected center of \(\widehat M\) fixed by the Galois
action centralizes it, which contradicts the finiteness of \(C\); so in that
case there is no such \(\eta\).

\paragraph{The monodromy at a point.}
At any geometric closed point \(y\) of \(S_\eta\), the value \(y(u)\) is conjugate
in \(\widehat M\) to \(\exp(t_\ell(u)N)\) with
\[
N\in\mathfrak m_2^{\,r},
\]
the \(r\)-invariants in the weight-two part of \({\rm Lie}\,\widehat M\). To see
this directly, pass to a small open subgroup of inertia which kills the wild
image and the diagram action. The remaining tame generator has eigenvalues of
finite order in a faithful representation, by the relation with the Frobenius
power, so on a smaller subgroup the logarithm factors through \(t_\ell\) and
gives one nilpotent \(N\) in \({\rm Lie}\,\widehat M\), which \(y\) conjugates by
the norm character. Dividing out the exponential on inertia leaves a finite
part, normalized by Frobenius, and the unipotent part of Frobenius centralizes
both this finite part and \(N\), by the Jordan decomposition on their spans.
Keeping only the semisimple part of Frobenius and the finite part on inertia
gives a point with closed orbit, in the closure of the orbit of \(y\): the
absolute-value direction of a sufficiently divisible semisimple Frobenius
power contracts \(N\) and fixes the other data, including the commuting
unipotent part (use an integral approximation in the torus of the Zariski
closure of that power, preserving the strict inequality on \(N\)); then
contract the unipotent part inside the reductive centralizer of the remaining
semisimple data. The result has closed orbit, by the criterion above, since
its image is finite modulo the diagonalizable closure of a Frobenius power; so
it is conjugate to
\(\eta\) in \(\widehat M\). This also explains why the \emph{same} \(u\) works at
every point. The norm relation now shows that \(N\) has weight two for \(h\) and
is \(r\)-invariant.

\paragraph{Vanishing at each point.}
Put \(A=V(\exp(t_\ell(u)N))-1\) and suppose that \(A^{\mathrm{ht}}\ne0\) at this
point. Since \(N\) raises the weight by two, the bottom-to-top entry of the
exponential in \(V\) is then nonzero, and the first exterior factor shows that
\[
\widehat{\mathfrak g}_{<0}\xrightarrow{\exp(t_\ell(u){\rm ad}N)}
\widehat{\mathfrak g}\xrightarrow{\rm pr}\widehat{\mathfrak g}_{>0}
\]
is an isomorphism. Project to weight two: every contribution from a negative
weight passes through weight zero, so \({\rm ad}N:\widehat{\mathfrak
g}_0\to\widehat{\mathfrak g}_2\) is onto, and also onto on \(r\)-invariants, since
the closure of the image of the bounded \(r\) is reductive. These two spaces of
invariants have the same dimension: for \(e\) the map is onto, by the
decomposition into strings, and its kernel on invariants is \({\rm
Lie}(C)=0\). So \({\rm ad}N\) is injective on \(\widehat{\mathfrak g}_0^{\,r}\). But
the Lie algebra of the connected center of \(\widehat M\) fixed by the Galois
action is nonzero, lies in \(\widehat{\mathfrak g}_0^{\,r}\), and is killed by
\({\rm ad}N\). This contradiction shows \(A^{\mathrm{ht}}=0\) at every geometric
point.

\paragraph{Vanishing on the scheme.}
Let \(I\subset k[S_\eta]\) be the ideal generated by the entries of
\(A^{\mathrm{ht}}\), with \(A\) evaluated at the universal parameter. By the
previous paragraph \(I\) is nilpotent: \(I^t=0\) for some \(t\ge1\), and then
\(A^{t\,\mathrm{ht}}=0\). In
\[
\left(\prod_{\nu=1}^n(1+A_\nu)-1\right)^{n\,\mathrm{ht}},
\]
the factor \(A_\nu\) acts on the \(\nu\)-th tensor factor. A monomial that can be
nonzero has all exponents below \(t\,\mathrm{ht}\), and at most \(t-1\) exponents at
least \(\mathrm{ht}\); so its total degree is at most
\(n(\mathrm{ht}-1)+(t-1)(t\,\mathrm{ht}-\mathrm{ht})\), which is smaller than
\(n\,\mathrm{ht}\) for large \(n\). This proves the claim, also when the fiber is
not reduced.

For use with the spectral action, note that a matrix of equivariant functions
vanishing on \(S_\eta\) is a finite sum of equivariant matrices times invariant
functions vanishing at \(\eta\): take invariants in a presentation of the ideal,
using that \(\widehat M\) is linearly reductive. So its action, through the
spectral action, on an object on which these invariant functions act by zero in
the homotopy category is zero.

\subsubsection{Geometric setting}\label{pi:one-leg-s3}

We use the spectral action of \cite{iiaFS} with coefficients in \(k\) on
\(D({\rm Bun}_G)\) and on \(D({\rm Bun}_M)\) for Levi subgroups \(M\), with the
Hecke operators, equivariant for the Weil group, given by the tautological
vector bundles. Let \(j:BC\hookrightarrow{\rm Par}_G\) be the inclusion of the
orbit of \(\rho\), which is open (see below), and write \(\mathcal L\) for the
action of \(j_*\mathcal O\). The following facts identify this localization.

The stabilizer of \(\rho\) fixes \(e\), through the tame logarithm, and hence
fixes \(\theta\). In \({\rm Lie}(\widehat G)\) the kernel of \({\rm ad}(e)\) consists of
highest weight vectors for the Deligne \({\rm SL}_2\), and those fixed by
\(\theta\) have weight zero, by boundedness. At the level of groups, apply the
same argument to the endomorphisms of a faithful representation of the finite
pinned extension of \(\widehat G\). So the stabilizer is exactly \(C\).

The infinitesimal deformations of \(\rho\) modulo conjugation are
\(H^1(W_F,\widehat{\mathfrak g}_{\rho})\), by the cocycle equation. Inflation from
the Frobenius quotient contributes nothing, since on the inertia invariants
Frobenius is semisimple without invariants. On a small inertia subgroup,
\(H^1\) is the cokernel of \({\rm ad}(e)\), twisted by the inverse of the norm
character: the kernel of the pro-\(\ell\) tame projection has no additive
\(\ell\)-adic characters, and the procyclic computation gives this cokernel,
also for the discretized generator. Taking invariants under finite inertia and
under Frobenius, only lowest weight vectors remain before the twist, so no
norm exponent \(1\) occurs and the contribution vanishes. Hence the orbit map
is surjective on tangent spaces. Its dimension equals that of the tangent
space, so the framed point is smooth and the orbit is open. The immersion is
affine, because the orbit \(\widehat G/C\) is affine in the affine framed
component. These statements descend to the stack and, by the projection
formula, show that \(\mathcal L\) is an idempotent localization.

\paragraph{Nonbasic strata.}
For a nonbasic class \(c\in B(G)\), let \(P\) be the parabolic subgroup defined
by the dominant Newton point, \(M\) its Levi subgroup, and \(c_M\) the basic
reduction of \(c\) to \(M\). For an irreducible smooth representation \(Q\) on
this stratum, with semisimple \(L\)-parameter \(\eta\) of \(M\), write
\(Q_M=i^M_{c_M,!}Q\). With the renormalizations of \cite{piHHS}, paired as
there, \cite[Remark 2.2.4 and Corollary 2.2.5(1),(5)]{piHHS} gives
\begin{equation}\label{pi:one-leg-2}
i_{c\sharp}^{\rm ren} Q=\mathsf E_P Q_M,\qquad
i_{c!}^{\rm ren} Q=\mathsf E_{\bar P}Q_M ,
\end{equation}
where \(\mathsf E\) denotes normalized Eisenstein series with compact supports.
The same twist of the unnormalized representation is used on both sides. The
Harder--Narasimhan reduction is to \(\bar P\), since slopes of bundles on the
curve are the negatives of slopes of isocrystals.

The invariant functions on \({\rm Par}_G\) act on each object in
\eqref{pi:one-leg-2} through their restriction to \({\rm Par}_M\). In \cite[IX.7.1,
Theorem IX.7.2]{iiaFS} the twist of the unnormalized input on geometric
Frobenius is \(\xi_{\bar P}(\sqrt q)\), where \(\xi_{\bar P}=\det{\rm
Lie}(U_{\bar P})\) is viewed on the dual side; the unnormalized input of the
Harder--Narasimhan presentation is twisted by \(\delta_{\bar P}^{1/2}\), and so
contributes \(\xi_{\bar P}(q^{-1/2})\). See also the strictly codominant case in
the proof of \cite[Theorem 3.6]{piTak}. This computation concerns only the
Harder--Narasimhan embedding and the description of its left adjoint: the
action of the invariant functions after restriction is determined on the
\(\sharp\)-embedding by adjunction and full faithfulness, and applying
restriction to the \(!\)-extension recovers the same action. The same argument
computes this action on arbitrary compact projective objects in place of \(Q\),
which is all that unbounded inputs will need.

This action can also be determined on the relative realization itself,
without any information on nonbasic strata. First carry out the computation for one leg below and its extension to
polynomial operators (\S\ref{pi:filtered-induction-s2}); these use only the
relative Satake constant term and the computation on torus lines, and nothing
about the action on nonbasic strata. Apply the result to the trivial
representation, with each polynomial in the invariant functions as
endomorphism: its single graded piece gives exactly the restricted action on
both objects in \eqref{pi:one-leg-2}, and \(\sharp\)-adjunction then gives the
statement on restriction. On a basic stratum, the action of the invariant
functions agrees with the Fargues--Scholze assignment already by \cite[Theorem
1.1 and the proof of Corollary 6.3]{iiaMS}.

\paragraph{The filtration (F).}
For \(P'=P,\bar P\) the object \(T_{V_n}\mathsf E_{P'}Q_M\) has a finite
increasing filtration with graded pieces
\[
\mathsf E_{P'}\,T^M_{(V_n)_d}Q_M ,
\qquad d=\langle \xi_{P'},\beta\rangle ,
\]
where \(\beta\) runs over the restrictions to the center of \(\widehat M\) of the
weights of \(V_n\), taken in Galois coinvariants and unnormalized, and
\((V_n)_d\) is the sum of \emph{all} weight spaces at height \(d\). The filtration
and these identifications are equivariant for the Weil action on the leg of
the Hecke operators, in particular for \(s\) and \(u\). We
prove (F) in \S\ref{pi:one-leg-s5}.

\begin{theorem}[Separation on a nonbasic stratum]\label{pi:one-leg-result1}
Fix a nonbasic class \(c\in B(G)\), with Levi subgroup \(M\) as above, and a
semisimple \(L\)-parameter \(\eta\) of \(M\). Then \(\mathcal L\) kills at
least one of the two functors in \eqref{pi:one-leg-2}, on every irreducible
\(Q\) on the stratum of \(c\) with semisimple \(L\)-parameter \(\eta\). If the
image of \(\eta\) in \({}^LG\) is not conjugate to \(\theta\), it kills both.
\end{theorem}

\begin{proof}
If the image of \(\eta\) in \({}^LG\) is not conjugate to \(\theta\), both functors
are killed by invariant functions, which separate closed orbits. Otherwise put
\(\eta\) in aligned position, write \(d_0=\langle
\xi_{P'},\lambda|_{Z(\widehat M)}\rangle\), and choose \(P'\) with \(d_0\ge0\).
Use (F) with \(n\) large enough for the vanishing of \S\ref{pi:one-leg-s2}.

On the graded piece of height \(d\), the action of \(s\) is annihilated by the
characteristic polynomial of \((V_n)_d(\eta(s))\): by the Cayley--Hamilton
theorem over the Levi parameter scheme, whose coefficients are invariant
functions acting on \(Q_M\) by their values. The extremal eigenvalues \(z_+^n\) and
\(z_-^n\) occur only at the heights \(nd_0\) and \(-nd_0\), respectively. The
product of these annihilating polynomials annihilates \(s\) on the whole object
and on every step of the filtration, by the exact triangles. Let \(p_\pm(s)\)
be the Bézout projectors for the eigenvalues \(z_\pm^n\) with respect to this
product. We claim that on the whole Hecke transform
\begin{equation}\label{pi:one-leg-3}
p_+(s)(u-1)^{n\,\mathrm{ht}}p_-(s)=0.
\end{equation}
Apply \({\rm Hom}(X,-)\) for any \(X\). After the first projection a map lifts
to the step of height \(-nd_0\) of the filtration, since the higher graded pieces
do not have this eigenvalue, and the middle operator preserves that step. If
\(d_0>0\), the last projection kills it. If \(d_0=0\), the middle operator is zero
on the last graded piece, by the vanishing of \S\ref{pi:one-leg-s2} and the
remark on invariant ideals, so the image lifts to a strictly lower step, which
the last projection kills again. Taking \(X\) to be the whole Hecke transform
proves \eqref{pi:one-leg-3}. The argument uses neither a commutation of \(s\)
with \(u\) nor a splitting of the filtration.

Apply \(\mathcal L\) to \eqref{pi:one-leg-3}. On the orbit of \(\rho\) the
operator in \eqref{pi:one-leg-3} is the isomorphism \eqref{pi:one-leg-1} between
two invertible lines with \(C\)-action, evaluated on \(\mathcal L\mathsf
E_{P'}Q_M\); so this object vanishes. The choice of the side depends only on
the closed orbit of \(\eta\), and both sides work when \(d_0=0\).
\end{proof}

\subsubsection{Full faithfulness on the localized category}\label{pi:one-leg-s4}

\begin{proposition}\label{pi:one-leg-ff}
Let \(v\) be the inclusion of the open union of all basic strata. Then
\[
v^*:\mathcal L D({\rm Bun}_G)\longrightarrow
\bigoplus_{b\ {\rm basic}}D(G_b(F))
\]
is fully faithful, with inverse \(\mathcal L v_!\) on its image.
\end{proposition}

\begin{proof}
Let \(Y=\mathcal L Y\) and put \(Y_c=i_c^{{\rm ren},*}Y\) for a nonbasic \(c\). The
invariant functions on \({\rm Par}_G\) act on the cohomology of \(Y_c\) through
\(\theta\), as one sees by evaluating the adjunctions of
\eqref{pi:one-leg-2} on compact projective objects in every degree. In one
Bernstein block, write \(A\) for the algebra of a projective generator
and \(Z_A\) for its center; \(A\) is finite over \(Z_A\), which is finitely
generated, by the facts recalled in \S\ref{pi:discrete-globalization-s2}.
The equations saying that the invariant functions take their values at \(\theta\) cut out finitely many closed
points of \({\rm Spec}\,Z_A\): on the torus of the cuspidal support, the
multiset of eigenvalues of a Frobenius power determines the unramified twist
up to finitely many possibilities, by the last argument of
\S\ref{pi:finite-fibres}, which works for any ambient faithful
representation. All irreducible modules at one such point have the same
semisimple parameter for \(M\), since the excursion operators of \(M\) lie in the
Bernstein center.

For unbounded objects, let \(I\) be the ideal of \(Z_A\) generated by these
equations. The acyclization supported on \(V(I)\), that is, the tensor product of
the fibers of \(Z_A\to Z_A[1/x]\) over a finite list \(x\) of generators of \(I\),
acts as the identity on this part of \(Y_c\), by the statement on cohomology. It
is the direct sum of the acyclizations at the finitely many maximal ideals
containing \(I\): the sum of their maps into the acyclization at \(V(I)\) is an
isomorphism after localization at every prime, by the same description by
fibers. Each summand at a point lies in the localizing subcategory generated
by the irreducible representations at that point: apply the acyclization to
the generator \(A\); the result is a filtered colimit of shifted Koszul
complexes on powers of generators of the maximal ideal, with coefficients in
\(A\), which have bounded cohomology of finite length at that point, and the
functor preserves colimits.

At each point where \(\mathcal L\) kills the functor \(i_{c\sharp}^{\rm ren}\), all
maps in all degrees from its irreducible representations to \(Y_c\) vanish, by
adjunction, so the summand at that point vanishes. At every other point
\(\mathcal L\) kills \(i_{c!}^{\rm ren}\) on the irreducible generators, by
Theorem~\ref{pi:one-leg-result1}, hence on the summand, by continuity. Summing
over the Bernstein blocks gives
\[
\mathcal L i_{c!}^{\rm ren}Y_c=\mathcal L i_{c!}i_c^*Y=0.
\]
Use the triangles for open and closed substacks on bounded opens containing the
basic locus, extend by zero, and pass to their filtered union; each such open
contains only finitely many Newton strata. This proves that the counit
\(\mathcal L v_!v^*Y\to Y\) is invertible. Only points of the Bernstein center
were separated.
\end{proof}

\subsubsection{The filtered comparison}\label{pi:one-leg-s5}

We prove (F), also for a rational parabolic subgroup of a possibly nonsplit
inner form, any smooth input on a basic stratum of the Levi subgroup, and any
pinned representation \(H\) defined over the leg. We use \cite[Theorem 3.1,
Proposition 3.2 and Theorem 4.2]{iiaMS} and the relative realization of
\cite[p.~8 and Definitions 2.1.4, 2.1.7]{piHHS}, the six-operation formalism
with excision, whose compact generators and descriptions of strata are used
directly. The leg is one divisor of degree one. Before realization, the
category on the product of the stack of output bundles with this stack of
divisors is the relative tensor product with the category of the divisor, and
by \cite[Theorem 4.2]{iiaMS} the latter is the base change of quasi-coherent
complexes on the gerbe of the divisor. Consequently evaluation at the
geometric leg, with the chosen trivialization, carries its natural group
action on \emph{every morphism} over that divisor, also under relative change
of coefficients; in particular this applies to the discretized tame and
Frobenius elements of \cite[\S4, pp.~15--17]{iiaMS}. Operations on the variable
of the bundle alone act on the first tensor factor, by base change, the
projection formula and continuity. The resulting Weil action on Hecke
operators is that of the universal \(L\)-parameter, by \cite[Theorems
6.1--6.2]{iiaMS}; the finite integer inverted there is a unit. The passage from
perfect coefficients on an affine framed component to quasi-coherent
coefficients uses generation by free equivariant bundles and exact invariants
in characteristic zero.

Write \(\alpha\) for the degree of the incoming bundle and
\(d_\alpha=\langle\xi_{P'},\alpha\rangle\). The normalizing sheaf on the incoming
reduction is the pullback of \(\Delta_{P'}^{1/2}[-d_\alpha]\) from the Levi
subgroup; the shift follows from \cite[Proposition 2.1.2]{piHHS} with Kottwitz
degree \(-\alpha\). Pull the bounded Hecke correspondence back to the incoming
reduction, and use the following two descriptions.

\begin{itemize}
\item \emph{In terms of the incoming parabolic reduction.} At a geometric point
of the output, the transported reduction extends uniquely, by properness of
the flag variety over the local disc; in families the statement holds only
stratum by stratum. \cite[Proposition VI.3.1 and its proof]{iiaFS} gives the
locally closed pieces of the parabolic affine Grassmannian, stable under the
positive parabolic loop group, whose downward closed unions are closed for the
lattice index. If the degree of the bundle changes by \(\beta\), the index here
is \(-\beta\), since a sublattice \(t^m\) lowers the degree of a line by \(m\).
Therefore lower \emph{heights} \(\langle\xi_{P'},-\rangle\) give open unions.
The pole bound and its inverse bound all indices of characters, so only
finitely many occur. A strict comparison of distinct indices strictly changes
the height, since \(\xi_{P'}\) is positive on the omitted coroots, and pieces of
equal height are disjoint on the graded piece. Work first after splitting at
the disc, and group by rational height to descend; inner conjugations
preserving the pair change the Levi frame but not the height.
\item \emph{In terms of the outgoing parabolic reduction.} On a piece, the
incoming parabolic bundle is recovered by gluing to the output away from the
divisor. Given the modification of the Levi bundle, integrate over its lifts
under \({\rm Gr}_{P'}\to{\rm Gr}_M\); there is no condition on the extension of
the incoming radical, because the inducing sheaf is pulled back from the Levi
subgroup. The index is now \(+\beta\), the unnormalized weight, since the
incoming lattice is measured in the output trivialization. By base change and
the projection formula, the Satake integral is exactly hyperbolic restriction
with compact supports from the parabolic Grassmannian to the Levi
Grassmannian. This identity descends through the two descriptions: the kernel
of the projection from positive parabolic loops to positive Levi loops acts
trivially on the base, and its finite jets are successive affine bundles, by
the filtration by roots. On the bounded charts one can truncate above the pole
bounds, and the pullback along the torsor under this kernel in the equivariance
diagram is fully faithful, by contractibility, also on each iterated product.
(Higher congruence jets give the same statement; or use the Levi-equivariant
Satake constant term before descending.) So the descended action is
determined by the Levi reduction. The remaining integral with compact supports
is exactly over the outgoing reductions, and no properness of that projection
is needed.
\end{itemize}

For the Weil action, \cite[Propositions VI.7.13, VI.9.6 and \S VI.11]{iiaFS}
and \cite[Theorem 5.7]{iiaMS} give restriction with shift \([d_\beta]\) in the
cyclotomic convention. In the usual pinned convention the unnormalized
integral therefore has shift \([-d_\beta]\), and an extra factor
\(q^{d_\beta/2}\) on geometric Frobenius, from the difference of cocharacters in
\cite[IX.7.1]{iiaFS}. The determinant line sheaf of the input is that of the
output times the factor \(q^{-d_\beta/2}\) of the leg: apply the computation for
split lines to \(\xi_{P'}\), the incoming determinant being the outgoing one
modified by the negative divisor of degree \(d_\beta\). Equivalently, pushing the
half-modulus character of the input through the torus Hecke operator of degree
\(d_\beta\) evaluates its usual parameter on that weight, by \cite[II.2.1 and
IX.6.4--5]{iiaFS}. These unramified factors cancel on the whole group. In the
two descriptions the indices and the normalizations therefore combine as
follows:
\[
\begin{aligned}
 (\text{incoming index},\text{outgoing index})&=(-\beta,+\beta),\\
 [-d_\alpha]\,[-d_\beta]&=[-d_{\alpha+\beta}],&
 q^{-d_\beta/2}q^{d_\beta/2}&=1 .
\end{aligned}
\]
The two filtrations and the comparison of their graded pieces are defined
over the stack of divisors, before evaluation at a geometric leg; in
particular the identifications intertwine the actions of both \(s\) and
\(u\). The remaining Hecke operator is
\(T^M_{H_\beta}\), summed over the given height, followed by normalized Eisenstein
series. This proves (F).

\subsubsection{Support, with the strict inequalities}\label{pi:one-leg-s6}

\begin{theorem}\label{pi:one-leg-result2}
Let \(G\) be any connected reductive group and \(\Phi\) a bounded \(L\)-parameter
as in \S\ref{pi:one-leg-s1}, now with arbitrary centralizer \(C\). For any
complex \(Y\), any algebraic representation \(W\) of \(C\) and any basic \(b\), all
irreducible subquotients of
\begin{equation}\label{pi:one-leg-4}
H^i v_b^*\big((j_*W)\star Y\big)
\end{equation}
have semisimple parameter \(\theta\) and are tempered. If \(\Phi\) is discrete
modulo center, they are square integrable modulo center. These modules are
locally of finite length.
\end{theorem}

Here \(j:BC\to{\rm Par}_G\) is the inclusion
of the orbit of \(\rho\), and the computation of the stabilizer in
\S\ref{pi:one-leg-s3} still applies. The centralizer \(C\) is reductive, so
\(\widehat G/C\) is affine and \(j\) is an affine locally closed immersion, even when
it is not open. In the vanishing argument of \S\ref{pi:one-leg-s2} use the same
adjoint representation and the same weight. In the discrete case the kernel
of \({\rm ad}(e)\) on \(\widehat{\mathfrak g}_0^{\,r}\) now has dimension \(\dim
Z(\widehat G)^\Gamma\), while the kernel of \({\rm ad}N\), for a logarithm \(N\)
coming from a Levi subgroup, contains the strictly larger Galois-fixed center of
\(\widehat M\); surjectivity for this logarithm would force equal dimensions of
the kernels, so the vanishing argument still works. For nondiscrete \(\Phi\) we
use \eqref{pi:one-leg-3} only at \emph{strictly positive} height, which needs no
such vanishing.

\begin{proof}
By \cite[Corollary III.4.3 and the basic case of Theorem IX.7.2]{iiaFS}, present
the given group as the trivial basic stratum, compatibly with the Hecke
action, and write \(v_1\) for its inclusion. Let \(a_\rho:*\to{\rm Par}_G\) be the
framed point given by \(\rho\), and put \(D_\rho=(a_{\rho*}k)\star Y\). Every \(W\)
is a direct summand of a sum of copies of \(k[C]\), by linear reductivity, so it
suffices to treat \(D_\rho\): the operation for \(k[C]\) gives exactly this object,
and all operations commute with sums. For any representation \(H\),
\[
T_H D_\rho=H_\rho\otimes D_\rho,
\]
with all matrix coefficients evaluated at \(\rho\), by the projection formula. In
particular the invariant functions act through \(\theta\), since they take the
same values at \(\rho\) and at its closed specialization.

Fix a maximal proper rational parabolic subgroup \(P\) of this form, with Levi
subgroup \(M\). For each irreducible representation \(\tau\) of \(M(F)\) put
\(A=v_{1!}i_P^G\tau\), with normalized induction; by \cite[Corollary
2.2.1(1)]{piHHS} it is \(\mathsf E_P v^M_{1!}\tau\). Suppose that the semisimple
parameter of \(\tau\) maps to \(\theta\), and align as in \S\ref{pi:one-leg-s2}.
If \(d_0=\langle\xi_P,\lambda\rangle>0\), or \(d_0=0\) and \(\Phi\) is discrete,
then
\begin{equation}\label{pi:one-leg-5}
{\rm RHom}(A,D_\rho)=0.
\end{equation}
Indeed, \eqref{pi:one-leg-3} gives a zero endomorphism \(B_A\) of \(T_{V_n}A\),
whereas the corresponding matrix \(B_\rho\) on \(V_{n,\rho}\) is nonzero. On maps
out of the Hecke transform, precomposition with \(B_A\) becomes, under duality,
\[
{\rm Hom}^*(T_{V_n}A,D_\rho)
\simeq {\rm Hom}^*(A,T_{V_n^\vee}D_\rho)
\simeq V_{n,\rho}^{\vee}\otimes{\rm Hom}^*(A,D_\rho),
\qquad B_\rho^{\,t}\otimes 1 ,
\]
the transpose of the whole matrix, since the adjunction is given by the
evaluation and coevaluation of the tautological vector bundle. This gives
\eqref{pi:one-leg-5}. The argument needs neither the trace of \(B_\rho\), which
can vanish, nor a nonzero component of a separately chosen morphism.

By adjunction for the open inclusion and second adjointness~\cite{DHKM},
\eqref{pi:one-leg-5} says that there are no maps from \(\tau\) to
\(r_{\bar P}v_1^*D_\rho\). In each Bernstein component the cohomology of this
Jacquet complex is supported at finitely many points of the Bernstein center
mapping to \(\theta\): evaluate on a projective generator and use \cite[Corollary
IX.7.3]{iiaFS}, whose unnormalized twist is canceled by normalized induction,
and then the Frobenius-power argument of the proof of
Proposition~\ref{pi:one-leg-ff}. By the acyclization argument there, if
\eqref{pi:one-leg-5} holds for all irreducible representations at one point of
the Bernstein center, the whole summand at that point vanishes. Hence every
irreducible subquotient of this Jacquet cohomology satisfies
\begin{equation}\label{pi:one-leg-6}
\langle\xi_P,\lambda\rangle\le0,
\qquad\text{strictly negative when \(\Phi\) is discrete.}
\end{equation}
For \(P=G\) use only the action of the invariant functions and the finiteness of
the support: the cohomology then has semisimple parameter \(\theta\), and every
finitely generated submodule has finite length, since the algebra of the
block is finite over its center; this also handles sums over the Bernstein
blocks. By exactness of normalized Jacquet restriction,
\eqref{pi:one-leg-6} passes to the opposite Jacquet modules of every irreducible
subquotient \(\pi\) of \eqref{pi:one-leg-4}.

To read off the sign, take \(\nu\) in the split center of \(M\), contracting the
unipotent radical of \(\bar P\), evaluated at a uniformizer, modulo the central
directions of \(G\). On the absolute derived root space use the positive
definite trace form of the formula for \(2\lambda\). The metric dual of \(\xi_P\)
lies in the positive \(P\)-direction of the split center of the Levi subgroup
modulo the center of the group: the character is invariant under the Weyl
group of the Levi subgroup and under descent, vanishes on the center of the
group, and is positive in that direction; and a maximal parabolic subgroup has
only one rational direction. Therefore \eqref{pi:one-leg-6} says
\(\langle\nu,h\rangle\ge0\), with strict inequality in the discrete case. By the
compatibility with central characters \cite[\S IX.6]{iiaFS}, the absolute value
of the central character of the Jacquet constituent at \(\nu(\varpi)\) is
\[
q^{-\langle\nu,h\rangle/2},
\]
and the central character of \(\pi\) is unitary, by the same computation on the
center of the group. These are the criteria \cite[Propositions III.1.1 and
III.2.2]{Wal} for square integrability modulo center and for temperedness. Maximal parabolic
subgroups suffice, by transitivity of Jacquet functors, testing the rays of
the closed contracting cone modulo the center of the group.
\end{proof}

Twisting the bounded datum by an unramified real central exponent gives the
corresponding statements for essentially tempered and essentially square
integrable representations, after removing the same smooth twist: \(V\) and
\(\lambda\) see only the derived directions, and the computation on the center
supplies the only change in the inequalities. This concerns support only.

\subsubsection{The essential image}\label{pi:one-leg-s7}

The Fargues--Scholze parameter of a tempered irreducible representation
admits a unique bounded completion up to conjugacy: a bounded \(L\)-parameter,
the whole datum \((r,\gamma)\) and not only its semisimplification, whose
semisimple parameter it is. Existence follows from
Proposition~\ref{pi:discrete-globalization-result2}(iii) and uniqueness from
Lemma~\ref{pi:unique-open}. By the support assertion of
Theorem~\ref{pi:one-leg-result2}, every irreducible subquotient of
\eqref{pi:one-leg-4} is tempered with semisimple parameter \(\theta\), so its
bounded completion is \(\Phi\).

Return to a semisimple \(G\) and a discrete \(\Phi\). Distinct irreducible discrete
series are orthogonal, and all positive \(\operatorname{Ext}\) groups between
irreducible discrete series vanish, as used in the proof of
Proposition~\ref{pi:elliptic-orthogonality}. Therefore modules of finite length
in \eqref{pi:one-leg-4} split, and their unions are semisimple. Every irreducible
representation has a finite resolution by finitely generated projectives, the
resolution on the building, so the statement on \(\operatorname{Ext}\) extends to
sums in the target, and then to sums in the source. It follows that an
unbounded complex with such cohomology is the direct sum of its shifted
cohomology groups: the spectral sequence for maps from an irreducible
representation has finitely many nonzero columns, and only the zeroth column
survives; lift the identities by this edge isomorphism, and take sums over the
irreducible representations and the degrees.

Consequently the image of the fully faithful restriction of
Proposition~\ref{pi:one-leg-ff} consists exactly of the graded direct sums of
members of a subset of the irreducible discrete series with this semisimple
parameter, on the various inner forms; it is closed under sums and retracts.
An irreducible discrete series \(X\) with this semisimple parameter belongs to
the subset if and only if
\[
P(X)=\mathcal L v_! X\ne0 .
\]
Indeed, an irreducible object outside the subset has zero derived
\({\rm Hom}\) into the image, so \(P(X)=0\) by adjunction; and for a member the
unit \(X\to v^*P(X)\) is invertible. Transport gives a graded tensor action of
\({\rm Rep}(C)\) on the image of \(\mathcal L\).
\space
\subsection{Concentration in degree zero}\label{pi:discrete-detection}

Let \(G\) be a quasi-split semisimple group over a local function field, and
\(\Phi\) a discrete bounded \(L\)-parameter, with finite centralizer \(C\),
semisimple parameter \(\theta\), \(\ell\)-adic \(L\)-parameter \(\rho\) and
localization \(\mathcal L\) as in \S\ref{pi:one-leg}. For basic \(b\) put
\(P_b=\mathcal L u_{b!}\), where \(u_b\) is the inclusion of the basic stratum of
\(b\), so that \(P_b(X)\) is the object \(P(X)\) of \S\ref{pi:one-leg-s7} for a
representation \(X\) of \(G_b(F)\).

\begin{theorem}\label{pi:discrete-detection-result1}
\begin{enumerate}[(i)]
\item For every basic \(b\) and every irreducible discrete series \(X\) of
\(G_b(F)\) with semisimple parameter \(\theta\), the object \(P_b(X)\) is
nonzero, and its restriction to the union of the basic strata is \(X\) on the
stratum of \(b\) and zero on the others.
\item For every such \(X\) and every finite-dimensional algebraic
representation \(W\) of \(C\), the object \(W\star P_b(X)\) is a finite direct
sum of objects \(P_c(Y)\), without shifts, with \(c\) basic and \(Y\) an
irreducible discrete series of \(G_c(F)\) with semisimple parameter
\(\theta\).
\end{enumerate}
Thus the action of \({\rm Rep}(C)\) has degree zero in the heart defined by
restriction to the basic strata.
\end{theorem}

By \S\ref{pi:one-leg-s7}, (i) says that every such \(X\) lies in the image of
the fully faithful restriction, and (ii) says that the action of
\({\rm Rep}(C)\) on that image has degree zero. The proof is global. We realize
\(r\) copies of \(X\), together with an auxiliary supercuspidal representation
that makes the Langlands parameter elliptic, in the cohomology \(A\) of moduli
spaces of shtukas. An excursion operator built from the extremal coefficient
of \S\ref{pi:one-leg-s1} shows that the resulting map from \(u_{b!}X\) to \(A\)
survives the localization \(\mathcal L\), which gives (i)
(\S\ref{pi:discrete-detection-s4}). The weights of compactly supported
cohomology, against the purity of the Satake parameter of the cusp form,
exclude maps of negative degree (\S\ref{pi:discrete-detection-s3}); applied in
both directions this excludes shifts, which gives (ii)
(\S\ref{pi:discrete-detection-s5}). The target \(A\) is localized only on the
local orbit of \(\rho\); at the good places only the individual \({\rm Hom}\)
groups are localized, at a character of the spherical Hecke algebra. In
particular the argument comes before generation by the generic member.

\subsubsection{The ingredients}\label{pi:discrete-detection-s1}

We use coefficients of characteristic zero with the complex realization,
\(\ell\ne p\); see \S\ref{pi:coefficients-s1} for the difference from the
global spectral stack. We work in a product of \(r\) copies of the given local
situation; in \S\ref{pi:discrete-detection-s6} they become \(r\) places
\(v_1,\dots,v_r\) of a global field, all with completion \(F\). On each copy the
basic stratum of \(c\) has extension and restriction functors \(u_{c!}\) and
\(u_c^*\).

\begin{enumerate}
\item On an affine framed component \(Y\) of the stack of \(L\)-parameters the
spectral chart is an affine scheme modulo the connected dual group
\(\widehat G\), and the orbit \(O=\widehat G/C\) of \(\rho\) is affine and open.
Finitely many matrix coefficients of values at finitely many elements of the
Weil group generate the coordinate algebra of the component
(\S\ref{pi:one-leg-s2}). We use the
continuous tensor action of the spectral action, in which these maps are given
by fusion and the actions of the Weil group; the basic adjunctions; the fact
that \(u_{c!}\) preserves compact objects for our discrete sources; the fact
that the idempotents of the connected components act on \(u_{c!}\) of an
irreducible representation according to its semisimple parameter; and the
compatibility with exterior products. The geometric facts used are those of
\S\ref{pi:one-leg}; for (ii) we also use the full faithfulness of
Proposition~\ref{pi:one-leg-ff}.
\item There is one arithmetic object \(A\) on the product, defined by compact
pushforward, with an action of the spherical Hecke algebra at a further
split good place \(a\). On the repeated basic class \(c\), the restriction of
\(T_V A\), for a finite exterior tensor product \(V\) of representations of
\(\widehat G\), evaluated at compact open levels, is the compactly supported
cohomology of the moduli of shtukas, with legs at the places \(v_i\) allowed to
move, for the corresponding global form. With no legs, it is the space of
compactly supported automorphic functions in degree zero, summed over the
locally trivial rational classes. The comparison respects the chosen
spherical operators. The finitely many comparisons of local morphisms needed at
the chosen basic class \(b\) are specified in \S\ref{pi:discrete-detection-s4}.
\item At the basic class \(b\), for the given discrete series \(X\), choose a
nonzero intertwiner from \(X^{\boxtimes r}\) into the cuspidal part of the
space with no legs, on which the spherical Hecke algebra at \(a\) acts by a
character \(s\), with maximal ideal \(\mathfrak m_s\). Its image contains a
vector, at a finite level, with nonzero projection to a generalized
eigenspace of the excursion operators in the cuspidal part, for a level at
which \(a\) is a good place; let \(\sigma\) be its Langlands parameter
(\S\ref{pi:discrete-globalization-s3}). We require that \(\sigma\) be
semisimple as a \emph{global} parameter; that at \(a\) every eigenvalue of
\(B(t_a)\) have complex absolute value one, for every finite-dimensional
algebraic representation \(B\) of \(\widehat G\), where \(t_a\) is the Satake
class attached to \(s\); and that its local \(\ell\)-adic \(L\)-parameters
at the \(r\) places \(v_i\) lie in \(O\). One such vector with nonzero projection
suffices. Generalized eigenspaces may carry nilpotent operators.
\item For the compactly supported cohomology of item 2 we use coalescence to
one leg and the usual weight bound for compact supports at \(a\), in the
relative Satake normalization, as detailed in
\S\ref{pi:discrete-detection-s3}. We use a split good place that is
completely split in the pinned cover, and a common spherical algebra of global
representations there; all the local operations above commute with it.
\end{enumerate}

These four statements are verified in \S\ref{pi:discrete-detection-s6}, where the
arithmetic comparison involves only the canonical pairs in an explicitly given
pinned representation.

\subsubsection{A free presentation of the localization}\label{pi:discrete-detection-s2}

Let \(\mathcal L\) also denote localization at \(O\), or at a product of copies of
\(O\). Choose an equivariant polynomial map \(v:Y\to V\) to a representation
\(V\) whose nonvanishing locus is exactly \(O\): take finitely many generators of
the ideal of the complement, a finite-dimensional stable space containing them,
and dualize it; exact invariants give equivariant polynomial lifts in a finite
presentation. For a product one may take the tensor product of such maps,
which is nonzero exactly when all factors are. Within the following
computation we use \(\widehat G\), \(Y\), \(C\) also for the products, and the fixed
center may be taken to act trivially on the chosen representation.

Put
\[
\mathcal B=\operatorname*{colim}_{n\ge0}
\big(\mathcal O_Y\otimes\operatorname{Sym}^n V,\ v\cdot-\big).
\]
This colimit is the coordinate algebra of the pairs \((y,l)\) with \(l\in V^\vee\)
and \(l(v(y))=1\), as one sees by imposing the relation \(v=1\) on the graded
direct sum. The projection to \(Y\) factors through \(O\) and has an equivariant
section over \(O\): average a linear form taking the value one at \(v(\rho)\) over
the finite stabilizer \(C\) of \(\rho\). Hence, for the open inclusion \(j\),
\(j_*\mathcal O_O\) is a retract of \(\mathcal B\), compatibly with the unit;
this is a computation with quasi-coherent modules, since the two maps from the
affine spaces over the chart are affine. Every finite-dimensional
representation of \(C\) is a retract of the restriction of a finite-dimensional
representation \(V'\) of \(\widehat G\), by restriction of regular functions to
\(C\), local finiteness and semisimplicity, so by the projection formula \(j_*W\)
is a retract of \(\mathcal B\otimes V'\) (extended by zero off the component).
The construction gives \emph{both} the factorization of the unit through
\(j_*\mathcal O_O\) and a bound of every \(j_*W\) by free modules of this form.

\paragraph{The localization on the fiber.}
For detection we use another such map. With \(V\), \(\mathrm{ht}\) and \(u\) as in
\S\ref{pi:one-leg-s1}, put
\[
w(y)=(V(y(u))-1)^{\mathrm{ht}}\ \in H=V\otimes V^\vee ,
\]
and take the exterior tensor product of these maps over the \(r\) places
\(v_i\). We claim that its nonvanishing locus in the closed invariant fiber
over the repeated \(\theta\) is exactly the product of the orbits of \(\rho\).
Indeed, by the computation with the logarithm and the first exterior factor
in \S\ref{pi:one-leg-s2}, now with \(G\) in place of the Levi subgroup,
nonvanishing implies that the logarithm \(N\) maps \(\widehat{\mathfrak g}_0^{\,r}\)
onto \(\widehat{\mathfrak g}_2^{\,r}\). These spaces are the Lie algebra of the
centralizer of the semisimple parameter and the space of raising operators for
\(\theta\), so \(N\) has open orbit and is conjugate to \(e\); and the extra
commuting unipotent part of Frobenius lies in the finite stabilizer, hence is
trivial. Conversely, \eqref{pi:one-leg-1} gives nonvanishing. For
\(\mathrm{ht}=0\) the only possible logarithm is zero, and the same centralizer
argument applies.

Form \(\mathcal B_w\) by the same colimit of symmetric powers. For \(D_b=(u_{b!}X)^{\boxtimes r}\) the natural map
\[
{\rm Hom}^*(D_b,\mathcal B_w\star A)\ \longrightarrow\
{\rm Hom}^*(D_b,\mathcal B_w\star \mathcal L A)
\]
is an isomorphism. Indeed, let \(K\) be the Koszul complex of finitely many
invariant functions cutting out the closed fiber in our component; they exist
by finite generation of the algebra of invariants. Each of these functions
acts by zero on \(D_b\), so \(D_b\) is a retract of \(K^\vee\star D_b\), by taking
cones successively. The complex \(K\otimes\mathcal B_w\) maps isomorphically to
its localization: on the affine scheme \(l(w)=1\) its support lies in the
preimage of the open orbit, by the set-theoretic statement just proved, and
the localized complex is computed there by flat base change to the open. Now
use duality and pass to the retract. This works on the scheme-theoretic fiber
without any equality of radical ideals.

\subsubsection{Negative degrees, by elimination}\label{pi:discrete-detection-s3}

We begin with an algebraic observation. Let \(R\) be a commutative algebra (here
a spherical Hecke algebra at good places) acting on a vector space \(M\),
together with a commuting operator \(F_a\) (a Frobenius). Suppose that
\[
P(F_a)=0,\qquad P\in R[T],
\]
that all roots of the specialization \(P_s\) have absolute value one,
and that every \(x\in M\) is killed by \(Q_x(F_a)\) for a polynomial \(Q_x\) with
scalar coefficients all of whose roots have absolute value strictly less than
one. Then \(M_{\mathfrak m_s}=0\). Indeed
\[
\operatorname{Res}_T(Q_x,P)\,x=0
\]
by the resultant identity, and this element of \(R\) does not vanish at \(s\).
The argument also works with the inequality reversed, under the opposite
convention.

For a finite-dimensional representation of \(\widehat G\), choose a representation
of the global \(L\)-group whose restriction to the geometric part contains it,
inducing over the finite based group if necessary, and coalesce to one leg,
with the tensor product representation \(B\); with no legs, insert the trivial
leg. On the compactly supported stalk at \(a\) we use \cite[Lemmas 1.3.7 and
1.3.10]{iiaXue} and, for a general group, \cite[\S6.0.5, Lemmas 6.0.6--6.0.7
and Theorem 6.0.12]{iiaXue}: the specialization is an isomorphism in the colimit
over the truncations by instability. The coefficients of the relation for the
single leg are obtained from the spherical operators on the disjoint locus by
creation, Frobenius and annihilation, which is why the relation holds on the
stalk \emph{at} \(a\); there these operators commute with the Frobenius of the
residue field. The partial Frobenius of the single leg to the power \(\deg a\) is
this Frobenius, and its polynomial specializes, in the chosen convention, to
\[
P_s(T)=\det(B(t_a)-T)
\]
for the split Satake class \(t_a\). These equalities concern the colimit;
\cite[Lemma 6.0.6]{iiaXue} allows the truncation bound to be increased.

In degree \(i<0\), every vector comes from one finite truncation on the fiber
defined over the residue field, and the finite-dimensional span of its
Frobenius translates has all eigenvalues of absolute value at most
\(q_a^{i/2}<1\), by the weights of compactly supported cohomology in the
relative normalization of weight zero (this bound is justified at the end of
\S\ref{pi:discrete-detection-s6}). No stability of that truncation under the
whole spherical algebra is needed. The elimination above gives
\begin{equation}\label{pi:discrete-detection-1}
\big(H^i u_c^*T_V A\big)_{\mathfrak m_s}=0
\qquad(i<0)
\end{equation}
at all repeated basic classes, first at compact open levels and then on smooth
vectors. For a constituent of the restriction of a global representation use
its retract on the geometric side; in the pinned case the larger
representation can be used throughout the weight argument.

Now let \(D_c=(u_{c!}Y_c)^{\boxtimes r}\) for an irreducible discrete series
\(Y_c\). The same vanishing holds for \(\operatorname{Hom}^i(D_c,T_V A)_{\mathfrak
m_s}\), \(i<0\): basic adjunction and a bounded resolution of the smooth source
by finitely generated compactly induced projectives reduce negative total
degree to negative cohomology at compact open levels, all maps are linear over
the Hecke algebra at good places, and algebraic localization is exact. Apply
this to each free term of \S\ref{pi:discrete-detection-s2}, allowing a retract
on a component. Compactness of \(D_c\), commutation of algebraic localization
with filtered colimits and passage to retracts give
\begin{equation}\label{pi:discrete-detection-2}
\operatorname{Hom}^i(D_c,(j_*W)\star A)_{\mathfrak m_s}=0
\qquad (i<0)
\end{equation}
for every finite-dimensional representation \(W\) of \(C\); here \(j\) is the open
inclusion of \S\ref{pi:discrete-detection-s2}.

\subsubsection{Detecting the localized map by an excursion operator}\label{pi:discrete-detection-s4}

Let \(D_b=(u_{b!}X)^{\boxtimes r}\), and let \(f:D_b\to A\) be the map adjoint to
the intertwiner of item 3 of \S\ref{pi:discrete-detection-s1}. We claim that
\begin{equation}\label{pi:discrete-detection-3}
[\,D_b\xrightarrow{f} A\longrightarrow \mathcal L A\,]\ne0
\quad\text{in }\operatorname{Hom}^0(D_b,\mathcal L A)_{\mathfrak m_s}.
\end{equation}

The comparison needed is the following. On the space with no legs at \(b\),
create \(n\) copies of the pair \(V,V^\vee\) at each place \(v_i\) by
coevaluation, let powers of \(u\) act on the first entries, and take the linear
combination defining \(w^{\otimes n}\). For the creation it suffices to identify
the whole unit summand on the partial diagonal, as explained in
\S\ref{pi:discrete-detection-s6}; for the action of \(u\) we require that the
comparison of cohomology be equivariant. No comparison is required for the
subsequent annihilation by arbitrary global entries.

\paragraph{The linear form.}
A semisimple global parameter has a finite subset of values with closed
simultaneous orbit under the dual group and the same centralizer. For example,
take finitely many values spanning the full algebra generated by the image in a
faithful linear representation of the semidirect product, the diagram values
included. The parameter is completely reducible there, since the global image
has reductive closure in characteristic zero and the invariant subspaces are
determined by the span. To see directly that the orbit is closed: if a
cocharacter of the dual group has limits on the chosen values, then in that
faithful representation it has limits on all values, by linear span, so the
whole global image lies in the corresponding parabolic subgroup of the
semidirect product; by complete reducibility it is conjugated into the Levi
subgroup by the unipotent radical, which lies in the identity component. This
is the criterion for closed orbits. (Equivalently, a reductive subgroup of that
parabolic subgroup is conjugate into the Levi subgroup, by the vanishing of
first cohomology on the successive vector quotients of the radical.)
Commutation also passes through linear spans. We can enlarge the finite set to
contain every value used in a fixed power of \(w\).

With paths and frames chosen, consider the simultaneous diagonal action of the
dual group on the product of the output representations, with the prescribed
pinned identifications at the places \(v_i\). The vector
\(w(\sigma_{\rm loc})^{\otimes n}\) is nonzero and fixed by the global
stabilizer: it is a symmetric power of one nonzero vector, and the stabilizer
acts through its image in the product of the local centralizers. By
reductivity of this stabilizer, the line spanned by the vector has a
stabilizer-invariant complement; choose a linear form invariant under the
stabilizer with value one on the vector. Transport defines an equivariant
linear form on the closed global orbit. Restriction of regular functions to
that orbit is surjective, so exactness of rational \(\widehat G\)-invariants,
after tensoring with the dual of the representation, extends this form
equivariantly to the affine space of values. The contracted polynomial is
invariant, with value one at \(\sigma\). Such an
invariant is realized by a finite sum of matrix coefficients with tensor
contraction: insert an identity slot to pass from simultaneous conjugation to
invariants at the two ends, using \(g_i g_0^{-1}\). For a finite pinned action,
each representation of \(\widehat G\) embeds into its induced representation, and
one projects to the prescribed component using the chosen frame of the finite
permutation representation; equivalently, use regular functions on the given
components of the finite semidirect product, extended by zero to the others.
This is exactly an excursion operator in the usual sense, with the given
paths.

This excursion operator factors through the operation defined by
\(w^{\otimes n}\). Keep the slots that define \(w^{\otimes n}\) distinct from
all the slots used to extend the linear form, even where the corresponding
elements of the Weil group agree. Work on the Hecke-finite part of the
cohomology in degree zero, in the limit over the truncations, with the legs
transported to a common geometric generic point along the chosen paths, and
use the creation and annihilation morphisms in the presence of legs already
created \cite[\S12.3.4, (12.18)--(12.20)]{VL}. Write the extended linear form
as a sum of contractions with matrix coefficients of the additional values.
Each such coefficient is obtained by creating an additional pair
\(D\otimes D^\vee\) by coevaluation, acting by the corresponding element of
the Weil group on its first slot and keeping both slots; identity slots carry
the identity element, and the final contraction of each tensor word is
invariant under the diagonal dual group, by exactness of invariants in the
lift to matrix coefficients. These additional creations commute with the
actions in the old slots, by functoriality in the new representation and
coalescence on disjoint sets of indices, and actions on disjoint slots commute
with each other. So the same excursion operator is obtained by first
performing the old creations and the linear combination of old actions
defining \(w^{\otimes n}\), then creating and acting in the additional slots,
and finally contracting. In particular it vanishes on every vector killed by
the first of these operations. This reordering takes place entirely in global
cohomology, after the comparison of the old slots in
\S\ref{pi:discrete-detection-s6}.

\paragraph{Proof of \eqref{pi:discrete-detection-3}.}
On a generalized eigenspace of the excursion operators, an excursion operator
with value one is invertible, since there it is one plus a nilpotent. So, for
each \(n\), the composite of \(f\) with the operator \((w^{\otimes n})_A\) defined
by \(w^{\otimes n}\) through the spectral action is nonzero: otherwise its
restriction in degree zero to the chosen cusp form would vanish, even after the
annihilation above. The invariant function is applied only \emph{after} the
operator \(w^{\otimes n}\); one cannot test the local \(\ell\)-adic
\(L\)-parameter, whose orbit is not closed, by invariant functions of the local
values alone. The class \((w^{\otimes n})_A f\) is an eigenvector for the
spherical character \(s\), by the equivariance of \(f\) and of the operator, so it
remains nonzero after localization at \(\mathfrak m_s\). The tensor power factors
through the symmetric power, so the operator given by the symmetric power is
nonzero as well. By compactness of \(D_b\), the map \(D_b\to\mathcal B_w\star A\) is
nonzero after localization at \(\mathfrak m_s\), since no transition map of the
colimit kills the class of \(f\). The isomorphism of
\S\ref{pi:discrete-detection-s2} carries it to the composite through \(\mathcal
L A\), which proves \eqref{pi:discrete-detection-3}.

\subsubsection{No shifts}\label{pi:discrete-detection-s5}

Since \(\mathcal L A\) is local, \eqref{pi:discrete-detection-3} is a nonzero class
out of \(\mathcal L D_b=P_b(X)^{\boxtimes r}\). In particular \(P_b(X)\ne0\), which
is (i); apply this to each discrete series with semisimple parameter \(\theta\),
with its own global choice. By Proposition~\ref{pi:one-leg-ff} and
\S\ref{pi:one-leg-s7}, the transported action on sums of shifts of irreducible
discrete series is unital. Finite-dimensional representations preserve compact
objects, by rigidity and continuity of the adjoint, so each output on an
irreducible object is a finite sum of shifts; and a nonzero representation
cannot kill an irreducible object, since the unit is a summand of
\(W^\vee\otimes W\).

Suppose that \(P_b(X)[t]\) occurs in \(W\star P_c(Y_c)\). Take the \(r\)-fold
external tensor product of its inclusion and of its projection, at the \(r\)
distinct places of \S\ref{pi:discrete-detection-s6}. Their composite on
\(\mathcal L D_b[rt]\) is the identity, so this is a direct summand of
\(W^{\boxtimes r}\star\mathcal L D_c\); composing the projection with the shift of
\eqref{pi:discrete-detection-3} gives a nonzero class in
\[
\operatorname{Hom}^{rt}\big(W^{\boxtimes r}\star \mathcal L D_c,\mathcal L A\big)_{\mathfrak m_s}
\simeq
\operatorname{Hom}^{rt}\big(D_c,(j_* (W^\vee)^{\boxtimes r})\star A\big)_{\mathfrak m_s}.
\]
The split projection preserves nonvanishing after localization, since the
Hecke algebra at good places acts on the target. The isomorphism uses tensor
adjunction \emph{in the localized category}, and then the adjunction of the
localization. By \eqref{pi:discrete-detection-2}, \(t\ge0\). By rigidity on the
graded semisimple category, \(P_c(Y_c)[-t]\) occurs in \(W^\vee\star P_b(X)\), and the
same argument with the global choice for \(Y_c\) gives \(-t\ge0\). Hence \(t=0\),
which proves (ii).

\subsubsection{Purity and finite stages}\label{pi:discrete-detection-s6}

\emph{Repeating the basic classes.} Globalize the local quasi-split group by the
approximation of torsors of \S\ref{pi:elliptic-tests-s3}, using its based
quotient. Let \(r\) be a positive multiple of the exponent of the absolute
algebraic fundamental group. An extension of the global field in which the
given place splits into \(r\) places \(v_1,\dots,v_r\) is obtained by weak
approximation, by a separable polynomial with distinct roots at that place and
an Eisenstein condition elsewhere. For each basic \(c\), the family with value
\(c\) at each \(v_i\) and trivial elsewhere has zero sum in the global
coinvariants; the maps from the local coinvariants to the global ones agree
after the identifications by base change. So \cite[Proposition 15.6]{piKot2}
gives a global basic class with exactly these localizations. The group is
semisimple, so only finitely many \(c\) occur, and we may shrink the good open
set so that the representatives are integral simultaneously. So there is no
global obstruction of degree in this construction; we need not choose one
nontrivial place with all other local classes trivial.

\emph{The object \(A\).} Use the compact pushforward along the localization map
at the places \(v_i\), with the usual restrictions and levels at the other places
where local data are prescribed. The change of basic class is \cite[Proposition
2.9]{iiaLH}. The cohomology with moving legs and the comparison with the
Hecke operators at good places are \cite[Theorem 5.11 and Remark 5.7]{iiaLH}.
For the restriction to a nontrivial basic class, exactly what is imported is
the \emph{first} computation in the proof of \cite[Proposition 6.12,
p.~45]{iiaLH}, which ends before Conjecture 6.10 is invoked: one works on the
full sum over the locally trivial rational classes and then takes invariants
under compact open subgroups. The levels at the places of prescribed local
data are cofinal, which allows further prescribed ramification, including the
places used in the limit of traces. For a finite-dimensional representation of
\(\widehat G\) one can always take a summand, after restriction to the connected
dual group, of a global induced representation; keep the whole representation
for \eqref{pi:discrete-detection-1}.

\emph{The part of the comparison of morphisms that is needed.} The adjoint
representation, its exterior powers and their tensor products used for \(w\)
extend to the global pinned group; use the same representations, with their
duals, at the places \(v_i\). We need only the following two features of the
proof of \cite[Theorem 5.11, pp.~38--40]{iiaLH}.

\begin{enumerate}
\item The underlying comparison is made \emph{after} merging the legs at each
place \(v_i\), on the geometric fiber; in particular it takes the whole unit
summand of each merged Satake representation to its global geometric
counterpart there. For the precise naturality: on p.~38 the Cartesian squares do
not depend on the sheaf on the bounded Hecke stack; enlarge the bound to a union
containing every summand; pullback, proper base change and compact direct image
in that diagram act on morphisms of these sheaves. On p.~39 the realization
compares the Satake sheaf on the same geometric Grassmannian, and the remaining
functors are applied to it. In characteristic zero the isotypic summand of the
unit is intrinsically the direct sum of all irreducible summands supported at
the identity modification, and this description is preserved by the Satake
comparison (the IC sheaves and the identity point agree), also in a splitting
frame. Its multiplicity space is a finite-dimensional vector space on the
geometric fiber, and its inclusions act by the identification of the spaces
with no legs tensored with the multiplicity vectors. The reduction to merged
representations on p.~38 is exactly geometric coalescence on the global side
and restriction to the diagonal on the local side; equivalently, use the left
square of the diagram in \cite[Corollary 5.12]{iiaLH} before the annihilation.
No comparison of chosen bases of these multiplicity spaces is needed.
\item On the same underlying comparison, the actions of the \emph{separate}
local Weil groups agree, by \cite[Theorem 5.11]{iiaLH}; they are restored in the
last step on pp.~39--40, using the individual nearby cycle functors. For the
statement on cohomology see also \cite[Remarks 5.7 and 5.13(1)]{iiaLH}. Use
matched tame coordinates in the discretization; a simultaneous nonzero
rescaling of the tame line does not affect nonvanishing. The change to a basic
class is made before this computation, by \cite[Proposition 2.9]{iiaLH}, with
the comparison at that basic class given by the first step of the proof on
p.~45, which precedes the use of Conjecture 6.10 there; it preserves the identity modification and the pinned
representations.
\end{enumerate}

Here is why feature 1 suffices even for repeated copies. At each place \(v_i\)
put \(U=V^{\otimes n}\), with the \(n\) positions acted on by \(u\) first. Every
local creation into \(U\otimes U^\vee\) in its geometric unit summand is the
canonical coevaluation followed by an endomorphism of \(U^\vee\) alone, by tensor
adjunction, and this endomorphism commutes with the actions in the first
positions. So if the operator defined by \(w^{\otimes n}\) vanished after \(f\),
it would vanish for the whole space of creations, also for the tensor product
over the places \(v_i\); by features 1 and 2 it would then vanish on the global
canonical creation used in \S\ref{pi:discrete-detection-s4}. Hence the
argument for nonvanishing there is valid. In particular, arbitrary polynomial
projections after independent local actions need not be compared: the final
annihilation is made only in global cohomology, with the usual composition law
of excursion operators.

\emph{Finding the vector.} Use one depth-zero auxiliary supercuspidal
representation (\S\ref{pi:discrete-globalization-s3}) at a sufficiently large
split place. Its Fargues--Scholze parameter is elliptic, by regularity on the
finite torus and the Coxeter position. This works in every isogeny type. The
trivial group needs no auxiliary choice.

Apply Theorem~\ref{pi:discrete-globalization-result1} to the global form for
\(b\), prescribing that supercuspidal representation and \(X\) at the \(r\) places
\(v_i\). In the cuspidal part of the full sum over rational classes, take an
intertwiner from the product with the fixed auxiliary representation and a
fixed character of the spherical Hecke algebra at a further split good place;
the automorphic representation provided by the theorem supplies it, after the
other places are fixed. Apply to this automorphic constituent, at a level at
which \(a\) is a good place, V.~Lafforgue's decomposition, the polynomial
projector and the argument on the full sum over rational classes of
\S\ref{pi:discrete-globalization-s3}. The projected copy keeps the
prescribed local components and the additional spherical Hecke character,
because the projector commutes with translations. Let \(\sigma\) be the
semisimple Langlands parameter of the generalized eigenspace. Its local
semisimplifications are the prescribed ones, by \cite[Corollary 5.12 and
Remark 5.13(2)]{iiaLH} for the group with the given basic class. The orbit of
the auxiliary
parameter has maximal dimension, so it is not in the boundary of a larger
orbit; hence the restriction of the Langlands parameter to the decomposition
group at the auxiliary place is already elliptic, and the Langlands parameter
lies in no proper parabolic subgroup.

By the purity argument of \S\ref{pi:discrete-globalization-s3}, with the finite
diagram action, the global representation is étale, and the Frobenius-semisimple
local completions are bounded. At the split good place inertia acts trivially,
which gives the required absolute values. At the places \(v_i\), use the
uniqueness of bounded completions (Lemma~\ref{pi:unique-open}). The extra
commuting unipotent part of Frobenius lies in the finite centralizer \(C\), by the
computation of the stabilizer in \S\ref{pi:one-leg-s3}, so it is trivial. Thus
the local \(\ell\)-adic \(L\)-parameters lie in \(O\).

\emph{Weights at finite stages.} In \S\ref{pi:discrete-detection-s3} the relative
normalization of the IC complex is essential. On the smooth open subset of the
local model one uses the relative dimension for both the shift and the half
twist; equivalently, remove the shift and the half twist of the base of the
legs from the absolute IC complex of weight zero. Ordinary pullback to the
closed fiber then has weights at most zero. This applies to the bounded charts
of the moduli of shtukas, by the smooth local model, and to their open
truncations by instability; see \cite[\S\S3.2--3.3]{iiaLH} and
\cite[\S1.3.1]{iiaXue}. For the normalization, also for a nonsplit group, see
\cite[D\'efinitions 4.1 and 4.7, Th\'eor\`eme 12.16 and \S12.3.2,
(12.12)--(12.13)]{VL}: for sufficiently deep jets the map from a bounded chart
to the quotient of the bounded affine Grassmannian is smooth, and the
coefficient is the pullback of the Satake sheaf of Th\'eor\`eme 12.16, with
degree and weight normalized relative to the base of the legs. Over a
splitting cover this sheaf is a sum of intersection complexes with this
normalization, tensored with multiplicity spaces on which the Galois group
acts through a finite quotient, hence of weight zero. If \(d\) is the
dimension of the base of the legs, the two normalizations differ by the shift
and twist \([-d](-d/2)\), which preserves the condition that the \(j\)-th
cohomology sheaves have weights \(\le j\); this condition is also preserved by
restriction to a fiber over the base of the legs. One may deepen the level on
each bounded truncation to remove stabilizers, and then take invariants under compact open subgroups.
\cite[Theorem 3.3.1 and Corollary 3.3.4]{iiaWII} give the upper bound under
compact pushforward. In detail, the shifted and twisted relative complex has
weights \(\le0\) in the complex convention, so its \(j\)-th cohomology sheaf has
weights \(\le j\), and the spectral sequence for compactly supported
cohomology has terms of weights at most \(i+j\) in bidegree \((i,j)\).
Subquotients and extensions preserve this upper bound. On a bounded chart
at a fixed level the spectral sequence is finite, and invariants under
compact open subgroups are exact in characteristic zero. All direct limits
in \S\ref{pi:discrete-detection-s3} are taken after this estimate.

\subsubsection{Range of the coefficient field}\label{pi:coefficients-s1}

The construction of the regular kernel and the detection results of this
section hold with coefficients \(\overline{\mathbb Q}_\ell\) for every prime
\(\ell\ne p\), including \(\ell=2\) when \(p\ne2\); this is the range used in
Theorem~\ref{pi:coefficients-result1}. For a basic class \(b\ne1\), the steps of \S\ref{pi:discrete-detection-s6} are
carried out directly. Use \cite[Proposition 2.9]{iiaLH} to change the basic
class, and apply \cite[Theorem 5.11, with Remarks 5.7 and 5.13(1)]{iiaLH} to the
new group. Taking invariants under compact open subgroups of the usual
restriction amounts to evaluating on compact induction, hence on its extension
by zero before restriction. This gives exactly the first display in the proof
of \cite[Proposition 6.12]{iiaLH}, without using that proposition. The
comparison of the Weil actions is on cohomology, and the geometric unit
summand is compared before any spectral decomposition. The condition on the
coefficient prime in \cite[\S6.1 and footnote 11]{iiaLH} starts \emph{after}
\S5 there and concerns the global stack of local systems, which the computation
above does not use.

In detail, for the identification of the action of invariant functions one can
use \cite[Corollary 5.12 and Remark 5.13(2)]{iiaLH} on the new group. The passage
to the generalized eigenspace of the cusp form and its weights uses the usual
decomposition by excursion operators and purity, as in the argument for the
vector in \S\ref{pi:discrete-detection-s6}, in particular
\cite[Lemmas 3.5--3.6]{piGHS}. These statements, the weights of compactly
supported cohomology, and the linear algebra on that generalized eigenspace
require characteristic zero with \(\ell\ne p\). The Fargues--Scholze parameters
of smooth irreducible representations do not depend on \(\ell\), by
\cite[Theorem 1.1 and Corollary 6.3]{iiaMS}; this is used only for the
semisimple parameters. So in occurrence, in the tower, in the spherical
computations and in the changes of depth or of field one can keep every
auxiliary condition on the prime in the proofs, and transport the resulting
statements about complex smooth representations and their semisimple
parameters. The induction on rank then works
at each prime in use, with the local tensor action and the above detection at
that prime. This proves the stated range, independently of the comparison of
individual enhancements in \S\ref{pi:prime}.
\space
\subsection{Stability of the regular sum}\label{pi:stable-action}

Let \(G\) be a quasi-split semisimple group over a local function field, and
\(\Phi\) a discrete \(L\)-parameter with finite centralizer \(C\); keep the
conventions on coefficients and Frobenius of \S\ref{pi:discrete-detection}.
Put \(Z=Z(\widehat G)^\Gamma\) and \(\bar C=C/Z\). For a representation \(W\) of
\(C\), the operation \(F_W\) acts on the discrete series with semisimple
parameter \(\theta\), on all basic inner forms, through the action of
\S\ref{pi:one-leg-s7} (by Theorem~\ref{pi:discrete-detection-result1} it
preserves direct sums of such discrete series in degree zero). On the
quasi-split group put \(T_0=F_{k[\bar C]}\). Let \(G_{\rm sc}\) be the simply
connected cover of \(G\), with the centralizer \(C_*\) of the projected
parameter, and put \(T_*=F^{G_{\rm sc}}_{k[C_*]}\). Write \({\rm res}\) for
restriction of representations from \(G(F)\) to \(G_{\rm sc}(F)\).

\begin{proposition}\label{pi:stable-action-prop}
\begin{enumerate}[(i)]
\item On the strongly regular elliptic set of the quasi-split group, for the
characters of discrete series with semisimple parameter \(\theta\),
\begin{equation}\label{pi:stable-action-1}
|\bar C|^{-1}T_0=P_{\rm st},
\end{equation}
where \(P_{\rm st}\) is the arithmetic mean over the rational conjugacy classes
in each stable class. In particular, for every discrete series \(X\)
with semisimple parameter \(\theta\), the elliptic character of \(T_0X\) is
stable.
\item On multiplicity vectors of the same discrete series,
\begin{equation}\label{pi:stable-action-2}
[C_*:\bar C]\,{\rm res}\, T_0=T_*\, {\rm res}.
\end{equation}
\end{enumerate}
\end{proposition}

These statements come before generation. Equation~\eqref{pi:stable-action-2}
gives the semisimple case of \eqref{pi:regular-restriction}, which is used in
central descent (\S\ref{pi:central-descent-s4}).
The proof computes the elliptic character of one Hecke operator, for the
quasi-minuscule representation, on the basic stratum (\S\S\ref{pi:stable-action-s1}
and \ref{pi:stable-action-s2}). The character formula gives a sum of
translations on the rational classes in a stable class. Its difference from
the dimension operator detects the constants on those classes, and on the
spectral side the normalized regular idempotent of \(\bar C\)
(\S\ref{pi:stable-action-s4}).

\subsubsection{Comparison with the action before localization}\label{pi:stable-action-s1}

Let \(v\) be the inclusion of the union of the basic strata, and
\(P=\mathcal L v_!\), with the adjunction of
Proposition~\ref{pi:one-leg-ff}. We claim: if \(X\) is a discrete series with
semisimple parameter \(\theta\) on a basic form, and \(H\) is any
finite-dimensional representation of \(\widehat G\), then on the basic groups
\begin{equation}\label{pi:stable-action-3}
\Theta_{F_{H|_C}X}^{\rm ell} =
\Theta_{\,v^*T_H v_!X}^{\rm ell}.
\end{equation}
On the right, the character is the alternating sum over the cohomology, and
\(T_H\) is the Hecke operator in the unnormalized convention. On both sides the
basic class moves by the same rule: a weight of \(H\) on \(Z\), unnormalized, is
subtracted from the Kottwitz class of the input. Indeed, in terms of the
outgoing reduction this is addition of degrees of bundles, first for a split
torus and then for all weights in the Schubert bound. For a homogeneous
representation of \(C\), use that it embeds into the restriction of a
representation of \(\widehat G\) of the same weight, by extending matrix
coefficients from the closed subgroup and taking the central summand.

\begin{proof}[Proof of \eqref{pi:stable-action-3}]
The Grothendieck group of compact objects of the localized category is free on
the classes \([P(X)]\), by Proposition~\ref{pi:one-leg-ff},
\S\ref{pi:one-leg-s7} and Theorem~\ref{pi:discrete-detection-result1}. All the
discrete series here are compact objects, and the localized inclusion is
continuous. The object \(T_H v_!X\) is compact, by rigidity. Its support lies in a
bounded open substack, since the identity of a compact object factors through
one of the extensions by zero of its restrictions to such opens. Its
restrictions to the strata are compact, by \cite[\S1.3, p.~6]{piHHS}, hence
bounded with finitely generated cohomology. On every stratum the invariant
functions on the stack of \(L\)-parameters act through the given semisimple
parameter, by naturality of the spectral action and the computation of the
normalized action in \S\ref{pi:one-leg-s3}; the Bernstein argument there shows
that the cohomology has finite length.

Use the finite filtration by strata. We need two computations showing that
classes vanish, both made \emph{after localization, in the category of
compact objects}.

\begin{itemize}
\item On a nonbasic stratum \(c\), the automorphism group has positive split
central rank, by the Newton homomorphism. For an irreducible representation
\(\tau\) of this group, take a rational character whose valuation \(\nu\)
is nontrivial on the center, and let \(Y=\tau\otimes k[t^{\pm1}]\), with the action
multiplied by \(t^{\nu(g)}\). A central element of valuation \(m>0\) acts by a
scalar times \(t^m\), so a cyclic generator in degrees \(0,\ldots,m-1\)
generates the whole smooth module. After forgetting the action of the Laurent
polynomials, this module is compact, by noetherianity of the Bernstein blocks
and finite homological dimension. The cone of \(t-1\) is \(\tau\). Since \(i_{c!}\)
preserves compact objects, \([\mathcal L i_{c!}\tau]=0\).
\item On a basic form, for a normalized induction \(i_Q\tau\) from a proper
Levi subgroup, use the same family on the Levi subgroup. Induction followed by
extension from the basic stratum preserves compactness, by \cite[Corollary
2.2.1(1) and Theorem 1.2.1(1)]{piHHS}, in the presentation with this form as
base point. Hence \([P(i_Q\tau)]=0\). Such an induction also has zero
character on the regular elliptic set, by the formula for characters of
induced representations.
\end{itemize}

In the Grothendieck group of representations of finite length on the basic
strata, use standard modules. Subtracting standard modules does not change the
semisimple parameter, by the compatibility of semisimple parameters with
parabolic induction. Every standard module other than a tempered irreducible
representation of the whole group is properly induced. A tempered irreducible
representation with semisimple parameter \(\theta\) is a discrete series,
since a unitary proper induction would give a positive-dimensional
centralizing torus of its unique bounded completion. So in both computations
the same sum of discrete series survives. The localized class of the original
object is \([F_{H|_C}P(X)]\) in the transported notation, by the projection
formula on the open orbit. By Theorem~\ref{pi:discrete-detection-result1}(ii)
this gives exactly \eqref{pi:stable-action-3}.
\end{proof}

\subsubsection{The geometric trace in equal characteristic}\label{pi:stable-action-s2}

For each absolutely simple factor, let \(\mu\) be the highest short root of
the dual group on that factor, and zero on the others; in the simply laced
case, the highest root. Put \(H=V_\mu\) and \(n=\dim H\). On the quasi-split group
let \(g\) be strongly regular elliptic with centralizer \(T\), and write
\[
A_T=\ker\big(X_*(T)_\Gamma\longrightarrow\pi_1(G)_\Gamma\big)
\]
for the group acting simply transitively on the rational classes in its
stable class, by the Kottwitz identifications for the torus and the group.
Choose a geometric frame, so that the weights of \(H\) become cocharacters of
\(T\), and write \(g_{[\lambda]}\) for the element of the rational class
translated by \([\lambda]\in A_T\). We claim
\begin{equation}\label{pi:stable-action-4}
\Theta_{v_1^* T_H v_{1!} X}(g)=
(n-|W\mu|)\Theta_X(g)+\sum_{\lambda\in W\mu}
\Theta_X(g_{[\lambda]}).
\end{equation}
The sign of all translations can be changed simultaneously, since
\(-W\mu=W\mu\). We verify \eqref{pi:stable-action-4} geometrically, with the
trace formalism of Hansen--Kaletha--Weinstein~\cite{piHKW} on the
equal-characteristic fiber.

\paragraph{Integral structures.}
The discrete series \(X\) has an admissible invariant lattice over the integers
of a finite extension of \(\mathbb Q_\ell\). Indeed, use a global model and
Theorem~\ref{pi:discrete-globalization-result1}, keeping fixed vectors away
from the place. At a compact open subgroup at which \(X\) has invariants, the
space of cusp forms is finite-dimensional and defined over a number field in
its realization by functions: the support lies in a fixed finite set, and the
cuspidality equations have rational coefficients, with rational Haar
normalizations. The finite-dimensional image of the rational Hecke algebra of
the level is defined over a number field, so the desired irreducible
constituent of the semisimple space of cusp forms can be selected over a finite
extension of \(\mathbb Q_\ell\) (enlarged for any finite choices). Its translates
generate a model of \(X\), by the correspondence between irreducible
constituents and their invariants at the level inside the space of cusp
forms. Intersect with the integer-valued functions: at each compact open level
the space of invariants is finite-dimensional with finite support, so this is
a full lattice there. Averaging over pro-\(p\) open subgroups is integral and
exact.

Use the integral standard Satake object of \cite[VI.7.9--10]{iiaFS}, with
compatible half twists, and reduce it modulo all powers of a uniformizer of
the coefficients. It is the perverse \(!\)-extension from the open orbit, so it
gives the irreducible object of highest weight \(\mu\) after inverting \(\ell\),
by semisimplicity and the defining adjunction. The fiber functor is finite
free of rank \(n\), with total cohomological parity \(\langle 2\rho_G,\mu\rangle\),
which is even because \(\mu\) lies in the coroot lattice. The integral extension \(v_{1!}X^\circ\) and its
reductions are universally locally acyclic, in the sense of \cite[Theorem
3.1(iii),(v)]{iiaMS} tested on compact objects, after relative change of
coefficients (compare \cite[VII.7.9]{iiaFS}): the stalk on the open stratum has
perfect invariants under compact pro-\(p\) subgroups, and all other stalks
vanish. Hecke transforms keep this property. Equivalently, evaluate on the
compact generators \(i_{c\sharp}{\rm c\!-\!Ind}_K 1\), and move the Hecke operator
to the source through the dual finite-dimensional representation, which
preserves compactness. This proves perfectness over the coefficient ring and
compatibility with reduction, by finite cones and retracts of these compact
generators. So it suffices to prove equality of the torsion trace
distributions for every reduction. For a function bi-invariant under a fixed
pro-\(p\) open subgroup, one takes the alternating trace of an endomorphism of
its perfect complex of invariants, and inverts \(\ell\) only after taking
compatible traces.

\paragraph{Geometry at the divisor.}
Work over \(S={\rm Spd}\,C_0\), with \(C_0\) an algebraically closed perfectoid
field containing the local field, and write \(t=\pi-\pi(C_0)\) for a parameter
at this graph of degree one. Over a perfectoid \(C_0\)-algebra \(R\) the
completed ring of the disc is \(R[[t]]\), as one sees by successively taking
quotients by \(t^m\) on the punctured disc. Separable splittings lift from \(C_0\)
to the disc, by formal étaleness. So the bounded affine Grassmannian and the
action of positive jets on this fiber are the algebraic ones of equal
characteristic, after perfection and the diamond functor of
\cite[\S5.3]{piHKW}. Indeed, torsors over the disc trivialize locally by lifting
frames from \(t=0\); the bounded lattice conditions are read between two fixed
power lattices in a faithful representation, with the reduction to \(G\) in the
loop quotient; and this gives the same quotient by positive loops as for the
split algebraic Grassmannian on perfect algebras. The reduced Schubert bound is
determined on geometric points. Truncating the acting positive loops above the
pole bounds gives a smooth finite jet group \(J_m\), after perfection. The
argument uses a geometric divisor and does not require the representation of
a single factor to descend by itself.

On the regular locus of the jet group, after choosing a torus for its
reduction, conjugate the jet into the torus jets; this works successively on
the kernels of the truncations of jets, since \({\rm Ad}(g)-1\) is invertible on
root directions, with a residual ambiguity in the normalizer. Its fixed points
on the bounded Grassmannian are the positions \(W\mu\) and \(0\). Indeed, on a
semi-infinite orbit at a torus position, filter the unipotent coordinates by
height; at the first nonzero quotient a fixed vector would be killed by
multiplication by \(\alpha(g)-1\), a unit, also on the truncated root lattices.
The two dominant positions in the bound are exactly \(\mu\) and \(0\), by the
theory of quasi-minuscule roots. On the chart of regular torus jets, the
resulting disjoint closed sections exhaust the reduced fixed scheme, by
equality on geometric points; this suffices after perfection. For a rational
strongly regular element the required reduction is along \(F\hookrightarrow
C_0\), so strong regularity is preserved even when the reduction modulo the
local maximal ideal is singular.

The characteristic class on the regular inertia stack of the quotient by the
jet group is given at each position by its true local term, which is
constant along the chart of torus jets. Indeed, on the regular torus chart the fixed sections computed above
give a disjoint union of copies of the chart after perfection. Hence
the map of inertia stacks over regular jets is \'etale there, and
therefore also after descent. Apply \cite[Theorem~4.6.1 and the last
paragraph of \S4.6]{piHKW} to the bounded Grassmannian with the
action of the smooth jet group \(J_m\). On each section the class is
the locally constant function given by the true local term. It is
constant since the regular torus jets form a connected open subset
of a torus times an affine space. At an open
position, evaluate at a constant regular torus element over \(\overline{\mathbb
F}_q\), of order prime to \(p\). The Satake object on the smooth orbit is the
shifted constant sheaf with its canonical equivariance. Near the fixed point
the open orbit identifies it with the shifted constant integral object on the
algebraic Schubert bound over \(\overline{\mathbb F}_q\), with the graph
correspondence of that automorphism, so by locality this algebraic object
computes the term. Its fixed point is isolated, since the only reduced fixed
points are the torus positions listed above, and \cite[Proposition
5.6.2]{piHKW} applies to the integral object: its true local term is the trace
on the stalk, which is \(+1\) by parity. Reduction of the trace commutes with
the evaluation and coevaluation maps and with proper integration, so the
answer is the same modulo every power of the uniformizer of the coefficients,
also after a finite extension of the coefficients; and \cite[Propositions
5.3.1 and 5.3.2]{piHKW} identify these local terms with those of the
diamonds, after geometric base change. The sum of the terms is \(n\), by
the proper trace formula and the computation of the fiber functor, since a
connected jet group acts trivially on cohomology, by equivariance and local
constancy. So the one remaining term, at the position \(0\), is \(n-|W\mu|\). All
terms are compatible with reduction to torsion coefficients.

\paragraph{From the fixed points to rational classes.}
Over the trivial output, the stack of bounded modifications is the quotient of
this Grassmannian by \(G(F)\). A fixed modification of position \(\lambda\) comes
from the same modification of the torus bundle, whose class in
\(B(T)=X_*(T)_\Gamma\) is \([\lambda]\), up to the common sign. For a split line
this is the formula for degrees; in general it follows by lifting the
cocharacter through a permutation lattice surjecting onto \(X_*(T)\) and using
the chosen lift of the divisor for an induced torus. Since \(T\) is anisotropic,
its Newton point is zero, and since \(\lambda\) is a combination of coroots, the
ambient Kottwitz invariant is zero; so the input is again trivial. After
trivialization the automorphism \(g\) of the torus becomes \(g_{[\lambda]}\):
explicitly, for a representative \(b_T\) of the torus class, trivial in
\(B(G)\), choose \(y\) with \(y^{-1}\sigma(y)=b_T\); then \(ygy^{-1}\) is rational, and
its invariant relative to \(g\) is represented by \(b_T\).

The same description applies in the reverse direction. So the part of the
inertia stack over the elliptic regular open subset on either side lies over
the two trivial opens. Locally on a small chart of a rational conjugacy class,
the cover is a disjoint union of the positions, with stabilizer the identified
\(T(F)\) at each position. For the statement in families use the finite fixed
chart above and the invertible differential of conjugation transverse to a
strongly regular torus: on a sufficiently small torus chart the same \(y\) works
throughout. In particular the map on each rational class is an isomorphism of
charts of the conjugacy stacks, stabilizers included.

Apply \cite[Lemma 4.3.7 and Corollary 4.3.9]{piHKW} to the bounded Hecke
correspondence and restrict to this open part of the inertia stack. The
projection to the output is proper; at the input the computation may be
restricted to the trivial open, by the previous paragraph, which justifies
the use of \(!\)-extension. There the Hecke sheaf with its input is the
exterior product over \([S/J_m]\) of the smooth representation and the local
Satake object, and the relative product formula \cite[Theorem 4.5.3]{piHKW}
applies: the base and its diagonal are cohomologically smooth, since the jet
group is smooth; the bounded Grassmannian is proper of finite dimension; the
classifying stack of the input has the locally pro-\(p\) charts of
\cite[Example 4.2.2]{piHKW} (one may let \(G(F)\) act freely on the analytic group
\(G_{C_0}\)); and the two maps to the base are fine, by the smooth diagonal and
fineness over \(S\). The admissible input and the Satake object are universally
locally acyclic. Taking inertia preserves the fiber product over \([S/J_m]\), since
inertia is formed by finite limits. On a regular torus chart its
pullback is thus the disjoint union, indexed by the fixed positions,
of copies of the input chart. On each copy the product of
\cite[Theorem~4.5.3]{piHKW} is the input distribution multiplied by
the value of the local term on that section. This description descends
since changing the torus frame permutes the sections with their values.

For the measures, \cite[Examples 4.2.3--4.2.5, Proposition 4.4.3 and Lemma
6.3.1]{piHKW} identify the class on the classifying stack with the trace
distribution, by integration along the conjugating group in the torsor chart.
On a torus neighborhood \(U\) avoiding the other Weyl translates, conjugation
identifies the saturated open set with \((G(F)/T(F))\times U\), and passing to its
quotient is integration of the test function in the first variable, with the
Haar measures of the group and of the torus. So the pushforward of the class on each
rational class uses the same Haar measure on the torus and adds one copy, with
no rational Weyl denominator. The computation with torsion coefficients can
use compatible volumes one on pro-\(p\) open subgroups. After inverting \(\ell\),
use the Weyl integration formula on this chart; its Jacobian
\(|\det(1-{\rm Ad}(g)\mid\mathfrak g/\mathfrak t)|\) is the same at the
transferred point. Hence the resulting character is the sum with the stated
coefficients. This proves \eqref{pi:stable-action-4}, by the reduction to
torsion coefficients above and local constancy on the regular locus.

\subsubsection{The two averages}\label{pi:stable-action-s4}

\begin{proof}[Proof of Proposition~\ref{pi:stable-action-prop}]
We prove \eqref{pi:stable-action-1} by identifying one idempotent in two
finite-dimensional spaces: the representation ring of \(\bar C\), and the
functions on the rational classes in a stable class. In rank zero there is
nothing to prove. Otherwise let \(H_\Sigma\) be the direct sum of the
representations \(V_\mu\) of \S\ref{pi:stable-action-s2}, one for each
absolutely simple factor, and put \(n_\Sigma=\dim H_\Sigma\). All weights of
\(H_\Sigma\) lie in the root lattice of \(\widehat G\), so \(Z(\widehat G)\) acts
trivially, and the restriction of \(H_\Sigma\) to \(C\) factors through
\(\bar C\). This representation of \(\bar C\) is faithful: on every simple
factor of the adjoint group the representation \(V_\mu\) is nontrivial, hence
faithful, so the kernel of \(\widehat G\) on \(H_\Sigma\) is \(Z(\widehat G)\), and
\(C\cap Z(\widehat G)=Z\).

In the complex representation ring of \(\bar C\) put
\[
 a=n_\Sigma-[H_\Sigma|_{\bar C}],\qquad e_{\bar C}=|\bar C|^{-1}[k[\bar C]] .
\]
The character of \(a\) vanishes exactly at the identity, since an element of
finite order whose trace in a faithful representation equals the dimension
is the identity; the character of \(e_{\bar C}\) is the indicator function of the
identity. Consequently
\[
 ae_{\bar C}=0,\qquad 1-e_{\bar C}=ad,
\]
where \(d\) is the element whose character is zero at the identity and the
reciprocal of the character of \(a\) elsewhere. This is a computation in the
ring of all class functions, the complexified representation ring; \(d\)
need not extend to \(\widehat G\).

Now fix a strongly regular elliptic stable class of the quasi-split group,
and write \(R\) for the restriction of characters to its torsor of rational
classes. Extended linearly to the complexified representation ring of
\(\bar C\), the operations \(F_W\) act on the multiplicity vectors of
discrete series with semisimple parameter \(\theta\) on the quasi-split
form, as a ring action, by Theorem~\ref{pi:discrete-detection-result1} and
\S\ref{pi:one-leg-s7}; representations of \(\bar C\) have trivial central
weight, so they do not move the basic class. Write
\(\mathrm{sh}_{[\lambda]}\) for translation by \([\lambda]\in A_T\) on
functions on the torsor. Applied to each summand of \(H_\Sigma\),
\eqref{pi:stable-action-3} and \eqref{pi:stable-action-4} give
\[
 R\,F_aY=\mathcal D\,RY,\qquad
 \mathcal D=\sum_{\mu}\sum_{\lambda\in W\mu}\bigl(1-\mathrm{sh}_{[\lambda]}\bigr),
\]
for every such multiplicity vector \(Y\), where \(\mu\) runs over the highest
short roots of the factors. Since \(-W\mu=W\mu\), each translation occurs
with its inverse, so for the counting measure
\[
 (\mathcal Df,f)=\tfrac12\sum_{\mu}\sum_{\lambda\in W\mu}
       \bigl\|f-\mathrm{sh}_{[\lambda]} f\bigr\|^2 .
\]
The classes \([\lambda]\), \(\lambda\in W\mu\), generate \(A_T\). Indeed, the
short roots span the root lattice of \(\widehat G\): this is clear in the
simply laced case; with two root lengths, across a multiple edge of the
Dynkin diagram the difference of a short simple root and its reflection in
the long neighbor is that long root, and the Weyl group is transitive on the
roots of each length of an irreducible system. The root lattice of
\(\widehat G\) is the kernel of \(X_*(T)\to\pi_1(G)\), so right exactness of
coinvariants gives all of \(A_T\). Hence the kernel of the self-adjoint
operator \(\mathcal D\) consists of the constant functions, and its image of
the functions of mean zero.

Apply this to \(Y=F_{e_{\bar C}}X\) and \(Y=F_dX\). The first ring identity gives
\(\mathcal D\,RF_{e_{\bar C}}X=RF_aF_{e_{\bar C}}X=0\), so \(RF_{e_{\bar C}}X\) is constant. The second gives
\(RX-RF_{e_{\bar C}}X=RF_aF_dX=\mathcal D\,RF_dX\), which has mean zero. So \(RF_{e_{\bar C}}X\) is
the arithmetic mean of \(RX\); since \(F_{e_{\bar C}}=|\bar C|^{-1}T_0\), this proves
\eqref{pi:stable-action-1}. The argument applies unchanged when the Galois
action permutes the factors. In particular the elliptic character of every
\(T_0X\) is invariant under conjugation by the adjoint group of the
quasi-split group, which preserves stable classes; this is the direction
used in generation (\S\ref{pi:generation}).

For \eqref{pi:stable-action-2}: the restriction to \(G_{\rm sc}(F)\) is finite,
semisimple, and consists of discrete series with the projected parameter, by
the smooth restriction of \S\ref{pi:central-descent-s1}
(Lemma~\ref{pi:central-descent-result3}) and \cite[Theorem
I.9.6(v)]{iiaFS}, and there are finitely many such discrete series, by
Theorem~\ref{pi:breaks}(ii). At a regular elliptic \(x\in
G_{\rm sc}(F)\) whose image under the isogeny \(\mathrm{pr}:G_{\rm sc}\to G\) is strongly
regular, the character of \({\rm res}\,X\) is \(\Theta_X(\mathrm{pr}(x))\). To check this also for
inseparable isogenies, integrate a small function on \(G_{\rm sc}(F)\) supported
in the common regular open set. The resulting operator has finite-dimensional
image, by admissibility of \({\rm res}\,X\); an arbitrarily small compact open
projector in \(G(F)\) fixes that image, so one may compute the trace after
smoothing with that projector. This is the integral of the averaged character
of \(X\), which equals the pullback on the compact support for sufficiently small
projectors.

The map of torsors of rational classes is surjective with fibers of equal
size: on the translation groups it is the map from the coinvariants of the
coroot lattice onto the kernel defining \(A_T\), and transporters are
functorial. Hence pullback commutes with the arithmetic means. The points with
strongly regular image are dense in every regular covering torus, by
dominance of the isogeny of tori, in the sense that their complement has empty
interior on local points. Thus
\[
|\bar C|^{-1}{\rm res}\,T_0=|C_*|^{-1}T_*\,{\rm res}
\]
on elliptic characters, hence on multiplicities, by
Proposition~\ref{pi:elliptic-orthogonality}. This proves
\eqref{pi:stable-action-2}.
\end{proof}
\space
\subsection{Groups with split center}\label{pi:central-period}

Let \(G\) be a connected quasi-split reductive group over a local function
field, and \(\Phi\) an \(L\)-parameter that is discrete modulo center and bounded
up to a real central twist. Let \(\rho\) be its \(\ell\)-adic \(L\)-parameter and
\(\theta\) its semisimple parameter, and put \(Z=Z(\widehat G)^\Gamma\),
\(C=Z_{\widehat G}(\Phi)\) and \(\bar C=C/Z\). Let \(A\) be the maximal split
central torus of \(G\), \(\Lambda=X_*(A)(\varpi)\subset A(F)\) the \emph{central lattice} of
values of its cocharacters at the uniformizer \(\varpi\) whose image under the
reciprocity map of \S\ref{pi:three} is the class of \(f\) in \(W_F^{\rm ab}\),
and \(\omega\) the character of \(\Lambda\) determined
by \(\rho\) (\S\ref{pi:central-period-s1}). Here \(C^\circ=Z^\circ\), so that
\(C_d=1\) and \(B_\Phi=C\) in \eqref{pi:notation}; the irreducible
representations of \(\bar C\) are exactly the enhancements of trivial central
weight. By the
\emph{discrete series with semisimple parameter \(\theta\)} we mean, in this
subsection, all essentially square integrable irreducible representations
with semisimple parameter \(\theta\), on the basic inner forms in question.
We use the conventions on coefficients of characteristic zero of the
preceding subsections. Write \(v\) for the inclusion of the union of the
basic strata. Let \(G_{\rm sc}\to G\) be the simply connected cover of the
derived group, \(C_*\) the centralizer in \(\widehat G_{\rm ad}\) of the
projected \(L\)-parameter, \(T_*=F^{G_{\rm sc}}_{k[C_*]}\) as in
\S\ref{pi:stable-action}, and \({\rm res}\) restriction from \(G(F)\) to
\(G_{\rm sc}(F)\).

Write \(\Phi=\Phi_0\chi_y\) as in \eqref{pi:ordinary-kernel-3}. Since \(\Phi\)
is discrete modulo center, \(y\) is central, so \(L=G\), and \(\Phi_0\) is a
bounded \(L\)-parameter of \(G\) with the same centralizer \(C\); by
\eqref{pi:image}, \(\cK_{\Phi,b}=\cK_{\Phi_0,b}\chi_y\). The twist \(\chi_y\)
is trivial on \(U(F)\), and the Fargues--Scholze parameters are compatible
with twists, so tensoring with \(\chi_y\) carries the part of
\(\Ind_{U(F)}^{G(F)}\psi_U\) annihilated by \(\mathfrak m_{\theta_{\Phi_0}}\)
onto the part annihilated by \(\mathfrak m_\theta\). Accordingly we put
\(p_\theta=p_{\theta_{\Phi_0}}\chi_y\), the socle \eqref{pi:seed} formed
for \(\theta\).

\begin{theorem}[Translation at a fixed central character]\label{pi:central-period-thm}\label{pi:central-period-result1}
\begin{enumerate}[(i)]
\item After fixing the character \(\omega\) of \(\Lambda\), the localization
\(\mathcal L^\omega\) to the orbit of \(\rho\) (defined in
\S\ref{pi:central-period-s1}) has fully faithful restriction to the basic
strata, with image the graded direct sums of the discrete series with
semisimple parameter \(\theta\). For a finite-dimensional representation
\(W\) of \(C\) put
\[
 F_W(X)=v^*\bigl(W\star\mathcal L^\omega v_!X\bigr)
\]
for \(X\) in this image. The \(F_W\) take finite sums of discrete series in
degree zero to finite sums of discrete series in degree zero, and they form a
unital tensor action of \({\rm Rep}(C)\), with
\(F_{W^\vee}\) adjoint to \(F_W\). A representation of central weight \(a\)
takes the discrete series on the basic form \(b\) to those on \(b-a\).
\item For the regular operation \(T_0=F_{k[\bar C]}\) on the quasi-split form
(applied to \(p_\theta\), once this is known to be a discrete series, it gives
the regular kernel \(\cK_{\Phi,1}\); see \S\ref{pi:central-period-s4}), on
the multiplicity vectors of discrete series,
\begin{equation}\label{pi:regular-restriction}
 [C_*:\bar C]\,{\rm res}\,T_0=T_*\,{\rm res} .
\end{equation}
\item For a discrete series \(X\) on a basic form and a finite-dimensional
representation \(W\) of \(C\), the spectral action of the absolute orbit
coefficient \(j_*W\), before fixing \(\omega\), is described by
\eqref{pi:central-period-2} after forgetting the module structure: it
differs from \(F_W(X)\) by exterior terms in negative degrees, and its
zeroth basic cohomology is exactly \(F_W(X)\).
\end{enumerate}
\end{theorem}

Part (ii) gives the comparison at the generic member used in
Theorem~\ref{pi:central-descent-result2}.

\subsubsection{The central fiber and its categories}\label{pi:central-period-s1}

Put \(R=k[\Lambda]\) and \(\mathscr X={\rm Par}_G\). Projecting to the dual
torus of \(A\) and evaluating at geometric Frobenius gives a map \(\mathscr
X\to{\rm Spec}\,R\). Write \(\omega\) for the value at \(\rho\), which is also the
value at \(\theta\), and put
\[
\mathscr X_\omega=\mathscr X\times^{\mathbf L}_{{\rm Spec}\,R}\{\omega\},
\qquad
U=\mathscr X\times_{{\rm Par}_{G_{\rm sc}}} BC_* .
\]
The group \(C_*\) is finite, since the Lie algebra of the dual group is the
direct sum of its derived and central parts; so \(U\) is open and affine over
\(\mathscr X\), by the computation of orbits in \S\ref{pi:one-leg-s3}.

After aligning the projections, the points of \(U\) differ from \(\rho\) by
cocycles with values in the center, and they have the same adjoint action; in
particular their stabilizer has Lie algebra \({\rm Lie}(Z)\). The framed locus
is smooth, with normal space \({\rm Lie}(Z)\) to the orbit: in the proof for a
finite centralizer the cohomology with coefficients in the derived part of the
adjoint representation vanishes, and the remaining summand is the diagram
representation on the center, with no invariant contribution from tame
additive inertia because of the twist by the inverse norm. The unramified
variations \(z^{\deg(-)}\), \(z\in Z^\circ\), give these normal directions:
\(Z^\circ\to\widehat A\) is an isogeny, by the rational pairing between invariant
cocharacters and invariant characters of the central torus, and \(\deg f=1\) for
geometric Frobenius. Equivalently, the orbit directions and these twists
already have the full dimension of the framed tangent space, which proves
smoothness without a lower bound for the dimension. Thus \(U\) is smooth over
\({\rm Spec}\,R\), and \(U_\omega\) is a disjoint union of smooth open orbits,
finitely many in each component of finite type, each affine on the framed
chart with linearly reductive stabilizer. In particular
\[
j^\omega:BC\longrightarrow\mathscr X_\omega
\]
is an affine open immersion. Only the orbit of \(\rho\) in \(U\) over \(\omega\)
has semisimple parameter \(\theta\): remove the real central direction fixed by
\(\omega\) and apply the uniqueness of bounded completions. The inclusion
\(j:BC\to\mathscr X\) of the orbit factors through \(j^\omega\).

Put \(A_\omega=\mathcal O_{\mathscr X}\otimes_R^{\mathbf L} k_\omega\), and
\[
\mathscr D^\omega={\rm Mod}_{A_\omega}(D({\rm Bun}_G)),\qquad
P^\omega=\mathcal L^\omega v_!,\qquad
\mathcal L^\omega \mathcal M=(j_*\mathcal O_{BC})\star_{A_\omega}\mathcal M,
\]
where \(v\) is the inclusion of the union of the basic strata, with arbitrary
sums over components understood, and the relative action is given by the
two-sided bar construction. The induced action of coefficients on
\(\mathscr D^\omega\) is that of the derived fiber, and \(\mathcal L^\omega\) is a
continuous idempotent localization, since the open immersion is affine; its
image carries the unital action of \({\rm QCoh}(BC)\). Write \({\rm For}\) for the
functor forgetting the \(A_\omega\)-module structure, and \(\mathcal L_U\) for
localization on \(U\), before fixing \(\omega\).

On a stratum \(c\), the algebra \(R\) acts through the central elements \(\Lambda\)
of \(G_c(F)\). On basic strata this follows from \cite[\S IX.6 and
IX.7.2]{iiaFS}, by central multiplication and local class field theory for the
split torus; on the other strata the computation of restrictions in
\S\ref{pi:one-leg-s3} gives the same formula, since every parabolic modulus
is trivial on the center of \(G\). Equality on irreducible representations
already determines the map to the Bernstein center, since the Bernstein
center is reduced (\S\ref{pi:discrete-globalization-s2}), and it identifies
the actions of \(R\) on the derived
category of the stratum as well. Indeed, compactly induced projectives present
this category by an ordinary linear category, with complexes of morphisms
between generators concentrated in degree zero; the endomorphisms of the
identity functor have no negative cohomology, by the Hochschild complex of
that category, and in degree zero they form the Bernstein center. So the
actions of a discrete algebra with these prescribed actions in degree zero
have unique coherences, as one also sees directly on the projectives.

These actions pass through the operations on strata. For an open substack and
its closed complement, the subcategory with supports is stable under the
actions of complexes of \(R\)-modules, since they act through shifts, cones and
colimits of the identity; the action on the quotient is the one read off by
restriction; and the adjoints are linear, first for perfect complexes of
\(R\)-modules, by duality. This gives linearity for \(k_\omega\), which is perfect,
and iterating gives the locally closed case. So, after passing to modules, we
have the same adjunctions, the same triangles for open and closed substacks,
and conservative colimit-preserving forgetful functors commuting with these
operations. The stratum becomes the \emph{derived category of smooth
representations with central character \(\omega\) on \(\Lambda\)},
\[
D^\omega(G_c(F)).
\]
Indeed, before specialization the morphisms between compactly induced
projectives form free \(R\)-modules, since \(\Lambda\) translates the double
cosets freely (use the valuations of rational characters of \(G\)); their
specializations are the morphism spaces, in degree zero, between compact
inductions with central character \(\omega\), by exact averaging over compact
subgroups, and they generate, by the same averaging. This proves the claim,
including the convention for derived morphisms.

The following identity is used for the units. If the invariant functions act
on \({\rm For}(\mathcal M)\) through \(\theta\) in the homotopy category, then
\begin{equation}\label{pi:central-period-1}
{\rm For}(\mathcal L^\omega \mathcal M)
\simeq \mathcal L_U\,{\rm For}(\mathcal M).
\end{equation}
Indeed, \(\mathcal L_U\) acts on specialized objects by its base change. Each
other orbit in \(U_\omega\) has a separating invariant function, which after
forgetting must also act by its value at \(\theta\); hence these summands vanish.
One can first apply the idempotent of the component of \(\theta\), so that only
finitely many orbits are involved. This proves \eqref{pi:central-period-1} for the
unit, and also with additional representations restricted from \(\widehat G\).

\subsubsection{Relative and absolute coefficients}\label{pi:central-period-s2}

For an object \(\mathcal M\) of \(\mathscr D^\omega\) and a finite-dimensional
representation \(W\) of \(C\), put \(E_W=(j_*W)\star_{A_\omega}\mathcal M\). After
forgetting the module structure, the natural map
\[
(j_*W)\star{\rm For}(\mathcal M)\longrightarrow {\rm For}(E_W)
\]
is the augmentation in degree zero of
\begin{equation}\label{pi:central-period-2}
\bigoplus_{a\ge0}{\rm For}(E_W)
\otimes\bigwedge^a k^{\operatorname{rk}\Lambda}[a].
\end{equation}
To see this, choose generators of \(\Lambda\). First localize on \(U\) and keep the
summand of \(\rho\) on its fiber over \(\omega\); this suffices on both sides, by the
projection formula and the separation of the other orbits by invariant
functions. For \(W=k\) one may then use \(A_\omega|_U\) in place of its summand at
\(\rho\). Its action on the underlying object before fixing \(\omega\) is the
Koszul complex of \(k_\omega\) over \(R\), acting through the character already
imposed on the right. After forgetting the structure on the left, this is the
tensor product with \(k_\omega\otimes_R^{\mathbf L} k_\omega\), with zero Koszul
differential, and the map is multiplication. This computation takes place in
the underlying category, without any splitting of bimodules.

For \(W\) restricted from a representation of \(\widehat G\), tensor this
computation with the corresponding vector bundle. For a direct summand, lift
the defining equivariant projector, from the closed orbit in the relevant
framed component of \(U\), to a regular equivariant matrix there; this is
possible by affineness and exact invariants, though the lift need not be
idempotent. It acts on the Koszul computation by the same map on each exterior
summand, by linearity over the invariant functions, with the given restriction
on the chosen orbit; two lifts differ by a matrix vanishing there, which acts by
zero on the relative coefficient and on these summands. Taking images proves
\eqref{pi:central-period-2}, since every finite-dimensional \(W\) is a summand of the
restriction of a representation of \(\widehat G\). This proves (iii) of
Theorem~\ref{pi:central-period-thm}, once (i) is known.

\subsubsection{Full faithfulness and \texorpdfstring{\(\operatorname{Ext}\)}{Ext} groups with fixed central character}\label{pi:central-period-s3}

Let \(\mathscr T\) be the image of \(\mathcal L^\omega\). Then \(v^*\) is fully
faithful on \(\mathscr T\). For the separation needed on the nonbasic strata,
take the normalized \(\sharp\)- and \(!\)-extensions of each irreducible
representation with central character \(\omega\); forgetting gives their usual
extensions. If the invariant functions do not act through \(\theta\), both
localizations vanish. Otherwise use \eqref{pi:central-period-1}: in the proof of
Theorem~\ref{pi:one-leg-result1}, the operator \eqref{pi:one-leg-3} vanishes on one
of the two extensions, with the same choice for a given semisimple parameter
of the Levi subgroup; and after \(\mathcal L_U\) the matrix is an isomorphism
between the two extremal lines at every point of \(U\), since both the
representation and the operator factor through the adjoint dual group. So the
localization of that extension vanishes. This proof also works for real
twists and keeps all central directions.

For an object of \(\mathscr T\), on each nonbasic restriction use the
acyclization argument of the proof of Proposition~\ref{pi:one-leg-ff}. In a
Bernstein block with algebra \(A_0\), the quotient algebra with central character
\(\omega\) is \(A_0\otimes_R k_\omega\), still finite over the image of the
Bernstein center; freeness of the action of \(\Lambda\) on double cosets gives
the usual quotient on projective generators. After forgetting, the cohomology
is supported at finitely many points of the Bernstein center with the required
values of the invariant functions. Separation and the adjunctions for strata
then show that the localized \(!\)-extension of this restriction vanishes.
Exhaust each component by bounded open substacks and take sums over the
components. Thus \(P^\omega v^*\to1\) is an isomorphism on \(\mathscr T\).

By \eqref{pi:central-period-2} for the unit, every underlying object of \(\mathscr T\)
is a retract of the result of acting by the absolute orbit coefficient
\(j_*\mathcal O_{BC}\) on the underlying object. By Theorem~\ref{pi:one-leg-result2}, its basic cohomology is
locally of finite length, with only discrete series with semisimple parameter
\(\theta\) as constituents. We make the \(\operatorname{Ext}\) groups and
compactness explicit on a basic group \(G_b(F)\). Choose a valuation map
\(a:G_b(F)\to\mathbb Z^s\) through rational characters, \(s=\operatorname{rk}\Lambda\),
injective with image of full rank on \(\Lambda\). Then
\(G_b(F)'=a^{-1}(a(\Lambda))=\Lambda\times G_b(F)^1\), with \(G_b(F)^1=\ker a\), is
a normal subgroup of finite index. For smooth representations \(X\) and \(Y\) of
finite length with the same central character on \(\Lambda\),
\begin{equation}\label{pi:central-period-3}
{\rm Ext}_{G_b(F)}^j(X,Y)=
\bigoplus_{a'=0}^s {\rm Ext}_{G_b(F),\omega}^{j-a'}(X,Y)
\otimes\bigwedge^{a'}{\rm Hom}(\Lambda,k),
\end{equation}
where \({\rm Ext}_{G_b(F),\omega}\) is computed in the category with central character
\(\omega\) on \(\Lambda\). Indeed, restrict to \(G_b(F)'\), use the Koszul resolution of
the character on the first factor and projective resolutions on the second,
and take invariants under the finite quotient. Conjugation acts trivially on the
lattice and on the resolution of the character, and the inner action of
\(G_b(F)'\) on \(\operatorname{Ext}\) between the restricted modules is trivial, as
needed for these invariants; averaging gives the same restriction formula for
\(\operatorname{Ext}\) with fixed central character. For compactness: restriction to
\(G_b(F)'\) preserves compact objects, since the index is finite; a representation
\(X\) of finite length is compact in the usual category; taking derived
coinvariants for \(\omega\) of its restriction preserves compactness, since the
right adjoint preserves colimits; and the result on \(G_b(F)^1\) contains the
original restriction as a summand, by the same Koszul computation. Inducing back
and averaging over the finite index proves compactness in the category with
fixed central character as well.

For two irreducible discrete series, remove the common real central twist.
The unramified tangent space has dimension \(s\), and a discrete support on the
whole group has no nontrivial Weyl stabilizer, so \cite[Theorem 3 and
\S7]{piOS1} gives the Poincaré polynomial \(\delta_{X,Y}(1+t)^s\) for the
\(\operatorname{Ext}\) groups. By \eqref{pi:central-period-3}, the Poincaré polynomial
with fixed central character is \(\delta_{X,Y}\). Hence the basic restrictions
split as graded direct sums of irreducible discrete series in the categories
with fixed central character, also for unbounded complexes, by the argument
with the spectral sequence in \S\ref{pi:one-leg-s7}. The image of the restriction
consists of such sums on a subset of the discrete series; a discrete series \(X\)
lies in this subset if and only if \(P^\omega X\ne0\), and then the unit \(X\to
v^*P^\omega X\) is invertible.

\subsubsection{A comparison on basic forms using only representations of the dual group}\label{pi:central-period-s4}

Let \(f:G'\to G\) be a homomorphism inducing an isomorphism of adjoint groups.
Take the open set \(U\) above on both sides, for the \emph{same} parameter of the
common simply connected cover. For a finite-dimensional representation \(V\) of
\(\widehat{G'}\), homogeneous for the center, with input basic class \(b\) and
output \(c\), put \(V_G=V\circ\widehat f\), and write \({\rm res}_b\), \({\rm res}_c\)
for restriction along the two induced maps of basic groups. For \(Q\) on the
component \(fb\) with the given projected semisimple parameter,
\begin{equation}\label{pi:central-period-4}
H^i v_c^* \mathcal L_{U_{G'}} T_V v_{b!}{\rm res}_b Q
\simeq {\rm res}_c H^i v_{fc}^* \mathcal L_{U_G} T_{V_G} v_{fb,!}Q .
\end{equation}
The isomorphism is compatible with the units of the two objects before
localization. Arbitrary forms may be taken as base points.

First omit both localizations. Base change the Hecke correspondence of \(G\) along
\({\rm Bun}_{G'}\to{\rm Bun}_G\) on the \emph{output}, and map the Hecke
correspondence of \(G'\) into the result. In a trivialization of the output on the
disc this is the map of affine Grassmannians, which pushes the Satake sheaf of
\(V\) to the Satake sheaf of \(V_G\); this is the statement on Grassmannians in the
proof of \cite[Theorem IX.6.1, pp.~330--331, and VI.11.1]{iiaFS}, before the
further direct image to \(G\). Either end can be trivialized for this statement:
inverting the transition interchanges the two descriptions, with the dual
convention on both sides. On each component the identification of adjoint groups
preserves the differences of Schubert positions and the root subgroups, and the
Satake statement uses the pushforward on the bound, also for a central isogeny
that is not étale. By the projection formula the input is pulled back along the
map of bundles at the other end. This gives
\[
T_V f_{\rm Bun}^* \ \simeq\ f_{\rm Bun}^* T_{V_G}
\]
on the geometric leg. The preimage of the basic open substack is basic, by the
identification of Newton points through the adjoint groups, and among the
possible input components of the pullback only \(b\) contributes at \(c\), by the
rule for central weights (\S\ref{pi:stable-action-s1}); this selection is made on
the whole transform.

We specify the compatibility with morphisms that is needed. The map of bounded
affine Grassmannians and the projection formula work over one moving divisor,
so the comparison intertwines its Weil action, by the description with one
divisor (\S\ref{pi:one-leg-s5}). It is natural for the maps of geometric Satake on
the chosen geometric fiber, and monoidal for composition there: use the same
base change of the output on a chain of modifications, starting from its last
modification; the projection formula at each step gives the successive
comparison, and pushing along composition gives the single comparison for the
convolution Satake sheaf, by functoriality of compact pushforward and the
compatibility of Satake with tensor products \cite[VI.11.1]{iiaFS}. So on a tensor
word one can act on one factor by an element of the Weil group, with identity
transformations on all other functors; one can insert or contract pairs; and one
can apply any geometric intertwiner to the whole word. For representations that
are not invariant under the diagram, sum over a finite diagram group first and
then project to the given component on the fiber. No basic condition may be
imposed on the intermediate modifications in this argument.

This suffices for every equivariant polynomial map in finitely many values of
the projected parameter. Indeed, functions on the coordinate group are matrix
coefficients and their products, duals included, and in a finite-dimensional
stable space of such coefficients an equivariant polynomial is a sum of such
tensor words with equivariant ends, by exact invariants. The description of
framed components in \S\ref{pi:one-leg-s2} gives a presentation by finitely
many values on a framed component. We work on the projected component of the
closed diagonal, with the
idempotent of invariant functions equal to one on the inputs, and lift maps there
by exact invariants. All representations used only to present the projected
localization have central weight zero for both groups.

Finally, take an equivariant map \(v_0\) whose nonvanishing locus is the whole
open projected orbit on that component, as in \S\ref{pi:discrete-detection-s2},
and the algebra \(\mathcal B\) of \(l(v_0)=1\); this time we use the open set itself,
not only its intersection with one fiber. On either side, after pullback, the
algebra \(\mathcal O_{U}\) of the localization, pushed to the ambient stack, is the
split equalizer of
\[
\mathcal B\rightrightarrows
\mathcal B\otimes\mathcal B
\]
given by insertion of units. Indeed, the affine bundle over the open set has an
equivariant section, by averaging over the finite projected stabilizer; if
\(\epsilon\) is the corresponding retraction and \(\iota\) the inclusion, applying
\(1\otimes\epsilon\) to the difference gives \(1-\iota\epsilon\), up to sign. The
algebras are flat over the ambient stack, so this identity persists after any
additive functor, in particular on cohomology after acting on our object. Both
terms of the pair of maps are filtered colimits of free modules with polynomial
transition maps. Apply the comparison to these representations tensored with
\(V\), commute cohomology and restriction with these colimits, and take the
equalizer; the map to it from the unlocalized object is compared through the
inclusion in degree zero. This proves \eqref{pi:central-period-4}, with no need for
compatible retractions on the two sides. The same proof gives exterior
products, since for products the open sets, the units of the pushforwards and
the finite Hecke correspondences are exterior products.

A useful instance is the graph \(G\to G\times S\) of a homomorphism
\(\alpha:G\to S\) to a torus. The dual map is
\((g,s)\mapsto g\,\widehat\alpha(s)\), with
\(\widehat\alpha(\widehat S)\subset Z(\widehat G)\), so the pullback of an
irreducible \(V\) with central character \(\zeta_V\) is
\(V\boxtimes(\zeta_V\circ\widehat\alpha)\). On the torus the projected open
set is the whole stack, and the Hecke operator of the character
\(\zeta_V\circ\widehat\alpha\) of \(\widehat S\) translates the basic
component by minus its weight and keeps the smooth character in degree zero,
since there is a single modification of the torus bundle in that position.
Applying \eqref{pi:central-period-4} to \(X\boxtimes\chi\), for a smooth
character \(\chi\) of \(S(F)\), therefore compares the input twisted by
\(\chi\circ\alpha_b\) with the output twisted by \(\chi\circ\alpha_c\),
compatibly with the units and in every degree; here \(\alpha_b\) and
\(\alpha_c\) are the maps induced by \(\alpha\) on the basic forms.

We now prove the assertion on the regular kernel in
Theorem~\ref{pi:central-period-thm}(ii). Suppose that the generic member
\(p_{\theta_{\Phi_0}}\) is a discrete series with semisimple parameter
\(\theta_{\Phi_0}\), as it is once Theorem~\ref{pi:bounded-translation} is
proved for \(\Phi_0\); then \(p_\theta\) is a discrete series with semisimple
parameter \(\theta\). For \(\Phi_0\) the assertion
is the definition \eqref{pi:bounded}, with \(R_1=k[\bar C]\), together with
the comparison of \(L\) and \(\mathcal L^\omega\) in
\S\ref{pi:monodromy-open-s2} (Steps~7 and~8). For the twist, take
\(\alpha:G\to G_{\rm ab}=G/G_{\rm der}\) and \(\chi\) with
\(\chi\circ\alpha=\chi_y\). Write
\(k[\bar C]=\bigoplus_\lambda\lambda^\vee\boxtimes\lambda\), and realize each
\(\lambda^\vee\) as the image of a \(C\)-equivariant projector \(e\) on a
representation \(V\) of \(\widehat G_{\rm ad}\supset\bar C\); for such \(V\)
the torus component is unchanged. Multiplication by the central cocycle
attached to \(\chi\) preserves \(U\), which is the same for \(\Phi\) and
\(\Phi_0\), and carries the orbit of the \(\ell\)-adic parameter of \(\Phi_0\)
equivariantly onto the orbit of \(\rho\), with the same stabilizer \(C\). These
orbits are closed in \(U\), since they are open and closed in their fibers over
\({\rm Spec}\,R\). By exact invariants \(e\) extends to an equivariant matrix
\(E\) on the affine framed component around the orbit of \(\rho\), and the
transport of \(E\) by the twist extends \(e\) around the other orbit. Pulled
back to \(l(v_0)=1\), the matrix \(E\) lies in a finite stage of the colimit
\(\mathcal B\), by finite dimensionality and exact invariants, so
multiplication by it on \(\mathcal B\otimes V\) is given on the stages by
equivariant polynomial maps in finitely many values of the parameter, and it
preserves the equalizer. Under the dual of the graph map each value of the
parameter of \(G\) is the corresponding value for \(G\times G_{\rm ab}\)
multiplied by the central image of the torus value, and on the smooth
character \(\chi\) the torus values act by the scalars given by the
correspondence for tori; the projected variables in \(v_0\) are unchanged. So
the comparison on tensor words intertwines \(E\) with its transport. By
\eqref{pi:central-period-1} and the argument of
\S\ref{pi:central-period-s2}, the action of such a matrix depends only on its
restriction to the orbit, which is \(e\) in both cases. Taking images and
tensoring with the multiplicity spaces \(\lambda\) gives
\[
 T_0\bigl(p_{\theta_{\Phi_0}}\chi_y\bigr)\simeq
 T_{0,\Phi_0}\bigl(p_{\theta_{\Phi_0}}\bigr)\chi_y
 =\cK_{\Phi_0,1}\chi_y=\cK_{\Phi,1}
\]
as representations of \(G(F)\times C\), where \(T_{0,\Phi_0}\) is the regular
operation for \(\Phi_0\).

\subsubsection{Detection and degree zero in one comparison}\label{pi:central-period-s5}

The simply connected cover of a basic inner form need not be a basic inner form
of the quasi-split simply connected cover. To treat all basic forms and all
weights at once, we use a repetition. Take an irreducible discrete series \(X\)
at \(b\). By the comparison for graphs we can arrange that the character of \(X\)
on the maximal central torus \(T\) has finite order, after first removing the real
twist, which makes \(X\) unitary: \(T(F)/\Lambda\) is compact, and the valuations
from \(G_{\rm ab}=G/G_{\rm der}\) have full rank on \(\Lambda\). Let \(m\) be a
positive multiple of the order of the resulting character, and put
\[
G^\#=G\times_{G_{\rm ab}}\cdots\times_{G_{\rm ab}}G,\qquad
\bar G=G^\#/{\rm diag}(T),
\]
with \(m\) factors. The group \(G^\#\) is an extension of \(G_{\rm ab}\) by \(G_{\rm
der}^m\), connected and reductive, and \(\bar G\) is semisimple, since \(T\to
G_{\rm ab}\) is an isogeny; both are quasi-split, with the product Borel
subgroup. The maps \(G^m\leftarrow G^\#\to\bar G\) induce isomorphisms of adjoint
groups. Every input and output class has a diagonal repetition in \(G^\#\), by the
diagonal homomorphism, and then a class in \(\bar G\); the corresponding diagrams
of the inner forms follow by twisting by the same representatives. For an
irreducible \(V\) from \(b\) to \(c\), the repeated highest cocharacter lies in the
cocharacter lattice of \(G^\#\), since its projections to \(G_{\rm ab}\) are
equal; its representation maps to \(V^{\boxtimes m}\) on \(G^m\) and to a
representation \(\bar V\) of \(\bar G\), with the required basic classes, by the rule
for central weights.

Restrict \(X^{\boxtimes m}\) to the corresponding basic group of \(G^\#\). The
restriction has finite length, as one sees by restricting further to the simply
connected cover of the derived group, and it is semisimple, since the subgroup
is normal in the product and the sum of the translates of any irreducible
submodule is the whole representation. The diagonal \(T(F)\) acts trivially. On
passing to the quotient, the image in the basic group of \(\bar G\) is open, by
smoothness of the quotient by the torus, normal, by the central connecting
homomorphism, and of finite index, by finiteness of \(H^1(F,T)\). Induce from
this image, obtaining \(\bar X\). Its restriction contains the original module as a
summand and is a sum of conjugates, and averaging over the finite index gives
semisimplicity. It is unitary and square integrable: on the simply connected
cover all its constituents are discrete series, conjugates included; integrate
first over the image of that cover, with Haar measure normalized through the
finite kernel of the covering map, and then over the compact quotient by that
image, where a compact open subgroup fixing the relevant vector leaves only
finitely many representatives. Cocompactness follows from the Cartan
decomposition, or from the compact quotient argument of
\S\ref{pi:central-descent-s1}. This proves square integrability without
surjectivity on points.

For each constituent \(\bar X_i\) of \(\bar X\) let \(\bar\theta_i\) be its
semisimple parameter. The common subquotient on the simply connected cover,
Frobenius reciprocity and the compatibility with maps inducing isomorphisms
of adjoint groups show that \(\bar\theta_i\) projects to
\(\theta_*^{\times m}\). By Proposition~\ref{pi:discrete-globalization-result2}(iii)
and Lemma~\ref{pi:unique-open}, the bounded completion of \(\bar\theta_i\)
projects to \(\Phi_*^{\times m}\). Its centralizer is finite, since the
projection of dual groups here has finite central kernel. On the common
projected open set \(U_{\bar G}\) each orbit is open and smooth, and any
orbit there differs from the given lift by a central cocycle, after the
projections are aligned; this cocycle has finite image in the finite
center. So all these lifts are bounded and Frobenius-semisimple, and among
them only the bounded completion of \(\bar\theta_i\) has semisimple parameter
\(\bar\theta_i\), by uniqueness. On \(\bar X_i\) and its Hecke transforms the
summands of the other orbits vanish, because a separating invariant
function acts by zero on the input and invertibly on the other orbit. Hence
Theorem~\ref{pi:discrete-detection-result1} applies separately to every
constituent, with the \emph{same} projected open set throughout.

Put \(Y_V=v_c^* \mathcal L_U T_V v_{b!}X\). Apply \eqref{pi:central-period-4} twice,
through the intermediate group \(G^\#\). After restriction to the output basic
group of \(G^\#\), \(H^i(Y_V^{\boxtimes m})\) is a direct summand of the restriction of
\[
H^i v_{\bar c}^* \mathcal L_{U_{\bar G}}
T_{\bar V} v_{\bar b,!}\bar X ,
\]
by naturality and the splitting of the input. The latter vanishes for \(i\ne0\).
Restriction is conservative, and a nonzero \(H^j Y_V\) would give a nonzero
\(H^{mj}\), by the Künneth formula for vector spaces. This proves concentration in
degree zero, also before the initial twist. By \eqref{pi:central-period-1}, these
objects are exactly the underlying objects of the localization with fixed
central character.

For \(W=k\), the unit of the whole comparison object on \(\bar G\) is an isomorphism
after basic restriction, and by naturality it is an isomorphism on the chosen
intermediate summand as well. So the repeated input has nonzero image under
the localization, which proves \(P^\omega X\ne0\). Since this holds for every \(X\),
full faithfulness shows that the unit is an isomorphism, and taking summands
gives the result for every finite-dimensional representation of \(C\). A
finite-dimensional representation has a continuous adjoint, given by its dual,
so it preserves compact objects, which here are finite sums of shifted
irreducible representations; and a nonzero representation cannot kill an
irreducible object, since its tensor product with its dual contains the unit.
This proves (i) of Theorem~\ref{pi:central-period-thm}.

\subsubsection{One polynomial in one faithful representation}\label{pi:central-period-s6}

For semisimple \(G\), \eqref{pi:regular-restriction} is
\eqref{pi:stable-action-2}, since the central lattice is trivial and the two
localizations agree. For general \(G\) we argue as follows. Let \(M\) be the adjoint representation of \(\widehat G_{\rm ad}\), which is faithful
if the derived group is nontrivial. On the finite group \(C_*\) its trace equals
\(\dim M\) only at the identity. Interpolate a polynomial \(\phi\) over \(k\) with value
\(|C_*|\) at \(\dim M\) and zero at all other values of the trace. Then \(\phi(M)\), in
the representation ring with extended scalars, restricts to the regular
representation of \(C_*\), and on \(\bar C\) to \([C_*:\bar C]\) times its regular
representation. (For the trivial cover use the constant polynomial one.) Apply
\eqref{pi:central-period-4} on the quasi-split form to each tensor power of \(M\),
and take the linear combination. The tensor products used for the
multiplication are those of the localized categories, where the powers of \(M\)
act as genuine tensor powers. By concentration in degree zero this proves
\eqref{pi:regular-restriction} on the discrete series, which is (ii) of
Theorem~\ref{pi:central-period-thm}. The same observation gives the version of the regular comparison for
products and restrictions of scalars. For the latter, present the bundles by
those over the field of the factor, and on a geometric leg take a representation
on one chosen factor with units on the other lifts; this is the correspondence
for the field of the factor, by the diagram of \cite[Proposition IX.6.3]{iiaFS}.
The open orbit is identified by the same evaluation on parameters: induction of
sections and the choice of transporters between the factors give mutually
inverse quotient groupoids, also in families. On a fixed bound for inertia the
formulas use finitely many transporters and regular operations on the
parameters, and they identify the localization by the same free presentation
and comparison on words as in \eqref{pi:central-period-4}. The centralizer is
identified by evaluation. So the regular polynomial gives the required action
of products on the cover through the factors.
\space

\section{A spherical multiplicity bound}\label{pi:spherical-bound}

Section~\ref{pi:weil} constructs generic discrete series by descent
through a tower of global function fields. At the top of the tower one
needs an upper bound, at hyperspecial level everywhere, for the cusp forms
of a split simply connected absolutely simple group attached to one
everywhere unramified Langlands parameter with Zariski dense image in the
adjoint dual group. This section proves the bound in every residue
characteristic. It works on the component of the geometric restriction of
the parameter in the stack of restricted local systems, and uses the
restricted geometric Langlands equivalence over a lift to characteristic
zero. Section~\ref{pi:diagonal-specialization} compares the diagonal of
$\operatorname{Bun}_G$ and the Hecke operators under specialization from
characteristic zero, and Section~\ref{pi:spherical-line} proves the bound.
Occurrence at the top of the tower is obtained in
\S\ref{pi:split-descent-s2} from the two congruences of
\S\ref{pi:marked-tower-s3}.

\subsection{Nearby cycles of the diagonal of \(\operatorname{Bun}_G\)}\label{pi:diagonal-specialization}

\begin{theorem}\label{pi:diagonal-specialization-result1}
Let \(R=W(\kappa)\) for an algebraic closure \(\kappa\) of a finite field,
\(K=\overline{\operatorname{Frac}R}\), \(X/R\) a smooth projective curve with
geometrically connected fibers, and \(G/R\) a split simply connected semisimple
group. Write \(\mathcal B=\operatorname{Bun}_G(X/R)\), \(\Delta:\mathcal
B\to\mathcal B^2\) for the relative diagonal and \(\Psi\) for geometric nearby
cycles. For characteristic-zero \(\ell\)-adic coefficients, \(\ell\) invertible
in \(R\), the canonical map
\[
\Delta_{\kappa,!}1\ \longrightarrow\ \Psi(\Delta_{K,!}1)
\]
is an isomorphism. The specialization map on the constant sheaf on \(\mathcal
B\) is understood via smoothness.
\end{theorem}

This proves the comparison of \cite[Corollary 5.1.5]{piGR} for the groups above
in every residue characteristic. As in \cite{piGR}, the
diagonal is degenerated through maps of the curve to a quotient of a version
of the Vinberg monoid, the affine closure \(\mathcal V\) of
\S\ref{pi:diagonal-specialization-s1}, over the affine space of its scaling
coordinates \(z\). In place of the comparison of defect strata in \cite[Lemma
6.5.6]{piGR}, we compare two deformation problems with the same data on discs
(Lemma~\ref{pi:disc-lemma}), which reduces an arbitrary boundary point to a
split one (\S\ref{pi:diagonal-specialization-s4}); at a split point a
contracting \(\mathbb G_m\)-action on a smooth chart and hyperbolic localization
give the vanishing of the nearby cycles
(\S\ref{pi:diagonal-specialization-s5}). Only a neighborhood in the second
problem has to be contracted; in particular no smoothness is assumed for the
map forgetting two parabolic reductions at a split bundle.

\subsubsection{Matrices with a common scaling torus}\label{pi:diagonal-specialization-s1}

Write \(T,B,U^\pm\) for the split torus, positive Borel and opposite radicals,
\(\omega_i,\alpha_i\) for the fundamental weights and simple roots. We use both
the integral Weyl module of weight \(\omega_i\) and the dual of the Weyl module
of weight \(-w_0\omega_i\). Call them \(V_i^+,V_i^-\). Use one \emph{pair} of
matrices \(A_i\in\operatorname{End}V_i^+\oplus\operatorname{End}V_i^-\) per
index. The two entries have the same scalar. Consider the affine schematic
closure \(\mathcal V\) over \(R\) of the image over \(\operatorname{Frac}R\)
\[
(g,t)\longmapsto
\big((\omega_i(t)\rho_i^\pm(g))_{i,\pm},\ (z_j=\alpha_j(t))_j\big),
\qquad g\in G,\quad t\in T.
\]
Write \(\mathcal V_m\) for the analogous closure with just the matrices. The
group \(G_2\times G_1\) acts by left and inverse right multiplication, fixing
\(z\). The extra \(T\) acts by the displayed weights. Equations verified on the
defining dense locus extend, as do the actions by flatness. We need independent
fundamental scalings and a model retaining the central cover.

For \(y\in\mathbb A^r\) let \(D_i(y)\) act by \(y^{\omega_i-\gamma}\) on weight
\(\gamma\), using simple-root coordinates. In the matrix chart where all
highest-to-highest entries are units we have
\begin{equation}\label{pi:diagonal-specialization-1}
A_i=l\,a_i D_i(y)\,u,\qquad
l\in U^-,\quad u\in U^+,\quad \omega_i(d)=a_i\in\mathbb G_m,\qquad
z_j=\alpha_j(d)y_j.
\end{equation}
Here and below the two matrices use the appropriate actions. The chart of
\(\mathcal V_m\) has independent coordinates \(l,u,d,y\). For \(\mathcal V\)
one may equivalently use \(l,u,d,z\).

The two highest coefficients agree by the dense big cell. We explain how to
recover \(l\) and \(u\) by closed embeddings on affine charts without any
assertion about integral root strings after reduction.

\emph{Extra coordinates used throughout.} For every nonempty subset \(C\) of
the fundamental weights include one additional pair of modules of highest
weight \(\lambda_C=N_C\sum_{i\in C}\omega_i\) and its dual convention as above,
with \(N_C\) sufficiently large that the corresponding line bundle on the
partial flag is relatively very ample and formation of its complete sections
commutes with base change. Here one uses the ample cone of the split partial
flag and relative Serre vanishing. The Weyl convention realizes the flag by a
line in the dual of those sections, with contragredient indexing. Use the same
choice for the dual flag. Give these matrices the scalar \(\lambda_C(t)\).
Include them from the start in both affine closures. Their highest coefficients
are the corresponding monomials in \(a_i\). Use the very ample pair for all
indices together to recover the two full flags in
\eqref{pi:diagonal-specialization-1}, and the pair for the complementary
indices to recover partial flags below. No embedding property of the separate
fundamental representations is needed. The highest chart on a full flag is the
open opposite big cell by Bruhat decomposition. Its image is closed in the
affine chart of lines by properness of the flag. This proves the required
closedness of the columns and rows using the extra coordinates alone.

After removing the two unipotents and the scalars the diagonal coordinates give
a closed copy of \(\mathbb A^r_y\), since the weights \(\omega_i-\alpha_i\)
occur, with free nonzero weight spaces by the split weight decomposition in the
integral modules. This proves closedness of the parametrization in the pivot
chart. Its source is flat with dense generic torus part, precisely the original
generic big cell there. This proves \eqref{pi:diagonal-specialization-1}.

Translates of these charts cover the locus where each fundamental matrix pair
is nonzero. This also holds for the matrix-only closure. Indeed one can
specialize from a generic group point along a discrete valuation ring, allowing
a field extension. For closed points over the special field this follows by
cutting down the integral closure-of-image scheme to a trait meeting the dense
open, and normalizing the resulting curve over the trait. More explicitly, in
its local domain take a nonzero nonunit \(f\) cutting out the complement of a
dense principal open inside the generic big cell, with the uniformizer a
factor. Complete \(f\) to a system of parameters. A minimal prime of the ideal
of the remaining parameters avoids \(f\) by the height bound and has
one-dimensional quotient. Normalize there and localize, using excellence. Over
a characteristic-zero field the same argument works on that fiber. One may
extend the discrete valuation to obtain a rational preimage on the generic
torus part. By split Cartan decomposition write the group element up to
integral factors as \(d_1\) with \(\alpha_j(d_1)^{-1}\) integral. In each
module the matrix becomes its highest scalar times
\(D_i((\alpha_j(d_1)^{-1})_j)\). Each fundamental scalar is a unit by
integrality and nonvanishing of that pair on reduction. All extra highest
scalars are therefore units too. This proves the claim, since the saturation of
the chart is open. In particular on this locus \(z\) is recovered regularly and
uniquely from the matrices.

For a fixed \(z\) the pivot chart is in the orbit of the tuple \(D(z)\),
already under \(P^-\times P\) for \emph{any} standard \(P\), by the section
\((l d,u^{-1})\) in \eqref{pi:diagonal-specialization-1}. For either
\(H=G\times G\) or \(P^-\times P\) let \(\mathcal V_H^\circ\) be the
\(H\)-saturation. Over the \(z\)-base,
\[
[\mathcal V_H^\circ/H]\simeq B\mathcal H
\]
for a smooth affine stabilizer \(\mathcal H\). In fact the orbit map from \(H\)
times the base has a section on the chart and its translates, and the chart is
smooth over the base. The preimage of the chart is its product with the
stabilizer. This proves smoothness of the latter by the section coordinates (or
flat descent and geometric smoothness of the factors). The torus coordinates
here are the fundamental scalars, without passage through a possibly
inseparable central quotient.

\subsubsection{Properness and the central sheaf}\label{pi:diagonal-specialization-s2}

One more consequence of the valuation argument is useful. On the matrix-only
closure \emph{all} extra matrices vanish at a point where all fundamental pairs
vanish. In the Cartan calculation each fundamental highest scalar then has
strictly positive valuation and so does every extra scalar. It follows that for
a tuple over a discretely valued field in this closure, integrality of all
fundamental entries implies integrality of all extra entries. Otherwise scale
by the cocharacter whose fundamental coordinates are all the same uniformizer
power, with rational exponent chosen minimally so all entries are integral.
Take a ramified extension to allow this. At least one extra entry would reduce
to a unit while all fundamental pairs reduced to zero, impossible. The argument
works in either characteristic and over arbitrary such residue extensions since
the asserted vanishing is set-theoretic on the two fibers.

Let \(\mathcal Q\) over \(\mathcal B^2\) parametrize sections of the associated
\(\mathcal V\)-bundle for the two bundles, with all fundamental pairs
generically nonzero on each geometric curve. Thus \(z\) is constant along the
curve by the universal direct image of the structure sheaf. Let \(\mathcal
I=[\mathcal Q/T]\) for the extra scaling. The map
\[
d:\mathcal I\longrightarrow\mathcal B^2
\]
is representable and proper. Here are details.

\begin{itemize}
\item Work
over affine finite-type charts of the bundle pair. The section conditions are
polynomial equations in finite-dimensional relative spaces of sections. One can
embed each vector bundle into a sufficiently positive twist along an effective
relative divisor to represent its sections by the kernel of a map of vector
bundles on the base, compatibly with arbitrary base change. To impose the
closed equations use a finite submodule of equations in bounded polynomial
degree, stable under the two groups and the scaling, and impose vanishing of
the resulting vector-bundle section in the same manner. Over the trait the
degree-bounded equation submodule is finite free and stable by the linear
action. The smooth curve is projective, so these assertions use only relative
Serre vanishing and the exact restriction sequences of the twists.
\item The
base of nonzero fundamental pairs modulo scaling is a closed subspace of a
product of projective bundles of the twisted sections. The data of the other
matrices and \(z\) are affine section coordinates with the specified scaling
characters, over this product with its tautological lines. This gives
representability, separatedness and finite type.
\item For
existence in the valuative criterion, over a discrete valuation ring normalize
each fundamental pair to extend primitively, possible independently since the
\(\omega_i\) form a basis. The extended equations defining the space of
sections are closed. At the generic point of the special curve all these pairs
are nonzero. The local ring there is a discrete valuation ring. We can
trivialize the two bundles after passing to its strict henselization: the
torsors are smooth, they have points over the separably closed residue
field, and these points lift. Primitivity is preserved, and integrality of
each matrix in its original lattice descends by faithful flatness; the same
applies to the valuation of the scalars \(z_j\). The preceding integrality
observation gives
extension of every extra matrix at this point, hence on the entire curve by
normality and the original extension on the generic fiber. The matrix-only
equations persist. By \eqref{pi:diagonal-specialization-1} every \(z_j\) is
integral at the same generic point, so is integral on the base, as it comes
from the fraction field of the base. This gives the required extension with the
full equations. The discrete valuation criterion suffices on the Noetherian
charts.
\end{itemize}

Let \(T_{\rm ad}\subset\mathbb A^r_z\) be the torus of nonzero simple
coordinates. Over it the open in \(\mathcal I\) is
\[
j:\mathcal B\times BZ(G)\hookrightarrow\mathcal I .
\]
Indeed trivialize \(z\) by a lift along the finite faithfully flat \(T\to
T_{\rm ad}\). At \(z=1\) the matrix space is \(G\). To check there are no other
points in this fiber, the determinant of each matrix is the monomial in \(z\)
of weight \((\dim V)\lambda\) for its highest weight \(\lambda\), since the
determinant on \(G\) is trivial. This weight is in the root lattice and
dominant, so its simple-root coefficients are nonnegative integers. All
matrices are invertible. Formula \eqref{pi:diagonal-specialization-1} and its
translates identify the fiber scheme with the group: on the chart the inverse
reads off the big cell \(l d u\), and the inverse maps agree since the group
action on the full tuple is faithful by the same chart at the identity. Thus
the remaining data are a bundle isomorphism. The stabilizing central scaling
changes it by central translation. On the stack of two bundles and an
isomorphism the first projection to the source bundle is a scaling-invariant
equivalence. This gives the product description. The map \(d\) need not forget
the central torsor on a general object.

The diagonal factors via the trivial torsor \(e:\mathcal B\to\mathcal B\times
BZ(G)\), \(j\), then \(d\). The operation \(e_!1\) commutes with specialization
by finite properness and smoothness of the source. It is important to use this
sheaf, as in \cite[\S6.4.3, footnote 19]{piGR}. In the smooth atlas
\(\mathcal Q\to\mathcal I\) its pullback on the open is pulled back from
\[
(T\longrightarrow T_{\rm ad})_!1
\]
along \(z\), by the description of the trivializations of \(z\). Inverting the
torsor convention gives the same direct image. Over the generic fiber this is a
finite Kummer sheaf. The number of geometric components of the corresponding
Kummer cover need not be preserved by reduction.

Proper base change for \(d\) therefore reduces the theorem to one assertion. In
\(\mathcal Q\), the nearby cycles of the extension by zero of this generic
Kummer sheaf have \emph{zero ordinary stalk at every point with some
\(z_j=0\)}. We will work over \(\mathbb A^r_{z,R}\) in comparing charts. On any
such chart the generic complex is the pullback of a single complex on that
base, the extension by zero from the torus.

\subsubsection{A comparison of germs}\label{pi:diagonal-specialization-s3}

Regard \(\mathcal Q\) as a stack of maps of the curve to \([\mathcal
V/(G_2\times G_1)]\) relative to the \(z\)-base. We also use the mapping
problem with \(H=P_2^-\times P_1\) in place of \(G_2\times G_1\), keeping the
full section equations. We can work with an open neighborhood of a given
special map in either case.

\begin{lemma}[Disc lemma]\label{pi:disc-lemma}
Suppose two special maps, one for each problem, have the
same \(z\), with identifications of their underlying \(G_2\times G_1\) pairs
and sections on the completed discs of a finite nonempty set \(D\) in \(X_\kappa\).
Suppose off \(D\) each lands in its own open \([\mathcal V_H^\circ/H]\). Smooth
finite-type scheme charts at these points have, after adjoining finitely many
smooth coordinates to either, a common pointed étale neighborhood over
\(\mathbb A^r_{z,R}\). In particular vanishing of the nearby stalk for the
specified generic complex is equivalent at the two points.
\end{lemma}

\begin{proof}
Lift each disc center to an \(R\)-section and fix a
parameter. Use local Artin \(R\)-algebras with residue \(\kappa\). The common local
problem consists of a lift of \(z\) and a lift on every disc into the full
quotient by \(G_2\times G_1\), with the original special identifications. It is
enough to take isomorphism classes of deformations with specified special
identification. Its tangent space over \(R\) is a vector space. For example
trivialize on the discs and take solutions of the linearized equations,
including a common variation of \(z\), modulo infinitesimal changes of frames.

The maps from either smooth chart to this problem have the infinitesimal
lifting property. Given an extension by a small ideal, a lift of the common
disc data, and an identification on reduction with the original global
restriction, one can proceed as follows.

\begin{enumerate}
\item For
the parabolic problem lift the old flags on the discs on the lifted bundles.
The flags are unconstrained by the section equations there, and flag bundles
are smooth on an affine base. On the punctured discs the required open
condition then persists because it holds on reduction.
\item On the
complement of the disc centers the target with the prescribed \(z\) is the
classifying stack of the smooth affine group in
\eqref{pi:diagonal-specialization-1}. Its torsor lifts over the affine
complement. To see the infinitesimal assertion, lift trivializations and
transition functions étale locally by smoothness. The cocycle defect lives in
degree two of the twisted Lie bundle tensored with the small ideal and vanishes
on the affine complement. On punctured discs the two lifted objects can be
identified lifting the old identifications, since the isomorphism torsor is
smooth and the punctured disc affine. Here the gerbe description for the
\emph{parabolic} problem as well as for the original one matters.
\item Patch
to obtain the global lift. For vector bundles this is \cite[Theorem 15.93.16
and Lemma 15.93.19, Tag 0BNI]{piSt}, on affine neighborhoods with the disc
parameter a local equation of the section. In this application the rings are
Noetherian and the parameter is a nonzerodivisor. For the reductive bundles
apply vector bundle gluing in a faithful linear representation and glue the
reduction section of the affine quotient, or use the tensor version. For flags
the old section lifts locally with compatible restrictions: in the
small-extension step their possible lifts form a torsor under the tangent
bundle tensored with the small ideal, so matching sections glue by the same
module gluing. Equivalently a flag is given by the corresponding subbundles in
the projective flag embeddings, with their closed equations. The affine section
equations glue by faithful flatness on the open and completed local rings.
Finally lift to the chosen chart by smoothness.
\end{enumerate}

We spell out why no representability theorem for the disc problem is needed.
Write \(U,V\) for the pointed charts. Their tangent maps onto the common
tangent space are surjective by lifting. This also proves its finite dimension.
Pad with affine coordinates until the chart tangent spaces have the same
dimension, and choose a linear isomorphism over the common tangent space. Lift
the universal disc data on the successive Artin quotients of
\(\widehat{\mathcal O}_U\) to \(V\), starting with that differential. To
justify the first step in mixed characteristic, first lift to the quotient by
the square of the maximal ideal by the lifting property. The difference of the
desired and obtained differentials factors through the kernel of the map from
the tangent space of \(V\) to the disc tangent space. Modify the lift by the
corresponding \(R\)-derivation into the square-zero ideal, choosing a linear
splitting of that ideal onto its quotient by the image of the maximal ideal of
\(R\). This changes no disc isomorphism class: on each disc the change is an
infinitesimal change of frames, and the change of \(z\) is zero. This uses the
linearized description with coefficients in the square-zero ideal. All further
lifts preserve the differential.

The resulting homomorphism of completed local rings over the \(z\)-base is
surjective by the relative cotangent isomorphism, since the image also contains
the uniformizer and induces the identity on the residue field. The reverse
construction gives a surjection in the other direction. The composites are
isomorphisms by stabilization of the kernels of powers of a surjective
endomorphism of a Noetherian ring. Now use \cite[Lemma 37.39.2, Tag 0CAV]{piSt},
with excellent base \(\mathbb A^r_{z,R}\). Smooth base change and the common
generic complex give the assertion.
\end{proof}

\subsubsection{Matching an arbitrary boundary point to a split
one}\label{pi:diagonal-specialization-s4}

Take a closed special boundary point. Write \(I=\{j:z_j\ne0\}\), \(P\) the
standard parabolic with Levi \(M\) of type \(I\). Take an integral cocharacter
\(\lambda\) with simple pairings zero on \(I\) and strictly positive off \(I\).
In a module of highest weight \(\nu\) write \emph{top} for the sum of spaces
with \(\lambda\)-weight \(\langle\nu,\lambda\rangle\).

At the generic point of the curve the matrices are a translate of \(D(z)\).
They induce reductions of the target to \(P\) and the source to \(P^-\). Indeed
\(D(z)\) is zero outside the top block and invertible on that block. For the
extra weight supported on the complement of \(I\) that block is the highest
line. Its translated image line and row line recover the partial flags by the
two flag embeddings. Thus the flags descend over the function field itself,
even without choosing a rational translating pair. They extend over the smooth
special curve by properness. In the adapted bundles every matrix is a map from
the source top quotient to the target top subbundle, by the generic calculation
and extension. These objects depend only on the two Levi bundles since the
respective unipotent radicals act trivially on them.

Replace the parabolic bundles by the split extensions of these Levi bundles.
The same top maps, with all other entries zero, satisfy the section equations.
Indeed locally on the curve one can split the old reductions in adapted frames,
and the top maps are unchanged by this choice. We get identifications of the
full bundle-and-section data on the completed discs at \emph{any} finite set of
points. Give the new split bundles the other reductions, to \(P_2^-\) and
\(P_1\). This is a point in the second mapping problem of the disc lemma.
Generically it lands in its required open: after the original translation to
\(D(z)\) the two identified flags are the standard ones, so adapted frames
differ from this presentation only by \(P_2\times P_1^-\). Their radicals act
trivially on the displayed maps and the two Levi factors belong to
\(P_2^-\times P_1\) as well. Choose \(D\) containing the finite complement of
both opens, adding a point if necessary. The disc lemma applies. In particular
we need to prove vanishing only at this second, split point.

\subsubsection{Contraction on a smooth chart at the split
point}\label{pi:diagonal-specialization-s5}

We construct an affine finite-type chart for the second mapping problem, smooth
at a lift of the split point. It carries the following action of \(c\in\mathbb
G_m\). Conjugate the target parabolic by \(\lambda(c)^{-1}\), the source
parabolic by \(\lambda(c)\), and also act by the extra scaling
\(\lambda(c)^2\). Both radicals thus have strictly positive weights. In split
frames a matrix entry of highest weight \(\nu\), target weight \(\gamma_2\) and
source weight \(\gamma_1\) has weight
\[
\langle 2\nu-\gamma_2-\gamma_1,\lambda\rangle\ge0 .
\]
The coordinates \(z_j\) have weights \(2\langle\alpha_j,\lambda\rangle\). All
top-to-top entries have weight zero.

Here are details on the chart and its weights.

\begin{itemize}
\item Start
with an affine smooth chart of the pair of Levi bundles near the given pair,
with trivial action. Fix an auxiliary section of the curve and trivialize both
bundles on its disc, étale locally on this chart. Indeed first trivialize along
the section and then lift by smoothness over the affine thickenings. The
resulting formal trivializations give frames on the disc by affinity of
the isomorphism torsor.
\item Extend
to split parabolic bundles, then change the patching at this disc by an ordered
product of root elements of the respective radicals with independent principal
parts \(\sum_{1\le i\le b} c_{\beta,i} t^{-i}\) as parameters. Here \(t\) is
the local coordinate and \(b\) sufficiently large. This is an algebraic family
by the patching above, with Levi bundles unchanged. At the origin the relative
differential to the parabolic bundle stack surjects on deformations with fixed
Levi data. Indeed all principal parts together map onto \(H^1\) of each
associated radical Lie bundle, by the restriction sequence after a sufficiently
positive twist. This is precisely the differential of patching at the identity.
Both source and target are smooth over the Levi stack, the latter by the
vanishing of the degree-two obstruction on a curve. Equivalently first pull
back the parabolic stack to the Levi chart. The surjection to its relative
deformation space gives smoothness there at the specified point by the
smoothness criterion, testing on a smooth atlas. Conjugation acts on these
affine parameters by the indicated positive radical weights, preserving the
ordered product.
\item Pull
the section problem back to this family. Allow all sections with the equations
of \(\mathcal V\), without imposing generic nonvanishing, which is an open
condition at our point. Use the same positive twist construction as for
representability. The space embeds equivariantly as a closed subscheme of the
product of \(\mathbb A_z^r\) and the vector bundles of twisted sections over
the affine parameter base. On the zero section of the positive parameters the
bundles are split, so the weights on the fibers of the vector bundles of
sections are precisely among the nonnegative entry weights above. The twist on
the curve has trivial action. Thus the whole affine chart is contracting. For
clarity, over the ring of the affine Levi chart with positive polynomial
parameters the finite graded projective module of \emph{linear coordinate
functions}, graded by \(f(c x)=c^d f(x)\), has nonnegative degrees modulo the
parameters. It has no negative degrees before reduction either, by taking a
least-degree counterexample using finite homogeneous generators. Consequently
its symmetric algebra and the invariant closed quotient have nonnegative
grading. The action extends to the multiplicative monoid, and the lift with
zero parameters and the specified top maps is fixed. The map from the chart is
smooth at the lift by base change of the bundle chart just constructed.
\end{itemize}

For the \emph{inverse} action the attracting locus is precisely the fixed
scheme: on a nonnegatively graded affine algebra an orbit can extend in the
reverse direction only if every positive-degree function vanishes. This holds
as a functor of points, including nilpotents. The fixed scheme is disjoint from
the open \(z\in T_{\rm ad}\), since \(I\) is proper. The generic extension by
zero is equivariant. On the torus the translation of \(z\) lifts along the
isogeny by the cocharacter \(\lambda^2\). The pullback of the finite
direct image therefore has the translation equivariance, also for the inverse
action.

Apply \cite[Definition 2.1 and Theorem 3.3]{piRic} to the inverse action on
this affine chart. It is linearizable by homogeneous generators, and the base
is a henselian trait. The functor \(L^+=(q^+)_!(p^+)^*\) is now ordinary
restriction to the fixed scheme. It commutes with nearby cycles on the
equivariant generic complex. Since that restriction on the generic fiber is
zero, the special nearby stalk at our lift vanishes. This argument can first be
made with finite \(\mathbb Z/\ell^n\) coefficients in the finite direct image,
then with the associated adic complex and after scalar extension. No division
by the central order or assertion of tameness of the central cover over the
trait enters.

By smooth base change at the lift, the disc lemma and smooth descent to
\(\mathcal I\), this proves the required boundary vanishing. On the open the
comparison was already an isomorphism. The cone vanishes on the special fiber
by constructibility on finite-type charts and detection at closed points.
Applying the proper map \(d\) completes the proof of
Theorem~\ref{pi:diagonal-specialization-result1}.

\subsubsection{The Hecke comparison for the diagonal}\label{pi:diagonal-specialization-s6}

\begin{proposition}\label{pi:diagonal-specialization-result2}
With the same conventions, the integrated Hecke operators
attached to finite-dimensional representations satisfy
\[
H_{\kappa,I,V}\Psi \simeq \Psi H_{K,I,V}
\]
before integration on \(X^I\), with arbitrary spectator variables over the
trait, coherently for coalescences, permutations and insertion of unit legs.
Integration over the proper powers of the curve and tensoring with extending
lisse coefficients are allowed. The comparisons use the same dual group for the
two fibers.
\end{proposition}

We give a verification that only uses Satake \emph{on the two geometric
fibers}, plus specialization for ordinary sheaves. In particular we do not need
a relative perverse subquotient assertion for arbitrary stacks over the trait.
Use \cite[\S\S4.1.1--4.1.6]{piGR} for continuous specialization, perverse
exactness, smooth and proper base change and the exterior product comparison
\cite[(4.5)]{piGR}. These are the ambient nearby cycles properties, prior to restriction to
any nilpotent category. For geometric Satake use \cite[\S\S5.1--5.3, especially
Theorem 5.3.2]{piZh1}, and for fusion \cite[Proposition 5.4.2, (5.4.3)--(5.4.4) and
Lemma 5.4.6]{piZh1}. All local Grassmannians here are for a \emph{curve
parameter}, including on the characteristic-zero fiber.

\paragraph{One fixed disc.}

In the split relative affine Grassmannian, nearby cycles send the generic
spherical \(\mathrm{IC}_\mu\) to the special \(\mathrm{IC}_\mu\) with the same
dominant coweight. Here is a dimension argument. Work on bounded projective
supports. Recall the relative Schubert constructions involved (compare
\cite[\S\S6.1.3--6.1.8]{piGR} and \cite[Remark 1.2.8 and \S3.1]{piZh1}). Choose
the open Iwahori cell in the \(\mu\)-orbit, with minimal representative modulo
the right finite Weyl group, and a reduced word. For the simply connected group
the translations are in the affine Weyl group. The successive simple
modifications with closures form a smooth proper iterated \(\mathbb
P^1\)-bundle over the trait mapping to the Grassmannian. Each step is the
rank-one flag quotient for a simple affine root. The complement of the identity
section is the root cell. On either fiber the multiplication of the open cells
is isomorphic to the chosen cell by length additivity. The images of all proper
subwords lie in the complement by the Bruhat order. This construction uses
integral split root groups and the Iwahori flag, so the two words and the
boundary divisors are the same in both fibers. The proper image gives a common
proper support. The proper image of the union of the boundary divisors misses
the top cell on both fibers. These assertions suffice set-theoretically for
supports.

The shifted direct image of the constant sheaf from this word variety contains
the top intersection complex as a summand on the generic fiber by the
decomposition theorem. Away from the indicated closed boundary image it equals
that summand. By smoothness and proper base change its specialization is the
same shifted direct image on the special fiber. Thus the specialization of the
summand restricts to the shifted constant sheaf on the top cell. It is perverse
and spherical: the equivariance comparisons are smooth base change for the two
action projections, using a finite jet group on each bound. In particular the
top simple object occurs. Its total cohomology dimension is already the dimension of
the irreducible dual-group representation of highest weight \(\mu\) by
geometric Satake. The \emph{whole} specialized object has that same total
dimension by proper base change and Satake on the generic fiber. Since the
fiber functor is exact and faithful this leaves no other constituent. This
proves the assertion, including singular Schubert varieties.

\paragraph{Ordered modifications and fusion.}

Take an ordered sequence of modifications, before forgetting the intermediate
bundles. On smooth local frames for the incoming bundle on the successive
discs, each new step is the product with the indicated one-disc Grassmannian,
using a local coordinate along the new graph. The frames can be taken to finite
jet order on each fixed bound. This remains true when the new graph coincides
with any earlier ones, since the incoming bundle at that step is the already
modified bundle. All these frame changes, and the coordinate changes to the
required jet order, are smooth torsors.

Consequently on the ordered space the comparison for the pulled-back input
tensored with the twisted product of the Satake objects is the exterior product
comparison, iterated one disc at a time. More precisely use the natural
ordinary inverse-image exchange and tensor maps into nearby cycles. They become
isomorphisms after pulling back to the smooth frames by \cite[(4.5)]{piGR} and the one-disc
calculation. Equivariance identifies the descended one-disc objects, including
under changes of coordinates: the open cell normalization on the spherical
orbit fixes the one-summand identification, and the connected positive-loop and
coordinate groups preserve it. This proves the comparison with arbitrary input
and spectators by smooth descent. The projection forgetting the intermediate
bundles is proper on these bounds, as is the final Hecke projection over the
incoming or outgoing bundle with the legs retained. Thus the comparison passes
to the unordered Satake sheaf and to the Hecke functor with the convention of
\cite[\S4.2.4]{piGR}.

The comparison for restriction to a partial diagonal of legs is also an
isomorphism on the ordered expression. Pull back the same frames, now over the
repeated graphs. The Grassmannian factors stay separate until proper
convolution, while the initial input is pulled back from the bundle and
spectator, independently of the leg coordinates. The exchange map for the
diagonal therefore reduces to pullback of a constant leg factor and the
identical exterior product comparisons, by naturality. Proper base change
passes this assertion to convolution. This is a calculation for these Satake sheaves,
with no general exchange of nearby cycles with a closed pullback.

For clarity about tensor identifications, on the one-disc Satake categories the
resulting specialization has the convolution constraint given by twisted
product and proper pushforward. All associations agree using the full ordered
space and composition of the proper exchange maps. On the disjoint locus all
permutations give the exterior product permutation. On either fiber these
constraints determine the permutations on the whole space: after the common
perverse shift the convolved Satake sheaf is the intermediate extension from that
locus by \cite[(5.4.3)]{piZh1}. Apply this uniqueness to the specialized Satake sheaves just
identified with the corresponding convolutions. Thus the commutativity defined
by fusion is preserved. The parity correction is the same on both sides (indeed
\(\langle 2\rho,\mu\rangle\) is even on the coroot lattice). The diagonal
comparison now gives the tensor constraints for coalescences in any order. The
empty modification is the identity section, giving compatibility with
insertion. These are coherent identifications of Satake sheaves. At the stage of
Satake sheaves the
compared finite-dimensional representations, shifted by the same base dimension \emph{after}
ordinary pullback to the target leg set, are perverse. Their mapping spaces are
discrete, so the compatibilities of morphisms have no higher choices there.
Application to an arbitrary input uses the functorial base-change and
projection-formula transformations throughout.

This defines a symmetric tensor equivalence on the one-disc categories, by
semisimplicity and the simple calculation. Under Satake the induced
automorphism of the dual group up to inner automorphism fixes every dominant
weight in its character lattice. Indeed a fiber functor over the algebraically
closed coefficient field is isomorphic to the usual one, and comparison on
irreducibles fixes their highest weights. The dominant lattice spans over
\(\mathbb Q\), so the based root datum automorphism is trivial. We can
therefore identify this tensor functor with the identity on the common
representation category. Tensor automorphisms of the identity functor are
given by the center of the dual group, which is trivial since \(G\) is simply
connected; so the identification is unique. This supplies naturality for
\emph{all} morphisms of representations, not just for objects.

Finally an extending lisse sheaf factors out of nearby cycles by smooth-local
trivialization at finite coefficient stages, followed by the adic comparison.
Proper integration over curve powers commutes with nearby cycles. This
proves Proposition~\ref{pi:diagonal-specialization-result2}. The passage to
arbitrary coefficients on an extending component, naturally in the
coefficient, is given in \S\ref{pi:spherical-line-s3}.
\space
\subsection{The spherical multiplicity on one component}\label{pi:spherical-line}

We need an upper bound for the space of everywhere unramified cusp forms
attached to an everywhere unramified Langlands parameter with Zariski dense
image (Theorem~\ref{pi:spherical-line-result2}). The proof works on one
component \(Z\) of the stack of restricted local systems. An abstract lemma
(\S\ref{pi:spherical-line-s1}) shows that a categorical trace on the formal
disc \(Z\) is a single line up to shift, given a transposition identity for
the specialization from characteristic zero; the identity comes from the
restricted geometric Langlands equivalence in characteristic zero and from
the two specialization results of \S\ref{pi:diagonal-specialization}
(\S\S\ref{pi:spherical-line-s2}--\ref{pi:spherical-line-s4}). Excursion
operators then place the cusp forms in question in a summand that is zero
or one-dimensional in degree zero (\S\ref{pi:spherical-line-s5}).

Throughout, coefficients are a characteristic-zero algebraically closed
\(\ell\)-adic field \(E\), \(\ell\ne p\), in the sheaf conventions of the
sources below. Functors between presentable linear categories in the argument
are continuous unless specified otherwise. All tensor products of complexes and
restrictions of quasi-coherent sheaves are derived.

\subsubsection{The categorical calculation}\label{pi:spherical-line-s1}

Let \(Z=\operatorname{Spf}E[[t_1,\ldots,t_d]]\), \(D=\operatorname{QCoh}(Z)\)
with the tensor product of the formal scheme. Write \(\delta=i_*E\) at its
closed point. Use a dual \(D'\) with evaluation \(b_0(D',D)\) and coevaluation
\(u\in D'\otimes D\) in that order. Write \(M\) for any ambient category,
\(b:M\otimes M\to\operatorname{Vect}\) for a pairing, \(S:D\to M,\ S':D'\to
M\). The transpose \(V:M\to D\) is defined by
\[
b_0(B,VX)=b(S'B,X).
\]
In other words, insert \(u\) and contract its first factor via \(S'\) and
\(b(-,X)\). No right adjoint has been taken.

\begin{lemma}\label{pi:spherical-line-result1}
Suppose that
\begin{itemize}
\item \(SVS\simeq
S\), and \(VS(A)\simeq A\otimes VS(\mathcal O_Z)\) naturally in \(A\).
\item If
\(S\delta\ne0\), some continuous linear functor \(h:M\to\operatorname{Vect}\)
takes \(S\delta\) to a nonzero complex of finite total cohomology.
\end{itemize}

Then \(S=0\) or \(VS\simeq\mathrm{Id}_D\). In the second case, if \(F\) is an
equivalence on \(M\) commuting with \(SV\), then \(T=VFS\) is an equivalence on
\(D\). If also \(T(A)\simeq f^*A\otimes T(\mathcal O_Z)\) naturally for an
automorphism \(f\) of the disk whose tangent map has no eigenvalue one, its
categorical trace is one line up to shift.
\end{lemma}

\begin{proof}
The object \(\delta\) compactly generates \(D\). For
example use the equivalence with complexes on the power series ring supported
at its closed point by local cohomology and derived completion. The residue
field corresponds to itself, is perfect by the Koszul resolution, and generates
the supported category by the Koszul complexes of powers of the parameters.
Explicitly these latter complexes have finite length cohomology, and their
shifted filtered colimit computes the local cohomology of the ring. The
subcategory generated by the residue field in modules is closed under tensoring
by arbitrary modules since modules are generated by the ring. Thus the local
cohomology of every module belongs to it. Equivalently use the dualizing
identification with ind-coherent sheaves on this smooth formal scheme, allowing
a shift of the generator.

If \(S\ne0\), put \(L=VS(\mathcal O_Z)\), \(H=h(S\delta)\ne0\). Then
\[
H\simeq h(SVS\delta)\simeq h(S(\delta\otimes L))
\simeq H\otimes_E i^*L .
\]
Over a field, Künneth and finite nonzero total dimension give dimension one for
the entire cohomology of \(i^*L\), even if no boundedness was imposed on \(L\).
The least degree of nonzero cohomology gives the shift zero. Now
\(L\simeq\mathcal O_Z\). Indeed, over any local Artin stage \(A\) the pullback
\(L_A\) has finite cohomology in degree zero only, by the finite filtration of
\(A\) with residue field quotients tensored with \(L_A\). A lift of its
residual generator gives a map \(A\to L_A\) inducing an isomorphism by the same
filtration on its cone. Compatible lifts exist through the successive stages
since units lift, and trivializations of free modules of rank one there are
discrete. Taking the limit gives the claim.

The inverse for \(T\) is \(VF^{-1}S\) by commuting the middle \(SV\) past \(F\)
and using \(VS\simeq\mathrm{Id}\). Thus tensoring by \(T(\mathcal O_Z)\) is
invertible. Applying its inverse to the unit provides a tensor inverse. The
same fiber argument and lifting give \(T(\mathcal O_Z)\simeq\mathcal O_Z[n]\).

It remains to compute the trace of \(f^*\); the calculation works for a
nonlinear formal automorphism. Write \(B=E[t_1,\ldots,t_d]\), \(A\) for its
completion at the origin and \(\mathfrak t=(t_1,\ldots,t_d)\), and use the
model of \(D\) by complexes supported at the origin. Restriction from \(A\) to
\(B\) identifies the two categories of complexes supported at the origin,
with inverse \(A\otimes_B-\): the unit and the counit are isomorphisms on the
common generator \(E\), by flatness and \(A/\mathfrak tA=E\), and all these
functors preserve colimits. In this model \(f^*\) is extension of scalars
along \(f^\#:A\to A\), since that extension commutes with the stable Koszul
complex computing supports at the origin.

Let \(i:D\to{\rm Mod}_B\) be the inclusion and \(r\) its continuous right
adjoint, local cohomology. Since \(ri=1\), cyclicity of the trace, which
contracts the kernels of \(i\) and of \(f^*r\) against the two evaluations in
either order, gives
\[
 {\rm Tr}_D(f^*)={\rm Tr}_{{\rm Mod}_B}(if^*r);
\]
both categories are compactly generated. The functor on the right is
given by the \(B\)-bimodule
\[
 R\Gamma_{\mathfrak t}(A),\qquad b\cdot a\cdot c=b\,a\,f^\#(c),
\]
as one sees by applying it to the free module with its right
multiplications and using flat base change on the stable Koszul complex;
the two ideals of support in \(A\) coincide, since \(f^\#\) is local and
invertible. For modules the trace tensors the bimodule with \(B\) over
\(B\otimes_E B\), by the coevaluation of the regular bimodule and the tensor
evaluation. Resolve the diagonal by the Koszul complex of the differences
of the two sets of variables. The result is
\[
 R\Gamma_{\mathfrak t}\bigl({\rm Kosz}_A(t_1-f^\#t_1,\ldots,t_d-f^\#t_d)\bigr).
\]
The elements \(t_j-f^\#t_j\) form a system of formal coordinates, since their
linear part is invertible, the tangent map of \(f\) having no eigenvalue
one. So the Koszul complex resolves \(E\) in degree zero, and local
cohomology fixes \(E\). Hence \({\rm Tr}_D(f^*)=E\), and the trace of \(T\) is
\(E[n]\). No identification of \(A\otimes_EA\) with a completed power series
ring is needed.
\end{proof}

\subsubsection{The geometric results used}\label{pi:spherical-line-s2}

Let \(X/\mathbb F_q\) be a smooth projective geometrically connected curve,
\(G\) split simply connected absolutely simple, \(\widehat G\) its adjoint dual. Let
\(r\) be an everywhere unramified continuous Langlands parameter with Zariski
dense image in \(\widehat G\), \(\rho\) its geometric restriction. Put
\(\kappa=\overline{\mathbb F}_q\), and use a lift of the curve and group and the
geometric characteristic-zero fiber \(K\) of Gaitsgory and Raskin
\cite[\S\S3--4]{piGR}. Let \(B_a=\mathrm{Bun}_{G,a}\), \(M_a=\mathrm{Shv}(B_a)\)
and \(Y_a=\mathrm{LS}^{\mathrm{restr}}_{\widehat G,a}\) for \(a=\kappa,K\). Let \(Z\) be the
component of \(\rho\) in \(Y_\kappa\), also viewed as an extending component of
\(Y_K\), and \(Z'\) its image under the Chevalley operation \(\tau\). They may
be equal.

\begin{theorem}\label{pi:spherical-line-result2}
In every residue characteristic the following hold.
\begin{enumerate}[(i)]
\item the summand \(\mathrm{Sht}_{\mathrm{Loc}}(\mathcal O_Z)\) of the space of
compactly supported functions invariant under the hyperspecial subgroups at all
places has dimension at most one;
\item the space of cusp forms, invariant under the hyperspecial subgroups at all
places, on which the spherical Hecke algebras at the places outside a finite
set act through the Satake parameters of \(r\), has dimension at most one.
\end{enumerate}
The bound includes generalized eigenvectors of the excursion operators.
\end{theorem}

The proof uses the following external results.

\begin{enumerate}
\item Use
the formal presentation, cotangent calculation and description of components
of the stack of restricted local systems in \cite[Theorem 1.4.5, Proposition
2.2.2(b), \S2.4, Proposition 3.7.2 and Corollaries 3.7.4--3.7.5]{piAGK1}, the
extending components of \cite[\S3.1.3]{piGR}, and the spectral localization of
Ran representations and the universal projector of
\cite[\S\S7, 12--13]{piAGK1}. Use the Hecke-linear restricted equivalence and
compactness of the inclusion of the nilpotent category into \(M_K\) \emph{only
over \(K\)}, as in \cite[\S2, in particular \S2.2.3]{piGR}. Use the ordinary self-duality
of that category, \cite[Proposition 3.1.4 and Theorem 3.2.2]{piAGK2}.
\item On the
ambient categories use the integral Hecke action with ordinary pullback,
ordinary tensor and shriek pushforward, including its action with a spectator,
symmetry under reversal, and change of variables under Frobenius. Use
specialization \(\Psi\) commuting with external products and preserving local
constructibility, and the two comparisons
\[
\Psi(\Delta_{K,!}1)\simeq\Delta_{\kappa,!}1,\qquad
\Psi H_{K,Z}(A)\simeq H_{\kappa,Z}(A)\Psi
\]
including spectator variables, also for \(Z'\). Here \(H_{a,Z}(A)\) uses the
integrated universal representation defined below. These comparisons rest on the
ordinary diagonal of \cite[Corollary 5.1.5]{piGR}, the relative Satake and
fusion comparisons of \cite[\S\S4.1.6--4.3.4]{piGR} and extension of the
tautological local systems. The comparison with a representation follows by keeping the
spectral factor in their proof, as detailed below.
\item Use
the geometric shtuka functor with its factorization and empty-leg calculation
of \cite[\S\S3.1--3.3]{piAGK3}, before the trace theorem. In
particular use Xue's lissity \cite{iiaXue} in the form required there. Use the arithmetic
excursion decomposition for cuspidal functions, and identification on geometric
loops with creation, monodromy and annihilation in these compact shtuka
cohomology sheaves, as detailed at the end.
\end{enumerate}

The fiber distinction is
essential. \cite[\S0.1.9]{piGR} refers to \cite[\S14.4.1]{piAGK1} and
Appendix D. The special-fiber proof here needs neither the identification of
Hecke-lisse objects with nilpotent singular support nor the Faltings--Ginzburg
argument. The spectral localization and universal calculation through
\cite[\S13]{piAGK1} precede those restrictions. The two comparisons in item 2 are proved in the
ordinary diagonal theorem (\S\ref{pi:diagonal-specialization}) and the Hecke
proposition (\S\ref{pi:diagonal-specialization-s6}). In item 1 the
characteristic-zero equivalence is \cite[Theorem 1.3.9(ii)]{piGR}, proved there in \S2.
The extension of components in \cite[\S3.1.3]{piGR} uses only local systems. The argument
does not use \cite[Theorem 3.1.6]{piGR}. In item 3 we use the factorization by lissity,
\emph{not} the trace theorem of \cite{piAGK3}. Below we explain the precise
arithmetic action used.

\subsubsection{Integrated Hecke functors and transposition}\label{pi:spherical-line-s3}

The closure of the geometric image is normal in \(\widehat G\) and the quotient would be
commutative. Thus \(\rho\) is dense. It has trivial centralizer, is irreducible
and has no other geometric isomorphism class in its component. Its deformation
complex \(R\Gamma(X_\kappa,\mathrm{ad}\rho)[1]\) has tangent space in degree zero
only by density and Poincaré duality. Hence \(Z\) is a smooth formal disk as
above. The same holds for \(Z'\). Frobenius preserves both, and its tangent
map has no eigenvalue one, in either convention for Frobenius. Indeed, the
adjoint local system is irreducible, by simplicity of the dual Lie algebra
and density, and its determinant is trivial; so it is pure of weight zero,
by L. Lafforgue's purity theorem for curves in the form of
\cite[Proposition 4.3 and Theorem 4.4(ii)]{EK}. By \cite[Theorem 3.3.1 and
its consequence for proper smooth morphisms]{iiaWII}, \(H^1\) of the proper
curve with these coefficients has weights at most one, and duality on
\(H^1\) gives the opposite bound; so it is pure of weight one. This use of
weights is independent of the singular-support restrictions in
\cite[\S14]{piAGK1}.

For \(A\in D=\operatorname{QCoh}(Z)\) let \(\widetilde A\) be its extension by
zero to \(Y_a\). In the notation of \cite[\S\S13.1.11,
13.4.1]{piAGK1} put
\[
 R_{a,Z}(A)=({\rm Id}\otimes\Gamma_!)
  \bigl(R_{Y_a}\otimes(1\boxtimes\widetilde A)\bigr),
\]
the tensor product on the right being taken in the coefficient variable. The
localization of \(R_{Y_a}\) on the Ran side is \(\Delta_*\mathcal O_{Y_a}\), by
\cite[Theorem 12.7.4 and the calculation in Corollary 13.4.3]{piAGK1}; acting
by \(\widetilde A\) on this diagonal and contracting gives
\({\rm Loc}(R_{a,Z}(A))=\widetilde A\), functorially in \(A\), by the same
counit identity.

Write \(H_{a,Z}(A)\) for the action of \(R_{a,Z}(A)\), and
\(P_{a,Z}=H_{a,Z}(\mathcal O_Z)\). In the universal module
\({\rm Rep}(\widehat G)_{\rm Ran}\), tensoring in the spectral variable by
\(\widetilde A\) preserves the enhanced Hecke structure, because the
intertwining maps are the original ones tensored with this object, by
commutativity in the coefficient variable. By \cite[Proposition 13.3.9 and (13.15)]{piAGK1}
the integrated object therefore lies in the spectral image, and
by \cite[Corollary 13.4.6 and Proposition 13.4.7]{piAGK1} multiplication by the full
projector fixes it. This identity in the Ran category acts in every module,
also with spectators. In particular, over \(K\) the action factors through
the full projector, and on the generic nilpotent category it is the tensor
action of \(\widetilde A\) under the restricted equivalence; for
\(A=\mathcal O_Z\) it is the projector onto the component.

We now extend the comparison of \cite[Proposition 4.3.3 and Remark
4.3.4]{piGR} to arbitrary coefficients \(A\), naturally in \(A\). Choose
the same finite stages \(i_n:Z_n\to Z\) on the two fibers; on the smooth
disc \(Z\) one can take the quotients by the \(n\)-th powers of a system of
coordinates. Put \(\ell_n=i_n^!\mathcal O_Z\) and \(A_n=i_n^*A\). Then
\[
 R_{a,Z}(A)=\operatorname*{colim}_n
 \bigl({\rm Id}\otimes\Gamma(Z_n,-)\bigr)
 \bigl(R_{a,Z_n}\otimes(1\boxtimes(\ell_n\otimes A_n))\bigr).
\]
This is \cite[(13.16)]{piAGK1} with coefficients. Indeed, insert
\cite[(7.29)]{piAGK1} in the spectral variable before integration. The right adjoint
\(i_n^!\) is module linear, by (7.28) there, so its value is the pullback
tensored with \(\ell_n\); the integration of \((i_n)_*\) is the integration at
finite stage in (13.16); and the transition maps are the adjunction maps,
with \(A\) carried along by the projection formula. This uses \(\Gamma_!\) on
the formal component, with its dualizing factor at each finite order.

Fix a stage \(n\), and expand \(R_{a,Z_n}\) by \cite[(13.8)]{piAGK1}, writing
each regular representation as the filtered union of its finite sums of
matrix coefficients. In each term the operations are the relative Satake
modification, the tensor product with the evaluation of a representation on
a power of the curve, and integration. The evaluation, with its action of
\(\mathcal O(Z_n)\), is an extending lisse system, since the universal point
over \(Z_n\) pulls back from the special curve to the relative curve, by the
construction of extending components in \cite[\S3.1.3]{piGR}; equivalently, take the
specialization map of fundamental groups on the geometric fibers, keeping
the action of the finite Artin algebra. All maps of representations, tensor
products and pullbacks along diagonals come from that same point.
Proposition~\ref{pi:diagonal-specialization-result2} compares the
modifications, including insertion and fusion, and the projection formula
for the extending system and proper base change on the powers of the curve
then compare each term. These comparisons commute with the arrows of
(13.8): the maps of representations by naturality, the coalescences by the
diagonal comparison on the ordered spaces, and their adjoints by proper base
change for the same diagonals. Since these are mates of the same exchange
maps, the comparisons respect composition. The verification also allows a
spectator.

All these comparisons are linear over \(\mathcal O(Z_n)\), because they
commute with the endomorphisms of the extending coefficients. So tensoring
over this algebra with \(\ell_n\otimes A_n\) is allowed for arbitrary \(A_n\):
resolve the tensor product by the two-sided bar construction, use linearity
termwise, and use continuity for its realization. The integration at a
finite stage forgets the action on the coefficients. Under a change of stage
the tautological systems pull back to one another, and the counits defining
the transition maps act in the coefficient variable alone, so the
comparisons commute with these transitions as well. Passing to the two
colimits proves
\[
 \Psi H_{K,Z}(A)\simeq H_{\kappa,Z}(A)\Psi
\]
naturally in \(A\), and the same argument applies to \(Z'\). Only extending
systems occur in this calculation; no constructible sheaf on the special
curve has to be extended.

Put \(b_a(B,C)=R\Gamma_c(B_a,B\otimes^* C)\). With \(\tau A\) transported to
\(Z'\), one has naturally
\[
b_a(B,H_{a,Z}(A)C)\simeq b_a(H_{a,Z'}(\tau A)B,C).
\]
Indeed pull both factors onto the two ends of the modification by the
projection formula. Exchange the ends and reverse the Satake modification, as
in \cite[\S\S2.1.5--2.1.6, 3.1.4]{piAGK2}. Reversal applies Chevalley
to the representation. On the universal representation this is change of the
spectral variable by \(\tau\), since the paired regular object is invariant
under simultaneous Chevalley. There is no linear dual of \(A\) in this
computation. The same reversal moves an action from one side of the ordinary
diagonal to the other. Frobenius pushforward \(F\) on \(M_\kappa\) is an equivalence
and
\[
F H_{\kappa,Z}(A)\simeq H_{\kappa,Z}(f^*A)F
\]
by changing variables on curve powers and the tautological systems, with \(f\)
the spectral Frobenius operation in the corresponding inverse-image convention.
Either inverse convention gives the same fixed-point test above. See
\cite[\S22.3]{piAGK1} for the Frobenius change of variables.

\subsubsection{The contraction on one component}\label{pi:spherical-line-s4}

Write \(S,S'\) for the inclusions of the generic summands \(D,D'\) followed by
\(\Psi\) to \(M=M_\kappa\). By ordinary duality on \(K\) and transposition for the
component projectors the paired summands are dual with \(b_0=b_K|_{D'\otimes
D}\). In fact apply the two projectors to the full coevaluation. Its image
under external product is
\[
u\ \longmapsto\
P_{K,Z'}^{(1)}P_{K,Z}^{(2)}\Delta_{K,!}1
\simeq P_{K,Z}^{(2)}\Delta_{K,!}1.
\]
To see this first apply them to the full projected diagonal of \cite[\S3.1]{piAGK2}.
The full projection is absorbed by the component representations. Move the first
projection across the ordinary diagonal, then use idempotence. The two triangle
identities follow from the full ones by the same transposition. This argument
uses externality only in characteristic zero.

By the two specializations and Künneth, the image of \((S'\otimes S)u\) by
external product in \(M\) is
\[
P_{\kappa,Z}^{(2)}\Delta_{\kappa,!}1 .
\]
Contract the first variable using \(b=b_\kappa\). On the left this is \(SV\) by the
definition of the transpose. On the right it is \(P_{\kappa,Z}\) by shriek base
change and the projection formula. Indeed compact integration and ordinary
pullback on the first variable commute with the integral operations on the
other, and contracting the unprojected diagonal gives the identity. Compare
\cite[\S3.2.6]{piAGK2}. We have proved
\[
SV\simeq P_{\kappa,Z},\qquad H_{\kappa,Z}(A) S(C)\simeq S(A\otimes C),
\]
the latter by comparison on generic objects. Thus \(SVS\simeq S\).

Here is the remaining linearity calculation, which avoids descending coherence
from unspecified pointwise Hecke isomorphisms. For \(B\in D'\), \(X\in M\), use
the \emph{functorial integrated representations} above to get
\[
\begin{aligned}
b_0(B,VH_{\kappa,Z}(A)X)&\simeq b_\kappa(S'B,H_{\kappa,Z}(A)X)\\
&\simeq b_\kappa(S'(\tau A\otimes B),X)\\
&\simeq b_0(\tau A\otimes B,VX)\\
&\simeq b_0(B,A\otimes VX).
\end{aligned}
\]
Duality on \(K\) gives \(VH_{\kappa,Z}(A)X\simeq A\otimes VX\) naturally. In
particular \(VS\) has the prescribed tensor form, and \(VFS(A)\simeq
f^*A\otimes VFS(\mathcal O_Z)\). Frobenius commutes with \(SV\) by the
component condition.

The generic \(\delta\) is compact in its summand, hence in the full generic
category by the continuous complementary projection, hence in \(M_K\) by
\cite[\S2.2.3]{piGR}. In particular it is locally bounded constructible on smooth
finite-type charts. One can check this on the usual compact generators, smooth
shriek images from finite-type schemes on quasi-compact opens followed by
extension by zero, and their thick closure. By \cite[\S4.1.6(2),(4)]{piGR} this local
property survives \(\Psi\). If \(S\delta\ne0\), smooth descent and stalk
detection on the bounded constructible restrictions give a nonzero finite stalk
as in the lemma.

Finally apply \cite[\S3.1.1 and Corollary 3.1.4]{piAGK3} to
\(R_{\kappa,Z}(\mathcal O_Z)\). The resulting object
\(\mathrm{Sht}_{\mathrm{Loc}}(\mathcal O_Z)\) is compact integration on the
graph \((\mathrm{Frob},\mathrm{id})\) of the last projected diagonal. On
\((S'\otimes S)u\) this operation is evaluation by
\[
(B,C)\longmapsto b_\kappa(\mathrm{Frob}^* S'B,SC)
\simeq b_\kappa(S'B,FSC)=b_0(B,VFSC).
\]
Here \(F=\mathrm{Frob}_*\) by invariance of compact integration, as in
\cite[Lemma 4.4.4]{piAGK3}. Thus the answer is the trace of \(VFS\) on \(D\)
itself. The lemma gives zero or a shifted line. The object is a direct summand
of the empty-leg vector space in degree zero by \cite[Example 3.2.7]{piAGK3}, so any nonzero
shift is excluded.

\subsubsection{Passing to spherical multiplicity}\label{pi:spherical-line-s5}

The space in question embeds in the empty-leg space. For the split simply
connected group the usual generically trivial bundles suffice. On its cusp
subspace use \cite[(12.3)--(12.4) and Théorème 12.3]{VL}, with
empty level and no central lattice needed. The good values determine the dense
parameter by Chebotarev and \cite[Proposition 6.4, p.~25, as used in the
proof of Lemma 8.8]{piBHKT}, including when the competing parameter was not
assumed dense. For example on a faithful
representation equality of characters forces isomorphism of semisimple
representations. Conjugate the two images accordingly. Density then forces the
conjugator to normalize \(\widehat G\), and equality on all characters forces an inner
automorphism by highest weights.

\emph{Comparison for tuples of geometric elements.} We detail the restriction to
tuples of elements of the geometric fundamental group. Work at a geometric generic point of \(X_\kappa\). Use a geometric
generic point of \(X_\kappa^I\) with a specialization to the fused geometric point
and use its induced identifications on the legs throughout. Given a tuple in
\(\pi_1(X_\kappa)^I\), lift it to the absolute Galois group of the function field of
\(X_\kappa^I\). This is possible by normality and the geometric product formula for
proper curves. One can even prescribe lifts on the individual geometric
function fields: the products of any finite connected Galois covers on dense
opens of the individual curves are geometrically integral, with product Galois
group at the generic point. Use the resulting finite-quotient surjections and
compactness.

For \(V\) an \(I\)-representation and \(u,u^\vee\) diagonal invariants in \(V,V^\vee\),
form the following endomorphism \(a\) of \(\mathcal O_{Y_\kappa}\). Create by \(u\)
at the fused point, pull the tautological fiber through the chosen
specialization isomorphism to the generic point of the product, act by the
chosen field automorphism, go back by the inverse specialization and contract by
\(u^\vee\). These maps exist on the derived lisse families: specialization on
stalks is an isomorphism on finite local systems, hence on their stable colimit
closure, and the geometric-point automorphism acts on the stalk functor itself.
Tensor with the independent coefficient category. This avoids inferring an
action of the ordinary fundamental group on an arbitrary derived object from
its cohomology sheaves. Evaluation at a point of \(Y_\kappa\), a local system, gives the
usual invariant polynomial on the tuple.

By \cite[\S\S2.2.2--2.2.3 and 3.3.3]{piAGK3} applying
\(\mathrm{Sht}_{\mathrm{Loc}}\) to the tautological family gives the compact
shtuka family (3.1), with the fusion maps. The formula is
\(\Gamma_!(\mathrm{Drinf}\otimes\mathrm{Ev}(V))\) on the spectral variable, so
it commutes with the fiber and path operations just used. In degree zero this
is creation, transport on compact cohomology and annihilation. By \cite[Lemma
1.1.5, Theorem 4.2.3 and Proposition 5.0.4]{iiaXue} specialization is
invertible on the ind-smooth cohomology sheaves for all degrees, and the Weil
actions are unramified on the entire product of the prescribed opens. This is
the use of \cite{iiaXue} in \cite[Theorem 3.2.3]{piAGK3}. We are using split \(G\), no level,
and the compact cohomology before any restriction to the Hecke-finite part.

On a cuspidal function the creation image used in
\cite[Définition-Proposition 9.1]{VL} belongs to the Hecke-finite subspace. By
\cite[Corollary 8.34]{VL} the chosen specialization identifies the corresponding two
Hecke-finite spaces. To check the action there, take the increasing family of
finite partial-Frobenius-stable lattices at the generic point in the proof of
\cite[Lemma 9.4, (9.11)--(9.12)]{VL}. On each lattice the action of the product
Galois group comes from the lisse extension on some product \(U^I\) by
\cite[Corollary 8.13 and Remark 8.14]{VL}. Forgetting partial Frobenius in that
equivalence restricts the product action along the maps from \(\pi_1(U^I)\) to
the factors. Thus the chosen geometric field automorphism acts by the usual
monodromy of the original generic stalk. There is no Frobenius degree in any
leg. This identifies the action on the union of the lattices, and \cite[Definition
9.6]{VL} uses the same coalescences. Hence
\(\mathrm{Sht}_{\mathrm{Loc}}(a)\) on the cuspidal subspace is the usual
excursion operator for tuples of geometric elements. The two empty-leg spaces are identified by their
compact cohomology realization, with the same basis convention on both sides. A
simultaneous change of basis there has no effect on a dimension bound. No
equality of arithmetic actions on the derived spectral category is invoked.

The resulting operators separate the given geometric point from every other
closed semisimple point. Indeed choose a finite tuple whose image is in no
proper parabolic and whose common centralizer is trivial. Such a tuple exists
by quasi-compactness of the varieties of parabolics and the descending chain
condition on closed centralizers. Its orbit is closed and of maximum dimension.
Equality on invariant functions implies membership in that orbit, since any
distinct orbit with it in its boundary would have larger dimension. Adding one
element at a time forces the same conjugator. The invariant functions used here
are allowed by matrix coefficients, adding an identity leg to pass from
conjugation to two-sided invariance. The same separation holds if both
normalizations apply a common Chevalley operation, by replacing the component
by its Chevalley mate.

On each other component some such function minus its value at \(\rho\) is
invertible. This follows on each formal stage since its invariant zero locus
would otherwise contain the unique closed orbit there. The component units sum
to the unit by the disjoint-union presentation, and the localized functor
preserves this sum. Any simultaneous generalized eigenvector as above therefore
lies in the single summand already bounded. This proves
Theorem~\ref{pi:spherical-line-result2}.
\space

\section{Existence of generic discrete series}\label{pi:weil}

For a quasi-split simply connected absolutely simple group, this section
proves local occurrence at an elliptic semisimple parameter, for each
Whittaker datum. Section~\ref{pi:coxeter-test} constructs a test function
at a split auxiliary place, attached to a Coxeter torus: after a change of
field it forces cuspidality, and it separates the choices made in the
descent. Section~\ref{pi:marked-tower} proves potential automorphy with
prescribed completions and constructs the initial global parameter. For
local occurrence, Section~\ref{pi:split-descent} makes a
new choice of globalization and of tower, using
Proposition~\ref{pi:marked-tower-result2} and the congruence and
bottom-change arguments of
\S\S\ref{pi:marked-tower-s3}--\ref{pi:marked-tower-s5}. The Coxeter place
splits throughout the preliminary steps of this tower. There is then one
constant-field transition, unramified at that place, followed by cyclic
steps of degree prime to the order of the Weyl group. We descend the
Whittaker dimension along this tower and use the unchanged completion at
its bottom. Section~\ref{pi:plancherel} treats discrete parameters with
nonzero monodromy, by a calculation of Plancherel poles and passage to a
proper Levi subgroup. Theorem~\ref{pi:central-descent-result1} in the next
section states the occurrence results for general quasi-split groups.

\subsection{An auxiliary Coxeter place}\label{pi:coxeter-test}

\begin{proposition}\label{pi:coxeter-test-result1}
Fix a split simply connected absolutely simple root datum, a Coxeter
element \(w\) of its Weyl group, and a finite list of nonzero characters of
the dual maximal torus. Let \(F=\mathbb F_Q((t))\) be a local field of positive
characteristic whose residue cardinality \(Q\) is sufficiently large in terms
of these data, and let \(G/F\) be the split group with this root datum.
There exists a compactly supported smooth function \(f\) on \(G(F)\) with
the following properties.
\begin{enumerate}
\item It is
a linear combination of matrix coefficients of supercuspidals. It is supported
on regular elliptic elements with regular Coxeter reduction in some
hyperspecial subgroup. Its individual orbital integrals on each stable regular
class agree, with transported measures. With the torus given volume one and all
hyperspecials given volume one, they can be required to have a prescribed
nonzero value at \emph{any one} given regular Coxeter reduction.
\item There
is a nonempty finite set of elliptic tame parameters with trivial full Weyl
stabilizer on inertia. Their inertia generators avoid the given character
equations \(\lambda=1\), in every Weyl frame. These are precisely the
Fargues--Scholze parameters of the irreducible representations \(\pi\) with
\({\rm tr}\,\pi(f)\ne0\). In each such fiber there is exactly one irreducible
representation for each conjugacy class of hyperspecial subgroups, and within
that fiber the trace of \(f\) is the same nonzero number on every member. For
any one Whittaker datum exactly one has a Whittaker line and each is selected
by some datum.
\item At a
completely split cycle of any length one can realize \(f\) by ordered
convolution of a sum of tensors. Each tensor has a cuspidal factor. Every point
in its support has regular elliptic product with invariant belonging to the
invariant image of the original hyperspecial subgroup.
\end{enumerate}
\end{proposition}

For (1) a regular Coxeter reduction means a regular semisimple element in the
finite reductive quotient whose centralizer is a Coxeter torus. For (2) we use
the Fargues--Scholze parameter. In particular we may require a given positive
power of inertia to have trivial Weyl stabilizer and all the root eigenvalues
of inertia to be distinct and different from one. Different frequencies in (2)
may give different nonzero traces; the trace is constant only within one
fiber.

So the geometric property (1) and the spectral property (2) are realized by one
function at the same place. The function can be chosen after the regular
invariant to be detected has been fixed. No stability statement for the
characters of a local packet is needed. The construction starts from a
character \(\chi\) of a Coxeter torus \(A\) of the finite reductive quotient
\(H\) of a hyperspecial subgroup, chosen so that every frequency of a
trigonometric polynomial \(P S_\chi\) on \(A\) satisfies the conditions of (2)
(\S\ref{pi:coxeter-test-s1}); the single character \(\chi\) is only the
starting frequency. We expand \(P S_\chi\) into rational Weyl orbit sums
\(S_\eta\) with coefficients \(d_\eta\). Let
\(\varepsilon=(-1)^{\operatorname{rk}H-\operatorname{rk}A}\) be the common
Deligne--Lusztig sign, the ranks being those over the finite field. For
\(d_\eta\ne0\) the characters \(\varepsilon R_A^H(\eta)\) are irreducible
cuspidal characters \cite[Proposition 7.4 and Theorem 8.3]{piDL}. Inflate the
corresponding representations at each of the chosen hyperspecial types and
induce compactly; this gives the representations in (2)
(\S\ref{pi:coxeter-test-s2}).
Put \(\varphi=\sum_{[\eta]}d_\eta R_A^H(\eta)\). The inflations of
\(\overline\varphi\), extended by zero and summed over the chosen hyperspecial
types, give \(f\), and their orbital integrals give (1) and (3)
(\S\ref{pi:coxeter-test-s3}).

\subsubsection{A finite character with prescribed geometric and spectral
support}\label{pi:coxeter-test-s1}

Fix a hyperspecial model \(K\), with finite quotient \(H(\mathbb F_Q)\). Let \(A\) be the
rational points of a maximal torus of type \(w\) in the finite group, and
\(C=Z_W(w)\) its rational Weyl group. Put \(Y=X_*(T)\), the coroot lattice. In
the torus frame the characters of \(A\) identify with homomorphisms out of
\(Y/(Qw-1)Y\) to roots of unity of order prime to \(p\). This follows by
applying \(Qw-1\) to the split torus over the algebraic closure, or by writing
its kernel additively as \((Qw-1)^{-1}Y/Y\) in rational cocharacter
coordinates. Choose compatible roots of unity and a tame generator. Thus
\(\chi\) corresponds to \(s\) satisfying \(w(s)=s^Q\), with arithmetic
Frobenius. Use the same convention in \cite[(4.12)--(4.13), Theorems 4.1.6 and
4.3.7]{piEt}. A unit power in the choice of generator can be incorporated
in this identification.

Call a character allowed if it has all the required properties in (2), imposing
the equations in all frames, together with the desired power condition. All but
\(O(1/Q)\) of the characters are allowed. For the stabilizer condition after
power \(b\), exclude one nonzero character from \(b(a^*-1)Y\) for each \(1\ne
a\in W\), in every frame. For any fixed nonzero \(\lambda\in Y\), the order of
its restriction to the solution group is at least \((Q-1)/\|\lambda\|\). Use a
Weyl invariant norm with shortest lattice length one and take norms in
\(d\lambda=(Qw-1)y\) with \(y\ne0\). This proves the estimate, including for
any bounded number of \emph{translates} of the exceptional sets in the
character group.

On \(A\) form the \(C\)-invariant function
\[
P(a)=\prod_{\alpha>0}|1-\alpha(a)|^2
\]
using a multiplicative identification of prime-to-\(p\) torsion with complex
roots of unity. This is a trigonometric polynomial with a bounded number of
terms, and is positive precisely at the regular points. Given a regular
\(a_0\in A\), choose a character \(\chi\) for which
\[
S_\chi(a_0)=\sum_{c\in C}(c\chi)(a_0)\ne0
\quad\text{and every frequency of }\quad
h=P S_\chi
\quad\text{is allowed}.
\]
Indeed the second condition excludes only \(O(1/Q)\) by the translate estimate.
The mean square of the first sum over all \(\chi\) is at least \(|C|\) by
orthogonality and the maximum modulus is at most \(|C|\), so a proportion at
least \(1/|C|\) of the characters satisfies the first condition. Such regular
\(a_0\) exist for large \(Q\) by the same lattice estimate on \(A\) itself,
applied to the roots.

Expand \(h=\sum_{[\eta]} d_\eta S_\eta\) using \(C\)-orbits of allowed
characters. The orbits are free. The coefficient on the orbit of \(\chi\) is
nonzero since the scalar product with \(S_\chi\) is the positive average of
\(P|S_\chi|^2\). Put
\[
\varphi=\sum_{[\eta]} d_\eta R_A^H(\eta).
\]
Here and below discard zero coefficients. By \cite[Theorems 4.2, 6.8 and 8.3, Corollaries 5.18 and 6.3]{piDL} these
are distinct irreducible cuspidal characters up to the common sign, and
\(\varphi\) restricts to \(h\) on the regular part of \(A\). In fact
\(\varphi\) vanishes everywhere else up to conjugacy. The squared norm is
\(\sum |d_\eta|^2\), and already on those classes its contribution is
\[
\frac1{|C|\,|A|}\sum_{a\in A_{\rm reg}}|h(a)|^2
=\frac1{|C|\,|A|}\sum_{a\in A}|h(a)|^2
=\sum |d_\eta|^2.
\]
We used that the centralizer of a regular torus element is the torus for a
simply connected semisimple group, and that rational conjugacies in its
rational points are exactly the rational normalizer orbits. This calculation
avoids imposing conditions on nonregular Green functions. Use the complex
conjugate of \(\varphi\) for convolution so the detected characters are \(\eta\).

\subsubsection{The local representations and their Whittaker lines}\label{pi:coxeter-test-s2}

Write \(P^\vee\) for the coweight lattice. A character in this sum has inertia
\(s\) with \(W_s=1\), so its centralizer in the adjoint dual is the torus. The
Frobenius position is uniquely \(w\) in the chosen frame. Its lift is unique up
to torus conjugacy since \(1-w\) is an isogeny. Hence this finite type
determines a unique semisimple parameter of finite centralizer. Two such
characters yield the same parameter only on the same \(C\)-orbit. Indeed a
change taking one \(s\) to the other must commute with the unique Weyl
element giving the Frobenius position. Thus such a semisimple parameter is
determined by its restriction to inertia. To identify the parameters of
depth-zero representations below we therefore need only the comparison of
that restriction with the Deligne--Lusztig series of the finite type, which is
used in the same way for unramified semisimple parameters
(\S\ref{pi:tame-depth-s4}): \cite[Theorems 4.1.6 and 4.3.7]{piEt} and
\cite[Theorem C]{iiaLHold}.

Every irreducible representation with this parameter is supercuspidal by compatibility with
normalized induction. By the depth theorem, Theorem~\ref{pi:tame-depth-result1},
and its consequence \eqref{pi:tame-depth-type} on cuspidal types, choose a
finite cuspidal type at a facet in the apartment. By the finite inertia
identification, a rational torus pair contributing to that finite type has
inertial class in the ambient orbit of \(s\). Align it with \(s\) using \(W\). The
finite Weyl group at the translated point \(x\) must then contain \(w\). For
the split simply connected group this group consists of linear parts of the
affine Weyl stabilizer. Thus
\[
(1-w)x\in Y,\qquad (1-w)P^\vee=Y .
\]
For the equality order the simple reflections as in the Coxeter word. Images of
the fundamental coweights are successive simple coroots changed by earlier
reflections, a triangular integral basis. It follows that \(x\in P^\vee\), so
the facet is a hyperspecial vertex. At such a point a finite pair is unique up
to the finite Weyl group, and the finite character is the unique signed
irreducible above.

There is one compact induction per hyperspecial type \(x\in P^\vee/Y\). Indeed
different vertices cannot intertwine their inflated cuspidals. Place two
distinct vertices in a common apartment. In the first quotient the roots
increasing toward the second generate a proper parabolic radical whose lifts
lie in the second pro-unipotent subgroup. At a single vertex the stabilizer
equals the parahoric and intertwining is computed on the finite group. In particular the
inducing type occurs once in its compact induction. Any nonzero submodule has,
after translation, a nonzero evaluation at the inducing vertex. Projecting to
that type gives the full inducing copy and hence the whole induction. Compact
support of coefficients gives supercuspidality. The calculation of inertia then
shows that every such induction has the claimed parameter. Translations by
\(P^\vee\) are available through the adjoint torus, and the affine Weyl action
on types has exactly the indicated quotient, since \(W\) acts trivially modulo
\(Y\).

In fixed simple-root coordinates let \(m_\alpha\) be the integer such that the
corresponding additive character first becomes trivial on
\(t^{m_\alpha}\mathbb F_Q[[t]]\). A contributing vertex \(y\) in Whittaker Mackey
restriction must satisfy \(1-\alpha(y)=m_\alpha\) for every simple root. Indeed
the root level is \(-\alpha(y)\) and its strict level is one higher. The strict
character must vanish and the finite simple character must be nontrivial by
cuspidality. The double cosets \(U(F)\backslash G(F)/K_x\) correspond to the
translates \(y\in x+Y\) by Iwasawa at \(x\). So exactly one vertex across all
types contributes. There the finite functional has dimension one by
\cite[Theorem 1.6]{piDu}, since the signed character is irreducible. Every type
is selected by some choice of these integers. This proves the datum assertions,
even when the center is inseparable.

\subsubsection{The individual integrals}\label{pi:coxeter-test-s3}

Let \(f_0\) be the inflation of \(\overline\varphi\) to \(K\), extended by
zero. Choose one translation by the adjoint torus for each type, including the
identity, and let \(f=\sum_x f_x\) be the sum of the translates. Each summand
is a linear combination of compact matrix coefficients by the construction of
the inductions. All the indicated hyperspecial volumes agree, for example by
the root-coordinate Jacobian of the adjoint torus. By the intertwining
calculation the trace of \(f\) on the induction at any one vertex is the same
nonzero number \(\varepsilon\overline{d_\eta}\) for its character \(\eta\). On
any other irreducible representation it is zero, since a detected finite type
already determines its irreducible compact induction.

If \(g\) occurs in the support of \(f_0\), it has regular reduction in a
Coxeter torus. Its centralizer is an unramified elliptic torus \(T_g\) of that
type. For example lift the residue torus and its element in the constant model.
Conjugation of the torus near that lift is smooth by the unit root differences,
which lifts the conjugation by Hensel. The only fixed point of \(g\) in the
building is the hyperspecial vertex. Another fixed point would give a fixed
direction and hence a proper parabolic of the residue group containing the
elliptic regular reduction. Here the local group acts type preservingly. The
same applies to the translated elements.

There are exactly \(|P^\vee/Y|\) rational conjugacy classes in this stable class.
Indeed, by the rational-class description of \S\ref{pi:cyclic-pairs-s1}, which
uses simply connected local \(H^1\)-vanishing, they are parametrized by
\(H^1(F,T_g)\). Let \(E/F\) be the unramified extension of degree the order of
\(w\); it splits \(T_g\), so \(H^1(F,T_g)=H^1(\operatorname{Gal}(E/F),T_g(E))\)
by Hilbert's Theorem 90 over \(E\). The uniformizer of \(F\) splits
\(T_g(E)\) equivariantly as \(Y\oplus T_g(\mathcal O_E)\), with Frobenius acting
on \(Y\) through \(w\). The unit part has trivial first cohomology: a class there
gives a torsor under the smooth integral model of \(T_g\), which has a point
over the residue field by Lang's theorem and hence an integral point by smooth
lifting. The norm of the cyclic group is zero on \(Y\), since \(w\) is elliptic.
Hence
\[
|H^1(F,T_g)|=|Y/(1-w)Y|=|P^\vee/Y|.
\]
For the last equality use \(1-w\) on the two lattices. The adjoint translates
above are stably conjugate, since the adjoint elements lift over the algebraic
closure and the centralizer is smooth. They are pairwise nonconjugate over
\(F\) by their different fixed vertex types. Thus they exhaust the rational classes, with
\emph{no} lifting assertion on local points of a central covering map. At \(g\)
only the vertex of \(K\) contributes and the conjugators giving an element of
that support are exactly \(K\). The orbital integral is \(\overline{h(\bar
g)}\) using an ordering in \(A\). The identical calculation at every translate
gives the identical result. Any stable class missing the supports has all
integrals zero. A common rescaling gives the prescribed nonzero value.

For a split cycle use, for each \(x\), the tensor with \(f_x\) in one slot and
in every other slot the probability unit of \(K_x^+\) at \emph{that same}
vertex. These units leave \(f_x\) unchanged under convolution. The product at
every point of the support still lies in the support of \(f_x\) because its
reduction is unchanged. Its invariant belongs to the invariant image of \(K\)
by adjoint conjugation. This proves Proposition~\ref{pi:coxeter-test-result1}.

\subsubsection{Removing the auxiliary place}\label{pi:coxeter-test-s4}

The following argument removes the function \(f\) at the auxiliary place. It
applies to a pair of cuspidal sums whose local parameter at the split place is
one of the parameters of (2), for which three facts hold: a global comparison of
traces for cyclic base change, with \(f\) at the split place and matching
functions at the other places where the functions vary; the comparison of torus
germs at those other places; and the constancy of the dimensions of the
Whittaker spaces and of the cyclic traces on the tuples of local components of
the lower field, the split place included. These facts are established in the
proof of Corollary~\ref{pi:cyclic-pairs-result3}, where the argument is used. In a cuspidal sum with
the local data prescribed at the finite set of places, insert the Whittaker
functor at all the other places of that set. The evaluation with \(f\)
at the split place is
\[
|P^\vee/Y|\,\varepsilon\overline{d_\eta}
\ \times\ \text{the Whittaker dimension of the whole tuple}
\]
before the common rescaling, with \(\varepsilon\) the Deligne--Lusztig sign.
Indeed, evaluate each irreducible representation there by the Whittaker datum
that selects it. On the cyclic sum
only diagonal isotypes at this split cycle contribute. Separate the
permutation action on the copies, leaving the residual operator on the
multiplicity space. The trace with the inserted tensor is the trace of its
ordered convolution and hence gives exactly the same multiplier on the full
Whittaker trace. The permutation on a tensor of identical Whittaker lines has
trace one. Therefore the multiplier cancels.
\space
\subsection{Potential automorphy with prescribed completions}\label{pi:marked-tower}

This subsection proves a potential automorphy theorem with prescribed
completions (Theorem~\ref{pi:marked-tower-result1}). For a Galois
representation \(r\) with Zariski dense image it constructs a finite Galois
extension \(B/K\), completely split at the prescribed places, followed over
\(BK_1\) by a tower of liftable cyclic extensions on whose top field \(r\)
becomes everywhere unramified and automorphic. It is \(B/K\) that preserves
the prescribed completions; the cyclic tower may change them, and in general
must, since nontrivial inertia at a prescribed place cannot be cleared by
steps that split there. The central lift in this construction is made on a
proper curve. Proposition~\ref{pi:marked-tower-result2} constructs the
initial global parameter, independently of any occurrence statement.

For the descent in \S\ref{pi:split-descent} we use that proposition, a
different preliminary tower, and the congruence and bottom-change arguments
of \S\S\ref{pi:marked-tower-s3}--\ref{pi:marked-tower-s5}.

\subsubsection{Statement}\label{pi:marked-tower-s1}

Let \(K\) be a global function field of any characteristic \(p\), \(K_1/K\)
finite separable, \(\widehat G\) a simple adjoint group over \(\overline{\mathbb
Q}_\ell\), \(\ell\ne p\), and \(G\) its split dual over \(K_1\). Suppose
\[
r:\Gamma_{K_1}\longrightarrow \widehat G(\overline{\mathbb Q}_\ell)
\]
is continuous with Zariski dense image, finite inertia everywhere, unramified
away from places over a finite nonempty set \(S\) of places of \(K\). Fix any
positive integer \(m\), and write
\(m=p^{v_p(m)}m_{p'}\) with \(m_{p'}\) prime to \(p\). A degree \(d\)
cyclic step is called liftable here if its defining character to \(\mathbb
Z/d\) lifts along \(\mathbb Z/(dm)\to\mathbb Z/d\), without a surjectivity
requirement on the lift.

\begin{theorem}\label{pi:marked-tower-result1}
There are a finite enlargement \(S^+\supset S\), a finite Galois extension
\(B/K\) completely split over \(S^+\) and disjoint from the normal closure of
\(K_1/K\), and a tower
\[
B K_1=L_1\subset\cdots\subset L_a=M
\]
of liftable cyclic steps such that all ramification of the steps and specified
lifts is above \(S^+\). The restriction \(r_M\) is everywhere unramified and
has a matching cuspidal hyperspecial automorphic representation on \(G(\mathbb
A_M)\). At all places of \(M\) above \(S^+\) the semisimple Frobenius values in
\(\widehat G\), and every positive power of each, have connected centralizer. All
prescribed completions of \(K\) occur unchanged on \(B\). The tower need not be
Galois over \(BK_1\).
\end{theorem}

The proof uses the automorphy theorems and compatible systems of
\cite{piBHKT}.

\subsubsection{Preliminary steps over \(K_1\)}\label{pi:marked-tower-s2}

For each ramified place choose a finite local Galois extension such that the
kernel of the associated finite quotient meets inertia inside the kernel of
\(r\). This is possible since the kernel of \(r\) on inertia is open, using a basis of normal
open subgroups of the decomposition group. The chosen Galois groups are
solvable by the wild, tame and residue filtrations. A constant extension first
supplies \(\mu_{dm_{p'}}\) for each prime \(d\ne p\) dividing their orders.
Every constant extension has a lift by the degree map.

At any stage follow the outstanding local extensions by compositum. For one
original place with a nontrivial outstanding group take a quotient of prime
order \(d\), prescribing that extension at each current place above it, and
splitting at all the other original places concerned. Completions over the
chosen place are isomorphic by induction, beginning with the constant
extension. Prescribe corresponding data at all its copies. The following global
step realizes the conditions.

\begin{itemize}
\item If
\(d\ne p\), approximate the local Kummer elements simultaneously. The subgroup
of \(d\)-th powers is open. The \(dm_{p'}\)-th root of the resulting element
gives the prime-to-\(p\) part of the lift with compatible cyclic generators.
Use zero in the \(p\)-part.
\item If
\(d=p\), approximate Artin--Schreier elements, using that the maximal ideal is
in the image of \(x^p-x\) by Hensel. Successive lifts of the degree-\(p\)
character to \(\mathbb Z/p^{1+v_p(m)}\) exist since \(H^2(\Gamma,\mathbb
Z/p)=0\) for the current function field. This follows by the Artin--Schreier
sequence and additive normal bases on finite Galois extensions. Use zero on the
other parts.
\end{itemize}

The step has full degree by the nonsplit local condition. The outstanding order
falls by \(d\) at the chosen original place. No other original order increases,
and unramified restrictions stay unramified. This terminates with \(r\)
everywhere unramified. All new branch points of steps and lifts can be added to
the prescribed set afterward.

\paragraph{Unramified central lift.}

We record the argument for any finite central isogeny \(\widetilde{\widehat G}\to \widehat G\)
with connected source. After \emph{only constant extensions and at most one
geometrically connected unramified cyclic step} with unramified character lift,
the unramified system lifts to an everywhere unramified system in \(\widetilde{\widehat G}\). Its image is Zariski dense. Here the source used will be simply connected.

Let \(X\) be the complete smooth curve over the exact constants at this stage,
and \(A\) the kernel of the coefficient isogeny on points, a finite constant
abelian group.
The obstruction is a class in \(H^2_{\mathrm{cont}}(\pi_1 X,A)\). Indeed the
coefficient isogeny has local analytic sections near every point and a compact
profinite image admits a continuous choice by a finite clopen partition. The
resulting continuous central cocycle is a coboundary exactly when the
homomorphism lifts continuously. All groups here are over the
\emph{coefficient} field for this formation, including when \(p\mid |A|\).

On \(\bar X\) use the injection
\[
H^2_{\mathrm{cont}}(\pi_1\bar X,A)\hookrightarrow
H^2_{\mathrm{et}}(\bar X,A).
\]
For a proof take the five-term sequence of each connected finite Galois cover,
then pass to the limit over covers. The term in degree one of the covers
vanishes in the limit since every \(A\)-torsor is trivialized by a further
cover. The same proof applies to the covers below. The \(p\)-part of the right
side is zero. For \(\mathbb Z/p\) use Artin--Schreier, \(H^2(\mathcal O)=0\)
and surjectivity of \(F-1\) on \(H^1(\mathcal O)\). This additive polynomial
map has derivative \(-1\), hence open image and therefore is onto the connected
vector group. Induct on the exponent. On the prime-to-\(p\) part, identify
the constant coefficients of each cyclic summand, of order prime to \(p\),
with the group of roots of unity of that order on \(\bar X\). Pullback along a
finite cover multiplies
\(H^2\) by its degree, since the Kummer class of a line bundle of degree one
is a generator and pullback multiplies degrees by the degree of the cover
\cite[Tags 03RQ and 0AMB]{piSt}.

Write \(n=\exp(A_{p'})\). If \(n>1\), the geometric curve has a cyclic étale
character of order \(n m_{p'}\). In fact its genus is positive, since otherwise
the unramified image would be procyclic. Now use \(H^1(\bar X,\mathbb
Z/N)=(\mathbb Z/N)^{2g}\) for \(N=n m_{p'}\), by Kummer and the prime-to-\(p\)
torsion of its Jacobian. Make the character invariant by a finite constant
extension, then extend it to the arithmetic fundamental group by the
cohomological dimension one of the procyclic constant group. Reduce to order
\(n\), keeping the full character and zero on the \(p\)-part for the lift. The
resulting cyclic cover is geometrically connected of degree \(n\). Over it the
geometric obstruction vanishes. For \(n=1\) this was already true.

One last constant extension kills the remaining arithmetic obstruction.
Explicitly a continuous trivializing cochain on the closed geometric subgroup
factors through a finite quotient induced from the arithmetic group, after
refining a finite quotient also carrying the cocycle. Restrict the arithmetic
group to the inverse image of the geometric image in that quotient. This is a
constant extension and the same finite cochain trivializes the restricted
cocycle. Thus the lift is defined on a proper curve and unramified at every
place. The closure of its image has full dimension by finiteness of the isogeny
and density below, hence is the entire connected group. Density of the original
system persists under all finite extensions by connectedness as well.

\paragraph{Final adjustment at the places of \(S\).}

Now enlarge \(S\) to \(S^+\) by the projections of every branch point of a step
or of its specified lift. At every place above this set let \(g\) be the
semisimple part of the projected Frobenius. The closure of its powers is
diagonalizable with a finite group of components. A power divisible by the
order of this group generates the identity torus densely, as does each positive
power of that power. Its centralizer is the Levi centralizing this torus.
Choose one constant degree divisible, at each place, by the place degree over
the current constants times the required order. The local residue degree in a
constant extension of degree \(a\) at a place of degree \(b\) is
\(a/\gcd(a,b)\), so this achieves the desired condition simultaneously.
Subsequent extensions preserve it. Call the field just reached \(L\) and the
simply connected lift \(\widetilde r\).

\subsubsection{The two congruences}\label{pi:marked-tower-s3}

Use the following part of \cite[proof of Theorem 11.4, pp.~62--63]{piBHKT},
prior to choosing their final extension. We detail the
conditions required under our change of that extension.

\begin{itemize}
\item By
\cite[Theorem 6.5]{piBHKT} take the everywhere unramified compatible system through
\(\widetilde r\) on \(L\). Take a second such dense system \(R\) on a second
smooth complete curve \(Y\) over the same constants by \cite[Proposition 9.5]{piBHKT}. Use
\cite[Proposition 6.6]{piBHKT} and the prime choices in that proof for the two systems. In
particular take distinct sufficiently large split coefficient primes
\(\ell_0,\ell_1\) with full residual images \(\widetilde{\widehat G}(\mathbb
F_{\ell_i})\), perfect and with no common nontrivial quotient. Use their
auxiliary prime \(t>|W|\), \(\ell_1>t\), and constant extension \(L_0/L\) so
the new cardinality has order the Coxeter number \(h\) modulo \(t\), \(\ell_1\)
splits in the coefficient field with \(\mu_t\) adjoined, and the degree for
adjoining \(\mu_{\ell_1}\) to the new constants is prime to \(h\). The
auxiliary prime can exclude the finitely many primes ramified in the original
coefficient field and dividing \(h\), so its cyclotomic condition does not
constrain the required congruences at primes dividing \(h\). These choices use
no lower bound on the original constants.
\item Use
\cite[Lemma 10.12]{piBHKT} on \(L_0\) for their Coxeter system \(\phi\).
Choose its Kummer element of valuation one at a new place and a local \(t\)-th
power at every place over \(S^+\), by approximation. Thus \(\phi\) is
unramified at every protected place. Reduction at \(\ell_1\) is faithful on the
finite image. Indeed the order divides \(t\) times the order of a Tits lift of
the Coxeter element, which divides \(2h\), and \(\ell_1\) is prime to these
orders. The kernel of reduction on the integral group is pro-\(\ell_1\).
\item Over
the constants of \(L_0\) compare the two pairs in the product of those finite
groups,
\[
\Phi=(\overline{\widetilde r}_{\ell_0},\bar\phi_{\ell_1}),
\qquad
\Xi=(\bar R_{\ell_0},\bar R_{\ell_1}).
\]
The second is onto even geometrically by Goursat and perfection. The first is a
representation of the Galois group of the field and may be ramified away from
the protected set. Its \(\ell_0\) projection remains full by perfection. Form
the twist \(Z/L_0\) of the finite étale cover of \(Y\) defined by \(\Xi\),
using \(\Phi\) as in \cite[\S9, Lemma 9.1]{piBHKT}. It is a smooth
geometrically connected \emph{curve}, finite étale over \(Y_{L_0}\). This
follows by undoing the twist over a separable closure. At every place over
\(S^+\) it has good geometrically connected reduction, since the finite
twisting torsor there is unramified. This construction over a field does not
require the first torsor to extend over the entire base curve.
\end{itemize}

Choose an extra constant extension \(L_*/L_0\) of large prime degree prime to
the finite image orders of \(\Phi,\phi\) and to all residue degrees of places
over \(S^+\). It preserves the residual images and the adjoint Coxeter
extension stays disjoint. At each protected completion the residue field now
grows by this prime degree, so \(Z\) has points at all such completions by the
Weil bound and smooth lifting. The degree for adjoining \(\mu_{\ell_1}\) still
divides the former one. This extra step comes \emph{after} fixing both
congruences.

\subsubsection{Changing the bottom field}\label{pi:marked-tower-s4}

Let \(D/K\) be finite Galois containing the normal closures over \(K\) of
\(L_*\), the fields of \(\Phi,\phi\) and the earlier character lifts. Consider
the smooth geometrically integral variety
\[
\operatorname{Res}_{L_*/K}(Z_{L_*}).
\]
After geometric base change it is a finite product of the conjugate curves. At
each place of \(S^+\) it has a point, since the local condition is the product over
\emph{all} completions of \(L_*\) there. Add large unramified places of \(K\)
realizing every conjugacy class of \(\mathrm{Gal}(D/K)\), using Chebotarev in
the allowed degrees. Add two large places of coprime degrees with no class
condition. All of these have local points by good reduction and the Weil
bounds.

Apply \cite[Theorem
1.3 and Remark 1.5]{piMB} to this variety. Spread out over a small enough
nonempty affine open for a surjective integral model, deleting the indicated
places and at least one further place to make the datum incomplete. Use the
ground completions themselves and the full local point sets at the indicated
places. This gives a finite extension completely split there with a point. It
is separable by splitting at one place. Take its Galois closure \(B/K\), which
remains completely split there. Thus \(B\cap D=K\), since a quotient killing
all chosen Frobenius classes is trivial. The extra pair of degrees ensures no
change of constants in \(B\).

Now \(B\otimes_K L_*=M=BL_*\) is a field and the point gives
\(Z(M)\ne\varnothing\). Base change of the preliminary tower and both last
constant steps gives the stated cyclic tower with unchanged degrees by
disjointness. Pull back all specified lifts. Étale morphisms are preserved by
base change, so ramification of \(B/K\) away from the protected set introduces
no extra branches \emph{in the tower over \(B\)}. By disjointness the images of
\(\Phi,\phi\) over \(L_*\) are retained on \(M\).

The point of \(Z\) trivializes the difference of the two finite torsors. Its
image in \(Y(M)\) is automatically nonconstant. Otherwise the pullback of
\(\Xi\) would have cyclic image, whereas the first projection of \(\Phi\) is
the full nonabelian finite group. Hence it gives a function field embedding
\(\beta\) and
\[
\overline{\widetilde r}_{\ell_0}|_M\sim\beta^*\bar R_{\ell_0},
\qquad
\bar\phi_{\ell_1}|_M\sim\beta^*\bar R_{\ell_1}.
\]
The right sides are unramified everywhere, as pullbacks along the induced
morphism of smooth complete curves. Faithful finite reduction thus makes
\(\phi|_M\) itself everywhere unramified. No further field extension is needed.

\subsubsection{Automorphy over \(M\)}\label{pi:marked-tower-s5}

We check the final use of \cite[\S8.4 and Corollary 8.21]{piBHKT} against
their argument \cite[p.~63]{piBHKT}.

\begin{enumerate}
\item The
hypotheses of \cite[Lemma 10.12]{piBHKT} hold for \(M/L_0\). The adjoint Coxeter extension is
disjoint by the degree of \(L_*/L_0\) and \(B\cap D=K\). Thus \(\phi|_M\)
occurs for the excursion algebra. After adjoining \(\mu_{\ell_1}\) its residual
adjoint image remains full. The quotient lost would be abelian of order
dividing a number prime to \(h\), while the abelianization of the adjoint
Coxeter image has order \(h\) by the nontrivial action on the cyclic subgroup
of prime order \(t\). Hence the Coxeter hypotheses of \cite[Proposition 10.10
and Corollary 10.8]{piBHKT} persist. As in \cite[proof of Theorem 11.4]{piBHKT} these give strong
irreducibility, trivial adjoint centralizer and abundance for \cite[\S8.4]{piBHKT}, and
\(\ell_1\nmid |W|\). The second congruence and \cite[Corollary 8.21]{piBHKT} give a spherical
cusp matching \(\beta^*R_{\ell_1}\).
\item Compatibility
transports these Satake values to \(\ell_0\). Density survives restriction
along the nonconstant map of curves, since the separable part has finite index
and purely inseparable extensions preserve absolute Galois groups. By
\cite[Lemma 8.8]{piBHKT} this yields excursion occurrence of \(\beta^*R_{\ell_0}\). Its
residual image is the full finite simply connected group, still so after
adjoining \(\mu_{\ell_0}\) by perfection. These are precisely the large-prime
full-image hypotheses used for the second application of \cite[Corollary 8.21]{piBHKT} in
\cite[Theorem 11.4]{piBHKT}. The first congruence therefore gives a spherical cusp for
\(\widetilde r_M\) by compatibility back to the original coefficient prime.
\end{enumerate}

These two applications take place on \(M\), without assuming base change of a
cusp on a smaller field. The automorphic group so far is \(G_{\mathrm{ad}}\).
By \cite[Proposition 11.2 and the proof of Theorem 11.1]{piBHKT}, the
corresponding spherical function has nonzero cuspidal pullback along \(G\to
G_{\mathrm{ad}}\), with the projected Satake values by compatibility of Satake
with this isogeny. They are those of \(r_M\). This finishes the proof of
Theorem~\ref{pi:marked-tower-result1}.

\subsubsection{The initial global parameter}\label{pi:marked-tower-s7}

We now construct the global Langlands parameter to which the construction
above is applied, allowing a disconnected diagram action; no trace identity is
used. The proof is a deformation argument with fixed diagram projection,
followed by a direct density argument for the adjoint group.

\begin{proposition}\label{pi:marked-tower-result2}
Let \(F=\mathbb F_q((u))\), \(\widehat G\) simple adjoint, \(\Omega\) a group of pinned
automorphisms equal to the specified local diagram image, and \(\tau:W_F\to
\widehat G\rtimes\Omega\) a continuous complex Weil parameter whose kernel meets inertia in
an open subgroup, with finite centralizer in \(\widehat G\). Here and below a Weil parameter
includes the specified map to the diagram group. There exist a global function
field \(K\) with constants \(\mathbb F_q\), a nonempty finite set \(S\) of places, an arbitrarily
large auxiliary coefficient prime \(\ell\), an identification of coefficient
fields, and a continuous
\[
r_0:\Gamma_K\to \widehat G(\overline{\mathbb Q}_\ell)\rtimes\Omega
\]
having the given localization on one or more unchanged copies of \(F\),
unramified outside \(S\) and with finite image on the decomposition groups at
\(S\). Its
projection cuts out a pinning field \(K_1\) and its restriction there is
Zariski dense in \(\widehat G\). The unramified semisimple values are pure of weight
zero and bounded under the complex identification. Additional finite-image
local prescriptions with finite centralizer at finitely many distinct places of
an initial curve are allowed, in particular two split Coxeter places of
sufficiently large degree. There can be several copies of each place.
\end{proposition}

\emph{Finite data.} A positive power of \(\tau(\mathrm{Frob})\) lies in \(\widehat G\),
centralizes the finite inertia image and commutes with the whole Weil image. It
therefore has finite order. Hence \(\tau\) has finite image and extends to the
Galois group. Its conjugacy class can be defined over a number field. In the
representation scheme of its finite image with assigned projection, the tangent
modulo infinitesimal \(\widehat G\)-conjugation is \(H^1\) with the adjoint action, zero
by averaging. The orbit is smooth of the full tangent dimension and open near
the given point. Algebraic points over \(\overline{\mathbb Q}\) are Zariski
dense after extension to \(\mathbb C\), giving the assertion. This argument
works simultaneously for the other finite prescriptions.

For two extra places one can take the rational curve over \(\mathbb F_q\) with a rational
target and two distinct closed points of sufficiently large degree. In the
absolute Weyl group let \(w\) be a Coxeter element. At either large residue
cardinality \(Q\) take \(s\) in the dual torus with \(w(s)=s^Q\) and trivial
Weyl stabilizer. Indeed these solutions form a group of order \(|\det(Q-w)|\),
prime to \(p\). For any \(a\ne1\) in the Weyl group choose
\(0\ne\lambda\in(a^*-1)X^*(T)\). The order of its restriction is at least
\((Q-1)/\|\lambda\|\) using a Weyl-invariant norm with minimum nonzero lattice
length one. This follows by writing \(d\lambda=(Q-w^*)y\) and taking norms. The
fraction fixed by \(a\) is at most \(\|\lambda\|/(Q-1)\). Avoid the finite
union. Map a tame generator to \(s\) and arithmetic Frobenius to a Tits lift of
\(w\), with trivial diagram. This has finite centralizer, since \(w\) is
elliptic. Explicitly \((1-w)\) takes the fundamental coweights to a triangular
basis in the coroot lattice by successive simple reflections. These conventions
use arithmetic Frobenius in the tame relation.

Choose \(\ell\ne p\) arbitrarily large split in the common field of definition,
avoiding the image orders and the primes of bad integral reduction. Write
\(a=\dim \widehat G\), and require \(\ell>a!+2\), very good reduction, and \(\ell>2a\).
On each local adjoint module \(U=\widehat{\mathfrak g}_{\mathbb F_\ell}\) with its local
action the fixed space is zero, by reduction of the characteristic-zero
assertion after excluding finitely many primes. Also exclude the prime divisors
of \(Q_v^{e_v}-1\) for the corresponding residue cardinality \(Q_v\) and finite
image order \(e_v\). Then \(H^1(F_v,U)=0\). For a direct check restrict to the
kernel of the finite prescription, with corresponding local field \(F'_v\). The
degree-one group there is
\(\operatorname{Hom}_{\mathrm{cont}}(\Gamma_{F'_v},U)\). Its inertia part
vanishes by the tame relation, since \(\ell\nmid |k_{F'_v}|-1\). Its unramified
part has invariant subspace \(U^{\Gamma_{F_v}}=0\) under the original quotient.
Inflation-restriction and averaging give the claim. Consequently any lift of a
prescribed reduction with the given projection is conjugate to the prescribed
integral lift. Conjugate inductively on successive powers of a uniformizer,
using that the difference at each stage is a cocycle, smoothness to lift each
correcting conjugation, and completeness. This uses the full local action, even
with wild diagram.

\emph{Residual globalization.} Use the finite constant group
\(H=\widehat G(\mathbb F_\ell)\rtimes\Omega\).
Take the free locus of its regular permutation space and the quotient by \(H\),
a smooth geometrically integral variety. Each local torsor is a pullback of its
finite étale cover at a local point. Indeed the twist of the permutation space
is a vector space and its free locus has a point over the infinite local field.
The prescription up to conjugacy holds in an open neighborhood by étaleness
and Hensel. Add further places prescribing an unramified Frobenius from every
conjugacy class of \(H\). Apply \cite[Theorem 1.3]{piMB} as above, completely splitting all
prescribed places with these local conditions at every copy. The resulting
residual map is surjective, since no proper subgroup meets every conjugacy
class. The latter follows by averaging the number of fixed cosets in a
nontrivial transitive action.

Remove unwanted ramification by a further finite extension split at all the
retained places. To do so prescribe splitting fields of separable polynomials
at the finitely many other ramified places containing the relevant local Galois
extensions, prescribing complete splitting at the retained ones. Equalize
degrees by distinct linear factors, approximate coefficients and take a global
splitting field. Hensel and Krasner ensure the required local splitting fields.
The detecting places preserve surjectivity. The rational target keeps the
constant field unchanged. Write \(K\) for this new ground field, \(S\) for all
copies of the original places of \(S\), \(K_1\) for the projection field, and
\(\Gamma=\Gamma_{K,S},\ \Gamma_1=\Gamma_{K_1,S_1}\) with \(S_1\) above \(S\).
The latter is the kernel of the diagram map on \(\Gamma\), by restriction of
finite étale covers of the opens. Local choices of places above \(S\) allow
conjugating the residual maps by any element of \(H\), by surjectivity. Fix the
identifications to have the prescribed projections and orient the local pinning
accordingly.

\emph{Finite deformation ring with a horizontal point.} On \(\Gamma_1\) the
residual group is \(\widehat G(\mathbb F_\ell)\). Its adjoint action is absolutely
irreducible. For instance a subspace invariant under each finite root group is
invariant under the entire algebraic root group by polynomial interpolation for
\(\ell\) larger than the fixed degrees of all adjoint root matrices. It is then
an ideal in the simple Lie algebra in sufficiently large characteristic. In
particular there are no invariants and the finite subgroup lies in no proper
parabolic, since otherwise the Lie algebra of that parabolic is invariant. In
choosing the auxiliary prime, impose also \(\ell>2(\dim\widehat{\mathfrak g}-1)\).
The adjoint representation has finite kernel, so this bound and the absolute
irreducibility just proved allow us to apply \cite[Theorem 5.14]{piBHKT}
over the split field \(K_1\): the deformation ring \(R_1\) for \(\widehat G\),
modulo strict conjugacy and unramified off \(S_1\), is finite over
\(\mathbb Z_\ell\).

The ring \(R\) for \(\Gamma\) with fixed projection is a quotient of \(R_1\).
Here is a functorial verification. For each \(\gamma\in\Gamma\), conjugate the
argument on \(\Gamma_1\) by \(\gamma^{-1}\), and conjugate the value by a lift
of the residual value of \(\gamma\) with the prescribed diagram. The resulting
operation on strict classes is independent of the lift and factors through
\(\Omega\). A fixed class gives, for its chosen representative, an intertwiner
at every \(\gamma\) reducing to that residual value. It is unique since the
centralizer in the kernel of reduction modulo the maximal ideal is trivial by induction on the maximal ideal
and vanishing of the Lie invariants on \(\Gamma_1\). The intertwiners are
therefore multiplicative, extend the representative and are continuous by
continuity on the open subgroup. Thus the fixed-point \emph{locus} represents
the lower functor. Its ring is the quotient by all differences with the finite
translates.

For clarity the dimension estimate does not follow from finiteness of this
quotient. Its tangent space is \(H^1(\Gamma,U)\), and a presentation needs at
most \(\dim H^2(\Gamma,U)\) relations, now with the global adjoint module. We
give details of the latter bound to avoid applying a connected-group lifting
theorem to the disconnected target. Take \(P=\mathbb
Z_\ell[[x_1,\ldots,x_g]]\to R\) minimal, with kernel \(I\) and maximal ideal
\(\mathfrak m\) in \(P\), \(g=\dim H^1\). Then \(I\subset(\ell)+\mathfrak
m^2\). Choose \(N\ge2\) large so \(I\cap\mathfrak m^N\subset\mathfrak m I\), by
Artin--Rees. The extension
\[
P/(\mathfrak m I+\mathfrak m^N)\longrightarrow P/(I+\mathfrak m^N)
\]
has kernel \(I/\mathfrak m I\). Lift the universal representation on the right
set-theoretically with unchanged projection using smoothness, choosing lifts on
its finite image. Multiplication defects give the continuous obstruction in
\(H^2(\Gamma,U)\otimes I/\mathfrak m I\). A nonzero functional killing it would
allow a lift over the pushout to that one-dimensional kernel by correcting the
defects by a cochain. The resulting ring map from \(R\) would send the
parameters to the canonical lifts up to elements killed by the maximal ideal.
Such changes leave the values of all relations unchanged because
\(I\subset(\ell)+\mathfrak m^2\) and coefficients are fixed. A relation with
nonzero value under the functional could not vanish, a contradiction. This
proves the bound.

The global Euler characteristic is zero as in \cite[Proposition
5.11]{piBHKT}, applicable to this finite module on the nonempty affine
open. Equivalently take geometric cohomology on the affine curve and the kernel
and cokernel of Frobenius minus one, of equal dimension in every degree. As
\(H^0=0\) this gives \(h^2=g\). Thus \(\dim R\ge1\). Since \(R\) is finite over
\(\mathbb Z_\ell\), it has a characteristic-zero point over a finite extension,
integral by finiteness. The local \(H^1\) calculation identifies its prescribed
localizations. No local conditions have been subtracted from the Euler
characteristic.

\emph{Density.} The adjoint representation of the lift on \(\Gamma_1\) remains
absolutely irreducible, by intersecting any invariant subspace over a finite
coefficient extension with a stable lattice and reducing the saturated
intersection. Hence the Lie algebra of its Zariski closure is zero or the whole
Lie algebra. We exclude the finite case directly, without applying
\cite[Proposition 6.7]{piBHKT} to an adjoint group.

If the image were finite, the kernel of reduction would be an \(\ell\)-group.
The inverse image \(P_0\) of a residual root group of order \(\ell\) would also
be an \(\ell\)-group. Its faithful adjoint representation in characteristic
zero has dimension \(a<\ell\), so is a sum of characters (degrees of
irreducibles of an \(\ell\)-group are powers of \(\ell\)). In particular
\(P_0\) is abelian. Lift a residual torus element scaling a simple root group
by a generator of \(\mathbb F_\ell^\times\), available since \(\widehat G\) is adjoint.
This lift normalizes \(P_0\) and permutes at most \(a\) characters separating
its points. Its \(a!\)-th power then acts trivially on \(P_0\), contradicting
the action of order \(\ell-1>a!\) on the quotient. Density follows.

Finally the adjoint local system on the pinning curve is irreducible with
trivial determinant. Linear purity \cite[Th\'eor\`eme VII.6(ii)]{Laff}
gives weight zero at every unramified point outside \(S\).
A positive Frobenius power at any lower good place is on this split curve.
Boundedness of its semisimple value follows in the faithful adjoint
representation and hence downstairs. At the places of \(S\) the values are finite.
This proves Proposition~\ref{pi:marked-tower-result2}.
\space
\subsection{Descent with a Coxeter place}\label{pi:split-descent}

\begin{theorem}\label{pi:split-descent-result1}
Let \(G/F\) be quasi-split simply connected absolutely simple over a local
function field of any characteristic. For every semisimple parameter with finite centralizer in the adjoint dual group
and every Whittaker datum, there is a generic supercuspidal representation,
generic for that datum, with that Fargues--Scholze parameter.
\end{theorem}

We use the published results on the Fargues--Scholze assignment and on automorphy
cited in \S\ref{pi:cyclic-pairs} and \S\ref{pi:marked-tower}, and the spherical
multiplicity bound of \S\ref{pi:spherical-line}, which rests on the restricted
geometric Langlands equivalence in characteristic zero. For each prescription
the spherical bound is used for only \emph{one} everywhere unramified Langlands
parameter with dense image, on the final split curve.

We choose the globalization and tower so as to avoid a general stabilized trace
formula. Use one Coxeter place whose inertial order is prime to the Weyl order.
Keep it split, preserving its parameter, through every preliminary step of
arbitrary degree. Use one unramified transition at that place, compared by a
previously constructed local pair. After that use only cyclic steps of order
prime to the Weyl order. Even the constant extension used for potential
automorphy can be chosen in the latter range. We prove the required trace
identity for that range directly. At the top of this tower
we allow disconnected centralizers of unramified values.

\subsubsection{Comparison of coprime levels on regular Borel norms}\label{pi:split-descent-s1}

Let \(K\) be a global function field, \(G/K\) split simply connected absolutely
simple, \(\widehat G\) its adjoint dual, \(W\) its Weyl group, \(m=|W|\). Let \(L/K\) be
cyclic of degree \(d\) prime to \(m\). Let \(r:\Gamma_K\to \widehat G(\overline{\mathbb
Q}_\ell)\) be continuous, dense, unramified outside a finite set \(S\) of places containing
all ramification of the extension, with bounded semisimple unramified values
under our complex identification. Consider, on both fields, the cuspidal sums with the local data prescribed at
the places above \(S\) and fixed hyperspecial levels elsewhere. Then
\eqref{pi:cyclic-pairs-W} of \S\ref{pi:cyclic-pairs} holds for every tuple of
local data at the places above \(S\).

By Corollary~\ref{pi:cyclic-pairs-result3} we need only compare projected traces on matching regular
Borel norms. We give details, since the argument must work also if the
\emph{field characteristic} divides \(m\). We will change the level to Iwahori
at only one place. Throughout, products at split cycles use the order of the
field action.

\paragraph{Rational correspondence.}

For a field extension \(E/F\) in this comparison let \(d'\mid d\) be its
degree, locally contracting any cycle of factors first. A regular semisimple
representative \(y_0\in G(F)\) of the invariant of the product exists by the
rationality statement of \S\ref{pi:cyclic-pairs-s1}. Write \(T=G_{y_0}\). This torus splits over a
Galois extension of degree dividing \(m\). In fact ordering it gives a
homomorphism to \(W\) because \(G\) is split. Thus \(H^1(F,T)\) and
\(H^1(E,T)\) are killed by \(m\), by restriction, Hilbert 90 and corestriction.
Consequently
\[
H^1(F,T)\xrightarrow{\sim}H^1(E,T)^{\operatorname{Gal}(E/F)}
\]
by the two transfer identities and coprimality. With ambient simply connected
vanishing this identifies the class of the cyclic product over \(E\), which is
invariant, with a unique rational conjugacy class \(y\) over \(F\). After
conjugating the product to \(y\), the twisting element lies in \(G_y(E)\). Two
such solutions differ by a twisted torus coboundary by injectivity above and
inflation-restriction. Thus twisted classes correspond bijectively to rational
conjugacy classes that are norms \emph{in their own centralizer torus},
preserving the centralizer and its measure. The correspondence commutes
with localization, including split products.

If \(y\) is a local norm in that torus everywhere, pass to a Galois splitting
field of degree \(b\mid m\), disjoint from \(L\). There it is a global norm by
the cyclic norm theorem on each split coordinate. For example the obstruction
in degree two of the cyclic group on the multiplicative group embeds in the
Brauer group by Hilbert 90, and the everywhere trivial Brauer class is zero by
\cite[Theorem 5.2]{piDHt} for \(\mathbb G_m\). Taking the torus norm back shows
that \(y^b\) is a norm. So is \(y^d\), by the diagonal. Bézout gives the
required norm for \(y\).

\paragraph{The unramified unit on individual classes.}

At an unramified place use \(\breve F\) the completed maximal unramified
extension and \(\Phi\) an unramified topological generator inducing the given
generator of \({\rm Gal}(E/F)\). Use hyperspecial volume one. Lang's equation is soluble in
\(\breve K=G(\mathcal O_{\breve F})\) for \(\Phi,\Phi^{d'}\), by the
finite-level argument in cyclic comparison (\S\ref{pi:cyclic-pairs}) and smooth
lifting. In detail, after solving at one level, take any lift of the solution
to the next level. The discrepancy lies in the vector group that is the kernel
of reduction, and we correct it by the additive Lang equation there (or by its
translate under the given solution); this is possible because the residue
generator is a topological generator over the corresponding finite field, as in
\S\ref{pi:cyclic-pairs-s1}. Iteration and completeness give a compatible
solution. For a fixed coset \(g\breve K\) the cocycle
\(g^{-1}\Phi(g)\in\breve K\) is then removed by right multiplication in
\(\breve K\), and likewise for \(\Phi^{d'}\). Consequently fixed cosets in \(G(\breve F)/\breve K\) for either
operator are the cosets of the corresponding groups of rational points. If \(\delta\) is integral
write
\[
\delta=g\Phi(g)^{-1},\qquad y'=\Phi^{d'}(g)^{-1}g\in G(\mathcal O_F),
\qquad N\delta=gy'g^{-1},\qquad g\in\breve K.
\]
Conversely solve for \(g\) for any integral \(y'\). Multiplication by \(g\)
identifies the cosets fixed by \(y',\Phi\) with the cosets fixed by
\(\delta\Phi,\Phi^{d'}\), and conjugation by \(g\) identifies their acting
centralizers. Counting modulo the centralizers with reciprocal stabilizer
volumes gives equality of the unit orbital integrals. Quotient before counting
if the torus is noncompact.

The element \(y'\) may initially lie in the wrong rational class. Choose
\(u\) with \(d'u\equiv1\bmod m\). Let \(T'=G_{y'}\). Solve
\[
\Phi(h)=h(y')^{-u}\quad(h\in\breve K),\qquad
\Phi^{d'}(z)=z(y')^{d'u-1}\quad(z\in T'(\breve F)).
\]
For the latter take a splitting field of degree \(e\mid m\). In the restriction
of scalars of its split torus the image of \(y'\) is bounded, hence lies in the
integral unit model. This model is smooth with connected geometric special
fiber, since over the residue closure it is a product of tori extended by
successive additive unit groups. Solve Lang's equation for the power
\((d'u-1)/e\) there and take the torus norm. This works also for wildly
ramified splitting fields. Then \(y=hy'h^{-1}\in G(\mathcal O_F)\) is conjugate
to \(N\delta\) by \(g(hz)^{-1}\in G(E)\). The required torus transport is
unchanged since \(z\) centralizes the torus. Multiplication by \(h\) identifies
the rational cosets fixed by \(y'\) with those fixed by \(y\), as the
discrepancy is a power of \(y'\). Their orbital integrals agree.
Starting instead with integral \(y\), solve \(\Phi(h^{-1})=h^{-1}y^u\) first to
reverse this construction. This proves matching on \emph{individual} rational
classes with zero on missing norms.

\paragraph{Isolating at fixed levels.}

At the places of \(S\) take small matching regular functions in the charts of
regular Borel norms. They
match individually since the Borel torus is split. Choose one additional place
\(x\) split in \(L\) at which the Satake parameter is regular with trivial Weyl
stabilizer, by density and Chebotarev. Use Iwahori level at \(x\) and its
copies from the outset. At all other places outside \(S\) the levels remain hyperspecial. At the
target values the unitary unramified principal series at \(x\) is irreducible
by Jacquet adjunction and the geometric lemma. Any irreducible representation there in the
given cuspidal family with Iwahori invariants is that principal series by
the Iwahori argument for unramified semisimple parameters (\S\ref{pi:tame-depth}) and
local-global compatibility, since the Hecke eigensystem away from \(x\)
determines the whole Langlands parameter, by density. Its hyperspecial dimension is one and Iwahori dimension
\(|W|\).

At these fixed levels there is a finite polynomial of spherical operators at
completely split places away from \(x\) and \(S\), with diagonal
substitution below, cutting the entire \(L^2\) level spaces to the target
cuspidal sums. Here are the details. Use \cite[Theorems 3.2--3.3 and
Corollary 3.4]{piCX} for spectral decomposition by pseudo-Eisenstein
series and finiteness of cuspidal supports at fixed level up to degree twists.
At a fixed level the compact adelic center here contributes only finitely many
central characters. For the split Levis normalize on a free central degree
lattice by twisting to finite order. Evaluation of the full complex degree
twists of each support at finitely many split places is a translate of a
subtorus before finite Weyl quotient, hence gives a closed subset after
quotient. This applies also to the diagonal substitution for \(K\).

No proper support can give the desired values at all available split places.
Otherwise embed the Langlands parameter of the Levi cusp form with normalized central
character into \(\widehat G\), using \cite{VL} and normalized Satake. A hypothetical
complex degree twist giving equality extends as an \(\ell\)-adic continuous
central twist of this parameter. Indeed at any one split place the eigenvalues
before and after the twist are \(\ell\)-adic units by compactness, in a
faithful representation. The weights on the central torus separate its points
and the degree evaluation has full rank there. Hence the bases of the effective
degree characters are units and their powers extend continuously to
\(\widehat{\mathbb Z}\). By Chebotarev on \(\Gamma_L\), testing all lifts, the
two parameters in that linear representation then have identical
semisimplifications. This is impossible by density: the Levi image closure has
smaller dimension and passage to the graded of a composition flag cannot
increase that dimension. If each finite set of places allowed some twist, the
closed conditions on the twist torus would have a simultaneous solution by
Noetherianity. Thus finitely many places suffice. Unwanted cuspidal families
are separated by the same density argument.
Interpolate on the joint upper Satake variety to obtain a polynomial equal to
one at the target and zero on the finitely many unwanted closed loci, including
the lower loci by diagonal substitution.

The polynomial kills the proper pseudo-Eisenstein spaces because one may apply
the convolution on the inducing sections before summation, or on every Mellin
transform on the positive convergence contour. The spherical sections there are
acted on by the scalars just annihilated for \emph{all} degree twists. Level
projection commutes with that construction and the bounded operator kills their
closures. This handles the residual spectrum too. The image is therefore finite
rank inside the convenient fixed-level cusp space, even if a target is missing.
No assumption of cuspidal base change enters.

\paragraph{A single translating place.}

In the Iwahori algebra at \(x\) let \(U\) be the double coset of a translation
by a strictly dominant integral cocharacter \(\lambda\), using volume one for
the Iwahori normalization in this algebra. Choose \(\lambda\) off the finitely
many hyperplanes of the determinant characters of radicals of \emph{all} proper
parabolics containing the torus. Put \(U^j\) in one slot upstairs and the
Iwahori unit in all other slots, and \(U^j\) downstairs. Contraction of the
split cycle and the other split spherical polynomial terms gives individual
matching. The powers are supported on the coset of \(j\lambda\) by length
additivity and are invertible in this corner by the Iwahori--Matsumoto
relations \cite[Theorem 2.1, p.~4]{piVig}.

Every element of the translating coset for \(j>0\) is conjugate to
\(\lambda(\varpi)^j\) times a torus unit. In fact write a representative up to
conjugacy as \(i t\) with \(i=u_+a u_-\) in positive, torus and negative
Iwahori factors. Conjugate past \(u_+\) and rewrite as \(a
t(t^{-1}u_-t)(tu_+t^{-1})\). The root factors have gained one level. Move their
product around to the left, refactor and repeat. Starting at the first positive
depth the root factors and successive torus corrections stay at that depth by
the integral big cell, with the next root factors one deeper. The successive
conjugators converge. Thus the product is regular split at \(x\).

All contributing global regular tori are anisotropic for sufficiently large
\(j\). A nonzero rational split direction would give a proper parabolic whose
radical determinant on the untwisted representative is rational over the base
field. This applies also to the twisted side via the rational correspondence.
The determinant valuation at \(x\) is one of the chosen nonzero pairings times
\(j\), since the torus is split in the indicated local frame. Elsewhere
eigenvalues and inverse eigenvalues of the adjoint matrices are bounded by the
fixed supports of the functions at the places of \(S\) and of the polynomial, and are units almost
everywhere. For twisted products use the valuations of the same eigenvalues
after extension. The product formula gives a contradiction for large \(j\),
uniformly over those parabolics.

Hence for every sufficiently large \(j\) the projected traces agree, by the
finite absolutely convergent regular expansion in cyclic comparison
(\S\ref{pi:cyclic-pairs}), now summed on \emph{individual} rational classes
with common torus quotient volumes. The Hasse norm calculation and individual
unit result above are what permit that replacement. For the finiteness of this
expansion we need only that the full kernel of localization in \(H^1(K,T)\) is
finite, by \cite[Theorem 5.2]{piDHt} for \([0\to T]\). Indeed, for each
invariant there are only finitely many local choices at the exceptional places,
and one integral choice at every other place once finitely many primes of bad
reduction of a rational representative are excluded; each tuple of local choices has at
most the order of that kernel many global preimages. We compare these
preimages individually by the norm correspondence, without any surjectivity of
localization away from one place. The only hypothesis used for these choices is
the global anisotropy of the contributing tori for large \(j\), proved above by
the translating place and the product formula; ellipticity at a single place is
not needed. If a global class fails
local liftability at one place, its contribution is zero. At fixed level the
projected integral kernels have finite cuspidal image, so their diagonal integrals are
their finite traces. The positive powers can now be removed even when a
particular power has zero trace. On the direct sum of the two finite target
level spaces the indicated translations are invertible. The identity there is a
linear combination of powers with \(j\) above any given bound, by
Cayley--Hamilton. Apply the same combination before the field operator, without
requiring that it commute with the chosen slot. The resulting equality uses
Iwahori units in every slot. On the principal series of the lower field the trace factor
is \(|W|\); on the cycle of places above \(x\), the trace of the permutation on
the tensor product of the Iwahori spaces is the same \(|W|\), with any remaining operator on the
multiplicity space. Canceling restores the hyperspecial levels. This proves
the claimed comparison on regular Borel norms, and hence
\eqref{pi:cyclic-pairs-W}.

\subsubsection{Preparing the last Coxeter place}\label{pi:split-descent-s2}

We come back to the local prescription of
Theorem~\ref{pi:split-descent-result1}. Let \(q\) be the target
residue size, \(A=Z(\widetilde{\widehat G})\) the kernel, a finite group, of the simply connected
dual covering \(\widetilde{\widehat G}\to \widehat G\) over the coefficient field, and \(\Omega\)
the diagram image. The prescribed elliptic semisimple parameter has finite image by the
power argument of the initial globalization (\S\ref{pi:marked-tower}). Choose
an integer \(a_0\) divisible by \(|\Omega|\) and large enough that
\(\mathbb F_{q^{a_0}}\) contains roots of unity of order the
prime-to-\(p\) exponent of \(A\) and of every prime order different from \(p\)
dividing the prescribed image order.

On the initial rational curve choose a point \(c\) of sufficiently large degree
\(a_0 b\), with \(b\) a large prime. We can take its local parameter from the
detected set of a Coxeter function (\S\ref{pi:coxeter-test}) \emph{with
inertial order prime to \(m\)}. Here is the refinement needed in the choice of
its initial frequency \(\chi\). In the solution group of order \(\det(q^{a_0
b}-w)\) the \(m\)-primary part is bounded independently of such \(b\). For each
prime \(u\mid m\), the order divides a power of \(q^{a_0 b h}-1\), the
exponent being the rank, where \(h\) is the Coxeter number, since \(w^h=1\)
forces \(s^{q^{a_0bh}-1}=1\). If \(u=p\) there is no
contribution. Otherwise take \(b>m\). If \(q^{a_0 h}\not\equiv1\bmod u\), its
order cannot divide \(b\). If it is one, the extra geometric factor is
congruent to \(b\) and a unit. Thus a fixed positive proportion of the
characters have order prime to \(m\). The excluded frequency translates in the
Coxeter proof have proportion \(O(q^{-a_0 b})\), so choose \(\chi\) freely in
the desired intersection. There is some regular reduction with \(S_\chi\ne0\):
the mean square of \(S_\chi\) over the finite torus is \(|Z_W(w)|\) while the
singular part has proportion \(O(q^{-a_0 b})\) and the sum is uniformly
bounded. Consequently the coefficient of \(\chi\) in \(P S_\chi\) is nonzero.
We only require the one prescribed parameter to have prime-to-\(m\) inertia.
Neighboring frequencies used in the functions need not have this property. Denote
the order by \(n\), also prime to \(p\).

Apply the construction of the initial global parameter,
Proposition~\ref{pi:marked-tower-result2}, with the target and this auxiliary prescription
alone. Thus the pinning field \(K_1/K\) splits at all copies of \(c\), the
completions of the bottom field at target copies are unchanged before passing
to the pinning field, and there is no other ramification of the Langlands parameter. The
argument there admits any finite list of prescriptions of finite centralizer.
We will maintain the auxiliary copies through the first portion of a tower over
\(K_1\). The final change of the bottom field will preserve all these
statements.

\paragraph{All unrestricted degrees come first.}

Extend the constants on \(K_1\) to \(\mathbb F_{q^{a_0}}\). This is possible since the old
constant degree over \(\mathbb F_q\) divides \(|\Omega|\). All auxiliary copies split
completely by the degree choice. Kill the finite local images at all the target
copies by successive cyclic extensions of prime degree splitting at every
auxiliary copy. At a place still to be cleared take a prime-order quotient of
the finite local image. Such images are solvable by the wild, tame and residue
filtrations. Realize the quotient simultaneously at current copies, imposing
splitting at the other places being followed. Use Kummer approximation with the
roots just supplied or Artin--Schreier for degree \(p\). If current local
groups differ, take a fixed nontrivial local group and all its copies at once,
prescribing splitting at the others. Equivalently handle the places of the
current list in turn and replicate the remaining local task at their split
copies when moving to the next field. Each task has a bounded finite chain of
proper reductions. All split replicas of one task can always be handled
together. At the end call the field \(K'\). The Langlands parameter \(r'\) is unramified
outside the auxiliary copies. It still has dense image. Ramification of the
fields themselves adds no ramification to an unramified parameter.

Lift \(r'\) \emph{now}, before clearing its auxiliary inertia. The obstruction
is in \(H^2(\Gamma_{K'},A)\) with trivial action. A continuous cocycle exists
by local analytic sections of the finite central isogeny over
characteristic-zero coefficients and a finite clopen covering of the compact
image. The \(p\)-primary group in degree two vanishes by Artin--Schreier and
induction on the exponent, using additive cohomology of a separable closure.
For the other primary parts the supplied roots of unity identify the cyclic
factors with finite groups of roots of unity, so the obstruction injects into a
product of Brauer groups by Kummer. It vanishes locally everywhere. At an
unramified place just lift Frobenius, whose powers have compact closure by
finiteness of the isogeny. At an auxiliary copy, \(|A|\) divides \(m\) by the
root datum (also by the Coxeter determinant formula). There is a unique lift of
the inertial element of order \(n\) to the preimage of its cyclic group, by
coprimality. Any lift of the image of Frobenius, which has finite order,
respects the tame relation by this uniqueness. This gives a continuous finite local lift. Global
injectivity for Brauer classes as above now proves existence of a continuous
global lift \(\widetilde r'\).

Modify it by an \(A\)-valued global character to have these specified local
lifts at \emph{all} auxiliary copies. Indeed the differences are characters,
and approximation applies to each cyclic component. For prime-to-\(p\) powers
use Kummer and openness of powers. For \(p\)-powers use Artin--Schreier--Witt
and openness of the image of Frobenius minus one by its invertible
differential. The lift factors over a finite coefficient extension: local
sections on the compact image can be chosen over a common such extension, and
the correcting cochains are finite valued. It has only finitely many further
ramification places. Away from the original ramification the inertia maps to
\(A\). Reduction modulo a sufficiently deep lattice detects all of \(A\), and
the finite reduction ramifies at only finitely many places.

At each of those further places compare to an unramified lift and kill the
local difference character by the preceding prime steps, still splitting all
auxiliary copies. Prime divisors of \(|A|\) different from \(p\) already have
the required roots of unity. This leaves a lift with dense image, unramified outside
the auxiliary copies with inertia of order \(n\) there. Density follows from
the finite isogeny onto \(\widehat G\). Every cyclic step so far permits
\eqref{pi:cyclic-pairs-W} by the preserved split Coxeter place, without a
restriction on the degree. This includes the earlier steps through the pinning
field, using a cyclic series of the solvable diagram group.

\paragraph{The one unramified transition.}

One cannot clear the remaining inertia immediately by totally ramified prime
cyclic steps in general. For example the auxiliary residue field of size \(Q\)
need not contain the roots of unity of order \(n\). Recall that \(h\) is the
Coxeter number, and let \(s\), of order \(n\), be the image of a tame inertia
generator at an auxiliary copy. Frobenius acts on it through the Coxeter
element \(w\) of \S\ref{pi:coxeter-test}, so \(w(s)=s^Q\) and
\(n\mid Q^h-1\). If the auxiliary copies now have
degree \(a_1\) over the current constants (the same degree at each since all the
steps over them split), take the global constant extension of degree \(a_1h\).
At each auxiliary copy the local extension is the unramified extension of
degree \(h\). We show
that an upper Whittaker line descends through this step too, \emph{without} an
individual rational norm correspondence for this degree.

Fix just \emph{one} auxiliary copy as the distinguished place for this step.
Write \(F'\) and \(E'\) for the local fields there and at a place above it, and
\(d_0=|P^\vee/Y|\) for the number of hyperspecial types. The other copies can
all be treated as places where the functions vary. Below, the local list is \(\{\pi_x\}\) of the
Coxeter calculation. Above, the whole fiber consists of a \emph{single}
irreducible unitary principal series \(\Pi\). We prove the latter assertion
directly. The extension \(E'/F'\) is
unramified of degree \(h\), so the generator of inertia still has image \(s\)
with trivial Weyl stabilizer. The upper residue cardinality is \(Q^h\), and
\(s^{Q^h}=w^h(s)=s\). Thus the unique Weyl position for the upper arithmetic
Frobenius is the identity. In a supercuspidal Levi support the parameter is tame by
injectivity, and the Levi is split. Its supercuspidal has depth zero by the
depth theorem, Theorem~\ref{pi:tame-depth-result1}, and therefore a finite
cuspidal type at a point of the apartment, by \eqref{pi:tame-depth-type}. This
type has a torus pair whose Frobenius position in the Weyl group must be one,
by the geometric inertia theorem used in \S\ref{pi:tame-depth-s4}, after
putting the pair in the ambient frame. Thus this is a split finite torus.
By Borel induction the finite quotient must itself be a torus, so the
supercuspidal has pro-unipotent Iwahori invariants. This forces the Levi to be
a torus. Indeed the proof with a contracting translation at the end of the
depth theorem works on pro-unipotent Iwahori invariants as well: the coset
operator is invertible by \cite[Theorem 2.3, p.~4]{piVig}, since the scalar in the
quadratic relation is nonzero and the square of a simple lift is a length-zero
unit. Thus a nonzero invariant vector has nonzero Borel Jacquet image. The
inducing torus character is now determined up to Weyl conjugacy by the
\(L\)-parameter. It is unitary with trivial stabilizer by inertia. The geometric
lemma and adjunction give irreducibility as above. Existence follows by
inducing that character, and the open cell gives one Whittaker line for each
datum.

\emph{A local scalar without a finite twisted character formula.} Take any
finite regular Coxeter reduction at which the selected finite cuspidal
character is nonzero, available by the frequency calculation above. Let \(g_x\)
be the indicator of its inverse image at the hyperspecial vertex \(x\), using
adjoint translations from a fixed vertex and volume one. Then
\[
\operatorname{tr}\pi_z(g_x)=\kappa\,1_{z=x},
\qquad \kappa\ne0 .
\]
Indeed the only fixed vertex of each supported element is the one defining the
function. In the compact induction model take the trace on the coset summands. Only
a fixed coset can contribute, and it is unique precisely for that vertex type.
This calculation can be done after convolution, a finite-rank operator with
image in a finite subsum of the compact induction. The nonzero factor is the
finite class mass times the indicated character value. In particular a matrix
coefficient projector for \(\pi_0\) can be used to select the same parameter in
Theorem~\ref{pi:cyclic-pairs-result1}. Explicitly take the inflated finite central idempotent
at vertex zero. Its trace is zero on all other irreducible representations by the type calculation,
and its stable orbital sum at the indicated regular reduction is nonzero since
just one rational conjugacy class meets that hyperspecial and its character value is
nonzero. Regular lifts are conjugate integrally when in the same invariant
fiber, by smooth lifting, and the local torus has mass one.

Apply Theorem~\ref{pi:cyclic-pairs-result1} over \(E'/F'\) to this
idempotent. This is an independent arithmetic construction on a different
curve, with no hypothesis of occurrence on the fields of the tower. It gives a
pair necessarily of the form
\[
\Theta_{F'}=\alpha\sum_x\Theta_{\pi_x},\qquad
\Theta_{E'}=\beta\Theta_{\Pi,J},\qquad
\alpha\ne0 ,
\]
where \(J:\Pi\to\Pi\circ\sigma\) is an isomorphism of finite order, as in
\S\ref{pi:elliptic-tests}, for the generator \(\sigma\) induced on \(E'/F'\) by
going once around the distinguished cycle of the global field operator. Here we
use the freedom to prescribe the generator in
Theorem~\ref{pi:cyclic-pairs-result1}. For the lower equality,
adjoint translates of the \(g_x\) concentrate on the respective rational classes with the
same individual orbital integral and elliptic invariant range. Stability of the
projected character forces the coefficients to be equal, and the initial
idempotent detects the coefficient at zero. Above use the just proved unique
list. By the Whittaker germ (\S\ref{pi:whittaker-germ}), applied to this
\emph{original} pair, we have
\begin{equation}\label{pi:split-descent-T}
\alpha=\beta\int \operatorname{tr}
(J\mid\Pi_{U,\psi_{E'}})\,d\psi,\qquad
0<|\alpha/\beta|\le1 .
\end{equation}
Indeed each lower datum detects exactly one of the \(\pi_x\). Each integrand on
the right has modulus one. In particular \(\beta\ne0\). There is no need to
identify the individual phases of these lines.

\emph{Using the scalar globally.} At the distinguished lower place take the sum
of the \(g_x\). At the place above it choose a compactly supported function supported on the regular
elliptic charts with the same individual orbital integral on every rational class, equal
to the lower common value. Such a function exists by local liftability, equality of the numbers of rational classes,
and submersion as in cyclic comparison (\S\ref{pi:cyclic-pairs}). The
invariant range is compact and contained in the regular elliptic open. Use
finitely many disjoint compact open parts, with common torus probabilities. If
several copies are permuted above the place, put this function in one slot and small
compact open probability units in the others, using the local field
identifications around the cycle. They can be taken so small that contraction
leaves the function unchanged and \emph{every product} in the supports stays
regular elliptic. The local pair then gives
\begin{equation}\label{pi:split-descent-U}
\operatorname{tr}\big(\Pi(g_{E'})J\big)
=(\alpha/\beta)\,d_0 \kappa
\end{equation}
for this function \(g_{E'}\) at the upper place.

Use the charts of regular Borel norms at the other places of \(S\), and the
spherical isolating polynomial of the coprime argument at completely split places
outside \(S\). Its
construction is independent of the degree and works also with no Iwahori place,
since it is at fixed levels only. It cuts out the required dense cuspidal sums
on both fields. No translation is required: the support at the distinguished
place already forces regularity and ellipticity. For the geometric comparison
use the cohomology argument of cyclic comparison (\S\ref{pi:cyclic-pairs}) with
that place omitted in localization. It only uses anisotropy there and the common
individual integrals. There is local liftability there on the entire elliptic
locus even though the place is now nonsplit. The supports have equal individual
values, and the characteristic functions at the places outside \(S\) need only
stable matching. Absolute convergence
and the obstruction calculation thus hold verbatim. The other places of \(S\) give equal
averaged Whittaker evaluations by the germ, and constancy in the tuple of local
data holds on each side by adjoint symmetry there.

Let \(M_{F'}\) denote the common lower dimension for the whole tuple, and assume
the upper space has dimension one for every tuple. At the distinguished lower
place the evaluation after averaging over the other places of \(S\) is \(d_0 \kappa M_{F'}\), by
the selecting data for the \(\pi_x\). Above, factor out the unique \(\Pi\) on
the distinguished cycle, using the chosen \(J\) and leaving
the residual field operator on the multiplicity space with the other places of
\(S\). For
each fixed tuple of data at those places its resulting trace has modulus
one, since the total upper space and the local Whittaker space both have
dimension one. It is \emph{constant} in this tuple: hold a datum at the
distinguished place fixed and divide the constant total trace by the nonzero
local trace on that fixed line. Therefore \eqref{pi:split-descent-U} gives
\[
|d_0 \kappa| M_{F'}=|\alpha/\beta|\,|d_0 \kappa|,
\]
so \(M_{F'}=|\alpha/\beta|\), since \(d_0\kappa\ne0\). By \eqref{pi:split-descent-T},
\(M_{F'}=|\alpha/\beta|\) is a positive integer at most one, so \(M_{F'}=1\); no
integrality of \(|d_0\kappa|\) is needed. This proves descent
through the transition. In particular the absolute value of the required
scalar has been recovered by global integrality.

\paragraph{Finishing the inertia and the coefficient-prime choices.}

The new constant field contains \(\mu_n\), since at the transition its size
became \(Q^h\). Kill the remaining tame inertia by a cyclic Kummer extension of
degree \(n\), taking an element of valuation one at every auxiliary copy by
weak approximation. This extension is totally ramified there and has degree
prime to \(m\). All other inertia of the Langlands parameter was already trivial. We obtain
an everywhere unramified Langlands parameter with dense image in \(\widetilde{\widehat G}\) over a field now
denoted \(L\). Let the protected set \(S^+\) on the original curve consist of the
places of \(S\) and the projections of every ramification point of every step. No further
ramified step will be needed over the changed bottom field.

We now arrange that the two constant extensions of the potential automorphy
construction (\S\ref{pi:marked-tower}) have degree prime to \(m\). The second
can simply be chosen of sufficiently large prime degree. For the first we
modify the auxiliary-prime selection in \cite[proof of Theorem
11.4]{piBHKT}. Set \(q_0\) equal to the full constant cardinality of
\(L\). Take the two compatible systems there and their number field as in that
proof. Let \(a\) be a sufficiently large prime not dividing \(m\). Choose \(t\) of
order condition \(\operatorname{ord}_t(q_0)=ha\). To see existence take any
prime divisor of \(\Phi_{ha}(q_0)\), with \(\Phi\) the cyclotomic polynomial.
Its size as an integer tends to infinity by
\(\Phi_{ha}(X)=\Phi_h(X^a)/\Phi_h(X)\). A divisor of \(h\) cannot work for
large \(a\), since modulo a prime dividing the index a primitive cyclotomic
root has order the prime-to-that-prime part of the index, which here is a
multiple of \(a\). The prime \(a\) itself cannot divide either for \(a>q_0^h\),
since it would require order \(h\). The order is therefore exactly \(ha\), so
\(t>m\) and it can avoid any fixed finite list. Over constants of degree \(a\),
\(q_0^a\) has order \(h\) modulo \(t\).

Here is the simultaneous constraint on \(\ell_1\) needed in that proof. For any
number field \(N\) there is a positive-density Chebotarev set of primes \(\ell'\)
splitting completely in \(N\) with \(\operatorname{ord}_{\ell'}(q_0)\) prime to
\(h\). Take the Galois closure of \(N\) and consider over \(\mathbb Q\) the
tower adjoining the roots of unity of the orders \(h^j\), \(j\ge1\), and
compatible \(h^j\)-th roots of the rational prime \(p\). Its Galois group is open in
\[
\prod_{u\mid h}\mathbb Z_u
\rtimes\prod_{u\mid h}\mathbb Z_u^\times ,
\]
where \(u\) runs through primes. Indeed its projection to the units is onto.
Over the cyclotomic tower the translation image is nonzero at every \(u\),
since \(p^{1/u^j}\) for \(u^j>2\) cannot lie in an abelian extension of
\(\mathbb Q\): its field is real, Eisenstein of degree \(u^j\), and nonnormal.
A closed subgroup of the product of these additive groups is the product of its
projections by the Chinese remainder theorem and closure under integer
multiples. Each nonzero projection is open. This proves openness, which
persists after fixing \(N\).

Consequently for a sufficiently large integer \(e\) there is an element fixing \(N\)
with translation zero and cyclotomic coordinate \(1+h^e\). In the finite Galois
compositum through level \(e+1\), primes in its conjugacy class split in \(N\),
split in the splitting field of \(X^{h^e}-p\), and have \(v_u(\ell'-1)=v_u(h^e)\)
for every \(u\mid h\). The splitting assertions are conjugacy invariant. Then
\(p\), hence \(q_0\), is an \(h^e\)-th power modulo \(\ell'\) and the desired order
condition follows. Use this with \(N\) containing the coefficient field and
\(\mu_t\), discarding the density-zero exceptional primes of \cite[Proposition
6.6]{piBHKT}. Choose \(\ell_1>t\) there, and \(\ell_0\) as in \cite{piBHKT} with the two residual
groups perfect and having no common nontrivial quotient. This gives
\[
[\,\mathbb F_{q_0^a}(\mu_{\ell_1}):\mathbb F_{q_0^a}\,]
\text{ prime to } h .
\]
These are precisely the two order conditions used for the Coxeter parameter of
\cite[Lemma 10.12]{piBHKT} and for the disjointness after adjoining
\(\mu_{\ell_1}\) in \cite[Theorem 11.4]{piBHKT}. The multiple of a high power of \(h\) in the
original preliminary constant degree served to achieve the second condition.
Here we achieved it by moving the coefficient prime instead.

\paragraph{Occurrence, and descent to the original local field.}

Now use the construction from the two congruences through automorphy
(\S\ref{pi:marked-tower-s3}), starting at the second bullet with \(L_0/L\) of
constant degree \(a\) just chosen. The extra hypothesis on the prime degree of
\(L_*/L_0\) is coprimality with \(m\), a finite exclusion. Recall what this
achieves. The auxiliary Coxeter homomorphism of \cite{piBHKT} is made unramified at all
protected places by the Kummer prescription. After the second constant step the
twist \(Z\) of the comparison curve has points over \emph{all} the protected
completions. Apply the bottom change there to
\(\operatorname{Res}_{L_*/K}Z_{L_*}\), including in the disjointness field the
normal closures of all the tower fields and of the two residual systems and the
Coxeter extension of \cite{piBHKT}. The steps of this tower carry no specified
character lifts, so none enter the disjointness field. We obtain \(B/K\) completely split over \(S^+\), with the same
degrees and local extensions in the tower after pullback. In particular at the
distinguished step the local extension at each auxiliary copy still has degree
\(h\) and unchanged Coxeter
data. The two congruences and the unramifiedness argument on \(M=BL_*\) give a
hyperspecial cuspidal occurrence for \(G\) there. These arguments use neither
liftability of the characters of the preliminary steps nor the
connected-centralizer adjustment of the earlier construction.

Keep all places over \(S^+\) in the prescribed set throughout. At such a place \(v\) of
the top field choose the Whittaker datum of conductor the integers in the pinning of the chosen hyperspecial. For
a bounded semisimple unramified value the spherical irreducible representation is generic for
\emph{this} datum. Indeed the unramified unitary principal series is semisimple
of finite length. Write \(\chi\) for the unitary inducing character in normalized
induction, and normalize the spherical vector to have value one at the
identity. In \cite[\S1.5]{iiaHKP} the universal principal series is the
normalized induction of \(\chi_{\rm univ}^{-1}\), where \(\chi_{\rm univ}\) maps
\(\nu(\varpi_v)\) to \(\pi^\nu\) in the group algebra of the cocharacters; so our
representation is obtained by specializing \(\pi^\nu\) to
\(\chi(\nu(\varpi_v))^{-1}\). By \cite[\S6.2 and Theorem 6.5.1 at \(\mu=0\)]{iiaHKP},
the Whittaker functional given by integration over the opposite radical, with
its integral points of volume one, therefore takes the value
\[
\prod_{\alpha>0}\big(1-q_v^{-1}\chi(\alpha^\vee(\varpi_v))\big)
\]
on the spherical vector. This value is nonzero, since every character value in
the product has modulus one. The arguments of \cite{iiaHKP}, written for a
\(p\)-adic field, apply verbatim over a local field of positive characteristic.
Specialization applies also at singular
unitary values since this is an identity for the universal functional over the
torus algebra. Transport to the chosen Borel by an integral long Weyl lift. The
spherical summand thus contributes the unique generic line in the entire local
fiber by the unramified case (\S\ref{pi:tame-depth}). No irreducibility of
that principal series is required.

Consequently, in the cuspidal sum over the top field with the local data
prescribed above \(S^+\), the dimension of the Whittaker quotient at these places
is the dimension of the everywhere hyperspecial invariants. The Satake values
outside \(S^+\) determine the Langlands parameter, by density, so the Satake
values above \(S^+\) on the spherical summands are the prescribed ones. We have existence
by the two congruences and the upper bound by the single-component theorem
(\S\ref{pi:spherical-line}) applied to this everywhere unramified adjoint
Langlands parameter with dense image. This dimension is one. By the separate constancy in the proof of
\eqref{pi:cyclic-pairs-W} it is one for \emph{every} tuple.

Descend first by \eqref{pi:cyclic-pairs-W} for the coprime steps. On the upper
line the operator of finite order has trace of modulus one, so the lower
dimension is one. Use \eqref{pi:split-descent-T}--\eqref{pi:split-descent-U}
for the single transition. Below it use \eqref{pi:cyclic-pairs-W} with a
completely split Coxeter place for all remaining steps, including the cyclic
series through the diagram extension. All these Langlands parameters with dense image retain connected dense
image on the pinning field after any of these finite changes, and the required
boundedness outside \(S^+\) follows from purity on the dense split
restriction, as in the proof of Proposition~\ref{pi:marked-tower-result2}. This gives a nonzero Whittaker
quotient at the places of \(S^+\) at the bottom, on \(B\). The cyclic descent
ends over \(B\), where the chosen target completion is unchanged. The
prescribed parameter there is exactly the original one. A contributing irreducible local
factor is generic for the required datum and has that semisimple parameter by
local-global compatibility. It must be supercuspidal, since the image in any proper
Levi would centralize its positive-dimensional relative split central
direction. This proves Theorem~\ref{pi:split-descent-result1}.
\space
\subsection{Plancherel poles and generic discrete series}\label{pi:plancherel}

Let \(G/F\) be a connected quasi-split reductive group over a local function
field of any characteristic, with complex coefficients and the usual
\(\ell\)-adic realization of the Fargues--Scholze parameter, and fix a Whittaker
datum. Of the Fargues--Scholze assignment we use only the compatibility with
normalized induction and with twists by characters, and the compatibility
with local restriction of the characters of the global cuspidal excursion
algebra.

\begin{proposition}[Plancherel poles]\label{pi:plancherel-prop}
\begin{enumerate}[(i)]
\item \emph{Generic members.} If the semisimple parameter \(\theta\) has a bounded
completion with finite centralizer modulo the fixed dual center, every generic
irreducible representation with semisimple parameter \(\theta\) is a discrete
series modulo center. (In the essentially bounded version, untwist by the
common real central character.) In particular, for a semisimple group and a
discrete parameter with nonzero Deligne homomorphism, it suffices to have a
generic representation at the \emph{elliptic Weil lift in a proper Levi
subgroup}: normalized induction from it supplies a generic discrete series.
\item \emph{Walls.} Let \(\Phi\) be a bounded \(L\)-parameter, with minimal inducing
dual Levi subgroup. If the identity component of the centralizer of \(\Phi\) has
roots, the induction of any discrete series with the inducing semisimple
parameter has at least one Plancherel reflection. If that identity component is
a torus, there are no such reflections.
\end{enumerate}
\end{proposition}

Part (i) needs no comparison of graded Hecke algebras for \(G\) and no converse
for generic supercuspidal representations at the rank of \(G\). Part (ii)
supplies the hypothesis on singular walls in the argument for proper Levi
subgroups of \S\ref{pi:generation}, for the quasi-split induction. The proof
computes the order of the Plancherel function at a parabolic subgroup from the
semisimple parameters (\S\ref{pi:plancherel-s1}), compares it with the
irreducibility of standard modules (\S\ref{pi:plancherel-s2}), and deduces the
proposition (\S\ref{pi:plancherel-s3}).

Only divisors for quasi-split groups enter the two parts. We need the
divisor in terms of the Fargues--Scholze parameter, also for nongeneric
discrete inducing representations.

\subsubsection{The Plancherel divisor at a parabolic}\label{pi:plancherel-s1}

For a rational parabolic \(P=MN\), let \(U=\operatorname{Lie}\widehat N\), with
the action of the \(L\)-Levi and the compatible dual parabolic. For any smooth
irreducible \(\tau\) of \(M(F)\), vary its unramified character \(\chi\). Write
\(D_\chi\) for geometric Frobenius on \(U^{I_F}\) under the semisimple
parameter of \(\tau\chi\). With the Plancherel function \(\mu\) the reciprocal
of the scalar product of the opposite unnormalized standard integrals on
normalized inductions, up to measure constants, the divisor we need is
\begin{equation}\label{pi:plancherel-1}
\operatorname{div}\mu_{G/M}(\tau\chi)=
\operatorname{div}\frac{\det(1-D_\chi)\det(1-D_\chi^{-1})}
{\det(1-q^{-1}D_\chi)\det(1-q^{-1}D_\chi^{-1})}.
\end{equation}
Only the divisor is asserted.

First let \(P\) be maximal and \(\tau\) supercuspidal. Translate the unramified
torus so that the connected central character has finite order. This is
possible since rational characters restrict with full rational rank on the
split center, and the remaining unit quotient is compact. In the quasi-split
case use \cite[Theorem 1.1, Lemmas 3.2--3.3, \S\S5.2 and 6, Theorem 6.1]{piGL}.
We check that these results apply here.

\begin{itemize}
\item The
group and the parabolic admit a quasi-split global realization with the
indicated completion and based action by \cite[Lemma 3.2]{piGL}. The Levi is
quasi-split. In the quasi-split construction of \cite[Lemma 3.2, proof,
pp.~14--15]{piGL} the global and the local images of the entire based root
datum agree; restricting to the subset of simple roots defining the Levi, the
two invariant rational cocharacter spaces of its connected central torus have
the same dimension as well. Here and in the degree calculation we use the
maximal central torus; an infinitesimal part of the center contributes no
further points over fields. Globalize the supercuspidal by
\cite[Theorem 1.1]{piGL} with the trivial unipotent subgroup and the trivial
character in its period condition. This condition then holds for every nonzero
representation. The property imposed at the other places in
\cite[Theorem 6.1]{piGL} is principal-series support. The globalization in
\cite[Theorem 1.1]{piGL} gives
support in a minimal parabolic there, which is a Borel in this case. A
finite-order automorphic central character on the connected central torus is
available: kill a small open compact subgroup away from the target and use the
local character at the target. The compatible choices require triviality on the
rational points whose away coordinates lie in that subgroup. Their possible
local degrees are zero, hence after imposing integral conditions they form a
finite group, removed by shrinking once. The remaining quotient by the local
torus and away level is finite by compactness in degree zero and the rank
equality in \cite[Lemma 3.2]{piGL}. Extend the finite character by roots of unity.
\item Write \(k\) for the global field, \(M\) for the global Levi subgroup and
\(v_0\) for the place with the prescribed completion. Choose a discrete central
subgroup \(\Xi\) mapping onto a lattice of full rank and finite index in the
split central degree group; after passing to a sublattice of finite index, the
chosen character of finite order is trivial on \(\Xi\). Every class in
\(H^1(k,M)\) that is trivial at all places is trivial, as we show below. Hence
the sum over the locally trivial rational classes in \cite[\S6.11]{iiaLHold},
on which the excursion operators act, is the ordinary cuspidal space of
\(M(k)\Xi\backslash M(\mathbb A)\), which contains the chosen cuspidal copy.
Project this copy onto a generalized eigenspace of the excursion
operators on which the projection is nonzero. Such a generalized eigenspace
exists: take a nonzero vector at a compact open level and decompose the
finite-dimensional cuspidal space there. The projection commutes with the
smooth action on the union of the levels, so its restriction to the
irreducible copy is injective, and its image is an isomorphic copy with all the
prescribed local components. The original embedding need not lie in that
generalized eigenspace.
\cite[Theorem 6.1]{piGL} uses the \emph{restriction of this global parameter} in its product
of gamma factors. The semisimplification of that restriction is precisely the
Fargues--Scholze parameter of the local component, by \cite[Theorem 6.16]{iiaLHold}.

It remains to show that a class in \(H^1(k,M)\) trivial at all places is
trivial. The construction in \cite[proof of Lemma 3.2]{piGL} provides a finite
Galois extension \(k_1/k\) splitting \(M\) with a single place above \(v_0\), so
that the decomposition group there is \(\Delta=\operatorname{Gal}(k_1/k)\). Let
\(S\) be a torus over \(k\) split by \(k_1\), with character module
\(X=X^*(S)\). A class in \(H^2(k,X)\) trivial at all places restricts to zero
over \(k_1\), since \(H^2(k_1,X)\) is a sum of copies of
\(H^2(k_1,\mathbb Z)=H^1(k_1,\mathbb Q/\mathbb Z)\), on which localization is
injective by Chebotarev's theorem. As \(H^1(k_1,X)=0\), the class is inflated
from \(H^2(\Delta,X)\). Inflation from \(H^2(\Delta,X)\) to the completion at
\(v_0\) is injective, again because the first cohomology of the completion of
\(k_1\) with coefficients in \(X\) vanishes; so the class is zero. By
\cite[Theorem 5.2]{piDHt} for the complex \([0\to S]\), whose dual is \(X[1]\),
every class in \(H^1(k,S)\) trivial at all places is therefore trivial. Now take
a central extension \(1\to R\to\widetilde M\to M\to1\) as in
\S\ref{pi:finite-fibres-s3}, using a permutation \(\Delta\)-lattice, so that
\(R\) is an induced torus, \(\widetilde M_{\rm der}\) is simply connected and
\(S=\widetilde M/\widetilde M_{\rm der}\) is split by \(k_1\). A class in
\(H^1(k,M)\) trivial at all places lifts to \(H^1(k,\widetilde M)\): its
obstruction in \(H^2(k,R)\) is trivial at all places, hence zero by Shapiro's
lemma and the Hasse principle for Brauer groups, as in
\S\ref{pi:split-descent-s1}. The lift is trivial at all places by Hilbert's
Theorem 90 for \(R\), hence so is its image in \(H^1(k,S)\), which is therefore
trivial. So the lift comes from \(H^1(k,\widetilde M_{\rm der})\), which is
trivial by global simply connected vanishing, as in \S\ref{pi:cyclic-pairs};
hence the lift and the original class are trivial.
\item The
theorem is a one-variable calculation for a maximal parabolic. This suffices:
modulo restrictions of unramified characters of the ambient group there is one
rational twisting direction, up to isogeny, for this Levi. Such ambient twists
affect neither side. Twisting the initial supercuspidal to finite central order
therefore loses no part of the unramified orbit.
\end{itemize}

Here is why the Galois divisor sees only the semisimplification. On a monodromy
string of length \(m\) in the inertia invariants of the finite Weil part, let
the successive Frobenius eigenvalues be \(a,q^{-1}a,\ldots,q^{1-m}a\) toward
the kernel of the monodromy. The local \(L\)-factor keeps the last value, and the dual
keeps the inverse of the first. The epsilon factor is a Laurent unit in the
twisting variable. In \(\gamma=L(1,V^\vee)/L(0,V)\) times that unit, replacing
a string by the direct sum of its diagonal terms only inserts factors
\((1-u)/(1-u^{-1})\) for adjacent positions, hence Laurent units. The same
holds for the dual string. Finite inertia invariants are exact and commute with
the strings, and triangular unipotent Frobenius blocks do not change
determinants. For the direct sum the paired gamma divisor is exactly
\eqref{pi:plancherel-1}.

For general \(P,\tau\), refine inside \(M\) to a supercuspidal support
\((M_0,\tau_0)\), and on the two sides keep the \emph{same} positive system
inside \(M\). Use the multiplicativity of standard intertwining integrals and
Plancherel functions, as in \cite[(3.5), Proposition 3.3 and the proof of
Theorem 3.6]{piSo2}. Cancel the internal factors on the full \(M_0\)-torus
before restricting the twists to those of \(M\). Precisely the relative walls
outside \(M\) are crossed. Each rank-one overgroup has \(M_0\) as a maximal
Levi and is quasi-split. Its extra dual root spaces for a choice of sign are
the summands in \(U\) with weights on the connected fixed dual center of
\(M_0\) on the corresponding positive ray, or their duals if the opposite sign
was chosen. This follows by centralizing the codimension-one subtorus of that
weight. A crossed ray restricts nontrivially to the fixed split directions of
\(M\), so no remaining determinant is identically zero after this restriction.
These spaces partition the roots of \(U\), including all proportional
multiples. The paired divisor is unchanged by taking duals. Compatibility of the Fargues--Scholze assignment with parabolic induction
gives \eqref{pi:plancherel-1} on the original twisting torus,
even when \(\tau\) is only a subquotient of that finer induction.

\subsubsection{Local order and the irreducibility obstruction}\label{pi:plancherel-s2}

For a semisimple parameter \(\theta\) put
\[
k_G(\theta)=\dim\mathfrak{\widehat g}^{\theta(W_F)},\qquad
v_G(\theta)=\dim\{x:\operatorname{Ad}\theta(w)x=|w|x\},
\qquad d_G=k_G-v_G .
\]
In this calculation \(d_G\) \emph{includes} the fixed central dimension. On a generic
line of unramified twists through the inducing point, choose the tangent
nonzero on every weight outside \(M\). Then
\begin{equation}\label{pi:plancherel-2}
\operatorname{ord}\mu_{G/M}=d_G(\theta)-d_M(\theta_M).
\end{equation}
Indeed the opposite root spaces are the contragredient of \(U\). The numerator
in \eqref{pi:plancherel-1} counts eigenvalue \(1\) on their direct sum and the
denominator counts \(q\), equivalently \(q^{-1}\) by duality. Each zero is
simple in its own eigenvalue on this line. Multiplicities add and a
simultaneous zero and pole cancel with the indicated sign.

For a bounded completion \(\Phi\), or a central real twist thereof,
\begin{equation}\label{pi:plancherel-3}
d_G(\theta)=\dim Z_{\widehat G}(\Phi).
\end{equation}
Indeed, the central real twist is invisible in the adjoint representation. On
the space of weight \(j\) for the triple, the semisimple parameter is the
commuting bounded action times \(|\,\cdot\,|^{j/2}\). Comparing absolute values
at Frobenius, the two spaces defining \(k_G\) and \(v_G\) are the spaces of
weight zero and weight two in the invariants of the commuting Weil action. On
these invariants the raising operator maps the weight zero space onto the weight
two space, and its kernel consists of the trivial summands for the triple, as
in Lemma~\ref{pi:unique-open}. This kernel is the Lie algebra of the centralizer
of \(\Phi\). In \eqref{pi:plancherel-2} any
unramified central twist of \(\theta_M\) also leaves \(d_M\) unchanged.

An irreducible induction cannot have \emph{negative} order in
\eqref{pi:plancherel-2}. Here is a proof also applicable with several
simultaneous singular factors. In compact models along this line the opposite
standard integrals \(A(t),B(t)\) are rational families. Each has order at most
zero as an operator: a section supported in the open cell with a compactly
supported integrand gives a nonzero constant evaluation by the defining
integral and continuation. For example take a fixed vector times the indicator
of a sufficiently small compact open set in the opposite radical, extended by
parabolic covariance. The section can be chosen in the compact open chart where
unramified characters on the parabolic factor are trivial. Rationality
\cite[Theorem IV.1.1]{Wal} gives
leading Laurent operators of finite order (equivalently use finite generating
compact levels). The two opposite inductions have the same class at
specialization. Indeed the traces of each compactly supported smooth function vary regularly in
the compact models and agree generically by the intertwiners, hence agree
everywhere. Character independence gives equality of the semisimplifications.
If one is irreducible, both are, so the two nonzero leading Laurent operators
intertwine irreducibles and are isomorphisms. Their product is nonzero. Thus
the product \(B(t)A(t)\) has order at most zero. It is the reciprocal of
\(\mu\) up to a nonzero constant, proving the assertion.

\subsubsection{Consequences}\label{pi:plancherel-s3}

\begin{proof}[Proof of Proposition~\ref{pi:plancherel-prop}]
Let \(\pi\) be a generic irreducible representation with the given discrete
semisimple parameter, and write it as
the Langlands quotient of a standard module from a tempered \(\tau\) with real
positive twist. By \cite[Theorem 1.2]{pidCHL} the whole standard module is
irreducible. This theorem concerns complex smooth generic representations of
quasi-split groups in positive characteristic. Put \(z_G=\dim Z(\widehat G)^{\Gamma_F}\).
Proposition~\ref{pi:discrete-globalization-result2}(iii), applied to the
tempered representation \(\tau\) of \(M(F)\) before the positive twist,
supplies a bounded completion of its semisimple parameter. By
\eqref{pi:plancherel-3} for \(M\), and since \(d_M\) is invariant under the
twist, \(d_M\ge z_M\). By \eqref{pi:plancherel-3} and discrete
completion \(d_G=z_G\). A proper Levi has \(z_M>z_G\), giving a strictly
negative order in \eqref{pi:plancherel-2}, a contradiction. Thus the generic
representation is tempered. A proper tempered induction at a discrete semisimple parameter is
impossible by uniqueness of the bounded completion and the fixed central torus
of the inducing Levi. It follows that it is a discrete series modulo center, which proves the first
assertion of (i).

If the Deligne homomorphism of a discrete parameter is nonzero, its grading
cocharacter is noncentral and commutes with the semisimple parameter. Centralizing a
maximal torus of the centralizer of the semisimple parameter therefore gives a proper dual Levi
with an elliptic Weil lift of that semisimple parameter. To obtain a rational standard
placement, move a generic cocharacter to the closed dominant chamber. Its
conjugacy class is fixed by the based action, so the dominant representative is
fixed. The Weil part in this frame belongs to the standard \(L\)-Levi.
Ellipticity follows by maximality of the torus. Conversely a generic
representation at this lift yields a generic subquotient by Whittaker heredity,
with the required semisimple parameter by parabolic compatibility. Apply the preceding
paragraph. For a semisimple ambient group this is a discrete series of
\emph{proper supercuspidal support}. This gives existence without first proving
uniqueness among generic supercuspidals. Moreover once uniqueness among generic
discrete series is established, it holds on the entire semisimple parameter, as needed in
the characterization of the generic member by its socle, \eqref{pi:seed}.

Finally let \(H=Z_{\widehat G}(\Phi)^\circ\), choose a maximal torus \(T\subset
H\) and the minimal parameter Levi with dual \(Z_{\widehat G}(T)\). Take a
relative wall and its rank-one overgroup \(M'\). The bounded completion in
\(M\) maps to that in \(M'\). Thus
\eqref{pi:plancherel-2}--\eqref{pi:plancherel-3} give the order
\[
\dim\operatorname{Lie}(H\cap\widehat {M'})
-\dim T .
\]
It is the number of roots of \(H\) on the corresponding line, counting both
signs. The relative line is defined by the restriction of the extra dual roots
to \(T=Z(\widehat M)^{\Gamma_F,\circ}\). In particular every root of \(H\)
gives such a wall. A positive order is precisely a Plancherel zero for the
unitary discrete inducing datum at this wall. For this unitary discrete datum
the reflection of a Plancherel zero belongs to its Weyl stabilizer, by
\cite[\S3.4, (3.18)]{piSo2}. This proves (ii).
\end{proof}
\space

\section{Central isogenies and unramified parameters}\label{pi:discrete-start}

Section~\ref{pi:central-descent} proves that every elliptic semisimple
parameter occurs on a generic supercuspidal representation, and compares
the $F_Wp_\theta$ along the simply connected cover of the derived group.
Occurrence comes from smooth restriction and central twisting. The
comparison of the $F_Wp_\theta$ is used for exhaustion in
\S\ref{pi:generation-s9}, after the simply connected case of the same rank
has been proved.
Section~\ref{pi:tame-depth} proves that for a split group a representation
whose semisimple parameter is tame has depth zero, and that one whose
semisimple parameter is unramified is unipotent. This starts the
induction of \S\ref{pi:generation}.

\subsection{Generic occurrence and descent along central isogenies}\label{pi:central-descent}

Let \(G/F\) be connected quasi-split reductive over a local function field of
any characteristic, with dual group \(\widehat G\), and \(G_{\rm sc}\to G\) the simply connected cover
of the derived group. Representations are complex and smooth, and the Fargues--Scholze
assignment is used with coefficients identified with \(\mathbb C\) and
compatible square roots. A Whittaker datum is fixed; it induces one on
\(G_{\rm sc}\). Here a semisimple parameter \emph{occurs on} an irreducible
representation if it is its Fargues--Scholze parameter.

\begin{theorem}[Occurrence]\label{pi:central-descent-result1}
\begin{enumerate}[(i)]
\item Every elliptic semisimple parameter occurs on a generic
supercuspidal representation.
\item Every semisimple parameter occurs on a generic irreducible
representation.
\item If a semisimple parameter is the semisimplification of a bounded
discrete \(L\)-parameter \(\Phi\), every generic irreducible representation
on which it occurs is a discrete series modulo center. If moreover the
homomorphism \(\gamma\) of \(\Phi\) is nontrivial, at least one of them has
proper supercuspidal support.
\item The same holds for essentially discrete parameters, after a real
central twist.
\end{enumerate}
\end{theorem}

The proof combines local occurrence from \S\ref{pi:split-descent}, smooth
restriction, central twisting and the pole test of \S\ref{pi:plancherel}.

\begin{theorem}[Descent from the simply connected cover]\label{pi:central-descent-result2}
Let \(\Phi\) be a bounded \(L\)-parameter that is discrete modulo center, with
semisimple parameter \(\theta\) and centralizer \(C\), and use the action
\(W\mapsto F_W\) at the fixed central character of
Theorem~\ref{pi:central-period-result1}. Suppose that on each simply
connected factor of \(G_{\rm sc}\), over its field of definition and for every
Whittaker datum, the translates of the generic member are the discrete series
with the projected semisimple parameter, as in
Theorem~\ref{pi:generation-result1}. Let \(p\) be a generic irreducible
representation with semisimple parameter \(\theta\)
(Theorem~\ref{pi:central-descent-result1}). Then:
\begin{enumerate}[(i)]
\item \(p\) is the only generic irreducible representation with semisimple
parameter \(\theta\), for the fixed Whittaker datum;
\item every irreducible discrete series modulo center of \(G(F)\) with
semisimple parameter \(\theta\) occurs in \(T_0p\), where
\(T_0=F_{k[\bar C]}\) and \(\bar C=C/Z\);
\item for every basic \(b\), \(W\mapsto F_Wp\) is an equivalence from the
finite-dimensional algebraic representations of \(C\) of central weight
\(-b\) onto the finite semisimple sums of discrete series with semisimple
parameter \(\theta\) on \(G_b(F)\).
\end{enumerate}
\end{theorem}

The proof is in \S\ref{pi:central-descent-s4}; in \S\ref{pi:generation-s9}
the theorem is applied after the simply connected groups of the same rank
have been treated. Part (i) uses the Plancherel pole test through the
occurrence theorem.

\subsubsection{Smooth restriction}\label{pi:central-descent-s1}

Take an extension
\[
1\longrightarrow U\longrightarrow G'\longrightarrow G\longrightarrow1,
\qquad G'_{\rm der}=G_{\rm sc},\qquad A=G'/G_{\rm sc},
\]
where \(U\) is an induced central torus. Construct it by the
permutation-lattice embedding of the kernel of central multiplication in
\S\ref{pi:finite-fibres-s3}. The map on local points from \(G'\) to
\(G\) is open and onto by smoothness and Hilbert 90. The map \(G'(F)\to A(F)\)
is open and onto by smoothness and local simply connected vanishing. Put \(Z'\)
equal to the maximal central torus of \(G'\). Then \(Z'(F)G_{\rm sc}(F)\) is closed and
cocompact by the isogeny \(Z'\to A\), since a finite map has closed image on
local points and its image here contains a multiple of \(A(F)\). The latter
assertion gives cocompactness on the valuation lattice. We will not require
openness of this subgroup.

\begin{lemma}\label{pi:central-descent-result3}
Restriction to \(G_{\rm sc}(F)\) of an irreducible smooth representation of \(G'(F)\)
has finite length and is semisimple, with a single conjugation orbit and
constant multiplicity. This applies to pullbacks from \(G(F)\), and also to the
analogous construction on any inner form. Discrete series modulo center
restrict to discrete series. In the quasi-split case the restriction of a generic
irreducible representation is multiplicity free, with one constituent generic for the given datum,
and each other constituent generic for a transported datum.
\end{lemma}

For a supercuspidal, finite generation over \(G_{\rm sc}(F)\) follows by decomposing the
generating orbit of one smooth vector using \(Z'(F)G_{\rm sc}(F)\) and its open
stabilizer. Any irreducible quotient as a \(G_{\rm sc}(F)\)-module is supercuspidal by the
isomorphism of corresponding radicals and exact Jacquet restriction. This
quotient splits since supercuspidals with finite center here are projective, by
the compact coefficient idempotent. The \(G'(F)\)-translates of that splitting
generate by irreducibility, so a finite sum of irreducible submodules suffices.

In general take a supercuspidal support in a Levi \(M'\) of \(P'\) in \(G'\).
The derived group of \(M'\) is simply connected. By the preceding case the
inducing representation has finite length over \(M'_{\rm der}(F)\), hence over
\((G_{\rm sc}\cap M')(F)\). The map \(M'(F)\to A(F)\) is onto: \(G_{\rm sc}\cap M'\) is a Levi in
\(G_{\rm sc}\), with trivial \(H^1\) over \(F\) since the map of its \(H^1\) to
\(H^1(F,G_{\rm sc})\) has trivial kernel. Indeed its \(H^1\) agrees with that of the
corresponding parabolic by the split unipotent radical, and \(G_{\rm sc}(F)\) acts
transitively on the rational parabolics of that type. Thus \(G'(F)=P'(F)G_{\rm sc}(F)\).
Restriction of normalized induction to \(G_{\rm sc}(F)\) is the corresponding induction
of the restriction by evaluating functions on that single orbit. The modulus
agrees on the common radical. The factorization is open by the smooth quotient
\(M'\to A\), so this works for the smooth functions in both directions. Finite
length follows by finite length of parabolic induction. Exact restriction
passes the bound to the desired subquotient. The socle is characteristic under
\(G'(F)\), hence everything. One conjugation orbit spans as above.

For square integrability, extend the vectors and linear forms of an individual
summand to the finite direct sum. The smooth dual for \(G_{\rm sc}(F)\) is smooth for
\(G'(F)\) here: for a \(G_{\rm sc}(F)\)-smooth form one can first take an averaging
subgroup of \(G_{\rm sc}(F)\) normalized by a compact open of \(G'(F)\) (shrink the
latter to stabilize a fixed compact open, using compactness and continuity).
Its invariant space is finite dimensional by the finite-length restriction, and
a smaller ambient open fixes that space pointwise. Thus the relevant matrix
coefficients extend. Integrate their absolute squares modulo \(Z'(F)\), using
the closed subgroup \(Z'(F)G_{\rm sc}(F)\) and Haar disintegration. The inner integrals
are over \(G_{\rm sc}(F)\) modulo a finite central subgroup. Right invariance by an
ambient open makes the inner integral at the identity constant on an open in
the quotient, so finite. Passing from \(G\) to \(G'\) does not affect square
integrability modulo center since the kernel is central and the preimage of the
center is the center by the adjoint identification. Finally on the common
maximal unipotent group the Whittaker functor is unchanged. Multiplicity one
\cite[Theorem 4.1]{MT} and conjugacy give the last assertion. This proves
Lemma~\ref{pi:central-descent-result3}.

\subsubsection{Producing a representation with the prescribed
lift}\label{pi:central-descent-s2}

Let \(\theta\) be elliptic. Its projection \(\bar\theta\) to \({}^LG_{\rm sc}\) is
elliptic, by the invariant direct sum of the dual central and derived Lie
algebras. The properties of the Fargues--Scholze assignment used here are \cite[Theorem
I.9.6(i)--(iii),(v)--(viii) and \S~IX.6]{iiaFS}.

Decompose \(G_{\rm sc}\) into restrictions of scalars of simply connected absolutely
simple groups. For each transitive set of dual factors restrict the Weil
homomorphism to the stabilizer of one factor and project there. This is nonabelian
Shapiro in degree one: a choice of transporters from that factor fixes all the
others by conjugation, and a compatible centralizer tuple is determined by its
entry at that factor. In particular each such projected centralizer is finite
and the parameter is determined up to conjugacy by the resulting homomorphisms.
Apply split descent (\S\ref{pi:split-descent}) over the individual fields with
the induced Whittaker data. The exterior tensor is a generic supercuspidal
\(\sigma\) of \(G_{\rm sc}(F)\) with parameter \(\bar\theta\). The empty product is
allowed.

Choose a smooth unitary character of \(Z'(F)\) agreeing on \(Z'(F)\cap G_{\rm sc}(F)\)
with the central character of \(\sigma\). The intersection is finite. Quotient
by a disjoint small open subgroup and use divisibility of the circle. The
representation \(\sigma\) is unitary since its center is finite and its
coefficients are compactly supported. Extend it with the chosen character to
\(N=Z'(F)G_{\rm sc}(F)\). This extension is smooth for the subspace topology: central
multiplication is finite and gives a closed quotient map onto its image on
local points. The unitary induction to \(G'(F)\) has a nonzero admissible
smooth part. Indeed the quotient is compact, a fixed compact open has finitely
many double cosets, and on each one values belong to the invariants of an open
compact of \(G_{\rm sc}(F)\) up to conjugation. Conversely use the orbit of the identity
under a sufficiently small compact open to extend any chosen nonzero value
there.

This smooth representation contains an irreducible subrepresentation. For a fixed
open compact with nonzero invariants, among the nonzero submodules generated by
their invariants for that compact choose one of minimal invariant dimension. A
proper submodule with nonzero invariants contradicts minimality. A submodule
with zero invariants is orthogonal to the generating subspace by averaging,
hence to its translates by unitarity, also impossible. Call the resulting
irreducible subrepresentation \(\pi'_0\). Evaluation at the identity maps its restriction onto
\(\sigma\), since all translates are available. Lemma~\ref{pi:central-descent-result3} implies
that \(\pi'_0\) is generic for the fixed datum. It is also supercuspidal
since the restricted orbit is supercuspidal and the radicals are the same.

The dual map \(\widehat G\hookrightarrow \widehat G'=\widehat{G'}\) is injective with quotient
\(\widehat U\), and \(\widehat G'\to\widehat{G_{\rm sc}}\) has kernel \(\widehat A=Z(\widehat G')\). In
compatible frames the parameter of \(\pi'_0\) and the image \(\theta'\) of
\(\theta\) differ by an \(\widehat A\)-cocycle. Twist by the corresponding
character of \(A(F)\) to give \(\pi'\) with exactly \(\theta'\). It remains
generic and supercuspidal. The central torus \(U(F)\) now acts trivially: apply
the compatibility of the Fargues--Scholze assignment to \(U\times G'\to G'\) and use the trivial projection of
\(\theta'\) to \(\widehat U\). Therefore \(\pi'\) descends to an irreducible
\(\pi\) of \(G(F)\).

Conjugacy in \(\widehat G'\) of two Weil homomorphisms coming from \(G\) implies
their conjugacy in \(\widehat G\). A conjugator projects to \(\widehat U^{W_F}\), which is
connected since \(U\) is induced. It lifts to \(\widehat A^{W_F}\), since
\(\widehat A\to\widehat U\) is onto and its differential is onto on invariants
by finite-group averaging. For surjectivity before taking invariants use that
\(U\to A\) has finite kernel. Divide the conjugator by this central fixed lift.
The resulting conjugator belongs to \(\widehat G\). This proves the prescribed parameter
assertion, including when a central power map on local points has infinite
cokernel.

For a general semisimple parameter centralize a maximal torus of its dual
centralizer. Move a generic cocharacter to the closed dominant chamber. Its
dominant representative is invariant under the based action, since every element of the Weil group
preserves its conjugacy class. The Weil homomorphism in this frame lies in the
resulting standard \(L\)-Levi and is elliptic there by maximality. Apply the
result just proved to that quasi-split Levi. Whittaker heredity and exactness
give a generic subquotient of normalized induction, with the required semisimple parameter
by parabolic compatibility. Apply Proposition~\ref{pi:plancherel-prop}(i)
when the semisimple parameter has a bounded discrete completion. A nontrivial Deligne
grading commutes with the semisimple parameter and is noncentral, so the Levi in this
construction is proper in that case. This proves
Theorem~\ref{pi:central-descent-result1}.

\subsubsection{The two stabilizers and a Gram identity}\label{pi:central-descent-s3}

For a bounded discrete \(L\)-parameter \(\Phi\) with semisimple parameter \(\theta\), put
\[
C=Z_{\widehat G}(\Phi),\quad Z=Z(\widehat G)^{W_F},\quad \bar C=C/Z,\quad
C_*=Z_{\widehat{G_{\rm sc}}}(\bar\Phi),\qquad e=[C_*:\bar C].
\]
Here \(\bar C\hookrightarrow C_*\) and both groups are finite. Consider smooth
characters \(X\) of \(G(F)\) trivial on the image of \(G_{\rm sc}(F)\). Then
\begin{equation}\label{pi:central-descent-2}
X=H^1(W_F,Z(\widehat G)),\qquad
1\longrightarrow \bar C\longrightarrow C_*
\longrightarrow X_\Phi=X_\theta\longrightarrow1 ,
\end{equation}
where the subscripts denote stabilizers for twisting and the cohomology uses
smooth Weil cocycles, whose restrictions to inertia factor through a finite
quotient by an open normal subgroup acting trivially on the coefficient group.

In fact \(X\) is the group of smooth characters of \(A(F)\) trivial on
\(U(F)\), by the open surjections above. The dual sequence
\[
1\longrightarrow Z(\widehat G)\longrightarrow\widehat A
\longrightarrow\widehat U\longrightarrow1
\]
is exact, including the possibly disconnected kernel: \(\widehat G\cap Z(\widehat G')=Z(\widehat G)\)
since \(\widehat G\) contains the derived group of \(\widehat G'\). Surjectivity on fixed points
was proved above. The first identification follows by torus reciprocity and
functoriality. The comparison with twisting on \(G\) follows upstairs on \(G'\)
and descends by the conjugator argument. A member of \(C_*\) lifted to \(\widehat G\)
gives the central discrepancy cocycle under conjugation of the section. The
lift commutes with the triple since any discrepancy on the triple is a
homomorphism from \({\rm SL}_2\) into the center. This is a homomorphism to
cohomology with kernel \(\bar C\) and image \(X_\Phi\). Conversely, a conjugator
giving a stabilizing twist of \(\theta\) can be multiplied by a central element
to lie in \(\widehat G_{\rm der}\). Its discrepancy is then in the \emph{finite}
\(Z(\widehat G)\cap \widehat G_{\rm der}\), so the twist of the bounded completion remains
bounded. By bounded uniqueness (Lemma~\ref{pi:unique-open}), whose Lie argument
also works with a central torus, the twist fixes \(\Phi\). This proves
\eqref{pi:central-descent-2}. In the essentially bounded case first untwist.

Write \(r\) for restriction and use the orthonormal bases of irreducible
representations given by the finite discrete series lists of the two semisimple parameters. Finiteness also follows,
independently, from Theorem~\ref{pi:breaks}. For any two members
\(Q,Q'\) on the quasi-split group one has
\begin{equation}\label{pi:central-descent-3}
\langle rQ,rQ'\rangle
= \sum_{\chi\in X_\Phi}\langle Q,\chi Q'\rangle .
\end{equation}
Indeed the space \({\rm Hom}_{G_{\rm sc}(F)}(rQ,rQ')\) is finite-dimensional.
Conjugation on it
factors through \(G(F)/{\rm im}\,G_{\rm sc}(F)\) and is smooth. To see the latter, fix a
finite set of generators of \(rQ\) and an ambient compact open fixing them and
their images. Every conjugate of the intertwiner by this open is still a
\(G_{\rm sc}(F)\)-map and agrees on the generators. The center acts by a single scalar
character. The quotient modulo the center and the derived image is compact, by
the calculation with \(G'\). Thus the action is a direct sum of characters: the
image modulo scalar matrices is finite by smoothness, each matrix has some
positive power scalar and the matrices commute. Each weight space has dimension
at most one by Schur and detects exactly the corresponding twist isomorphism,
up to inversion of the character. Such a twist fixes \(\theta\), hence belongs
to \(X_\Phi\). Conversely each such isomorphism gives the weight space. All
twists in \eqref{pi:central-descent-2} preserve the discrete list. This
establishes \eqref{pi:central-descent-3} and its bilinear extension on real
multiplicity vectors.

\subsubsection{The comparison on the generic member suffices}\label{pi:central-descent-s4}

We first collect the data on the cover and on \(G\) that enter the proof of
Theorem~\ref{pi:central-descent-result2}, together with the regular comparison
\eqref{pi:regular-restriction}.

\begin{itemize}
\item On the
cover, use the statement for the simply connected factors in
Theorem~\ref{pi:central-descent-result2}. In the product basis put
\(d_{X_*}\) equal to the dimension of the enhancement of \(X_*\), normalized
by the distinguished generic member \(p_*\). The regular matrix is \(T_*=d
d^{\mathsf t}\), \(\|d\|^2=|C_*|\), \(d_{p_*}=1\), and every member generic for
\emph{any} datum has an enhancement of dimension one. Indeed, for a second
datum the same statement gives a generic member \(p'_*\) and the vector \(d'\)
of enhancement dimensions normalized by it, with \(T_*=d'd'^{\mathsf t}\) and
\(d'_{p'_*}=1\). The regular operation \(F_{k[C_*]}\), whose matrix is
\(T_*\), does not involve the datum, and \(d,d'\) have nonnegative entries;
hence \(d'=d\) and \(d_{p'_*}=1\). The factorization of \(C_*\) is Shapiro's
lemma as above, and the matrix here is the tensor product of the matrices of
the factors.
\item On
\(G\) use the semisimple categories of the discrete series with semisimple
parameter \(\theta\), graded by basic classes.
Theorem~\ref{pi:central-period-result1} supplies the unital action in degree
zero \(W\mapsto F_W\) of the finite-dimensional algebraic representations of
\(C\), with its tensor adjunctions, taking finite objects to finite objects.
The degree of a homogeneous representation of \(C\) acting through
\(\mathcal H\) is minus its \(Z\)-weight in the positive convention for the
regular kernel. Put \(T_0=F_{k[\bar C]}\) on the quasi-split form, take
\emph{one} generic member \(p\) for the fixed datum by the occurrence
theorem (Theorem~\ref{pi:central-descent-result1}), and write \(v=T_0p\).
\end{itemize}

\begin{proof}[Proof of Theorem~\ref{pi:central-descent-result2}]
The two identities just recalled, \eqref{pi:regular-restriction} at \(p\) and
\eqref{pi:central-descent-3} extended bilinearly, give
\begin{equation}\label{pi:central-descent-4}
 e\,rv=d\,\langle d,rp\rangle,\qquad
 \|ru\|^2=\sum_{\chi\in X_\Phi}\langle u,\chi u\rangle\le e\|u\|^2
\end{equation}
for every real multiplicity vector \(u\) on the quasi-split form. Indeed
\(T_*=dd^{\mathsf t}\) and \(|X_\Phi|=e\) by \eqref{pi:central-descent-2}, and
each \(\chi\) permutes the orthonormal basis, so \(\langle u,\chi u\rangle\le
\|u\|^2\). The defect in the inequality is
\[
 e\|u\|^2-\|ru\|^2=\tfrac12\sum_{\chi\in X_\Phi}\|u-\chi u\|^2\ \ge0 ,
\]
so equality holds exactly for the vectors \(u\) fixed by every twist in
\(X_\Phi\).

By Lemma~\ref{pi:central-descent-result3}, \(rp\) is multiplicity free,
contains \(p_*\), and each of its constituents is generic for some datum, hence
has coordinate one in \(d\). Therefore \(\langle d,rp\rangle=\|rp\|^2\). The
unit in the regular coefficient gives \([v:p]\ge1\), and the
\(p_*\)-coordinate of the first identity in \eqref{pi:central-descent-4},
where \(d_{p_*}=1\), gives
\[
 e\le e[v:p]\le e[rv:p_*]=\|rp\|^2\le e ;
\]
the second inequality holds because \(p_*\) occurs once in \(rp\), and the last
one is \eqref{pi:central-descent-4} for \(u=p\). Thus \([v:p]=1\), the defect for \(u=p\) vanishes, so every twist in
\(X_\Phi\) fixes \(p\), and the first identity gives \(rv=d\) in every
coordinate. Any other member \(Q\) generic for our datum is a discrete series
modulo center by Theorem~\ref{pi:central-descent-result1}(iii), and \(rQ\) also
contains \(p_*\). Then \eqref{pi:central-descent-3} gives \(Q=\chi p\) for some
\(\chi\in X_\Phi\), so \(Q=p\). This proves (i).

By self-adjointness and \(T_0^2=|\bar C|T_0\) we have
\(\|v\|^2=\langle p,T_0^2p\rangle=|\bar C|[v:p]=|\bar C|\). Consequently
\(\|rv\|^2=\|d\|^2=|C_*|=e|\bar C|=e\|v\|^2\), and the defect formula shows
that every twist in \(X_\Phi\) fixes the entire multiplicity vector \(v\).

Let \(Q\) be an irreducible discrete series modulo center of
\(G(F)\) with semisimple parameter \(\theta\). By
Lemma~\ref{pi:central-descent-result3} and \cite[Theorem I.9.6(v)]{iiaFS},
\(rQ\) is a nonzero sum of members of the discrete series list of the
projected semisimple parameter, on which every coordinate of \(d\) is
positive. Hence \eqref{pi:central-descent-3} gives
\[
0<\langle rQ,d\rangle=\langle rQ,rv\rangle
=\sum_{\chi\in X_\Phi}\langle Q,\chi v\rangle=e[\,v:Q\,].
\]
This proves (ii), generation on the quasi-split form, without applying the
regular comparison at \(Q\).

Finally \([T_0p:p]=1\) and the rule relating basic classes and central
weights give \({\rm Hom}(p,F_Wp)=W^C\) by
the unit map. Indeed every nontrivial irreducible representation of weight zero occurs in \(\mathbb
C[\bar C]\) and its contribution must vanish. Tensor adjunction proves full
faithfulness of \(W\mapsto F_Wp\). Every irreducible discrete series \(Q_b\)
with semisimple parameter \(\theta\) in another component
admits a finite nonzero action into the quasi-split form: take a representation
of \(C\) of weight \(b\), available by the weight calculation
of Lemma~\ref{pi:weight}, and use the unit summand in the product with
its dual to see nonvanishing. A summand on the quasi-split form is generated, so by adjunction
\(Q_b\) is a summand of a generated object. Full faithfulness and idempotent
completeness give essential surjectivity. This proves (iii), also after allowing arbitrary sums or passing to the derived
categories of these semisimple hearts.
\end{proof}

\emph{Positive convention.} At a discrete parameter the regular kernel on a
fixed basic form \(b\) has the two commuting actions
\[
\mathcal K_b=\bigoplus_{\lambda|_Z=b} F_{\lambda^\vee}p\boxtimes\lambda,
\qquad
\pi_\lambda={\rm Hom}_C(\lambda,\mathcal K_b),\quad
\lambda_Q={\rm Hom}_{G_b(F)}(Q,\mathcal K_b).
\]
Here the index is over irreducible representations \(\lambda\) of \(C\). The right central weight is \(b\).
The two formulas are inverse on irreducible representations, and the regular kernels recover objects by
matrix-algebra evaluation in this heart. In particular the endomorphism algebra
of the smooth factor is the product of \({\rm End}(\lambda)\) over the
displayed finite set. Each basic class contributes a finite nonzero summand:
indeed \(C_d=1\) here, and \eqref{pi:relevance} gives dimension \([C:Z]\) for
its regular coefficient. The sum over all basic classes has finite length
exactly when \(X^*(Z)\) is finite, that is, when \(Z^\circ=1\).
\space
\subsection{Depth zero and unramified semisimple parameters}\label{pi:tame-depth}

\begin{theorem}\label{pi:tame-depth-result1}
Let \(G\) be split connected reductive over a local function field
\(F=\mathbb F_q((t))\), of arbitrary residue characteristic \(p\). If the semisimple
Fargues--Scholze parameter of an irreducible smooth complex representation is
trivial on wild inertia, the representation has depth zero, in the convention
that a parahoric radical fixes a nonzero vector.
\end{theorem}

This is the direction needed on the split initial group. The proof runs as
follows. A symmetric polynomial in the eigenvalues of the parameter at
finitely many elements of wild inertia gives an integral excursion operator
projecting onto the representations with tame semisimple parameter. Through the Tate-cohomology base change of
\cite[Proposition 7.5.2, Lemma 8.2.1, Theorem 8.7.1]{piFen}, with compatible
positive square roots as in \cite[Theorem 1.1]{iiaMS}, this projector is
compared at two levels along a cyclic extension of large prime degree
(\S\ref{pi:tame-depth-s1}). A tame representation of positive depth contains a
semistable character of minimal positive depth (\S\ref{pi:tame-depth-s2}). The
comparison transports it up a tower of cyclic extensions whose prime degrees
avoid the finitely many denominators attached to \emph{one} point of the
building. This gives tame representations of unbounded depth over isomorphic
fields, contrary to the common level theorem (\S\ref{pi:tame-depth-s3}).

\subsubsection{An integral wild projector at a pair of levels}\label{pi:tame-depth-s1}

Let \(E/F\) be cyclic of large prime degree \(\ell\ne p\), with group
\(\Sigma\). We may and will take both primes used later larger than the fixed
component order of the algebraic center of \(G\). For
\(G_\Sigma=\operatorname{Res}_{E/F}G_E\) the corresponding order over an algebraic
closure has no additional prime divisors. Let \(K\subset G(E)\) be a stable
compact open pro-\(p\) subgroup, \(K_0=K^\Sigma\). Normalize each level to have
volume one in its own group. Write \(Z_E,Z_F\) for the corresponding central
Hecke idempotents acting by one on the indicated level spaces of tame
parameters and zero on the others. We will construct them integrally over a
finite extension of \(\mathbb Z_\ell\) and prove that on residual Hecke
algebras
\begin{equation}\label{pi:tame-depth-1}
\operatorname{Br}_K(\bar Z_E)=\bar Z_F.
\end{equation}
Here \(\operatorname{Br}_K\) on the invariant algebra means restriction of
functions to \(G(F)\). Indeed the degree-zero Tate cohomology of the upper
permutation module is the permutation module on fixed cosets, since the
nonfixed orbits are free. The fixed cosets identify with \(G(F)/K_0\) by
vanishing of \(H^1(\Sigma,K)\) for pro-\(p\) coefficients (finite coprime
complements and compactness). An invariant endomorphism acts by its entries on
these cosets. This proves multiplicativity in these normalizations.

The extension is tame. The wild group \(P\) is the same on both sides and has
trivial action on the dual groups. By \cite[Theorem I.9.6(vii)
and Proposition IX.6.3]{iiaFS}, killing \(P\) on the \(G_\Sigma\)-side is the
same as killing \(P\) for \(G_E\). Under Shapiro the conjugate factors are
restrictions to Weil translates of \(P\). At each of the two fixed levels, the
wild restrictions in characteristic zero range over a finite list up to
conjugacy. Only fixed-level Bernstein finiteness, induction compatibility and
twisting are needed for this direction. Each wild image is a finite
\(p\)-group. Choose finitely many \(w_j\in P\) detecting every nontrivial
restriction in the two lists, and one \(p\)-power \(N\) killing all these
finite images.

Choose an integral free representation \(V\) of \(\widehat G\) whose weights
generate the character lattice of a maximal torus. Integral highest weight
modules suffice, since differences of dominant weights generate that lattice.
For \(\widehat{G_\Sigma}\) use the sum \(V_{G_\Sigma}\) on the \(\ell\) factors permuted by Weil
and \(\Sigma\). For eigenvalues \(x_i\) of an operator on a \(d\)-dimensional
representation set
\[
B_N(x_1,\ldots,x_d)=
\prod_{i=1}^{d}\frac{1+x_i+\cdots+x_i^{N-1}}{N}.
\]
It is a polynomial in the characteristic coefficients over \(\mathbb Z[1/p]\),
by symmetric polynomial theory. On elements of order dividing \(N\) over
characteristic zero it is the indicator that all eigenvalues are one. On our
dual groups this detects identity, by semisimplicity of finite-order elements
and the weight condition. Use the product of these functions on \(V_{G_\Sigma}(w_j)\) as an
integral excursion operator \(Z\). This notation means applying the class function to
the group coordinate at the given Weil argument, not taking the trace on
fixed vectors. Define the analogous excursion on \(G\) with \(V\).

The integral action is the excursion construction of \cite[Theorem VIII.4.1 and
\S~IX.5]{iiaFS}, evaluated on compact induction from the pro-\(p\) level on the
basic stratum. In particular the polynomial uses exterior characters and
integral invariant creation and contraction, with the indicated finite Weil
permutation in the upper representation. On wild arguments the cyclotomic
normalization is trivial. Reduction is the corresponding excursion on the
reduced compact induction by coefficient compatibility. In characteristic zero
the evaluations above identify the operators exactly with the Hecke idempotents
claimed. To see the equality inside a corner, the corner over characteristic
zero is semiprimitive. Transport to \(\mathbb C\), and if \(a\ne0\) were in its
Jacobson radical then \(a^{\ast}*a\) would have a nonzero spectral value in the
faithful regular representation, contradicting invertibility of \(1-ca^{\ast}*a\)
for all scalars \(c\). Irreducible modules of a corner come from smooth irreducible representations by
the idempotent correspondence. Thus equality on all those modules suffices. The
resulting idempotent identities hold integrally as the permutation module and
compact Hecke algebra are torsion-free.

In more detail, for \eqref{pi:tame-depth-1}, \cite[Theorem 8.7.1]{piFen} compares the
\emph{normed} excursion action upstairs to the native action downstairs. In
\cite[\S\S8.5.4--6]{piFen}, for an invariant element defined over the transported prime
field, the former is the native Tate action of its \(\ell\)-th power. The
reduction of \(Z\) meets these conditions. It is invariant by permutation of
the factors, its coefficients reduce to \(\mathbb F_\ell\), and the transported
Frobenius correction of \cite[Remark 8.5.4]{piFen} is unramified, so is absent at all
\(w_j\). As the upper operator is already an idempotent this power has the
identical action. The Tate action on the permutation module is therefore
\(\operatorname{Br}_K(\bar Z_E)\). Any choice of the equivariant identification
in \cite[(8.7.1)]{piFen} gives the same answer since the lower native operator is central,
and the fixed-coset identification is \(G(F)\)-equivariant.

By \cite[Proposition 7.5.2]{piFen} the cyclic base change homomorphism in
\(c\)-group coordinates is diagonal with unchanged Weil argument. By \cite[Lemma
8.2.1]{piFen} substitution is on the free tuple component, so one is comparing
operators and not just their values at residual semisimple points. On these
wild arguments the substitution replaces \(V_{G_\Sigma}\) by \(\ell\) copies of \(V\).
The polynomial is multiplicative in direct sums, hence the substituted function
is exactly the \(\ell\)-th power of the lower one, already by an integral
polynomial identity. Its action is the lower idempotent again. This proves
\eqref{pi:tame-depth-1}, including possible nilpotents in the modular Hecke
algebra.

\subsubsection{A minimal positive-depth character}\label{pi:tame-depth-s2}

Suppose there is a tame irreducible representation of positive depth \(r\). Take a point \(x\)
attaining the depth in the split apartment with a hyperspecial origin. In the
reduced building one may move a minimizing sequence into a closed alcove. At a
converging subsequence, every generator at a strict depth above the limiting
threshold eventually belongs to the corresponding strict group along the
sequence. There are finitely many minimal integral root exponents to check, and
the same assertion on the torus. Thus the group at the limiting strict
threshold fixes a vector. Central real translations do not affect these groups.

Put \(J=G_{x,r}\), \(J^+=G_{x,r+}\), \(V_x=J/J^+\). We use the split
description of the Moy--Prasad quotients, compare
\cite[\S\S2.4--2.5]{piFin}. The connected reductive quotient \(H_x\) at zero has
roots with \(\alpha(x)\in\mathbb Z\). The vector group \(V_x\) has one residue
coordinate for each root with \(r-\alpha(x)\in\mathbb Z\), and the toral
residue space if \(r\in\mathbb Z\). The root coordinate uses the power
\(t^{r-\alpha(x)}\). These assertions follow from the split ordered root
subgroups and the depth commutator bounds. The parahoric radical acts trivially
and the connected quotient acts algebraically, with this same construction over
residue extensions.

Fix a nontrivial additive character \(\psi\) of the residue field and a
functional \(\lambda\in V_x^*(\mathbb F_q)\) for which \(\psi\lambda\) occurs on
\((J^+)\)-invariants. It is nonzero since otherwise the depth could be
decreased. It is geometrically semistable, meaning that the closure of its
\(H_x\)-orbit omits zero. Otherwise \cite[Theorem 7]{piKem} over the perfect
residue field gives a rational cocharacter contracting it. After conjugation
over \(\mathbb F_q\) and lifting the conjugator to the parahoric, take this cocharacter
\(\mu\) in the split torus. Then \(\lambda\) is supported on root lines with
\(\langle\alpha,\mu\rangle<0\), with zero toral part. At \(x+\epsilon\mu\) the
group at strict depth \(r-\epsilon/2\) is contained in \(J\) and has image
avoiding all those lines for sufficiently small \(\epsilon>0\). This follows by
the same finite affine inequalities. The character vector is fixed there, a
contradiction.

Conversely, an irreducible containing such a semistable character must have
depth \(r\). It has a strict depth \(r\) invariant. If a smaller strict depth
group at \(y\) fixed a vector, some translate of that vector would have nonzero
projection onto the character, by irreducibility. Replace \(y\) by the
translated point. Thus the character is trivial on the intersection of \(J\)
with that smaller strict depth group. Use an apartment through \(x,y\),
changing apartments by the connected parahoric at \(x\), hence preserving
geometric semistability. For this standard building fact one may match a
chamber through \(x\) by the connected residue action and then match apartments
by the Iwahori. In these coordinates the intersection contains the entire toral
contribution and every root coordinate of \(V_x\) with \(\alpha(y-x)\ge0\).
Hence support is possible only for \(\alpha(y-x)<0\), using nondegeneracy of
the pairing with \(\psi\) on each full residue line. Approximate the direction
by a rational one preserving these strict signs and scale to an integral
cocharacter. It contracts the functional, a contradiction.

\subsubsection{Transporting a character and choosing the two
primes}\label{pi:tame-depth-s3}

At a cyclic step as above suppose an upper pair \(J_E,J_E^+\) has fixed
subgroups \(J,J^+\), and a \(\Sigma\)-invariant character on \(J_E/J_E^+\)
restricts to the given one. Take \(K=J_E^+\) in \eqref{pi:tame-depth-1}. The
corresponding compact character idempotents \(a_E,a_F\) at these levels are
integral at \(\ell\), since the indices are \(p\)-powers and character values
are \(p\)-power roots of unity. The two indices agree modulo \(\ell\) by orbit
counting on the quotient and coprime \(H^1\)-vanishing. Thus
\(\operatorname{Br}_K(\bar a_E)=\bar a_F\). The lower characteristic-zero
product \(Z_Fa_F\) is nonzero on the given irreducible representation. Being an integral idempotent
it has nonzero reduction. Otherwise iteration of its square would put all
coefficients in arbitrarily high powers of the maximal ideal of a finite
coefficient DVR. By multiplicativity and \eqref{pi:tame-depth-1},
\(Z_Ea_E\ne0\) in characteristic zero. It acts nontrivially on some irreducible representation by
semiprimitivity. Thus an upper tame irreducible representation containing the given character
exists. Changing the auxiliary prime in this argument
preserves the complex Fargues--Scholze parameter by \cite{iiaMS}.

Consider the finite list of real numbers
\[
r,\qquad \alpha(x),\qquad r-\alpha(x)
\quad(\alpha\text{ any root}).
\]
Choose an odd prime \(b\ne p\) larger than \(q\), all the denominators of the
\emph{rational} numbers in this list, and any fixed prime-size exclusions
above. First take the unramified extension of degree \(b\), using \(\ell=b\) in
\eqref{pi:tame-depth-1}. The point, depth, residue quotient and grading are
unchanged except for scalar extension to \(\mathbb F_{q^b}\). Take the character with the
extended functional and additive character
\[
z\longmapsto
\psi\big(b^{-1}\operatorname{Tr}_{\mathbb F_{q^b}/\mathbb F_q}(z)\big).
\]
It is invariant, restricts exactly to the lower character and remains
semistable. The group and quotient fixed-point assertions follow from the
ordered coordinates. We obtain a tame irreducible representation of depth \(r\) over \(\mathbb F_{q^b}((t))\).

Now take any prime \(d\) dividing \(1+q+\cdots+q^{b-1}\). It does not divide
\(q-1\), since the greatest common divisor divides \(b>q\) and \(b\) is prime.
Thus \(q\) has order \(b\) modulo \(d\), so \(d>b\) and \(d\ne p\). The field
\(\mathbb F_{q^b}\) contains \(\mu_d\). Repeat the totally ramified cyclic steps
\(t_{j+1}^d=t_j\), \(t_0=t\), using \(\ell=d\). At the \(j\)-th stage use
\(x_j=d^jx,\ r_j=d^jr\). Multiplication by \(d^j\) does not turn \emph{any} of
the nonintegral numbers in the displayed list into an integer. In particular
neither the residue root system nor the list of graded lines gains any new
member.

More explicitly, from one step to the next every exponent on a surviving root
in degree zero or \(r_j\) of the grading is multiplied by \(d\), and the same holds
for any toral degree. Thus the residue group and the representation on the graded vector
space identify by the inclusions on root and torus coordinates. This is an
identification of algebraic actions, since the identical formulas work after
every finite extension of the residue field and conjugation commutes with
inclusion. The Galois group acts trivially on these graded coordinates as every
surviving exponent is divisible by \(d\). Ordered positive-depth coordinates
give the fixed subgroups, since on the lower field all valuations scale by
exactly \(d\), including the strict inequalities. Hence the same functional and
character meet the hypotheses of the preceding transport at every step. By
induction there are tame irreducible representations of depths \(d^jr\).

All fields in this last sequence are isomorphic to \(\mathbb F_{q^b}((t))\) by their named
uniformizers and the split group is the same. The semisimple assignment is
natural under field isomorphism by its construction, and triviality on wild
inertia is invariant under them. The common level theorem
(\S\ref{pi:finite-fibres}) for wild bound zero over this one field supplies a
uniform depth bound, since a fixed compact open contains some strict group at a
fixed point. This contradicts \(d^jr\to\infty\), which proves
Theorem~\ref{pi:tame-depth-result1}.

\paragraph{Cuspidal types in depth zero.}
For a point \(x\) of the building write \(K_x\) for the parahoric subgroup,
\(K_x^+\) for its pro-unipotent radical and \(H_x\) for the connected reductive
quotient, so that \(K_x/K_x^+=H_x(\mathbb F_q)\). Let \(\pi\) be an irreducible
smooth complex representation of depth zero of a split connected reductive
group over \(F\), that is, with \(\pi^{K_z^+}\ne0\) for some point \(z\). Then
there are a point \(x\) of the split apartment and a cuspidal irreducible
representation \(\tau\) of
\(H_x(\mathbb F_q)\) with
\begin{equation}\label{pi:tame-depth-type}
\operatorname{Hom}_{H_x(\mathbb F_q)}\bigl(\tau,\pi^{K_x^+}\bigr)\ne0 .
\end{equation}
By Theorem~\ref{pi:tame-depth-result1} this applies to every irreducible
representation whose semisimple parameter is trivial on wild inertia, of the
group itself and of each of its split Levi subgroups.

For the proof note that every point of the building is conjugate to a point of
the apartment, and that \(\pi^{K_{gx}^+}=\pi(g)\pi^{K_x^+}\). Among the points
\(x\) of the apartment with \(\pi^{K_x^+}\ne0\) choose one lying on the least
number of affine root hyperplanes \(\alpha+k=0\), with \(\alpha\) a root and
\(k\in\mathbb Z\). The nonzero representation \(\pi^{K_x^+}\) of the finite
group \(H_x(\mathbb F_q)\) contains an irreducible subrepresentation \(\tau\).
Suppose that \(\tau\) is not cuspidal. Then \(\tau\) has nonzero invariants
under the unipotent radical \(N\) of a proper parabolic subgroup of \(H_x\).
After conjugation by \(H_x(\mathbb F_q)\), which preserves \(\tau\), this
parabolic subgroup contains the image of the split torus, so it is attached to
a cocharacter \(\mu\) of that torus: its roots are the roots \(\alpha\) of
\(H_x\), that is, those with \(\alpha(x)\in\mathbb Z\), satisfying
\(\langle\alpha,\mu\rangle\ge0\), and \(N\) is generated by the root groups with
\(\langle\alpha,\mu\rangle>0\). Put \(y=x+\epsilon\mu\) with \(\epsilon>0\)
small. In the split root levels \(\lceil-\alpha(\cdot)\rceil\) and their strict
versions, the strict levels at \(y\) agree with those at \(x\), except for the
roots \(\alpha\) of \(H_x\) with \(\langle\alpha,\mu\rangle>0\), where they equal
the levels \(-\alpha(x)\) of \(K_x\); the toral parts agree. Hence
\(K_x^+\subset K_y^+\subset K_x\), and the image of \(K_y^+\) in
\(H_x(\mathbb F_q)\) is \(N(\mathbb F_q)\). Thus
\(\pi^{K_y^+}\supset\tau^{N(\mathbb F_q)}\ne0\). But \(y\) lies only on those
hyperplanes through \(x\) whose root satisfies \(\langle\alpha,\mu\rangle=0\),
which excludes at least one of them since \(N\ne1\). This contradicts the
choice of \(x\), so \(\tau\) is cuspidal.

\subsubsection{Unramified semisimple parameters}\label{pi:tame-depth-s4}

\begin{corollary}\label{pi:tame-depth-result2}
For split connected reductive \(G\) over \(F\), an irreducible representation with
unramified semisimple parameter is unipotent in the sense of containing a type from a
cuspidal unipotent representation of a parahoric quotient. Among those with any
one such parameter there is exactly one generic irreducible representation for
each Whittaker datum. It occurs with multiplicity one in the corresponding unramified
principal series. If the semisimple Frobenius value \(s\) is bounded with
connected dual centralizer, the principal series is irreducible, spherical, and
generic for every datum.
\end{corollary}

Section~\ref{pi:generation} uses the corollary to start its induction, and
\S\ref{pi:split-descent} uses it to identify the local factors with Iwahori
invariants and to count Whittaker lines at the top of the tower. The argument
at a parahoric works for an arbitrary facet, even for an unbounded semisimple parameter.

\paragraph{From the inertia to a finite type.}

By Theorem~\ref{pi:tame-depth-result1} and \eqref{pi:tame-depth-type}, take a
point \(x\) of the apartment and a cuspidal irreducible representation \(\tau\)
of \(H_x(\mathbb F_q)\) with a nonzero map to \(\pi^{K_x^+}\).

Use \cite[Theorems 4.1.6, 4.3.7 and (4.12)--(4.13)]{piEt}, with
characteristic-zero coefficients, and \cite[Theorem C]{iiaLHold}. The geometric
parameter of \(\tau\) maps to the semisimple tame-generator class of the
Fargues--Scholze parameter. The map is on the \emph{same torus}, from quotient by
\(W_x\) to quotient by \(W\). Thus the inverse image of the identity on
geometric points is just the identity. This proves that \(\tau\) is unipotent,
which is exactly \cite[Remark 4.118]{piZh2} by compact adjunction.

It suffices to know this identification for supercuspidal representations,
which \cite[Corollary 4.8.4, p.~159]{piEt} treats explicitly; the depth-zero
version is \cite[Theorem 4.1.6]{piEt}. To reduce to that case, embed \(\pi\) as a subquotient of \(i_P^G\sigma\) for supercuspidal \(\sigma\)
on a split Levi \(M\). Its parameter is unramified, by compatibility of the
Fargues--Scholze assignment with parabolic induction and injectivity on the Levi
subgroup. Use exactness of compact invariants. In
\(P(F)\backslash G(F)/K_x\) choose apartment-normalizer representatives, by
Iwasawa at a hyperspecial point and finite Bruhat decomposition for an incident
Iwahori. In the summand with translated point \(y\), radical invariants are
finite parabolic induction in \(H_y(\mathbb F_q)\) of
\[
\sigma^{M(F)_{y,0+}}
\quad\text{on the quotient for } M(F)_{y,0}.
\]
Indeed values on \(K_y\) are equivariant under \(P(F)\cap K_y\). Its
intersection with \(K_y^+\) projects onto \(M(F)_{y,0+}\), the modulus is one
there and on \(P(F)\cap K_y\), and its image in the finite quotient is the
parabolic cut out by the defining cocharacter of \(P\). These identities follow
from the split root levels \(\lceil-\alpha(y)\rceil\) and their strict
versions. If this finite parabolic is proper, no finite cuspidal occurs.
Otherwise the entire quotient is the Levi quotient and the transported \(\tau\)
is a depth-zero type of \(\sigma\). Apply the cuspidal theorem there.

\paragraph{The finite group, including small fields.}

For a split connected finite reductive group \(H\) of positive semisimple rank,
a unipotent cuspidal cannot have a Whittaker character on its maximal unipotent
given by nontrivial simple coordinates. We recall the count in the form needed
here. We can replace \(H\) by its adjoint group. Indeed \(R_T^H(1)\) is
computed on the Deligne--Lusztig variety of the Borel subgroup and is the restriction
of the corresponding virtual character for \(H_{\rm ad}\). Thus a unipotent
constituent comes from some unipotent constituent there. Maximal unipotents are
identified, and invariants under parabolic radicals vanish on that upstairs
constituent if they vanish on the constituent downstairs. For the latter
assertion the image of \(H(\mathbb F_q)\) is normal in \(H_{\rm ad}(\mathbb F_q)\) by the central
connecting map, and all summands of the restriction are conjugate. No
surjectivity on \(\mathbb F_q\)-points is required.

Let \(H\) now be adjoint of rank \(a\), with split maximal torus \(T\),
simple roots \(\Delta\), maximal unipotent subgroup \(U\) for the positive
roots and Whittaker character \(\psi\) as above, and let
\(\Gamma=\Ind_{U(\mathbb F_q)}^{H(\mathbb F_q)}\psi\) be the finite Gelfand--Graev representation.
We show that
\[
 \langle\Gamma,\Gamma\rangle=\sum_{I\subset\Delta}(q-1)^{a-|I|}=q^a .
\]
By the Bruhat decomposition the \((U(\mathbb F_q),U(\mathbb F_q))\)-double cosets in \(H(\mathbb F_q)\) have
representatives \(t\dot w\), with \(t\in T(\mathbb F_q)\) and \(w\) in the Weyl group
\(W\), and by Mackey's formula such a double coset contributes one to
\(\langle\Gamma,\Gamma\rangle\) exactly when
\[
 \psi(u)=\psi\bigl(t\dot w u\dot w^{-1}t^{-1}\bigr)
 \qquad\bigl(u\in U(\mathbb F_q)\cap\dot w^{-1}U(\mathbb F_q)\dot w\bigr),
\]
and zero otherwise. The intersection is the ordered product of the root
groups for the positive roots \(\beta\) with \(w\beta>0\). On each such root
group the two characters are nontrivial precisely when \(\beta\), respectively
\(w\beta\), is simple. So the condition requires that, for every positive
root \(\beta\) with \(w\beta>0\), \(\beta\) is simple if and only if \(w\beta\) is
simple.

Suppose this holds, and put \(I=\{\alpha\in\Delta:w\alpha>0\}\); then
\(wI\subset\Delta\). For a simple root \(\alpha\notin I\), the negative root
\(w\alpha\) has a nonzero coefficient outside \(wI\), by linear independence of
the simple roots. Hence a positive root outside the root subsystem generated
by \(I\) has an image with a strictly negative coefficient outside \(wI\), and
its image is negative. Consequently \(ww_I\) sends every simple root to a
negative root, where \(w_I\) is the longest element of the Weyl group of
\(I\), and \(w=w_0w_I\). Conversely, for each subset \(I\) and \(w=w_0w_I\),
the positive roots with positive image are precisely the positive roots of the
subsystem of \(I\), and \(w\) maps the simple roots of this subsystem to
simple roots. On the root group of each \(\alpha\in I\), the equality of the
two characters prescribes one value of \((w\alpha)(t)\), since \(\mathbb F_q^\times\)
acts simply transitively on the nontrivial additive characters of \(\mathbb F_q\); on
all the other root groups in the intersection both characters are trivial.
Since \(H\) is adjoint, the simple roots form a basis of the character group of
\(T\), so the elements \(t\) satisfying these \(|I|\) conditions number
\((q-1)^{a-|I|}\). Summing over \(I\) gives the displayed count.

There are exactly \(q^a\) geometric semisimple series. Count stable absolute
Weyl orbits on the dual torus by averaging \(\det(q-w)\) over the Weyl group,
the orders of the twisted fixed tori. In each stable orbit the sum counts one
stabilizer for each point, and the average is \(q^a\) since all positive
exterior powers of the reflection space have zero invariants by the reflecting
hyperplanes. Each orbit has a torus pair by finite torus duality. Distinct
geometric series are disjoint by \cite[\S6]{piDL}, see also
\cite[Theorem 6.6]{piRou}. Each has nonzero pairing with \(\Gamma\) by
\cite[Definition 1.4 and Theorem 1.6]{piDu}, since the alternating coefficient
for \emph{every} torus character has absolute value one. Hence there is exactly
one constituent of \(\Gamma\) in each series and its multiplicity is one. In
the identity series it already occurs in \(R_{\rm split}(1)\), Borel
induction. It cannot be cuspidal. The characters used here are trivial on the
rational points of the algebraic derived unipotent, even when these exceed the
abstract commutator subgroup.

\paragraph{From a Whittaker functional to principal series.}

Compose the surjection \({\rm c\!-\!Ind}_{K_x}^{G(F)}\tau\to\pi\) with the
Whittaker functional. Some Mackey summand on the maximal unipotent \(U(F)\)
contributes. As above choose a normalizer representative, now in
\(U(F)\backslash G(F)/K_x\), and translate \(x\) to \(y\). The intersection
with \(K_y\) maps onto the positive unipotent in the finite quotient by the
ordered root groups for positive roots integral at \(y\). The character on the
intersection must be trivial on its intersection with \(K_y^+\). Its induced
character uses only the ambient simple coordinates that survive, each a simple
root also in the finite system. If it misses a finite simple root, it kills the
radical of the corresponding maximal parabolic, contrary to finite cuspidality.
If the quotient has positive semisimple rank, the computation on the finite group
now gives a contradiction. Therefore \(K_x\) is an Iwahori \(I\) and \(\tau\) is trivial.

For clarity, \(\pi^I\ne0\) gives a nonzero torus Jacquet module with integral
torus invariants. Indeed take a strictly dominant translation \(t\) contracting
\(U\). If a nonzero invariant vector were killed by the Jacquet map, its
average over \(t^{-n}(I\cap U)t^n\) would vanish for some \(n\), by exhaustion.
The action of the double coset \(It^nI\) on the vector would then vanish by
Iwahori factorization, impossible by invertibility of the Iwahori--Matsumoto
basis elements. The Jacquet module, of finite length, thus has an unramified
irreducible quotient, by exact projection to integral torus invariants. Normalized
adjunction embeds \(\pi\) into an unramified principal series. The torus case
is immediate.

By torus reciprocity and normalized induction compatibility the possible
inducing characters form one Weyl orbit, determined by \(s\). Their principal
series have identical semisimplifications by the usual intertwining character
identity. Exact Whittaker coinvariants have dimension one on such a series, by
the open Bruhat cell (all other cells have a stabilizing simple root subgroup
with nontrivial character). This gives existence, uniqueness and multiplicity
one for the datum. Finally the Weyl stabilizer of \(s\) is the reflection
subgroup on the roots evaluating to one when its centralizer is connected, by
the Weyl group of that centralizer. Boundedness excludes the exceptional values
\(q^{\pm1}\). Kato's criterion \cite[Theorem 2.4]{Kato81}, as stated in
\cite[Theorem 1]{piHeb}, gives irreducibility. The hyperspecial line follows from the Iwasawa decomposition. This proves
Corollary~\ref{pi:tame-depth-result2}.
\space

\section{Two estimates from cyclic base change}\label{pi:comparison-fields}

This section proves the two estimates of \S\ref{pi:generation-s3}: a
bound for the rank of the elliptic pairing of discrete characters, and a
bound for the norm of the average Whittaker functional. Both compare the
trace formula of a lower group $G(F)$ with the twisted trace formula of
$G(E)$ for a cyclic extension $E/F$, in which $\sigma$-stable irreducible
representations of $G(E)$ contribute through an intertwiner of finite
order. Section~\ref{pi:cyclic-pairs} constructs enough pairs of matching
traces to detect a lower elliptic test function with nonzero stable sum.
Section~\ref{pi:whittaker-germ} computes the Whittaker germ, which fixes
the scale, and Section~\ref{pi:return-comparison} proves the two
estimates.

\subsection{Matching traces for cyclic base change}\label{pi:cyclic-pairs}

\begin{theorem}\label{pi:cyclic-pairs-result1}
Let \(G/F\) be quasi-split simply connected absolutely simple over a local
function field of any characteristic, and \(E/F\) any finite cyclic extension
with specified generator \(\sigma\), including the identity case, and use the
pinned action of \(\sigma\). If \(b_0\in C_c^\infty(G(F))\) has a nonzero stable
regular elliptic orbital sum, there exist finite linear combinations of traces
\(\Theta_F,\Theta_E\) of irreducible representations of \(G(F)\) and of \(\sigma\)-stable irreducible representations of \(G(E)\) with
chosen intertwiners of order dividing \([E:F]\), respectively, such that
\begin{itemize}
\item \(\Theta_F(b_0)\ne0\).
There is one semisimple parameter downstairs and all upper terms have its
restriction.
\item \(\Theta_F(b)=\Theta_E(a)\)
whenever the regular stable orbital sums of \(b,a\) agree as functions of the
product invariant, with zero used on missing fibers. This includes arbitrary
compactly supported smooth functions with singular points in their supports.
\item On
regular elliptic invariants both traces are stable and have the same character
values. The numbers of rational conjugacy classes agree. At regular norms on the Borel
torus the same assertion holds with one rational class on either side, in the sense of
distributions in the ordered torus coordinate, hence pointwise wherever regular
characters are locally constant.
\end{itemize}
\end{theorem}

This is the direction, from the lower group, needed in generation
(\S\ref{pi:generation}). The construction starts with \(b_0\) and selects the
lower parameter from the contributing cuspidal eigensystems. We also obtain
a projected comparison of traces for \emph{any} Langlands parameter with dense
image and a split place of the kind below, before passing to Whittaker traces.

The results used are the local-global compatibility of the Fargues--Scholze
assignment for cuspidal representations and the compatibility with unramified
Satake parameters, as in \S\ref{pi:finite-fibres}, including
\cite[Theorems 6.15--6.16]{iiaLHold}, and the semisimple global Langlands
parameters of V. Lafforgue \cite{VL}. We use local and global simply connected
\(H^1\)-vanishing over function fields and the compactness of the adelic
quotient of an anisotropic reductive group \cite[Theorem 5.1.1(i)--(ii)]{Conrad},
torus Tate duality, and the specified global duality below. The only required
arithmetic isolation is on finite cuspidal lists.

\subsubsection{Regular orbits and measures}\label{pi:cyclic-pairs-s1}

Work first over a local or global field \(F\) with a cyclic étale algebra \(E\)
of degree \(h\) and generator \(\sigma\), with the cyclic action transitive on
its geometric factors. Use the quotient of a maximal torus by the absolute Weyl
group with its based descent. Over the separable closure, eliminating
successive coordinates in the twisted orbit gives one untwisted conjugacy class
of the ordered product. Replacing the starting point of the cycle changes the
product by conjugation. Every regular semisimple element here has connected
centralizer since the group is simply connected. The stabilizer of the twisted
tuple is that torus, via one component. The product class of a rational tuple
has a rational untwisted representative by the quasi-split rationality theorem
of Borel and Springer \cite[\S8.6]{BoSp}, in the form recalled in
\cite[proof of Lemma 3.1]{piBHT}. The statement
used concerns a Galois-defined strongly regular class, including over an
imperfect field. It imposes no bound on \(h\).

We explain the descent. If \(y\) is the untwisted representative with torus
\(T\), then \((y,1,\ldots,1)\) has stabilizer the diagonal \(T\). All Galois
translates can be brought back by twisted conjugations in the product of those
tori, since the products are equal. Hence the stabilizer descends with its
original action. The defects \(a_\tau\tau(a_\nu)a_{\tau\nu}^{-1}\) of these
transporters define a class in \(H^2(F,T)\). It vanishes exactly for
rationally soluble twisted orbits. Trivializing the defects makes the
transporters a cocycle in the restriction of scalars of \(G_E\), which is a
coboundary by simply connected vanishing. Conversely a rational representative supplies
defect-free transporters. These descriptions commute with localization. With
rational representatives, each side has its rational classes parametrized by
\(H^1(F,T)\). Over a local field the obstruction vanishes for elliptic \(T\)
since \(X^*(T)^{\Gamma_F}=0\). For Borel torus norms there is already a lift,
and trivial \(H^1\) follows since the simple coroots are a permutation basis.

On the regular set the quotient maps are smooth. Over the separable closure
this follows from cyclic elimination, the root differences, and étaleness of
the free Weyl quotient. Use the same torus Haar measure on both sides,
probability when compact, and the same measure on the ordered variation of the
torus. The density of the pushforward of a function times ambient Haar measure is its
stable orbital sum times the common root determinant
\[
\big|\det(1-\operatorname{Ad}(y)\mid\mathfrak g/\mathfrak t)\big|_F
\]
in a single local ordering with matching torus measure. Here an orbital measure
uses the ambient Haar divided by the stabilizer measure. To check the Jacobian
split the étale algebra geometrically. On the noncentralizing Lie spaces the
cyclic block determinant of one minus twisted conjugation is the determinant of
one minus its product. For the torus directions use the exact complex
\[
1\longrightarrow T \longrightarrow {\rm Res}_{E/F}T_E
\xrightarrow{1-\sigma}{\rm Res}_{E/F}T_E\xrightarrow{N}T
\longrightarrow1 .
\]
Its determinant on the two identical middle spaces and the two identified end
spaces is a unit up to sign. Indeed eliminate coordinates by successive
differences with a free initial coordinate, and use the final product for the
quotient coordinate. These are unimodular operations on the split lists. This
determinant comparison descends since source and target copies use identical
measures and the equality is on determinant lines. It also applies around any
rational twisted representative by transport, with centralizer the descended
torus. In particular no derivative of \([h]\) on the diagonal torus enters.

Over a small regular ball the rational classes can be followed by varying \(y\) in its
torus. From a twisted representative lift the variation by multiplying in the
centralizer over \(E\) using a smooth local section of the torus norm at one.
Transport by fixed representatives for the cohomology classes to obtain the
other rational classes. They remain distinct and exhaustive since the parameterizing
torus and cocycles are unchanged. Orbital integrals of a compactly supported function are
locally constant there, by submersion and a finite covering of the relevant
compact support. On any one rational class a compactly supported function with any
prescribed smooth
compact orbital integral on a sufficiently small ball is obtained by the same
product coordinates, taking a compact patch in the orbit direction and dividing
by its measure. A product algebra may also be contracted first to the field of
the place. Elimination of the other entries with product Haar gives precisely
twisted orbital integration of the ordered convolution in that field.

\paragraph{The unramified units.}

Use hyperspecial volume one on both sides. On every truncated integral level
let \(\Phi\) act on the connected Greenberg group over the algebraic closure of
the residue field, by a topological generator of the residue Galois group
lifting the prescribed generator of an unramified field extension of degree
\(h\). Such a lift exists by \(\widehat{\mathbb Z}^\times\to(\mathbb
Z/h)^\times\). Lang surjectivity holds for this generator and its \(h\)-th
power. Indeed any value defines a continuous cocycle on the corresponding
procyclic group, since the value lies over a finite extension and the product
over a full cycle has finite order. Triviality is Lang's theorem for the usual
Frobenius on the corresponding finite-field model. Connectedness holds by the
connected special fiber and the successive kernels of reduction, which are
vector groups.

Let \(A,B\) be the points fixed by \(\Phi,\Phi^h\), respectively. Count \(g\) for which
\[
\delta=g\Phi(g)^{-1}\in B,\qquad
y=\Phi^h(g)^{-1}g\in A .
\]
The two membership conditions are equivalent. Each \(\delta\) has \(|A|\)
preimages, each \(y\) has \(|B|\), and the ordered product is \(gyg^{-1}\). The
two normalized counting measures therefore have identical invariant
pushforwards. Passing through all levels and contracting split cycles first
proves equality for Haar probability. One may use the integral fundamental
characters over a splitting extension to read the invariants at every level,
with the diagram permuting them. The preceding density formula gives equality
of the stable orbital sums on the regular locus.

\subsubsection{A projected comparison with one split place}\label{pi:cyclic-pairs-s2}

Let \(K\) be a global function field, \(K_1/K\) the pinning extension of a
quasi-split simply connected absolutely simple group and \(L/K\) cyclic,
possibly intersecting \(K_1\). Put \(D=K_1L\). Choose a finite set \(\Sigma\) of places
containing the ramification, with unramified models and spherical
characteristic functions elsewhere. At one place \(c\in\Sigma\) split completely in
\(D\) take the Coxeter
function (\S\ref{pi:coxeter-test}) and its split-cycle tensor sum in common
coordinates. At the other places of \(\Sigma\) take arbitrary compactly supported matching
functions as in the theorem, including linear combinations and independent
variation at any fixed subset of \(\Sigma\). At places outside \(\Sigma\) split in
\(D\) one may insert an
arbitrary spherical polynomial upstairs and its diagonal substitution
downstairs. Indeed ordered convolution of the factors gives exactly that
substitution by Satake, and contraction holds on each rational class by
integration out of the other components. Choose the identifications on the
split cycles from a single lift to the pinning field.

\emph{Geometric equality.} The trace of untwisted convolution on the full
automorphic space is equal to the trace of upper convolution followed in the
trace by the given field operator, with the convention that the local component
is \(a(\delta)\pi(\delta)A_\sigma\) integrated in \(\delta\). Both traces
reduce to finite cuspidal traces. In fact in each tensor the factor at \(c\) or
one of its lifts has vanishing proper constant terms with all left and right
translations. Fix a compact open subgroup of the adelic points under which the
functions are bi-invariant, stable under the field operator in the upper case.
Unfolding along the unipotent radicals, this vanishing at \(c\) shows that every
proper constant term of the integral kernel vanishes, in either variable. Thus
each column of the kernel is a function on the automorphic quotient, right
invariant under the fixed level, with vanishing proper constant terms. The groups
here are connected and semisimple over the global function fields \(K\) and
\(L\), so they have no split central direction. For such a group, a function
of fixed level on the automorphic quotient agrees with its constant term along
a proper standard parabolic subgroup on the part of a Siegel domain lying
sufficiently far out in the corresponding direction, with bounds depending only
on the level \cite[Lemma 4.1.2]{LL}. Hence all functions of this level with
vanishing proper constant terms are supported in one compact subset of the
quotient, as in the proof of \cite[Theorem 7.1.1]{LL}. A compact subset meets
only finitely many orbits of the level, so the kernel takes values in a
finite-dimensional space of cusp forms. Expanding the kernel in a basis of this
space, the diagonal integral computes the trace. The same argument applies to
the inner form in \S\ref{pi:inner-support-s1}.

In the geometric summation, the support at \(c\) forces
\emph{every} product to be regular elliptic there, including before
contraction. There are finitely many global invariants in the compact adelic
image by affineness and discreteness. For each, the centralizer \(T\) is
globally anisotropic. Its adelic quotient has finite volume. Of the rational
classes within an invariant only finitely many meet the supports up to adelic
conjugation. At almost all places there is regular integral reduction, and
integral representatives are integrally conjugate by Lang on the connected
stabilizer and smooth lifting of the transporter. For the twisted case the same
smoothness follows after étale splitting and elimination of the cycle. This
assertion refers to each fixed global rational representative, integral with regular reduction
off finitely many places. At the remaining places the local groups of rational classes are
finite. The kernel of global localization is finite as detailed below. Regular
geometric orbits are closed with finitely many open and closed rational conjugacy classes
locally, so the local orbit integrals converge absolutely. With the usual
integral measures they are one for the units at almost all places. Thus the
diagonal integral unfolds absolutely into the finite rational sum of the common
torus quotient volume times products of individual orbital integrals. These
arguments apply also to absolute values of the functions before the finite linear
combinations.

We give the cohomology step explicitly. For \(X=X^*(T)\), the map \(H^1(K,X)\to
H^1(K_c,X)\) is injective. Compute in a finite splitting group by inflation,
since continuous maps from the kernel to the lattice vanish. On both groups
\(X\otimes\mathbb Q\) has zero invariants by anisotropy at \(c\), so the map
identifies with the inclusion of invariants of \(X\otimes\mathbb Q/\mathbb Z\).
By \cite[Theorems 5.2 and 5.10, (45)]{piDHt} applied to
\([0\to T]\), with dual \(X[1]\),
\[
\ker_{\mathrm{loc}} H^2(K,T)=0,\qquad
H^1(K,T)\longrightarrow\bigoplus_{v\ne c} H^1(K_v,T)
\]
is surjective in the second assertion with finite kernel. Indeed
\(\ker_{\mathrm{loc}} H^1(K,X)=0\), the kernel of localization on \(H^1(K,T)\) is
finite, and the obstruction at the omitted place can be corrected by local
duality there against the injected \(H^1(K,X)\). This proves the claimed
properties including the common multiplicity \(m(T,c)\), the order of the
kernel of the displayed map.

If an untwisted invariant has no twisted representative locally somewhere, its
stable product vanishes there by matching, and the omitted place is split. If
it has representatives everywhere, its global defect class vanishes by
\(\ker_{\mathrm{loc}} H^2=0\). Conversely a twisted invariant has an untwisted rational representative by
quasi-split rationality. Thus, writing \(b_c\) for the common \emph{individual}
orbital integral at \(c\), the contribution on either side is
\[
m(T,c)\,\operatorname{vol}(T(K)\backslash T(\mathbb A_K))
\ b_c\prod_{v\ne c} SO_v .
\]
This follows because all choices away from \(c\) occur with exactly that
multiplicity and all \(c\)-values coincide. In particular the base points of the
two systems of rational classes need not coincide. The equality follows term by term.

\emph{Projection.} Suppose a Langlands parameter \(r\) on \(K\), unramified
outside \(\Sigma\), has dense restriction on \(\Gamma_D\) in the connected adjoint
dual \(\widehat G\). Consider the cuspidal sums on which the Hecke algebras at the
good places act through the Satake parameters of \(r\) and \(r|_{\Gamma_L}\), at
fixed spherical levels outside \(\Sigma\); either sum may be zero. Then their
traces with the functions above at the places of \(\Sigma\) are equal.

To justify this, equality of Satake parameters at the completely split places
outside \(\Sigma\) alone determines the Langlands parameter on each side. Use all lifts on the upper
side. Changing a lift in the pinning field changes both data by the same
diagram automorphism up to conjugacy. Thus by Chebotarev we have equality of
invariant functions on \(\Gamma_D\), using all points above those places.
Equivalently, every open conjugacy condition in a finite quotient over \(D\)
can be tested using a Frobenius over a completely split place of \(K\) by
choosing its lift in a common Galois closure. In a faithful linear
representation the restrictions are semisimple, since the original global
parameters are semisimple and restriction has finite index. Equality of traces
identifies the linear representations. A conjugating isomorphism identifies the
closures and induces an automorphism of \(\widehat G\) since the target closure has full
dimension. It fixes the conjugacy quotient by density. Its diagram part is
trivial, as may be seen by the action on the dominant weights in the root
lattice, so it is inner. After conjugacy the ratio on any remaining element
centralizes the dense restriction and belongs to \(\widehat G\) by the prescribed
diagram. Hence it is one.

At the levels required by each pair of functions the cuspidal lists are finite,
by the compact support of cusp forms of fixed level used in the geometric
equality. A
single polynomial in finitely many of the split-place spherical coordinates is
one at the desired family and zero at all others on both lists, using diagonal
substitution for the lower list. The geometric comparison just proved allows
this insertion. Dependence of this polynomial on the functions is harmless, as the
resulting projected traces are those for the original functions.

Finally the sums with variable levels at \(\Sigma\) have finite length as
representations of the groups at \(\Sigma\). Indeed each local irreducible
constituent has the prescribed semisimple restriction, by local-global
compatibility. A fixed sufficiently small level at all the places of \(\Sigma\)
detects all these irreducible representations by finite
fibers (\S\ref{pi:finite-fibres}). Finiteness of cusps at this one product
level bounds the total number with multiplicity. For clarity, the complex
cuspidal space itself is used with its unitary discrete decomposition. A joint eigenspace of the spherical Hecke algebras can a priori contain
several generalized eigenspaces of the excursion operators, but the preceding
density argument identifies their Langlands parameters whenever the prescribed
family is dense. At any one variable place the resulting
functionals are finite sums of irreducible traces with coefficients given by the
other functions and multiplicity spaces. For the field action only
\(\sigma\)-stable isotypic components contribute. If the local cycle has order \(h\), the \(h\)-th power of a
local intertwiner is a scalar, by Schur's lemma; rescale the intertwiner so that its \(h\)-th power is one,
and put the inverse scalar on the multiplicity space. On a cycle of permuted places
choose identifications up to the last one; then the trace is that of the
ordered composition with the intertwiner that closes the cycle.

\subsubsection{A Langlands parameter with dense image that detects the given
function}\label{pi:cyclic-pairs-s3}

We now choose the global data, including the split place, rather than a global parameter.

\emph{Fields and an invariant.} Globalize the image \(\Xi\) of the joint action
on the pinning and the cyclic extension. Over the residue field embed \(\Xi\)
in a general linear group by permutation matrices. Its finite constant group is
smooth also when \(p\mid|\Xi|\). The given torsor gives an \(F\)-point of the
smooth quotient by Hilbert 90. Its orbit contains an analytic neighborhood by
smoothness. In étale coordinates approximate the point by one over a finite
extension \(K\) of the rational function field in the uniformizer, contained in
\(F\). Indeed approximate the coordinates by rational functions and use the
local inverse. The lift is algebraic separable by étaleness. The completion
remains \(F\) since the rational field is dense. The pulled back torsor is a
field by connectedness upon completion. Its two projections give \(K_1,L\) with
compositum \(D\) and a place \(v\) inducing the specified situation, including
\(\sigma\). Use the pinned quasi-split global group defined by the diagram
projection.

At \(v\) take a twisted point mapping to the regular elliptic invariant of
nonvanishing for \(b_0\), by local liftability. The nonvanishing persists on a
small regular open. At distinct places split in \(D\) prescribe integral
regular products whose unramified tori have each of the conjugacy classes of
\(W\) in turn. Use a chosen \emph{lift} to \(D\) for each prescription. Such
reductions exist for large residue size by finite-field tori and the lattice
count in the Coxeter construction, valid with an arbitrary Weyl element in that
count. At further distinct split places \(r_j\), one per simple reflection,
prescribe integral regular products with inertia that reflection up to
conjugacy. Inside the root \({\rm SL}_2\) take the norm-one torus of a ramified
separable quadratic field, also available in characteristic two by
Artin--Schreier. Multiply with the connected complementary torus in the kernel
of the root and take the image. Over a separable closure it is the full maximal
torus. The rational cocharacter action on the coroot line is minus one and is
trivial on the complement, hence is the reflection on the lattice. This uses no
separability of the central multiplication map. Take regular elements
arbitrarily near one in this smooth torus by Zariski density of a local open.
Its conjugacy neighborhood stays of the prescribed type by submersion. Finally
prescribe an integral regular product at one more split place \(y\).

These prescriptions can be met by a single \(\delta_0\in G(L)\) by \emph{weak}
approximation. The big cell is rational since the two radicals have affine
coordinates and the Borel torus has a permutation basis. Its local points are
dense, and the prescribed open sets are on finitely many local factors. We may
add all extra poles to \(\Sigma\) afterward. In particular no integral
constraint outside the listed places is needed. The invariant of the norm of
\(\delta_0\) has a rational representative by the rationality statement above.
Denote its torus by \(T\). The image on the cocharacter lattice over \(D\) is
all of \(W\), since a proper subgroup cannot meet all conjugacy classes by the
derangement argument on its cosets. Working at the chosen lifts avoids taking
these classes only up to diagram automorphisms. In the splitting field
\(D_T/D\) every Galois subextension unramified at all places over the \(r_j\)
is trivial, as the inertia groups normally generate \(W\).

\emph{Isolation before the choice of \(c\).} Keep the \(r_j\) outside \(\Sigma\),
with hyperspecial characteristic functions. Put into \(\Sigma\) the places \(v\),
\(y\), the places of the Weyl classes, all ramification and bad models, and all
further places needed for integrality of \(\delta_0\). At the places of \(\Sigma\)
other than \(v\) use small matching regular functions with nonzero
orbital sums at the chosen invariant, possible by the local charts. At \(v\)
keep \(b_0\) for this first lower calculation. Outside \(\Sigma\) the stable sums of
the characteristic functions are nonzero since the twisted tuple is integral and the stable
unit identity holds. The possible lower invariants form a finite set by
compactness, so shrink the matching neighborhoods at \(y\) to retain only the
chosen one. This works since distinct rational invariants are distinct in that
completion. Choose fixed lower levels at this stage. Subsequent changes of
support at the new \(c\) will only decrease the possible invariant image.

Take the compositum \(D'\) of \(D\) and the normal closures over \(K\) of the
Galois extensions of \(D\) of degree at most \(|W|\), unramified outside the
inverse images of \(\Sigma\) and with the wild bounds below. At fixed lower
levels the restrictions to wild inertia of the Fargues--Scholze parameters have
a common bound by fixed-level
Bernstein finiteness, twisting and induction, even before using the converse
theorem on finite fibers. The wild action of a global Langlands parameter has
the same bound as its local semisimplification. On a sufficiently deep pro-\(p\)
subgroup the pinned action is trivial, its image is finite since \(\ell\ne p\),
and projection to a Levi is injective on any finite subgroup of a parabolic
whose radical is unipotent in characteristic zero. Convert to bounds over \(D\)
by upper numbering. These bounds suffice for every component quotient used
below. There are finitely many such extensions. The different bound and
Riemann--Hurwitz bound the genus in fixed degree, and both the source curves
over the finite constants and the maps of bounded degree to the fixed base form
finite lists up to isomorphism. For the latter finiteness one may fix a
projective embedding and use the finite-type Hilbert schemes of graphs of
bounded degree and genus. The possible full constant fields have bounded degree
too.

The extension \(D'/D\) is unramified above the \(r_j\), so \(D_T\cap D'=D\). The
torus splitting extension over \(D\) is Galois also over \(K\), using the
kernel of the lattice action together with the kernel defining \(D\).
Chebotarev now gives arbitrarily large places \(c\) split in \(D'\) with Coxeter
Frobenius in \(D_T/D\) in an appropriate lift. Discard the finitely many
remaining failures of regular integral reduction for the product. At \(c\)
insert the Coxeter function, nonzero on this very reduction. Its powers and
eigenvalue restrictions will be specified just below. Invariant images remain
inside the old unit image. Consequently the full \emph{lower} trace is nonzero
by the single-invariant formula above, since \(b_c\ne0\) and all the other
stable factors are nonzero.

\paragraph{Density check.}

Let \(H\subset \widehat G\) be the Zariski closure of the restriction to
\(\Gamma_D\) of a contributing Langlands parameter of the lower field. Its identity component is reductive by semisimplicity.
At one chosen lift of \(c\) this parameter has tame inertia generated by \(s\) in
a torus \(T^\vee\) and Frobenius in Coxeter position. Indeed this is true of
its semisimplification, by the computation on the finite group. A nontrivial parabolic reduction of
the local image would put the semisimplification in a proper Levi, impossible
by finite centralizer. The same properties hold at all lifts up to change of
frame and diagram. Require all root values of \(s\) to be distinct and
different from one, and \(s^b\) to have trivial Weyl stabilizer, where \(b\) is
a common multiple of the integers up to the Jordan bound in dimension \(\dim
\widehat G\), and of \(|W|\). These are among the allowed exclusions.

If \(H\) is finite, a normal abelian subgroup of Jordan-bounded index contains
\(s^b\). It is inside \(T^\vee\) and has centralizer exactly \(T^\vee\). Thus
\(H\) normalizes \(T^\vee\). Its Weyl quotient of order at most \(|W|\) is
unramified above \(c\): at each lift the analogous inertia power has trivial
Weyl stabilizer, so the torus centralizing it is the very same \(T^\vee\) and
the inertia lies in that torus. Elsewhere the quotient has the bounds used for
\(D'\). Hence Frobenius at \(c\) maps trivially to it, contrary to Coxeter
position.

For positive-dimensional \(H\), its Lie algebra is stable under the full
\(T^\vee\) since stability under \(s\) separates all the root lines from each
other and the zero weight space. Consequently \(N=N_{\widehat G}(H^\circ)\) contains the
torus in \(N^\circ\). This connected normalizer is reductive. Indeed its
connected action on \(H^\circ\) is inner, and the connected centralizer of a
reductive subgroup in characteristic zero is reductive. Moving maximal tori
inside \(N^\circ\) gives \(|N/N^\circ|\le |W|\). Applied in the frame at any
lift of \(c\), the same root separation puts the corresponding inertia torus in
\(N^\circ\). The component quotient of the section is therefore covered by
\(D'\) and again Frobenius at \(c\) lies in \(N^\circ\).

Its Weyl group thus contains the Coxeter element. No proper connected reductive
subgroup of maximal rank with this property exists. The Coxeter element has an
eigenvalue of primitive order equal to the Coxeter number \(h_{\widehat G}\). On some
irreducible subsystem factor the same eigenvalue must occur, since the central
directions are fixed. A basic invariant polynomial of that factor is nonzero on
the eigenvector, as the finite quotient has only zero above zero. Its degree is
divisible by \(h_{\widehat G}\). But the maximum basic degree is the subsystem Coxeter
number, strictly smaller for a proper irreducible subsystem. Indeed intersect
the positive system with that subsystem. The height of its highest root can
only increase in the ambient system and is bounded by \(h_{\widehat G}-1\). Equality
forces the ambient highest root and forces each subsystem simple root in its
expression to be an ambient simple root. Full support on both sides forces the
entire system. Thus \(N^\circ=\widehat G\) and \(H^\circ=\widehat G\) by simplicity. This
argument uses the standard facts about finite Weyl groups on Coxeter eigenvalues and
invariant degrees, equivalently the tables in
\cite[Ch.~V \S6 and Ch.~VI, plates I--IX]{Bourbaki}.

\paragraph{Forming the pair.}

Some Hecke eigensystem of the lower field contributes to the initial trace.
Fix it and its Langlands parameter \(r\), which has dense image. Apply the projected comparison with the exterior
functions fixed, varying the two functions at \(v\). This gives \(\Theta_F,\Theta_E\) as
in the theorem. Semisimplification commutes here with restriction to the
finite-index Weil subgroup: the cocharacter defining a Levi projection still
gives the same limit on restriction, which is completely reducible since its
original reductive image closure remains reductive on a finite-index subgroup.
The nonzero evaluation on \(b_0\) is the original projected evaluation,
independent of whether \(b_0\) admits a matching function upstairs. At elliptic
invariants, the characters are locally constant by the fixed-face calculation
in \S\ref{pi:elliptic-tests-s1}. Inserting functions on any chosen
rational classes and using the common density proves equality and stability there. The
same argument on the charts of regular Borel norms proves the stated equality
of distributions. This proves Theorem~\ref{pi:cyclic-pairs-result1}.

\subsubsection{Preserving Borel comparison on passing to tempered
traces}\label{pi:cyclic-pairs-s4}

\begin{proposition}\label{pi:cyclic-pairs-result2}
Suppose a finite pair of traces or virtual traces as above satisfies
\begin{equation}\label{pi:cyclic-pairs-B}
\Theta_X(N\delta)=\Theta_{Y,A}(\delta\sigma)
\end{equation}
on the regular norms from the pinned Borel torus. This holds in particular for
the pairs constructed above. The following operations preserve the identity on
the corresponding regular Borel norms.
\begin{itemize}
\item Apply
normalized Jacquet restriction for an \(F\)-parabolic containing \(T\), on both
sides, retaining any one real split central exponent in common coordinates, or
all exponents. The identity on the Levi only requires regularity there.
\item From a
Levi pair induce on both sides, with the natural intertwiner.
\item On the
original groups subtract proper standard modules until only tempered traces
remain. This can be done without changing the elliptic values, the Euler
pairings against any finite sum, or the semisimple parameter of terms on either
side if originally fixed.
\end{itemize}
\end{proposition}

After the third operation we apply the Whittaker germ
(\S\ref{pi:whittaker-germ}) to \eqref{pi:cyclic-pairs-B}, also after the weak
Jacquet operations in \S\ref{pi:return-comparison-s2}.

We use the representation theory of reductive groups over nonarchimedean local fields:
exactness, finite length and transitivity of normalized Jacquet modules,
parabolic adjunctions, the geometric lemma, Casselman's tempered exponent
criterion and the positive quotient calculation (\S\ref{pi:positive-quotient})
in the conventions of \cite[\S\S1.3--1.4]{piSZ}. For the tempered and
square-integrable exponent criteria see \cite[Propositions III.2.2 and
III.1.1]{Wal}, respectively. We verify these operations on
the specific charts. Only distributions on the indicated regular charts are
required; no extension of a locally integrable character formula across the
singular set enters this argument.

\paragraph{The compact-modulo-center case on a torus.}

Let \(M\) be any \(F\)-Levi containing \(T\), and \(x=\delta\sigma\) where
\(y=N\delta\) is regular in \(M\) and compact modulo its center. We first prove
local constancy of the character at \(x\) on this component. Use the reduced
building of \(M(E)\), a product on the derived factors. The affine action of
\(x\) on the apartment has finite order since its power \(y\) has zero
displacement there. Take an invariant exhaustion by finite convex subcomplexes.
For example take fixed sets of sufficiently small compact open subgroups
normalized by \(x\), shrinking to one, as in \cite[Example 1.8 and
\S2.5]{piMS2}. These subgroups can be obtained from integral lattices in
analytic coordinates stable under the bounded powers of conjugation by \(x\),
using all sufficiently deep dilates. They may also be taken normalized by the
compact part of \(T(E)\), since the combined adjoint action is relatively
compact. Use the consistent level systems from the germ proof. The derived
group of \(M\) is simply connected, and \(M(E)\) need only act polysimplicially
here, with orientation.

The retraction to the \(M\)-apartment is equivariant for \(x\). The setwise
fixed apartment facets have finitely many representatives modulo translations
from \(T(F)\): their barycenters are in the affine fixed subspace, whose
directions are the field invariants in the reduced apartment. Valuations from
the \(F\)-split directions span that space and form a full lattice there. They
commute with \(x\). As in \eqref{pi:whittaker-germ-5} of the germ proof, after
these translations are removed, the only possible lifts fixed by \(\delta\sigma\) are
parametrized by unipotents \(u\) with \(u^{-1}\delta\sigma(u)\delta^{-1}\) in
one of finitely many radical stabilizers, since \(x\) already stabilizes the
representative facet. The triangular bijection on those unipotents now uses
only regularity inside \(M\). Their inverse images stay in a compact set for
every sufficiently small torus perturbation. Thus the same facets are fixed, with
the same orientation and coefficient traces. No smallness of \(\delta\) itself
is needed because the original action of \(x\) is retained. The transverse
conjugation chart and averaging on each finite complex as in
\eqref{pi:whittaker-germ-6} prove local constancy. This covers a torus itself,
with reduced building a point.

\paragraph{The contracting calculation.}

Given any regular norm in the Borel torus, its valuation defines an
\(F\)-parabolic \(P=MN\) with zero valuations on \(M\)-roots and strictly
contracting action of \(y\) on \(N\). For this paragraph allow any such
chamber. The untwisted and twisted character values at \(x\) are the
corresponding \emph{unnormalized} Jacquet character values for \(N\). Here is a
proof also supplying the local constancy just used in \eqref{pi:cyclic-pairs-B}
for noncompact regular norms.

For the upper component choose small product subgroups
\(K_j=K_{+,j}K_{0,j}K_{-,j}\) in \(G(E)\), with factors in \(N,M,\bar N\),
Iwahori decomposition in all orders. Conjugation by \(x\) preserves the middle
group, contracts the first into itself and inverse conjugation contracts the
last into itself. Indeed in the three tangent spaces the appropriate powers are
bounded, strictly contracting in the two radical directions. Sum translates of
a full lattice, in both directions in the middle, to obtain invariant middle
and radical lattices mapped into themselves by the indicated maps. On each radical a
fixed power has zero reduction. In local analytic coordinates take common
sufficiently deep dilates of these lattices. The errors in multiplication and
coordinate change after rescaling are strictly contracting, since all nonlinear
terms have degree at least two. This gives subgroups and the claimed
decompositions, with the same contraction properties on iteration. For all
\(j\ge j_0\) they are normal in \(K_{j_0}\) on increasing \(j_0\), by the same
estimates for conjugation. The assertions hold also for \(z\in K_{0,j_0}x\),
since the extra conjugation acts trivially on the reduced lattices.

Suppress the index \(j\). There is a unique product chart \(K z K=K_+ K_0 z
K_-\) by the inclusions and opposite-radical decomposition. In these
coordinates
\begin{equation}\label{pi:cyclic-pairs-C}
(u,w,m)\longmapsto (uw)m z(uw)^{-1}
\quad(u\in K_+,\ w\in K_-,\ m\in K_0)
\end{equation}
is a probability-preserving bijection for small enough levels. The derivative
has blocks \(1-\operatorname{Ad}(z)\), \(\operatorname{Ad}(z)^{-1}-1\) and
identity in the indicated coordinates. All are lattice isomorphisms by
nilpotent reduction on the radicals. The higher terms on the rescaled balls are
strict contraction errors, so inversion by successive approximation and the
unit Jacobian give the claim.

Write \(\Pi\) for the action on the component, \(p_N\) for the Jacquet quotient
and \(e_K\) for the probability average. On \(V^K\) set \(S=e_K\Pi(z)\). In the
order \(e_+e_0e_-\), the last two averages fix \(\Pi(z)v\), so
\(p_NS=\Pi_N(z)p_N\). Moreover \(S^a v=e_+\Pi(z)^a v=e_K\Pi(z)^a v\) by
absorption of the contracted positive averages. The kernel of \(p_N\) on
\(V^K\) is killed by sufficiently high powers of \(S\), since the increasing
compact subgroups \(z^{-a}K_+z^a\) exhaust \(N(E)\). The image is all of \((V_N)^{K_0}\). Lift an invariant
vector to a \(K_0\)-fixed vector, translate by a large positive power of \(z\)
to make it \(K_-\)-fixed, then average by \(K\). The resulting image is the
desired vector translated by that power. The image is invariant under the
finite-dimensional invertible operator on the quotient and so contains the
original vector. Thus
\[
\operatorname{tr}(S\mid V^K)
=\operatorname{tr}(\Pi_N(z)\mid (V_N)^{K_0}).
\]
The two sides are traces of probability on \(K z K\) and \(K_0 z\). By the
compact-modulo-center case choose the original middle neighborhood within
constancy of the latter character at \(x\). Every finer double coset in
\(K_{j_0}x K_{j_0}\) is conjugate by \(K_{j_0}\) to one just computed, by
\eqref{pi:cyclic-pairs-C} and normality. Their probabilities test every locally
constant function there upon refinement. This proves the asserted character
identity. The calculation includes the untwisted case \(E=F\).

For a general parabolic \(P=MN\) and \(y\) regular in \(M\), multiply
\(\delta\) by \(a\in A_M(F)\), the split center, sufficiently far along the
contracting cone for \(N\). This replaces \(y\) by \(a^h y\). For the
noncompact directions internal to \(M\) take the contracting parabolic there
too. Its inverse image in \(P\) is the contracting parabolic for the translated
element in \(G\). Applying the preceding calculation there and in \(M\),
Jacquet transitivity proves the formula for \(P\) at the translated elements.
When converting to normalized restriction, the two extra half moduli coincide
since the determinant on the radical over \(E\) has absolute value the lower
absolute value on the norm. This argument includes opposite parabolics.

\paragraph{Real exponents, induction and subtraction.}

In \eqref{pi:cyclic-pairs-B} translate in this cone. After cancellation the
equality is between finite sums of characters in \(a\) on a split valuation
lattice, using split cocharacters at a fixed lower uniformizer. Only \(\sigma\)-stable
irreducible constituents of the Levi subgroup contribute upstairs. This follows by an equivariant
composition filtration grouping field orbits, or by the socle filtration. In
particular generalized central eigenvalues add no polynomial factors in the
trace. Distinct lattice characters are independent on a sufficiently deep cone:
take a deep vector and that vector plus each member of a basis as generators,
and use successive Vandermonde independence on a sufficiently deep translate of
the resulting monoid. Group equal absolute values of characters and then
evaluate each equality at \(a=1\). These are exactly the real exponent
projections, since for lower rational characters \(|\chi(a)|_E=|\chi(a^h)|_F\)
and a \(\sigma\)-stable real exponent is determined on the fixed subspace by averaging.
This proves the restriction assertion, including the zero projection. In
particular a pair as constructed above, initially giving a distribution
identity on regular Borel norms, satisfies \eqref{pi:cyclic-pairs-B} by local
constancy and the common density.

For normalized induction multiply the regular trace by
\(\Delta_G(y)=|\det(1-\operatorname{Ad}(y)\mid\mathfrak g/\mathfrak t)|_F^{1/2}\).
The result is the sum of the inducing characters multiplied by \(\Delta_M\) at
the Weyl translates. Write \(\Omega_E,\Omega_F\) and \(\Omega_{M,E},\Omega_{M,F}\) for the relative Weyl
groups of \(G\) and \(M\) over \(E\) and \(F\). The indices on both sides are \(\Omega_{M,F}\backslash \Omega_F\).
Indeed in the upper compact flag space a fixed point is fixed by the regular
product and is a torus flag. The fixed cosets in \(\Omega_{M,E}\backslash \Omega_E\) have
fixed positive representatives by uniqueness, hence give exactly the asserted
set with lifts rational over \(F\). On the left quotient \(P(E)\backslash
G(E)\) the map on the flag variable in the induced action is
\(g\mapsto\sigma^{-1}(g\delta)\). At a fixed flag, in the chosen Weyl frame
with norm \(y'\), its tangent on the opposite radical is the \emph{inverse}
of the twisted action. The determinant of one minus that tangent is in absolute value
\[
|\det(1-\operatorname{Ad}(y')^{-1}\mid\bar{\mathfrak n})|_F
=|\det(1-\operatorname{Ad}(y')\mid\mathfrak n)|_F .
\]
This follows by cyclic block elimination and the opposite root weights. The
ratio of the inducing half modulus to this determinant is
\(\Delta_M(y')/\Delta_G(y)\).

To justify the character computation, integrate the integral kernel of the induced representation against a
sufficiently small function around the element. On the compact flag space outside
small disjoint charts of the fixed flags there is no diagonal contribution, by
compactness. In each remaining chart change the flag variable to its
displacement from its image. This is invertible locally by the tangent
determinant just computed. Equivalently in the integral of the integral kernel over the diagonal
the equation that the flag is fixed has one solution there with inverse
displacement Jacobian. The resulting fiber trace uses the inducing character,
since varying the acting element in the Levi directions is submersive in the
fiber coordinate: such variations at the flag fix it and give all nearby Levi
coordinates by projection of the parabolic. Thus one may first apply the
distributional trace there and then its locally constant representative. The
computation of the integral kernel on the diagonal is finite-rank integration after taking
compact open invariants in the flag charts and fibers. This proves the formula
on the regular chart, giving preservation under induction. With elliptic norm
no proper field-stable parabolic flag can be fixed, since the descended torus
would have a nonzero fixed parabolic direction. Such inductions therefore
contribute zero on the elliptic set.

For the last assertion work in the common absolute real character space with a
Weyl and diagram invariant norm. For a standard
module with real exponent $\nu$, a strictly positive real exponent
$\lambda$ in an opposite Jacquet module satisfies
$\|\lambda\|^2\le(\lambda,w\nu)\le\|\lambda\|\,\|\nu\|$
by \eqref{pi:positive-quotient-3}. Equality of the norms forces
the original position and the original inducing representation
once. This assertion includes its intertwining operator, since the
identification by adjunction in \eqref{pi:positive-quotient-4}
is natural for transport. The same extremal term survives in
the simple head and all other constituents have smaller norm.

Choose a maximal positive norm across both sides and use every standard
\(P,\nu\) occurring at that norm. Standard positions and exponents upstairs that are
\(\sigma\)-stable descend by uniqueness of the Langlands data. On each side subtract the
terms
\[
i_P\big((r_{\bar P}X)_\nu\big)
\]
and their upper counterparts at these same positions, even if an exponent
occurs on only one side. The two operations proved above preserve
\eqref{pi:cyclic-pairs-B}. The extremal calculation removes exactly the leading
terms with the correct scalars of the intertwiners. Only strictly smaller positive norms
can remain at the next stage. Termination follows since the supercuspidal
supports stay in a finite union of association classes of fixed supports, with
only finitely many irreducible representations by finite length of the corresponding inductions.
Induction compatibility preserves a fixed semisimple parameter. Each correction
is properly induced from a field-stable parabolic, hence in the radical of the
Euler--Poincaré pairing by the \hyperref[pi:proper-radical]{computation of the proper induction radical} in
\S\ref{pi:elliptic-tests-s2}, and vanishes on elliptic norms by the flag argument.
This proves Proposition~\ref{pi:cyclic-pairs-result2}.

\subsubsection{The descent through the diagram extension}\label{pi:cyclic-pairs-s5}

\begin{corollary}\label{pi:cyclic-pairs-result3}
In the global comparison above, suppose \(r\) has dense restriction on
\(\Gamma_D\) and its unramified semisimple Satake values are bounded. Suppose a
place \(c\in\Sigma\) split in \(D\) has one of the parameters detected by the
Coxeter function. For each tuple \(\psi\) of Whittaker data of the lower field at
all places of \(\Sigma\), let \(\psi_L\) be the upper tuple obtained by
composing the simple coordinates with the local traces (the trace data of
\S\ref{pi:whittaker-germ}); above a place that splits, the datum is transported
around the cycle by the powers of \(\sigma\). For the selected cuspidal sums \(V_K,V_L\), with the local data
prescribed at \(\Sigma\) and spherical levels elsewhere,
\begin{equation}\label{pi:cyclic-pairs-W}
\dim (V_K)_{U,\psi}
=\operatorname{tr}(\sigma\mid (V_L)_{U,\psi_L}).
\end{equation}
The two quantities are separately constant in \(\psi\) even without the
hypothesis on \(c\). In the absence of such a place, the equality follows if
one has the projected trace comparison on \emph{charts of regular Borel norms
alone} at every place of \(\Sigma\).
\end{corollary}

In the tower of \S\ref{pi:split-descent-s2} the corollary is used as follows.
At the preliminary steps, through the pinning field, the auxiliary place splits
completely and keeps its detected Coxeter parameter, so the comparison with
\(c\) applies. At the single unramified transition one uses instead a separate
local pair at one distinguished copy, as in \eqref{pi:split-descent-T} and
\eqref{pi:split-descent-U}. At the subsequent steps, of degree prime to the
order of the Weyl group, \S\ref{pi:split-descent-s1} proves the comparison on
regular Borel norms alone. The two constancy statements do not depend on the
existence of \(c\).

We next check adjoint symmetry. Call a prime outside \(\Sigma\) good if a Frobenius
power with exponent divisible by \([D:K]\) has trivial full Weyl stabilizer on
the split dual torus, in particular is regular semisimple. Such primes can be
chosen in the following ray approximation argument. In every coset of an open
subgroup of the arithmetic Galois group, after fixing the diagram coordinate,
the image of \(r\) is dense in that component by connected density. For each
fixed multiple of \([D:K]\) the condition on that power is nonempty Zariski
open there. Test on a generic element of a strictly dominant diagram-fixed
cocharacter times the diagram representative. A further open condition in a
finite Galois quotient then suffices by continuity and Chebotarev. The
condition is invariant under conjugacy.

Write \(T_{\rm ad}\) as a product of induced multiplicative groups from the
simple-root fields \(K_i\subset K_1\). Approximate the prescribed local simple
scalars in each \(K_i\) by a nonzero rational function. Let \(\mathfrak d_i\) be its
divisor outside \(\Sigma\) and choose a ray modulus on \(\Sigma\) ensuring that
multiplication by a ray generator preserves the requested precision. Take a
prime \(P_0\) outside \(\Sigma\) over a good place. The ray divisor class group modulo
\([P_0]\) is finite by finiteness of the degree-zero part. In this quotient
choose a prime \(P\) representing \([\mathfrak d_i]\) above a good place. Indeed apply
class field theory for the finite quotient and the preceding open condition
over \(K_i\) within that Frobenius coset. The Frobenius downstairs still has
the required power after multiplying the exponent by the residue degree of
\(P\), up to a change of lift. This also covers nonnormal \(K_i\). Thus in the
full ray class group \([\mathfrak d_i]=[P]+n[P_0]\) with an integer \(n\) of either sign.
Correct by a principal ray divisor. This produces \(a\in T_{\rm ad}(K)\) with
the desired approximation and integral outside \(\Sigma\) except at finitely
many good places.

At each exceptional good place the spherical representation is the irreducible
unitary unramified principal series, both below and above. To check this choose
the unramified torus character corresponding to the twisted semisimple Satake
value. Boundedness gives unitarity, also after the residue powers. The
stabilizer in the relative Weyl group is trivial: a stabilizing representative
can be corrected by a dual torus element to centralize the twisted Frobenius by
the unramified torus correspondence. It then centralizes the witnessing split
power, whose centralizer is the torus. The same argument applies to every
intermediate residue degree dividing the witnessing exponent. By the geometric
lemma and Jacquet adjunction the induction has endomorphism dimension at most
one, since the inducing character occurs once in its Jacquet module. Unitary
finite-length induction is semisimple, giving irreducibility.

Rational conjugation by \(a\) transports both cuspidal sums, preserving the
almost-everywhere family and commuting with the field action. At integral
places outside \(\Sigma\) it preserves spherical double cosets. At exceptional places it
preserves the principal induction model up to isomorphism by pullback, since it
acts trivially on the torus quotient. Hence the original and transported
hyperspecial lines belong to the same local irreducible representation, and no new one can enter
after conjugating back. At each place above a nonsplit place, the field operator on the induced
model is pullback with the spherical vector normalized at one fixed, because
the inducing unramified character is obtained by norm from below. It fixes the
transported vector too, by rationality of \(a\). On permuted places use the
tensor version. Factoring these operators off the local tensor leaves the same
action on the global multiplicity space after restoring the old lines. This
proves invariance of the two numbers under the approximating rational changes.
Local constancy from the germ calculation (\S\ref{pi:whittaker-germ}), applied
to the finitely many local traces at \(\sigma\)-stable places after contracting
each cycle,
proves the asserted constancy for all data.

Now compare the projected traces, keeping the Coxeter function fixed and varying
the functions at the other places of \(\Sigma\) in the charts of regular Borel
norms. A Borel torus has trivial
\(H^1\), and any such regular norm has one rational class on each side. The density
computation and local constancy give equality of the evaluations in the ordered
variables. Contract the upper cycles and take the normalized germ limits
successively. On a cycle of isotypes invariant under transport, the permutation
trace with the inserted local maps is the trace of their composition with the
intertwiner that closes the cycle. Here the upper local intertwiner is oriented
by the generator acting after one complete local cycle, so that the split tensor
trace is the trace of the ordered convolution; no independent choice of a phase
on each constituent is made. This holds on invariant-vector spaces as well as on
Whittaker coinvariants. Cycles that are not \(\sigma\)-stable have trace zero. The orders of the
lower relative Weyl groups cancel. The result is equality with Whittaker
averages at every place of \(\Sigma\) where the functions vary. At \(c\) use
\S\ref{pi:coxeter-test-s4} and the separate constancy just proved. Its
nonzero common multiplier cancels and gives \eqref{pi:cyclic-pairs-W}. If
the comparison on regular Borel norms is given at all places of \(\Sigma\), one
takes all the limits directly. This proves
Corollary~\ref{pi:cyclic-pairs-result3}.
\space
\subsection{The Whittaker germ}\label{pi:whittaker-germ}

\begin{theorem}\label{pi:whittaker-germ-result1}
Let \(G/F\) be quasi-split simply connected absolutely simple over a local
function field, \(B=TU\) a pinned Borel, \(E/F\) finite cyclic separable,
possibly trivial, with generator \(\sigma\). Let \(\pi\) be smooth admissible
of finite length over \(\mathbb C\) on \(G(E)\), with implementing operator
\(A\) of order dividing \([E:F]\). For each lower Whittaker datum compose
its simple coordinates with the trace \(E\to F\); this gives a Whittaker datum
of \(U(E)\), the \emph{trace datum} of the lower one. Write \(d\) for the trace
of \(A\) on the corresponding coinvariants. This is locally constant in the
lower simple-coordinate scalars. Denote by \(\bar d\) its Haar probability
average over \(T_{\rm ad}(F)/{\rm im}\,T(F)\), and let \(\Omega_F\) be the
relative Weyl group. Normalize the valuation by \(v(\varpi_F)=1\), also on a
common splitting field. Fix \(C>0\), and let \(\delta\in T(E)\) be congruent
to one to precision \(m\) in split torus coordinates, with
\(t=N_{E/F}\delta\) regular and
\[
m_\beta=v(1-\beta(t))\le C m
\qquad(\beta\text{ an absolute root}).
\]
Then the character \(\Theta_{\pi,A}\) of \(\pi(\cdot)A\) is locally constant
near \(\delta\sigma\), and there is \(c>0\) such that, as \(m\to\infty\),
\begin{equation}\label{pi:whittaker-germ-1}
|\det(1-\operatorname{Ad}(t)\mid\mathfrak u(F))|_F\,
\Theta_{\pi,A}(\delta\sigma)
= |\Omega_F|\,\bar d + O(q_F^{-c m}),
\end{equation}
where \(c\) and the implied constant are uniform in \(m\) and \(\delta\) under
these conditions, with the structural data, \((\pi,A)\), a generating level and
\(C\) fixed.
\end{theorem}

In particular, matching character values on regular Borel norms give
equality of the untwisted and twisted averages of Whittaker traces. This uses
all trace-lift data with their probability, even for an infinite compact
quotient.

The proof computes both sides of \eqref{pi:whittaker-germ-1} on the building,
with the conventions of \S\ref{pi:whittaker-germ-s2}: the Whittaker side as a sum
over facets toward the chamber at infinity of \(U\)
(\S\ref{pi:whittaker-germ-s3}), and the character as a radial sum over facets
fixed by \(\delta\sigma\), regularized by a Laplace variable \(s\)
(\S\ref{pi:whittaker-germ-s4}). The dominant part of the radial sum is isolated
in \S\ref{pi:whittaker-germ-s5}, and the constant term at \(s=0\) is taken in
\S\ref{pi:whittaker-germ-s6}; the lattice estimate of
\S\ref{pi:whittaker-germ-s1} controls the errors. Both sums use the same Laplace
variable, so only \emph{pointwise} stabilization of traces is needed.

\subsubsection{A lattice estimate}\label{pi:whittaker-germ-s1}

On a real \(n\)-space with lattice \(M\), let \(l_j\) be a fixed finite list of
rational linear forms with \(H(x)=\max_j l_j(x)>0\) off zero. For real shifts
\(a_j\) of size at most \(K\), \(K\ge1\), put
\[
F_a(s)=\sum_{\mu\in M} \exp\big(-s\max_j(l_j(\mu)+a_j)\big).
\]
For \(s>0\) it converges, and at zero it has a Laurent expansion with pole
order at most \(n\). Its constant term is \(O(K^n)\), uniformly, and its
coefficient at \(s^{-n}\) is \(\int e^{-H(x)}dx\) for measure of covolume one.

Indeed subdivide the fan of the differences \(l_j-l_k\) into rational
simplicial cones, including all their faces, and use relative interiors
disjointly. This fan is pointed since a line on which all the differences
vanish would contradict positivity in both directions. In each relative
interior write the lattice points as a finite union of disjoint translates of
sums of nonnegative integer multiples of independent lattice generators on its
rays, using the half-open parallelepiped with coefficients in \((0,1]\). On
each ray the forms are weakly ordered, with the same ordering on the whole
cone. Classify each integer as below \(N\) or at least \(N\), with \(N=O(K)\)
large enough for \(N\) times each nonzero ray difference in absolute value to
exceed \(2K\). Fix the small coordinates. A maximizing form must be maximal on
every large ray, since comparison with a common top form only adds nonnegative
differences on the cone. Thus the tail is an exponential of shift \(O(K)\)
times one geometric series of positive slope \(H\) per large ray. With \(d\)
large rays its constant term is \(O(K^d)\), and there are \(O(K^{n-d})\) small
choices. This proves the bound.

For the leading coefficient let \(s\downarrow0\) with the shifts fixed. Since
\(|a_j|\le K\),
\[
e^{-sK}s^nF_0(s)\le s^nF_a(s)\le e^{sK}s^nF_0(s).
\]
Choose a bounded half-open fundamental parallelepiped \(P\) of \(M\), of volume
one. On \(s(\mu+P)\), \(\mu\in M\), put the constant value \(e^{-H(s\mu)}\). As
\(H\) is positively homogeneous, the integral of the resulting function is
\(s^nF_0(s)\), and as \(s\to0\) these functions converge pointwise to
\(e^{-H(x)}\) by continuity. Since \(H\) is Lipschitz and \(H(x)\ge c\|x\|\)
for some \(c>0\), they are bounded for \(0<s\le1\) by a constant times
\(e^{-c\|x\|}\). By dominated convergence \(s^nF_a(s)\to\int e^{-H(x)}dx\).
Since the pole order is at most \(n\), this limit is the coefficient at
\(s^{-n}\). For \(n=0\) the single summand has constant term one.

\subsubsection{Apartment and level conventions}\label{pi:whittaker-germ-s2}

For \(D=E,F\) write \(V_D=(X_*(T)\otimes\mathbb R)^{\Gamma_D}\),
\(\Omega_D=W^{\Gamma_D}\) for the absolute Weyl group \(W\). Use apartment signs in which conjugation by a torus
element translates by its valuation \(\nu\), increasing the level on a positive
root in the positive direction. The corresponding chamber at infinity of
\(U(E)\) is the antidominant end. Write \(H_U\) for retraction to the
\(E\)-apartment at that chamber. Choose a strictly dominant rational functional
\(\xi\) invariant under the diagram group, for instance the sum of absolute
positive roots. It is positive on the nonzero dominant cone. Use a
\(\sigma\)-fixed special vertex as origin. In the split upper case use the
origin of the pinned split model. Otherwise the subgroup of the diagram image
coming from \(\Gamma_E\) is nontrivial and normal and has the same orbits as
the whole image. This follows for cyclic images and for the order-three
subgroup of triality \(S_3\). Thus the action on \(V_E\) is trivial and the
residual finite-order translation vanishes.

Index the lower orbits of absolute simple roots by \(i=1,\ldots,n=\dim V_F\).
Let \(F_i\) be the field of a representative, \(e_i\) its ramification index,
\(q_i\) its residue size. With fundamental coweights \(\omega_\alpha^\vee\) put
\[
b_i=e_i^{-1}\sum_{\alpha\in i}\omega_\alpha^\vee,\quad
L=\nu T_{\rm ad}(F)=\bigoplus_i\mathbb Z b_i,\quad
\Lambda=\nu T(F)\subset L,\qquad \xi_i=\xi(b_i)>0 .
\]
Indeed the respective tori have permuted fundamental coweight and simple coroot
bases. The inclusion has finite index and \(T_{\rm ad}(F)/{\rm im}\,T(F)\) is
compact by the central isogeny, without any requirement of openness. Write
\(a_i\) for the integer coordinate of \(a\in L\). Choose representatives
\(\kappa\) of \(L/\Lambda\) and lifts \(t_\mu\in T(F)\) of \(\mu\in\Lambda\).

For \(v_0\in U(E)\) denote by \(t_i(v_0)\) the trace to \(F_i\) of the \(i\)-th
simple coordinate in \(E\otimes_F F_i\). Put \(r_i=v_{F_i}(t_i(v_0))\) with the
integral valuation, and \(r=\sum r_i b_i\), defined almost everywhere. The
simple projection is smooth surjective on points. In fact the absolute height
filtration descends with vector quotients by separable descent, including all
higher root signs, and the kernel has trivial first cohomology. Successive
vector torsors over affine space admit polynomial sections, and Haar measure in
these coordinates is product additive measure up to a constant by
triangularity. The trace maps are surjective by separability. On any compact
set \(r_i\) are bounded below and have exponential upper tails. These arguments
include adjacent simple roots in one diagram orbit.

Choose a generating level for \(\pi\) and write \(V_\tau^\pi\) for the finite
invariant space of the facet \(\tau\) in the consistent system of \cite[Theorem
5.5 and \S5.1]{piMS1}. The field action transports this system by the root and
torus valuations, with the orientation action on chains. Use \cite[Theorem 2.4,
Definition 2.10 and \S2.5]{piMS2} for the resolution by these chains of the sum
of the retained vertex spaces. This applies also to infinite admissible
subcomplexes by the direct-limit argument of \cite[\S2.5]{piMS2}.

Here is the admissibility check. For a convex function affine on every simplex
retain the full subcomplex on vertices of value at most \(R\). In this
irreducible building the cells are simplices. Given a retained vertex \(x\) and
a retained face \(\tau\ne x\), suppose no proper subface has hull with \(x\)
containing \(\tau\). In an apartment through both, the segment from \(x\) to an
interior point of \(\tau\) lies just before arrival in a face \(S\) containing
\(\tau\). If \(S=\tau\), extension to the boundary gives a forbidden subface.
Otherwise \(S\) lies in the affine-root hull, the affine span of \(S\) contains
\(x\), and the barycentric coordinates of \(x\) outside \(\tau\) in \(S\) are
positive. All those on \(\tau\) are nonpositive. Indeed if one were positive,
the segment from \(x\) toward the opposite proper face of \(\tau\) would enter
the interior of \(S\), contradicting the hull assumption. For a single vertex
\(\tau\) this would put \(x\) in the interior of \(S\). Affine interpolation on
\(S\), evaluated at \(x\), is bounded above by the value at \(x\) by convexity
along the original segment. If all extra vertices had value greater than \(R\),
the coordinate signs would force this interpolation to exceed \(R\). Thus a
proper retained coface in the hull exists as required.

\subsubsection{The sum toward the unipotent chamber}\label{pi:whittaker-germ-s3}

The function \(\xi H_U\) is a Busemann function up to scale and additive
constant, convex and affine on simplexes. Its retained subcomplex is \(U(E)\)-
and \(\sigma\)-invariant. Facet orbits for \(U(E)\) correspond to apartment
facets by retraction, since the apartments through its chamber at infinity are
transitive under \(U(E)\) with identifications given by retraction. For traces
only setwise \(\sigma\)-stable apartment facets contribute. Choose a set
\(\mathcal T\) of representatives of these modulo \(\Lambda\). It is finite
since their barycenters lie in \(V_F\) and \(\Lambda\) is a full lattice there.
Set
\[
\begin{aligned}
U_\tau&=U(E)\cap{\rm Stab}(\tau),\qquad h_\tau=\max_{\bar\tau}\xi,\\
c_\tau(v_0)&=\frac{(-1)^{\dim\tau}\epsilon(\sigma,\tau)}{\operatorname{vol}(U_\tau)}
1_{U_\tau}(v_0)
\operatorname{tr}(\pi(v_0)A\mid V_\tau^\pi).
\end{aligned}
\]
Here \(\epsilon\) is the sign on orientation. The connected simply connected
group on local points preserves types, so only the field action can contribute
that sign.

Fix additive characters \(\psi_i\) of conductor \(\mathcal O_{F_i}\). Put
\(\psi_\eta(v_0)=\prod_i\psi_i(\eta_i t_i(v_0))\) for \(\eta_i\in F_i^\times\).
Each is invariant and nondegenerate upstairs. The coinvariants are exact by
compact exhaustion and finite dimensional by \cite[Theorem 4.1]{MT} and finite
length. Apply them to the horoball chain resolution. Each orbit gives the
coinvariants of its compact stabilizer on the facet space with orientation. The
chain spaces after coinvariants are finite dimensional even before the trace.
To see this use all upper apartment facets modulo \(\nu T(E)\). At a
representative, the kernel of the compact stabilizer action contains an open
subgroup of \(U(E)\), with image containing an open simple-coordinate subgroup.
For nonzero coinvariants this gives lower bounds on the translated valuations
of \emph{every upper} simple-coordinate scalar. The height cutoff then bounds
these valuations above since the functional is strictly positive on all
dominant rays. This proves the claimed finiteness.

The degree-zero spaces inject into the full coinvariants by exactness and
exhaust them. Taking traces at sufficiently large \(R\) gives
\begin{equation}\label{pi:whittaker-germ-2}
d(\eta)=
\sum_{\tau\in\mathcal T}\ \sum_{\mu\in\Lambda:\ h_\tau+\xi(\mu)\le R}
\int c_\tau(v_0)\prod_i
\overline{\psi_i(\eta_i\alpha_i(t_\mu)t_i(v_0))}\,dv_0 .
\end{equation}
Here \(\alpha_i\) is the chosen absolute representative and
\(v_{F_i}(\alpha_i(t_\mu))=\mu_i\). Formula \eqref{pi:whittaker-germ-2} is
compact averaging after translating the facet back. Stabilization is uniform on
compact sets of \(\eta\). Indeed all potentially nonzero terms have common
lower bounds on the translated valuations, and on the fixed compact supports a
bounded unit precision of \(\eta\) suffices for all of them. Thus the entire
family of cutoff sums factors through a fixed finite partition there. This
proves local constancy.
Translation by \(T(F)\) preserves the trace.

Let \(d_*=[L:\Lambda]\bar d\). Sum \eqref{pi:whittaker-germ-2} for scalars
\(\eta_i=\varpi_i^{\kappa_i}u_i\) over the representatives and Haar probability
on the units, using cutoff \(R-\xi(\kappa)\). This gives \(d_*\) for large
\(R\) by the description of the adjoint torus, and the sum vanishes for
sufficiently negative \(R\). The combined index \(\ell=\mu+\kappa\) ranges over
\(L\). The unit average is a product of the factors
\[
1_{\ell_i+r_i\ge0}-(q_i-1)^{-1}1_{\ell_i+r_i=-1}.
\]
Multiply the cutoff sum by \(s e^{-sR}\) and integrate in \(R\) over the real
line. For small \(s>0\) the resulting equality reads
\[
d_*+O(s)= J(s)\prod_i
\left(\frac1{1-e^{-s\xi_i}}-\frac{e^{s\xi_i}}{q_i-1}\right),
\quad J(s)=\sum_\tau\int c_\tau(v_0)e^{-s(h_\tau-\xi(r))}\,dv_0 .
\]
The averaged factors have absolutely summable exponential series after
integration by the tails of \(r\). Equivalently first truncate the sums,
average units, then pass to this integrable bound. Thus
\begin{equation}\label{pi:whittaker-germ-3}
J(s)=s^n\left(\prod_i\xi_i\right)d_*+O(s^{n+1}).
\end{equation}
The series is analytic at zero. This single zero of order at least \(n\)
supplies all the moment cancellations.

\subsubsection{The radial sum}\label{pi:whittaker-germ-s4}

Take the special centers \(o_\kappa=-\kappa\), translated from the origin by
\(T_{\rm ad}(F)\) and fixed by \(\sigma\). Use the height \(b_\kappa(y)\)
obtained by applying \(\xi\) to the dominant vector distance from \(o_\kappa\)
to \(y\). With pinned lifts \(\dot w\) of \(w\in \Omega_E\) and \(f_{w^{-1}}=\dot
w^{-1}(0)\) it satisfies
\begin{equation}\label{pi:whittaker-germ-4}
b_\kappa(y)=\max_{w\in \Omega_E}
\xi\big(H_U(\dot w^{-1}y)-f_{w^{-1}}+w^{-1}\kappa\big).
\end{equation}
The lifts are rational over \(E\) by the braid relations and diagram
equivariance. Each term is at most the stated height by retraction of a
segment, since every piece has its original vector type up to Weyl action. For
equality choose a chamber germ at the center containing the segment direction
and an opposite germ in the standard apartment, possible in the spherical link
at a special vertex. The opposite direction in that germ continues the reversed
segment to a ray by angle \(\pi\). An apartment containing \(y\) and the
corresponding chamber at infinity contains this ray with the segment, by
uniqueness of the ray to its endpoint. Retraction in that apartment gives the
dominant value. This proves \eqref{pi:whittaker-germ-4}, including the
correction when the chosen representatives move the origin. The function is
convex by \eqref{pi:whittaker-germ-4} and affine on simplexes by using an
apartment through the simplex and the center, whose vector chamber walls there
are affine walls. Its retained subcomplex is finite, admissible, and invariant
under \(\delta\sigma\).

Write \(D_+(t)\) for the determinant in \eqref{pi:whittaker-germ-1}. For a
stable retracted facet \(t_\mu\tau\), the facets above it are \(t_\mu
u\tau\), with \(u\in U(E)/U_\tau\). Such a facet is fixed by \(\delta\sigma\) if and only if
\begin{equation}\label{pi:whittaker-germ-5}
v_0=u^{-1}\delta\sigma(u)\delta^{-1}\in U_\tau.
\end{equation}
The map \(u\mapsto v_0\) is triangular on absolute heights. On a vector
quotient \(E\otimes_F Y\) its diagonal map is
\(\operatorname{Ad}(\delta)\sigma-1\). Its absolute determinant is that of
\(1-\operatorname{Ad}(t)\) on \(Y\) by cyclic elimination after separable
splitting. Thus \eqref{pi:whittaker-germ-5} defines a bijection with
\(dv_0=D_+(t)\,du\). Denote its inverse by \(u_\delta(v_0)\). On the fixed
compact supports the inverse coordinates have valuations bounded below by
\(-O(1+m)\), by the adjugate bounds on each finite linear quotient and the
finitely many polynomial substitutions. In particular these unipotents move the
origin by \(O(1+m)\). Conjugating by the value of a fixed strictly dominant
split cocharacter at a uniformizer power \(O(1+m)\) puts them in a fixed
compact neighborhood, since every root coordinate contracts.

We justify pointwise evaluation without choosing a radius depending on a
character constancy theorem. \emph{Fix} the regular \(\delta\) first. For
sufficiently close torus perturbations the inverse images in
\eqref{pi:whittaker-germ-5} of the compact stabilizers stay in a common compact
set. The perturbation therefore lies in the kernel of the action on the
coefficient space after conjugation by any such \(u\), and commutes with all \(t_\mu\). This proves
equality of the sets of fixed facets in both directions and equality of their
traces, at every cutoff. The map
\[
(g,h)\longmapsto g^{-1}\delta h\,\sigma(g)
\]
for \(g\) in transverse positive and negative root coordinates about one and
\(h\) in \(T(E)\) is a local chart. Its derivative in the root directions is
invertible by the preceding determinant on both signs, and the torus derivative
is invertible. Take \(g\) fixing all the centers. Conjugation preserves each
truncation. Thus on a neighborhood in the component the alternating trace on
each truncated complex is constant.

Average over a compact open of positive measure in this neighborhood,
normalized to probability. Its operator has finite-dimensional image contained
in the span of retained vertex spaces for sufficiently large \(R\), since that
span increases to \(\pi\). The averaged trace therefore equals the truncated
trace by admissibility. For any smaller compact open the same holds eventually,
so the trace distribution has that constant density on this neighborhood and
for each center the truncated trace stabilizes. This proof works also for a
fixed regular compact torus element with a torus factor retained in the facet
traces. Here \(m\) is large enough that \(\delta\) acts trivially on the finite
list of coefficient spaces. Counting right cosets with
\eqref{pi:whittaker-germ-5}, the stabilized formula is
\begin{equation}\label{pi:whittaker-germ-6}
\begin{split}
D_+(t)\Theta_{\pi,A}(\delta\sigma)
&=\sum_\tau\int c_\tau(v_0)\sum_{\mu\in\Lambda}
1_{\{\mathcal H_{\kappa,\tau,v_0}(\mu)\le R\}}\,dv_0,\\
\mathcal H_{\kappa,\tau,v_0}(\mu)
&=\max_{x\in\bar\tau} b_\kappa(t_\mu u_\delta(v_0)x).
\end{split}
\end{equation}
Indeed the transported trace is that of \(\pi(v_0\delta)A\) with orientation
and the coset weight is exactly \(1/\operatorname{vol}(U_\tau)\). By
\eqref{pi:whittaker-germ-4} and equivariance of retraction under torus
translation, \(\mathcal H_{\kappa,\tau,v_0}\) is a maximum of the linear forms \(\xi w^{-1}\) restricted
to \(V_F\), with shifts \(O(1+m)\) uniformly, by the displacement bound. Their
maximum without shifts bounds a positive multiple of distance.

For fixed \(\delta\) multiply the right hand cutoff of
\eqref{pi:whittaker-germ-6}, defined for every real \(R\), by \(s e^{-sR}\) and
integrate. Its limit as \(s\to0^+\) equals the stabilized value, since the
cutoff sum vanishes for negative \(R\) and is eventually constant. Thus
\eqref{pi:whittaker-germ-6} equals the \emph{constant Laurent coefficient} of
the integral with the lattice indicator replaced by \(e^{-s\mathcal H_{\kappa,\tau,v_0}}\). The lattice
estimate justifies this operation under the integral: at fixed \(m\) there are
common finitely many geometric denominators and bounded shifts. In particular
restricting the integral to a set of volume \(O(q_F^{-c m})\) costs \(O((1+m)^n
q_F^{-c m})\) at the constant coefficient. This control is valid even when the
restricted expression itself has a pole.

\subsubsection{The dominant part of the integral}\label{pi:whittaker-germ-s5}

Work over a fixed separable splitting field containing \(E\). For an absolute
Weyl element \(w\) put \(Q_w=\sum_{\beta\in\Phi^+\cap
w\Phi^-}m_\beta\beta^\vee\). We claim that if every \(r_i\le\epsilon m\) for a
sufficiently small fixed \(\epsilon>0\), then
\begin{equation}\label{pi:whittaker-germ-7}
\mathcal H_{\kappa,\tau,v_0}(\mu)=h_\tau-\xi(r)
+ \mathcal H_m(\mu+\kappa+r),\qquad
\mathcal H_m(z)=\max_{w\in \Omega_E}\xi\big(w^{-1}(z-Q_w)-f_{w^{-1}}\big).
\end{equation}
Here \(Q_w\) is in \(V_E\) when \(w\in \Omega_E\). We verify the formula on absolute
flags first, so that no relative rank-one calculation for multipliable roots is
needed.

Put \(u=u_\delta(v_0), g=u^{-1}\), and
\[
z=g t g^{-1}=(v_0\delta)\,\sigma(v_0\delta)\cdots
\sigma^{[E:F]-1}(v_0\delta),\qquad
z_0=v_0\sigma(v_0)\cdots\sigma^{[E:F]-1}(v_0).
\]
On the compact supports \(z\) differs from \(z_0\) to precision \(m-O(1)\). The
positive unipotent \(z_0\) has simple-coordinate valuations \(r_i/e_i\) on each
orbit. On the good set its only geometric fixed Borel is \(B\): conjugation by
\(B\) retains the nonzero simple coordinates, and every nonidentity Weyl
position in Bruhat decomposition takes at least one such simple root to a
negative root under its inverse.

In fact all flags fixed by \(z\) are in the opposite cell about \(B\) with
negative coordinates of valuation at least \(c' m\), with \(c'>\epsilon\) after
decreasing \(\epsilon\). To see the quantitative assertion embed the flag
variety in projective space with \(B=[1:0:\cdots:0]\). In each affine chart
with a maximal coordinate normalized to one, the other coordinates are bounded.
For the incidence of a flag fixed by an element of \(U\), each normalized
coordinate vanishing at \(B\), multiplied by the product of all the simple
unipotent coordinates, is in the radical of the incidence and flag ideal by the
just proved uniqueness. On a chart not containing \(B\) the normalized unit
coordinate itself is among those functions. Raise each product to a fixed power to
obtain a polynomial identity by the Nullstellensatz. The incidence equations at
\(z_0\) and a flag fixed by \(z\) vanish to precision \(m-O(1)\), by
restricting the group incidence equations to \(U\). All coefficient polynomials
are bounded on the compact charts. Thus each tested coordinate has valuation at
least \(m/C_1-\sum_i |i|r_i/e_i-O(1)\). A sufficiently small \(\epsilon\)
proves the assertion, including conversion to regular coordinates at \(B\).

Factor
\[
g\dot w=\bar u_w a_w n_w
\quad\text{in }U^- T U .
\]
This is possible since \(g\dot w B\) is fixed by \(z\), with \(\bar u_w\) as
small as just shown. Let \(b_w'=w\nu(a_w)\). Then \(b_1'=0\). For an absolute
simple root \(\alpha\in i\), the \(\alpha\)-coordinate of the unipotent factor
on the left of the torus in
\[
\bar u_w^{-1}z\bar u_w
=a_w n_w w^{-1}(t)n_w^{-1}a_w^{-1}
\]
has valuation \(r_i/e_i\), since the small change preserves that simple
coordinate to higher precision. Consequently
\[
v((n_w)_\alpha)=r_i/e_i-m_{w\alpha}
-\alpha(\nu(a_w)).
\]
In the adjacent factorization for \(ws_\alpha\) the torus is multiplied by
\(\alpha^\vee((n_w)_\alpha)\) up to units by the \({\rm SL}_2\) big-cell
identity. Indeed write the simple coordinate first in \(n_w\), so the remaining
positive roots stay positive after conjugation through the reflection. The new
negative simple factor joins the old negative group. Pinned representatives
differ in such products only by integral torus factors. Applying \(ws_\alpha\)
to this new torus valuation gives
\[
b'_{ws_\alpha}=b'_w+
(m_{w\alpha}-r_i/e_i)\,w\alpha^\vee .
\]
Along a reduced word this gives \(b'_w=Q_w-r+wr\), since \(r-s_\alpha
r=(r_i/e_i)\alpha^\vee\). The formula includes all intermediate absolute simple
reflections.

For \(w\in \Omega_E\) uniqueness of the factorization gives \(E\)-rational factors.
In \(\dot w^{-1}u=n_w^{-1}a_w^{-1}\bar u_w^{-1}\) the last factor fixes all the
finitely many representative facets when \(m\) is large and the first is
invisible to retraction. Hence
\[
H_U(\dot w^{-1}t_\mu u x)=x+w^{-1}\mu-\nu(a_w)
\qquad(x\in\bar\tau).
\]
Substitution in \eqref{pi:whittaker-germ-4} proves \eqref{pi:whittaker-germ-7}.

\subsubsection{Taking the constant term}\label{pi:whittaker-germ-s6}

In \eqref{pi:whittaker-germ-6} use \eqref{pi:whittaker-germ-7} throughout,
including on the exceptional set, in the exponential sum. The cost at the
constant coefficient is \(O(q_F^{-c m})\) for some \(c>0\). Indeed for the
original expression this follows from the estimate after
\eqref{pi:whittaker-germ-6} and the upper tails. For the replacement the shifts
have size \(O(1+m+\|r\|)\). The lattice estimate and exponential tails give the
same conclusion after decreasing \(c\). Passage under the integral for the
unbounded shifts follows from the cone proof: after multiplying by \(s^n\) the
finitely many types of denominators are regular at zero and the bounds are
polynomial in the shifts times \(\exp(C_2|s|(1+m+\|r\|))\), integrable on a
small disk at fixed \(m\).

Sum over the centers \(\kappa\). Since \(r\in L\), translation by it permutes
the combined lattice \(L\), even when it does not preserve \(\Lambda\). Thus
the constant coefficient sought for
\([L:\Lambda]D_+(t)\Theta_{\pi,A}(\delta\sigma)\) is, up to that error, the
constant coefficient of
\[
J(s)\sum_{\ell\in L}e^{-s \mathcal H_m(\ell)} .
\]
By \eqref{pi:whittaker-germ-3} and the lattice estimate only the leading
coefficient of the last series enters. Its unshifted maximum on \(V_F\) is
\(\max_{w\in \Omega_F}\xi(w^{-1}x)\), since the \(F\)-dominant representative is
already \(E\)-dominant by restriction of the same absolute positivity. The
relative Weyl group preserves \(L\), by the normalizer action on the adjoint
torus. The integral of the exponential of the negative maximum is therefore
\(|\Omega_F|/\prod_i\xi_i\), using the basis \(b_i\) on the dominant cone with
covolume one. This proves \eqref{pi:whittaker-germ-1}.

Finally a single strictly dominant \(F\)-cocharacter \(\lambda\) in \(T\)
suffices for simultaneous approaches. Take \(t_j=\lambda(1+\varpi_F^j)\). For
every absolute root the pairing \(b=\langle\beta,\lambda\rangle\) is a nonzero
integer, and the valuation of \(1-\beta(t_j)\) is \(j p^{v_p(b)}\) by the
binomial identity, also for negative \(b\). Lift \(1+\varpi_F^j\) near one by
the scalar norm \(E^\times\to F^\times\) and then apply \(\lambda\). The
differential is the surjective trace, so local analytic inversion on a
complementary line loses bounded precision. This gives the same regular \(t_j\)
for both formulas, including when \(p\mid[E:F]\). At these points the densities
given by the ordered Borel charts are locally constant, so the equality in
cyclic comparison (\S\ref{pi:cyclic-pairs}) gives equality of the two averages.
The same applies successively to finite sums of tensor products with other
fixed functions. This proves Theorem~\ref{pi:whittaker-germ-result1}.
\space
\subsection{The rank and value estimates}\label{pi:return-comparison}

We prove the rank and value estimates used in the generation argument
(\S\ref{pi:generation-s3}) for a quasi-split simply connected absolutely simple
group and a cyclic extension \(E/F\) with generator \(\sigma\), using the
pinned diagram action. The rank inequality needs no lower-rank classification.
The value inequality uses the statements for proper Levi subgroups available in
that induction and, upstairs, \emph{only the uniqueness of the generic tempered
member for each trace datum}, in the toral case where the bound is used. It
allows additional nongeneric discrete series upstairs with the same semisimple
parameter. This is needed at the start of the induction
(\S\ref{pi:generation-s5}), where the upper parameters are not yet known to
have a single discrete member.

In \S\ref{pi:return-comparison-s1} the pairs of matching traces of
\S\ref{pi:cyclic-pairs} give a Gram identity between the untwisted and the twisted
Euler--Poincaré pairings, which proves the rank bound. In
\S\ref{pi:return-comparison-s2} a polynomial in the sum of the weak restrictions
removes the properly induced part upstairs without changing the Borel norm
identity, and the Whittaker germ then matches the average Whittaker values. In
\S\ref{pi:return-comparison-s3} a Cauchy--Schwarz inequality over the component
group proves the value bound.

\subsubsection{A function on the lower group determines the Gram matrix}\label{pi:return-comparison-s1}

Use the untwisted and twisted Euler--Poincaré pairings \(B_F,B_{E,\sigma}\) of
\S\ref{pi:elliptic-tests-s1}, conjugate linear in the first variable. Fix an
upper semisimple parameter. On any lower semisimple parameter restricting to it, consider all pairs
\((\Theta_F,\Theta_E)\) given by Theorem~\ref{pi:cyclic-pairs-result1},
before standard subtraction. For each such pair perform the simultaneous
subtraction (\S\ref{pi:cyclic-pairs}), giving a tempered pair \((X,Y)\). Its
two semisimple parameters are unchanged when nonzero. We retain three facts.

\begin{itemize}
\item The
regular Borel norm identity holds for the new pair, and the elliptic values are
unchanged and stable on both sides.
\item For
\emph{any two} such pairs, also with different lower semisimple parameters, one has
\begin{equation}\label{pi:return-comparison-1}
B_F(X,X')=B_{E,\sigma}(Y,Y').
\end{equation}
Indeed the Euler--Poincaré functions of the first \emph{original} pair match on all regular
invariants, by Proposition~\ref{pi:elliptic-tests-prop1}(iv) and the count of
rational conjugacy classes in \S\ref{pi:cyclic-pairs-s1}. Pair them with the
second original pair, by Theorem~\ref{pi:cyclic-pairs-result1}; this compares
all matching compactly supported functions, even ones whose support meets the
singular set. Standard subtraction changes the traces only by properly induced
terms, which lie in both radicals of the Euler--Poincaré pairing, by the
\hyperref[pi:proper-radical]{computation of the proper induction radical} in
\S\ref{pi:elliptic-tests-s2}.
Thus full matching is applied only to the original pairs in proving
\eqref{pi:return-comparison-1}.
\item For
any tempered combination \(Z'\) at a lower semisimple parameter whose character has nonzero
stable regular elliptic mean, one of these \(X\)'s at that semisimple parameter has
\(B_F(Z',X)\ne0\). Start with the Euler--Poincaré function of \(Z'\), which has the requisite
nonzero orbital sum. Its trace against the constructed lower combination is
unchanged by subtraction. Nonzero pairing forces the same semisimple parameter, by disjoint
tempered support and parabolic compatibility. Thus the original pair also lies
over the required upper semisimple parameter.
\end{itemize}

On the untwisted side different association classes are orthogonal. The untwisted
form is positive semidefinite by \cite[\S7, (91) and Proposition 7.2]{piOS1}.
On the discrete series of this semisimple group
the untwisted form is the usual orthonormal one by the same calculation with
full inducing Levi.

For each lower semisimple parameter take its stable discrete vectors. A nonzero such vector
has nonzero elliptic character by the regular cutoff proof
(\S\ref{pi:stable-action-s3}), hence nonzero mean. At a lower semisimple parameter with an
extra discrete member it suffices to take one such member:
Proposition~\ref{pi:elliptic-tests-prop2} gives the nonzero mean. On any finite subspace
built from these choices, pairing with the lower \(X\)'s separates points by
the last fact above, taking each semisimple parameter separately. Consequently among those
\(X\)'s we can choose at least this many independent vectors modulo the
radical of \(B_F\). Their Gram matrix is positive definite. Equation
\eqref{pi:return-comparison-1} proves the requested rank bound, including the
augmentation. More generally \emph{any one} tempered combination with nonzero
mean supplies one dimension at its own semisimple parameter, by the same proof. This
stronger version is useful for inner forms.

At a discrete bounded completion every tempered member is discrete. Otherwise
it would be a summand of a proper unitary induction. The inducing discrete
series has a bounded completion by
Proposition~\ref{pi:discrete-globalization-result2}, whose image in the
\(L\)-group must be the given completion, by compatibility with parabolic
induction and Lemma~\ref{pi:unique-open}; the connected fixed center of the
proper dual Levi subgroup would then be a torus of positive dimension in the
finite centralizer. The lower
\(X\)'s at such a semisimple parameter are now stable discrete vectors themselves. Their span
is the entire stable discrete space by separation, using finite fibers
(\S\ref{pi:finite-fibres}). Consequently for every finite combination \(X\) of
these stable vectors with common upper semisimple parameter there exists a tempered \(Y\)
there with Borel norm identity and
\begin{equation}\label{pi:return-comparison-2}
B_{E,\sigma}(Y,Y)=\|X\|^2.
\end{equation}

\subsubsection{Removing weak restrictions}\label{pi:return-comparison-s2}

For the value estimate suppose the upper \(L\)-parameter \(\eta\) has toral
\(T=Z_{\widehat G}(\eta)^\circ\). Write \(C'=Z_{\widehat G}(\eta),\ A=C'/T,\ A_0=Z_{C'}(T)/T,\ \Omega=A/A_0,\ V=X_*(T)\otimes\mathbb
R\). Use the chosen lift \(x\) of the field generator with the order hypothesis
in generation (\S\ref{pi:generation-s2}). For the value estimate we use the
induction hypothesis for the proper quasi-split Levi subgroups and uniqueness of
the generic tempered member upstairs for each trace datum, as specified in
\S\ref{pi:generation-s3}. If \(T\ne1\),
every upper proper discrete induction contributing here comes from the same
\emph{parameter Levi} \(Z_{\widehat G}(T)\) up to association of the Levi and
parameter, since the inducing fixed connected center must be maximal in \(T\)
by lower-rank discreteness. The rational positions are as in chambers
(\S\ref{pi:chambers-s1}). This argument leaves all ambient discrete members
untouched. The Plancherel reflections in all these inductions are absent by
Proposition~\ref{pi:plancherel-prop}(ii). When \(T=1\) every member is already
discrete.

We use orthonormal bases of the traces of \(\sigma\)-stable irreducible representations, with their chosen
field operators of order dividing \([E:F]\). Let \(P=LN\) range over the proper
field-stable standard parabolics over \(E\). Use normalized Jacquet restriction
\(r_P\) left adjoint to induction and let \(r_P^w\) keep the generalized
central exponents of zero real part on the split center of \(L\). This exact
operation is on finite-length representations and the field-stable sum of the
indicated blocks. For a discrete induction \(I=i_M^G\tau\), the geometric lemma
retains in \(r_P^w I\) precisely the positions carrying \(M\) into \(L\). For
any other position an interior contracting cocharacter of \(P\) gives a proper
Jacquet direction in the transported inducing Levi. Casselman's strict
criterion \cite[Proposition III.1.1]{Wal}, in the conventions of
\cite[\S\S1.3--1.4]{piSZ}, gives a nonunitary real exponent on this direction, central in \(L\),
hence retained on the subsequent induction in \(L\). For a surviving position
the subquotient is an induction \(J_L\) of the transported unitary discrete
series inside \(L\). It is semisimple and tempered. These operations preserve
the full inducing orbit on reinduction by stages.

In fact the whole weak restriction is semisimple in this situation. Let \(S\)
be the stabilizer of the discrete datum in its relative normalizer and \(S_L\)
the stabilizer at one of the surviving positions inside \(L\). Among the
positions exactly \(|S|/|S_L|\) give the specified \(L\)-association class:
after fixing one position the others are its composites with the datum
stabilizer, with precisely the left \(L\)-identifications just counted. Here a
position is taken modulo the Weyl groups of the two Levis as in the geometric
lemma. All other classes have disjoint support. The commuting algebra theorem
in chambers (\S\ref{pi:chambers}) gives \(\dim{\rm End}(J_L)=|S_L|\), since a
rank-one zero there would be a zero for \(I\). Thus maps from the
semisimplification into \(J_L\) have dimension \(|S|\). For the module itself
one has
\[
{\rm Hom}_L(r_P^w I,J_L)
={\rm Hom}_L(r_P I,J_L)
={\rm Hom}_G(I,i_P J_L),\qquad i_P J_L\simeq I.
\]
This dimension is also \(|S|\). Applying the equality to every such semisimple
target forces full composition multiplicity in the cosocle at every irreducible,
proving semisimplicity. It passes to summands, and a discrete member has zero
weak restriction.

On these spaces of traces of \(\sigma\)-stable representations, \(i_P\) and
\(r_P^w\) are therefore adjoints for the orthonormal bases. Indeed decompose into multiplicity spaces
with the Hom transport. A cycle of representations that is not \(\sigma\)-stable has zero trace. For a
\(\sigma\)-stable irreducible representation \(U\) of \(G(E)\) and \(H_L\) of \(L(E)\), the space \({\rm
Hom}_L(H_L,r_P^w U)\) is dual by composition to \({\rm Hom}_L(r_P^w U,H_L)\).
The latter identifies with \({\rm Hom}_G(U,i_P H_L)\). Finite order makes the
paired traces conjugate. Include in the Levi space all \(\sigma\)-stable irreducible representations
arising by weak restriction, whose inductions stay at the specified semisimple parameter. Thus
the operator
\[
\Delta_w=\sum_P i_P r_P^w
\]
on the traces with the given upper semisimple parameter is positive self-adjoint
for this Hermitian form, with
kernel the intersection of the kernels of the weak restrictions \(r_P^w\). It preserves each association
class, so the kernel assertion holds on each separately.

Let \(e\) be the polynomial equal to one at zero and zero at all nonzero
eigenvalues of \(\Delta_w\), for instance \(\prod_{\lambda\ne0}(1-t/\lambda)\) over
distinct eigenvalues. The space is finite by finite fibers
(\S\ref{pi:finite-fibres}). Set \(Y'=e(\Delta_w)Y\). The difference from \(Y\) is properly induced from field-stable parabolics,
hence in the radical of \(B_{E,\sigma}\). For the lower discrete
combination \(X\), all the corresponding lower weak restrictions vanish. By
preservation of the Borel identity (\S\ref{pi:cyclic-pairs-s4}), each \(i_P
r_P^w\) turns a pair \((X,Y)\) with that identity into a pair \((0,i_P r_P^w
Y)\) with the identity. Repeat on the resulting pairs, using the same
polynomial for the whole semisimple parameter. Thus \((X,Y')\) satisfies the Borel identity.
By the Whittaker germ (\S\ref{pi:whittaker-germ}),
\begin{equation}\label{pi:return-comparison-3}
{\rm Wh}_{F,{\rm av}}(X)={\rm Wh}_{E,\sigma,{\rm av}}(Y'),
\qquad B_{E,\sigma}(Y',Y')=\|X\|^2,\qquad
r_P^w Y'_{\mathcal O}=0
\end{equation}
for each proper field-stable \(P\) and each inducing orbit \(\mathcal O\). The
average on the right uses the trace lifts of the lower data with lower
probability.

\subsubsection{The value bound on one orbit}\label{pi:return-comparison-s3}

Fix one of these trace data. If \(T=1\), the twisted Euler--Poincaré pairing on the traces of
\(\sigma\)-stable discrete series is orthonormal, since the finite transport cancels on each
scalar endomorphism. The one generic line, or zero if absent, gives the bound
with \(\delta=1\) in \eqref{pi:generation-2}.

Suppose \(T\ne1\). Take the generic induction \(I_0\) for this datum as in
chambers (\S\ref{pi:chambers}). Its generic summand is the only generic
representation with this semisimple parameter, by the uniqueness of the
generic member upstairs. On the full proper inducing list,
including its nongeneric orbits, the twisted Euler--Poincaré pairing is positive
semidefinite by formula \eqref{pi:generic-induction-5} for Ext. In detail the
proper list is exhausted by the displayed inductions by the minimal-Levi
argument above and lower rank, so the formula applies to that entire list. Each
term of its determinant average is nonnegative on the diagonal, because a
finite real action has conjugate pairs of nonreal eigenvalues and real
eigenvalues \(\pm1\). Any extra upper discrete members are orthogonal with
identity matrix. Distinct tempered orbits are mutually orthogonal also for the
twisted pairing, since the underlying Ext vanishes.

On the one orbit containing \(I_0\), use the basis indexed by \(\sigma\)-stable irreducible
\(\Omega\)-modules \(U\), with smooth objects \(X_U=(I_0\otimes U)^\Omega\).
These exhaust the summands of \(I_0\) by \eqref{pi:chambers-3} of chambers
(\S\ref{pi:chambers}). The field operator on \(I_0\) has \([E:F]\)-th power
one: composing its transported families \([E:F]\) times gives the identity
position, therefore a scalar at zero by the regularity argument of that proof.
The scalar is one by the Whittaker normalization. Choose extensions of the
\(\sigma\)-stable \(U\)'s of order dividing \([E:F]\), by rescaling, with the trivial extension on
the trivial enhancement. Use the resulting finite actions on \(X_U\) and expand this
part of \(Y'\) with coefficients \(c_U\). Then for
\[
f(g)=\sum_U c_U\,{\rm tr}(g\mid U),\quad g\in\Omega x,
\qquad d(g)=\det(1-g\mid V),
\]
we have
\begin{equation}\label{pi:return-comparison-4}
\frac1{|\Omega|}\sum_{\Omega x} d(g)|f(g)|^2\le\|X\|^2,\qquad
\frac1{|\Omega|}\sum_{\Omega x} f(g)={\rm Wh}_{E,\sigma,\psi}(Y').
\end{equation}
The first follows from \eqref{pi:return-comparison-3} and the Ext formula
restricted to inflated enhancements, the second from averaging the \(U\)'s and the
one generic line. Here the character of the enhancement is also the \emph{conjugate} trace
on the multiplicity module \({\rm Hom}_G(X_U,I_0)\), since this module is
\(U^\vee\) with the induced field operator. This follows by invariant evaluation, or by
writing \(I_0\) in \(\Omega\)-isotypes before taking the invariants defining
\(X_U\).

We claim \(f(g)=0\) if \(V^g\ne0\). Choose a nonzero fixed rational direction.
Identify the twist space with the real apartment by a Weyl- and field-invariant
rational metric and move that direction to the dominant chamber, transporting
the inducing datum. It is now fixed by the field action alone, by uniqueness of
the dominant representative. Its centralizer \(L\) is a proper field-stable
standard Levi. The correcting Weyl position lies in \(L\), since it fixes that
direction. In the model \(i_P J_L\) by induction in stages from the transported
datum, the operator at \(g\) is induction of the corresponding field operator
on \(J_L\), up to a common nonzero scalar. To check the comparison with the
original \(I_0\) model, change the parabolic by the regular galleries of
chambers (\S\ref{pi:chambers}), allowed for every wall here. In the stages
model translate by the indicated position and use the standard integrals inside
\(L\). The conjugated and the original operators lie over the same position of
the twisting variable, so are proportional on the irreducible locus and remain
proportional at zero by invertibility. This argument identifies one operator on
the \emph{whole} \(I_0\), without making independent scalar choices on its
summands.

By the two adjunctions used for weak restriction, its multiplicity trace at
\(X_U\) is computed on
\[
{\rm Hom}_L(r_P^w X_U,J_L).
\]
The conjugate trace is linear in the twisted weak class of \(X_U\). Indeed
write source and target as sums of irreducible representations with multiplicity spaces.
Cycles that are not \(\sigma\)-stable have trace zero. On a \(\sigma\)-stable irreducible representation choose a
finite-order field action. The Hom trace is the product of the trace on the
target multiplicity and the inverse-action trace on the source multiplicity.
After conjugation the latter is the given trace of the finite-order source
transport, and the former is a fixed factor independent of \(U\). Thus the
vanishing in \eqref{pi:return-comparison-3} on this orbit proves the claim.

Cauchy--Schwarz in \eqref{pi:return-comparison-4}, now only on \(d>0\), gives
\[
\big|{\rm Wh}_{E,\sigma,\psi}(Y')\big|^2
\le \|X\|^2\frac1{|\Omega|}\sum_{\substack{g\in\Omega x\\d(g)>0}}\frac1{d(g)}
=\|X\|^2\frac1{|A|}\sum_{\substack{g\in A x\\d(g)>0}}\frac1{d(g)}.
\]
The equality uses the kernel \(A_0\) acting trivially on \(T\). The same \(Y'\)
works for every lifted datum, and the bound is independent of it. Average using
\eqref{pi:return-comparison-3}. This proves the value inequality in generation
(\S\ref{pi:generation}).
\space

\section{Bounded parameters by induction from a minimal Levi}\label{pi:bounded-induction}

When the cyclic comparison is made, the parameter over the upper field can
cease to be discrete, and its connected centralizer must then be kept.
This section treats a bounded parameter $\Phi$ with minimal Levi subgroup
$M$ through the induction of the generic member of $M$.
Section~\ref{pi:monodromy-open} gives an explicit presentation of the
localization of \S\ref{pi:one-leg}, with the Frobenius allowed to vary.
Section~\ref{pi:filtered-induction} shows that the localized action
commutes with parabolic induction. Section~\ref{pi:chambers} computes the
commutant of the induced generic member: as Frobenius varies, the maps
out of the unit identify its action with the action on functions on a
finite set of cosets, and multiplication then gives the projection for
every enhancement, including repeated inducing representations.
Section~\ref{pi:generic-induction} computes the resulting matrix of
Euler--Poincaré pairings on an induced packet.

\subsection{A presentation of the localization}\label{pi:monodromy-open}

Let \(G\) be connected quasi-split reductive with dual group \(\widehat G\), and
\(\Phi=(r,\gamma)\) bounded modulo center, with semisimple parameter \(\theta\),
\(\ell\)-adic \(L\)-parameter \(\rho\), and \(e,h\) as in the extremal calculation (\S\ref{pi:one-leg-s1}).
Use characteristic-zero coefficients. Put \(C=Z_{\widehat G}(\Phi),\ K=Z_{\widehat G}(\theta)\). No
restriction on roots of \(C^\circ\) is imposed.

We construct the action, on the completed open localization \(L\) of
\S\ref{pi:construction}, that is
needed for the induction: the open set \(w\ne0\) cut out by the extremal
coefficient (\S\ref{pi:monodromy-open-s1}) is compared with the quotient
\([C^\circ/C]\) completed along the fiber of the identity in the invariant
quotient. The comparison holds to \emph{every
order in the invariant ideal} (\S\ref{pi:monodromy-open-s2}); this suffices for
the tensor action on objects killed by a power of the invariant ideal, including
extensions (\S\ref{pi:monodromy-open-s3}). For a parameter that is discrete
modulo the center, \S\ref{pi:monodromy-open-s2} also identifies the open set
\(w\ne0\) with the inverse image of the open orbit of the projected parameter;
this proves the two comparisons of \(L\) with localizations to the orbit that
are stated in \S\ref{pi:construction}. In \S\ref{pi:monodromy-open-s4} the
same presentation is computed on a minimal Levi subgroup and transported.

\subsubsection{One Frobenius value}\label{pi:monodromy-open-s1}

Use an affine framed component \(X\) containing \(\theta\), with \(R=k[X]^{\widehat G}\)
and \(\mathfrak m\) the point of \(\theta\). Write \(\widehat X=X\times_R{\rm
Spec}\,\widehat R\) for the base change to the completed invariant
ring. We use the presentation of framed components and the criterion for closed
orbits recalled in \S\ref{pi:one-leg-s2}, after \cite[Theorem VIII.1.3 and its
proof, Definition VIII.3.1 and Proposition VIII.3.2]{iiaFS}. Let \(V,\mathrm{ht},s=f^a,u,z_\pm\) be as in
\S\ref{pi:one-leg}, and let \(\rho^{\rm univ}\) be the universal \(L\)-parameter on \(X\). The adjoint representation ignores the real central
direction. If \(\mathrm{ht}>0\), the two simple extreme roots of the characteristic
polynomial of \(V(\rho^{\rm univ}(s))\) at \(\theta\) lift by Hensel to disjoint linear
factors over \(\widehat R\). Their projectors define rank-one equivariant
summands \(E_\pm\) of the constant bundle \(V\) on \(\widehat X\). The rank
assertion holds over the whole base: the characteristic polynomial splits into
coprime blocks with precisely these linear factors. Set
\begin{equation}\label{pi:monodromy-open-1}
\Delta=E_+\otimes E_-^\vee,\qquad
w=\operatorname{pr}_+(V(\rho^{\rm univ}(u))-1)^{\mathrm{ht}}|_{E_-}\in\Gamma(\widehat X,\Delta)^{\widehat G} .
\end{equation}
For \(\mathrm{ht}=0\) use the trivial line and section one. Let \(S\) be the coordinate
ring of \(w\ne0\) on \(\widehat X\). It is affine since locally on the base
this is a principal open. As an equivariant module its direct image is
\(\operatorname{colim}_{n\ge0}\Delta^n\) with transitions \(w\).

\emph{Fiber assertion.} The geometric points of this open over \(\mathfrak m\)
are exactly the \(\ell\)-adic \(L\)-parameters
\begin{equation}\label{pi:monodromy-open-2}
\rho_x(i)=\rho(i),\quad \rho_x(f)=x\rho(f),
\qquad x\in C^\circ\ \text{unipotent},
\end{equation}
and their \(\widehat G\)-conjugates. The ambiguity in the pair of frame and \(x\) is
precisely \(C\), acting on \(x\) by conjugation.

Indeed use the pointwise logarithm argument of
\S\ref{pi:one-leg-s2}, with the ambient group in place of the Levi, to fix
the finite part of inertia and semisimple Frobenius at \(\theta\). The
remaining data are a raising element \(N\in\widehat{\mathfrak g}_2^r\) and a commuting
unipotent in \(K_N\). The bottom and top extreme lines are unchanged by this
unipotent. If \eqref{pi:monodromy-open-1} is nonzero, the first exterior factor
gives surjectivity \(\widehat{\mathfrak g}_0^r\to\widehat{\mathfrak g}_2^r\) by \({\rm ad}N\).
Since \(\widehat{\mathfrak g}_0^r={\rm Lie}(K)\) this says \(K N\) is open. The same
holds for \(e\) by the string decomposition, so \(N\) is conjugate to \(e\) by
\(K\). Moreover \(K_e=C\) by the stabilizer calculation
(\S\ref{pi:one-leg-s3}). Unipotents in characteristic zero lie in the identity
component. Conversely all parameters in \eqref{pi:monodromy-open-2} give a nonzero
value of \(w\), by the top string, and have the prescribed closed specialization. For
\(h=0\) there is no nonzero raising element. The semisimple Frobenius and
raising element are recovered functorially at field points by Jordan
decomposition and tame logarithm, so the asserted ambiguity follows.

\subsubsection{All orders of the completion}\label{pi:monodromy-open-s2}

Form the smooth affine scheme
\[
Y=\widehat G\times^C C^\circ,\qquad
D=k[C^\circ]^C,\quad \mathfrak n=[1]\in{\rm Spec}\,D .
\]
The right action in the contracted product is by conjugation on the second
factor. Affineness follows from reductivity of \(C\), or by affine descent over
the affine homogeneous space \(\widehat G/C\). Formula \eqref{pi:monodromy-open-2}, now
on \emph{all} \(x\in C^\circ\), defines a regular map \(Y\to X\). The equations
hold since \(x\) centralizes \(\rho\). The image is in the chosen component by
connectedness and the degeneration of \(\rho\) to \(\theta\). Put
\(S'=k[Y]\otimes_D\widehat D_{\mathfrak n}\). The map factors on this base
through \(w\ne0\), and
\begin{equation}\label{pi:monodromy-open-3}
S/\mathfrak m^n S \ \simeq\
S'/\mathfrak m^n S'\qquad(n\ge1).
\end{equation}

First the map is étale at the frame of \(1\). In the tangent calculation of
\S\ref{pi:one-leg-s3} the cokernel of \({\rm ad}(e)\) with inverse
norm twist still gives zero Frobenius invariants. Inflation gives
\[
H^1(W_F,\widehat{\mathfrak g}_\rho)=
(\widehat{\mathfrak g}_\rho)^I/(f-1)(\widehat{\mathfrak g}_\rho)^I
\simeq\mathfrak c .
\]
The last identification uses semisimplicity of \(f\) and the trivial strings in
height zero. Varying \(x\) gives precisely this tangent map, and the frame
directions give the remaining tangent along the orbit. Thus the differential is
an isomorphism. The target is smooth there: the source is smooth of dimension
\(\dim \widehat G\), the map has zero-dimensional fiber locally by the differential, and
the target has that same tangent dimension. The étale locus is invariant, so
contains every frame of every unipotent in \(C^\circ\), by contraction of that
unipotent to one in \(C^\circ\).

Next \(R\to D\) is finite as a map of algebras in the sense that \(D\) is a
finite \(R\)-module. On a maximal torus \(T\subset C^\circ\) the eigenvalues on
a sufficiently divisible Frobenius power in a faithful ambient representation
are \(b_j\lambda_j(x)^a\), with \(b_j\) nonzero constants and \(\lambda_j\)
generating \(X^*(T)\). This holds because \(T\) commutes with \(\theta(f)\).
The characteristic coefficients of that power and its inverse are ambient
invariants. Thus all these characters and inverses are integral over the image
of \(R\), giving finiteness of \(k[T]\) over \(R\). The subring \(D\) embeds by
restriction since semisimple elements are dense. Noetherianity gives the claim.

The completed base at \(\mathfrak n\) is therefore one open-closed factor of
\(D\otimes_R\widehat R\). The closed fiber of that factor is supported at
\([1]\), whose inverse image in \(C^\circ\) consists of the unipotents:
conjugation invariants for the connected group distinguish semisimple classes
and the residual finite group fixes the identity. Both the étale locus and the
nonvanishing locus of \eqref{pi:monodromy-open-1} contain this entire fiber on
\(Y\). Their complements after base change are invariant closed sets. Any
nonempty such set meets that fiber since its image in the affine quotient over
the complete local ring is closed. Here invariants commute with scalar
extension by Reynolds projection and the quotient is \({\rm Spec}\,\widehat
D_{\mathfrak n}\). This proves the required factorization and étaleness. On
reduction modulo each \(\mathfrak m^n\) the morphism is étale and bijective on
geometric points by the fiber assertion, with a unique frame modulo \(C\).
Hence it is a surjective radicial étale morphism, an isomorphism. This proves
\eqref{pi:monodromy-open-3}.

\paragraph{Comparison with the orbit for a discrete parameter.}
Suppose that \(C^\circ=Z^\circ\), that is, that \(\Phi\) is discrete modulo
the center. Let \(U\) be the inverse image in \({\rm Par}_G\) of the open orbit
of the projected parameter in the stack of \(L\)-parameters of \(G_{\rm sc}\),
as in \S\ref{pi:central-period-s1}, and let \(D(w)\subset\widehat X\) be the
open subscheme where \(w\ne0\) (\S\ref{pi:construction}). We claim that
\[
 [D(w)/\widehat G]=[\widehat X/\widehat G]\times_{{\rm Par}_G}U .
\]
In particular, when \(C\) is finite this open is \(BC\), and the operation
\(L\) of \S\ref{pi:construction} equals the localization \(\mathcal L\) of
\S\ref{pi:one-leg-s3} on arbitrary inputs, not only on the subcategory of
\S\ref{pi:monodromy-open-s3}, on which completion changes nothing. The proof
excludes components of the completed open away from the closed fiber, which
the isomorphisms \eqref{pi:monodromy-open-3} modulo all powers of
\(\mathfrak m\) would not exclude by themselves.

\emph{Step 1: \(w\) is invertible on \(U\).} Work on the framed scheme. The
representation \(V\) of \S\ref{pi:one-leg-s1} factors through the adjoint
group, so over \(U\) the characteristic polynomial of \(V(\rho^{\rm univ}(s))\) is constant.
There its two Hensel factors are the constant linear factors for \(z_\pm\),
since the differences of \(z_\pm\) from all the other roots are units already
on the local base. So \(w\) is invertible on the inverse image of \(U\) in
\(\widehat X\), with the convention of \eqref{pi:monodromy-open-1} when
\(\mathrm{ht}=0\).

\emph{Step 2: a complete local domain.} Suppose that an irreducible
component \(X_1\) of the closed complement of this inverse image in
\(\widehat X\), with its reduced structure, meets \(D(w)\). It is invariant,
since \(\widehat G\) is connected. Its image in the affine quotient
\({\rm Spec}\,\widehat R\) is closed, hence contains the closed point, so
\(X_1\) contains the unique closed orbit in that fiber, in particular the
frame \(\theta\). Let \(A\) be the quotient of the completed local ring of
\(X_1\) at this frame by a minimal prime; by flatness of completion and going
down, this prime lies over the generic point of \(X_1\). Then \(A\) is a
complete local domain with residue field \(k\), and \(w\) is nonzero over its
fraction field, because \(X_1\) is irreducible and meets \(D(w)\). We consider
the universal parameter over \(A\).

\emph{Step 3: the inertial part.} On the finite wild level of the chart, a
sufficiently divisible power of a tame lift centralizes the finite wild
quotient and has trivial image at \(\theta\). Its eigenvalues in a faithful
representation of the pinned extension are roots of unity of bounded
order. Indeed, conjugation by an arithmetic Frobenius raises the tame
generator to its \(q\)-th power modulo the finite wild quotient. To obtain an
exact relation, note that two lifts with the same tame projection differ by
an element of a finite normal subgroup; after a common power centralizing
this subgroup their ratio lies in its center and commutes with both powers,
and raising both to the exponent of this finite center makes them equal. So
the characteristic polynomial is unchanged when its roots are raised to the
\(q\)-th power, and reduction to \(\theta\) forces all the roots to be one. The
logarithm of this unipotent element, a finite sum, divided by the tame
coordinate of the chosen power, is an element
\(N\in{\rm Lie}(\widehat G)(A)\) reducing to zero, on which Frobenius acts
through the norm. In fact, the chosen power of the tame lift commutes with
the finite wild image and with the tame lift itself, which together generate
discretized inertia. Thus inertia fixes \(N\), and the exact power relation
gives \({\rm Ad}(\rho^{\rm univ}(f))N=q^{-1}N\) for the geometric Frobenius \(f\). Dividing
the values on inertia by \(\exp(t_\ell(-)N)\) gives a homomorphism that kills
the chosen power, so it factors through a fixed finite quotient of inertia,
an extension of a finite cyclic group by the finite wild image. It commutes
with \(N\), and it is Frobenius equivariant by the same norm rule for
\(t_\ell\). These calculations use only the relations of the discretized Weil
group, and the polynomial identities over the fraction field hold in \(A\).

\emph{Step 4: a normal form for Frobenius.} Conjugate this finite part back
to \(r|_I\) by an element of \(\widehat G(A)\) reducing to one: on each
successive square-zero layer the discrepancy is a cocycle of the finite
group with coefficients in the adjoint Lie algebra tensored with the layer,
averaging shows that it is a coboundary, smoothness lifts the correction,
and completeness gives the conjugator. The value at Frobenius then lies in
\(H(A)\theta(f)\), with \(H=Z_{\widehat G}(r|_I)^\circ\), and reduces to
\(\theta(f)\). A further conjugation by an element of \(H(A)\) reducing to one
puts it in the form \(x\theta(f)\), with \(x\in K^\circ(A)\) and \(x\equiv1\).
Indeed, the differential at \((1,1)\) of
\[
 H\times K^\circ\longrightarrow H,\qquad
 (g,x)\longmapsto g\,x\theta(f)\,g^{-1}\theta(f)^{-1},
\]
is onto, because \({\rm Ad}(\theta(f))\) is semisimple on \({\rm Lie}(H)\) with
fixed space \({\rm Lie}(K)\); smooth lifting gives the assertion.

\emph{Step 5: the monodromy operator.} On the inertia invariants, \(x\)
preserves the eigenspaces of \(\theta(f)\), and on every eigenspace other than
the one for \(q^{-1}\) the operator \({\rm Ad}(x\theta(f))-q^{-1}\) is
invertible, by reduction. Hence \(N\in\widehat{\mathfrak g}_2^{\,r}\otimes_kA\),
and \(x\) centralizes \(N\). In the adjoint representation \(K^\circ\)
centralizes the grading given by the absolute values of the eigenvalues of
\(\theta(f^a)\), so it preserves the two original extremal lines of \(V\); by
reduction these are the two simple Hensel factors. Over a geometric generic
point the exterior-power argument of \S\ref{pi:one-leg-s2} now gives
\(N\in Ke\), as in the proof of \eqref{pi:monodromy-open-2}; for
\(\mathrm{ht}=0\) this follows from \(\widehat{\mathfrak g}_2^{\,r}=0\).

\emph{Step 6: \(x\) is trivial.} Since \(K_N\) is conjugate to \(C\) under
\(K\), the image \(\bar x\) of \(x\) in the adjoint group satisfies
\(\bar x^d=1\), with \(d=|C/Z|\), over the geometric generic point, and hence
over \(A\). In a faithful matrix representation
\(1+\bar x+\cdots+\bar x^{d-1}\) is invertible, since it reduces to \(d\)
times the identity, so \(\bar x=1\). After aligning \(N\) with \(e\), the
projected parameter at the generic point of \(X_1\) is therefore the
prescribed one, so this point lies in the inverse image of \(U\), contrary to
the choice of \(X_1\). Hence \(D(w)\) is contained in the inverse image of
\(U\), and by Step 1 the two open subschemes are equal, with their scheme
structures.

\emph{Step 7: finite centralizer.} If \(C\) is finite, the projected open is,
on the given component, a union of open orbits, by the tangent calculation
of \S\ref{pi:central-period-s1} with split central rank zero, and there are
finitely many of them, by quasi-compactness. Exactly one of them has
invariant value \(\theta\), by the fiber assertion \eqref{pi:monodromy-open-2},
and completion discards the others. Base change leaves \(BC\) unchanged,
since \(\widehat R\otimes_Rk_\theta=k_\theta\) and completion is flat. So
affine pushforward gives the same coefficient on the original chart, which
proves \(L=\mathcal L\) for arbitrary inputs.

\emph{Step 8: fixed central character.} If \(Z^\circ\ne1\), let
\(\mathcal M\) be an object of \(\mathscr D^\omega\)
(\S\ref{pi:central-period-s1}), that is, an object with the character
\(\omega\) on the central lattice. Require in addition that
\({\rm For}(\mathcal M)\) belong to the subcategory of
\S\ref{pi:monodromy-open-s3}, so that inverting any generator of
\(\mathfrak m\) gives zero on it. Then
\[
 \mathcal H_W L\,{\rm For}(\mathcal M)
 \simeq {\rm For}\bigl(W\star\mathcal L^\omega\mathcal M\bigr).
\]
Indeed, completion does nothing on such objects, by the Koszul argument of
\S\ref{pi:monodromy-open-s3}. On \(U\) the map to the torus of characters of
the central lattice is smooth, and its fiber at \(\omega\) consists of the
open orbits of \S\ref{pi:central-period-s1}. On every orbit with an invariant
value other than \(\theta\) some element of \(\mathfrak m\) acts invertibly,
so only the orbit with invariant value \(\theta\) survives the support
condition. On this gerbe the bundle of \eqref{pi:monodromy-open-4} restricts
to \(W\), by \(x=1\), with its given action of \(C\), and relative base change
gives the displayed comparison, with its tensor maps. The absolute orbit
coefficient on the underlying object has in addition the exterior terms of
\eqref{pi:central-period-2}.

\subsubsection{Why this order-by-order assertion suffices}\label{pi:monodromy-open-s3}

Use the full localizing subcategory on which inverting any generator of
\(\mathfrak m\) gives zero. This includes every object killed in the homotopy
category by a power of \(\mathfrak m\). Base change of the spectral action to
\(\widehat R\) has invertible unit here. Indeed the Koszul complex for any list
of common powers of generators is unchanged by flat completion, as its
cohomology is supported at \(\mathfrak m\). Tensor with these complexes and
pass to the stable Koszul colimit, which acts by the identity on the
subcategory. Extension to modules for the completed scalar algebra is thus
fully faithful there. Invert \eqref{pi:monodromy-open-1} by the displayed
colimit. The open spectral category then acts on the localized subcategory.

On this subcategory base change from \(S\) to \(S'\) also has invertible unit.
For a finite Koszul complex as above, tensoring the map \(S\to S'\) with that
complex gives a quasi-isomorphism. Indeed the two noetherian rings have the
same \(\mathfrak m\)-adic completion by \eqref{pi:monodromy-open-3}.
The respective finite Koszul cohomologies are annihilated by powers of
\(\mathfrak m\) and are unchanged by passing to those completions, by exactness
of noetherian completion on finite modules. This is a check on the atlas, hence
also equivariantly. Now use the stable colimit again. Thus on this subcategory
we can work with coefficients on
\begin{equation}\label{pi:monodromy-open-4}
[\,{\rm Spec}\,S'/\widehat G\,]
=[(C^\circ\times_{{\rm Spec}\,D}{\rm Spec}\,\widehat D_{\mathfrak n})/C].
\end{equation}
Here extension of scalars and the action are relative tensors, as in
\S\ref{pi:central-period-s1}. The free-module image is preserved
by these actions: the underlying object is still scalar torsion, and the unit
on it is an isomorphism, so its module counit is inverse. In particular
\eqref{pi:monodromy-open-4} gives a tensor action of \({\rm Rep}(C)\)
by its constant bundles in this presentation, with all maps of such bundles.

For maps on an object killed by \(\mathfrak m^n\), \eqref{pi:monodromy-open-3}
allows equivariant matrices on \eqref{pi:monodromy-open-4} between ambient
representations to be lifted from \(S\) to that order. Indeed take invariants after
tensoring by the finite Hom space. A difference in \(\mathfrak m^n\) acts by
zero, by writing it as a finite sum of equivariant matrices times scalar
generators of that power. Over \(S\) each such lift is a fraction with
denominator a power of \eqref{pi:monodromy-open-1}, by the colimit of the line
powers. Over the whole \(\widehat X\) use a retract of a finite constant module
for each line power, and polynomial lifts to finite order by exact
invariants. On \eqref{pi:monodromy-open-4} any \(C\)-module under consideration
is a retract of a finite \(\widehat G\)-module, by extending matrix coefficients from
\(C\) to \(\widehat G\). This supplies the required maps without assuming a
global extension of such a bundle to the boundary.

\subsubsection{The minimal Levi and transport}\label{pi:monodromy-open-s4}

Use the minimal parameter Levi $M$ of Lemma~\ref{pi:weight},
with $T=Z_M^\circ$, $C_M=Z_C(T)$ and $C_M^\circ=T$. In
particular the Levi parameter is discrete modulo center.

Use the same \(s,u,V\) for restriction to the Levi. The two lines restrict with
the same \(Z_M\)-character, since the nonzero map at \(\rho\) intertwines them.
This is true on its whole completed Levi chart: \(Z_M\) acts trivially on the
base, and the rank of each weight of a line is constant there. Indeed the
completed invariant base is local with a unique closed orbit on the atlas,
common to every nonempty invariant closed subset. At \(\theta\) the extremal
lines have the same \(Z_M\)-weights as at \(\rho\), since they depend only on
the chosen Frobenius value. Hence \(\Delta\) has \emph{exactly trivial} Levi
central character.

On the Levi closed scalar fiber the nonvanishing locus of
\eqref{pi:monodromy-open-1} is the same as the one made by the Levi's own
construction. For a raising element in the Levi the ambient open-orbit
differential is onto if \eqref{pi:monodromy-open-1} is nonzero. Taking
\(T\)-fixed parts gives the open-orbit differential in the Levi. Conversely the
Levi open orbit of \(e\) maps to the ambient one. In either case
\eqref{pi:monodromy-open-2} holds there with \(x\) unipotent in
\(C_M^\circ=T\), so \(x=1\). The two opens therefore give the same localization
on Levi scalar torsion, by restriction to their intersection and the Koszul
complex argument of \S\ref{pi:monodromy-open-s3}. The map between their presentations \eqref{pi:monodromy-open-4} is
induced by \(C_M\subset C,\ T\subset C^\circ\) with the same Frobenius
variation. This follows from the literal equality of
\eqref{pi:monodromy-open-2} on these subgroups and \eqref{pi:monodromy-open-3}
at all orders. In particular on the Levi the chart is
\[
[\,{\rm Spec}\,k[[\mathfrak t^\vee]]/C_M\,],
\qquad \mathfrak t={\rm Lie}(T),
\]
with trivial action on the formal variables, using the torus logarithm. Its
formal variables are also the completed parameters of the central characters
of \(M\) on its lattice \(\Lambda_M\), by the isogeny of
\S\ref{pi:central-period-s1}. Write \(R_M=k[\Lambda_M]\), and let
\(\omega_M\) be its character given by the chosen parameter of \(M\). On the
Levi chart just displayed, the map to the completed torus of characters of
the lattice is an isomorphism on the formal coordinates, since the isogeny is
étale in characteristic zero. Thus for the open bundle \(\mathcal E\)
corresponding to a representation \(W\) of \(C_M\), the base change
\[
 \mathcal E\otimes^{\mathbf L}_{R_M}k_{\omega_M}
\]
is the bundle \(W\) on \(BC_M\), in degree zero. Indeed the images of the
lattice equations form a system of formal coordinates, and their Koszul
complex resolves the origin. Let \(\mathcal M\) be an object with this
lattice character whose underlying object is scalar torsion on the Levi, in
the sense of \S\ref{pi:monodromy-open-s3}. Then the action of \(\mathcal E\) on
the underlying localized object is the underlying relative action of \(W\) on
\(\mathcal L^{\omega_M}\mathcal M\), by the projection formula for modules and
\S\ref{pi:monodromy-open-s2}. This comparison respects the unit and the maps
of bundles. Applying the absolute orbit pushforward to the already
specialized object would instead introduce the exterior terms of
\eqref{pi:central-period-2}.

By Lemma~\ref{pi:weight}, $Z_M=ZT_d$ with
$T_d=(T\cap \widehat G_{\rm der})^\circ$. Thus a $B_\Phi$-module of fixed
$Z$-weight has a single $Z_M$-weight, trivial on $T_d$, with
Newton direction central in $G$. In particular its pairing with every parabolic height for \(M\) inside
\(G\) is zero.

The connected quotient of \eqref{pi:monodromy-open-4} has functions
\[
k[[\mathfrak t^\vee]]^{W_0},\qquad W_0=W(C^\circ,T),
\]
by Chevalley restriction on \(C^\circ\), completion at the identity and the
equivariant formal logarithm on \(T\). Taking the completion with respect to
\(\mathfrak n\) gives the same ring since the residual component group is
finite and fixes the identity point. The remaining \(C/C^\circ\)-action is the
normalizer action modulo \(W_0\). Write \(R_0=k[[\mathfrak t^\vee]]^{W_0}\).
For a finite-dimensional representation \(U\) of the component group, an
equivariant column of functions is an element of
\[
 (R_0\otimes U)^{C/C^\circ}=\Hom_{C/C^\circ}(U^\vee,R_0).
\]
It defines a map from the unit to the bundle attached to \(U\) on
\eqref{pi:monodromy-open-4}, by sending \(1\) to this column. On the Levi
subgroup the map is evaluated by restricting the functions to the formal
torus. In particular this applies to \(U\) inflated from \(R_\Phi\) in
\eqref{pi:filtered-induction-8}.

For a field transport preserving the \(L\)-parameter up to a chosen conjugator,
one can carry all auxiliary choices along. The open operation on scalar torsion
is independent of those choices by the common closed-fiber description and the
intersection argument. On \eqref{pi:monodromy-open-2} the transformation of
\(x\) is the one coming from the conjugator acting on \(C^\circ\). Indeed a
change of Frobenius by inertia contributes only the prescribed inertia value,
commuting with \(x\). The correction to the tame splitting is conjugation by
\(\exp(be)\) for some \(b\), since \(q\ne1\). A nonzero change of tame scale is
effected by the triple torus. These corrections centralize \(C\). Hence the
presentation and its tensor maps are transported by that conjugation, also on
all thickened orders by the explicit formula \eqref{pi:monodromy-open-2}. For the normalized
chamber operators on smooth inductions the field transport is compared in
\S\ref{pi:chambers-s1}.
\space
\subsection{Parabolic induction of the localized action}\label{pi:filtered-induction}\label{pi:filtered}

Keep the groups, bounded parameter, fixed minimal parameter Levi \(M\), chart
and conventions of \S\ref{pi:monodromy-open}. Work
with the normalized geometric Eisenstein functor \(\mathsf E_P\) for any
rational parabolic with this Levi. Write \(v,v_M\) for the basic opens,
\(L_G,L_M\) for the open localizations on the two scalar torsion categories,
and \(\mathcal H_W\) for action on localized objects by the bundle of a representation.
All functor calculations with individual morphisms below are natural on homotopy
categories, including shifts. The action itself on the localized category comes
from tensoring with coefficients.

\subsubsection{Statement}\label{pi:filtered-induction-s1}

\begin{proposition}\label{pi:filtered-induction-prop}
Let \(M\) be the fixed minimal Levi subgroup of \(\Phi\). For an object \(Y\) on \(M\) killed by some power of its invariant
maximal ideal, there are isomorphisms
\begin{equation}\label{pi:filtered-induction-1}
\begin{aligned}
L_G\mathsf E_P Y &\simeq \mathsf E_P L_M Y,\\
\mathcal H^G_W \mathsf E_P L_M Y
&\simeq \mathsf E_P\mathcal H^M_{W|C_M} L_M Y,
\qquad W\in{\rm Rep}(B_\Phi),\quad B_\Phi=C/(C\cap \widehat G_{\rm der})^\circ .
\end{aligned}
\end{equation}
The first respects the unit. The second is the identity at the unit
representation and is compatible with every map of the indicated bundles over
the completed open set, including nonconstant maps out of the unit. Both are
compatible with transport by one field isomorphism, with its transported data,
as in \S\ref{pi:filtered-induction-s6}.
\end{proposition}

The proof occupies \S\S\ref{pi:filtered-induction-s2}--\ref{pi:filtered-induction-s3}:
the Hecke operators applied to \(\mathsf E_PY\) are filtered, with graded pieces
given by Levi Hecke operators, and every polynomial map of bundles lifts to the
filtrations; a nilpotence argument for finite filtrations then compares units,
retracts and fractions. In \S\ref{pi:filtered-induction-s4} the result is passed
to smooth representations, in \S\ref{pi:filtered-induction-s5} to maps on Taylor
jets of the unramified twist, and in \S\ref{pi:filtered-induction-s6} to transport
by a field isomorphism. The application to smooth
representations below only needs a discrete Levi list stable under the Levi
action and induction from central Newton degrees.

\subsubsection{Lifting polynomial maps to a finite
filtration}\label{pi:filtered-induction-s2}

Use the incidence proof for one leg (\S\ref{pi:one-leg-s5}), with the
determinant \(\xi_P\) of the radical. For a finite ambient representation
\(H\), the filtration of \(T_H\mathsf E_P Y\) has increasing cuts by integral
height \(\langle\xi_P,\beta\rangle\) of the outgoing degree change. Its graded
piece of height \(i\) is
\begin{equation}\label{pi:filtered-induction-2}
\mathsf E_P T^M_{(H|_{\widehat M})_i}Y .
\end{equation}
Here the subscript groups the weights of \(Z_M=Z(\widehat M)^\Gamma\) at
that height. With several legs use the \emph{sum} of the heights. We claim that
each equivariant polynomial matrix between ambient representations, in the coordinates
of the universal \(L\)-parameter, has a map on the finite filtrations inducing the
prescribed map on totals and the restricted map on
\eqref{pi:filtered-induction-2}.

First make the filtration over the product of degree-one divisor stacks. Bound
poles on the sum of the divisors and work in the input frame as for one leg.
The lattice index of each determinant is additive. In the proof by a common
pole subtraction the length on a geometric fiber is the sum over the distinct
completed local rings, counted once in each ring, with the pole subtraction
itself incorporating all multiplicities. This is precisely the collision rule
in \cite[VI.3.1--2]{iiaFS}. Thus lower height cuts are open also at collision,
formation of the cuts commutes with diagonal base change, and the same finite
bounds apply. Pullback to ordered convolution gives the cut on the final
modification by the sum of the changes, by additivity on determinant lines.
Proper composition therefore computes the cut for the fused Satake sheaf by base
change. Here a cut is made on the final transported reduction. No separate
extension of an intermediate reduction in families is needed.

In the output frame the unconditioned integral along radical lifts is the
relative compact constant term. The relative Satake assertion used here is
\cite[Theorem 5.7 and proof]{iiaMS} with \cite[VI.9.6 and VI.11]{iiaFS}. It
compares the \emph{functor} for all leg sets with restriction, compatibly with
fusion. The shifts are those for total height. The cyclotomic conversion and
half-modulus cancellation of the one-leg calculation (\S\ref{pi:one-leg-s5})
apply on each tuple of weights: the incoming determinant differs by the
negative sum of the indicated divisors. The leg factors multiply by the tensor
law for line modifications, including for repeated divisors. This gives on the
graded piece the sum of the Levi Satake operations for the tuples of that total
height, with their separate actions of the Weil groups of the legs. The commutativity convention is the
symmetric Satake convention of the cited constant term comparison, so the
grading shifts are taken with its signs. The calculation uses base
change of a shriek integral and the projection formula. It holds for arbitrary
input in the bundle variable.

We explain why the Weil actions on the legs are also defined on the
\emph{intermediate cuts}. Write
\(\mathcal B=D_{\rm mot}(k_0)\) for the category of geometric constants in
Scholze's notation. Use the external full subcategory
\[
D_{\rm mot}({\rm Bun}_G)\otimes_{\mathcal B}
D_{\rm mot}({\rm Div}^1)^{\otimes_{\mathcal B} I}
\ \subset\ D_{\rm mot}({\rm Bun}_G\times({\rm Div}^1)^I)
\]
of \cite[pp. 11--12, 25, immediately before Theorem 6.2]{iiaMS}. Here the
inclusion for divisor factors is the one used there for the image of the
iterated Hecke functors. Tensoring by the bundle factor preserves the
inclusion: that factor is dualizable over the constants, by compact generation
on the strata and the bundle product formula \cite[Theorem 3.1 and Proposition 3.2]{iiaMS}.
Equivalently test full faithfulness by the stratum projective generators
extended by shriek and their right adjoints. For the cuts we use the product
inclusion of \cite[p.~25]{iiaMS}.

We verify the divisor inclusion on arbitrary objects, in equal
characteristic. Write \(k_0=\overline{\mathbb F}_q\),
\(F=\mathbb F_q((t))\), \(U={\rm Spd}\,\breve F\), and
\(h:U\to{\rm Div}^1=U/\varphi^{\mathbb Z}\). Use the torsor of norms
\(S\to *\) over the geometric constants, so that over \(S\) we use
normed arc-sheaves over \(k_0\) \cite[\S12, pp.~62--63]{iiaBerk}.
Pullback along this \(\mathbb R_{>0}\)-torsor is fully faithful on
sheaf categories and an equivalence on the constants
\cite[proof of Theorem~2.8, p.~10]{iiaMS}. Only the assertion
about pullback in that proof is used.

Over \(U\) the norm with \(-\log|t|=1\) trivializes the torsor.
For a nonempty compact interval \(J\subset(0,\infty)\) let
\(U_J\subset U\times S\) be given by \(-\log|t|\in J\) and
write \(r_J:U_J\to U\) for the projection. Thus \(U_J\)
is a retract over \(U\) of \(U\times S\), by retraction of the
scale coordinate onto \(J\), and \(r_J^*\) is fully faithful.
Write \(a:U\to *\), \(a_J:U_J\to S\). For \(J=[u,v]\) the latter is
the closed annulus \(e^{-v}\le |t|\le e^{-u}\) over the trivially
normed field, affine in the normed arc-site. Completed perfection
gives the same arc-sheaf \cite[Example~3.7]{iiaBerk}. The map is proper,
\(0\)-truncated and of finite cohomological dimension. Indeed it is
qcqs, and over an algebraically closed analytic point the Berkovich
space of the annulus is a closed subtree of the unit disc with the
same completed residue fields at its points. Thus the bound three of
\cite[Corollary~4.18, Definition~4.19 and proof of Lemma~5.3]{iiaBerk}
applies. By \cite[Corollary~10.2]{iiaBerk} its direct image preserves
colimits and satisfies base change and the projection formula.
Identifying the constants on \(S\) with \(\mathcal B\), adjunction gives
\(a_*\simeq a_{J*}r_J^*\), compatibly with restriction of intervals.
In particular \(a_*\) is colimit-preserving and \(\mathcal B\)-linear.

Put \(\mathcal A=D_{\rm mot}(U)\). It is generated by compact
dualizable objects. Indeed its unit is compact by the preceding
formula and \cite[Theorem~11.1]{iiaBerk}. Fixing the norm on \(U\)
identifies its category with that of the completed perfection of
\(k_0((t))\). Tensor the pullbacks of the compact dualizable
generators of the constants with \(e_*\one\) for the maps \(e\)
given by finite separable extensions of this field. These objects are
dualizable by finite \'etale descent, hence compact. They detect zero.
For the map \(g\) from the completed algebraic closure we have
\(g_*\one=\varinjlim_e e_*\one\) by \cite[Lemma~10.4 and proof]{iiaBerk}.
By compactness, self-duality of \(e_*\one\) and the projection formula,
vanishing against the indicated tests implies vanishing after pullback
by \(g\) against all the constant generators. These generate there by
\cite[Proposition~10.1]{iiaBerk}, since the residue field is \(k_0\).
Pullback by \(g\) is conservative by descent.

For \(a_I:U^I\to *\) the natural comparison
\[
 (a_*)^{\otimes_{\mathcal B} I} Z
       \longrightarrow a_{I*}(\boxtimes Z),
 \qquad Z\in\mathcal A^{\otimes_{\mathcal B} I},
\]
is an isomorphism. Indeed, testing against any constant, full
faithfulness of norm pullback computes the right side over \(S\).
Exhaust \(U^I\times S\) by the products of the \(U_J\) over the
\emph{same} \(S\). On an affinoid test the finitely many topologically
nilpotent units have a common upper bound below one and their inverses
are bounded. On each product the formula on pure tensors follows by
successive proper base changes and projection formulas, with factors
\(a_{J*}r_J^*\).
It holds on the whole tensor product by colimits at this fixed \(J\).
The resulting inverse system is constant with the indicated value,
so descent gives the formula. The left side is right adjoint, as a
functor of \(Z\), to the tensor power of \(a^*\), by tensoring the
linear adjunctions. This proves full faithfulness on maps from the
unit to arbitrary targets, hence from the generating tensors by
moving their duals to the target, and then from all sources.

For the Frobenius quotient use \(h_!\dashv h^*\), free equivariant
object and forgetful functor. The \(h_!P\) for the preceding generators
\(P\) generate since \(h^*\) is conservative. On products, exterior
product commutes with these left adjoints, by the sum over the
translates in \(\mathbb Z^I\), and with pullback. Testing from tensors
of the \(h_!P\) therefore reduces by adjunction to full faithfulness on
\(U^I\). This proves the claimed inclusion.

For both the bundle factor and change of coefficients use the following
test. In a compactly generated \(\mathcal B\)-module \(\mathcal M\),
for \(P\) compact the functor \(b\mapsto b\otimes P\) has a
colimit-preserving \(\mathcal B\)-linear right adjoint. Indeed it
takes each compact dualizable generator to a compact object, since
tensoring by its dual preserves sums. The projection formula follows
by duality on those generators and then by colimits.
Tensor this adjunction with the source and target of a colimit-preserving
full linear inclusion \(j\). The two right adjoints commute with \(j\)
by functoriality of tensor product. Thus on maps from \(P\otimes X\)
to any object of the source of \(\id_{\mathcal M}\otimes j\) the
comparison reduces by adjunction to full faithfulness of \(j\).
Such tensors generate as \(P\) and \(X\) vary.
Apply this first to \(D_{\rm mot}({\rm Bun}_G)\)
as above, then to \(\mathcal M=D(\Lambda)\) for \emph{every}
\(\mathbb Z_\ell\)-algebra \(\Lambda\), \(\ell\ne p\), with the action
of \cite[B.3--B.4, p.~62]{iiaLH}. By associativity the result is
precisely the exterior product of the relative categories
\(D_{\rm mot}(-)\otimes_{\mathcal B}D(\Lambda)\), now tensored over
\(D(\Lambda)\).

This argument can be used before changing coefficients. For the relative
realization of \cite[p. 8]{piHHS} the same inclusion remains fully faithful.
Indeed the change from constants to the derived category of the coefficient
field is extension to modules over the right-adjoint image of the unit. To see
the latter description, realization is symmetric monoidal and sends the compact
dualizable generators of the constant category to perfect complexes. Its right
adjoint preserves sums by compactness, is conservative by testing on the unit,
and satisfies projection formula by dualizability and sums. Monadicity gives
the description (compare \cite[Appendix B.3--B.4]{iiaLH}). A full
linear inclusion remains full on modules, as is also seen by the free
resolution. One can first use finite coefficient extensions, then extend the
characteristic-zero scalar field. The geometric comparison uses relative
realization.

The graded pieces belong to this full subcategory, by the iterated one-leg
description there for the Levi and by applying \(\mathsf E_P\) on the bundle
factor. The latter assertion on external products follows by base change and
projection formula, then by sums. The full subcategory is stable, so all cuts
and the maps between them belong to it by finite extensions. By \cite[Theorem 4.2 and
\S6]{iiaMS} evaluating the legs with trivializations now gives the separate Weil actions
on the entire diagram, agreeing on totals and on graded pieces with those of
the universal \(L\)-parameters. Evaluation on the small diagonal agrees with the tensor
product of the evaluations, by monoidality on external products. Arbitrary
morphisms of a fused representation preserve cuts by construction on the final
modification and act on the graded term by the single-leg constant term.

Finally every equivariant polynomial matrix is a sum of composites of constant
intertwiners, creation, the separate Weil actions on tensor factors, and
contraction. Indeed take matrix coefficients of finitely many values of the
universal \(L\)-parameter and of their duals in faithful finite representations, form products by tensor, and lift the
resulting invariant expression through the coordinate relations by exact
invariants. Representations can be enlarged to include their finite pinned translates,
then projected after trivializing the legs. The construction is compatible on
\eqref{pi:filtered-induction-2} with restriction to the Levi, since its Weil
action is the same pinned action in the standard frame. This proves the claim.
In particular an invariant polynomial on the unit acts on \(\mathsf E_P Y\) by
the Levi scalar under \(\mathsf E_P\), since for the unit there is just the
height zero term. Hence if \(\mathfrak m_M^n\) kills \(Y\), \(\mathfrak m^n\)
kills \(\mathsf E_P Y\).

\subsubsection{Retracts, the unit, and fractions}\label{pi:filtered-induction-s3}

Here is a useful finite filtration argument. In the homotopy category of
\(d\)-step filtrations, maps zero on all graded pieces form an ideal whose
\(d\)-th power is zero. Truncate a diagram after step \(i\) by continuing
constantly. The quotient of truncation at \(i\) by truncation at \(i-1\) is the
corresponding step diagram of the \(i\)-th graded piece. For a map zero there,
the composite from the source truncation at \(i\) to this quotient of the
target vanishes by naturality. It factors through the zero map on graded
pieces. Thus the truncated map factors through target truncation at \(i-1\).
Compose successively, starting at \(d\). In particular if \(a\) lifts an
idempotent on graded pieces, \((a^2-a)^d=0\). The polynomial projector equal to
zero modulo \(X^d\) and to one modulo \((X-1)^d\), evaluated at \(a\), splits
in the idempotent-complete category. On totals and graded pieces where \(a\)
already acts idempotently this recovers exactly its image. This argument needs
no compatibility between different polynomial lifts on intermediate cuts.

First work on the whole base change \(\widehat X\). The powers of the line
\(\Delta\) in the open calculation (\S\ref{pi:monodromy-open-s1}) and their
tensors with constant modules are equivariant retracts of constant modules.
Reduce matrices between the presenting representations modulo \(\mathfrak m^n\) and use
polynomial lifts. These induce the correct maps on totals and on
\eqref{pi:filtered-induction-2}, since both scalar bounds hold. For
\eqref{pi:filtered-induction-2} use the Levi scalar \emph{on the input}, tensor
by the finite-dimensional representation, then apply \(\mathsf E_P\). Apply the preceding projector
construction, compressing maps between the new filtrations. On \(\Delta^a\)
only height zero survives by the triviality of its Levi degree. For each of
these images the two maps
\begin{equation}\label{pi:filtered-induction-3}
{\rm total}\ \longleftarrow\
{\rm cut}_{\le0}\ \longrightarrow\ {\rm gr}_0
\end{equation}
are isomorphisms. Hence the operations on \(\mathsf E_P Y\) and the Levi
operations followed by \(\mathsf E_P\) agree there. This comparison respects
multiplication by \(w\), since a compressed polynomial lift gives a map of
\eqref{pi:filtered-induction-3}. The comparison is independent of the
presentations and lifts by the very same argument applied to the identity,
using the two choices as source and target. On the unit use the trivial
filtration.

Pass to the sequential colimit along \(w\). For clarity, an identification in
the homotopy category on the terms commuting with consecutive maps suffices:
lift the squares with chosen homotopies on the free linear indexing graph, or
take the map on cones of one minus shift on the sums. The resulting isomorphism
respects the units from the zeroth terms. The target \(\mathsf E_P L_M Y\) is
local, since the finite comparison applied to \(L_M Y\), still of bound \(n\),
makes \(w\) invertible there. The Levi localization here can use the
restriction of the ambient section \(w\) by the comparison of open sets on the
Levi subgroup (\S\ref{pi:monodromy-open-s4}). Since \(\mathsf E_P\) commutes with sums this
proves the first assertion of \eqref{pi:filtered-induction-1}. Its unit
characterization removes any choice in the colimit comparison.

Now put \(Y'=L_M Y\). For a map on the open chart between ambient representations,
the order comparison and denominator argument (\S\ref{pi:monodromy-open-s3})
write a lift through order \(n\) as a numerator on \(\widehat X\) followed by
the inverse of multiplication by \(w^a\) on the target. Here and on the Levi
the lift has the prescribed action, since the maps of charts are compatible to
all orders. The denominator lifts to an \emph{invertible map of filtrations}
after the whole-chart retracts. In fact on every graded piece it is \(\mathsf
E_P\) of multiplication by that section on the indicated Levi operation on
\(Y'\), an isomorphism. Finite filtration then suffices. Thus the fraction
lifts with prescribed total and graded maps.

Present any homogeneous \(B_\Phi\)-module on the chart as a retract of an ambient
representation. Use this last argument for its open idempotent, apply the polynomial
projector and compress. Only height zero survives, this time because the entire
Levi weight has central Newton direction in \(G\). Hence
\eqref{pi:filtered-induction-3} gives the second comparison of
\eqref{pi:filtered-induction-1}. All maps between these objects over the chart
are compared by the compressed fraction construction. Identity maps identify
different choices. Common bounds, lifts and projectors on a pair of inputs
compare any map between them, including maps to shifts, by functoriality of the
polynomial construction and of \eqref{pi:filtered-induction-3}. Taking direct
sums finishes \eqref{pi:filtered-induction-1}. In this argument localizing the
Levi \emph{before} lifting the fractions is essential. Invertibility of a
denominator on the total alone would not have justified the lift. This proves
Proposition~\ref{pi:filtered-induction-prop}.

\subsubsection{Passage to the full smooth subcategory}\label{pi:filtered-induction-s4}

Fix a component \(c\in B(M)_{\rm bas}\) with rational Newton point central in
\(G\), and image \(b\in B(G)_{\rm bas}\). Use \(I\) for normalized induction on
these forms, with the parabolic arising from this reduction. For complexes
\(D\) on the Levi basic stratum and \(D'\) on its bundle component,
\begin{equation}\label{pi:filtered-induction-4}
\mathsf E_P v_{M!} D\simeq v_! I D,\qquad
v^*\mathsf E_P D'\simeq I v_M^*D' .
\end{equation}
The first assertion is \cite[Corollaries 2.2.1 and 2.2.14]{piHHS}. Here the
Newton point is central in \(G\), hence dominant for every such parabolic, and
both strata are basic; so the renormalized extension on the target of
\cite[Corollary 2.2.14]{piHHS} is extension by zero from the open basic
stratum, and the parabolic is the one defined by the reduction. For the
second, a reduction of a basic \(G\)-bundle with this Levi component has basic
Levi bundle. In the semistable adjoint bundle of slope zero, the subbundles for
the radical Lie algebra and the parabolic Lie algebra have degree zero: their
determinants are trivial on the ambient center. Both are therefore semistable
of slope zero. The same holds for their quotient, the Levi adjoint bundle. The
root slopes force the Levi Newton point to be central in the Levi. This
argument does not require a nondegenerate Killing form. Thus the counit from
Levi basic extension becomes an isomorphism after \(\mathsf E_P\) and basic
restriction by shriek base change. This proves \eqref{pi:filtered-induction-4}.

Take a list of discrete irreducible representations \(\tau\) in these Levi degrees with the given
Levi parameter, closed under the Levi actions for restrictions of \(B_\Phi\)-modules,
including all resulting degrees. We need the unit and action on this list. Put
\(P_M=L_M v_{M!}\). By the comparison of open sets on the Levi subgroup
(\S\S\ref{pi:monodromy-open-s2} and \ref{pi:monodromy-open-s4}) and the result for discrete series with fixed
central character (Theorem~\ref{pi:central-period-result1}),
\begin{equation}\label{pi:filtered-induction-5}
\tau\simeq v_M^*P_M\tau,\qquad
\mathcal H^M_{W|C_M} P_M\tau
\simeq P_M(F^M_{W|C_M}\tau).
\end{equation}
Here \(F^M\) denotes the action on discrete series with the prescribed central
character on the split lattice, and on the right we forget the central character.
The comparison uses the localization counit, since the localized coefficient on
an input with that fixed central character is computed relatively, and restriction there is fully faithful on the
open. On the unrestricted Levi category the unit remains invertible on finite
extensions, by triangles. In particular it holds on every finite jet of an
unramified twist. The indicated scalar bounds on \(v_{M!}\) of these objects
follow from the finite length filtration and the unit scalar on each irreducible subquotient.
More explicitly scalar action on a basic extension agrees with its basic
restriction by the fully faithful extension on the same stratum. A product of
ideals killing the ends of a triangle kills the middle by factorization in the
triangle.

For \(P_G=L_G v_!\), \eqref{pi:filtered-induction-1},
\eqref{pi:filtered-induction-4} and \eqref{pi:filtered-induction-5} now give
\begin{equation}\label{pi:filtered-induction-6}
I\tau \ \xrightarrow{\sim}\ v^*P_G I\tau,\qquad
\mathcal H^G_W P_G I\tau
\simeq P_G\!\left(I F^M_{W|C_M}\tau\right).
\end{equation}
In the first formula the map is induction of the Levi unit, in the second the
output degree still satisfies the central Newton condition. On the full thick
subcategory generated by all \(I\tau\), the scalar bounds on basic extensions
and the first assertion continue by triangles and retracts. By the two
adjunctions
\[
{\rm RHom}(P_G X,P_G X')={\rm RHom}(X,v^*P_G X')
\simeq {\rm RHom}(X,X').
\]
The image is stable under every \(B_\Phi\)-module by \eqref{pi:filtered-induction-6}
on generators and full faithfulness. Transport of the tensor action along
\(P_G\) therefore gives an exact unital action \(F^G\) with dual adjunctions
there, satisfying
\begin{equation}\label{pi:filtered-induction-7}
F^G_W I\tau\simeq I F^M_{W|C_M}\tau .
\end{equation}
If the list is unitary, unitary induction of finite length is
semisimple, so the action preserves the semisimple category generated by its
summands. On finite extensions exactness in the heart follows by the long exact
cohomology sequence. Real central twists give the corresponding statement after
a common twist.

\subsubsection{Maps out of the unit on Taylor jets}\label{pi:filtered-induction-s5}

Put
\[
\mathcal W=N_C(T)/Z_C(T),\qquad W_0=W(C^\circ,T),\qquad
R_\Phi=\mathcal W/W_0=C/(C^\circ C_M).
\]
The last identification uses conjugacy of maximal tori in \(C^\circ\). It is
also \(B_\Phi/B_0\) for \(B_0\) the image of \(C_M\), since \(C^\circ=T(C\cap \widehat G_{\rm
der})^\circ\). Let \(U\) factor through \(R_\Phi\). Every element
\begin{equation}\label{pi:filtered-induction-8}
f\in(k[[\mathfrak t^\vee]]^{W_0}\otimes U)^{R_\Phi}
\end{equation}
gives a map out of the unit on the chart, by restriction to the connected quotient
(\S\ref{pi:monodromy-open-s4}). On the Levi the bundle is a sum of units and
this map is \(f(t)\). These maps span \(U\) over the fraction field of
\(k[[\mathfrak t^\vee]]\). The action of \(\mathcal W\) on the Lie algebra is
faithful by its definition. Interpolate on a free orbit with arbitrary values
at one point and equivariantly prescribed values at its translates, then
average the polynomial maps. A maximal minor is nonzero even in the
completed ring.

Take the jets of the universal unramified twist of \(\tau\) at the origin, in
the coordinates \(t\) of the Levi chart. These are the logarithmic coordinates
in which the twisting cocycle multiplies the Frobenius by \(\exp t\), using the
local inverse to the central isogeny if necessary. Only algebraic jets
are needed. The unit statement of \eqref{pi:filtered-induction-5} for
extensions and \eqref{pi:filtered-induction-1}, \eqref{pi:filtered-induction-4}
give \eqref{pi:filtered-induction-7} for this \(U\) on every jet \(I(t)\),
identifying the result with \(I(t)\otimes U\). The map \(f\) acts there by
\(y\mapsto y\otimes f(t)\). Indeed the completion of the group algebra
\(k[\Lambda_M]\) of the split central lattice of the Levi subgroup is the full
power series ring of the chart. The lattice acts through the point of the
twisting family, by \S\ref{pi:central-period-s1}, also on extensions. On a given
jet each series agrees with an element of \(k[\Lambda_M]\) to the required order. Higher powers act by
zero on the localized input by scalar linearity. Thus this is a computation of
the action on the jets, not just its residual value.

Consequently any family of maps between such inductions on compatible Taylor
jets covering \(t\mapsto rt\), \(r\in\mathcal W\), satisfies at the central
point
\begin{equation}\label{pi:filtered-induction-9}
F^G_U(A_r)=A_r\otimes U(\bar r).
\end{equation}
In fact naturality on the full smooth subcategory and
\eqref{pi:filtered-induction-8} give equality on these maps at every order,
since \(f(rt)=U(\bar r)f(t)\). This is an equality linear over the jet rings by
naturality with respect to scalar multiplications, pulling the target
coordinates back by \(r\). On compact invariants the families are finite free
over the completed local ring by the compact model. Thus equality
on the spanning maps over its fraction field descends to
the ring and specializes to \eqref{pi:filtered-induction-9}.

\subsubsection{Transport by a field isomorphism}\label{pi:filtered-induction-s6}

Pullback by a field isomorphism with a Weil lift identifies the curve and its
degree-one divisor stack, the bundle and modification stacks, and the maps used
in the normalized transforms. In equal characteristic these identifications are
induced by change of the coefficient field of the relative curve (the Frobenius
quotient is unchanged). The geometric Satake comparison uses the transported
splitting and pinning: the Borel constant term defining the fiber functor,
simple-root classes and the Tate object all pull back, so the pinned dual
identification is the transported one. The divisor fiber functor at the
transported point uses the transported Weil argument. In particular fusion,
duality and the polynomial diagrams above commute with this one pullback, using
the same square root of the residue cardinality. Each field isomorphism thus
identifies the diagram with the one constructed from its transported data.

Here is the passage to the open action on all shifted maps
between our induced objects. On a given scalar bound, matrices
between finite-dimensional representations reduce modulo that power of the invariant
ideal. Lift them equivariantly by averaging. Differences act
trivially since the ideal is generated by invariants. This gives
transport on their completed retracts, taking a common bound
for any two objects. The kernel of localization is preserved
since maps from compacts into the telescope are colimits on
these very maps, and compact objects detect zero by
\cite[Theorem 3.1]{iiaMS} and scalar extension. Within the
scalar-bounded objects locality is right orthogonality to
that kernel. Indeed the cone of the unit stays in the same bound
and belongs to the kernel. Thus transport on localizations
respecting the unit is unique and commutes with finite-dimensional representations,
since they and their duals preserve the kernel. After localization
use the fractions of \eqref{pi:monodromy-open-3}, also for the
duality maps. This transports the tensor adjunction on smooth
inductions in every degree via \eqref{pi:filtered-induction-6}.

In the toral case $C^\circ=T$ the slice with $N=e$ has
variable $t\in\mathfrak t$. A field transport corrected by $x$
acts by $xt$ on this variable and by conjugation on the
stabilizer, by \S\ref{pi:monodromy-open-s4}. Thus a map $f$ out of the unit is transported to $u_x f(x^{-1}t)$ for an
implementing map $u_x$ on $U$. On both the transported and
target parabolics use \eqref{pi:filtered-induction-7}.
The same fraction-field argument now gives $A_x\otimes u_x$
on the induction with coefficient, for the map $A_x$ on the twisting family
that covers $t\mapsto xt$.
\space
\subsection{The commutant of an induced generic member}\label{pi:chambers}

Keep the notation of filtered induction (\S\ref{pi:filtered-induction}). Here
\(G\) is quasi-split, \(\Phi\) bounded, \(M\) its minimal parameter Levi in
standard position. Put \(H=C^\circ,\ C_d=(C\cap \widehat G_{\rm der})^\circ,\ T_d=(T\cap
\widehat G_{\rm der})^\circ\). We have
\begin{equation}\label{pi:chambers-1}
\begin{split}
B_\Phi&=C/C_d,\qquad B_0=C_M/T_d\ \triangleleft\ B_\Phi,\qquad
B_\Phi/B_0=R_\Phi,\\
\mathcal W&=N_C(T)/C_M=W_0\rtimes R_\Phi .
\end{split}
\end{equation}
Indeed \(H=T C_d\) by the Lie algebra decomposition, and \(C_M\cap C_d=T_d\):
\(T_d\) is a maximal torus of \(C_d\) and its centralizer there is itself.
Hence \(B_0=HC_M/C_d\). Normality follows since the image of \(C_M\) in \(C/H\)
is the kernel of the component action on \(T\) modulo \(W_0\). For the
splitting use the stabilizer of a positive system of \(H\) in the normalizer
quotient. The kernel \(W_0\) acts simply transitively on positive systems.
These statements hold for nonfaithful component action and a possibly nonsplit
extension of \(R_\Phi\) by \(B_0\).

On \(G\) put \(I_0=i_P^G\tau\), where \(\tau\) is the generic member on the
quasi-split form of the Levi subgroup \(M\), and let \(p\) be the unique
generic summand of \(I_0\). The following proposition is used in the rank
induction only for \emph{proper} Levi subgroups \(M\), where its hypothesis
is supplied by induction on the semisimple rank.

\begin{proposition}[Induction from the minimal Levi subgroup]\label{pi:chambers-prop}
Suppose that the discrete classification holds at the Levi parameter, on the
required basic forms of \(M\), with its discrete action, the unique generic
\(\tau\) on the quasi-split form for the restricted Whittaker datum as the
translated member; in other words, \(V\mapsto F^M_V\tau\), on the
representations of the full discrete centralizer \(C_M\), is an equivalence
onto the semisimple category of the discrete series of the basic forms of \(M\)
with this semisimple parameter, as in Theorem~\ref{pi:central-descent-result2}(iii). Then
\begin{equation}\label{pi:chambers-2}
\begin{aligned}
{\rm Rep}(B_\Phi)&\ \simeq\ \langle I F^M_V\tau:
V\in{\rm Rep}(B_0)\rangle_{\rm ss},
\qquad W\longmapsto F^G_W p,\\
F^G_{{\rm Ind}_{B_0}^{B_\Phi} V}p &\ \simeq\ I F^M_V\tau.
\end{aligned}
\end{equation}
In each homogeneous degree use the corresponding basic reduction, with \(I\)
its normalized induction. The angle brackets mean finite sums and all summands,
on all such components. The formula is natural in \(V\), and it gives the
branching multiplicities on the list generated by induction.
\end{proposition}

The proof also establishes the properties of the untwisted and twisted
intertwining operators used in the Euler--Poincaré calculation of
\S\ref{pi:return-comparison}. It computes the commuting algebra of \(I_0\)
(\S\ref{pi:chambers-s1}), constructs the projections onto cosets of \(R_\Phi\)
in the localized action (\S\ref{pi:open-matrices-s1}), and identifies the
image of \(p\) (\S\ref{pi:chambers-s2}); \S\ref{pi:chambers-s3} treats
intermediate Levi subgroups.

\subsubsection{Rational Weyl positions and intertwining operators}\label{pi:chambers-s1}

The rational Weyl positions of \(M\) stabilizing the class of its full
parameter are \(\mathcal W\). To see this, the centralizer of \(T\) in \(\widehat G\) is
\(\widehat M\). Each element of \(N_C(T)\) normalizes that Levi, with
diagram-fixed relative position since it commutes with the Weil part modulo
the Levi. In each such absolute normalizer position take the unique
representative in the absolute Weyl group preserving the chosen Levi positive
system. It is diagram-fixed. The rational representative is obtained by the
pinned Tits lift on \(G\): the braid relations and permutation of simple lifts
give invariance, and the fixed Weyl group is the relative Weyl group of the
quasi-split form. Conversely for a parameter-stabilizing position correct its
dual representative by an element of \(\widehat M\) to centralize the full
parameter. The ambiguity is \(C_M\), as claimed. The resulting action on twists
is exactly on \(\mathfrak t={\rm Lie}(T)\) through this quotient, via the
unramified parameter of a character.

Use the pinning specifying the Whittaker datum relative to the chosen additive
character. A based Levi transport preserves the restricted datum. Indeed if
\(w\alpha=\beta\) for positive simple roots on source and target, the braid
relations and the two length increases give \(\dot w\dot s_\alpha=\dot
s_\beta\dot w\). In the pinned rank-one subgroup the scaling of the positive
root vector must be one: the Chevalley representative with parameter that
scaling differs from the pinned one by the corresponding coroot value.
Equivalently use the identity in the simply connected derived cover, where the
simple coroot is primitive, then project. This works over the splitting field
and descends. For heredity, the opposite character in the usual open-cell
formula is carried into this restricted datum using the longest Levi element
and the longest ambient element: the resulting map sends the positive simple
Levi roots to positive simple ambient roots. For the numerical statements we use
\cite[Theorems 4.1 and 4.5, Remark 4.6]{MT}, for quasi-split
groups over nonarchimedean local fields, including normalized induction. In particular
\(\dim {\rm Wh}(I_0)=1\). The stabilizer of \(\tau\) is all of \(\mathcal W\),
by the Levi generic uniqueness after this transport. Conversely, let a
rational position carry the inducing representation to an isomorphic one.
Functoriality of the Fargues--Scholze assignment for the transporting
isomorphism of Levi subgroups \cite[Theorem I.9.6(v)]{iiaFS} shows that the
transported semisimple parameter is conjugate to the old one in the dual Levi
subgroup, and bounded uniqueness in that Levi subgroup
(Lemma~\ref{pi:unique-open}) gives the same assertion for the full parameter.
(Compatibility with parabolic induction alone would not suffice: projection to
the ambient group forgets the position in the Levi subgroup.) For a position
involving a field transport, first transport the Weil homomorphism and the
pinning as in \S\ref{pi:filtered-induction-s6}, and then apply the same
argument in the Levi subgroup. This includes the trace datum for cyclic base
change.

For any discrete inducing member on this quasi-split Levi the Plancherel zero
walls at its unitary point are exactly the root walls of \(H\). Indeed in a
rank-one overgroup the order of the Plancherel function is the increase of the
simultaneous centralizer dimension by the divisor and order calculation
(\S\ref{pi:plancherel-s2}). The added spaces are the root spaces of \(H\) whose
weights on \(T\) lie on the corresponding line. A reduced root system gives two
such spaces or none. All these lines occur since the ambient Lie algebra
contains those spaces and the relative hyperplanes are obtained by centralizing
the codimension-one subtori. On twists a reflection in one of these walls is
the unique orthogonal reflection for an invariant inner product and coincides
with the \(H\)-reflection. Thus the reflection group is \(W_0\).

We use the following analytic results. For square-integrable-mod-center unitary
data the commuting algebra has a projective basis indexed by the stabilizer of
the positive Plancherel system in the stabilizer of the datum. The latter is
the semidirect product of its reflection subgroup and that positive-system
stabilizer. This is the unitary case of \cite[\S3.4, (3.18)--(3.19) and
following sentence]{piSo2}, and the Knapp--Stein theory of \cite[\S7 immediately
before (88)]{piOS1}. Both use nonarchimedean local fields. The dimension
statement applies also inside every intermediate Levi, and the reflection criterion
for an included rank-one group uses exactly the same rank-one induction.
Associated unitary inductions of discrete data are isomorphic, by rational
intertwining on the regular locus followed by equality of specialized
characters and semisimplicity. Distinct tempered induction data up to
association give orthogonal blocks by the Plancherel decomposition of
\cite[\S7, (83)--(86)]{piOS1}. These facts also furnish the
untwisted analytic step in the singular case of generation
(\S\ref{pi:generation}).

For \(I_0\) choose the positive system from the inducing parabolic. The
operators for \(r\in R_\Phi\) may be taken to be the specializations of
invertible families along \(t\mapsto rt\) in the formal unramified twists. Here
is a regularity check. Use standard integrals between the transported and
target parabolics and translation of the inducing representation. Connect the
two chambers by a minimal gallery inside the positive \(H\)-chamber, taking a
generic segment between their interiors. Every crossed wall has Plancherel
scalar regular and nonzero at the point. In rank one, the integral is rational
and on regular unitary data its Hermitian adjoint is the opposite integral with
dual measures, up to fixed positive constants. Their product is the reciprocal
Plancherel scalar. Hence the matrices on every compact level are bounded along
the unitary line and have no pole at its center. Ambient unramified characters
of the rank-one overgroup have no effect on the integral, so removal in this
one variable suffices. The opposite operator gives invertibility there. We use
\cite[Theorem IV.1.1 and IV.1 (10)]{Wal} for rationality and nonvanishing,
IV.1 (11) for the adjoint, on identifying the contragredient with the
conjugate representation on the unitary axis, IV.1 (12) for the factorization
along a minimal gallery, IV.1 (14) for induction in stages at the adjacent step
inside the larger Levi subgroup, Proposition IV.2.2 there for regular unitary
square-integrable data, and IV.3 (1)--(6) there for the scalar product; the
rank-one product is the scalar of IV.3 (4). Along a gallery
the product therefore specializes to an invertible operator on the required
line of chamber operators. The same proof gives an invertible family for a field
transport when \(H\) is a torus, since there are no excluded walls then. One first
transports the field and the inducing representation, then compares the
parabolics over the same field.

Normalize each central operator to be the identity on the Whittaker line. The
basis operators are now a genuine group action \(D_r\), since all
multiplication scalars are one on that line. In particular
\begin{equation}\label{pi:chambers-3}
{\rm End}_G(I_0)=k[R_\Phi],\qquad p=I_0^{R_\Phi}.
\end{equation}
The trivial idempotent is primitive and retains the line. In the field case use
the single \(D_x\) with the same normalization on transported lines. Its
conjugation takes \(D_r\) to \(D_{xrx^{-1}}\). Indeed the two composites have
the same generic position and differ by a scalar on the regular twisting family
by irreducibility. The scalar is regular and invertible at zero by taking a
nonvanishing matrix entry of each invertible family and using proportionality,
in both directions. It is one there on the line. This proof includes a change
of inducing parabolic.

\subsubsection{The projections onto cosets}\label{pi:open-matrices-s1}

Let \(M\) be the minimal parameter Levi with \(C_M=Z_C(T)\), \(T\) a maximal
torus of \(C^\circ\), and let \(Q\) be an inducing parabolic. Write
\(R_\Phi=C/(C^\circ C_M)\), \(A_0=k^{R_\Phi}\) with left translation and
\(I_*=P_G i_Q\tau=\mathsf E_Q Y_M\), where \(Y_M=P_M\tau\) is the local object
from the generic member of the quasi-split Levi. These equalities use filtered induction,
\eqref{pi:filtered-induction-1} and \eqref{pi:filtered-induction-6}. The
coefficient \(A_0\) restricts trivially to \(C_M\). For each \(a\in R_\Phi\)
denote by
\[
b_a:I_*\longrightarrow\mathcal H_{A_0} I_*
\]
the insertion of the vector \(\mathbf 1_a\) under this comparison. The chamber
operators satisfy
\begin{equation}\label{pi:open-matrices-2}
\mathcal H_{A_0}(D_r)b_a=b_{ra}D_r.
\end{equation}
Indeed this is the jet formula \eqref{pi:filtered-induction-9} transported by
the fully faithful functor \(P_G\) on the smooth list. One needs just the
operators on the generic induction.

Let \(D\) also be an equivariant \(A_0\)-module, given by a decomposition
\(D=\bigoplus_a D_a\) with indices translated by \(C\). Write \(m:D\otimes
A_0\to D\) for multiplication. On \(\mathcal H_D I_*\) set
\[
u_a=\mathcal H_m\,\mathcal H_D(b_a).
\]
First \(\sum_a u_a=1\) and the \(u_a\) are conjugated by
\(\mathcal H_D(D_r)\) according to left translation, by the unit calculation
and \eqref{pi:open-matrices-2}. Second \(u_a\) admits a lift to the finite
height filtration whose action on the graded pieces is projection onto
\(D_a|_{C_M}\), with its Levi weights. We give details for the second assertion
since neither a dimension comparison nor an arbitrary splitting on \(I_*\) would
prove it.

For a general finite-dimensional representation on the open the proof by retracts and fractions
(\S\ref{pi:filtered-induction-s3}) prior to the single-height step gives a
finite filtration on \(\mathcal H_D I_*\) with pieces
\begin{equation}\label{pi:open-matrices-3}
\mathsf E_Q\,\mathcal H^M_{(D|_{C_M})_i}Y_M
\end{equation}
grouped by height \(i\) of the outgoing degree. Every map of such representations has
a lift inducing the restricted map on these pieces. To insert \(b_a\) inside
the \(D\)-operation one also needs the compatibility with the comparison for an
inner coefficient of height zero. Here it suffices to retain \emph{two}
cumulative heights. Fix the total height \(j\). A cut at the intermediate height
\(i\) then selects the two successive heights \(i\) and \(j-i\), and we need the
comparison of the induced maps on these pieces and on the summand of inner
height zero.

First take two ambient representations, the inner one applied first and the
outer one second. On
bounded convolution retain the height after the first modification and the
total height after the second. The open lower cuts at both endpoints are
inverse images of the one-modification cuts there, including the cut on the
composite. Their intersections give a diagram of two finite filtrations. On the
piece of heights \(i,j\) the Levi operations are the successive ones in weights
of heights \(i,j-i\), followed by \(\mathsf E_Q\): the intermediate reduction
is transported from the first input, and the final one from it. Integration
over the lifts in the output frames successively gives this assertion by the
two-frame calculation in one Hecke leg (\S\ref{pi:one-leg-s5}). This is a
calculation with the intermediate reduction retained. There is no condition on
the extension in the input radical. If the total cut is omitted, the whole
outer operation acts on the first cut. If the intermediate cut is omitted one
gets the filtration of the fused representation by proper composition with the
\emph{final} cut. Both identities follow by base change. Polynomial maps on the
inner representation act on this entire diagram, by the argument with separate
Weil actions on the legs (\S\ref{pi:filtered-induction-s2}) with the intermediate endpoint kept outside
that representation. In particular the external description of the cuts follows by
extensions from the same successive Levi operations.

On a fixed total graded piece the intermediate cut in the Levi constant term is
the sum of the corresponding inner degrees in the tensor restriction. To see
the identification of maps, before diagonal pullback the Levi constant term has
this product decomposition on the disjoint locus. Its intermediate graded
pieces on the whole base are the successive normalized constant terms just
computed. They belong to the relative Satake heart, with the corresponding
half-moduli and shifts included. Thus the intermediate cuts at fixed total are
extensions in that heart. The projection to a closed upper union and the
inclusion from its open complement agree with the product degree splitting on
the disjoint locus and therefore over the whole base. Use \cite[pp. 22--23
immediately before Theorem 5.7 and the theorem]{iiaMS} for full faithfulness of
disjoint restriction on this heart and the tensor identification of constant
term. This argument takes place on the Satake sheaves of the local Hecke stacks, prior to integration in
the bundle variable, with rational coefficients and the cyclotomic
normalization first. For nonsplit groups one may check the identity on the
splitting cover of the divisor variables and descend with their finite based
action. Pull back to collision only after this comparison.

Now impose the inner retract for \(A_0\). At the scalar bound of \(Y_M\), the
denominators (powers of the section \(w\)) in that operation are invertible on the
two-cut diagram. Indeed they are invertible on each successive graded piece by
localization of \(Y_M\), and the line \(\Delta\) of \(w\) has height zero. One may first compress the whole-chart
lines as in the single-cut proof. Lift the projector by the same polynomial
correction on the finite diagram, ordering the pair strata by a linear
extension or using the two filtrations successively. On the latter, an
endomorphism zero on the doubly graded pieces has a power zero on all singly
graded pieces, then
a further power zero on the filtered object. This proves the needed nilpotence
also on the diagram. In particular, if a lifted composite differs from the
identity by such an endomorphism \(N\), its inverse is the finite sum
\(\sum_{k\ge0}(-N)^k\). Only inner height zero survives on every total cut.
Consequently passing to the inner graded piece of height zero \emph{at fixed
total cut} is an isomorphism. Its identification on the total graded pieces is exactly the restricted inner
projection just verified. In particular the comparison with applying the outer
operation to \(\mathsf E_Q(Y_M\otimes A_0|_{C_M})\) respects the total
filtration and the indicated inner vector insertion. One may start there with
the vector insertion, then invert the comparison. This gives a lift with the
required total and graded maps for every ambient outer representation. Compress that
representation to \(D\) and apply \(m\) by the single-cut matrix argument for maps on
the open set. Choices of lifts for the fused retract are immaterial: compress an
identity map between the two presentations on the total filtration. It is an
isomorphism on graded pieces and on the total. This proves the second assertion. It is not
necessary to lift the identities among all \(u_a\) simultaneously.

In particular the $u_a$ are orthogonal idempotents. To check
the identity on the total insert two vectors. With both
coefficients of height zero the two-cut comparison has a
single graded piece, so this is insertion of
$\mathbf1_a\otimes\mathbf1_b$. The product gives
$\delta_{ab}\mathbf1_a$. More generally we can use functions
on a quotient set of cosets, grouping the corresponding
projections. If $D$ factors through $B_\Phi$, its own filtration
also has only the graded piece of height zero, by Lemma~\ref{pi:weight}.
In this case $u_a$ is the projection onto the induction
for $D_a$ under \eqref{pi:filtered-induction-7}. The same
calculation for an intermediate Levi works at any one vector
fixed by its centralizer. It uses only height zero for the
inner coefficient and equivariance of the vector there.

\subsubsection{The image of the generic summand}\label{pi:chambers-s2}

Write \(X_W=F_W^G p\). For any finite \(B_\Phi\)-module \(W\) put \(U=W^{B_0}\).
This summand and its complementary sum of nontrivial \(B_0\)-types are
\(B_\Phi\)-stable by normality and reductivity. The complementary part in \(F_W^G
I_0\) has no Whittaker contribution on the quasi-split form by \eqref{pi:filtered-induction-7}
of filtered induction (\S\ref{pi:filtered-induction}) and the Levi equivalence.
Indeed its terms on the quasi-split form of the Levi have no generic member,
and terms on other inner forms cannot contribute to the quasi-split form: a weight of \(Z_M=Z T_d\)
trivial on \(T_d\) is uniquely determined by its restriction to \(Z\). This
product calculation is Lemma~\ref{pi:weight}. For
the inflated summand \eqref{pi:filtered-induction-9} gives
\[
X_U=(I_0\otimes U)^{R_\Phi}.
\]
Thus \({\rm Hom}(p,X_W)=W^{B_\Phi}\), via the given unit, since \(p\) occurs just once
in \(I_0\) with trivial \(R_\Phi\)-action. Tensor adjunction proves full
faithfulness of \(X\) on all \(B_\Phi\)-modules. All its values are semisimple, as
summands of the inductions in \eqref{pi:filtered-induction-7}.

For the individual branching formula take
$W={\rm Ind}_{B_0}^{B_\Phi} V$ with its decomposition $W=\bigoplus_a W_a$
over $R_\Phi$ and $W_1=V$. On $F^G_W I_0$ the projections of
\S\ref{pi:open-matrices-s1}, computed on the two cuts of
\eqref{pi:open-matrices-3}, have images $I F^M_{W_a}\tau$
and are permuted simply transitively by $F^G_W(D_r)$.
In particular projection at one identifies $F^G_W p$ with
$I F^M_V\tau$, the inverse being sum over translates. This
is natural in $V$, even for repeated inducing types. It puts
all the indicated inductions in the image. Every summand
then belongs to the image by the Hom calculation. This
proves Proposition~\ref{pi:chambers-prop}.

For enhancements the smooth member associated with \(\lambda\) is
\(X_{\lambda^\vee}\). The multiplicity of that member in \(I
F_{\eta^\vee}^M\tau\) is
\[
\dim {\rm Hom}_{B_0}(\eta,\lambda|_{B_0}),
\]
by duality and finite-index Frobenius reciprocity.

\subsubsection{Intermediate Levi groups}\label{pi:chambers-s3}

This application is \emph{after} generation (\S\ref{pi:generation-s9}) and
inner support (\S\ref{pi:inner-support}). Let \(L_c\) be any Levi subgroup of
\(G_b\) in its compatible basic reduction, with Newton point central in \(G\). Take a bounded parameter \(\Phi_L\) in the
corresponding dual Levi, with composite \(\Phi\). Define \(C_L,\ B_L\) as for
\(\Phi\) in that Levi, \(B'\) the image of \(B_L\to B_\Phi\), and \(p_L,p\) the
corresponding generic members on the quasi-split form for the restricted and original data.

\begin{proposition}[Tempered Levi branching]\label{pi:chambers-levi-prop}
For any \(B'\)-module \(V\) of weight \(-b\), there are isomorphisms
\begin{equation}\label{pi:chambers-4}
\begin{aligned}
F^G_{{\rm Ind}_{B'}^{B_\Phi} V}p
&\simeq i_{L_c}^{G_b} F^L_{V|_{B_L}}p_L,\\
\mathcal K_{\Phi,b}|_{G_b(F)\times B_L}
&\simeq i_{L_c}^{G_b}\mathcal K^L_{\Phi_L,c}.
\end{aligned}
\end{equation}
Any parabolic with this Levi may be used for the induction, as a smooth
isomorphism class. For enhancements the multiplicity is \(\dim{\rm
Hom}_{B_L}(\eta,\lambda|_{B_L})\).
\end{proposition}
 Here and below a restriction along a
homomorphism denotes pullback even when that homomorphism is not injective.
We need to compare two insertions of a single coset vector.

Choose a defining cocharacter \(Y\) of \(\widehat L\) in
\(Z(\widehat L)^{\Gamma,\circ}\), in the prescribed chamber. Such a
cocharacter exists: the defining equalities and the strict root inequalities
are rational, so we may clear denominators in a rational point of the
relative open face. Take a maximal torus \(T\) of \(C_L^\circ\) containing that center.
Then \(C_L=Z_C(Y)\) and \(H_L=Z_H(Y)\) is connected by the centralizer theorem
for tori, hence equals \(C_L^\circ\). Therefore \(T\) is maximal also in \(H\),
and the minimal parameter Levi \(M\) is common to both calculations. Choose a
positive system of \(H\) with \(Y\) dominant, by refining its parabolic with an
\(M\)-parabolic in \(L\). The chamber group for \(L\) is
\[
R'=\{r\in R_\Phi:rY=Y\}.
\]
Indeed each component meeting \(Z_C(Y)\) can be adjusted by \(H_L\) to preserve
\(T\) and its positive zero roots. The remaining positive roots have strictly
positive value on \(Y\), hence are preserved as a set too. The reverse
inclusion follows by lifting a chamber representative fixing \(Y\). Thus \(B'\)
is precisely the inverse image of \(R'\) in \(B_\Phi\), since \(C_M\subset C_L\) and
the image of \(C_M\) is \(B_0\).

Next we compute the kernel of \(B_L\to B'\). Put
\(C_{L,d}=(C_L\cap\widehat L_{\rm der})^\circ\), so that \(B_L=C_L/C_{L,d}\),
and, as in the proof of Lemma~\ref{pi:weight}, \(Z_L=Z(\widehat L)^\Gamma\) and
\(D_L=(Z_L\cap\widehat G_{\rm der})^\circ\). We claim that
\[
 C_L\cap C_d=D_LC_{L,d},\qquad
 \ker\bigl(B_L\longrightarrow B'\bigr)=D_LC_{L,d}/C_{L,d}.
\]
The second equality follows from the first, since \(B'\) is the image of
\(C_L\) in \(B_\Phi=C/C_d\). First, \(C_L\cap C_d=Z_{C_d}(Y)\) is connected. To
see this, write a positive multiple of \(Y\), in \(C^\circ\), as the product of a
central cocharacter in \(Z^\circ\) and a cocharacter of \(C_d\), using the
isogeny \(Z^\circ\times C_d\to C^\circ\). The second factor has the same
centralizer in \(C_d\) as \(Y\), and the centralizer of a torus in a connected
reductive group is connected. Next take the vectors fixed by \(\Phi_L\) in the
invariant direct sum
\[
 \operatorname{Lie}\widehat L\cap\operatorname{Lie}\widehat G_{\rm der}
 =\bigl(\operatorname{Lie}Z(\widehat L)\cap\operatorname{Lie}\widehat G_{\rm der}\bigr)
 \oplus\operatorname{Lie}\widehat L_{\rm der}.
\]
The two fixed summands are \(\operatorname{Lie}D_L\) and
\(\operatorname{Lie}C_{L,d}\). Both groups lie in \(C_L\cap C_d\) and commute,
so their product is a connected subgroup with the full Lie algebra, and it
fills the connected group \(C_L\cap C_d\). This proves both equalities,
including the assertion on components.

By the calculation of centers in the proof of Lemma~\ref{pi:weight}, which
uses only that \(\widehat L\) is a Levi subgroup, \(Z_L=ZD_L\). Since the
Newton point of \(c\) is central in \(G\), the character \(c\) of \(Z_L\) is
trivial on \(D_L\), and its restriction to \(Z\) is \(b\). Consequently pullback
from \(B'\) identifies the representations of \(B'\) of weight \(-b\) with all
representations of \(B_L\) of weight \(-c\). For relevance, a character of
\(Z_M\) extending \(b\) and trivial on \(T_d=(T\cap\widehat G_{\rm der})^\circ\)
restricts to \(c\) on \(Z_L\). Conversely, a character of \(Z_M\) extending
\(c\) and trivial on \((T\cap\widehat L_{\rm der})^\circ\) is trivial on
\(T_d\), since by the same decomposition of Lie algebras \(T_d\) is the product
of \(D_L\) and \((T\cap\widehat L_{\rm der})^\circ\). Thus either both lists of
enhancements are empty, or both use the same reduction to \(M\).

For the comparison on transformed inductions we need the first two formulas of
filtered induction (\S\ref{pi:filtered-induction-s1}) for \(L\) in place of
\(M\). The proof there applies with the following changes. Restrict the ambient extremal section \(w\) to the
Levi component of its scalar base. Its line is \(Z_L\)-trivial by the nonzero
map between lines at the parameter and constancy of their weights. On
the closed scalar fiber the Levi open maps to the ambient one, since the common
raising element is open on both. Conversely the surjective raising differential
for a Levi element in the ambient open remains surjective on the fixed parts of
the defining torus, giving the Levi open. Commuting unipotents are allowed on
both sides. The chart map is induced by the inclusions of the Frobenius
variation and centralizer groups to every order, by
\eqref{pi:monodromy-open-2}--\eqref{pi:monodromy-open-3} of the open chart
(\S\ref{pi:monodromy-open}). Thus fractions compare as before. Every
homogeneous \(B_\Phi\)-module restricts through \(B_L\) with one Levi weight of
central Newton direction by the preceding computation of the kernel of \(B_L\to B'\). Hence only height
zero survives and the proof by two cuts applies.

For this application the unit on the smooth side for \(L\) is
\eqref{pi:filtered-induction-6} for \(M\subset L\), on each induction from the
discrete list of \(M\). It passes to summands, finite sums and extensions, and
hence to finite jets, by their filtration by powers of the ideal of the
parameter. For \(M=L\) we use \eqref{pi:filtered-induction-5} directly. The
corresponding unit on \(G\) is obtained by induction in stages from the same
\(M\). Using the basic restriction
formula \eqref{pi:filtered-induction-4} of that calculation on both output and
input gives
\begin{equation}\label{pi:chambers-5}
F_W^G i_L^G X \simeq i_L^G F^L_{W|_{B_L}}X
\end{equation}
on the bounded list and its finite extensions, with the appropriate components.
In particular \eqref{pi:chambers-5} is natural on the finite jets of
\(I_M^L\tau\), and compares endomorphisms of bundles over the open.

Put $W={\rm Ind}_{B'}^{B_\Phi} V$ on the cosets $R_\Phi/R'$ and
$A'=k^{R_\Phi/R'}$. Compare the insertion of the identity
coset in $F^G_{A'} I_0$ through $M$ with its insertion through
$L$. On every jet the first comparison identifies this object
with $I(t)\otimes A'$. So does the second followed by the
minimal comparison inside $L$, since $A'$ restricts trivially
to $C_M$. Both give the same value on each map
\eqref{pi:filtered-induction-8} out of the unit. Indeed through $L$ one first
restricts the bundle map to the Levi open and then evaluates
at the same \(L\)-parameter with Frobenius multiplied by $\exp t$.
These maps span over the fraction field, and on compact
invariants $I(t)$ is finite free. Thus the comparisons agree
on the formal family and at zero. The coset vector through
$L$ becomes the same vector through $M$ by the unit and
naturality in the $L$-coefficient.

Apply the action of $W$ to this single insertion and multiply.
The two-cut calculation of \S\ref{pi:open-matrices-s1} through
$L$ gives the projection onto the induction for $V=W_1$.
Through $M$ it gives the grouped identity projection of the
same coset decomposition. Hence the operators $D_r$ after
translation by $W$ permute these projections by $r$.
This comparison needs jets only on the generic
induction \(I_0\) with a permutation coefficient.

Finally for \(r\in R'\) the operators in \eqref{pi:chambers-3} are induction of
those inside \(L\), by induction in stages for the defining integrals and the
common Whittaker normalization. Equivalently compare the operator lines on the
irreducible twisting locus as before, and use the natural open-cell
identification in Whittaker heredity at zero. Under \eqref{pi:chambers-5},
\(R'\)-invariants of the verified projection thus give
\(i_{L_c}^{G_b}F^L_{V|_{B_L}}p_L\). Projection onto that component identifies
the full \(R_\Phi\)-invariants with these \(R'\)-invariants, the inverse being
sum over cosets. This proves the first formula of \eqref{pi:chambers-4},
naturally in \(V\). For the second, the regular coefficient at \(c\) descends
on both sides to that of \(B'\) at \(b\). Inducing its first action gives
\(R_b\) with second action restricted to \(B'\), by decomposing functions
according to left cosets. This proves
Proposition~\ref{pi:chambers-levi-prop}.

A different parabolic with this Levi has the same smooth
semisimplification by specialization and is semisimple at these data.
\space
\subsection{The Euler--Poincaré matrix of an induced packet}\label{pi:generic-induction}

\subsubsection{A toral centralizer}\label{pi:generic-induction-s1}

Let \(G/E\) be quasi-split simply connected semisimple over a local function
field, with fixed pinned Whittaker datum and complex coefficients. Take a
bounded \(L\)-parameter \(\eta\) with \(C=Z_{\widehat G}(\eta)\), \(C^\circ=T\)
a torus, and take \(M\) with dual \(Z_{\widehat G}(T)\) in standard position.
Put
\[
A=C/T,\qquad A_0=Z_C(T)/T,\qquad
\Omega=A/A_0,\qquad V=X_*(T)\otimes\mathbb C .
\]
Use real unramified twisting directions complexified for \(V\), via the usual
dual identification or an invariant inner product. The torus \(T\) is the
entire fixed Levi center since the dual is adjoint and the based action
permutes the deleted fundamental coweights. The parameter in \(M\) is discrete.
Work on the quasi-split form. Write \(I=i_P^G\) for normalized induction, \(\tau\)
for the generic unitary discrete series of the Levi, \(I_0=I\tau\), and \(p\)
for the unique generic summand of \(I_0\). For \(T=1\) use the discrete
result directly, so the applications here only need a proper Levi.

Use the proper Levi case of Proposition~\ref{pi:chambers-prop}, whose
hypothesis on discrete series of $M$ is supplied by induction on the semisimple
rank, and write $F^M$ for the functor $W\mapsto F^M_W\tau$ on the quasi-split
form of $M$. The Levi fixed center is connected since the dual
is adjoint. Here $B_\Phi=A$, $B_0=A_0$ and $R_\Phi=\Omega$.
By \eqref{pi:chambers-3} the Whittaker-normalized operators
$D_r$ give the group algebra of $\Omega$ on $I_0$, with
$p=I_0^\Omega$. There are no Plancherel reflections, by
Proposition~\ref{pi:plancherel-prop}.
By \eqref{pi:filtered-induction-7} the coefficient action on
the full subcategory of induced objects satisfies
\begin{equation}\label{pi:generic-induction-2}
 F_W I_0\simeq I F^M(W|_{A_0}).
\end{equation}
Here restriction to $A_0$ includes inflation along $C_M\to A_0$.
For $U$ inflated from $\Omega$ it carries $D_r$ to
$D_r\otimes U(r)$ by \eqref{pi:filtered-induction-9}.

For cyclic $E/F$ of degree $h$ and a generator $\sigma$
preserving the parameter up to conjugacy, let $x$ be the correction acting
on $A,A_0,\Omega,V$, with $x^h=1$ in these actions.
Use the Whittaker-normalized $D_x$ of \S\ref{pi:chambers-s1}.
It conjugates $D_r$ to $D_{xrx^{-1}}$, and with an implementing
map $u_x$ on $U$ one gets $D_x\otimes u_x$ by
\S\ref{pi:filtered-induction-s6}. Both families act on the
Taylor jets. Only one transport of the tensor adjunction enters.

The untwisted calculation below holds for any pinned Whittaker datum. For the
field transport we use the pinned action of \(\sigma\) and, as Whittaker datum,
a trace datum (Theorem~\ref{pi:whittaker-germ-result1}), with its restriction
to the inducing Levi subgroup, which is again a trace datum. Such a datum is
fixed by \(\sigma\). Hence \(D_x\) carries Whittaker functionals on \(I_0\) to
Whittaker functionals for the same datum; it is normalized to be one on this
line. By multiplicity one and heredity \cite[Theorems 4.1 and 4.5]{MT} it
therefore carries the generic summand \(p\) onto itself, and \(D_x|_p\) denotes
its restriction.

For the analytic Ext groups we use \cite[Theorem 3 and \S7 (83)--(90)]{piOS1}. We use
only the Ext orthogonality of the untwisted theory for different tempered
induction data up to
association, and the dimensions of self-Ext of a square-integrable-mod-center
representation. The former follows from the Schwartz comparison and separation
of the two compact parameter orbits by the Schwartz center. The latter is the
case of induction from the whole group with trivial analytic \(R\)-group. Both
apply in positive field characteristic.

\subsubsection{A deformation calculation}\label{pi:generic-induction-s2}

Let \(i:p\hookrightarrow I_0\) be inclusion. Then
\begin{equation}\label{pi:generic-induction-3}
\bigwedge^j V \ \xrightarrow{\sim}\ \operatorname{Ext}^j_G(p,I_0)
\end{equation}
is equivariant for the target action of \(\Omega\), and for \(D_x\) acting also
on \(p\) by restriction. The map is cup product of first variations of \(I_0\)
in unramified directions followed by restriction of the source along \(i\).

To prove this, Frobenius reciprocity gives
\(\operatorname{Ext}^j_G(p,I\tau)=\operatorname{Ext}^j_M(r_P p,\tau)\), since
both functors are exact. Here \(r_P\) is the normalized left adjoint. The
adjoint of \(i\) is a quotient \(r_Pp\to\tau\). It induces an isomorphism on
Ext into \(\tau\). Indeed in \(r_PI_0\) the only constituents of unitary real
central exponent come from Weyl positions transporting the inducing Levi onto
itself. For any other position the geometric lemma takes a proper Jacquet
module of a discrete series. Pair its exponents with the transported
contracting direction of \(P\), central on the intersected Levi. Casselman's
strict criterion \cite[Proposition III.1.1]{Wal} (in the conventions of
\cite[\S\S1.3--1.4]{piSZ}) gives a strict inequality retained on induction inside the
intersected Levi. The remaining pieces are Weyl translates of \(\tau\), so \(\tau\)
occurs \(|\Omega|\) times. But
\[
\dim\operatorname{Hom}_M(r_PI_0,\tau)=\dim\operatorname{End}_G(I_0)=|\Omega|.
\]
For every summand the dimension of this Hom is at most its composition
multiplicity. Additivity on direct sums forces equality for each, in particular
multiplicity one for \(p\). Every other constituent of \(r_Pp\) is
Ext-orthogonal to \(\tau\) by the split central character or discrete Ext
orthogonality. This proves the claim.

The infinitesimal unramified twists give an exterior basis of
\(\operatorname{Ext}^*_M(\tau,\tau)\). To check products restrict to a free
lattice of full rank in the split center, acting by a scalar character on
\(\tau\). The derivative of restriction on twists is an isomorphism since the
valuation map has finite-index image there. On the lattice one obtains the
usual exterior products times the identity on the underlying vector space, by
the Koszul resolution of a character over a Laurent polynomial ring. They are
independent. In degree \(j\) their number is the dimension given by
\cite[Theorem 3]{piOS1} for induction from \(M\) to itself. Naturality of adjunction
identifies their pullbacks along \(r_Pp\to\tau\) with the map in
\eqref{pi:generic-induction-3}.

An intertwining family from \(t\) to \(rt\) conjugates the first variation in
direction \(v\) to the one in direction \(rv\), by restriction to dual numbers.
Products transform accordingly. Each \(D_r\) fixes \(i\) pointwise on its image
because that summand has multiplicity one and carries the Whittaker line. The
same argument for the field transport uses \(D_x\,{}^\sigma i=i(D_x|_p)\) with
transported source understood. This proves \eqref{pi:generic-induction-3}.

\subsubsection{The matrix on the induced list}\label{pi:generic-induction-s3}

Set \(X_W=F_Wp\). For all finite \(A\)-modules \(W_1,W_2\) there are isomorphisms
\begin{equation}\label{pi:generic-induction-4}
\operatorname{Ext}^j_G(X_{W_1},X_{W_2})
\ \simeq\
\big(W_1^\vee\otimes W_2\otimes\bigwedge^j V\big)^A .
\end{equation}
They intertwine the given field transport.

By tensor adjunction it suffices to calculate Ext from \(p\) to \(X_W\) where
\(W=W_1^\vee\otimes W_2\). The \(A_0\)-averaging idempotent is central in
\(\mathbb C[A]\) and preserved by \(x\). On its kernel,
\eqref{pi:generic-induction-2} and the uniqueness of the generic Levi member give an
induction with zero Whittaker space. No irreducible inducing representation in it can be associated
with \(\tau\), since associated unitary inductions are isomorphic to \(I_0\).
Thus Ext from \(p\) to this induction, and to its summand \(X_W\), vanishes. On
\(U=W^{A_0}\) the projected summand is
\[
X_U=(I_0\otimes U)^\Omega ,
\]
using just the operators on \(I_0\). Now \eqref{pi:generic-induction-3} and
finite averaging give \eqref{pi:generic-induction-4}, also for the field transport.
The use of a \emph{full} thick subcategory is necessary to compute smooth Ext
by this adjunction.

The summands $X_W$ for simple $W$ form exactly the list in
the inductions by Proposition~\ref{pi:chambers-prop}.

For \(\sigma\)-stable irreducible representations \(W_i\), choose extensions to \(A\rtimes\langle
x\rangle\) with the formal cyclic order \(h\). They exist by rescaling an
implementing operator. Taking the alternating trace in
\eqref{pi:generic-induction-4} gives
\begin{equation}\label{pi:generic-induction-5}
\frac1{|A|}\sum_{g\in Ax}\det(1-g\mid V)
\overline{\chi_{W_i}(g)}\chi_{W_j}(g).
\end{equation}
Rescaling the implementing operators on the smooth irreducible representations to enforce any
prescribed cyclic power changes the matrix by invertible row and column
scalings. Using enhancements $\lambda$ instead of their duals $\lambda^\vee$
simultaneously dualizes.
The rank is exactly the number of \(A\)-conjugacy classes in \(Ax\) with
nonzero determinant. Indeed the characters of the \(x\)-stable irreducible representations, on the
coset \(Ax\), form a basis
of its class functions by decomposing \(\mathbb C[A]\) into matrix blocks under
twisted conjugation. Each invariant block has a one-dimensional invariant line
by Schur's lemma. The determinant is constant on these classes. For the identity
transport this gives the untwisted rank on the induced list. To bound the full
cyclic rank one must also account for the remaining tempered orbits.
\space

\section{Exhaustion}\label{pi:exhaustion}

We now prove Theorem~\ref{pi:bounded-translation}.
Section~\ref{pi:generation} proves it for simply connected absolutely
simple groups on the quasi-split form, by the induction outlined in
\S\ref{pi:order}: one first counts all generic representations together,
and then checks for a possible missing discrete series.
Section~\ref{pi:inner-support} transports the converse to inner forms by
stable vanishing, and Section~\ref{pi:bounded-finish} completes the proof
for all tempered representations and identifies the generic member
\eqref{pi:seed} without any temperedness condition on the socle.

\subsection{Generation by the generic member}\label{pi:generation}

\begin{theorem}\label{pi:generation-result1}
Let $G$ be quasi-split, simply connected and absolutely simple, and let
$\Phi$ be a bounded $L$-parameter with centralizer $C=Z_{\widehat G}(\Phi)$.
\begin{enumerate}[(i)]
\item Some discrete series of $G(F)$ has semisimple parameter $\theta_\Phi$
if and only if $C$ is finite.
\item If $C$ is finite, exactly one tempered irreducible representation
$p$ with semisimple parameter $\theta_\Phi$ is generic for the given
Whittaker datum. The $F_Wp$, for $W$ running over the irreducible
$C$-modules, are distinct irreducible representations, and they are all
the discrete series with semisimple parameter $\theta_\Phi$.
\end{enumerate}
\end{theorem}

\subsubsection{Induction on absolute semisimple rank}\label{pi:generation-s1}

Work over all local function fields at once. We argue by induction on the
absolute semisimple rank \(m\). At rank \(m\) we first prove
Theorem~\ref{pi:generation-result1}, by the induction on the inertia image of
\S\ref{pi:generation-s7}. We then close the rank step in
\S\ref{pi:generation-s9} by proving two assertions for arbitrary quasi-split
reductive groups of rank \(m\).
\begin{enumerate}[(i)]
\item Every discrete series modulo center on the quasi-split group
has a bounded discrete parameter.
\item At a bounded discrete parameter, for every Whittaker datum there is a
unique generic member $p$ on the quasi-split form, and for each basic class
$b$ the functor $W\mapsto F_Wp$, with fixed central character, from the
finite-dimensional representations of $C$ of weight $-b$ to the finite
semisimple sums of discrete series with the prescribed semisimple parameter on
$G_b$, is an equivalence, as in
Theorem~\ref{pi:central-descent-result2}(iii).
\end{enumerate}
For tori these follow from reciprocity and the central translations
of \S\ref{pi:central-period}. Suppose both assertions in smaller
rank. In particular (i) is available for discrete inducing data in proper
quasi-split Levi subgroups, and (ii) gives the discrete series with a given
parameter on their basic forms. The converse for a discrete series on an
arbitrary inner form follows only after both inductions
(\S\ref{pi:inner-support}).

We use the unitary discrete-support theorem \cite[\S7, (83)--(86)]{piOS1},
\cite[Proposition III.4.1(i)--(ii), p.~269]{Wal}: every tempered irreducible
representation is a subquotient of the normalized induction of a unitary
discrete series of a Levi subgroup, and this pair is unique up to conjugacy.
For unitary inducing data the induction, of finite length, is semisimple, so
the subquotient is a summand. We also use Whittaker heredity as in
\S\ref{pi:chambers-s1}. Tempered members
admit bounded completions by
Proposition~\ref{pi:discrete-globalization-result2}; the globalization it
uses, at the same rank, prescribes smooth representations by
\eqref{pi:discrete-globalization-9}, and its auxiliary depth-zero type is
constructed on a finite reductive quotient, independently of any local
occurrence statement. For finite
$C$ we have occurrence for every Whittaker datum by
Theorem~\ref{pi:central-descent-result1}, using \S\ref{pi:split-descent} and
Proposition~\ref{pi:plancherel-prop}. The tensor action is
concentrated in degree zero by Theorem~\ref{pi:discrete-detection-result1}.
The regular sums \(F_{k[\bar C]}X\) of discrete series are stable on the
elliptic set, by \eqref{pi:stable-action-1}. Discrete characters there are
independent by \S\ref{pi:stable-action-s3}.
These results all precede generation. Adjoint conjugation preserves
the semisimple parameter by transport of the pinning, acts by stable conjugacy
on regular elements, and is transitive on Whittaker data by the
simple-root coordinates.

\subsubsection{Semisimple parameters and extensions}\label{pi:generation-s2}

By Lemma~\ref{pi:unique-open} a bounded completion of a
semisimple parameter is unique. If $C$ is finite here, no proper unitary
induction can supply a tempered member of this semisimple parameter. Its
inducing parameter would give a positive-dimensional fixed Levi
center in $C$.

Write \(r\) for the Weil part of \(\Phi\), which commutes with its \(\SL_2\)
part. We call \(r(W_F)\) the \emph{commuting image} of \(\Phi\), and the
restriction of \(r\) to inertia its \emph{commuting inertia}. Let \(E/F\) be
cyclic of degree \(h\) with generator represented by \(u\in W_F\). Put
\(\eta=\Phi|_E,\ C'=Z_{\widehat G}(\eta),\ H=(C')^\circ,\ x=r(u)\). First suppose the
commuting image is finite. Impose \(x^h=1\). If \(H\) is a torus \(T\), put
\(A=C'/T,\ V=X_*(T)\otimes\mathbb R\). Use the coset \(Ax\) of the field generator,
retaining the formal cyclic generator even if the action is trivial. For \(g\in
Ax\) put \(d(g)=\det(1-g\mid V)\). This is a nonnegative integer as the
eigenvalues have finite order. Let \(\mathcal E\) denote the \(A\)-classes with
\(d>0\). Require that every lift of every such element in \(C'x\) have \(h\)-th
power one.

Then \(\mathcal E\) indexes precisely the discrete lower extensions. For the
lift \(y\) above a class prescribe \(r_y(u)=y\). Conjugation on \(W_E\) and the
power relation \(y^h=r(u^h)=1\) give the extension, with the triple unchanged.
The extension stays bounded. Conversely aligning a restricted parameter leaves
exactly \(C'\) as change of frame. Lifts at the same position are
\(T\)-conjugate since \(1-g\) is an isogeny on \(T\), and a fixed torus of
positive dimension precludes discreteness. For \(C_g=Z_{C'}(y)\) each
centralizing component lifts by the same isogeny. Hence
\begin{equation}\label{pi:generation-1}
|C_g|=d(g)|Z_A(g)|,\qquad
\delta=\sum_{[g]\in\mathcal E}|C_g|^{-1}
=|A|^{-1}\sum_{g\in Ax,\ d(g)>0} d(g)^{-1}.
\end{equation}
Their lower semisimple parameters are distinct by bounded uniqueness. Conversely every
bounded completion restricting to the given \emph{semisimple parameter} restricts to
\(\eta\) up to conjugacy, by the same uniqueness upstairs. If \(H\) has roots,
no discrete lower extension exists. Indeed the image \(y\) of \(u\) would have
finite order, since its \(h\)-th power is one. The invariant Borel pair theorem
for finite-order automorphisms of a connected complex reductive group gives a
fixed nonzero sum of positive coroots. Put \(\mathcal E=\varnothing\) then.

\subsubsection{The two estimates to be used}\label{pi:generation-s3}

Write $B_{E,\sigma}$ for the twisted Euler--Poincaré pairing
(\S\ref{pi:elliptic-tests-s1}) on the traces of $\sigma$-stable tempered
representations with the upper semisimple parameter. We use \S\ref{pi:return-comparison}
in the following form.

\emph{Rank.} On any finite collection of lower semisimple parameters
restricting to $\theta_\eta$, count the independent stable
elliptic combinations of discrete series at each semisimple parameter.
Count at least one whenever a semisimple parameter has any discrete series.
The total is at most $\rank B_{E,\sigma}$. In particular this counts an
extra semisimple parameter even when the stable projection of a discrete
member needs properly induced terms.

\emph{Value.} In the toral case, for the stable discrete combinations \(X\) supported on the
extensions in \eqref{pi:generation-1},
\begin{equation}\label{pi:generation-2}
|\operatorname{Wh}_{F,\mathrm{av}}(X)|^2
\le \delta\,\|X\|^2 .
\end{equation}
Here the average over data has total mass one. For this estimate
one needs uniqueness of the generic member upstairs and the calculation for
proper Levi subgroups. When $T=1$ the orthonormality of discrete series suffices. For $T\ne1$ use
the discrete assertion in the inducing Levi, available by (ii).
Indeed \eqref{pi:filtered-induction-6} uses
\eqref{pi:filtered-induction-5} only there, so the calculation in
\S\ref{pi:generic-induction} applies on the proper inductions.

\subsubsection{The single-vector argument}\label{pi:generation-s4}

Fix a lower datum. On the discrete series of each extension
$g$ in \eqref{pi:generation-1} form the sum $w_g$ of \emph{all}
generic basis vectors. These are finite nonempty sums by
Theorems~\ref{pi:breaks} and~\ref{pi:central-descent-result1}. By
\cite[Theorem 4.1]{MT} the Whittaker space of each irreducible representation
has dimension zero or one, so the Whittaker functional for this datum is
pairing with $w_g$, even before uniqueness of the generic member is known.
Put $R_g=F_{k[C_g]}$ on classes. The
regular tensor identity $R_g^2=|C_g|R_g$ and rigidity make
$P_g=R_g/|C_g|$ an orthogonal projector. Put $v=\bigoplus_g P_gw_g$.

The point of summing all the generics is the identity
$\operatorname{Wh}_{F,\mathrm{av}}(v)=\|v\|^2$. Indeed the regular
sums are stable on the elliptic set, hence adjoint invariant by
injectivity. Thus one datum gives the average, and
$\sum_g(P_gw_g,w_g)=\sum_g\|P_gw_g\|^2$. Consequently
\begin{equation}\label{pi:generation-3}
 \delta\ \le\ \sum_g\frac{\|w_g\|^2}{|C_g|}
 \ \le\ \sum_g\frac{(R_g w_g,w_g)}{|C_g|}
 =\|v\|^2\ \le\ \sqrt \delta\,\|v\|.
\end{equation}
The middle inequality uses entrywise nonnegativity of $R_g-1$
from the trivial summand. The last uses \eqref{pi:generation-2}.
Equality throughout forces $w_g=p_g$ a single irreducible representation and
$[R_gp_g:p_g]=1$ for every $g$.

For any $C_g$-module $W$ the unit map
$W^{C_g}\to\Hom(p_g,F_Wp_g)$ is an isomorphism. Indeed the
trivial representation accounts for that one copy in the regular
sum, and $k[C_g]$ contains every irreducible $C_g$-module. By tensor adjunction
\[
 \Hom(F_U p_g,F_W p_g)=(U^\vee\otimes W)^{C_g}.
\]
Thus the translates by irreducible modules are distinct irreducible representations.
This conclusion precedes any upper bound on rank.

When $\rank B_{E,\sigma}\le|\mathcal E|$, the nonzero stable vectors $R_gp_g$
just constructed occupy all possible dimensions in the rank estimate.
For any discrete $X$ with the semisimple parameter of $g$ the stable vector
$R_g X$ is therefore proportional to $R_gp_g$. Its coefficient at $X$ is
positive, proving exhaustion. A discrete series with a further semisimple
parameter would cost another dimension. For an empty extension set the rank bound
alone suffices, also in the infinite-image case below.

\subsubsection{Starting at trivial inertia}\label{pi:generation-s5}

Work first over a split group with trivial commuting inertia. For each discrete
\(\Phi\) the commuting image is finite. Indeed a Frobenius power with trivial
diagram centralizing inertia is then in the finite simultaneous centralizer.
Pass to an unramified extension killing that Frobenius, sufficiently divisible
for \eqref{pi:generation-1} as detailed below. The upper connected centralizer
is toral, since the original parameter is a discrete extension. Apply
\emph{only} \eqref{pi:generation-2} and \eqref{pi:generation-3}, using the
uniqueness of the generic member upstairs (Corollary~\ref{pi:tame-depth-result2}) and the
calculation for proper Levi subgroups. Indeed the upper parameter has trivial
commuting Weil part and the original \(\SL_2\), and the corollary applies to its
unramified semisimple parameter even when the grading is nonzero. The value
estimate of \S\ref{pi:return-comparison-s2} allows extra nongeneric discrete
series upstairs. Thus for each discrete parameter we have already constructed
\(|\operatorname{Irr} C|\) distinct discrete series, by full faithfulness,
before any use of an upper rank bound.

We explain why this suffices. By \cite[\S2, pp.~8--9 (enhancements and
relevance), Theorem 5.1 and Lemmas 5.6--5.7]{piSolU} the total number of unipotent discrete series of this split
simply connected group is
\[
\sum_{\Phi\ {\rm unramified,\ discrete}/\widehat G}
|\operatorname{Irr} Z_{\widehat G}(\Phi)|.
\]
Only this cardinality is used. Here unipotent refers to a type from a cuspidal
unipotent representation of a finite reductive quotient. In the enhanced count the dual group of our group is
adjoint. The centralizer is first pulled back to the simply connected cover.
There is no dual central cocycle, and the relevance condition for \(b=1\) kills
precisely the kernel of that cover. Thus the enhancements in the count are the
irreducible representations displayed above. The sum is finite. There are finitely
many triples up to conjugacy. In their centralizers a Frobenius element with
finite stabilizer has an open conjugation orbit under the identity component,
hence there is at most one such orbit per component.

Every member already constructed is unipotent by the one-way implication in
\S\ref{pi:tame-depth}. The constructed lists are disjoint by bounded uniqueness
and their cardinalities attain the displayed total. Every other discrete series
at a semisimple parameter trivial on inertia would also be unipotent. This excludes both a
missing member at a discrete parameter and a discrete member at any of the
other parameters.

\subsubsection{Descent from a known upper parameter}\label{pi:generation-s6}

For the descent, suppose the two conclusions are known at \(\eta\) alone. For \(H=1\) every
upper tempered member is discrete. A trace datum is fixed under field
transport, so the unique generic member is \(\sigma\)-stable. For this field
transport use \S\ref{pi:filtered-induction-s6} with $M=G$ and no central
character to fix. By the open restriction in \S\ref{pi:monodromy-open}
this is transport of the action, giving the permutation by \(x\) of the
irreducible \(C'\)-modules. The number of \(x\)-stable ones is the number of
\(A\)-classes in \(Ax\) by the matrix-block proof of
twisted character orthogonality. This bounds the rank of \(B_{E,\sigma}\) by \(|\mathcal
E|\).

For \(H\ne1\) the upper assertion at \(\eta\) excludes a discrete series with
this semisimple parameter, so all its tempered members are summands of proper
inductions. By (i) in smaller rank the inducing discrete series have discrete
bounded parameters, whose images are conjugate to \(\eta\) by compatibility with
parabolic induction and Lemma~\ref{pi:unique-open}. In each inducing dual
Levi the connected fixed Levi center is a maximal torus of \(H\), after
aligning parameters. A larger torus containing it would centralize it, hence
belong to that same Levi and violate Levi discreteness. The Levi is recovered
as its centralizer in \(\widehat G\). Conjugacy of maximal tori in \(H\), followed by
standard placement, thus gives the entire list by association. For clarity
about rational positions, take a generic cocharacter of the fixed center
defining the parabolic, move into the closed dominant chamber and use
invariance of that chamber under the based action. Its image is fixed by the
based action since its orbit is fixed. For two such standard placements take a
rational vector in the first fixed center outside every root hyperplane not
containing that center, and its image under the transporting position in the
second. Their centralizers are the two Levi subgroups. Both vectors lie in the
fixed real apartment and are conjugate under the absolute Weyl group, so they
have the same dominant representative, which is reached from either of them by
the relative Weyl group. The resulting relative position carries one Levi
subgroup and its fixed center to the other. The residual absolute position
stabilizes the vector, hence belongs to the Weyl group of its Levi subgroup.

For \(H=T\) of positive dimension, formula \eqref{pi:generic-induction-5} now
gives the rank \(|\mathcal E|\). Generic uniqueness upstairs for each trace
datum follows also directly on the single inducing list by heredity and the
induction hypothesis for the proper Levi subgroup with that datum. If \(H\) has roots, use the rank-zero
lemma below (\S\ref{pi:generation-s8}). This proves the required upper rank estimates. The
single-vector argument applies to the whole finite-image descent. If a
positive-dimensional torus central in \(C'\) is fixed pointwise by \(x\), every
lift fixes it. The same lemma and the augmented rank bound
therefore exclude a lower discrete series, with no power hypothesis or norm
condition.

\subsubsection{Well-founded order}\label{pi:generation-s7}

The following choice verifies the two power requirements, including in wild
characteristic. At fixed absolute rank \(m\), induct over all local fields on
the order of the image \(\Delta\) of inertia in the commuting image,
\emph{including} the based action. If \(\Delta=1\), first use the preceding split result when split, then a
sufficiently divisible unramified extension to split any remaining diagram and
descend.

For finite commuting image \(D_0\) use the integer
\[
c= |D_0|\operatorname{lcm}(1,\ldots,2^m)
\prod_{\Delta'\le \Delta} |\pi_0 Z_{\widehat G}(\Delta',\gamma)|.
\]
For an upper image \(\Delta'\) and \(g\) elliptic, any lift \(y\in C'x\) has
\(y^{|D_0||A|}\in T\), fixed by \(g\). This fixed group has order \(d(g)\le
2^m\) by the isogeny calculation and the absolute values of the eigenvalues.
Thus \(c\) kills all these lifts as well as \(x\).

If \(\Delta\ne 1\), take \(n\) a multiple of \(c\). Choose an unramified \(K/F\) of
degree divisible by \(c\), killing a chosen Frobenius value, with residue field
containing \(\mu_{n_{p'}}\), where \(p\) is the field characteristic and
\(n_{p'}\) is the prime-to-\(p\) part. Both are possible by increasing the
degree. The inertia image over \(K\) is \(\Delta\), a finite solvable group by the
structure of inertia. Choose a prime cyclic quotient. Its character on \(W_K\)
is zero on the chosen Frobenius power. It lifts to a character of order \(n\),
surjective on inertia and zero on that power:

\begin{itemize}
\item For
each prime different from \(p\) dividing \(n\), tame inertia modulo the
indicated prime power is cyclic and Frobenius acts trivially there. On the
chosen prime, if tame, lift the prescribed generator of the character group mod
that prime. On any other tame prime choose a generator.
\item For a
\(p\)-part, the degree-two obstruction with trivial \(\mathbb Z/p\)
coefficients vanishes by the Artin--Schreier sequence and the normal basis
theorem on the additive group. Lift one power at a time, starting with the
prescribed character if the chosen prime is \(p\), otherwise with a ramified
Artin--Schreier character, for instance from a simple pole. An unramified
adjustment kills the Frobenius value while preserving the original reduction.
An inertia image nonzero mod \(p\) generates the entire cyclic \(p\)-group.
\end{itemize}

Finite Weil characters here extend to the absolute Galois group. The joint
quotient cuts out a totally ramified cyclic \(E/K\). Its kernel kills the
selected prime quotient, so the new image is a \emph{proper} subgroup of \(\Delta\).
The induction hypothesis applies over \(E\). For \(E/K\) the commuting inertia
image upstairs is a subgroup of \(\Delta\), and for \(K/F\) it is \(\Delta\)
itself, so \(c\) meets both power requirements at each step. In the first
application of \S\ref{pi:generation-s6}, to \(E/K\), the only upper parameter
is \(\Phi|_E\); the rank bound counts all lower extensions together and proves
the assertion in particular at \(\Phi|_K\). For \(K/F\) we apply
\S\ref{pi:generation-s6} at this single upper parameter \(\Phi|_K\), whose
inertia order is still \(|\Delta|\).

If the commuting image is infinite, take \(K/F\) unramified such that the
Frobenius power \(t\) has trivial diagram, centralizes inertia and generates a
positive-dimensional connected torus densely for the Zariski topology. This is
possible by semisimplicity, finite inertia and removal of the component group
by powering. For \(\Delta\ne1\) take just a prime cyclic quotient of the inertia
image, prescribing zero on that Frobenius power. Since \(t\) centralizes
inertia this defines a character on \(W_K\). Over the totally ramified field
\(E\) so obtained the inertia order drops and \(t\) remains in the image. Its
closure torus is central in the simultaneous centralizer and fixed pointwise by
the generator of \({\rm Gal}(E/K)\). Descend by rank zero. For \(\Delta=1\) use
the split result at \(K\). In either case the same torus is fixed by the
Frobenius generator of \({\rm Gal}(K/F)\), giving the final descent. Trivial steps can be omitted.

\subsubsection{The remaining orbits have rank zero}\label{pi:generation-s8}

Write \(\sigma\) for
the automorphism of the field transport, permuting a fixed set of simple roots.
Take a \(\sigma\)-stable orbit \((M,\tau)\) of unitary discrete induction data,
and let \(W_\tau\) be its (untwisted) Weyl stabilizer. Use the real split central apartment of \(M\)
modulo that of the ambient group. Let \(W^0_\tau\) be the normal subgroup
generated by the Plancherel reflections. We use two facts of \S\ref{pi:chambers-s1}.

\begin{itemize}
\item Unitary
inductions of discrete data are semisimple of finite length. Associated unitary
inductions are isomorphic. The commuting algebra has dimension
\(|W_\tau|/|W^0_\tau|\), also within intermediate Levis, with the same rank-one
reflection criterion for a rank-one subgroup lying in the intermediate Levi.
\item The
twisted positions \(W_\tau y\) act on the apartment, preserving the
reflection arrangement, where \(y\) corrects the transported inducing datum. As
based-field Weyl positions they generate a finite extension of \(W_\tau\).
\end{itemize}

If \(W^0_\tau\ne1\), \emph{every \(\sigma\)-stable irreducible representation in this orbit is itself
induced from a \(\sigma\)-stable irreducible representation of a proper field-stable Levi}, and its field
operator is induced up to scalar. The same holds if a nonzero direction in the
apartment is fixed by all untwisted and twisted positions. Only a vector fixed
by the chamber stabilizer and by one chamber-preserving twisted position is
really required.

To prove this choose a chamber for \(W^0_\tau\). Since the reflection group is
simply transitive on its chambers, the subgroup \(R\subset W_\tau\) preserving
the chamber has order \(|W_\tau|/|W^0_\tau|\), and we can correct \(y\) by this
reflection group to preserve the chamber as well. If the reflection system is
nonempty, average a rational interior vector under the finite group generated
by \(R\) and this corrected twisted position. Strict positivity of all defining
inequalities survives averaging, so the resulting rational vector \(v\) is
nonzero. If the reflection system is empty, use the common fixed direction,
rational by the lattice action. The apartment can be written either in twisting
or cocharacter coordinates using an invariant rational metric and removing the
ambient split center.

Move \(v\) into the closed dominant chamber of the ambient group, transporting
the inducing data. Its image is fixed by \(\sigma\) alone by uniqueness of the
dominant representative. Its centralizer \(L\) is a proper standard
field-stable Levi containing the transported \(M\). Any untwisted relative
position fixing \(v\) is realized in \(L\), since a representative fixing the
cocharacter belongs to its centralizer. The same applies to the Weyl part of
the corrected twisted position, \emph{after} the change of model, since \(\sigma\) fixes
\(v\). In particular \(J_L=i_M^L\tau\) is \(\sigma\)-stable up to association in \(L\). The
stabilizer in \(L\) contains \(R\). It has no Plancherel reflections if \(v\)
is interior for their chamber, since each such reflection would fix \(v\). The
same is automatic if the original reflection group is trivial. Therefore
\[
\dim\operatorname{End}_L(J_L)\ \ge\ |R|
=\dim\operatorname{End}_G(i_L^G J_L).
\]
Choose the inducing model in stages through the field-stable standard parabolic
of \(L\). Induction is faithful on endomorphisms, so the displayed inequality
is equality and that algebra map is an isomorphism. Consequently each irreducible
summand of \(J_L\) induces irreducibly, distinct ones give distinct irreducible representations,
and they exhaust the orbit. This follows by cutting by primitive idempotents
and using semisimplicity. The bijection respects field transport by
functoriality, hence a \(\sigma\)-stable irreducible representation comes from a
\(\sigma\)-stable irreducible representation of a Levi subgroup.
Schur's lemma compares its chosen field operator with the induced one. This
proves the assertion.

For the first vanishing it is enough that each inducing orbit have a \emph{single}
Plancherel reflection when \(H\) has roots. The rank-one criterion is
Proposition~\ref{pi:plancherel-prop}(ii), proved by taking a relative wall
supporting a root of \(H\). Only the Plancherel divisor for this discrete datum is needed.
Suppose now that a central torus of \(C'\) is fixed pointwise by \(x\); this
is the case for the Zariski closure of the Frobenius power in
\S\ref{pi:generation-s7}, a central torus of the whole group \(C'\). By the
argument with Levi isomorphisms and field transport in
\S\ref{pi:chambers-s1}, a stabilizing position preserves the inducing
parameter up to conjugacy in the Levi subgroup. Correcting by that
conjugation gives an element of \(C'\), respectively of \(C'x\) for a twisted
position, and these elements fix the given torus pointwise. The correction
acts trivially on the connected fixed center of the Levi subgroup, which
contains that torus, so all positions fix its directions. This gives the
second vanishing.

In both cases the rank of \(B_{E,\sigma}\) is zero, since properly induced
traces lie in its radical, by the \hyperref[pi:proper-radical]{computation of the
proper induction radical} in \S\ref{pi:elliptic-tests-s2}. This proves
the vanishing used above. The nonsingular case with no common
direction is exactly where \eqref{pi:generic-induction-5} was needed.

\subsubsection{Closing the rank induction}\label{pi:generation-s9}

We have proved Theorem~\ref{pi:generation-result1} at the given rank.
For a general quasi-split reductive group of this rank, take the simply
connected cover of the derived group. Its factors are products of
restrictions of scalars of the groups just treated or of groups of smaller
rank. The smooth restriction of a discrete series is a sum of discrete series
(Lemma~\ref{pi:central-descent-result3}). Complete the semisimple parameter of
the original discrete series by
Proposition~\ref{pi:discrete-globalization-result2}. By \cite[Theorem
I.9.6(v)--(vii)]{iiaFS} and Lemma~\ref{pi:unique-open}, projection and
evaluation on each factor field give exactly the bounded completions on the
cover; the theorem just proved forces their centralizers to be finite, and
the Lie algebra of the projected centralizer is the invariant derived summand
of the original one. This proves (i).

For (ii), start instead with a bounded discrete parameter. Its projection has
finite centralizer, by the same Lie algebra calculation. Use
\eqref{pi:regular-restriction}, including products and restriction of scalars
as in \S\ref{pi:central-period-s6}. On the cover the regular matrix is the
outer product of the dimensions of the enhancements, by the equivalence just
proved. For every other generic member its diagonal entry is one, by the same
theorem with that datum, since the regular action itself does not involve the
datum. These verify the hypotheses of
Theorem~\ref{pi:central-descent-result2}, which gives the equivalence for the
discrete series on \emph{all basic classes}, with uniqueness of the generic
member on the quasi-split form. A tempered member with this semisimple
parameter on a basic form is discrete, by bounded uniqueness and the
fixed-center obstruction to a proper Levi subgroup. This proves (ii) at this
rank and closes the induction.

\subsubsection{Stable vanishing at a nondiscrete parameter}\label{pi:generation-s10}

\begin{corollary}[Stable vanishing]\label{pi:generation-vanishing}
On the quasi-split simply connected absolutely simple group, every tempered
trace at a bounded nondiscrete completion has zero stable regular elliptic
mean.
\end{corollary}

\begin{proof}
The rank bound of \S\ref{pi:return-comparison-s1} counts one dimension for each
lower semisimple parameter carrying a trace with nonzero mean. Apply just one divisible
unramified step as above, also for the split initial case, now using the proved
theorem over the upper field. For finite commuting image take a degree killing
the chosen Frobenius value and all the required lift powers, by the integer in
the induction proof (\S\ref{pi:generation-s7}). If the upper connected
centralizer has roots the rank is zero. Otherwise the upper rank is the number
of elliptic classes in the coset \(Ax\), and each gives a distinct lower
\emph{discrete} completion, with a nonzero stable regular sum. These already use the full
rank, and none has the specified lower semisimple parameter. For infinite commuting image
use the positive-dimensional torus fixed by \(x\) in the proof above,
giving zero rank.
\end{proof}

This second application of the rank bound uses the classification over the
upper field.
\space
\subsection{Discrete series of inner forms}\label{pi:inner-support}

\begin{theorem}\label{pi:inner-support-result1}
For any connected reductive group over a local function field, the bounded
completion of the semisimple parameter of a unitary discrete series modulo
center is discrete modulo the fixed dual center. Consequently among tempered
irreducible representations the two discreteness conditions are equivalent. The same holds for a
common real character twist of these assertions.
\end{theorem}

We pass from \S\ref{pi:generation} to inner forms by detecting a nonzero stable
elliptic mean on the quasi-split group.

\subsubsection{A comparison on two inner forms}\label{pi:inner-support-s1}

Let \(J\) here denote a simply connected absolutely simple group over \(F\),
and \(G\) its quasi-split inner form, with the given inner identification.

\begin{proposition}\label{pi:inner-support-prop}
For any compactly supported smooth function \(b_0\) on \(J(F)\) with a nonzero
stable regular elliptic sum there are finite combinations of traces
\(\Theta_J,\Theta_G\) on the two forms such that
\begin{equation}\label{pi:inner-support-1}
\Theta_J(b_0)\ne0,\qquad
\Theta_J(b)=\Theta_G(a)\quad\text{for matching functions \(b\), \(a\)}.
\end{equation}
Here matching means equality of stable regular orbital sums, on the common
regular invariant space, extended by zero on absent fibers. The traces in
\(\Theta_J\) and \(\Theta_G\) have a common semisimple parameter whenever nonzero. On
regular elliptic invariants both are stable and have the same values.
\end{proposition}

We
specify the modifications to the proof of the cyclic comparison
(\S\ref{pi:cyclic-pairs}), since a naive substitution of a field extension by
an inner twist does not compare the rational orbits. We keep its notation; in particular
\(\Sigma\) is the finite set of places at which the local functions are
prescribed (\S\ref{pi:cyclic-pairs-s2}).

\paragraph{Rationality without separability of the center.}

Let \(F\) be a local or global function field. A strongly regular invariant with a
geometric point rational as an invariant has a representative in the
quasi-split form by the rationality statement in regular orbits
(\S\ref{pi:cyclic-pairs-s1}). Write \(T\subset G\) for its centralizer,
\(Z=Z(G)\), and let \(\xi\in H^1(F,G_{\rm ad})\) be the class of the form. An
inner representative exists exactly when \(\xi\) comes from \(H^1(F,T/Z)\), by
conjugating the representative and descending the transporter. The descended
centralizer is again \(T\). The transporter calculation uses the smooth
stabilizer \(T/Z\) for the action of the adjoint group on the orbit, as follows
also by faithfully flat descent from the action of \(G\).

Form the smooth central extension
\[
1\longrightarrow T\longrightarrow
Q=(G\times T)/\{(z,z):z\in Z\}
\longrightarrow G_{\rm ad}\longrightarrow1 ,
\]
where the kernel is the second factor. All groups here are smooth, including
the quotient by the possibly inseparable central subgroup, since the map to
\(G_{\rm ad}\) is a torsor under a smooth torus. The obstruction to lifting
\(\xi\) to \(Q\) is in \(H^2(F,T)\), by taking the defects of separable lifts.
This is also the obstruction to an inner representative. Indeed \(Q\to T/Z\)
has kernel \(G\) and section \(tZ\mapsto[(t,t)]\) by faithfully flat descent.
Its first cohomology is exhausted by the section, because each fiber is covered
by the first cohomology of an inner twist of \(G\), which is trivial by simply
connected vanishing over local and global function fields. The composite of the
section with projection to \(G_{\rm ad}\) is the desired inclusion.

Locally \(H^2(F,T)=0\) for an elliptic torus by Tate duality. Globally, if the
invariant is realized locally everywhere and the torus is elliptic at one place
\(c\), the obstruction vanishes by \(\ker_{\mathrm{loc}} H^2(F,T)=0\) as proved in the projected
comparison (\S\ref{pi:cyclic-pairs-s2}), using \cite[Theorems 5.2,
5.10 and (45)]{piDHt}. Thus there is a global inner representative. After
choosing rational representatives the classes on either form are torsors for
\(H^1(F,T)\), by the same simply connected vanishing. In particular the
localization multiplicities away from \(c\) coincide. The local density is the
same on the two forms, since inner transport identifies the invariant
coordinate and the torus and preserves the determinant on the root spaces. Use
compatible torus measures, in particular probability for elliptic local tori.
Ambient measures in the orbital integrals are the ones used in the
corresponding trace.

\paragraph{The two projections.}

Globalize \(J\) over \(K\) with completion \(F\), as in the finite-fiber
calculation (\S\ref{pi:finite-fibres}), by \cite[Lemma 3.2 and proof]{piGL}.
Use its quasi-split inner form with pinning field \(D\). Fix the local based
identification, transporting by the resulting diagram isomorphism if needed.
Away from the finite exceptional set the two integral models are identified by
an inner isomorphism, since the unramified adjoint torsor is trivial by Lang
and smooth lifting.

Choose the initial invariant by weak approximation on the \emph{quasi-split}
group. At \(v\) prescribe a small open of the invariant witnessing nonvanishing
for \(b_0\). At every other exceptional place choose a regular point on the
inner form and prescribe a small open from its invariant. Such points exist by
density for smooth connected groups over the local fields, and the invariant
map is submersive on the strongly regular locus. The quasi-split points exist
by rationality. At good split places impose the Weyl-class, ramified reflection
and shrinking-place conditions of the construction before the Coxeter place
(\S\ref{pi:cyclic-pairs-s3}), now with no field product. All reflection places
lie outside \(\Sigma\). Weak approximation, allowing additional poles to be added
to \(\Sigma\), works
by the rational big cell there. The torus is elliptic at a Weyl-class place
carrying a Coxeter class, and the invariant is soluble on the inner form
locally everywhere. The preceding obstruction argument thus supplies the
rational inner point as well.

At exceptional places other than \(v\), and at the other places of \(\Sigma\),
use small matching regular functions with nonzero orbital sums, working on a common open in
the two submersions. The initial function on the inner form at \(v\) is \(b_0\). At good places
use the same characteristic functions. At the shrinking place isolate the one rational invariant.
The remainder of the construction of the split Coxeter place \(c\) and its
proof of density in the same argument (\S\ref{pi:cyclic-pairs}) apply on the
inner side without change: over \(D\) the torus realizes every Weyl class in
prescribed lifts, the reflection places outside \(\Sigma\) exclude intersection with extensions
of bounded degree and ramification, and \(c\) is split and good for the inner
identification. The wild bounds at fixed levels there are the bounds for the
Fargues--Scholze parameters of the given form. The local Coxeter computation takes place on a split group.
Invariant-image containment in the unit image at \(c\) preserves the isolation.
Insert the same Coxeter function (\S\ref{pi:coxeter-test}) on both sides.

For matching functions at \(v\), with all other fixed factors and common spherical
insertions at good split places, both cuspidal traces are equal. Indeed every
contributing invariant is regular elliptic at \(c\), and hence its localization
multiplicity off \(c\), its torus volume and its orbit sum are as in the
geometric equality (\S\ref{pi:cyclic-pairs-s2}). If soluble everywhere, the
invariant has a rational representative on each form by the preceding argument. Failure
of local solubility on one side at any place away from \(c\) forces the
matching sum on the other to vanish there. At \(c\) the individual orbital
integrals are constant on the rational classes. This proves equality, including for functions
with singular support. For the initial inner trace alone, the one isolated
invariant has nonzero contribution by that same formula, with all specified
factors nonzero.

Choose a Hecke eigensystem on the inner form that contributes, whose Langlands
parameter has dense image over \(D\). Interpolation at split good places compares
its contribution on the two forms with the same global Langlands parameter, by the projection proof
(\S\ref{pi:cyclic-pairs-s2}) using the common adjoint dual. The fixed semisimple parameter at \(v\) and finite length as \(v\)-level
varies follow by local-global compatibility and finite fibers
(\S\ref{pi:finite-fibres}), valid for the inner form. This gives
\eqref{pi:inner-support-1}. Varying the regular functions on individual elliptic
rational classes gives the character comparison by the local density and the cellular
trace (\S\ref{pi:elliptic-tests-s1}). This proves
Proposition~\ref{pi:inner-support-prop}.

\subsubsection{The discrete converse}\label{pi:inner-support-s2}

We now prove Theorem~\ref{pi:inner-support-result1}. Let \(\pi\) be a discrete
series of \(J(F)\). Its Euler--Poincaré function \(e_\pi\) has nonzero stable
regular elliptic sum, by Proposition~\ref{pi:elliptic-visibility}. Apply
Proposition~\ref{pi:inner-support-prop} with this \(b_0=e_\pi\). Subtract the properly induced
standard modules in \(\Theta_J\), obtaining a tempered combination \(X_J\) with the same
semisimple parameter when nonzero, with unchanged elliptic character and
Euler--Poincaré pairings. Here one uses only the Langlands classification and parabolic
compatibility: take the standard triangular expansion, whose other terms are
properly induced, and use \cite[\S7, Lemma 7.1 and Proposition 7.2]{piOS1} and
the flag character argument in standard subtraction (\S\ref{pi:cyclic-pairs}).
Thus \(B_J(\pi,X_J)\ne0\), where \(B_J\) is the Euler--Poincaré pairing of
\(J(F)\) (\S\ref{pi:elliptic-tests-s1}), which forces \(X_J\) to have the semisimple parameter
of \(\pi\), by tempered orthogonality.

The elliptic character of \(\Theta_J\) cannot be identically zero. Otherwise
\emph{its own Euler--Poincaré function matches zero} on \(G\), by the orbital calculation
(\S\ref{pi:elliptic-tests}). Equation \eqref{pi:inner-support-1} applied to
that function would give \(B_J(\Theta_J,\Theta_J)=0\), contradicting the nonzero pairing with
\(\pi\), by positive semidefiniteness of \(B_J\). The quasi-split \(\Theta_G\)
consequently has a nonzero stable elliptic character with the same semisimple
parameter.
Subtract its proper standards as well. If the bounded completion of \(\pi\)
were nondiscrete, the unchanged nonzero stable mean would contradict
Corollary~\ref{pi:generation-vanishing}.

For a general connected reductive group use
\hyperref[pi:central-descent-s1]{smooth restriction to the simply connected
derived cover of the given form}. Each constituent is discrete on this cover
and has the projected semisimple parameter by \cite[Theorem I.9.6 and \S~IX.6]{iiaFS}. Pass
to the absolutely simple factors over their component fields by restriction of
scalars. A discrete irreducible on a product is the tensor of discrete
irreducibles by the product decomposition of admissible irreducible representations and the matrix
coefficient criterion. The simply connected result applies to each. In the dual
group the Lie algebra of the projected simultaneous centralizer is precisely
the derived summand of that of the initial simultaneous centralizer by the
invariant splitting into central and derived Lie algebras. Thus the original
completion is discrete modulo the fixed center. The converse on the tempered
list was already proved by the proper Levi obstruction in
\S\ref{pi:generation-s9}. Real character twists act on the two sides by
corresponding central characters, so the essentially tempered assertion
follows. This proves Theorem~\ref{pi:inner-support-result1}.
\space
\subsection{All tempered representations}\label{pi:bounded-finish}

\subsubsection{Association classes on a given form}\label{pi:inner-support-s3}

We finish the proof of Theorem~\ref{pi:bounded-translation}.
Every tempered member has a bounded completion by
Proposition~\ref{pi:discrete-globalization-result2}, unique by
Lemma~\ref{pi:unique-open}. Fix that
completion, put $H=C^\circ$, and take the minimal Levi of
Lemma~\ref{pi:weight}. Its unique reduction $c$, when it exists,
has character trivial on $T_d$. Consequently the enhancements in $M$ over
$c$ are exactly the weight $b$ representations of $B_0=C_M/T_d$ in
\eqref{pi:chambers-1}.

If two rational standard placements of the minimal dual Levi and its discrete
parameter are conjugate in \(\widehat G\), the position transporting their fixed
connected centers can be realized by a rational based transporter on the
quasi-split group. Indeed after a Levi adjustment the conjugator carries a
maximal torus and positive Levi system to their standard counterparts. Its Weyl
position is fixed by the diagram action: the two parameters identify the
Weil homomorphisms up to elements in the respective Levis, and the positive representative
in the position is unique. The pinned lift is rational as in chambers
(\S\ref{pi:chambers-s1}). This transporter preserves the extension rule for
\(b\), hence carries \(c\) to the unique corresponding class. It is also
realized between the two reductions on \(G_b\): conjugate the first
representative by the pinned lift, then use an element of the target Levi over
\(\breve F\) giving the required \(\sigma\)-conjugacy there. Composing with the
reductions to \(\dot b\) gives a \(\dot b\sigma\)-fixed transporter. Its inner
adjustment does not change the based position.

Now take any tempered member on \(G_b\) with completion \(\Phi\). Present it in
a unitary discrete induction, allowing induction from the whole group. By
Theorem~\ref{pi:inner-support-result1} its inducing parameter is discrete in that Levi. Its image is
\(\Phi\), by compatibility of the Fargues--Scholze assignment with parabolic
induction and uniqueness of the bounded completion. The
connected fixed dual Levi center becomes a maximal torus of \(H\) after
alignment: a larger torus containing it would be in its centralizer, the same
dual Levi, contrary to discreteness there. Thus the inducing parameter and Levi
can be brought to the specified ones by conjugacy of maximal tori in \(H\) and
the transporter just proved. Here we apply the unitary discrete-support theorem
of \S\ref{pi:generation-s1} to the given inner form. This gives
necessity of relevance. Conversely for the unique relevant class the discrete
classification in generation (\S\ref{pi:generation-s9}) on \(M_c\) supplies all
the discrete inducing members, and their inductions are tempered of the stated
parameter. Associated parabolics give isomorphic inductions at unitary data by
the character and semisimplicity argument in chambers (\S\ref{pi:chambers}).

For a discrete parameter use Theorem~\ref{pi:central-descent-result2} at the
fixed central character, now available by \S\ref{pi:generation-s9}. For a
proper minimal Levi subgroup the inductions just identified exhaust the
tempered representations with this semisimple parameter. Conversely, every
irreducible representation $W$ of $B_\Phi$ of weight $-b$ occurs in
$\Ind_{B_0}^{B_\Phi}V$ for some constituent $V$ of $W|_{B_0}$, by Frobenius
reciprocity, and the pullback of $V$ to $C_M$ has weight $-c$. Thus
\eqref{pi:chambers-2} realizes every such translate in one of these
inductions, and every summand of each induction lies in the image of
Proposition~\ref{pi:chambers-prop}. The Hom calculation on
the generic summand on the quasi-split form in \S\ref{pi:chambers-s2} proves the
required orthogonality also in this case. By
\S\ref{pi:monodromy-open-s4} the operation on the inducing
discrete member is the relative one, with fixed central character. The equivalence on the
induced list thus uses exactly \eqref{pi:bounded}. The discrete
criterion is Theorem~\ref{pi:inner-support-result1}.

It remains to prove the last assertion of
Theorem~\ref{pi:bounded-translation}(iii): for the trivial representation
of $B_\Phi$ the unit of the localization is an isomorphism. In the discrete
case this is the unit of Theorem~\ref{pi:central-period-result1}(i), by the
comparison of $L$ with the localizations to the orbit in
\S\ref{pi:monodromy-open-s2}. In the case of a proper Levi subgroup, apply
\eqref{pi:filtered-induction-1}, together with its unit, to the discrete
inducing member. After basic restriction the unit on the Levi subgroup is
an isomorphism, so the induced unit is an isomorphism, by the comparison
with basic induction in \S\ref{pi:filtered-induction-s4}. By naturality the
same holds on the generic direct summand of \S\ref{pi:chambers-s2}, which
Proposition~\ref{pi:weights-and-seeds-result1} identifies with
\eqref{pi:seed}.

\subsubsection{Identification of the generic member}%
\label{pi:weights-and-seeds-s4}

\begin{proposition}\label{pi:weights-and-seeds-result1}
On the quasi-split group, for the fixed Whittaker datum every
semisimple parameter has just one generic irreducible representation. If the semisimple parameter has
a bounded completion, this irreducible representation is the tempered member used above.
\end{proposition}
\begin{proof}
First, a generic supercuspidal has elliptic semisimple Weil parameter. Indeed
it is unitary after a real unramified twist and has discrete \(L\)-parameter by
the quasi-split converse (\S\ref{pi:generation-s9}). If its Deligne
homomorphism were nontrivial, Proposition~\ref{pi:plancherel-prop}(i) and
occurrence (Theorem~\ref{pi:central-descent-result1}) would
provide a generic discrete series of the same semisimple parameter with proper
supercuspidal support. The uniqueness already proved at this discrete parameter
excludes that. A discrete \(L\)-parameter with trivial Deligne homomorphism is
precisely an elliptic semisimple parameter. Conversely every elliptic
semisimple parameter occurs on a generic supercuspidal, by
Theorem~\ref{pi:central-descent-result1}(i). After a real central twist the
parameter is bounded and discrete with trivial triple, and uniqueness for the
prescribed datum follows from Theorem~\ref{pi:central-descent-result2}(i),
whose hypotheses have been verified in \S\ref{pi:generation-s9}; twisting back
preserves the Whittaker functional. The twist exists: a Frobenius power with
trivial diagram centralizing inertia lies in the simultaneous centralizer, so a
further power is central at an elliptic semisimple parameter. Commuting with
the Weil image, this power lies in the Weil-fixed center, and the logarithms of
its absolute values, divided by the exponent, give the real unramified central
direction of the twist.

For arbitrary \(\theta\), any generic irreducible representation has a generic supercuspidal
support by exact Whittaker heredity, using the restricted datum. The projected
Levi semisimple parameter is elliptic there by the preceding paragraph. Every such
placement is obtained by centralizing a maximal torus of \(Z_{\widehat G}(\theta)^\circ\).
Indeed the fixed connected center of an elliptic placement is such a maximal
torus by maximality as in Lemma~\ref{pi:weight},
applied to the Weil part with trivial triple. Conversely,
such a maximal torus gives an elliptic placement, hence has a
generic supercuspidal by the previous paragraph. Thus the
placements exist and are associated by the rational based
transporter of \S\ref{pi:inner-support-s3}, preserving the
restricted datum by \S\ref{pi:chambers-s1}. The unique generic supercuspidals are
transported to one another. The normalized inductions have the same
semisimplification: compare generic unramified twists by rational standard
integrals, then specialize characters in the compact model. For the generic
invertibility here one can start by twisting to a regular unitary supercuspidal
and use \cite[IV.2.2]{Wal}. The induction from this support has total Whittaker
multiplicity one, by \cite[Theorems 4.1 and 4.5]{MT}, proving uniqueness and
existence. Evaluation at $1$ identifies the multiplicity of each irreducible
representation with this semisimple parameter in the socle of \eqref{pi:seed}
with the dimension of its Whittaker space. So the socle is the unique generic
irreducible representation, with multiplicity one. If a bounded completion
exists, the generic discrete member, or the generic summand of its
unitary induction, supplies such an irreducible representation.
\end{proof}
This completes the proof of Theorem~\ref{pi:bounded-translation}, and hence of
the basic correspondence.
\space

\section{Rigid inner twists}\label{pi:rigid-section}

The basic case is now complete. This section proves
Theorem~\ref{pi:ordinary}(vii) and Corollary~\ref{pi:inverse} for a rigid
inner twist $x$. A rigid inner twist cannot be handled by merely
relabeling a packet on the quasi-split form: one must control restriction
of smooth representations along central isogenies, and the finite
correction on the dual side. Section~\ref{pi:central-branching} compares
regular kernels along maps with central kernel, Section~\ref{pi:rigid-weights}
identifies the enhancements for rigid inner twists, and
Section~\ref{pi:rigid-kernels} constructs the regular kernel $\cK_{\Phi,x}$
through a suitable enlargement of $G$ with torus center. The last subsection
compares, for a supercuspidal parameter, the regular kernel with the action on
the Whittaker sheaf of the point of the parameter
(Proposition~\ref{pi:whittaker-point}).

\subsection{Central isogenies and restriction}\label{pi:central-branching}\label{pi:branching}

Let \(f:G_1\to G_2\) induce an isomorphism of adjoint groups. Align the based
data and Whittaker characters on the common radical. Use a basic object
\(b_1\), its pushforward \(b_2\), and the corresponding inner identifications.
Write \(s:\widehat G_2\to \widehat G_1\) for the dual map, also on the based extensions, and
\(f^*\) for smooth restriction from an inner form of \(G_2\) to the
corresponding inner form of \(G_1\). Take an
\(L\)-parameter \(\Phi_2\) on group two with its image \(\Phi_1\) on group one,
and write \(B_i=B_{\Phi_i}\) for the quotients of \eqref{pi:notation}.
The maps of centralizers induce \(s_B:B_2\to B_1\).

\begin{theorem}\label{pi:central-branching-thm}
As \(G_{1,b_1}(F)\times B_2\)-modules,
\begin{equation}\label{pi:central-branching-1}
(1\times s_B)^*\mathcal K_{1,\Phi_1,b_1}
\simeq(f^*\times1)\mathcal K_{2,\Phi_2,b_2},
\end{equation}
for \(L\)-parameters with arbitrary real part.
\end{theorem}
The map \(f\) need not be surjective or open on local points, its kernel need
not be smooth, and the two component groups may differ.

\subsubsection{Smooth restriction}\label{pi:central-branching-s1}

The restriction of each irreducible smooth representation is semisimple of
finite length.
Indeed its further restriction to the simply connected derived cover has finite
length by Lemma~\ref{pi:central-descent-result3} on the given
form. Every \(G_{1,b_1}(F)\)-submodule is a submodule for that cover. Moreover
the image of the homomorphism on points is normal, since adjoint conjugation by
a group-two element is defined in group one by the common adjoint
identification and the map is equivariant. Thus the socle is group-two stable,
hence is the entire representation.

Corresponding unipotent radicals are isomorphic. Parabolics are carried through
the adjoint identification and rational flags are homogeneous under either
group of points. Hence restriction commutes with normalized induction: restrict
sections of the induced bundles on the same flag, with the same pulled back isotropy action. The flag
isomorphism is over the field, and orbit maps admit local continuous sections
by smoothness of the parabolics. Thus this statement on smooth functions uses
no openness of the group image. Jacquet modules commute by the radical
identification and equality of moduli. Temperedness is preserved by the Jacquet
inequalities. The central character stays unitary, and modulo central
directions the contracting cones correspond under a lattice map of full rank,
since the maps on simply connected covers are isomorphisms. The same argument
applies to the strict inequalities. The projected semisimple parameter is the one for every
constituent, by the compatibility of the Fargues--Scholze assignment with
central isogenies \cite[Theorem IX.6.1 and its proof]{iiaFS}, equivalently by the endpoint comparison below on invariant
functions. For a tempered input this specifies the projected bounded full
parameter by uniqueness.

\subsubsection{Comparison of the spectral actions}\label{pi:central-branching-s2}

Suppose first \(\Phi_2\) bounded. For a \(B_1\)-module \(W\) connecting
compatible input and output degrees and any finite tempered sum \(X\) at the
given semisimple parameter on group two, one has
\begin{equation}\label{pi:central-branching-2}
F^1_W f^*X\simeq f^* F^2_{s_B^*W}X .
\end{equation}
Each restriction in this formula is at its own endpoint. We verify the action
on the whole open.

For ambient bundles use the endpoint calculation \eqref{pi:central-period-4},
before localization. It uses the Hecke base change at the \emph{output}, and
compares polynomial matrices on tensor words with no basic condition on the
intermediate modifications. The section \(w\) of
\eqref{pi:monodromy-open-1} defining the open set can be formed with the same adjoint representation
and the same Frobenius power and tame element. One may omit the central Lie
summands: only the nonzero weights enter the exterior cuts, and the zero
summands contribute nothing to those cuts. The centralizers have identical
invariant derived Lie directions. Thus the two eigenlines, the section \(w\) and the
powers of its line agree on pullback. The Frobenius variation map there takes \(x\) to
\(s(x)\), since it multiplies the Frobenius value on the left and leaves
inertia unchanged. This verifies compatibility at every invariant order,
including the commuting unipotent directions. The projected maximal ideal maps
into the original one.

Apply the endpoint comparison at every line power and pass to the telescope,
which commutes with smooth restriction and cohomology. For the projector
presenting \(W\) and the maps between such projectors use the fraction argument of the all-orders
presentation (\S\ref{pi:monodromy-open-s3}). Numerators are compared as
polynomial matrices at the required order, denominators are transitions. Take
the presenting bundles homogeneous at the indicated fixed central weight by
projection to that weight. Thus each required comparison uses exactly one input
component at a specified output. Pulling these matrices back gives the same
open bundle and maps as \(s_B^*\) by the variation formula. Pass to the images
and use concentration in degree zero on the two tempered lists. This proves
\eqref{pi:central-branching-2}. The same proof works on finite tempered
extensions.

Now \(X_i(W)=F_W^i p_i\) for the respective generic members on the quasi-split form. Use
\(W,U\) on \(B_1,B_2\) with weights \(-b_1,-b_2\). Then
\begin{equation}\label{pi:central-branching-3}
\begin{aligned}
{\rm Hom}_{G_{1,b_1}(F)}(X_1(W),f^* X_2(U))
&\simeq {\rm Hom}_{G_1(F)}
(p_1,f^* X_2((s_B^*W)^\vee\otimes U))\\
&\simeq {\rm Hom}_{B_2}(s_B^*W,U).
\end{aligned}
\end{equation}
The first step uses tensor adjunction in the full tempered subcategory,
\eqref{pi:central-branching-2} and the tensor law on group two. For the second,
the Whittaker coinvariants are the very same space upon restriction. An irreducible representation on the
quasi-split form contributes to \({\rm Hom}(p_1,f^*-)\) only when generic, since
restriction is semisimple. Only \(p_2\) contributes and the multiplicity is one
by generic uniqueness (\S\ref{pi:weights-and-seeds-s4}). Choosing a functional
on each generic member identifies the line by matching functionals. This gives
\eqref{pi:central-branching-3} by the regular kernel. In terms of enhancements the
multiplicity space is consequently
\begin{equation}\label{pi:central-branching-4}
{\rm Hom}_{B_2}(\lambda_2,s_B^*\lambda_1).
\end{equation}
This proves the first assertion at bounded parameters. The argument works for
empty fibers as well: restriction of a nonzero irreducible representation has a constituent, and a
pulled back nonzero enhancement has the pushed weight.

For an arbitrary real part use the polar Levi formula
\eqref{pi:ordinary-kernel-3}. The real parts project, since the operation on
torus characters takes absolute values functorially. The derived components
identify, so the two Levi types and parabolics correspond, with the same strict
signs. Existence of a basic reduction is the same on the two forms by
the common flags, and the reduction pushes forward by uniqueness of the central
Newton lift. The bounded Levi inputs and their real twists therefore satisfy
\eqref{pi:central-branching-4} with the corresponding Levi quotients. Inflation
to those quotients preserves the Hom dimensions since the maps onto the polar
groups \(B\) are surjective and commute with \(s\).

To check multiplicities on passing to heads, restrict the surjection of the
positive induction onto the head. Any constituent of the restricted head is a
quotient of the restricted induction by semisimplicity. It must thus be one of
the positive heads for the restricted inducing list. The extremal opposite
Jacquet part (\S\ref{pi:positive-quotient-s2}) of the restricted head is the
restriction of the inducing representation after untwisting. Indeed restriction
does not merge two real exponents in this Jacquet module: their differences
vanish on the ambient split center by the central character, and the directions
modulo that center agree up to isogeny. Hence this extremal part counts exactly
the multiplicities of those heads, proving \eqref{pi:central-branching-4} and
\eqref{pi:central-branching-1}. The same conclusion for
standard modules follows immediately from the common flags.

\subsubsection{Products, twists and central translations}\label{pi:central-branching-s4}

The exterior product of the regular kernels of two groups is the regular kernel
of their product. The generic
member is the exterior product, by uniqueness. The open chart can use the two
separate localizations \(w_1\ne0\) and \(w_2\ne0\): on the common closed scalar fiber this is
exactly the product open, hence gives the same operation on scalar torsion by
the intersection argument of the open chart (\S\ref{pi:monodromy-open-s4}). The
Hecke diagrams, scalar matrices and restrictions on basic strata are exterior
products, so the two action formulas agree. The adjunction image for a positive
datum also commutes with exterior products since the external product of the
maps has identity on the extremal Jacquet part and images commute over a field.

For a torus the smooth factor is the character of local reciprocity, with a
single enhancement of each fixed weight. Applying \eqref{pi:central-branching-1} to
the graph of any homomorphism to a torus now proves the character twist rule,
including arbitrary real central twists for \(L\)-parameters. The dual graph
multiplies by the prescribed central cocycle, so all centralizers and the
\(V\)-spaces are unchanged. The enhancement stays the same when the smooth
representation and parameter are twisted simultaneously.

Let \(i:T_0\to Z(G)\) be a central torus map, \(d\) a basic torus object, also
denoting by \(d\) its character of \(\widehat T_0^\Gamma\). For the centralizer \(C=Z_{\widehat G}(\Phi)\) of an \(L\)-parameter put
\begin{equation}\label{pi:central-branching-6}
\lambda_d(c)=d(\widehat i(c)),\qquad c\in C .
\end{equation}
The dual map has values in the fixed torus subgroup here, and kills the derived
directions. Apply \eqref{pi:central-branching-1} to \(G\times T_0\to G\) by
multiplication with input \((b,d)\). The resulting form at \(b+i d\) is
identified by the contracted product of the two torsors. On automorphisms
the first factor gives the corresponding isomorphism of groups. Forgetting the
smooth torus action therefore gives
\begin{equation}\label{pi:central-branching-7}
\mathcal K_{\Phi,b+i d}\simeq \mathcal K_{\Phi,b}\otimes\lambda_d
\end{equation}
in that identification. In particular these are assertions with a chosen
transport even when the class does not change.

\paragraph{The datum when the center is a torus.}

For a Whittaker datum \(\mathfrak w\) of the quasi-split form, the regular
kernel built from the generic member for \(\mathfrak w\) in place of
\((U,\psi_U)\) decomposes as in \eqref{pi:regular}; write
\(\pi_{\mathfrak w,b}(\eta)\) for its member with enhancement
\(\eta\in\operatorname{Irr}(B_\Phi,b)\). The group \(G_{\rm ad}(F)\) acts on
Whittaker data by conjugation. Let \(T_0=Z(G)\) be a torus, \(g\in G_{\rm ad}(F)\) and \(\mathfrak
w'=g\mathfrak w\). Let \(d(g)\) be the right torsor of lifts to \(G\), regarded
as a basic central object. Write \(\lambda_g=\lambda_{d(g)}\). Then for the
\emph{fixed enhancement}
\begin{equation}\label{pi:central-branching-8}
\pi_{\mathfrak w',b}(\eta)
\simeq \pi_{\mathfrak w,b}(\eta\otimes\lambda_g).
\end{equation}
For the \emph{fixed smooth factor} the enhancement is
consequently multiplied by \(\lambda_g^{-1}\).

Indeed on the object on the quasi-split form the contracted product of the group torsor with
\(d(g)\) identifies with it by sending \([p,u]\) to \(u(p)\), using the left
automorphism represented by the lift. The resulting automorphism on the inner
group is \({\rm Ad}(g)\). Thus the transported representation is composed with
\({\rm Ad}(g)^{-1}\), and is generic for \(\mathfrak w'\) if the original was
generic for \(\mathfrak w\). By \eqref{pi:central-branching-7} the new quasi-split
generic member has old enhancement \(\lambda_g\). The action at all degrees
on this new generic member gives \eqref{pi:central-branching-8} by tensor multiplication
of the duals of the enhancements. For a polar Levi take the same lift torsor via its
central inclusion: represent the datum change in the adjoint torus of the
Borel, after inner conjugation. This is possible by transitivity on rational
Borels, rational conjugacy of their Levi factors by the radical and triviality
of the radical action on its abelianization. Its lifts lie in the Levi and
define the same torsor with group \(T_0\). Even if the Levi center is larger,
\eqref{pi:central-branching-7} uses just this torus. This proves the formula on
the bounded Levi and then on its positive quotient.

At all \(L\)-parameters with one semisimple parameter the character
\eqref{pi:central-branching-6} is the restriction of one character on \(K\),
trivial on \(K^\circ\) in this case since the class of \(d(g)\) is torsion.
Indeed the class comes from \(H^1(F,T_0)\), killed after finite splitting by
restriction and corestriction.
\space
\subsection{Enhancements for rigid inner twists}\label{pi:rigid-weights}

Use \(Z=Z(\widehat G)^\Gamma\) as in Theorem~\ref{pi:ordinary}. For a finite
central subgroup \emph{scheme} \(D\) set
\[
p_D:\widehat G_D=\widehat{G/D}\longrightarrow \widehat G,\qquad
A_D^+=p_D^{-1}(A),\qquad \overline A_D=\pi_0(A_D^+)
\]
for subgroups \(A\subset \widehat G\). A rigid object \(x\) on the rigid gerbe
\(\mathcal E\) has band in \(D\). Keep its identification of the inner form,
and write \(\chi_x\) for the corresponding character of \(\overline Z_D\).
Restriction to \(\overline Z_D\) below always means pullback. This group need
not inject in \(\overline A_D\).

Use \cite[Theorems 4.10, 5.10 and Corollaries 5.11, 7.11]{iibDil} for the
rigid duality with finite central subgroup schemes and the functoriality of the
pairing. We use the convention of the \emph{bottom} arrow of the diagram
following (5) in \cite[Definition 2.3 and p.~6]{piDi3}; the arithmetic pairing
itself is \cite[Corollary 7.11]{iibDil}. Use the Kottwitz and rigid gerbes and
their comparison in \cite[\S\S6.1--6.2, (37)--(39)]{piDi3}, including the
identification of a basic object with its extended pure inner object. Denote
the pullback of a basic object \(b\) by \(x_b\). For this pullback we use the
central duality formula \cite[(39)]{piDi3}, which applies the lattice comparison
of \cite[Proposition 3.3]{piKal} in equal characteristic.

\subsubsection{A finite comparison}\label{pi:rigid-weights-s1}

For a closed subgroup \(S\) of \(\widehat G\) containing \(Z\) put
\(B_S=S/(S\cap \widehat G_{\rm der})^\circ\). The comparison below concerns the
subgroups with
\begin{equation}\label{pi:rigid-weights-6}
S^\circ=Z^\circ\,(S\cap \widehat G_{\rm der})^\circ ,
\end{equation}
that is, those for which the image of \(Z\) in \(B_S\) has finite index. Since
the coefficients have characteristic zero and \(Z^\circ\cap\widehat G_{\rm
der}\) is finite, \eqref{pi:rigid-weights-6} is equivalent to
\({\rm Lie}(S)={\rm Lie}(Z^\circ)\oplus\bigl({\rm Lie}(S)\cap{\rm
Lie}(\widehat G_{\rm der})\bigr)\). It holds for every closed subgroup \(S\)
with \(Z\subset S\subset K\), where \(K=Z_{\widehat G}(\theta)\) is the
centralizer of a semisimple parameter \(\theta\). Indeed \(\theta(W_F)\)
preserves the decomposition of \({\rm Lie}(\widehat G)\) into \({\rm
Lie}(Z(\widehat G))\) and \({\rm Lie}(\widehat G_{\rm der})\), and acts on the
first summand through the pinned action of \(\Gamma\), whose invariants are
\({\rm Lie}(Z^\circ)\). Hence the projection of \({\rm Lie}(K)\) to the first
summand lies in \({\rm Lie}(Z^\circ)\subset{\rm Lie}(S)\), and subtracting this
projection from an element of \({\rm Lie}(S)\) leaves an element of \({\rm
Lie}(S)\cap{\rm Lie}(\widehat G_{\rm der})\). In particular
\eqref{pi:rigid-weights-6} holds for the centralizer of a Weil part with
commuting triples, for \(K\) itself, and for the stabilizer \(Z_K(e)\) of any
\(e\in V\), although such a stabilizer may have a unipotent radical.
For any basic weight \(b\in X^*(Z)\) there is a unique
\[
\nu_b\in (X^*(\widehat G)\otimes\mathbb Q)^\Gamma,\qquad
\nu_b|_{Z^\circ}=b|_{Z^\circ}
\quad\text{rationally}.
\]
Indeed restriction to the connected center of \(\widehat G\) is a rational isomorphism
by the abelianization isogeny, and restriction of invariant rational
functionals to the fixed space is a bijection by averaging. This is the central
Newton character in the convention of the basic invariant.

\begin{proposition}\label{pi:rigid-weights-result1}
Let \(S\) be a closed subgroup of \(\widehat G\) containing \(Z\) and satisfying
\eqref{pi:rigid-weights-6}. Suppose \(D\) contains the band of \(x_b\). After
increasing \(D\) to \(D'\) so that \(\epsilon_b=p_{D'}^*\nu_b\) is integral,
the equivalence from finite
algebraic \(B_S\)-modules of weight \(b\) to finite \(\overline S_D\)-modules
with central character \(\chi_{x_b}\) is
\begin{equation}\label{pi:rigid-weights-1}
R_b(\lambda)=p_{D'}^*\lambda\otimes\epsilon_b^{-1},
\end{equation}
written after inflation. This same character of the \emph{whole} \(\widehat G_{D'}\)
works at once for all the subgroups attached to a semisimple parameter: its
centralizer \(K\), the stabilizers of the points of every \(K\)-orbit in \(V\),
and the stabilizers of further commuting triples. In particular \eqref{pi:rigid-weights-1}
gives the finite-band form of the pullback in \cite[(40)--(41)]{piDi3} for
\(L\)-parameters.
\end{proposition}

\begin{proof}
Write \(P=G/G_{\rm der}\). As cofinal finite subgroups
take \(D_n\) the inverse images in \(Z(G)\) of \(P[n]\), including \(Z(G)\cap
G_{\rm der}\). The map to \(G_{\rm ad}\times P\) with second coordinate the
\(n\)-th power of abelianization has kernel \(D_n\) and is faithfully flat, by
the central product description. Thus
\[
\widehat G_{D_n}=\widehat G_{\rm sc}\times Z(\widehat G)^\circ,\qquad
p_{D_n}(a,z)=a_{\rm der}z^n .
\]
This is a calculation with group schemes even for \(p\mid n\). Integral
pullback holds for sufficiently divisible \(n\). Take a sufficiently large
Galois splitting field \(E/F\) with \(n=[E:F]\) so divisible, enlarging by
unramified extensions as needed. On this group
\[
\epsilon_b(a,z)=b(N_{E/F}z).
\]
Indeed the norm has connected image in \(Z^\circ\), and on the source torus
both characters equal \(n\nu_b\) rationally, hence integrally. Thus
\eqref{pi:rigid-weights-1} is precisely evaluation at \(a_{\rm
der}z^n/N_{E/F}z\) for a preimage of \(S\). On \(Z_{D_n}^+\) it has character
\(\chi_{x_b}\) by \cite[(39)]{piDi3}. This verifies the sign, including the torsion part of
\(b\) in the \emph{first} factor. The calculation on the inverse system gives
the equality on this finite level since every point lifts. It holds at any
integral level containing the band by pullback to a common multiple.

Next, \eqref{pi:rigid-weights-1} kills \((S_{D'}^+)^\circ\). Since
\(p_{D'}\) is an isogeny, \eqref{pi:rigid-weights-6} shows that
\((S_{D'}^+)^\circ\) is generated by the identity components of
\(p_{D'}^{-1}(Z^\circ)\) and of \(p_{D'}^{-1}((S\cap\widehat G_{\rm
der})^\circ)\). The first is a central torus of \(\widehat G_{D'}\), on which
\(p_{D'}^*\lambda\) acts by the character \(p_{D'}^*b\). This character equals
\(\epsilon_b\) there, since the two agree rationally by the definition of
\(\nu_b\) and the character group of a torus is torsion free. On the second,
\(p_{D'}^*\lambda\) is trivial by the definition of \(B_S\), and so is
\(\epsilon_b\), since a multiple of \(\epsilon_b\) is the pullback of a
character of \(\widehat G\), trivial on \(\widehat G_{\rm der}\). A unipotent
radical of \(S^\circ\) maps trivially to the abelianization torus and lies in
\((S\cap\widehat G_{\rm der})^\circ\); it therefore contributes neither to
\(B_S\) nor to the calculation of components below, and no choice of a
reductive quotient is needed. Conversely multiply a representation with this
rigid central character by \(\epsilon_b\). It kills \(\ker p_{D'}\) by the
just computed central character and descends to \(S\) with weight \(b\). It is
trivial on \((S\cap\widehat G_{\rm der})^\circ\), because its pullback to the
identity component of \(p_{D'}^{-1}((S\cap\widehat G_{\rm der})^\circ)\) is the
restriction of \(\epsilon_b\), which is trivial; so it descends to \(B_S\). The two constructions are inverse to each other and preserve all
intertwiners.

Finally for \(D\subset D'\) the map \(\overline S_{D'}\to\overline S_D\) is
onto, and every element of its kernel is represented by a central element of
\(\ker(\widehat G_{D'}\to \widehat G_D)\). In fact the identity components map onto one another
by the isogeny. The prescribed character for \(x_b\) kills this kernel by
functoriality in the band. This proves descent and the equivalence at \(D\).
The last argument applies to \emph{any} \(x\) of band in \(D\).
\end{proof}

\subsubsection{Groups with torus center}\label{pi:rigid-weights-s3}

\begin{theorem}\label{pi:rigid-weights-result2}
If \(T=Z(G)\) is a torus, every rigid object \(x\) has finite regular
kernels with positive \(\overline S_D\)-action of central character
\(\chi_x\). In the regular kernel the positive irreducibles of that character
index the smooth members bijectively and all smooth irreducible representations occur at a unique
$L$-parameter and enhancement up to conjugacy. The two Hom inversions, the tempered
and discrete criteria and the positive quotients are transported from the basic
theorem.
\end{theorem}

\begin{proof}
Choose \(b\) lifting the adjoint inner torsor, with
identification. Such a lift exists since \(\pi_1(G)\to\pi_1(G_{\rm ad})\) is
onto when the kernel of \(G\to G_{\rm ad}\) is a torus, and remains onto after coinvariants. Here \(B(G_{\rm
ad})_{\rm bas}=H^1(F,G_{\rm ad})\), since its basic band is trivial. On
\(\mathcal E\) the sheaf of lifts of the specified adjoint isomorphism from
\(x_b\) to \(x\) is a \(T\)-torsor \(y\). This follows by flat local
trivialization and gives
\begin{equation}\label{pi:rigid-weights-3}
x=y\,x_b,\qquad
\lambda_x=R_b(\lambda_b)\otimes\chi_y .
\end{equation}
For the formula use a common finite band \(D'\) in \(T\) since the bands of
\(x_b,x\) are finite. Pull the rigid torus character \(\chi_y\) back by
\(\widehat G_{D'}\to\widehat{T/D'}\) on the inverse image of the relevant centralizer.
The image lies over \(\widehat T^\Gamma\), by centrality of \(T\) and
commutation with the Weil part. The character is thus defined even on
\(\overline K_{D'}\). Its contribution on the center is the required quotient
of characters by torus duality and functoriality, or by computing the
contracted product in a common elliptic maximal torus using
\cite[Proposition 5.7 and Theorem 5.10]{iibDil}.

Apply \eqref{pi:rigid-weights-3} to the retained action of the regular kernel on each basic form on
the identified smooth group. It is an equivalence at the indicated weights by
\eqref{pi:rigid-weights-1}, twisting and finite descent. Thus the
assertions follow from the basic calculation in
\S\ref{pi:ordinary-kernel-s3} and the bounded theorem.

Another lift with its identification differs by a central basic object \(d\)
for \(T\), by the same torsor-of-lifts argument on the Kottwitz gerbe. On the
smooth side use that precise transport. By central translation
\eqref{pi:central-branching-7} the enhancement over $b$ is multiplied by
\(d\circ\widehat i\), where \(i:T\to G\) and evaluation uses the fixed
subgroup. On rational characters \(\nu_{b+i d}=\nu_b+\widehat i^*\nu_d\) by
uniqueness. Consequently the ratio after \eqref{pi:rigid-weights-1} is exactly
the pullback of the torus comparison \eqref{pi:rigid-weights-1} for \(d\),
namely \(\chi_{x_d}\). It cancels the change of \(y\) to \(y x_d^{-1}\). This
includes a change only of the adjoint identification of a lift. It proves
independence.
\end{proof}

\subsubsection{Central maps and Levi subgroups}\label{pi:rigid-weights-s4}

First let \(f:G_1\to G_2\) identify the adjoint groups with compatible based
and Whittaker data. Assume both centers are tori, \(f(D_1)\subset D_2\),
\(x_2=f x_1\) with the induced identification. Write \(s^+\) for the
homomorphism on plus component groups induced by
\(\widehat{G_2/D_2}\to\widehat{G_1/D_1}\) at compatible parameters. The regular
kernels satisfy central branching \eqref{pi:central-branching-1} with \(s^+\)
in place of \(s_B\). Indeed choose \(b_2=f b_1,\ y_2=f y_1\). On increasing the
levels first at the source and then at the target, preserving compatibility, we
have
\[
\nu_{b_2}=\widehat f^*\nu_{b_1},\qquad
\chi_{y_2}=(s^+)^*\chi_{y_1}.
\]
The first equality follows from restriction to the fixed connected center and
uniqueness, the second from torus duality. Thus \eqref{pi:rigid-weights-3}
commutes with the whole pullback in the basic branching formula, and finite
descent proves the claim. This also proves product and torus twist
compatibility by the same product and graph argument
(\S\ref{pi:central-branching-s4}) or directly by \eqref{pi:rigid-weights-3}.
For a datum change by \(g\in G_{\rm ad}(F)\) the character \(\lambda_g\) of the
datum formula (\S\ref{pi:central-branching}) pulls back by projection,
with no Newton correction since it is of finite order. At a fixed smooth member
the retained factor changes by its inverse.

Next take a standard Levi \(L\subset G\), a rational parabolic and Levi pair of
this type on \(G_x\), and the corresponding reduction \(x_L\). The band \(D\)
is in \(Z(G)\). The pair is a section of the twisted space of pairs with
stabilizer \(L\), so specifies a reduction over the gerbe, with the original
band. The center of \(L\) is a torus since its quotient by \(Z(G)\) is a torus
with character basis the omitted roots. A basic lift \(b\) has the same pair
and reduces to a basic \(c\) with central Newton point, by the reduction
argument of Lemma~\ref{pi:weight}. The same \(y\) works in
\eqref{pi:rigid-weights-3} for \(c,x_L\), pushed to \(Z(L)\), since central
multiplication preserves the section. Write \(j:\widehat L\to \widehat G\). For any
parameter in this Levi with centralizers \(S_L\subset S\),
\begin{equation}\label{pi:rigid-weights-4}
\nu_c=j^*\nu_b,\qquad
R_b(\lambda)|_{\overline{S_L}_{D'}}=
R_c(\lambda|_{S_L}).
\end{equation}
Indeed \(Z_L=Z(\widehat L)^\Gamma=Z\cdot(Z_L\cap \widehat G_{\rm der})^\circ\), where
the right side denotes the product of \(Z\) and \((Z_L\cap \widehat G_{\rm
der})^\circ\), as in the Levi calculation (\S\ref{pi:ordinary-kernel-s2}). This
latter torus lies in \((S\cap \widehat G_{\rm der})^\circ\). Thus the restricted enhancement
has weight \(c\), and the rational character on the right in the first equality
has the required restriction and is invariant. For the second equality use
\(\widehat{L/D'}\subset\widehat{G/D'}\) for the same sufficiently large
\(D'\subset Z(G)\). Integrality of the pullback on the large group implies
integrality on the Levi. The common levels need not be cofinal for \(L\). The
\(\chi_y\)'s agree by restriction because both use \(Z(G)/D'\). Equation
\eqref{pi:rigid-weights-4} consequently holds with the extra twist, descending
to \(D\).

By the equivalence on intertwiners this proves the rigid variant of
intermediate Levi branching (\S\ref{pi:chambers-s3}). For bounded \(\Phi_L\)
and composite \(\Phi\), normalized induction gives
\begin{equation}\label{pi:rigid-weights-5}
i_{P_x}\pi_{\Phi_L,x_L,\rho}
\simeq\bigoplus_{\lambda}
\pi_{\Phi,x,\lambda}\otimes
{\rm Hom}_{\overline{S_L}_D}
\bigl(\rho,\lambda|_{\overline{S_L}_D}\bigr) .
\end{equation}
For the polar Levi the same reasoning identifies the two fixed-character enhancement
categories by restriction, so the positive-quotient prescription applies with
the full retained action.
\space
\subsection{The regular kernel of a rigid inner twist}\label{pi:rigid-kernels}

Keep the data of Theorem~\ref{pi:ordinary}.
Fix a finite central subgroup scheme \(D\subset G\) and a
rigid inner twist \(x\) with band \(D\), with its inner identification, and the
notation \(S_D^+,\overline S_D,\chi_x\) of the finite comparison
(\S\ref{pi:rigid-weights}). In each formula \(S\) is the corresponding full
centralizer.

\begin{theorem}\label{pi:rigid}
For every $L$-parameter $\Phi$ there is a regular kernel $\cK_{\Phi,x}$, a
representation of $G_x(F)\times\overline S_D$ (the enhancements taken in
the positive convention), with the following properties.
\begin{enumerate}[(i)]
\item There is a decomposition
\begin{equation}\label{pi:rigid-kernels-1}
\cK_{\Phi,x}\simeq
\bigoplus_{\lambda\in{\rm Irr}(\overline S_D,\chi_x)}
\pi_{\Phi,x,\lambda}\boxtimes\lambda ,
\end{equation}
a finite semisimple sum of smooth representations, and both inversion
formulas of Corollary~\ref{pi:inverse} hold.
\item The $\pi_{\Phi,x,\lambda}$ are irreducible, they are distinct for
distinct $(\Phi,\lambda)$ up to conjugacy, and they exhaust the irreducible
smooth representations of $G_x(F)$.
\item The Fargues--Scholze parameter, the criteria for temperedness and
essential square integrability, the generic normalization on the
trivial rigid inner twist, the bounded Levi induction formula
\eqref{pi:rigid-weights-5} and the Langlands quotient rule hold as in
Theorem~\ref{pi:ordinary}.
\item $\cK_{\Phi,x}$ is compatible with enlargement of the band, with the
comparison \eqref{pi:rigid-weights-1} on basic forms, with torus twists,
products and change of Whittaker datum, and with central branching
\eqref{pi:central-branching-1} using the maps on the component groups
$\pi_0(S^+)$.
\end{enumerate}
All compatibilities here are equalities of isomorphism classes.
\end{theorem}

Every inner form occurs with some such data. For example take \(D=Z(G_{\rm
der})\), so that \(G/D=G_{\rm ad}\times (G/G_{\rm der})\). The dual of the
adjoint group is the simply connected derived cover of \(\widehat G\). Its
fixed center injects into \(\overline Z_D\), \(Z=Z(\widehat G)^\Gamma\), by the first
factor. Indeed the first projection of \(Z_D^+\) is in a finite center and
hence is trivial on its identity component. Every character of this fixed
center extends to the finite abelian group \(\overline Z_D\). By functoriality
of rigid duality (\S\ref{pi:rigid-weights}) for \(G\to G_{\rm ad}\) this proves
surjectivity to \(H^1(F,G_{\rm ad})\).

\subsubsection{A suitable enlargement}\label{pi:rigid-kernels-s1}

Use a normal inclusion \(G\subset H\) inducing an adjoint isomorphism, with
\(T=Z(H)\) a torus, \(Q=H/G\) induced, and \(H'(F)\to Q(F)\) onto for
\emph{every} corresponding inner form. This gives a weak z-embedding in
\cite[Definition 3.3, Lemma 3.4]{piDi3}. Indeed \(H^1(F,Q)=1\) gives
surjectivity on \(H^1\), and injectivity follows by twisting at each fiber,
using the point surjections. We will use \cite[Proposition 3.13, p.~10]{piDi3}
to lift parameters, preserving boundedness when required.

The following construction does not use openness of the image on points,
which can fail for an inseparable isogeny.
Embed \(Z(G)\) in an induced torus \(T_0\) by a permutation lattice surjecting
onto its group of characters. Put \(Q_0=T_0/Z(G)\) and
\(H_0=G\times^{Z(G)}T_0\). Choose a finite Galois field \(E/F\) splitting
\(Q_0,T_0\) and a maximal torus in each inner form of \(G\). There are finitely
many forms by adjoint duality. Pull back \(H_0\) over \(Q_0\) along the norm
\[
Q_1={\rm Res}_{E/F}(Q_{0,E})\longrightarrow Q_0 .
\]
The kernel of the norm is a torus by the split product description, so the resulting
\(H_1\) is reductive with torus center \(T_1=T_0\times_{Q_0}Q_1\). On each
twist choose the indicated maximal torus \(A\). The exact sequence of tori
\[
1\to A\to A\times^{Z(G)} T_0\to Q_0\to1
\]
is split over \(E\), by the free lattices. Lift a given \(Q_0(E)\)-point there
and take its norm. This is the required lift on the fiber product over \(F\).
This verifies the point assertion even for a nonreduced center.

Fix a semisimple parameter \(\theta\), lift it to \(\theta_1\), and write
\(K=Z_{\widehat G}(\theta)\). For \(s\in K\) choose a lift \(s_1\in\widehat H_1\). Its
discrepancy
\begin{equation}\label{pi:rigid-kernels-2}
w\longmapsto
s_1\theta_1(w)s_1^{-1}\theta_1(w)^{-1}\in\widehat Q_1
\end{equation}
defines a class in \(H^1(W_F,\widehat Q_1)\). It is independent of the lift and
is a homomorphism in \(s\), since the kernel is central. Its kernel is the
image of the lifted centralizer, and its image is the self-twist group of
\(\theta_1\) by these cocycles. This group is finite. The differential of the
projection of centralizers is onto by the invariant splitting into derived and
fixed central summands, with exactness on the latter by averaging. Thus
\eqref{pi:rigid-kernels-2} factors through \(\pi_0K\).

Kill these finitely many classes over a common finite Galois extension \(E'/F\)
splitting \(Q_1\). Indeed their restrictions there, after an initial splitting
field, are finite-order characters in split coordinates, killed after finite
extension by reciprocity. Pull back \(H_1\) once more along the norm of \({\rm
Res}_{E'/F}Q_{1,E'}\), obtaining \(H,T,Q\) as above. Pushing \(\theta_1\) to
\(\widehat H\) pushes \eqref{pi:rigid-kernels-2} to zero by torus reciprocity
or Shapiro. Any two aligned lifts differ by a cocycle in \(\widehat Q\). Thus
for \emph{every} lift the centralizer maps onto \(K\) with connected kernel
\(\widehat Q^\Gamma\), and no nontrivial quotient self-twist remains. Call the
inclusion suitable at \(\theta\).

One can make this choice for an entire positive-break bound. Indeed on
\(I_F^{a+}\) above that bound and the splitting breaks of the first groups, the
lift is central and actions are trivial, so \eqref{pi:rigid-kernels-2} is
trivial there. Over one fixed Galois splitting field of \(Q_1,T_1\) this gives
a common bound on the unit conductor by upper numbering and reciprocity. The
value in the dual of \(T_1\) is a coboundary by applying \(\widehat
H_1\to\widehat T_1\) to \eqref{pi:rigid-kernels-2}. Over the splitting field
the corresponding character therefore kills the image of \(T_1\), which
contains a fixed multiple of the valuation lattice of \(Q_1\) by rational
surjectivity on cocharacters. Thus only finitely many restrictions in split
coordinates occur and one extension kills them all. The uniform bound concerns
the discrepancy characters in \eqref{pi:rigid-kernels-2}.

For one or two commuting triples at the semisimple parameter, the lifted triples are unique
once aligned. The derived Lie algebras identify, and the triples lift by simple
connectedness. Commutation with the lifted Weil part follows by uniqueness, as
does commutation between the two triples. Thus the same surjectivity with the
same connected kernel holds at all these centralizers, since a lift commuting
with the semisimple parameter already acts on the common derived algebra by the required
conjugation. This also accounts for all \(K\)-orbits in the operator space \(V\).
Preimages of central elements under the dual quotient are central by the
adjoint identification, so fixed centers satisfy the same surjectivity. For
each \(D\subset Z(G)\),
\begin{equation}\label{pi:rigid-kernels-3}
\widehat{H/D}=\widehat H\times_{\widehat G} \widehat G_D,\qquad
\overline {S_H}_D\simeq\overline S_D .
\end{equation}
Indeed the map to the fiber product induces the identity on the kernel
\(\widehat Q\) over \(\widehat G_D\) and on the quotient. Restrict over \(S_D^+\) and
use the just proved surjection with connected kernel. This includes the
analogous isomorphism for the fixed centers. The prescribed characters
correspond by functoriality for \(x\mapsto x_H\).

\subsubsection{The smooth extension step}\label{pi:rigid-kernels-s2}

Write \(G',H'\) for the corresponding groups on the given inner form. Every
smooth irreducible representation of \(H'(F)\) has finite semisimple restriction by the smooth
restriction lemma (\S\ref{pi:central-branching-s1}). Conversely every smooth
irreducible representation of \(G'(F)\) occurs in such a restriction. We give details of the
converse because extending a coefficient by right invariance requires a
separate check of \emph{left} smoothness.

First suppose \(\pi\) supercuspidal. Extend its central character from
\(Z(G)(F)\) to a smooth character of \(T(F)\) by passing to a small compact
open quotient and divisibility. Put \(U_0=G'(F)T(F)\). This subgroup is closed
and cocompact. The image of \(T(F)\) in \(Q(F)\) is closed and cocompact by the
compact unit subgroups and full rational rank on valuation lattices. More
explicitly, on maximal split subtori a multiple of each split cocharacter of
\(Q\) lifts, giving cocompactness. For closedness, at a fixed valuation the
possible preimage valuations differ modulo a finite set by valuations in the
kernel of \(T\to Q\) up to finite index, by rational exactness. Thus the image there is
a finite union of compact images of translates of units. Take its preimage in
\(H'(F)\). The product representation \(\pi_0\) on \(U_0\) is smooth by the
open mapping theorem for the surjective map of second countable locally compact
groups \(G'(F)\times T(F)\to U_0\).

Take a nonzero smooth coefficient \(h(u)=\ell(\pi_0(u^{-1})v)\) on \(U_0\) and
choose a compact open \(U\subset H'(F)\) with \(U\cap U_0\) acting trivially on
the right of \(h\). Extend by right invariance on \(U_0 U\) and zero elsewhere.
The result is locally constant, transforms on the left by the prescribed
central character up to inverse, and has support compact modulo \(T(F)\) by
supercuspidality. It is smooth for left translations. Indeed on a compact set
of representatives of the support a common left open subgroup preserves the
values by continuity and compactness. Centrality extends this to the support,
and inversion in the subgroup shows it also preserves the complement. This
extension operator is equivariant for left \(U_0\)-translations on the entire
left span, which is a copy of \(\pi_0\). An irreducible quotient of the cyclic smooth
left \(H'(F)\)-span exists by the maximal submodule argument, and contains that
copy by generation.

Now write an arbitrary irreducible representation as a subquotient of normalized supercuspidal
induction. The corresponding Levi in \(H'\) has torus center and maps onto
\(Q(F)\) on points, by the common flag and the trivial map on the radical. Its
intersection with \(G'\) is the given Levi. Apply the preceding
supercuspidal argument \emph{there}, using the two Levi centers. Their
intersection statement follows from the same adjoint datum. Induce the
resulting overrepresentation. Restriction commutes with induction by the common
flags, and finite length and exactness of restriction give an irreducible
subquotient upstairs whose restriction contains the desired irreducible
representation, by semisimplicity. This proves the converse.

If two irreducible representations upstairs share a constituent, the nonzero finite-dimensional
space of intertwiners of the restrictions has a smooth action of \(Q(F)\).
Indeed the source is finitely generated over \(G'(F)\), so a small open
subgroup fixing generators and their images fixes the intertwiner, by normality
and the openness of \(H'(F)\to Q(F)\). A simultaneous eigenvector gives a twist
of the first representation into the second by a quotient character, hence an
isomorphism after twisting. For endomorphisms the action factors through the
compact quotient by the image of \(T(F)\), so is semisimple. For a suitable
lift all its characters must be trivial, by twisting compatibility upstairs and
the absence of quotient self-twists of the semisimple parameter. Schur's lemma now gives
scalar endomorphisms and the restriction is irreducible.

\subsubsection{Descent on a whole semisimple parameter}\label{pi:rigid-kernels-s3}

Choose the inclusion suitable at \(\theta\) and a lift \(\theta_H\).
Restriction gives a bijection from all irreducible representations at that semisimple parameter upstairs to all
irreducible representations at \(\theta\) downstairs. Here these semisimple parameters are those of the
\emph{independent semisimple Fargues--Scholze assignment}. It is compatible with every
constituent of restriction, by the compatibility with central isogenies
(\S\ref{pi:central-branching-s1}). Injectivity follows from the intertwiner
calculation. A twist by a character of the quotient relating two irreducible
representations over the same lift stabilizes \(\theta_H\); it is therefore a
discrepancy of the form \eqref{pi:rigid-kernels-2} for \(H\). Surjectivity of
the centralizer at the semisimple parameter makes every such class trivial,
and hence the twist is trivial, by reciprocity for tori. For surjectivity take
the overrepresentation just constructed.
Its semisimple parameter projects to \(\theta\). Align by a conjugation lifted to
\(\widehat H\), then twist by the character of \(Q(F)\) corresponding to the
difference of the two lifts. This changes neither the restriction nor its
constituents. The twist and parameter rule upstairs is already proved by the
torus-center comparison (\S\ref{pi:rigid-weights-s4}).

Lift an \(L\)-parameter with this semisimple parameter to \(H\), first using a lift with
the required boundedness when appropriate.

Fix the aligned lift \(\theta_H\). The restriction bijection between the
irreducible representations over \(\theta_H\) and those over \(\theta\) respects
the identification of operator orbits, in the following sense. The operator
spaces identify on the common derived Lie algebra, and
\(Z_{\widehat H}(\theta_H)\to K\) is onto with central kernel, so the orbits on
the two sides coincide. For each orbit the associated triple lifts uniquely to
the aligned derived groups, and \eqref{pi:rigid-kernels-3} identifies the groups
of enhancements and their prescribed characters. Restricting the smooth factor
of each corresponding summand of the regular kernel of the group \(H\) with
torus center gives \eqref{pi:rigid-kernels-1}. A different aligned lift differs by a cocycle in \(\widehat Q\); the resulting
twist is by a character of \(Q(F)\), hence trivial on \(G'(F)\). Conversely a
quotient self-twist at the fixed lift is trivial, by the surjectivity of the
centralizer and torus reciprocity. Thus changing the lift neither loses nor
identifies any two summands. The construction defines a regular kernel at
\emph{each} \(L\)-parameter, even if its list is empty. This proves separation and exhaustion at a fixed choice of suitable inclusion,
with the two Hom inversions as in Theorem~\ref{pi:ordinary}
(\S\ref{pi:ordinary-kernel}). Temperedness and essential square integrability
are preserved in both directions for the corresponding lift, using a bounded
lift to detect tempered parameters. More precisely, for the reverse tempered
implication normalize the extra real central character upstairs to be unitary
on the center if it is unitary downstairs. The log absolute central character
vanishes on \(Z(G)(F)\), so factors through the image of \(T(F)\) in \(Q(F)\)
and extends therefrom by a real unramified character, by the valuation argument
above. Then the Jacquet inequalities are the same in both directions by the
common derived cones. The strict criterion modulo split center is independent of
such twists. The parameter discreteness condition is unchanged by the derived
identification. Whittaker functionals are identical on the common radical, so
on the trivial rigid inner twist, with the basic lift of the quasi-split form,
the generic assertion is exactly that of Theorem~\ref{pi:ordinary} for basic
\(b\), including its qualification for unbounded parameters. A different
rigidification of the same group keeps its own correction of the central
character.

If \(x=x_b\), use \(b_H\) the image basic object. In basic branching
\eqref{pi:central-branching-1} the two finite corrections agree since
\(\nu_{b_H}\) is the pullback of \(\nu_b\) by uniqueness. Apply finite
comparison \eqref{pi:rigid-weights-1} to the positive actions upstairs and
downstairs, first using the same sufficiently large band in \(Z(G)\).
Integrality upstairs follows from that downstairs. The branched equality with
\eqref{pi:rigid-kernels-3} gives exactly the rigid prescription
for the regular kernel.

\subsubsection{Independence and central branching}\label{pi:rigid-kernels-s4}

Use compatible identified objects, \(f:G_1\to G_2\) inducing the same adjoint
datum, \(f(D_1)\subset D_2,\ x_2=f x_1\), and parameters related by the dual
map. Choose suitable inclusions \(G_i\to H_i\) with centers \(T_i\) and
quotients \(Q_i\). Put
\begin{equation}\label{pi:rigid-kernels-4}
H_*=(H_2\times T_1)/\{(f(z)^{-1},z):z\in Z(G_1)\},\qquad
\widehat H_*=\widehat H_2\times_{\widehat G_1}\widehat H_1 .
\end{equation}
The graph uses the given inclusions and is injective through the second
coordinate. The center of \(H_*\) is the torus quotient of \(T_2\times T_1\) by
the graph. The group contains \(H_2\) with quotient \(Q_1\), and admits
\(f_*:H_1\to H_*\) extending \(f\) by central multiplication. Its quotient by
\(G_2\) is \(Q_2\times Q_1\) by projection on the two factors. Surjectivity on
points on the compatible forms follows by separately lifting into \(H_2,H_1\)
and multiplying. The dual formula follows from the compatible maps of based
data and the identity on the kernel \(\widehat Q_1\) and quotient over
\(\widehat H_2\).

Align the lifts on \(H_i\). The pair is a lift on \(H_*\) and its centralizers
are the corresponding fiber products. Indeed, given an element of the
centralizer on \(H_2\), map it to the centralizer on \(G_1\) and lift it there to
the centralizer on \(H_1\), by suitability; this gives surjectivity onto the
centralizer on \(H_2\), both at the \(L\)-parameter and at its semisimple
parameter. The kernel is \(\widehat Q_1^{W_F}\), a connected torus since \(Q_1\)
is induced.
Thus \(H_2\subset H_*\) has \eqref{pi:rigid-kernels-3} and the irreducible
restriction property. Use \(D_2\) on both, the rigid image of \(x_2\) and the
aligned lift. The torus-center branching result identifies restriction of the
regular kernel for \(H_*\) with the regular kernel for \(H_2\) via \eqref{pi:rigid-kernels-3}.
Apply torus-center branching also to \(f_*\) with the same target object, whose
identification agrees since the square on \(G_1\) commutes. Restrict its smooth
equality further to \(G_1\). On the two sides the actions of the enhancement groups identify with
the desired ones by \eqref{pi:rigid-kernels-3} and commutation of the dual
squares also after quotient by the bands. The result is
\begin{equation}\label{pi:rigid-kernels-5}
(1\times s^+)^*\mathcal K_{\Phi_1,x_1}
\simeq(f\times1)^*\mathcal K_{\Phi_2,x_2},
\end{equation}
where \(s^+\) acts on the respective component groups. For \(f=1\) the argument
compares two arbitrary choices. Thus it proves
independence as well as \eqref{pi:rigid-kernels-5}. Products follow using
product inclusions, and twists by maps to tori by the graph into a product. For
product bands one first uses the product of the specified bands, and for a
smaller band containing the given band of the object one descends by finite
descent (\S\ref{pi:rigid-weights-s1}).

For datum change \(\mathfrak w'=g\mathfrak w\) use the character of central
translation \eqref{pi:central-branching-8} on the enlargement. It kills the
fixed dual center there because the lift torsor becomes trivial on extension to
the group by multiplication. Thus it descends to the common adjoint image of
the two centralizers. The surjection to the centralizer of the semisimple parameter shows that
this is a single character even before restricting to the centralizers of the various
\(L\)-parameters. It is independent of the enlargement by
\eqref{pi:rigid-kernels-4} with \(f=1\): the lift torsor pushes forward on both
intermediate maps by equivariance of lifts under their centers, so the
characters pull back identically. For a fixed smooth member the retained action
of the regular kernel is multiplied by \(\lambda_g^{-1}\). At a fixed enhancement
the new smooth member is the old one at \(\lambda\otimes\lambda_g\). The result
also holds for the regular kernels on basic forms by \eqref{pi:rigid-weights-1} of the finite
comparison, since the character is trivial on the fixed center.

\subsubsection{The Levi assertion}\label{pi:rigid-kernels-s5}

Take \(D\) in the ambient center and reduce the object at a rational parabolic
and Levi pair as in the calculation at torus center
(\S\ref{pi:rigid-weights-s4}). Let \(L_H\) be the corresponding Levi of a
suitable \(H\). One has the same quotient \(Q\), with surjectivity on points
for each relevant form as in the smooth argument. To apply the lifting result
on the quasi-split Levi one needs this on \emph{all} its inner forms. Use the
following construction at the outset. Include in \(E\) the splitting fields of
a maximal torus in each inner form of every standard Levi of \(G\), a finite
list. The corresponding Levi upstairs at the initial step is
\(L\times^{Z(G)}T_0\). The same norm proof with those maximal tori gives the
point surjections for every Levi form, and the second norm preserves them. This
choice is allowed by independence.

Lift the Levi parameter first and then compose. A quotient self-twist
stabilizing its semisimple parameter would stabilize the ambient semisimple parameter, so the inclusion
is suitable for the Levi too. The maps of plus groups commute by the common
maximal tori and Levi root homomorphisms. Use the torus-center formula upstairs
and restrict. The smooth induction commutes with restriction and the enhancements on
both sides are identified by \eqref{pi:rigid-kernels-3}, proving
\eqref{pi:rigid-weights-5} of the finite comparison for every bounded Levi
input. For the polar Levi the ambient real vector upstairs projects to the one
downstairs with the same strict signs modulo central directions. Existence of
the rational pair agrees by the common flag. The restriction of the inducing
member and of the head are irreducible by suitability, so restriction gives the
prescribed irreducible head of the corresponding standard induction. The full enhancement
action follows by the same component group square and the isomorphism of
fixed-character categories upstairs. This proves Theorem~\ref{pi:rigid}.
\space

\subsection{The inverse on a rigid inner twist}\label{pi:ordinary-end}

This completes the proof of Theorem~\ref{pi:ordinary} and
Corollary~\ref{pi:inverse} for $x$. For the relevance assertion (v), use
the suitable enlargement for the semisimple parameter, lifting the whole
$L$-parameter as in \S\ref{pi:rigid-kernels-s1}. The minimal Levi type is
unchanged, since the adjoint groups agree and the connected centralizer
has the same image there. The variety of parabolic subgroups of this type
on the identified form is likewise unchanged. Upstairs the equivalence
\eqref{pi:rigid-weights-3} reduces nonemptiness to Lemma~\ref{pi:weight}.
Downstairs \eqref{pi:rigid-kernels-3} identifies both the enhancements and
their prescribed central character. Thus the same argument with parabolic subgroups works.

It remains to construct the inverse. Let $X$ be an irreducible
representation of $G_x(F)$, and apply
Proposition~\ref{pi:positive-quotient-prop} on this group. It gives the
exponent $y$, the parabolic subgroup $Q=LN$ and the irreducible tempered
representation
\[
 T_X=(r_{\bar Q}X)_{[y]}\otimes\chi_y^{-1}
\]
of \eqref{pi:positive-quotient-2}. This construction uses the full
generalized summand for the real exponent, and it includes $Q=G_x$ for any
central real exponent $y$, including zero; then $T_X=X\otimes\chi_y^{-1}$.
Take the semisimple Fargues--Scholze parameter of $T_X$ on the
identified Levi subgroup.
Proposition~\ref{pi:discrete-globalization-result2}(iii) gives a bounded
completion $\Phi_L$ of it, unique up to conjugacy in the dual Levi subgroup by
Lemma~\ref{pi:unique-open}. Let $\Phi$ be obtained from $\Phi_L$ by
multiplying its Weil part by the central cocycle of $\chi_y$ and composing
with the inclusion of the dual Levi subgroup; a change of frame replaces
$\Phi$ by a conjugate parameter.

To check that this is the inverse, take any summand of any regular kernel of
$G_x$ whose smooth factor is $X$; such a summand exists by
Theorem~\ref{pi:rigid}(ii). By the Langlands quotient rule in
Theorem~\ref{pi:rigid}(iii) and the uniqueness in
Proposition~\ref{pi:positive-quotient-prop}, its positive exponent and its
tempered inducing representation are $y$ and $T_X$. Its bounded Levi parameter
is therefore the completion $\Phi_L$ just recovered, so its $L$-parameter is
$\Phi$. Now
Theorem~\ref{pi:rigid}(i)--(ii) and Schur's lemma give, as representations of
$\overline S_D$ and of $G_x(F)$ respectively,
\[
 \lambda_X=\Hom_{G_x(F)}(X,\cK_{\Phi,x}),\qquad
 X\simeq\Hom_{\overline S_D}(\lambda_X,\cK_{\Phi,x}).
\]
In the first formula exactly one summand of \eqref{pi:rigid-kernels-1}
contributes, with one-dimensional smooth multiplicity; in the second the same
summand contributes, with one-dimensional enhancement multiplicity. This is
the positive convention of Corollary~\ref{pi:inverse}.

\subsection{The Whittaker sheaf at a supercuspidal parameter}

Fargues and Scholze act on the Whittaker sheaf with the pushforward of the
structure sheaf of a point of the stack of \(L\)-parameters, and Hansen
describes this coefficient by the regular representation on the residual gerbe
of the point (Remark~\ref{pi:attribution}). The regular kernel
\eqref{pi:bounded} acts instead on the generic member, with the open
localization \(L\). For a supercuspidal parameter the two constructions agree
on every basic stratum, with the right action of the centralizer.

\begin{proposition}[The Whittaker sheaf at a supercuspidal parameter]
\label{pi:whittaker-point}
Let \(\Phi=(r,1)\) with \(r\) elliptic, that is, with \(C=Z_{\widehat G}(r)\)
finite modulo \(Z=Z(\widehat G)^\Gamma\). Let \(i:\Spec k\to{\rm Par}_G\) be the
point of the stack of \(L\)-parameters defined by \(r\), and let
\(\mathcal W=u_{0!}\Gamma_\psi\) be the Whittaker sheaf, where
\(\Gamma_\psi={\rm c\text{-}Ind}_{U(F)}^{G(F)}\psi_U\). Let \(C\) act on
\(i_*\mathcal O\) by right translations, as in the convention for
\eqref{pi:bounded}. Then for every basic \(b\) the object
\(u_b^*\bigl((i_*\mathcal O)\star\mathcal W\bigr)\) is concentrated in degree
zero, and there is an isomorphism of representations of \(G_b(F)\times C\)
\[
 u_b^*\bigl((i_*\mathcal O)\star\mathcal W\bigr)\simeq \cK_{\Phi,b}.
\]
\end{proposition}

The isomorphism depends on the choice of an identification of the localized
Whittaker sheaf with the localized generic member. The proof imposes the central character
on the Whittaker sheaf before localizing, shows that the localized Whittaker
sheaf is the localized generic member, and then reads off the regular
coefficient.

\begin{proof}
\emph{The point coefficient.} The point \(i\) factors as
\(\Spec k\to BC\xrightarrow{\,j\,}{\rm Par}_G\). The pushforward of the
structure sheaf along the first map is the regular representation \(k[C]\),
with its left translations as equivariant structure, and its right translations
give the action of \(C\); so \(i_*\mathcal O=j_*k[C]\), and by the projection
formula the pushforward from the point and the regular representation on the
residual gerbe give the same coefficient. This is the construction at the end
of \cite[\S X.1, p.~345]{iiaFS} and in \cite[\S3.1, pp.~50--51]{piHan}. Since
\(r\) is elliptic, \(C^\circ=Z^\circ\) and \((C\cap\widehat G_{\rm
der})^\circ=1\), so \(B_\Phi=C\), and \(\cK_{\Phi,b}\) is a representation of
\(G_b(F)\times C\). Suppose first that \(r\) is bounded, and put
\(\theta=r\), the semisimple parameter of \(\Phi\).

\emph{Imposing the central character.} Let \(\Lambda\), its character
\(\omega\) and \(A_\omega\) be as in \S\ref{pi:central-period-s1}. For every
compact open subgroup \(K\subset G(F)\) the space \(\Gamma_\psi^K\) is a free
\(k[\Lambda]\)-module. Indeed, each \((U(F),K)\)-double coset that supports a
nonzero invariant function gives a line, and \(\Lambda\) permutes these double
cosets freely: an element of \(\Lambda\) stabilizing one of them has valuation
zero under every rational character of \(G\), since such characters are
trivial on \(U(F)\) and have compact image on \(K\), and these valuations
separate the points of \(\Lambda\). One nonzero vector in each orbit gives a
basis. Exact averaging over compact open subgroups, or the Koszul resolution
of \(k_\omega\) over \(k[\Lambda]\), therefore gives, in degree zero,
\[
 A_\omega\star\mathcal W=u_{0!}\Gamma_{\psi,\omega},\qquad
 \Gamma_{\psi,\omega}=k_\omega\otimes_{k[\Lambda]}\Gamma_\psi ,
\]
by the linearity of the operations on strata in
\S\ref{pi:central-period-s1}. For every finite-dimensional algebraic
representation \(W\) of \(C\), the map \(j\) factors through the fiber over
\(\omega\), and extension of scalars followed by the relative action gives
\[
 (j_*W)\star\mathcal W
 \simeq {\rm For}\bigl((j_*W)\star_{A_\omega}u_{0!}\Gamma_{\psi,\omega}\bigr).
\]
Thus the character \(\omega\) is imposed exactly once. Acting with the
absolute coefficient \(j_*W\) on an object that already carries the character
\(\omega\) would instead introduce the exterior terms of
\eqref{pi:central-period-2}.

\emph{Maps out of the localized Whittaker sheaf.} Put
\(\mathcal P=\mathcal L^\omega u_{0!}\Gamma_{\psi,\omega}\), and let
\(P^\omega=\mathcal L^\omega v_!\) be as in \S\ref{pi:central-period-s1}. By
Theorem~\ref{pi:central-period-thm}(i), basic restriction identifies the image
of \(\mathcal L^\omega\) with the graded direct sums of discrete series with
semisimple parameter \(\theta\); a discrete series \(X\) on a basic form
\(G_c\) corresponds to \(P^\omega X\). Since \(\mathcal L^\omega\) is an
idempotent localization, it is left adjoint to the inclusion of its image, and
the adjunction for extension by zero from the open stratum of \(b=1\) gives
\[
 \Hom\bigl(\mathcal P,P^\omega X[n]\bigr)=
 \begin{cases}
  \operatorname{Ext}^{n}_{G(F),\omega}(\Gamma_{\psi,\omega},X), & c=1,\\
  0, & c\ne1 ,
 \end{cases}
\]
where the extension groups are those of the derived category
\(D^\omega(G(F))\) of smooth representations with central character \(\omega\)
on \(\Lambda\). Every such \(X\) on \(G\) is supercuspidal: otherwise
compatibility of the Fargues--Scholze assignment with parabolic induction
would place its semisimple parameter in a proper Levi subgroup, contrary to
the ellipticity of \(r\). The same argument shows that every irreducible
representation of \(G(F)\) with semisimple parameter \(\theta\) is
supercuspidal.

\emph{Only degree zero contributes.} The supercuspidal representations \(X\)
above are injective in the category of smooth representations of \(G(F)\)
with the character \(\omega\) on \(\Lambda\). After a real central twist we may
assume that \(X\) is unitary; we show that its contragredient \(X^\vee\) is
projective for the inverse character on \(\Lambda\). Choose a compact open
subgroup \(K\) with \(K\cap\Lambda=1\) and a nonzero \(K\)-fixed vector \(x\)
in \(X^\vee\). It defines a surjection onto \(X^\vee\) from the compact
induction from \(K\Lambda\) of the character that is trivial on \(K\) and
equal to \(\omega^{-1}\) on \(\Lambda\). The matrix coefficient map defined by
the same vector sends \(X^\vee\) into this induction, since matrix
coefficients are compactly supported modulo the center and the center modulo
\(\Lambda\) is compact. To see that the surjection splits, write
\(\pi=X^\vee\), normalize \(x\) to have norm one in a unitary realization over
\(\C\), use an inner product linear in the first variable, and give the image
of \(K\) in \(G(F)/\Lambda\) volume one. With right translation on the
induction the two maps are
\[
 v\longmapsto\bigl[g\longmapsto\langle\pi(g)v,x\rangle\bigr],\qquad
 f\longmapsto\int_{\Lambda\backslash G(F)}f(g)\,\pi(g^{-1})x\,dg ,
\]
and the integrand is independent of the lift of \(g\). Their composite is an
endomorphism of \(\pi\), hence a scalar, and pairing its value on \(x\) with
\(x\) gives
\(\int_{\Lambda\backslash G(F)}\abs{\langle\pi(g)x,x\rangle}^2\,dg>0\). So the
surjection splits, and \(X^\vee\) is a direct summand of the compact
induction. The compact induction is projective, since its Hom functor is that
of \(K\)-invariants on the category with the prescribed character on
\(\Lambda\), which is exact. Twisting back preserves this conclusion. Now
\(\Hom(Y,X)=\Hom(X^\vee,Y^\vee)\) for every smooth \(Y\) with the character
\(\omega\) on \(\Lambda\), by the invariant pairing and the admissibility of
\(X\), and smooth duality is exact, also for nonadmissible \(Y\), since
averaging over \(K\) identifies \((Y^\vee)^K\) with the dual of \(Y^K\).
Hence \(\Hom(-,X)\) is exact, \(X\) is injective, and only \(n=0\) contributes
above.

\emph{Degree zero.} In degree zero the character on \(\Lambda\) is automatic,
\[
 \Hom_{G(F),\omega}(\Gamma_{\psi,\omega},X)=\Hom_{G(F)}(\Gamma_\psi,X).
\]
The invariant measure on \(U(F)\backslash G(F)\) identifies the smooth dual
of \(\Gamma_\psi\) with the smooth induction of \(\psi_U^{-1}\). By this
duality and Frobenius reciprocity the space is
\(\Hom_{U(F)}(X^\vee,\psi_U^{-1})\), whose dimension is the Whittaker
multiplicity of \(X\) for \(\psi_U\), by \cite[Theorems 4.1 and 4.4,
pp.~6--7]{MT}. By Proposition~\ref{pi:weights-and-seeds-result1} the only
generic irreducible representation with this semisimple parameter is the
generic member \(p_\theta\) of \eqref{pi:seed}, since \((r,1)\) is a bounded
completion of \(\theta\). It is supercuspidal by the preceding argument, it has
the prescribed character on \(\Lambda\), and its Whittaker multiplicity is
one. Since the image of \(\mathcal L^\omega\) consists of graded direct sums, \(\mathcal P\) is a
direct sum of objects \(P^\omega X[n]\). A summand of any other type or in any
other degree would give a nonzero map into the corresponding
\(P^\omega X[n]\), and two copies of \(P^\omega p_\theta\) would give two
independent maps. Hence \(\mathcal P\simeq P^\omega p_\theta\).

\emph{The regular coefficient.} Since \(j_*W\star_{A_\omega}(-)\) factors
through \(\mathcal L^\omega\), the last two steps give, for every \(W\),
\[
 (j_*W)\star\mathcal W\simeq
 {\rm For}\bigl((j_*W)\star_{A_\omega}P^\omega p_\theta\bigr),
\]
where we have made one choice of the isomorphism
\(\mathcal P\simeq P^\omega p_\theta\), independently of \(W\). After basic
restriction the right side is the object \(F_W(p_\theta)\) of
Theorem~\ref{pi:central-period-thm}(i), in degree zero; we write a subscript
\(b\) for its component at \(b\). This is the action used in
\eqref{pi:bounded}. Indeed, for \(\Phi=(r,1)\) the monodromy operator is zero
and \(w=1\), and the invariant functions act on \(u_{0!}p_\theta\) through
\(\theta\): by \eqref{pi:seed} and full faithfulness of extension by zero, its
underlying object is killed by \(\mathfrak m_\theta\). If \(Z^\circ\ne1\),
Step~8 of \S\ref{pi:monodromy-open-s2} applies to
\(\mathcal M=u_{0!}p_\theta\) with its lattice character: on the surviving
gerbe the bundle restricts to \(W\) with its action of \(C\), and
\eqref{pi:central-period-1} identifies the two localizations. If
\(Z^\circ=1\), the same assertion follows directly from the orbit
identification of Step~7 there. Thus the comparison is natural in \(W\),
including its endomorphisms.

Now decompose
\[
 k[C]=\bigoplus_\lambda\lambda^\vee\boxtimes\lambda
\]
under left and right translations. Affine pushforward, the action and basic
restriction commute with this direct sum. Apply the comparison to the left
coefficients, leaving the right factor unchanged. The left factor
\(\lambda^\vee\) has central weight \(-b\) precisely when \(\lambda|_Z=b\), in
the sense of central characters, and by the rule for central weights in
Theorem~\ref{pi:central-period-thm}(i) these terms, and only these, reach the
stratum of \(b\) from the neutral stratum. They form \(R_b\), which is finite
dimensional by Lemma~\ref{pi:weight}. Consequently
\[
 u_b^*\bigl((i_*\mathcal O)\star\mathcal W\bigr)
 \simeq\bigoplus_{\lambda|_Z=b}\bigl(F_{\lambda^\vee}(p_\theta)\bigr)_b
        \otimes\lambda
 =\bigl(F_{R_b}(p_\theta)\bigr)_b\simeq\cK_{\Phi,b},
\]
by \eqref{pi:bounded}, where \(C\) acts on the second factor \(\lambda\) by the
right action.

\emph{Restoring the real central twist.} Finally let \(r\) be elliptic but
not bounded. Write \(r=r_0z\) with \(r_0\) bounded and \(z\) a real unramified
central twist, as in the elliptic case of
Proposition~\ref{pi:weights-and-seeds-result1}. Indeed, a Frobenius power
acting trivially on the diagram and centralizing the finite image of inertia
belongs to \(C\), so a further power belongs to \(Z\); removing the real
absolute values of that power gives \(r_0\). Both parameters have the same
centralizer \(C\). Choose a homomorphism \(a:G\to S\) to a split torus and a
real character \(\chi_S\) of \(S(F)\) giving this twist; such a map is
obtained from a basis of the rational characters of \(G\), by taking the
corresponding real powers of the absolute value. Write
\(\chi_b=\chi_S\circ a_b\) on \(G_b(F)\), where the maps \(a_b\) descend to
the inner forms since \(a\) is invariant under inner automorphisms.

Put \(p_0=p_{r_0}\) and \(p=p_0\otimes\chi_1\) on \(G(F)\). Twisting by
\(\chi_1\) carries the semisimple parameter \(r_0\) to \(r\)
\cite[Theorem I.9.6]{iiaFS}, and it preserves the Whittaker datum since
\(a(U)=1\). It is a bijection between the irreducible representations with
these two semisimple parameters, with inverse the inverse twist. The
argument above, from imposing the central character through the computation
of maps in degree zero, therefore applies at \(r\), with its own lattice
character \(\omega_r\), and gives
\(\mathcal P_r\simeq P^{\omega_r}p\). Indeed
Theorem~\ref{pi:central-period-thm}(i) includes parameters that are discrete
modulo the center up to a real central twist, and projectivity and
injectivity are transported by twisting. Thus the basic output at \(r\) is the
sum of the \((F^r_{\lambda^\vee}(p))_b\otimes\lambda\) over \(\lambda|_Z=b\),
where the superscript indicates the parameter of the relative action.

We show that for a \(C\)-module \(W\) of central weight \(-b\)
\[
 \bigl(F^r_W(p)\bigr)_b\simeq\bigl(F^{r_0}_W(p_0)\bigr)_b\otimes\chi_b .
\]
First let \(W\) be the restriction of an irreducible representation \(V\) of
\(\widehat G\) of this central weight. Use \eqref{pi:central-period-4} for the
graph of \(a\), with source \(p_0\boxtimes\chi_S\) on the neutral basic
component of \(G\times S\); it has the required projected parameter. Formula
\eqref{pi:central-period-1} identifies the projected localizations on the two
sides with the respective relative actions after forgetting, also with \(V\)
attached. Under the dual of the graph the representation becomes \(V\)
tensored with the character of \(\widehat S\) given by its central weight. The
modification of the torus bundle translates the component to \(a_*b\) and
keeps \(\chi_S\) in degree zero, and restriction at the output gives exactly
the displayed twist. This also holds for direct sums of such \(V\), since
\(\widehat a(\widehat S)\subset Z^\circ\).

Every irreducible \(W\) occurs in such a restriction. Indeed, the surjection
\(k[\widehat G]\to k[C]\), equivariant for the translations, and the
decomposition into matrix coefficients give an irreducible representation
\(V\) of \(\widehat G\) whose restriction contains \(W\), and \(Z\) acts on
\(V\) through the required character. Take a \(C\)-equivariant projector
\({\rm pr}_W\) onto \(W\) in \(V|_C\). It gives the equivariant matrix
\(g\,{\rm pr}_W\,g^{-1}\) on the framed orbit of \(r\), with \(g\) acting
through \(V\). This orbit is closed in the affine component, since \(r\) is
semisimple. Lift the matrix to an equivariant regular matrix on the
component, by exactness of invariants. The lift can be written as an
equivariant polynomial in finitely many values of the parameter and their
inverses, by the presentation of framed components in \S\ref{pi:one-leg-s2} and
exactness of invariants again. It need not be idempotent away from the orbit.

The graph comparison intertwines this matrix with its pullback. Indeed,
express its matrix coefficients by tensor words, inserting the Weil operators
at the specified values and contracting by the equivariant end maps. The base
change of the output in \S\ref{pi:central-period-s4} commutes with each such
insertion, contraction and composition, with no restriction to basic strata at
the intermediate steps; for a translate under the diagram, take the sum of the
translates and project to the geometric leg. This argument takes place before
the common projected localization is applied. After
\eqref{pi:central-period-1} we evaluate on the two selected orbits. The dual
of the graph sends the pair consisting of \(r_0\) and the torus parameter of
\(\chi_S\) to \(r\). Thus the two matrices there are \({\rm pr}_W\) and its
pullback, both acting by \({\rm pr}_W\) on the same space of \(V\). Taking
their images proves the displayed comparison for \(W\), and finite sums give
the general case.

Apply this to \(W=\lambda^\vee\), and tensor the comparison with the identity
of the right factor \(\lambda\). Summing over \(\lambda|_Z=b\) gives
\(\cK_{(r_0,1),b}\otimes\chi_b\), with its right action of \(C\), in degree
zero. Since the Levi subgroup of the real part is \(G\) itself, this is
\(\cK_{\Phi,b}\) by \eqref{pi:image}.
\end{proof}
\space
\space
\space

\part{Local Arithmetic Kernels and Arthur Coefficients}\label{part:local-arthur}

Part~\ref{part:local-arthur} is local. Let \(G\) be a quasi-split reductive
group over a local function field \(F\), and \(\psi=(r,\gamma_D,\gamma_A)\) a
local Arthur parameter, with centralizer \(S\) in \(\widehat G\). On each basic
class \(b\) we construct the \emph{local arithmetic kernel}
\[
\cK_{\psi,b}=\bigoplus_\pi\pi\boxtimes E_{\pi,\psi}^\vee ,
\]
a representation of \(G_b(F)\times S\). The sum runs over the irreducible
representations \(\pi\) with the semisimple parameter of \(\psi\). To
define the \emph{joint fiber} \(E_{\pi,\psi}\), first tensor the dual
enhancement of \(\pi\), on the stabilizer of a point of its orbit, with the
auxiliary character \(\epsilon\) of a finite central cover of the
centralizer of the semisimple parameter. This gives an equivariant local
system on the orbit of \(\pi\). Take the underived fiber, at the pair
\((N,e)\) of the Deligne and Arthur nilpotents of \(\psi\), of the associated
graded module of the right filtered intermediate extension of this local
system. Tensor it with the inverse cotangent determinant of the orbit of
\(N\) and remove the auxiliary character. The resulting representation
descends to the centralizer of \(\psi\)
(Definition~\ref{pi:joint-fiber-def}).

\paragraph{The kernel.}
Theorem~\ref{pi:joint-result} shows that \(\cK_{\psi,b}\) has finitely many
nonzero summands and nonnegative integral multiplicities, that it contains the
L-packet of \(\psi\) with its enhancements, and that it is the regular kernel
when \(\gamma_A=1\). It may also contain representations outside the L-packet.
Section~\ref{pi:forms} compares the kernels of groups related by central maps,
defines them on rigid inner twists, and realizes all groups with one adjoint
group on a common space.

\paragraph{The maps.}
For the comparison on the curve one needs, besides the multiplicities, all maps
between completed projective covers before invariants are taken. Sections
\ref{pi:operators}--\ref{pi:normal} treat the tempered category and the
matrix on the open orbit. They prove that the enhancements and the
resulting kernels, with their actions, do not depend on the coefficient
prime, up to the choices of Theorem~\ref{pi:coefficients-result1} and
Proposition~\ref{pi:transport-prop}.
Section~\ref{pi:arrows} constructs the two maps at a wall, which carry the
calculation to every chamber; \S\ref{pi:comparison} computes the maps between
projective covers (Theorem~\ref{pi:compact}); \S\S\ref{pi:ends}--\ref{pi:recognition}
identify projective covers with geometric modules of orbits by means of
Jacquet modules; and \S\ref{pi:evaluation} evaluates at \((N,e)\), giving the
spaces \(\Hom(E_{\pi,\psi},E_{\pi',\psi})\) with their composition
(Theorems~\ref{pi:matrices} and~\ref{pi:rigidmatrices}). When a further
nilpotent commuting with \(\psi\) is fixed, Corollary~\ref{pi:contraction} is
applied before it is fixed.

\paragraph{Signs, characters and transfer.}
Three signs occur, and they are different objects. In the Euler trace of
\(\cK_{\psi,b}\) the summand of \(\pi\) carries the \emph{relative sign}
\((-1)^{\dim O_\pi-\dim O_N}\), the parity of the dimension of the orbit of
\(\pi\) relative to the orbit of \(N\); the element \(h_A(-1)\) of \(S\) acts on
each joint fiber; and Part~\ref{part:discrete} uses a character
\(\varepsilon_\psi\) of the global centralizer. Section~\ref{pi:involution}
proves that \(h_A(-1)\) acts on \(E_{\pi,\psi}\) by the relative sign under the
hypotheses of Theorem~\ref{pi:arthur-sign-result1}. In a permutation of tensor
factors only the parity of \(\dim O_\pi\) enters.
Theorem~\ref{pi:marked-characters-result1} (\S\ref{pi:characters})
computes the relatively signed trace of \(\cK_{\psi,b}\) at every element
\(s\) of finite order of \(S\). For the trace itself, one first expresses
the result in the basis of irreducible representations and then
multiplies the coefficient of each \(\pi\) by its relative sign.
Sections~\ref{pi:stable}--\ref{pi:matching} prove stability, the standard and
twisted endoscopic character identities, and agreement with the packets of
Arthur and Mœglin \cite{introArthur,piMoe}, for the groups, inner forms and test functions specified
there: inner forms of the general linear group, split classical groups and
the pure inner forms of orthogonal groups, and the twisted general linear
group. Section~\ref{pi:products} assembles local arithmetic kernels at finitely
many places into a representation of the global centralizer.

\section{Joint fibers and the local arithmetic kernel}\label{pi:joint}

Let \(\psi\) be a local Arthur parameter with Deligne nilpotent \(N\)
and Arthur nilpotent \(e\). To every irreducible representation
\(\pi\) with the semisimple parameter of \(\psi\) we attach a finite-dimensional
algebraic representation \(E_{\pi,\psi}\) of the centralizer of
\(\psi\), the \emph{joint fiber}, and we define the \emph{local
arithmetic kernel} \(\cK_\psi=\bigoplus_\pi\pi\otimes
E_{\pi,\psi}^\vee\), as described in the introduction to this part; the
auxiliary character \(\epsilon\) is introduced in
\S\ref{pi:arthur-fibre-s3}, and the joint fiber is defined in
Definition~\ref{pi:joint-fiber-def}. Since a
covector at a point may detect an orbit larger than the orbit of the
point, \(\cK_\psi\) can contain representations outside the L-packet
of \(\psi\) (\S\ref{pi:arthur-fibre-s6}). The main result is
Theorem~\ref{pi:joint-result}: \(\cK_\psi\) is positive, of finite
length on each basic class, contains the L-packet with its
enhancements, and reduces to the regular kernel when the Arthur triple
is trivial.

\label{pi:arthur-fibre}\label{pi:arthur}

\subsection{The Deligne and Arthur nilpotents}\label{pi:arthur-fibre-s1}\label{pi:pair}

We keep the notation of Part~I: \(G\) is quasi-split over the local
function field \(F\), its dual group \(\widehat G\) carries the pinned action of
\(\Gamma\), \(Z=Z(\widehat G)^\Gamma\), and \(b\in B(G)_{\rm bas}\) is a basic
class, identified with its Kottwitz character on \(Z\)
(\S\ref{pi:three}). For an L-parameter \(\Psi\) with semisimple parameter
\(\theta\), the representations \(\pi_{\Psi,b,\lambda}\) with
\(\lambda\in{\rm Irr}(B_\Psi,b)\) are those of
Theorem~\ref{pi:ordinary}; \(\lambda\) is the enhancement and
\(\lambda^\vee\) the dual enhancement (\S\ref{pi:construction}). All Lie
algebras and coefficient varieties in this section are over
\(\C\).

A \emph{local Arthur parameter} is a triple
\[
\psi=(r,\gamma_D,\gamma_A),\qquad S=Z_{\widehat G}(\psi),\qquad
B_\psi=S/(S\cap \widehat G_{\rm der})^\circ ,
\]
in which \(r\colon W_F\to{}^LG\) is a bounded L-homomorphism with finite image on inertia, the \emph{Weil part}, and
\(\gamma_D,\gamma_A\colon\SL_2\to \widehat G\) are two commuting algebraic
homomorphisms commuting with \(r\), the \emph{Deligne} and the
\emph{Arthur} triple. For each triple write \(h_D,h_A\) for the
diagonal cocharacters and \(e_D,e_A\) for the images of the standard
upper nilpotent. The L-parameter and the semisimple parameter of \(\psi\) are
\[
\Phi_\psi=(r\,h_A(|\cdot|^{-1/2}),\gamma_D),\qquad
\theta=r\,h_D(|\cdot|^{1/2})h_A(|\cdot|^{-1/2}),\qquad K=Z_{\widehat G}(\theta).
\]
In particular a geometric Frobenius has Arthur diagonal
\(h_A(q^{1/2})\). Let \(V\subset\widehat{\mathfrak g}\) be the subspace on
which \({\rm Ad}\,\theta\) acts by the norm, as in
\S\ref{pi:construction}, and \(V^*\subset\widehat{\mathfrak g}\) the subspace on
which it acts by the inverse norm. A nondegenerate form on the derived
algebra invariant under \(\widehat G\) and the diagram action, for instance the
Killing form, pairs \(V^*\) with \(V\). If one prefers a
\emph{lowering} Deligne operator, conjugate the Deligne triple by its
Weyl element and reverse its grading everywhere. We write
\[
v=N=e_D\in V,\qquad x=e=e_A\in V^*
\]
for the Deligne and the Arthur nilpotent; the pair \((v,x)\) is the point
at which the joint fibers are taken.

The centralizer \(K\) of the semisimple parameter is reductive. Indeed the image
of \(\theta\) in the dual group extended by the finite diagram group
has finite inertia and semisimple Frobenius, and the cyclic group
generated by Frobenius has finite index in this image, so the
identity component of its Zariski closure is a torus. In particular
taking \(\theta\)-fixed vectors is exact. By \S\ref{pi:orbits} there
are finitely many \(K\)-orbits in \(V\), and each orbit \(Kw\)
corresponds to one L-parameter \(\Psi\) with semisimple parameter \(\theta\). The
retraction \(K_w\to C_\Psi\) of \S\ref{pi:orbits} pulls a dual enhancement
back to a representation of \(K_w\). This representation need not be a
local system on \(Kw\) when the central character has infinite order; after
the central correction of \S\ref{pi:arthur-fibre-s3} it gives an
equivariant local system on \(Kw\) for the finite central cover of \(K\)
used there.

For \((w,\xi)\in T^*V=V\times V^*\) the bracket \([w,\xi]\) lies in
the \(\theta\)-fixed part of \(\Lie(\widehat G_{\rm der})\), on which the form
remains nondegenerate by semisimplicity. Pairing with
\(\mathfrak k\) and using invariance, \(\langle[w,\xi],A\rangle\) is the
\(A\)-component of the moment map of \(K\) on \(T^*V\); the central
directions of \(\widehat{\mathfrak g}\) act trivially on \(V\). Hence the
\emph{moment scheme} \(Z_0\subset T^*V\) of \(K\) is the scheme of
commuting pairs, \([w,\xi]=0\), and \((v,x)\in Z_0\) because the two
triples commute.

\begin{lemma}\label{pi:arthur-fibre-lemma1}
The \(K\)-orbit of \((v,x)\) is open in the scheme \(Z_0\), which is
smooth of dimension \(\dim V\) along it. The orbit is also open in the
conormal bundle of \(Kv\) and, with the two factors exchanged, in the
conormal bundle of \(Kx\). The stabilizer \(K_{v,x}\) is the
semidirect product of \(S\) and a connected unipotent normal subgroup;
in particular \(\pi_0(K_{v,x})=\pi_0(S)\).
\end{lemma}

\begin{proof}
Decompose the bounded \(r\)-invariants of the adjoint representation
under the two commuting triples. Comparing absolute values under
Frobenius, and using that \(r\) has finite inertia and unitary
Frobenius eigenvalues, \(\mathfrak k\), \(V\) and \(V^*\) are the
weight \(0\), \(2\) and \(-2\) spaces of \(h_D-h_A\) there. In an
irreducible Deligne string the kernel of \({\rm ad}\,v\) has Deligne
weight \(m\ge0\). On this kernel the Arthur raising operator from
\(h_D-h_A\)-weight \(0\) to weight \(-2\) is the map from Arthur weight
\(m\) to \(m+2\), which is onto. Hence
\[
[\mathfrak k_v,x]=\ker({\rm ad}\,v\mid V^*)
=(T_v Kv)^\perp .
\]
So the orbit of \((v,x)\) maps onto \(Kv\), its fiber over \(v\) is
open in \((T_vKv)^\perp\), and its dimension is \(\dim
Kv+\dim(T_vKv)^\perp=\dim V\). The differential of the moment map at
\((v,x)\) has rank \(\dim\mathfrak k-\dim\mathfrak k_{v,x}\), the
dimension of the orbit, by the symplectic pairing with the orbit
directions. Thus the tangent space of \(Z_0\) at \((v,x)\) has
dimension \(2\dim V-\dim V=\dim V\), which is already realized by the
orbit. This proves smoothness and openness, first in \(Z_0\) and then
in the conormal to \(Kv\); the assertion for \(Kx\) follows by
symmetry. In particular \(Z_0\) has no embedded thickening near
\((v,x)\).

For the stabilizer, consider the diagonal triple
\(t\mapsto\gamma_D(t)\gamma_A(t)\): its grading is \(h_D+h_A\) and its
raising element is \(v+x\). This sum grading is the one used for the
retraction, while the difference \(h_D-h_A\) defines the spaces \(V\)
and \(V^*\). Since \(K_{v,x}\) fixes \(v+x\), the
weight filtration argument of \S\ref{pi:orbits} for this triple gives
a retraction of \(K_{v,x}\) with connected unipotent kernel onto its
subgroup fixing the grading. The limit fixes \(v\), \(x\) and the
opposite generator of \(v+x\). Its brackets with that generator give
the two gradings separately, and these in turn separate the two
opposite generators; so the limit centralizes both triples. Since the
Weil part is recovered from \(\theta\) after removing the gradings,
the image of the retraction is \(S\).
\end{proof}

\subsection{The graded module of an orbit}\label{pi:arthur-fibre-s2}

Let \(K'\to K\) be a finite central cover, \(O=Kw\) an orbit in \(V\)
and \(\rho\) a \(K'\)-equivariant local system on \(O\) with finite
monodromy. Regard \(\rho\) as a variation of Hodge structure of type
\((0,0)\). Let \(\mathcal M(O,\rho)\) be the \emph{right} filtered
\(\mathcal D_V\)-module underlying the Hodge module of its
intermediate extension, perverse on \(O\) in shift \(\dim O\), and let
\[
M(O,\rho)={\rm gr}^F\mathcal M(O,\rho)
\]
be its associated graded, a coherent sheaf on \(T^*V\). When \(O\) is
disconnected take the extensions from the closures of its components
with their equivariance.

Existence and uniqueness of the Hodge module follow from the structure
theorem for polarizable Hodge modules with strict support
\cite[\S15, Theorem~15.1]{iiaSchnell}, applied as follows, since
\(\rho\) is a complex local system. Put \(A_w=K'_w/(K'_w)^\circ\). The
finite cover \(K'/(K'_w)^\circ\to O\) has a rational permutation
variation of type \((0,0)\), whose fiber is the regular representation
of \(A_w\); it is polarized by the invariant positive definite form
in the permutation basis. This variation is geometric in the sense of
\cite[5.4.4]{Saito88}. Indeed let \(\overline{O}_i\) be the closure of
a component \(O_i\) of \(O\). The normalization of \(\overline{O}_i\) in
the part of the cover over \(O_i\) is finite over \(\overline{O}_i\) and
restricts to that part of the cover over \(O_i\), since the cover is
smooth and finite over \(O_i\). A resolution of its singularities
that is an isomorphism over the smooth locus then gives a projective
morphism from a smooth variety to \(\overline{O}_i\) whose restriction
over \(O_i\) is the cover, so that the variation, with its
polarization, is the direct image of the constant variation. For such
variations existence and uniqueness of the extension are already
\cite[Corollaire~5.4.5]{Saito88}. After extension of scalars to \(\C\), the
system \(\rho\) is the image of an equivariant idempotent on a direct
sum of finitely many copies of this variation. Apply Schnell's theorem
to the rational variation on each component of \(O\), with its shift
by \(\dim O\). The finite deck action and the matrix maps between the
copies extend to the Hodge modules by uniqueness of the
strict-support extension, and the image of the complex idempotent on
the resulting filtered modules is the required extension of \(\rho\).
The construction does not depend on the presentation of \(\rho\) as a
summand: maps between summands extend by the same matrix construction
and are determined on the open stratum. Equivariance and its cocycle extend from the
variation by uniqueness, after smooth pullback along the action and
the projection, since the variations pull back with the same descent
on the orbit. Infinitesimally this is strong equivariance: in the
product identification the connection along the group variable is
the trivial one. In particular every action vector field preserves
the filtration, so its symbol, of order one, annihilates the graded
module. Thus \(M(O,\rho)\) is a coherent module over the moment
scheme \(Z_0\) itself, not only over its reduced subscheme; this uses
a filtered lift of the action, not merely invariance of the
unfiltered support.

On the conormal of \(O\) itself, \(M(O,\rho)\) is the pullback of
\begin{equation}\label{pi:arthur-fibre-1}
\det T^*O\otimes\rho .
\end{equation}
In local coordinates this is the module of smooth top forms with the
variation, freely differentiated in the normal variables, by the
formula for a closed embedding of right modules
\cite[\S27, p.~38]{iiaSchnell}; the initial filtration index is
\(-\dim O\).

Near \((v,x)\), \(M(O,\rho)\) is locally free over \(Z_0\),
possibly of rank zero, also when \(O\neq Kv\). Indeed by
Lemma~\ref{pi:arthur-fibre-lemma1} the scheme \(Z_0\) is there the
homogeneous orbit of \((v,x)\), and an equivariant coherent module on a
homogeneous space is a vector bundle by descent. We always use its
underived fiber \(M(O,\rho)_{(v,x)}\). Its dimension is the
multiplicity of the conormal of \(Kv\) in the characteristic cycle of
\(\mathcal M(O,\rho)\), since the cycle is computed from generic lengths
of the graded module and \(Z_0\) is reduced there. In particular
\(M(O,\rho)_{(v,x)}\neq0\) forces \(v\in\overline O\).

\begin{lemma}\label{pi:arthur-fibre-lemma2}
The identity component of \(K'_{v,x}\) acts trivially on
\begin{equation}\label{pi:arthur-fibre-2}
(\det T_v^*Kv)^{-1}\otimes M(O,\rho)_{(v,x)} .
\end{equation}
\end{lemma}

The proof is a local calculation; it does not require the Hodge
filtration to specialize to a Morse basis.

\begin{proof}
It suffices to show that every \(A\) in the Lie algebra of the
stabilizer acts on \(M(O,\rho)_{(v,x)}\) by \(-{\rm tr}(da_v\mid
T_vKv)\), the infinitesimal character of \(\det T_v^*Kv\); here \(a\) is
the vector field of \(A\) on \(V\), so that \(a(v)=0\) and \(x\circ
da_v=0\). Work on an open subset of \(V\) in which the smooth orbit
\(Kv\) is closed. Choose action vector fields \(a_i\) which give a local
frame of the tangent bundle of \(Kv\), and local generators
\(h_1,\dots,h_c\) of the ideal of \(Kv\) whose differentials at \(v\)
form a basis of the conormal space. Expanding first along the orbit and
then in this ideal, write
\[
a=\sum f_i a_i+\sum h_j b_j
\]
with functions \(f_i\) vanishing at \(v\) and vector fields \(b_j\).
Differentiating along the orbit gives \(\sum a_i(f_i)(v)={\rm
tr}(da_v\mid T_v Kv)\). For each \(j\) differentiate in a direction
\(n_j\) with \(dh_i(n_j)=\delta_{ij}\) and pair with \(x\); since
\(x\circ da_v=0\) and \(x\) kills \(T_vKv\), this gives \(x(b_j(v))=0\).

The fiber is an ungraded vector space, spanned by the images of
homogeneous local symbols. Take such a symbol, represented by
\(m\in F_d\).
We may arrange that \(mh_j\in F_{d-1}\) for all \(j\), after changing
\(d\) and multiplying the class of \(m\) in the fiber by a nonzero
scalar. Indeed, after localization at \((v,x)\) each \(h_j\)
annihilates the symbol of \(m\), because \(Z_0\) is the conormal there.
Shrinking the base, clear the finitely many denominators by one
homogeneous polynomial in the cotangent variables that does not vanish
at \((v,x)\); since the annihilators are homogeneous, a homogeneous
part of each denominator is nonzero there. Multiplying \(m\) on the
right by a differential operator lifting that common symbol gives the
asserted representative. Since the images of such symbols span the
fiber, it suffices to compute the action on these representatives.

On right sections \(A\) acts by \(m\mapsto ma\), with the vector field
differentiating the point action, so that on a smooth top form at a
fixed point the scalar is minus the tangent trace. Now
\[
ma=\sum_i\bigl((ma_i)f_i-m\,a_i(f_i)\bigr)+\sum_j(mh_j)b_j .
\]
The terms \((ma_i)f_i\) vanish on the fiber, since \(ma_i\in F_d\) by
strong equivariance and \(f_i(v)=0\). The symbol of \((mh_j)b_j\) in
degree \(d\) vanishes at \((v,x)\), since \(b_j\) has symbol
\(x(b_j(v))=0\) there. Hence \(A\) acts on the class of \(m\) by
\(-\sum_ia_i(f_i)(v)=-{\rm tr}(da_v\mid T_vKv)\). The argument is the
same on a finite central cover.
\end{proof}

\subsection{Joint fibers at an arbitrary basic class}\label{pi:arthur-fibre-s3}

Let \(\pi=\pi_{\Psi,b,\lambda}\) have semisimple parameter \(\theta\), and let
\(O_\pi=Kw\) be the orbit of \(\Psi\). Extend the dual enhancement
\(\lambda^\vee\) to \(K_w\) through the retraction of
\S\ref{pi:orbits}. Its Lie action is scalar on the fixed central
summand and zero on the derived intersection, so it is not a local
system on \(O_\pi\) when \(b\) has infinite order. To correct this,
choose an algebraic character \(\mu\) of \(\widehat G\) whose restriction to
\(Z^\circ\) is \(b^l\) for some integer \(l\ge1\). Such \(\mu\) and
\(l\) exist: the projection of \(Z^\circ\) to the abelianization of
\(\widehat G\) has finite kernel, and characters of a subtorus extend to the
torus. Form the finite étale central cover
\[
K'=\{(k,z):k\in K,\ z^l=\mu(k)\},\qquad \epsilon(k,z)=z .
\]
Then \(\rho=\lambda^\vee\otimes\epsilon\) is trivial on
\((K'_w)^\circ\): for the full centralizer the Lie splitting is that
of Lemma~\ref{pi:weight}, and the unipotent radical acts trivially.
Hence \(\rho\) is a \(K'\)-equivariant local system on \(O_\pi\) with
finite monodromy. Let \(\widetilde S\) be the inverse image of \(S\) in
\(K'\).

\begin{definition}\label{pi:joint-fiber-def}
The \emph{joint fiber} of \(\pi\) at \(\psi\) is
\begin{equation}\label{pi:arthur-fibre-3}
E_{\pi,\psi}=
\left.(\det T_v^*Kv)^{-1}
\otimes M(O_\pi,\lambda^\vee\otimes\epsilon)_{(v,x)}
\otimes\epsilon^{-1}\right|_{\widetilde S},
\end{equation}
regarded as a representation of \(S\). For an irreducible
representation of \(G_b(F)\) whose semisimple parameter is not \(\theta\) put
\(E_{\pi,\psi}=0\).
\end{definition}

The representation of \(\widetilde S\) in \eqref{pi:arthur-fibre-3}
descends to \(S\). The deck kernel acts on the graded module through
\(\epsilon\), as it does on the dense variation, and this cancels
against \(\epsilon^{-1}\). Each \(z_0\in Z\) acts after descent by
\(b^{-1}(z_0)\), since it acts trivially on the base, on the
cotangent spaces and on the determinant. By
Lemma~\ref{pi:arthur-fibre-lemma2} the group \((S\cap \widehat G_{\rm
der})^\circ\) acts trivially, because the auxiliary twist has zero
differential on it. Thus \(E_{\pi,\psi}\) is an algebraic
\(B_\psi\)-module of central weight \(-b\), and its dual has weight \(b\).

The definition does not depend on \(\mu\) and \(l\). On the fiber
product of the covers defined by two choices, the ratio of the two
tautological characters has zero differential on all of \(K\): the
image of \(\mathfrak k\) in the abelianization lies in the
diagram-fixed subspace, which by averaging is exactly the image of
\(\Lie Z^\circ\). The ratio therefore factors through the component
group of the common cover and defines a constant equivariant local
system on all of \(V\). Tensoring with it commutes with intermediate
extension by uniqueness, and with the associated graded since the
variation is constant of type zero; its factor cancels on untwisting.
The argument respects maps of enhancements and direct sums. If \(b\) is
torsion one may simply take \(l=1\) and \(\mu=1\). The auxiliary cover
carries no rigid band data.

The same argument gives the rule for constant systems used in
\S\ref{pi:forms}. Let \(U\) be a finite-dimensional representation of
\(\pi_0K\), regarded as a constant \(K\)-equivariant local system on
\(V\). Tensoring by \(U\) commutes with intermediate extension and with the
associated graded. Write \(U=\bigoplus_d U_d\) for its decomposition
under the central subgroup \(Z\) of \(K\), where \(d\) runs over
characters of \(Z\). Each \(U_d\) is \(K\)-stable, and \(d\) is trivial
on \(Z^\circ\), so the same \(\mu\) and \(l\) serve for
\(\lambda^\vee\otimes U_d\). Hence \eqref{pi:arthur-fibre-3}, computed
with \(\lambda^\vee\otimes U|_{K_w}\) in place of \(\lambda^\vee\), is
\(E_{\pi,\psi}\otimes U|_S\), and the summand coming from \(U_d\) has
central weight \(-b+d\).

\subsection{The local arithmetic kernel}\label{pi:arthur-fibre-s4}

\begin{definition}\label{pi:arithmetic-kernel-def}
The \emph{local arithmetic kernel} of \(\psi\) at the basic class
\(b\) is the representation of \(G_b(F)\times B_\psi\)
\[
\cK_{\psi,b}
=\bigoplus_{\Psi,\lambda:\ \theta_\Psi=\theta,\ \lambda\in{\rm Irr}(B_\Psi,b)}
\pi_{\Psi,b,\lambda}\boxtimes E_{\pi_{\Psi,b,\lambda},\psi}^{\vee},
\]
the sum over conjugacy classes, with the orbit systems read in a
fixed frame. The \emph{local arithmetic kernel} of \(\psi\) is
\(\cK_\psi=\bigoplus_b\cK_{\psi,b}\), the sum over
\(B(G)_{\rm bas}\).
\end{definition}

The dual is essential: \(B_\psi\) acts on \(\cK_{\psi,b}\) with central
weight \(b\), in the positive convention of \eqref{pi:bounded}. The summands with
\(O_\pi=Kv\) are those in the L-packet of \(\psi\) (Theorem~\ref{pi:joint-result}(ii)); every
other nonzero summand has \(Kv\subset\overline{O_\pi}\), \(O_\pi\ne Kv\)
(\S\ref{pi:arthur-fibre-s2}). When \(Z\)
has positive dimension, \(B(G)_{\rm bas}\) is infinite and
\(\cK_\psi\) has in general infinitely many nonzero summands; the
finiteness below concerns one basic class.

\begin{theorem}[Local arithmetic kernel]\label{pi:joint-result}
Fix \(b\in B(G)_{\rm bas}\).
\begin{enumerate}[(i)]
\item Only finitely many summands of \(\cK_{\psi,b}\) are nonzero, and
each \(E_{\pi,\psi}\) is a genuine algebraic representation of
\(B_\psi\). Thus
\begin{equation}\label{pi:arthur-fibre-4}
 \cK_{\psi,b}
 =\bigoplus_{\Psi,\lambda:\ \theta_\Psi=\theta,\ \lambda\in{\rm Irr}(B_\Psi,b)}
     \pi_{\Psi,b,\lambda}\boxtimes E_{\pi,\psi}^{\vee}
\end{equation}
is a semisimple representation of finite length of \(G_b(F)\times
B_\psi\), with nonnegative integral multiplicities.
\item On the summands with \(\Psi=\Phi_\psi\), the representation
\(E_{\pi,\psi}^\vee\) is the restriction \(\lambda|_{B_\psi}\) of
\(\lambda\) along the surjection \(B_\psi\to B_{\Phi_\psi}\). Thus the
summands of \(\cK_{\psi,b}\) in the L-packet of \(\Phi_\psi\) are the
pairwise distinct irreducible representations
\(\pi_{\Phi_\psi,b,\lambda}\boxtimes\lambda|_{B_\psi}\) of
\(G_b(F)\times B_\psi\), each occurring once; as a representation of
\(G_b(F)\) alone, \(\pi_{\Phi_\psi,b,\lambda}\) occurs with multiplicity
\(\dim\lambda\).
\item If \(\gamma_A=1\), then \(\cK_{\psi,b}=\cK_{\Phi_\psi,b}\), the
regular kernel of Theorem~\ref{pi:ordinary}.
\item The same assertions hold on a rigid inner twist, with
the finite cover of Theorems~\ref{pi:rigid} and~\ref{pi:rigid-joint}.
\item If a further nilpotent Frobenius logarithm commuting with
\(\psi\) is fixed, the action of its stabilizer in \(S\) on
\(\cK_{\psi,b}\) is the restriction of the action of \(S\).
\end{enumerate}
Moreover, grade \(E_{\pi,\psi}\) by the parity of \(\dim O_\pi\).
The traces on \(\cK_{\psi,b}\) weighted by the relative sign
\((-1)^{\dim O_\pi-\dim Kv}\) on the summand of \(\pi\) are given at
every element \(s\in S\) of finite order by the expansion \eqref{pi:marked}, and in the cases of
Theorem~\ref{pi:arthur-sign-result1} this relative sign is the scalar
by which \(h_A(-1)\) acts on \(E_{\pi,\psi}\). Finally, on a finite
family of basic classes let \(\pi,\pi'\) have the common semisimple
parameter \(\theta\) of \(\psi\). Extend their completed projective
covers \(P_\pi,P_{\pi'}\) by zero, and write \(\mathcal H(P_\pi,P_{\pi'})\)
for the full framed morphism cohomology, characterized by
\[
  (D\otimes\mathcal H(P_\pi,P_{\pi'}))^K
       =\bigoplus_j{\rm Hom}^j(P_\pi,T_D P_{\pi'})
       \qquad(D\in{\rm Rep}(K)).
\]
Sum this cohomology by parity and take its underived fiber at
\((N,e_A,z_0)=(v,x,z_0)\) in the coordinates of
\S\ref{pi:positive-coordinate}, where \(z_0\) is any nilpotent in
\(\Lie S\); take \(z_0=0\) when no further logarithm is fixed. For one
compatible choice of the identifications
\(u_\pi\) of Theorem~\ref{pi:matrices}, the result is
\(\Hom(E_{\pi,\psi},E_{\pi',\psi})\), compatibly with composition,
parity and the action of the stabilizer. On a fixed rigid inner twist
and its compatible pure changes the same holds in the form of
Theorem~\ref{pi:rigidmatrices}.
\end{theorem}

The assertions (i)--(iii) and (v) are proved here and (iv) in
\S\ref{pi:joint-rigid-section}. The assertion on maps is
Theorems~\ref{pi:matrices} and~\ref{pi:rigidmatrices}; the traces and
the sign are treated in \S\S\ref{pi:involution}--\ref{pi:characters}.
No argument for (i)--(v) uses these later theorems.

\begin{proof}[Proof of (i), (ii), (iii) and (v)]
(i) There are finitely many orbits by \S\ref{pi:orbits}, and for each
\(\Psi\) finitely many \(\lambda\in{\rm Irr}(B_\Psi,b)\) by
Lemma~\ref{pi:weight}. Each \(E_{\pi,\psi}\) is a genuine
\(B_\psi\)-module by \S\ref{pi:arthur-fibre-s3}.

(ii) If \(O_\pi=Kv\) we may take \(w=v\), and then \(\Psi=\Phi_\psi\)
up to conjugacy. The graded bundle \eqref{pi:arthur-fibre-1} at
\((v,x)\) gives precisely
\begin{equation}\label{pi:arthur-fibre-5}
E_{\pi,\psi}^\vee=\lambda|_{S}.
\end{equation}
It remains to see that \(B_\psi\to B_{\Phi_\psi}\) is surjective; then
the restrictions of the irreducible \(\lambda\) stay irreducible and
pairwise distinct. Put \(D=Z_{\widehat G}(r,\gamma_D)\). Since \(r\) is bounded,
the real part can be recovered from the commuting Weil homomorphism as
in \S\ref{pi:ordinary-kernel-s2}, and the full centralizer of
\(\Phi_\psi\) is \(C_0=Z_D(h_A)\). The orbit of \(e_A\) under
\(C_0^\circ\) is open in the degree-two part of \(\mathfrak d\) for
\(h_A\), because raising from degree zero is surjective. Every
component of \(C_0\) preserves this orbit, by uniqueness of the open
orbit, and therefore meets the stabilizer of \(e_A\) in \(C_0\), which
is \(S\). In the quotient \(B_{\Phi_\psi}\) the image of \(Z^\circ\subset
S\) already covers the identity component by the Lie splitting. This
proves surjectivity.

(iii) When \(\gamma_A=1\), \(x=0\) and \(v\) lies in the open orbit of
\(V\) (Lemma~\ref{pi:unique-open}). A nonzero fiber requires
\(v\in\overline{O_\pi}\) (\S\ref{pi:arthur-fibre-s2}), so only the
open orbit contributes. Moreover \(B_\psi=B_{\Phi_\psi}\), and
\eqref{pi:arthur-fibre-5} gives exactly \(\cK_{\Phi_\psi,b}\).

(v) Keep \eqref{pi:arthur-fibre-3} and pull the action back to the
subgroup preserving the additional datum, for instance \(Z_S(z_0)\) for
a logarithm \(z_0\) acting by conjugation. No new orbit classification
is made.
\end{proof}

\subsection{The spherical line}\label{pi:arthur-fibre-s5}\label{pi:spherical}

\begin{proposition}[The spherical line]\label{pi:spherical-prop}
Let \(G\) be unramified with hyperspecial subgroup \(H\), take an
integral Borel pair and the unramified Whittaker datum compatible with
\(H\): on each simple relative root quotient \(U_a/U_{2a}\), with
\(U_{2a}=1\) if \(2a\) is not a root, the character is trivial on the
integral lattice and nontrivial on its first enlargement by a
uniformizer, in the root-field coordinates of the pinning, as in
Casselman--Shalika \cite[\S3, p.~219]{piCS}. Let \(b=0\) be
the trivial class. Then \((\cK_{\psi,0})^H\) is the trivial
one-dimensional \(B_\psi\)-module if \(r\) is unramified and
\(\gamma_D=1\), and is zero otherwise. When it is nonzero, it is even
for the parity grading of Theorem~\ref{pi:joint-result}, and it remains
the trivial module after restriction to the stabilizer of a further
nilpotent Frobenius logarithm (Theorem~\ref{pi:joint-result}(v)).
\end{proposition}

\begin{proof}
A member with an \(H\)-fixed vector has unramified semisimple parameter,
by the Satake isomorphism, and the inertia of the semisimple parameter is
the inertia of \(r\); so if \(r\) is ramified there is no such member.
Let \(r\) be unramified. By the Satake isomorphism and the compatibility
of the semisimple assignment with torus induction, there is exactly one
irreducible representation of \(G(F)\) with semisimple parameter
\(\theta\) and an \(H\)-fixed vector, and this vector is unique up to
scalars. It remains to determine its orbit and its enhancement.

Write the inducing character in the dominant chamber as a unitary
character times its positive real part. On the Levi subgroup cut out by
this positive part, let \(\sigma\) be the spherical summand of the
unitary principal series. The spherical member is the positive quotient
obtained from \(\sigma\), by del Castillo--Henniart--Lomelí
\cite[Propositions~5.3--5.4]{pidCHL}; the Levi contains the chosen
torus and inherits the compatible hyperspecial subgroup and Whittaker
datum. We show that the Whittaker functional of the unitary principal
series does not vanish on its spherical line, also at a singular
unitary character.

By Casselman--Shalika \cite[\S\S3--4 and Theorem~5.4, p.~227]{piCS},
the value of this functional on the spherical vector is, up to a nonzero
measure factor, the product of the rank-one spherical factors. We
compute these factors directly, in the conductor convention of the
statement. In each rank-one calculation write \(Q\) for the residue
cardinality of the ground field of that factor and \(z\) for the value of
the unramified character on the positive rank-one translation, and give
the integral unipotent subgroup volume one. Thus \(|z|=1\).

For a factor of type \({\rm SL}_2\), the integrals of the additive
character over the integral ball and its successively larger balls are
\(1,0,0,\ldots\), and the spherical section has the value
\((Q^{-1}z)^j\) on the \(j\)-th shell, starting with \(j=0\) on the
integral ball. The factor is \(1-Q^{-1}z\).

For a factor of type \({\rm SU}_3\), attached to an unramified quadratic
extension, write the upper unipotent coordinates as \((u,y)\) in the
extension, with \(y+\bar y=-u\bar u\); the character is a character of
\(u\) with conductor the ring of integers of the extension. On the set
where \(v(y)\ge-j\), \(j\ge0\), the allowed \(u\) are those with
\(v(u)\ge-\lfloor j/2\rfloor\), since the trace maps the fractional ideal
of valuation \(-j\) onto the ground-field ideal of the same valuation;
over each allowed \(u\) the fiber in \(y\) has measure \(Q^j\) in the
line of trace zero. The integrals of the character over these nested
sets are therefore \(1,Q,0,0,\ldots\). On the \(j\)-th shell the
spherical section has the value \((Q^{-2}z)^j\), by the rank-one
decomposition of \cite[\S3, pp.~217--219]{piCS} (the last row has norm
\(Q^j\) in the ground-field normalization). Thus the factor is
\[
 1+(Q-1)Q^{-2}z-Q^{-3}z^2=(1+Q^{-1}z)(1-Q^{-2}z).
\]

These shell computations use the stabilized integral; equivalently, one
starts in the chamber of convergence and continues by holomorphy
\cite[Proposition~2.1, p.~214]{piCS}. All the factors are nonzero for
\(|z|=1\), and the calculation involves no division by two, so it holds
in every residue characteristic.

Hence \(\sigma\) is generic: the unitary induction is semisimple, its
only spherical line lies in \(\sigma\), and the Whittaker functional does
not vanish there. As a summand of a tempered induction from the torus,
\(\sigma\) has trivial Deligne triple by the branching calculation
(\S\ref{pi:chambers}), and as the generic summand it has trivial
enhancement by Theorem~\ref{pi:ordinary}. Both properties pass to the
positive quotient (\S\ref{pi:ordinary-kernel}). Thus the spherical
member has orbit \(\{0\}\) and trivial enhancement. By the support
condition of \S\ref{pi:arthur-fibre-s2} its joint fiber is zero unless
\(v=0\), that is \(\gamma_D=1\), and then \eqref{pi:arthur-fibre-5}
shows that it is the trivial line. The orbit \(\{0\}\) has dimension
zero, so the line is even, and the restriction of
Theorem~\ref{pi:joint-result}(v) keeps a trivial module trivial.
\end{proof}

\subsection{A summand outside the L-packet, on another basic class}\label{pi:arthur-fibre-s6}

The following example shows that \(\cK_{\psi,b}\) can contain members
outside the L-packet of \(\Phi_\psi\), and that such members can lie on
a different basic class.

Let \(\widehat G=\mathrm{Sp}_{2n}\) with \(n\ge2\) and the split root datum, so
that \(G\) is split adjoint of type \(B_n\). Let \(\psi\) act on the
standard representation as
\[
({\rm Std}_D\otimes\mathbb C^{n-1})\oplus {\rm Std}_A
\]
with a nondegenerate symmetric multiplicity form, multiplied on both
summands by the same quadratic or trivial Weil character, possibly
wildly ramified. Write \(E\) for the \(q^{1/2}\)-eigenspace of the
semisimple parameter at geometric Frobenius, after removal of that character;
the dual space has eigenvalue \(q^{-1/2}\). Then \(K={\rm GL}(E)\) and
\(V={\rm Sym}^2 E^\vee\). In dual bases the two operators are \(v={\rm
diag}(1,\ldots,1,0)\) and \(x={\rm diag}(0,\ldots,0,1)\). Write \(d\)
and \(a\) for the two determinant characters of \(S={\rm O}_{n-1}\times
{\rm O}_1\), and put \(m=n(n+1)/2=\dim V\). The orbits are the ranks
\(i=0,\dots,n\), with reductive stabilizer quotient \({\rm O}_i\times{\rm
GL}_{n-i}\); on rank \(i>0\) the local system is either the trivial or the determinant character, denoted \(+\) or \(-\). The following table
lists \emph{all} nonzero joint fibers. The degree column is \(\dim
O_\pi\), and the last column is the central value, which selects the
basic class.
\begin{equation}\label{pi:arthur-fibre-6}
\begin{array}{c|c|c|c}
(i,\lambda)& E_{\pi,\psi}^\vee &\text{degree}&-I\\ \hline
(n-1,+)&1&m-1&1\\
(n-1,-)&d&m-1&(-1)^{n-1}\\
(n,-)&da&m&(-1)^n
\end{array}
\end{equation}

Indeed the orbits are classified by rank, by congruence, and the
central value of the determinant local system on rank \(i\) is \((-1)^i\).
Ranks below \(n-1\) fail the support condition, and the two systems on the
orbit of \(v\) give \eqref{pi:arthur-fibre-5}. On rank \(n\) the constant
system extends to the constant module on \(V\), whose symbol vanishes
at every nonzero covector.

For the determinant system on rank \(n\) consider the finite cover
\(u^2=\det(w)\), on which \(g\in{\rm GL}(E)\) acts on \(u\) by
\(\det(g)^{-1}\). Restrict to the open set of ranks at least \(n-1\).
The determinant is a coordinate \(t\) near \(v\), since the top minor
is invertible. The cover is smooth, and the odd summand of its constant
perverse direct image is the required intermediate extension: in a
transverse disc the odd stalk and costalk at zero vanish by
ramification and proper duality. By strictness of projective direct
image and uniqueness of intermediate extension this holds also for the
filtered lift \cite[Theorem~16.1 and \S28, Laumon's
formula]{iiaSchnell}. Over the nonzero conormal the derived symbol
pullback of the zero section has as equations the \(m-1\) tangential
covector components and \(2u\xi_t=0\), with \(\xi_t\) invertible.
They form a regular sequence, so only the top-form line of the cover
remains, in degree zero, and it is odd under the deck
involution. Its quotient by the cotangent determinant of the orbit is
the conormal line of \(u=0\) on the cover, which gives \(da\) on block
orthogonal matrices; dualizing leaves the character unchanged. This
proves \eqref{pi:arthur-fibre-6}.

For \(n=2\) twisting the local system on the full-rank orbit by its determinant
interchanges a zero and a nonzero joint fiber within the split class;
that twist cannot come from tensoring the joint fiber with a fixed
one-dimensional representation. For \(n=3\) the member outside the
L-packet lies on the other basic class. In both cases \(h_A(-1)\)
acts by the relative degree sign \((-1)^{\dim O_\pi-\dim Kv}\). These
computations use only the dual root datum, also in residue
characteristic two.
\space

\section{Central maps and rigid inner forms}\label{pi:forms}

We compare joint fibers under central maps of groups
(\S\ref{pi:joint-forms}), define them on rigid inner twists
(\S\ref{pi:joint-rigid-section}), construct maps between regular
kernels and, separately, between local arithmetic kernels of groups
related by a central map (\S\ref{pi:kernel-maps}), and realize all groups with a given adjoint
group on one common space (\S\ref{pi:simultaneous}). The correction for
a change from inner forms to rigid inner twists is made once, on the
centralizer of the semisimple parameter, and then applies to all
stabilizers, including those of the summands outside the L-packet. We
construct the maps on the full spaces, since a product of local
arithmetic kernels uses their compositions.

\subsection{Central restriction of joint fibers}\label{pi:joint-forms}

We show that the local arithmetic kernel is compatible with central
maps, twists and changes of Whittaker datum, exactly as the regular
kernel is by \S\ref{pi:central-branching}. Keep the central map
\(f\colon G_1\to G_2\), the basic classes \(b_1\mapsto b_2\) and the dual
map \(s\colon \widehat G_2\to \widehat G_1\) of \S\ref{pi:central-branching}, and
write \(f^*\) for the restriction of smooth representations along \(f\).

\begin{proposition}[Central restriction]\label{pi:joint-forms-prop1}
Let \(\psi_2\) be a local Arthur parameter for \(G_2\) and \(\psi_1\) its
image under \(s\), and let \(s_B\colon B_{\psi_2}\to B_{\psi_1}\) be the
induced map. Then as \(G_{1,b_1}(F)\times B_{\psi_2}\)-modules
\begin{equation}\label{pi:joint-branch}
 (1\times s_B)^*\cK_{1,\psi_1,b_1}
 \simeq(f\times1)^*\cK_{2,\psi_2,b_2}.
\end{equation}
The isomorphism includes the summands outside the L-packet, preserves
the parity of the orbit dimensions, and commutes with restriction to
the stabilizer of a compatible further nilpotent Frobenius logarithm
(Theorem~\ref{pi:joint-result}(v)).
\end{proposition}

\subsubsection{Proof of Proposition~\ref{pi:joint-forms-prop1}}\label{pi:central-branching-s3}

The two semisimple parameters specify the same \(V,V^*\) and pair \((v,x)\) in the
common derived Lie algebra. Use the same invariant pairing. The map \(K_2\to
K_1\) of centralizers of the semisimple parameters induces equality of the connected images acting
there: on Lie algebras this follows by the invariant splitting into derived and
fixed central summands. Thus a \(K_1\)-orbit \(O\) is a disjoint union of
finitely many \(K_2\)-orbits \(O'\), open and closed in \(O\), all of the same
dimension. They correspond exactly to the L-parameters of \(G_2\) at
\emph{this} semisimple parameter that lift the L-parameter of \(O\), by the
orbit calculation (\S\ref{pi:arthur-fibre-s1}). Each such \(O'\) is an
index of the sum \eqref{pi:central-branching-5} below, possibly with
zero joint fibers.

Choose \(w\) in each \(O'\) and use a common triple completion there, possible
by the derived identification. Both the unipotent retraction and the fixed
central quotient commute with \(s\). The restriction of the local system
\(\lambda_1^\vee\) therefore gives exactly \(s^*\lambda_1^\vee\) on the
centralizer of the L-parameter at \(w\). For basic classes of infinite
order choose the auxiliary character for group one as in
\S\ref{pi:arthur-fibre-s3} and pull it back along \(s\) with the same
power; this gives one finite-monodromy calculation for both groups. On \(O'\) write the
positive multiplicity space as in \eqref{pi:central-branching-4}, now with the map of centralizers of the L-parameters at \(w\). Its \emph{dual} multiplies the
constituent \(\lambda_2^\vee\) in the restricted local system. All constituents
at this stage have the required weight at \(b_2\).

Restriction of equivariance keeps the underlying differential module.
Intermediate extension from \(O\) after breaking up its system is the direct
sum of the extensions from \(O'\), even if closures meet. Indeed each is a
strict-support extension from connected components of the same open stratum and
the direct sum has no subobject or quotient on its complement. The
identification respects the type-zero filtrations by uniqueness. Taking the symbol, its underived fiber at \((v,x)\) and the inverse cotangent determinant commutes with
the sums, and the normalizing line agrees because the tangents of the two
orbits at \(v\) are the same. The twists on the finite covers cancel on both
sides. Finally dualize. The result on the multiplicity space of a given irreducible
representation \(\pi_1\) is precisely
\begin{equation}\label{pi:central-branching-5}
s_B^*(E^1_{\pi_1,\psi_1})^\vee
\simeq \bigoplus_{O',\lambda_2}
{\rm Hom}_{B_{2,O'}}(\lambda_2,s_{B,O'}^*\lambda_1)
\otimes (E^2_{\pi_2,\psi_2})^\vee .
\end{equation}
Here \(B_{2,O'}\) is the group \(B\) of the L-parameter of \(G_2\) at the chosen
\(w\in O'\), \(s_{B,O'}\colon B_{2,O'}\to B_{1,O}\) is the map induced by \(s\),
and \(\lambda_1\) is transported to \(w\). The left side is the pullback of
the dual \((E^1_{\pi_1,\psi_1})^\vee\). The centralizer of \(\psi\) acts
trivially on the multiplicity spaces, since they are spaces of intertwiners
for the restriction of the local systems on the orbits, and this constant
factor passes through intermediate extension. Combining \eqref{pi:central-branching-5} with
\eqref{pi:central-branching-4} proves \eqref{pi:joint-branch}.
The same argument applies after restriction to the stabilizer of a
compatible further commuting Frobenius logarithm. \hfill\(\square\)

\subsubsection{Products, twists and change of datum}

For the Arthur construction the spaces and groups are products. The exterior
product of the intermediate extensions is the intermediate extension on the
product, by the strict support and cosupport inequalities on the product
strata. Their type-zero lifts agree by uniqueness and the exterior filtered
module has the tensor product filtration, giving the exterior product on
symbols. Determinants multiply and one can use the product of the finite
covers. We apply \eqref{pi:joint-branch} to the two graphs in
\S\ref{pi:central-branching-s4}.

The character graph gives simultaneous twisting. Let \(z\colon W_F\to
Z(\widehat G)\) be a cocycle with bounded image. Its restriction to
inertia has finite image, since a complex Lie group has no small
subgroups, so \(z\psi=(zr,\gamma_D,\gamma_A)\) is again a local Arthur
parameter. It has the same centralizer, the same group \(K\) and the
same spaces \(V,V^*\) as \(\psi\), since \(z\) is central. We show that
\begin{equation}\label{pi:joint-twist}
 \cK_{z\psi,b}\simeq\cK_{\psi,b}\otimes\chi_z
\end{equation}
as \(G_b(F)\times B_\psi\)-modules, where \(\chi_z\) is the smooth
character of \(G_b(F)\) attached to \(z\) below, acting on the smooth
factor.

First let \(z=\widehat c\circ w\) for a homomorphism \(c\colon G\to T_1\)
to a torus and a bounded parameter \(w\) of \(T_1\), and put
\(\chi_z=\chi_w\circ c\), where \(\chi_w\) is the character of
\(T_1(F)\) attached to \(w\) by torus reciprocity. Apply
\eqref{pi:joint-branch} to the graph of \(c\), with the image of \(b\) on
\(T_1\) and the product of \(\psi\) and \(w\) on \(G\times T_1\). The dual
graph multiplies \(\psi\) by \(z\). The torus factor has a single
enhancement at the image of \(b\), unchanged when its Weil parameter
changes. Restricting the product identity to the first dual factor
therefore gives \eqref{pi:joint-twist}, with the enhancement action
unchanged.

Not every bounded central cocycle is of this form: for split
\({\rm PGL}_2\) a quadratic character of \(W_F\) takes values in
\(Z(\widehat G)=\mu_2\), while \({\rm PGL}_2\) has no nontrivial
homomorphism to a torus. In general put \(A=G_{\rm ad}\), embed
\(Z(A_{\rm sc})\) in an induced torus \(T_0\) by a permutation lattice
surjection, and put
\[
 P=A_{\rm sc}\times^{Z(A_{\rm sc})}T_0,\qquad
 H=G\times_A P,\qquad q\colon H\longrightarrow G,\qquad
 T=H/H_{\rm der},
\]
with \(q\) the first projection; the same groups are used in
\S\ref{pi:simultaneous}. The map \(q\) is a central extension by the
torus \(T_0\) inducing the identity of \(A\), so \(H\) is connected
reductive. The graph of \(A_{\rm sc}\to G_{\rm der}\) in \(H\) contains
all root groups and has torus quotient, so \(H_{\rm der}\simeq A_{\rm
sc}\) is simply connected and \(Z(\widehat H)=\widehat T\) is connected. Let
\(a\) be the adjoint torsor of \(b\), and take a basic lift \(b_P\) of
\(a\) with its identification, which exists since \(Z(P)=T_0\) is a
torus (\S\ref{pi:rigid-weights-s3}). Then \(b_H=b\times_a b_P\) is an
\(H\)-object by flat local trivialization, basic since the bands are
central, and \(q_*b_H=b\). The map \(q\colon H_{b_H}(F)\to G_b(F)\) is open
by smoothness and onto by Hilbert's Theorem~90 for the induced torus
\(T_0\).

The dual map \(q^\vee\) takes \(Z(\widehat G)\) into \(Z(\widehat
H)=\widehat T\), so \(q^\vee z\) is a bounded parameter of \(T\). Let
\(\chi_{q^\vee z}\) be its character of \(T(F)\), pulled back to
\(H_{b_H}(F)\). It is trivial on \(T_0(F)\). Indeed, by functoriality of
torus reciprocity its restriction to \(T_0(F)\) is attached to the image
of \(q^\vee z\) under the dual of \(T_0\to T\). On dual maximal tori,
with \(T_H=q^{-1}(T_G)\) for a maximal torus \(T_G\) of \(G\), the
composite of \(q^\vee|_{Z(\widehat G)}\) with this dual is the restriction
of the dual of the composite \(T_0\to T_H\to T_G\), which is trivial.
Hence \(\chi_{q^\vee z}\) descends to a smooth character
\(\chi_z\) of \(G_b(F)\). For \(z=\widehat c\circ w\) as above this is
\(\chi_w\circ c\): the map \(c\circ q\) factors through a map \(T\to
T_1\), whose dual is \(q^\vee\circ\widehat c\). Two choices of \(T_0\) and
\(b_P\) give the same character. Indeed, pull both characters back to
the fiber product over \(G\) of the two groups \(H\), whose derived group
is again \(A_{\rm sc}\) and whose kernel over \(G\) is the product of the
two induced tori; there both are attached to the image of \(z\) under
the same dual map.

Now \(q^\vee(z\psi)=(q^\vee z)\,q^\vee\psi\), and the case of the map
\(H\to T\) gives
\[
 \cK_{q^\vee(z\psi),b_H}\simeq\cK_{q^\vee\psi,b_H}\otimes\chi_{q^\vee z},
\]
with the same action of the centralizer. Central multiplication
changes neither the centralizers nor the maps between them. Applying
\eqref{pi:joint-branch} to \(q\) at \(\psi\) and at \(z\psi\) therefore
gives
\[
 (q\times1)^*\cK_{z\psi,b}\simeq(q\times1)^*(\cK_{\psi,b}\otimes\chi_z).
\]
Since \(q\) is onto on points, this is \eqref{pi:joint-twist}. All these
identifications commute with restriction to the stabilizer of a further
commuting Frobenius logarithm.

The other graph gives central
translation, in the notation of \eqref{pi:central-branching-7},
\[
  \cK_{\psi,b+i d}\simeq\cK_{\psi,b}\otimes\lambda_d .
\]
When the center is a torus the character $\lambda_g$ for a change
of Whittaker datum is constant across the orbits in the
sense of \eqref{pi:central-branching-8}. On local systems it acts by tensoring
with a constant
equivariant system through the component group on \emph{all} of \(V\). It
passes through the filtered extension and symbol by the rule for constant
systems of \S\ref{pi:arthur-fibre-s3}. Dualization gives the inverse factor
\(\lambda_g^{-1}\) on \(E^\vee_{\pi,\psi}\) for a fixed representation \(\pi\),
as in \eqref{pi:central-branching-8}.

\subsection{Rigid inner forms}\label{pi:joint-rigid-section}

We now pass from basic classes to a rigid inner twist \(x\),
with the band, the identified form and the enhancements of
Theorem~\ref{pi:rigid}. The common correction of
Proposition~\ref{pi:rigid-weights-result1} can be applied before any
symbol is taken, so the joint fiber on a rigid inner twist is defined
directly by the rigid enhancement, and then compared with the basic
construction.

\subsubsection{The joint fiber on a rigid inner twist}\label{pi:rigid-weights-s2}

We use the notation \(A_D^+=p_D^{-1}(A)\) and \(\overline A_D=\pi_0(A_D^+)\) of
\S\ref{pi:rigid-weights} for subgroups \(A\subset\widehat G\). Given rigid
enhancements at \(x\) for all L-parameters over \(\theta\), use
\(K=Z_{\widehat G}(\theta)\), \(V\) and the pair \((v,\xi)\) of
\S\ref{pi:arthur-fibre-s1}; here the Arthur operator is written \(\xi\),
since \(x\) denotes the rigid inner twist. For the orbit \(O=Kw\) take the \emph{dual rigid enhancement itself} on the
stabilizer in \(K_D^+\), via the retraction of \S\ref{pi:orbits}. The retraction induces an
isomorphism on component groups also upstairs, since the unipotent radical
lifts uniquely through a central isogeny in characteristic zero. Use this
finite local system \(\rho\), and take as the coefficient of the
corresponding representation of \(G_x(F)\) the \(\overline S_D\)-module
\begin{equation}\label{pi:rigid-weights-2}
\left(
(\det T_v^*Kv)^{-1}\otimes M(O,\rho)_{(v,\xi)}
\big|_{S_D^+}
\right)^\vee,\qquad S=Z_{\widehat G}(\psi).
\end{equation}
Here \(M\) is the same right filtered intermediate-extension symbol as in the
basic construction (\S\ref{pi:arthur-fibre-s3}). The normalized fiber kills the
identity component by Lemma~\ref{pi:arthur-fibre-lemma2}.
Its central character is \(\chi_x\), since \(p_D^{-1}Z\) acts on the local
system, hence on its whole intermediate extension, by \(\chi_x^{-1}\).
Inflation to a larger band gives the same system with pulled back equivariance,
hence the same inflated action.

When \(x=x_b\), \eqref{pi:rigid-weights-2} is \eqref{pi:rigid-weights-1}
applied to the \emph{output} of the basic construction. To see this take \(\mu=l\nu_b\)
integral in additive character notation in the auxiliary cover
(\S\ref{pi:arthur-fibre-s3}). On \(K_{D'}^+\) the map to that cover is
\(k\mapsto(p_{D'}k,\epsilon_b(k))\). Pulling the basic finite system back along
it gives exactly
\[
p_{D'}^*\lambda^\vee\otimes\epsilon_b .
\]
This is the input to \eqref{pi:rigid-weights-2}. The map to the auxiliary cover
need not reach every component. The pulled back action on the underlying
variation suffices, since the descent after untwisting is already proved in the
basic construction. Before the final dual in \eqref{pi:rigid-weights-2}
the normalized symbol on the cover is
\(p_{D'}^*E_{\pi,\psi}\otimes\epsilon_b\), since the basic untwisting has
been omitted. Dualizing gives
\(p_{D'}^*E_{\pi,\psi}^\vee\otimes\epsilon_b^{-1}\), which is exactly
\eqref{pi:rigid-weights-1} applied to \(E_{\pi,\psi}^\vee\). Thus the comparison
includes the summands outside the L-packet, with their entire actions. It also commutes with the final
restriction to the group preserving a fixed further Frobenius logarithm.

\begin{theorem}\label{pi:rigid-joint}
Let \(\cK_{\psi,x}\) be the sum of Definition~\ref{pi:arithmetic-kernel-def}
on the rigid inner twist \(x\), with the dual fibers \eqref{pi:rigid-weights-2}
as coefficients. It is semisimple of finite length, with positive
action of \(\overline S_D\) of central character \(\chi_x\). On the
summands in the L-packet of \(\psi\) the dual joint fibers are the
pullbacks of the positive rigid enhancements along the surjection
\(\overline S_D\to\pi_0(p_D^{-1}C_{\Phi_\psi})\). If \(\gamma_A=1\), the
kernel \(\cK_{\psi,x}\) is the regular kernel \(\cK_{\Phi_\psi,x}\) of
Theorem~\ref{pi:rigid}. It respects enlargement of the band, products,
twists by central cocycles with bounded image, and change of datum. For compatible rigid objects and the map \(s^+\) of
\eqref{pi:rigid-kernels-5} on the centralizers of \(\psi\),
\begin{equation}\label{pi:joint-rigid-branch}
 (1\times s^+)^*\cK_{\psi_1,x_1}
 \simeq(f\times1)^*\cK_{\psi_2,x_2}.
\end{equation}
\end{theorem}
\begin{proof}
Write \(K_D^+=p_D^{-1}K\), use the superscript \(+\) also for the
inverse images in \(\widehat G_D\) of stabilizers and centralizers, and
write \(\Phi_w\) for the L-parameter at \(w\in V\). The proof tests
components upstairs on the open conormal, and reduces branching to the
branching \eqref{pi:rigid-kernels-5} of regular kernels by decomposing
the finite stabilizer representations on the finer orbits.

\emph{The action.} The kernel of the retraction \(K_w\to C_{\Phi_w}\)
lifts isomorphically to the unipotent radical of \(K_w^+\), since the
isogeny \(p_D\) is an isomorphism on the unipotent root groups of the
ambient parabolic, hence on its unipotent radical. Thus the local system
on \(Kw\) is obtained from the dual of the representation of
\(\pi_0(C_{\Phi_w}^+)\) given by Theorem~\ref{pi:rigid}. The group
\(p_D^{-1}Z\) acts on this system by the scalar \(\chi_x^{-1}\), hence
by the same scalar on its intermediate extension, and trivially on the
determinant. Lemma~\ref{pi:arthur-fibre-lemma2} now gives an action of
\(\overline S_D=\pi_0(S_D^+)\) on \eqref{pi:rigid-weights-2}, of central
character \(\chi_x\) after dualizing. Finiteness follows from the
finiteness of the set of orbits and of the component groups.

\emph{The L-packet.} For \(w=v\), formula \eqref{pi:arthur-fibre-1}
cancels the determinant. Moreover the orbit \(K_v^\circ\cdot\xi\) of
\(\xi=e_A\) is open in \((T_vKv)^\perp\) by the raising calculation in
the proof of Lemma~\ref{pi:arthur-fibre-lemma1}, and it is the unique
open orbit there. Since \((K_v^+)^\circ\) maps onto \(K_v^\circ\), every
component of \(K_v^+\) meets \(K_{v,\xi}^+\). The unipotent kernels of
the retractions at \(v\) and at \((v,\xi)\) are connected also upstairs.
Consequently \(\pi_0(S_D^+)\to\pi_0(C_{\Phi_\psi}^+)\) is onto, and the
coefficients are the inflated positive rigid enhancements;
they remain irreducible and pairwise distinct. If \(\gamma_A=1\), the
support condition at the open orbit \(Kv\) discards every other orbit,
as in the proof of Theorem~\ref{pi:joint-result}(iii).

\emph{Branching.} Fix a member on group one with positive rigid
enhancement \(\lambda_1\) on the orbit \(O\). Decompose \(O\) into the
open and closed orbits \(O'\) of group two, as in the proof of
Proposition~\ref{pi:joint-forms-prop1}. The map of dual groups for the
quotients by the two bands maps the inverse images of the stabilizers at
each \(w\in O'\) to one another and commutes with the grading limits.
Put \(A_{i,w}=\pi_0(C_{\Phi_{i,w}}^+)\) and write \(s_w^+\colon
A_{2,w}\to A_{1,w}\) for the resulting map. On \(O'\) the system with
restricted equivariance has fiber
\[
 \bigoplus_{\lambda_2\in{\rm Irr}(A_{2,w},\chi_{x_2})}
 {\rm Hom}_{A_{2,w}}(\lambda_2,(s_w^+)^*\lambda_1)^\vee
 \otimes\lambda_2^\vee ,
\]
with the right central characters by their functoriality. The first
factor is a constant system with trivial equivariance. Intermediate
extension is additive on these components, even when their boundaries
meet, and the cotangent determinant at \(v\) is common to the two
actions. Taking the normalized symbol fiber and dualizing therefore puts
the Hom space itself, undualized, in front of the positive coefficient
on group two. By \eqref{pi:rigid-kernels-5} applied to \(\Phi_{2,w}\),
this space is exactly the multiplicity of the corresponding smooth
member on restriction. Summing over \(O'\) and \(\lambda_2\) gives
\eqref{pi:joint-rigid-branch}, including the parity, since
\(\dim O'=\dim O\).

\emph{Enlargement, products, twists and change of datum.} Enlarging the
band inflates the equivariance on the very same systems. Exterior
products commute with the filtered intermediate extensions and the
determinants, as in the products paragraph after
Proposition~\ref{pi:joint-forms-prop1}. Twists by central cocycles
with bounded image follow as in the proof of \eqref{pi:joint-twist},
with \eqref{pi:joint-rigid-branch} in place of \eqref{pi:joint-branch}.
For a map to a torus use the image of \(x\) on the torus and a product
band containing the image of the band of \(x\) under the graph; the
torus factor again has a single enhancement at this object, unchanged
when its Weil parameter changes. In general use the groups \(P,H\) and
the lift \(b_P\) of the adjoint torsor \(a\) of \(x\) as there, and put
\(x_H=x\times_a x_{b_P}\), where \(x_{b_P}\) is the pullback of \(b_P\)
to the rigid gerbe. It is an \(H\)-torsor on the gerbe by flat local
trivialization, with central band in \(D\times D_P'\) for a finite band
\(D_P'\subset T_0\) of \(x_{b_P}\), and \(q_*x_H=x\). The map
\(q\colon H_{x_H}(F)\to G_x(F)\) is again open and onto, and central
multiplication does not change the inverse images of the centralizers
for the bands. For a change of datum \(\mathfrak w'=g\mathfrak w\) and a
fixed smooth member, the positive rigid enhancement acquires
\(\lambda_g^{-1}\), by \eqref{pi:central-branching-8} and descent through
\eqref{pi:rigid-kernels-3} at the common semisimple parameter; here
\(\lambda_g\) is a single character of \(\pi_0(K_D^+)\). Thus the system
on \(Kw\) changes from \(\rho\) to \(\rho\otimes\lambda_g|_{K_w^+}\). Its
constant factor passes through the filtered extension and the symbol, so
the coefficient \eqref{pi:rigid-weights-2} acquires
\(\lambda_g^{-1}|_{S_D^+}\). All these identities restrict to the
stabilizer of a further commuting logarithm.
\end{proof}
\space
\subsection{Coherent maps between kernels on inner forms}\label{pi:kernel-maps}

The isomorphisms \eqref{pi:central-branching-1} and \eqref{pi:joint-branch}
are isomorphisms of objects. A product of local arithmetic kernels needs specified
maps which compose when the central maps are composed. We construct
them here, first on the regular kernels and then, by applying the
joint fiber to whole coefficient systems, on the local arithmetic
kernels.

For a based homomorphism \(f:G_1\to G_2\) inducing an isomorphism of adjoint
groups, use \(s=\widehat f\), the common Whittaker character, basic
objects with a fixed identification of \(fb_1\) with \(b_2\), and a parameter
on group two pulled back to group one. All identifications are composed when maps
are composed. The kernel of \(f\) may be a nonsmooth central subgroup scheme. Write \(f^*\) for restriction
of smooth actions along \(f\), as in \S\ref{pi:central-branching}, and
\(s^*\) for restriction of dual actions.

\begin{proposition}\label{pi:kernel-maps-result1}
Choose nonzero Whittaker functionals once on the generic members of bounded
L-parameters on the quasi-split forms, also for the polar Levis, depending on
the conjugacy class of the semisimple parameter. There
are isomorphisms
\begin{equation}\label{pi:kernel-maps-1}
\beta_f:s^*\cK_{1,\Phi_1,b_1}\longrightarrow f^*\cK_{2,\Phi_2,b_2},
\qquad
\beta_f^{\rm A}:s^*\cK_{1,\psi_1,b_1}\longrightarrow f^*\cK_{2,\psi_2,b_2}
\end{equation}
whose composites for two such maps are the maps for the composite, with the
understood restrictions on both actions. They respect changes of the basic
objects by isomorphisms. Conjugation of the parameter by an element of its
centralizer gives the positive action of that element. The Arthur maps also respect restriction at an additional commuting
logarithm. The maps of identity data are identities. On products with a torus
the comparison can be made with the product normalizations.
\end{proposition}

The objectwise isomorphisms \eqref{pi:central-branching-1} and
\eqref{pi:joint-branch} do not by themselves give such compatible
choices. The proof occupies the rest of this subsection.

\subsubsection{Bounded parameters}\label{pi:kernel-maps-s1}

Write \(F^i_W\) for the action of a dual enhancement on the tempered lists, \(B_i\)
for the enhancement groups and \(p_i\) for the generic irreducible representations. We
first specify the structure on
\begin{equation}\label{pi:kernel-maps-2}
d_{f,W}:F^1_W f^* \xrightarrow{\ \sim\ }f^*F^2_{s^*W}.
\end{equation}
Use output pullback in \eqref{pi:central-period-4} and
\eqref{pi:central-branching-2} on the components selected by
the weight of the dual enhancement. We need tensor and composition compatibility
after returning to smooth representations. The following three
observations fix the comparison.

First, fix the output lift. Factor the map of Hecke correspondences
through base change at the output, as in the proof of
\cite[Theorem~IX.6.1, pp.~330--331]{iiaFS}. Locally at that output
the first map is the map of affine Grassmannians, and Satake
pushforward along it takes the Satake sheaf of a coefficient on group
one to the Satake sheaf of its restriction along \(s\) on group two, by
the pinned compatibility there and in the proof of
\cite[Theorem~VI.11.1]{iiaFS}. On a geometric leg the components of the
affine Grassmannian of \(G_i\) are indexed by
\(X_*(T_i)/\mathbb Z\Phi_i^\vee\) for a maximal torus \(T_i\) of
\(G_i\); this index need not be a central cocharacter. Over a fixed
adjoint index, when lifts exist, their differences are central
cocharacters: subtract the lift of the difference of coroot
combinations, using the common coroot lattice; the remaining difference
maps to zero in the adjoint torus. Thus the pinned weight functor
regroups the weight spaces along the map of cocharacters, collecting all
summands with the same image, and regrouping for two successive maps
equals regrouping for their composite. The pinned tensor comparison
gives this equality on coefficient maps, evaluation and coevaluation.
For several modifications make the base change at the last output and
retain the whole chain. Proper composition on the bounded supports and
the projection formula give the same comparison before and after
convolution, since the intermediate modifications are free. The
comparisons commute with the Weil actions on the legs and with the
endpoint isomorphisms, by base change.

The common adjoint section identifies the transitions and units
of the localization telescopes. Multiplication adds line powers.
At any finite scalar order, present any finite diagram of open
bundles and arrows with a common line-power denominator as in
\S\ref{pi:monodromy-open-s3}. Both the polynomial numerators and
the denominators have just been compared, so the identities pass
to summands and colimits.

Finally the return on the image of $P_i=L_i v_{i!}$ in
\eqref{pi:filtered-induction-6} uses the counit $P_i v_i^*Y\to Y$.
It is determined by extension from the basic open and the
localization unit. The former with its counit pulls back by
open base change since basicness is adjoint, and the latter
was just compared. Only the prescribed input component survives
for a homogeneous word at the given output. This proves the
compatibilities for \eqref{pi:kernel-maps-2}.

There is a unique \(j_f:p_1\to f^* p_2\) pulling the chosen functional back to
the chosen functional. Indeed the restriction is semisimple, its Whittaker
coinvariants are the same, and the generic constituent is \(p_1\), by central
branching \eqref{pi:central-branching-3}. Hence \(j_{gf}=f^*(j_g)j_f\). Put
\(R_i=\mathcal O(B_i)_{\rm right,\ b_i}\) with left translation as the action
on dual enhancements. Restriction of regular functions gives \(s^\#:s^*R_1\to R_2\),
respecting right translation by \(B_2\) and the weights. Define
\begin{equation}\label{pi:kernel-maps-3}
F^1_{R_1}p_1
\xrightarrow{F^1_{R_1}j_f} F^1_{R_1}f^* p_2
\xrightarrow{d_{f,R_1}} f^* F^2_{s^*R_1}p_2
\xrightarrow{f^* F^2(s^\#)} f^* F^2_{R_2}p_2 .
\end{equation}
This is the promised \(\beta_f\). All three comparisons compose, using
naturality of \eqref{pi:kernel-maps-2} for the middle interchange.

Here is why \eqref{pi:kernel-maps-3} is invertible even if the last map of
coefficient spaces is not. For an irreducible dual enhancement \(W\) of weight \(-b_1\) and a dual
enhancement \(U\) of weight \(-b_2\), the isomorphism
\[
{\rm Hom}_{B_2}(s^*W,U)
\longrightarrow
{\rm Hom}_{G_{1,b_1}(F)}(F^1_W p_1,f^*F^2_U p_2)
\]
of central branching \eqref{pi:central-branching-3} sends \(a\) to
\(f^*F^2(a)\,d_{f,W}\,F^1_W(j_f)\). Indeed applying tensor adjunction to this
expression gives \(j_f\) followed by the image of the invariant vector
corresponding to \(a\), by the evaluation and coevaluation compatibilities
above. The normalized functional identifies this very vector. Now take
\(U=R_2\). On multiplicities the effect of \eqref{pi:kernel-maps-3} is
restriction of matrix coefficients
\[
{\rm Hom}_{B_1}(W,R_1)\longrightarrow
{\rm Hom}_{B_2}(s^*W,R_2).
\]
Evaluation at the identity identifies both sides with \(W^\vee\) and this map
with the identity. Explicitly the function attached to \(w,\ell\) is
\(z\mapsto\ell(z^{-1}w)\), with the prescribed right weight. This proves
invertibility on every isotype, hence on the entire semisimple restriction. In
particular the orientation in \eqref{pi:kernel-maps-3} preserves the
\emph{positive} action of the enhancement groups.

\subsubsection{Conjugation of parameters and real directions}\label{pi:kernel-maps-s2}

A change of open frame by $g$ conjugates the Frobenius
variation and acts on functions by conjugating the argument by
$g^{-1}$. These maps compose and respect \eqref{pi:kernel-maps-3}
by equivariance and the uniqueness of the functional for each semisimple parameter.
At a loop the conjugation is the product of left and right
translation. Transport back in the acted bundle cancels the left
translation, leaving precisely the positive right action even
for a central loop.

For a real direction make it dominant and use the bounded
comparison on its Levi. Twist, induce on the common flag and
take the image normalized on the extremal opposite Jacquet part
in \eqref{pi:ordinary-kernel-4}. This commutes with restriction
since radical and modulus agree and no exponent merges there
by \S\ref{pi:central-branching-s2}. Thus the maps compose on
the images. Changes between dominant frames are Levi arrows by
uniqueness of the dominant vector. The intermediate frame cancels
under composition. On the smooth side pull the rational pair
back from the common adjoint inner group. Changing it is change
of variables in induction, independent of the conjugator by
Levi equivariance. If the pair is absent both sides vanish.

\subsubsection{Joint fibers of the whole coefficient
system}\label{pi:kernel-maps-s3}

On $O\subset V$ form the homogeneous system with fiber
$\mathscr K(w)=\bigoplus_\lambda\pi_{\Phi_w,b,\lambda}\otimes\lambda$.
Inflate along the stabilizer retraction of \S\ref{pi:orbits}.
The unipotent radical acts trivially and accounts for changes
of completing triple. Use constant smooth multiplicities, or
first take levels and then their union. On splitting an orbit
as in \eqref{pi:central-branching-5}, the two retractions commute
with restriction by the common grading. Hence the comparison and frame rule give a map of entire systems
\begin{equation}\label{pi:kernel-maps-4}
                 s^*\mathscr K_1\longrightarrow f^*\mathscr K_2
\end{equation}
compatible with successive splittings.

Apply to each \emph{positive} enhancement \(L\) the covariant additive functor
\begin{equation}\label{pi:kernel-maps-5}
L\longmapsto
\left((\det T_v^*Kv)^{-1}
\otimes M(O,L^\vee)_{(v,x)}\right)^\vee
\end{equation}
with the character-cover correction in the arbitrary weight formula
\eqref{pi:arthur-fibre-3}. Extend by identity on the smooth multiplicities, so both duals
are taken on finite spaces only. The comparison for finer strata
is the identity on the local systems on the orbits, extended uniquely to the
filtered intermediate extensions. It composes by uniqueness,
then by functoriality of associated grading, fiber, determinant
and duality. Ratios of auxiliary characters cancel multiplicatively
on a common cover. Applying \eqref{pi:kernel-maps-5} to
\eqref{pi:kernel-maps-4} gives the required $\beta_f^{\rm A}$
also on the summands outside the L-packet. For products with a torus use
the products of the generic members and of the functionals and exterior products of the Satake sheaves. The torus
has neither flag nor operator variables. For projection from
$H\times T$ the map evaluates its regular coordinate at one,
so any choice of torus line changes the comparison by a single
scalar on the entire $H$-space.
\hfill\(\square\)
\space
\subsection{A common space for groups with one adjoint group}\label{pi:simultaneous}

The regular kernels, and separately the local arithmetic kernels, of
the groups with a common adjoint group are related by the central maps
of \S\ref{pi:kernel-maps}. For products over the places of a curve we
realize them on a common space. Fix one representative of a parameter
in the adjoint group. We construct a simultaneous model for its aligned
lifts: with regular kernels for an L-parameter, and with local
arithmetic kernels for a local Arthur parameter. In either construction
the actions of all these groups satisfy literal restriction identities
on one space, the kernel of a single reference group. We distinguish
these identities from the normalization of the individual comparison
maps of \S\ref{pi:kernel-maps}.

Fix a quasi-split adjoint group \(A\), the common Whittaker datum, an adjoint
torsor \(a\), and a \emph{representative} of a parameter in the adjoint group
of the complex dual root system: either an L-parameter or a local Arthur
parameter. For every group \(G\) over \(A\), an
aligned parameter is a lift of this representative. A framed basic or rigid
object has a fixed identification of its adjoint torsor with \(a\).
Morphisms induce the identity of \(A\), push the framed inner data forward, and
pull the parameters back. In the rigid case include compatible bands. We work
with enhancements.

\begin{theorem}\label{pi:simultaneous-result1}
There is one vector space \(\mathcal V\) with, for every group \(G\) over
\(A\) and every framed basic or rigid object \(*\) of \(G\), an action
\(\Pi_{G,*}\) of \(G_*(F)\) and an action \(R_{G,*}\) of the enhancement
group of the aligned parameter. For each object the two actions commute,
and the resulting module is the regular kernel, respectively the local
arithmetic kernel, of the aligned parameter. For every morphism
\(f:G_1\to G_2\), writing \(s_*\) for the corresponding dual map,
\begin{equation}\label{pi:simultaneous-1}
\Pi_{1,*}(h)=\Pi_{2,*}(f h),\qquad
R_{2,*}(u)=R_{1,*}(s_*u).
\end{equation}
The identity operator of \(\mathcal V\) realizes the comparisons of
actions \eqref{pi:simultaneous-1}, and these identities compose. For the
basic comparison maps of \eqref{pi:kernel-maps-1} the chosen torus
generators give the scalar convention of \S\ref{pi:simultaneous-beta}.
The basic-to-rigid comparison uses the common finite correction
of the weight formula \eqref{pi:rigid-weights-1}. The statement also respects
restriction at an additional commuting logarithm. Actions attached to
unrelated objects need not commute on \(\mathcal V\).
\end{theorem}

\subsubsection{Reference space}\label{pi:simultaneous-s1}

Embed \(Z(A_{\rm sc})\) into an induced torus \(T_0\) by a
permutation lattice surjection and take \(P=A_{\rm sc}\times^{Z(A_{\rm sc})}T_0\), with the
central antidiagonal identified. Thus \(P_{\rm der}=A_{\rm sc}\) and \(Z(P)=T_0\). Put
\(D_P=P/A_{\rm sc}\), a torus. Fix a basic lift \(b_P\) with the given adjoint identification,
possible by the torus-center lifting argument (\S\ref{pi:rigid-weights-s3}).
The map \(P_{b_P}(F)\to A_a(F)\) is onto by Hilbert 90.

Choose a lift \(\Psi\) on \(P\), bounded on the commuting Weil part in the
Arthur case. Here the sequence on dual groups has kernel the central torus
\(\widehat D_P\). For the Weil part one can use Labesse's lifting theorem \cite{Labesse85} as
stated in \cite[\S8, (8) and the following theorem]{piRaj}. A continuous lift
has finite inertia by compactness, total disconnectedness of the profinite
image and the Lie group property. If the projection is bounded the polar part
of the lift is a diagram-fixed central real direction, removable by a twist
through \(D_P\). Triples lift uniquely through the derived isogeny by simple
connectedness, and commutation follows by uniqueness.

Take \(\mathcal V\) to be the regular kernel, respectively the local arithmetic kernel, of \(P\) at \(b_P\) and \(\Psi\). Denote its
smooth action by \(\Pi\). The same construction works for the empty packet,
with the zero space.

\subsubsection{A pullback through the adjoint group}\label{pi:simultaneous-s2}

For each \(G\) set
\begin{equation}\label{pi:simultaneous-2}
H_G=G\times_A P,\qquad
q_G:H_G\longrightarrow G,\qquad t_G:H_G\longrightarrow P,\qquad
T_G=H_G/(H_G)_{\rm der}.
\end{equation}
The first projection has kernel \(T_0\) and is onto on rational points on every
indicated inner form. This is a central extension by a torus so \(H_G\) is
connected reductive. Its derived group is \(A_{\rm sc}\) via the graph of
\(A_{\rm sc}\to G_{\rm der}\). Indeed this graph contains all root groups and its quotient is a torus.
Hence \(Z(\widehat H_G)=\widehat T_G\) is connected even if \(Z(G)\) is not
smooth. The parameters \(q_G^\vee\Phi_G\) and \(t_G^\vee\Psi\) on \(H_G\)
differ by a unique cocycle in \(\widehat T_G\) on the Weil group in these
aligned coordinates, with identical triples. Write \(\mu_G\) for the
corresponding smooth character, with the order
\[
q_G^\vee\Phi_G=\mu_G\,t_G^\vee\Psi .
\]
In the Arthur case this character is unitary. There is no ambiguity by a
self-twist since these are equalities of representatives. For a map \(f\) the
induced \(H_1\to H_2\) is \((f,1)\), and \(\mu_1\) is the pullback of
\(\mu_2\).

Let \(b\) be an arbitrary framed basic object on \(G\). Form \(b_H=b\times_a
b_P\), taking the fiber product of the torsors via the fixed adjoint
identification. This is an \(H_G\)-object by flat local trivialization, basic
since the bands are central. The adjoint torsor is a torsor, so the
same fiber product description holds for the groups of automorphisms. Use the
kernel map \eqref{pi:kernel-maps-1} for \(t_G\) with parameter \(\Psi\) to
identify
\begin{equation}\label{pi:simultaneous-3}
\beta_{t_G}:\mathcal V(H_G,b_H,t_G^\vee\Psi)
\xrightarrow{\sim}\mathcal V.
\end{equation}
Transport the full dual action on the left to $\mathcal V$ as
$\mathcal R_H$, using the centralizers of the parameters themselves. Define
\begin{equation}\label{pi:simultaneous-4}
\begin{aligned}
\Pi_{G,b}(h)&=\mu_G(\overline{(h,p)})\,\Pi(p),
&&(h,p)\in (H_G)_{b_H}(F),\\
R_{G,b}(u)&=\mathcal R_H(q_G^\vee u).
\end{aligned}
\end{equation}
The bar means projection to $T_G(F)$. Lifts exist by Hilbert 90.
Twisting as in \S\ref{pi:central-branching-s4} leaves centralizers
unchanged. Apply \eqref{pi:central-branching-1} and
\eqref{pi:joint-branch} to $q_G$ to obtain triviality of the action of the
kernel of $q_G$ on points, commutation, descent to the enhancement quotient
and the prescribed joint module.

The first equality of \eqref{pi:simultaneous-1} follows by using the same
\(p\). For the second, \(t_1=t_2\circ(f,1)\). Composition of
\eqref{pi:simultaneous-3} shows that the actions \(\mathcal R_{H_i}\) agree on
the image of the dual centralizer of \(H_2\), with the identity on \(\mathcal
V\). Applying the commutative square of the \(q_i\) proves the equality. This
proves \eqref{pi:simultaneous-1} on \emph{all basic objects}, without any
torus-center restriction on \(G\). Isomorphisms of framed objects have the
stipulated effect since the comparison \eqref{pi:simultaneous-3} is natural on
the fiber product objects with the same \(b_P\). In particular an isomorphism
of lifts over the identity of \(b_P\) makes no conjugation on the reference
space.

\paragraph{Comparison with the maps of \S\ref{pi:kernel-maps}.}\label{pi:simultaneous-beta}
On basic objects one can compare the intertwiners themselves.
Write $\mathcal V(L,\Omega)$ for the regular or local arithmetic kernel of $L$ at the
parameter $\Omega$ and the fixed basic object. Start with $\beta_{t_G}^{-1}$
in \eqref{pi:simultaneous-3}. Use the graph
$j_G:H_G\to H_G\times T_G$ of abelianization, with the product
of $t_G^\vee\Psi$ and $\mu_G$ on the target. Then $\beta_{j_G}$
identifies
\[
 \mathcal V(H_G,q_G^\vee\Phi_G)
 \ \simeq\
 \mathcal V(H_G,t_G^\vee\Psi)\otimes L_G ,
\]
where $L_G$ is the regular kernel of the torus $T_G$ at the image of $b_H$, a line.
Tensor by a generator of $L_G$, use this arrow backwards,
then apply $\beta_{q_G}$. Denote the composite from $\mathcal V$
to the kernel of $G$ by $a_G$. The dual graph on the first
factor is the identity. Thus $a_G$ realizes both actions in
\eqref{pi:simultaneous-4}, including on repeated summands.

For $f:G_1\to G_2$ put $h=(f,1)$ and write $\bar h:T_{G_1}\to T_{G_2}$
for the induced map. The three identities
\[
 t_2 h=t_1,\qquad j_2 h=(h\times\bar h)j_1,\qquad q_2 h=f q_1
\]
compare the three steps by Proposition~\ref{pi:kernel-maps-result1}.
In the middle square the product map is
$\beta_h\otimes\beta_{\bar h}$ with product normalizations.
Indeed the inclusion of the generic member, the action comparison and restriction
of functions in \eqref{pi:kernel-maps-3} are exterior products,
and so are the extremal image and \eqref{pi:kernel-maps-5}.
It follows that $\beta_f a_{G_1}=a_{G_2}$ if the second generator
is the image of the first by $\beta_{\bar h}$. With fixed generators
the discrepancy is a single scalar on the entire space. In
particular transport of operators by conjugation is independent
of the generators. This argument uses the maps on basic objects
only. For rigid objects we use the equalities of actions.

\subsubsection{Central changes of the basic object}\label{pi:simultaneous-s3}

Let \(i:T\to Z(G)\) be a map from a torus. For a basic object \(d\) of \(T\) change \(b\)
to \(b'=db\) by contracted product, with this specific identification on the
adjoint group. Also write \(i\) for the composite into \(G\). We claim the operator equalities
\begin{equation}\label{pi:simultaneous-5}
\Pi_{G,b'}=\Pi_{G,b},\qquad
R_{G,b'}(u)=d(\widehat i(u))\,R_{G,b}(u)
\end{equation}
with smooth actions identified by the contracted product. This last assertion
about operators would not follow from a branching multiplicity.

Indeed \(T\) acts centrally on \(H=H_G\) by \(z\mapsto(i(z),1)\). The resulting
object over \(b'\) is multiplication applied to \((b_H,d)\) and this
multiplication \(m:H\times T\to H\) satisfies \(t_Gm=t_G{\rm pr}_H\). Compare
the two composites in \eqref{pi:simultaneous-3}. On \(H\times T\) the parameter
is the product with the \emph{trivial} torus parameter. The comparison for
\({\rm pr}_H\) intertwines the full first dual action. The remaining torus
action is the scalar \(d\) by the weight condition. Thus no normalization of an
isomorphism on a multiplicity space is needed. The dual map of \(m\) adds the
factor from \(T\to H\). Thus transporting by the two equal composites shows
that \(\mathcal R_H\) for the new object equals the old operator times
precisely that character. Restrict along \(q_G^\vee\) to obtain the second
equality. The first is immediate from the smooth formula. This proof includes
nontrivial changes only of the lift identification. It requires no geometric
representative of a coinvariant weight compatible with Galois conjugacy.

\subsubsection{Rigid changes of lift}\label{pi:simultaneous-s4}

First suppose that \(Z(G)\) is a torus. Choose a basic lift \(b\) with the given
frame and write \(x=y\,x_b\) on the rigid gerbe as in the torus-center
comparison \eqref{pi:rigid-weights-3}. Use the same smooth action as in
\eqref{pi:simultaneous-4}. On a common sufficiently large finite band the
operator is
\begin{equation}\label{pi:simultaneous-6}
R_{G,x}(u)=\chi_y(u)\,\epsilon_b(u)^{-1}
R_{G,b}(p_{D'}u).
\end{equation}
Here \(\chi_y\) is pulled back from the central torus and \(\epsilon_b\) is the
integral pullback of the rational Newton character. This is the action
with the required weight by finite descent \eqref{pi:rigid-weights-1}. A second
lift with its frame is \(db\) for a central basic object, since the sheaf of
lifts of the fixed adjoint isomorphism is a central torsor on the Kottwitz
gerbe. The change on the right of \eqref{pi:simultaneous-6} from the last two
factors is exactly \(\chi_{x_d}\) by \eqref{pi:simultaneous-5} and the finite
descent applied to \(d\). It cancels with the replacement \(y\mapsto
yx_d^{-1}\). Thus the action itself on \(\mathcal V\) is independent of \(b\).
For maps between groups with torus centers, choose the pushed-forward \(b,y\)
on the target. Both scalar factors pull back compatibly by the calculation on
central maps (\S\ref{pi:rigid-weights-s4}). This proves
\eqref{pi:simultaneous-1} on these rigid objects.

For a general rigid object with band \(D_0\subset Z(G)\) use a suitable
inclusion (\S\ref{pi:rigid-kernels-s1}) \(G\subset L\), with the same band
upstairs, and an aligned lifted parameter. On \(\mathcal V\) take the smooth
action by restriction and take the dual action by the isomorphism of plus
component groups in \eqref{pi:rigid-kernels-3} of that calculation. These are
the required actions up to isomorphism by descent on the semisimple parameter
(\S\ref{pi:rigid-kernels-s3}). To prove independence as actions on this space
and \eqref{pi:simultaneous-1}, use the graph square \eqref{pi:rigid-kernels-4}
for two choices or for a map \(G_1\to G_2\). The two maps upstairs terminate in
the same torus-center group. Their parameters are obtained from the same lifted
pair and their pushed rigid objects have the same adjoint frame. The arrow from
the second enlargement to the common group induces an isomorphism on the
component groups \(\overline S_D\) of the inverse images, as proved there. Apply the already established
\eqref{pi:simultaneous-1} on this square of torus-center groups, then restrict
and transport on these component groups. This proves equality downstairs, with the
case \(f=1\) proving independence. For varying bands use pullback to common
levels. If \(x=x_b\), use the image of \(b\) upstairs. The basic identity and
compatibility of the rational Newton characters then give
\eqref{pi:simultaneous-6} with no \(y\) on the original group as well.

In particular one may change a rigid object by a torus object
$y$ along any $i:T\to Z(G)$, using the contracted identification.
The smooth action stays fixed and the positive operator is
multiplied by the pullback of $\chi_y$ on the covered centralizer.
For a torus center this follows from \eqref{pi:simultaneous-6}
by keeping $b$ fixed and multiplying the adjustment by $i_*y$.
In general the composite into $L$ lands in its torus center.
Apply the same calculation there and use
\eqref{pi:rigid-kernels-3} with a band containing both images.
Functoriality for the torus map identifies the scalar downstairs.

All steps used restriction of the whole dual action, so the identities persist
on the subgroups commuting with a fixed extra logarithm. They hold at every
common smooth level on which the corresponding maps are tested, by restricting
the same action identities. \hfill\(\square\)

\subsubsection{Changing the adjoint identification}\label{pi:simultaneous-s5}

A frame change by an automorphism of \(a\) can be lifted by \(p_0\in
P_{b_P}(F)\). On the fiber product the second coordinate changes by \(p_0\).
Naturality of \eqref{pi:simultaneous-3} implements the change of dual action by
conjugating by \(\Pi(p_0)\), and the smooth action changes in exactly the same
way by \eqref{pi:simultaneous-4}. A different lift differs by the central
action on the reference space. For \eqref{pi:simultaneous-6} take the same
change of basic frame so the difference torsor is unchanged. For a general
rigid object apply this upstairs. The simultaneous
operators for a change of alignment and the stronger independence
of all these actions together will be proved in \S\ref{pi:transport}.

\subsubsection{Changing the field of definition}

\begin{proposition}[Restriction of scalars]\label{pi:shapiro}
Let $E/F$ be finite separable and $H/E$ connected reductive with
the fixed quasi-split presentation. Use corresponding basic
objects for $G=\operatorname{Res}_{E/F} H$ and $H$, the same group of
points, measures and Whittaker character. Evaluation on the identity
factor identifies the regular and the local arithmetic kernels, with both actions.
This is compatible with products, with the maps
\eqref{pi:kernel-maps-1} for diagrams obtained by restriction of
scalars, and with restriction at the commuting logarithm.
\end{proposition}
\begin{proof}
Choose transporters $s_a$ to the cosets of $W_E$ in $W_F$, indexing the factors, with $s_0=1$.
For an L-homomorphism $r$ of $W_E$ the arrow $a\to wa$ in the induced
L-homomorphism of $W_F$ has entry $r(s_{wa}^{-1}w s_a)$, with the indicated
action on the target root datum. In the converse direction use the arrows
of $s_a$ from zero as frames. The homomorphism property forces all
remaining entries.
A morphism too is determined by its entry at zero. This argument
works on families, by multiplication and inversion of the tuple
coordinates, on a common inertia bound. The common centralizers,
their connected derived intersections in the ambient dual groups,
and the fixed centers therefore correspond. On basic objects the
identification is the one of the bundle stacks in the proof of
\cite[Proposition IX.6.3]{iiaFS}. Equivalently for the degree it
is evaluation by the fixed dual center, since the coinvariants of
the induced lattice identify by summation after transport. On the
unramified central directions use $\abs{\cdot}_F|_{W_E}=\abs{\cdot}_E$.
The norm of a rational character on the group over $E$ gives its
induced character over $F$ with the same absolute value on points.

For the semisimple parameter, use its own transporters. If $T_a$ is transport
on Lie algebras along $\theta(s_a)$, extension from factor zero in
\(V\) and \(V^*\), the subspaces on which \({\rm Ad}\,\theta\) acts by the norm and by its
inverse (\S\ref{pi:arthur-fibre-s1}), respectively is
\[
 u_a=\abs{s_a}^{-1}T_a u_0,\qquad
 x_a=\abs{s_a}T_a x_0 .
\]
This follows by applying the weight equation to $s_a$. The other
arrows then follow from the equation over $E$. Use the average
of the transported forms on the factors to identify the second
space with the cotangent space. In frames for $r$ the two triples
are copied without the factors, since the diagonal cocharacters
supply exactly the missing powers. Thus the orbit calculation,
the moment equation, the two upper units and the cotangent
determinant all correspond. For the Frobenius logarithm in the
degree convention of \S\ref{pi:frame} one must multiply the
entry of factor zero by $[\kappa_E:\kappa_F]$ on restriction to $E$.
Indeed $\deg_F|_{W_E}=[\kappa_E:\kappa_F]\deg_E$. Use the restriction
of the tame coordinate. For a change of splitting, after accounting for
the finite inertia value, write $F'=\exp(cN)F$, where $F$ is a Frobenius
element of the field in question and $q$ is the residue cardinality of
that field. Since ${\rm Ad}(F)N=q^{-1}N$, conjugation by
$\exp(cN/(1-q^{-1}))$ takes $F$ to $F'$ and fixes $N$, as in
\S\ref{pi:monodromy-open-s4}. The nonzero degree factor leaves the
stabilizer unchanged.

For the action, the comparison of the Hecke correspondences in
\S\ref{pi:central-period-s6} applies before the interpolation
polynomial is taken. Over a geometric leg the modification on factor zero, with the unit on the other factors, is the modification
over $E$. Successive legs give the same comparison on tensor words
and their arrows with Weil arguments in $W_E$. An arrow between
different factors becomes such an arrow on using the frames above.
In the completed categories it suffices to do this on the finite
tuple presentations of the constant bundles, as in
\S\ref{pi:monodromy-open-s3}. The opens correspond because the
Deligne orbit is open on one side precisely when it is on the other,
and the test of \S\ref{pi:monodromy-open-s1} inverts exactly on
that orbit. Equivalently one can intersect the two opens at each
finite order. Localization and the maps of bundles there are
unchanged. This compares the unit and the action used in
\eqref{pi:bounded}. The generic member is the same by the smooth adjunction
and the comparison of invariant scalars. The adjunction
map for the positive direction is the same map on points, since
the relative parabolics, the modulus and the extremal Jacquet
part agree. We have obtained the identification on all
orbits with their transporters.

Pullback by the linear isomorphism of the spaces \(V\) now identifies
the local systems on the orbits, their right intermediate extensions and the
normalized symbols. The extra central character in the basic
calculation may be compared after passage to common roots, where
it cancels. Naturality for central maps follows already on the
modifications by doing endpoint pullback and the comparison of
factors in either order. Both give the same diagram of modifications
with fixed output. Take the same Whittaker functionals on the quasi-split bounded generic members
as in Proposition~\ref{pi:kernel-maps-result1}. This proves the claim on maps after
localization and after the right symbol operation. For products,
smooth induction and adjunction are exterior products. The exterior
product of the two intermediate extensions has the prescribed open
system and has no boundary subquotient by the stalk and costalk
inequalities. The filtered exterior product and the determinant
of the direct sum give the asserted tensor rule, with the usual
symmetry on the parities.
\end{proof}

For a rigid comparison made through a common enlargement it suffices
to identify the basic object upstairs and the central characters
of the two corrections. Indeed \eqref{pi:simultaneous-6} restricts
the action from upstairs and tensors by precisely those characters.
This formulation requires the fixed bands and the identifications
of their characters. It involves no identification of unrelated
rigid inner twists.

\space

\section{Standard modules and the tempered category}\label{pi:operators}

Sections~\ref{pi:operators}--\ref{pi:evaluation} compute the
maps between completed projective covers at a common semisimple parameter
\(\theta\), before any invariants are taken; evaluated at the
pair \((v,x)\) of the Deligne and Arthur nilpotents they give the spaces \(\Hom(E_{\pi,\psi},E_{\pi',\psi})\)
of Theorem~\ref{pi:joint-result}. This section provides the
tools: a presentation of the stack of L-parameters near
\(\theta\) containing all orbits at once (\S\ref{pi:frame}), the
relation between the closure order of orbits and the norm of
the real part (\S\ref{pi:polar-support}), the induction of
standard modules (\S\ref{pi:standard-order}), the tempered
category at a bounded parameter (\S\ref{pi:tempered-column})
and the projection of projective covers onto it
(\S\ref{pi:open-projectives}). The closure order on the
constituents follows later from the stalk calculation of
\S\ref{pi:recognition}.

\subsection{The chart at a semisimple parameter}\label{pi:diagonal-frame}\label{pi:frame}

We present the stack of L-parameters, after base change to the
completed local ring of invariant scalars at a semisimple parameter
\(\theta\), as the quotient by \(K\) of the scheme of commuting pairs
\((z,N)\in\mathfrak k\times V\) after the corresponding base change of
scalars \eqref{pi:diagonal-frame-1}. Unlike the open chart of
\S\ref{pi:monodromy-open}, this presentation contains \emph{all}
monodromy orbits at \(\theta\), which is what the comparison of several
orbits in this and the following sections needs. We give the proof in
order to identify the ring of invariant scalars exactly, also on
nonreduced tests.

Let \(k\) be the algebraically closed characteristic-zero coefficient field.
Use \(\widehat G,\theta,K,V\) of \S\ref{pi:construction}. In
the affine framed component of the Weil parameter scheme at \(\theta\) write
\(R\) for the invariant coordinate ring and \(\mathfrak m\) for the
corresponding maximal ideal. Put
\[
A=k[\mathfrak k]^K,\qquad
X=\{(z,N)\in\mathfrak k\times V:[z,N]=0\}.
\]
There are an isomorphism \(\widehat R_{\mathfrak m}\simeq\widehat A_0\) and a
presentation of the base change of the parameter stack to this
complete local ring
\begin{equation}\label{pi:diagonal-frame-1}
[(X\times_A{\rm Spec}\,\widehat A_0)/K].
\end{equation}
The framed scheme before quotient by \(\widehat G\) uses the induced \(\widehat G\)-space. In
this frame the tuple is the original finite inertial part with tame exponential
\(N\) inserted, and \(F=\theta(f)\exp z\) for geometric Frobenius. The
presentation commutes with inclusion of a standard Levi containing the semisimple parameter
in the corresponding frames. The Lie entry \(z\) can be nonzero even on the
scalar fiber.

\subsubsection{Separating inertia and the scalar algebra}\label{pi:diagonal-frame-s1}

Use the finite wild quotient and the discrete generators of \cite[Theorem
VIII.1.3 and its proof]{iiaFS}, as in \S\ref{pi:one-leg-s2}. We may retain the entire finite diagram
group in a faithful linear representation. Choose a tame generator \(\tau\) and
normalize the tame additive coordinate to be one there. There is an integer
\(m>0\) such that \(\tau^m\) centralizes the wild image, has trivial diagram
action and \(f^{-1}\tau^m f=\tau^{qm}\) in the chosen discrete quotient. Indeed
take first a power acting trivially on the finite wild group and the diagram.
The remaining error in the relation belongs to the wild group and commutes with
this power, so a further power suffices.

In a faithful representation of dimension \(a\), at field points the
eigenvalues of the image of \(\tau^m\) are permuted by the \(q\)-power. Replace
\(m\) by \(d=m\,{\rm lcm}_{1\le i\le a}(q^i-1)\). Then \(\rho(\tau^d)-1\) is a
nilpotent matrix over the coordinate ring: its \(a\)-th power has entries in
the nilpotent nilradical. The polynomial operations
\[
N=d^{-1}\log\rho(\tau^d),\qquad
\alpha(\tau)=\rho(\tau)\exp(-N),\qquad
\alpha|_{\rm wild}=\rho|_{\rm wild}
\]
give a finite inertial part \(\alpha\) and the equations
\(N\in\widehat{\mathfrak g}^{\,\alpha},\ {\rm Ad}(F)N=q^{-1}N\). Indeed the exponential of \(tN\) lies in
\(\widehat G\) by polynomial interpolation on multiples of \(d\), so \(N\) lies in the
Lie algebra. It commutes with inertia and has the stated Frobenius weight by
the relation. Removing it respects all inertial and transport relations.
Conversely the eigenvalue equation forces the characteristic coefficients in
positive degrees of \(N\) to vanish, since \(q\) has infinite order. Its
exponential belongs to the group over the base ring as well: the invariant
derivation associated to \(N\) preserves the group ideal, so every Taylor
coefficient of each defining equation on \(\exp(tN)\) is zero. Inserting that
exponential at \(\tau\) is inverse to the change of variables.

The finite inertial tuple has open and closed conjugacy orbit in the scheme of
tuples of the indicated finite group with prescribed projection. Indeed its
tangent modulo the orbit is first cohomology for the finite group, zero by
averaging. Equality of the tangent dimension and the dimension of the smooth
orbit gives smoothness and openness there, and the argument applies at every
orbit. Use the fixed frame of the tuple in \(\theta\). Write \(H=Z_{\widehat G}(\alpha)\),
\(F_0=\theta(f)\) and \(D=H F_0\), the transporter. The remaining quotient is
by \(H\) on pairs \((F,N)\) with the equations just obtained. We may include
all components of the transporter and then take the scalar germ. All
centralizers of the semisimple data used here are reductive, by the finite
inertia and semisimple Frobenius power.

Here the entire invariant ring on the equations is \(k[D]^H\), even before
reduction. In fact for a fixed sufficiently divisible \(a'\), \(F^{a'}\in H\)
identically since the diagram and inertial conjugation actions have finite
order. Conjugation by this \emph{variable} group element sends \((F,N)\) to
\((F,q^{-a'}N)\). Every invariant is fixed by that operation, so equals its
term of degree zero in \(N\), by the grading of the equations. Conversely the
projection has the zero section. We can therefore use \(R=k[D]^H\) locally,
without an extra choice of scalar subalgebra.

\subsubsection{Frobenius and its infinitesimal directions}\label{pi:diagonal-frame-s2}

In the fiber at \([F_0]\) the possible Frobenius elements are precisely
conjugates under \(H\) of \(F_0 x\) for unipotent \(x\in K^\circ\). Indeed in
Jordan decomposition the unipotent part is a root of the unipotent part of
\(F^{a'}\), so belongs to \(H^\circ\), and the semisimple part is in \(D\). The
unipotent part contracts inside the connected centralizer in \(H\) of the
semisimple part. The semisimple-part orbit is closed by the closed-orbit
criterion cited above, applied at \(N=0\). Orbits of semisimple representatives
in \(D\) correspond exactly to their orbits with the finite inertia in the
original tuples, since any remaining conjugation fixes that inertia. Thus the
semisimple part is \(H\)-conjugate to \(F_0\). The ambiguity in the
presentation is \(K=Z_H(F_0)\).

The following map is an isomorphism of completions along the reduced invariant
fibers at zero and at \([F_0]\):
\begin{equation}\label{pi:diagonal-frame-2}
H\times^K\mathfrak k\longrightarrow D,\qquad
[g,z]\longmapsto g F_0\exp(z)g^{-1}.
\end{equation}
It is defined formally since powers of the universal matrix \(z\) tend to zero
in the ideal of the nilpotent cone, which is the reduced zero fiber for \(K\).
The reduced inverse exists as a morphism. The semisimple part of \(F\) on this
fiber is polynomial in \(F\) by Chinese remaindering at the fixed eigenvalues
in a faithful representation, using multiplicities at least the matrix size. It
gives the map to the orbit \(H/K\), and in that frame the logarithm of the
unipotent part is polynomial. These maps descend by their \(K\)-ambiguity.

For lifting, both spaces before completion are smooth. At a nilpotent \(z\), on
the nonidentity eigenspaces of \({\rm Ad}(F_0)\) on \(\mathfrak h\) the
translated frame derivative is invertible by invertibility of \(1-{\rm
Ad}(F_0)\exp({\rm ad}z)\). On the remaining summand \(\mathfrak k\) the
translated exponential derivative has constant term one in the nilpotent \({\rm
ad}z\). Thus in each square-zero lifting problem an arbitrary local lift can be
corrected uniquely by this differential. The corrections glue and give the
inverse of \eqref{pi:diagonal-frame-2} to all orders. Taking invariants yields
the asserted identification of completed rings. Indeed by Reynolds projection
the invariant part of a power of an invariant ideal extended to the coordinate
algebra is the original power. Reduction of either closed fiber does not change
the completion topology.

For clarity, \eqref{pi:diagonal-frame-2} over \emph{base change}
follows from finite covariants. Both spaces are affine, the first a vector
bundle over the closed orbit \(H/K\). For any finite-dimensional
\(H\)-representation \(W\) the covariants in the tensor product of its space
with an affine coordinate ring here form a finite module over invariants, by
invariant finite generation after adjoining the dual vector space and taking
the linear degree. They therefore commute with the indicated completion and are
separated on that base. Embed the target of an equivariant map in a
finite-dimensional representation and test its equations likewise in finite
covariants. Applying this to \eqref{pi:diagonal-frame-2}, its formal inverse
and both composites proves the assertion. This argument also gives the
exponential matrices and the inverses of any of the equivariant matrices
invertible to every order in the calculation.

Now impose the equation on \(N\) over that base. Away from the
\(q^{-1}\)-eigenspace of \({\rm Ad}(F_0)\) in \(\mathfrak h\) its operator is
invertible, by the preceding argument. On that eigenspace \(V\) the equation is
\((\exp({\rm ad}z)-1)N=0\), equivalent to \([z,N]=0\) by the power series with
constant term one. This proves \eqref{pi:diagonal-frame-1} without completing
the free \(N\)-coordinates. In the Levi use the same generator, power and
frame. The forward formulas agree by inclusion, so the scalar maps, frames and
polynomial matrices are compatible. \hfill\(\square\)
\space
\subsection{Polar flags and the norm of the real part}\label{pi:polar-support}

Fix a semisimple parameter \(\theta\), and set
\[
K=Z_{\widehat G}(\theta),\qquad
V=\{N\in\widehat{\mathfrak g}:\ {\rm Ad}(\theta(w))N=|w|N\}.
\]
We relate the closure order of the \(K\)-orbits in \(V\) to the norm
of the real part, which is the quantity measured by the opposite
Jacquet maximum \eqref{pi:positive-quotient-1}: a strict
specialization of orbits strictly increases that norm
\eqref{pi:polar-support-3}.

\subsubsection{Stabilizers}\label{pi:polar-support-s1}

Each \(e\in V\) determines an L-parameter with semisimple parameter \(\theta\), uniquely
up to \(K_e\). Use \(Y=Y_e\) for its real part before inserting the Deligne
diagonal cocharacter, \(h\) for the grading of its Deligne triple, and \(C\) for
the centralizer of this L-parameter. Then \(K_e\) has Levi \(C\) and its unipotent
radical consists of the strictly decreasing part for \(Y\).

Existence and uniqueness of the graded completion and the
stabilizer retraction were proved in \S\ref{pi:orbits}.
We give the description of its kernel by real weights that
will enter the two endpoint calculations.

Write \(\theta=r_0\,|\cdot|^Y h(|\cdot|^{1/2})\), with a bounded Weil
part \(r_0\) commuting with \(Y\) and with the triple. Work in a faithful
representation \(W\) including the diagram action, and regard an element
of \(K_e\) as a vector of \({\rm End}(W)\) under conjugation; it is fixed
by \(\theta\) and killed by the raising operator \(e\). Decompose it into
components of weight \((d,m)\) for the commuting actions of \(Y\) and \(h\). Invariance under a
Frobenius power forces \(d+m/2=0\) on each nonzero component, since
\(r_0\) is bounded. The raising operator preserves \(d\) and raises \(m\)
by two, so it kills each component separately. Each component is
therefore a highest weight vector for the triple, and \(m\ge0\). Thus
\(d\le0\), and every component of \(Y\)-degree zero is fixed by the
whole triple.

It follows that \(K_e\) preserves the increasing filtration of \(W\) by
\(Y\)-weights, so it lies in the parabolic \(\widehat Q^-\) of the
nonpositive \(Y\)-weights; in the parabolic limit criterion one may
replace \(Y\) by a rational cocharacter with the same weak ordering of
the weights of \(W\). The Levi projection keeps precisely the
degree-zero part in \({\rm End}(W)\). This part still commutes with
\(\theta\), hence lies in \(C\) by the preceding calculation. Conversely
an element of \(C\) preserves the real weights of the commuting Weil
part, which are read off from the absolute values of Frobenius, so the
projection is the identity on \(C\). Its kernel on \(K_e\) is the
intersection with the strictly decreasing unipotent radical, a connected
unipotent group in characteristic zero. The argument applies to all
components of \(K_e\) at once.

\subsubsection{Resolution of the orbit closure}\label{pi:polar-support-s2}

Write \(P=K\cap\widehat Q^-\). There is a proper map from a smooth variety
\begin{equation}\label{pi:polar-support-1}
K\times^P V_{\le0}\longrightarrow V,\qquad
[k,N]\longmapsto {\rm Ad}(k)N,
\end{equation}
with image \(\overline{Ke}\), an isomorphism over \(Ke\). Subscripts denote
\(Y\)-weights. In particular the fiber of \eqref{pi:polar-support-1} over
\(e\) is a \emph{single reduced point}. The Levi projection there gives back
the L-parameter of \(e\), whose Weil part is bounded after removal of \(Y\). Any commuting \(z\in\mathfrak k_e\) preserves the
flag and projects to \(\mathfrak c\).

The real cocharacter \(Y\) belongs to a torus of \(K^\circ\). Thus \(P^\circ\)
is parabolic there and \(K/P\) projective with finitely many components. For
the assertion about the image, at a \(Y\)-weight \(d\) first take invariants
for the bounded Weil part obtained by removing \(Y\). On this
weight \(\mathfrak k_d\) and \(V_d\) are precisely the \(h\)-weights
\(-2d,2-2d\) of those invariants. Indeed the remaining unitary eigenvalues must
equal one and the real weights must match. Raising by \(e\) is onto for
\(d\le0\), injective for \(d>0\). Hence \(Pe\) is open dense in \(V_{\le0}\).
This gives the image by properness of the incidence projection. Every element
of \(Ke\cap V_{\le0}\) has \(P\)-orbit of dimension at least \(\dim P-\dim
K_e=\dim V_{\le0}\), so lies in \(Pe\). Since \(K_e\subset P\), the preimage
over \(Ke\) is the homogeneous isomorphism \(K\times^P Pe=K/K_e\). Here the
preimage is open in the smooth source. For the Levi assertion the
degree-zero part of \(e\) is \(e\) itself and the stabilizer projection was
computed above.

There are only finitely many \(K\)-orbits in \(V\). Indeed in a maximal torus
of \(K^\circ\) there are finitely many faces for the signs of the weights on
\(\widehat{\mathfrak g}\). Every element can be moved to one of these positions of \(Y\).
In each face its \(P\)-orbit is dense open in the same subspace. This also
covers a disconnected \(K\).

\subsubsection{Strictness of the norm inequality}\label{pi:polar-support-s3}

Suppose \(e_1\in\overline{K e_2}\). In any algebraic representation \(W\)
including the diagram action, let \({\rm wt}_\theta\) be the exponent
operator of \(\theta\): on a Frobenius eigenspace whose eigenvalue has absolute value
\(q^{-t}\), for geometric Frobenius, it acts by \(t\). It is the same for
\(e_1\) and \(e_2\), since it depends only on \(\theta\). For either
element \({\rm wt}_\theta=Y_i+h_i/2\), where \(h_i\) also denotes the infinitesimal
grading of the triple. The mixed trace \({\rm tr}(Y_ih_i)\) vanishes, as
one sees by taking the trace of \(h_i\) on each \(Y_i\)-eigenspace. On a
string of the triple of dimension \(l\), the trace of \((h_i/2)^2\) is
\[
 \sum_{a=0}^{l-1}\bigl(a-(l-1)/2\bigr)^2
 =\frac{l(l^2-1)}{12}
 =\frac12\sum_{j=1}^{l-1} j(l-j),
\]
and \(l-j\) is the rank of the \(j\)-th power of the raising operator on
this string. Consequently
\begin{equation}\label{pi:polar-support-2}
 {\rm tr}(Y_1^2)-{\rm tr}(Y_2^2)
 =\tfrac12\sum_{j\geq1}j
   \bigl({\rm rank}_W(e_2^j)-{\rm rank}_W(e_1^j)\bigr),
\end{equation}
where \(e_i^j\) is the \(j\)-th power of the operator by which \(e_i\)
acts on \(W\). The ranks may also be taken separately from exponent
\(u\) to \(u+j\), and within each isotypic component \(R_0\) of the bounded
Weil part after removal of the real exponents: for \(v=u+j\) the contribution of the
multiplicity spaces is \(\tfrac12\dim R_0\,(v-u)(r_2(u,v)-r_1(u,v))\),
where \(r_i(u,v)\) is the rank of \(e_i^{v-u}\) between these positions.
Each difference \(r_2(u,v)-r_1(u,v)\) is nonnegative by semicontinuity,
since \(K\) preserves this decomposition.

In the adjoint representation already the term \(j=1\) detects a strict
specialization. Its two blocks \(\mathfrak k\to V\) and
\(V^*\to\mathfrak k\), on which the bounded Weil part acts trivially, both have rank
\(\dim Ke_i\), by invariance of the pairing (extended nondegenerately
on the center). Hence the difference of traces is at least
\(\dim Ke_2-\dim Ke_1\). This is positive when the two orbits are
distinct, since the boundary of each of the finitely many connected
components of \(Ke_2\) has smaller dimension. Equip the real dual
apartment with the quadratic form given by this adjoint trace form on
its derived part and any positive invariant form on its central part,
the two being orthogonal. The central coordinates of \(Y_1\) and \(Y_2\)
agree, because the triples are killed in the abelianization. Thus
\begin{equation}\label{pi:polar-support-3}
 \|Y_1\|>\|Y_2\|\quad\text{for a strict specialization}.
\end{equation}
\space
\subsection{Induction of standard classes}\label{pi:standard-order}

We compute the parabolic induction of a standard module in the
Grothendieck group: it is the sum of the standard modules of the
induced parameter, with multiplicities given by restriction of enhancements
\eqref{pi:standard-order-3}.

For a parabolic with Levi \(M\), let \(\sigma\) be an irreducible
representation of \(M(F)\) and \(\Phi_M\) its L-parameter. Denote
the composite with \({}^LM\to{}^LG\) by \(\Phi\). Use \(K,V\) for the chart at the ambient semisimple parameter,
\(e\) for the common raising element. For an irreducible representation \(\pi\) above the same
semisimple parameter let \(e_\pi\) denote its raising element after alignment. Write
\(\Delta_\sigma\) and \(\Delta_\pi\) for the positive standard modules with these
heads in the two groups. Let \(B_M,B_G\) denote the enhancement groups of
\(\Phi_M,\Phi\), or the component groups \(\overline S_D\) of the inverse images
for the same rigid band. The map \(B_M\to B_G\) is the centralizer map. Write \(\rho\) for the
enhancement of \(\sigma\).

\begin{proposition}\label{pi:standard-order-result1}
On an inner form or a rigid inner twist, with central Newton reduction on
the given parabolic (fix the ambient basic class and its reducing Levi
class, or the compatible rigid objects with their common band, and use
only enhancements of the indicated central characters),
\begin{equation}\label{pi:standard-order-3}
 [i_M^G\Delta_\sigma]=
 \sum_\lambda\dim\Hom_{B_M}(\rho,\lambda|_{B_M})
 [\Delta_{\pi_{\Phi,\lambda}}].
\end{equation}
\end{proposition}

\subsubsection{Changing parabolics}\label{pi:standard-order-s3}

Write $Y$ for the real part of $\Phi_M$, viewed in the ambient
apartment. Put $L=Z_M(Y)$ and $H=Z_G(Y)$ in dual notation.
Then $L\subset H$. One may work with the given parabolic subgroups before
making either standard. The real character of \(L_c\) gives a direction
in the split center, so its centralizer on the form gives this ambient type,
and its intersection with the given Levi is the original polar Levi. The
central Newton reductions compose by uniqueness. For a change to standard
positions use representatives carrying the positive Levi system to the new
positive Levi system. The diagram-fixed Tits representatives preserve the
restricted Whittaker data by the pinned calculation (\S\ref{pi:chambers-s1}).
They carry the basic Levi reduction to the conjugate reduction and the smooth
map to the corresponding group identification. Indeed on the quasi-split group
the pair changes by this rational conjugation, and on the basic object one
extends that change of structure group and uses right translation by the
representative to compare the induced ambient objects. A different
identification of the reduced basic object acts by inner conjugation on its
automorphism group. Thus functoriality under based isomorphisms of the generic
member, the action and the Whittaker datum uses the same enhancements.

We can compute induction of the \(L\)-member in the Grothendieck group using a
parabolic through \(H\), positive outside \(H\). For clarity about changing the
parabolic, vary the real twist in the complex unramified torus of \(L_c\). Each
compact Hecke trace of induction is a Laurent polynomial: the compact
realization has the same compact-level space throughout, and the Iwasawa
valuations take only finitely many values on the compact support times the
compact model. At every unitary twist the two inductions agree by bounded Levi
branching \eqref{pi:chambers-4}, since the input stays tempered. The unitary
torus is Zariski dense, so traces agree at the required twist, and independence
of finite-length characters gives equality of classes. Equivalently test on
the vectors fixed by a compact open subgroup small enough to see the finitely
many constituents, and use independence of characters of irreducible modules there.

In \(H\) the real twist extends centrally. Remove it, apply the same bounded
branching from \(L\) to \(H\) and restore it. Induction from \(H\) to \(G\) now
gives exactly the ambient positive standard modules. The polar identifications
\(B_H\to B_G,\ B_L\to B_M\) are equivalences at the prescribed weights by
induction \eqref{pi:ordinary-kernel-3}--\eqref{pi:ordinary-kernel-4}.
They commute with the horizontal restrictions because all four maps come from
the same centralizer inclusions and quotients. Thus the multiplicity just
computed in \(H\) is exactly the Hom dimension in \eqref{pi:standard-order-3}.
This proves \eqref{pi:standard-order-3}.

For torus center use the fixed basic lift and the common Newton correction
\eqref{pi:rigid-weights-4}. It preserves the restriction Hom dimensions, the
parabolic subgroups and the orbit calculations. For arbitrary center choose
a suitable enlargement (\S\ref{pi:rigid-kernels-s1}) for the ambient semisimple parameter
and its Levi reductions, lifting the inducing parameter first. The centralizers
upstairs surject onto the centralizers of the downstairs semisimple parameters, the kernels of
these surjections are central and connected, and the centralizers act on the same operator spaces. The lifts give irreducible
restrictions, bijections at the fixed lifted semisimple parameters, and corresponding
positive standard modules by the Levi argument of the rigid theorem
(\S\ref{pi:rigid-kernels}). Restriction commutes with induction on the common
flags. It is exact, so \eqref{pi:standard-order-3}
holds on the given rigid inner twist. \hfill$\square$

\subsubsection{Localization and a real central twist}\label{pi:standard-order-s2}

Let \(Q\) now be any parabolic of the inner form with Levi \(L\) and let
\(\delta_s\) be a real central twist of a tempered irreducible representation there. The Levi
raising element \(e\) is open in \(V_L\) and has reductive stabilizer \(C_L\),
by the raising calculation after removal of the central twist. The geometric
object
\[
Y=L_{K_L e}v_{c!}\delta_s
\]
is local on that orbit and has \(v_c^*Y\simeq\delta_s\) by the unit. Here
\(L_{K_L e}\) is localization to the inverse image of the orbit in the full
Levi frame. We justify both the coordinate and twist conventions.

For a bounded parameter the extreme-line open of the open chart
(\S\ref{pi:monodromy-open-s1}) and this open have exactly the same inverse
image on the closed scalar fiber, by its fiber description and the chart (\S\ref{pi:diagonal-frame}). They therefore give the same operation on
scalar torsion objects: pass to the intersection, since on either open the
further complement misses the scalar fiber and acts by zero there, by tensoring
with the scalar Koszul complexes. The unit assertion is filtered induction
\eqref{pi:filtered-induction-6} and exhaustion of the tempered list. A real
central twist comes from a rational-character torus map, with a character of
the torus of points, by real linear extension of the valuation lattice. Apply
the basic endpoint comparison (\S\ref{pi:central-period-s4}) before
localization to the graph of that map and to the external product of the
original irreducible representation and the torus character. On the adjoint representations, projectors and
section in the open chart \eqref{pi:monodromy-open-1} the pullback is
unchanged, since the extra factor is central. Take the telescopes as in the
comparison on the open (\S\ref{pi:central-branching}). On the product this is
the original operation times the unchanged torus member. Restriction by the
graph now gives the twisted unit isomorphism. The same raising argument and
fiber description apply since the real twist is central. All these inputs are
scalar bounded because the basic extension of an irreducible representation has scalar character and
open localization preserves the bound.
\space
\subsection{The tempered category at a bounded parameter}\label{pi:tempered-column}

Let \(\Phi\) be a bounded L-parameter. We show that the finite-length
representations with tempered constituents at the semisimple parameter of \(\Phi\)
form a category equivalent to finite-length modules over a regular
complete local ring \(S\) with a compatible action of the group \(B_\Phi\),
and that this equivalence computes all smooth Ext groups
(Theorem~\ref{pi:tempered-column-thm}). The functor is defined by maps
out of the projective cover of the generic member. The argument uses
the classification of Part~I, but neither an equivalence of categories on the
whole parameter scheme nor a formula for standard multiplicities.

\subsubsection{Statement}\label{pi:tempered-column-s1}

Use the bounded \(\Phi\), minimal parameter Levi \(M\), generic members
\(\tau\) there and \(p\) on \(G\), \(I_0=i_P^G\tau\), and notation
\eqref{pi:chambers-1} of the chamber calculation. In particular
\[
\begin{aligned}
C&=Z_{\widehat G}(\Phi),\; C_d=(C\cap \widehat G_{\rm der})^\circ,\; B=C/C_d,\\
T&\subset C^\circ,\; B_0={\rm im}(Z_C(T)\to B),
\; R_\Phi=B/B_0 .
\end{aligned}
\]
Here \(T\) is a maximal torus. Put \(A=k[[\mathfrak t^\vee]]\), the completed
coordinate ring at zero of \(\mathfrak t={\rm Lie}(T)\), and \(S=A^{W_0}\),
\(W_0=W(C^\circ,T)\). The action of \(B\) on \(S\) factors through \(R_\Phi\).
This is the invariant ring after homogeneous descent on the open and connected
invariants, by the chart calculation (\S\ref{pi:monodromy-open-s4}). We take
invariants by \(C_d\) on \emph{modules}, thus retaining the full central
weights. On the coefficient ring \(C_d\) and \(C^\circ\) give the same
invariants since \(C^\circ=Z^\circ C_d\) and \(Z\) acts trivially.

Let \(\mathcal T\) consist of finite-length representations on basic classes
with only tempered constituents at \(\theta_\Phi\), allowing finite sums across
classes. Write \(X_U=F_U^G p\) for the action of a finite-dimensional \(B\)-module \(U\), used as a dual
enhancement (of weight \(-b\) on the class \(b\)). On
the quasi-split group take the projective cover \(Q_p\) at the completed
point, sending objects in other degrees to zero under its Hom. Use completed
Hom to objects of finite length. Define \(D\) by
\begin{equation}\label{pi:tempered-column-1}
{\rm Hom}_B(U,DY)
={\rm Hom}(Q_p,F_{U^\vee}^G Y),\qquad Y\in\mathcal T,
\end{equation}
including contravariance on \emph{all} maps between the bundles of \(U\) on the
open, by their dual maps in the action.

\begin{theorem}\label{pi:tempered-column-thm}
The functor \(D\) is an equivalence, and
\begin{equation}\label{pi:tempered-column-2}
\begin{aligned}
\mathcal T&\ \xrightarrow[\ D\ ]{\sim}\
\{\text{finite-length }S\text{-modules}\\
&\hphantom{\ \xrightarrow[\ D\ ]{\sim}\ \{}\text{with compatible algebraic }B
\text{-action}\},\\
D(X_U)&=k\otimes U,\qquad D(F_U^G Y)=U\otimes D(Y),\\
{\rm Ext}^j_{\rm sm}(X_U,X_V)
&\simeq
\big(U^\vee\otimes V\otimes
\bigwedge^j(\mathfrak m_S/\mathfrak m_S^2)^\vee\big)^B .
\end{aligned}
\end{equation}
The equivalence takes basic degree \(b\) to modules of central weight
\(-b\). Ext between distinct degrees is zero, since the fixed center
acts trivially on the scalar variables and the Ext formula takes
invariants. Here Ext is smooth Ext on each form, summed over the classes, and products
are Yoneda products, with exterior multiplication in the last formula.
More generally \(D\) identifies smooth Ext between arbitrary objects of
\(\mathcal T\) with Ext of equivariant \(S\)-modules. In particular the
bounded derived category of \(\mathcal T\) embeds fully faithfully into
the smooth derived category.
\end{theorem}

In \(D(X_U)\) the factor \(k\) is the residue field \(S/\mathfrak m_S\)
as a module, not a derived tensor product at zero. The proof occupies
the rest of this subsection.

\subsubsection{Construction and the order on irreducible representations}\label{pi:tempered-column-s2}

We recall the elementary completion convention. By Bernstein finiteness
\cite[Theorems~1.1--1.2]{DHKM} a compact projective generator of a block
has endomorphism algebra finite over its center and noetherian. Indeed
it is a retract of a finite sum of compact inductions from compact open
subgroups, and its spaces of invariants under these subgroups are finite
over the finitely generated image of the Bernstein center. In the relevant finitely many blocks the center is
finite over the image of the scalar algebra. Indeed on a support torus the
coefficients of a sufficiently divisible Frobenius power and its inverse in a
faithful representation give integrality of each weight character and its
inverse, by the eigenvalue list of the scalar-twisted support. These weights
generate a finite-index lattice, which suffices for finiteness. Take the finite
Weyl quotient. This uses precisely the forward twist and induction identities
of one leg (\S\ref{pi:one-leg-s4}) and finite fibers
(\S\ref{pi:finite-fibres}). Complete at \(\theta_\Phi\). The algebra is
semiperfect by idempotent lifting over the complete local scalar ring, so
\(Q_p\) exists and is a completed retract of a compact projective.
Its Hom is exact on this finite-length category, of dimension one on \(p\) and
zero on all other irreducible representations.

On finite lengths at the scalar point that functor also equals the chosen
Whittaker coinvariant functor in the degree zero, up to a choice of
isomorphism. Indeed the latter is exact and has the same values in dimension on
the irreducible representations by generic uniqueness (\S\ref{pi:weights-and-seeds-s4}). Over each
finite Artin quotient an exact finite-valued functor to vector spaces is
represented by a finite projective: evaluate on the regular module, use
presentations to express the functor as tensor with a right module and use
exactness to make that module projective. If the finite algebra is \(A'\)
and this right projective module is \(P'\), the representing left
projective is \({\rm Hom}_{(A')^{\rm op}}(P',A')\), by the tensor--Hom
identity for finite projectives. Its multiplicities are determined by
the dimensions of the functor on the simple modules. These identifications may be made compatible on the successive
scalar quotients since isomorphisms between the representing projectives lift
by projectivity and Nakayama. Only a choice of scalar on the residue is needed
for the simple comparison.

The action on \(\mathcal T\) and its full thick subcategory is that of filtered
induction, \eqref{pi:filtered-induction-6}--\eqref{pi:filtered-induction-7},
using Theorem~\ref{pi:bounded-translation}. On irreducible representations and their sums
\eqref{pi:tempered-column-1} equals
\[
{\rm Hom}(Q_p,X_{U^\vee\otimes V})
\simeq {\rm Hom}_B(U,V)
\]
for \(Y=X_V\), after choosing a generator on \(p\), by the regular kernel.
Exactness then gives finite total multiplicity on all of \(\mathcal T\). All
maps between constant open bundles of these representations are
\[
(S\otimes{\rm Hom}_k(U,V))^B ,
\]
since the fiber representations kill \(C_d\). Hence
\eqref{pi:tempered-column-1} defines an \(S\)-module with \(B\)-action.
Explicitly these are the Homs between the free modules \(S\otimes U\), and an
additive contravariant functor on them is determined by its represented
\(B\)-space and multiplication by \(S\). For any finite \(B\)-stable span of
scalar functions take the maps from its tensor with a representation into that representation by multiplication. Contravariance gives the adjoints of the module operation, with
associativity given by composition. The spans suffice since the action on \(S\)
factors through a finite group. The resulting finite-dimensional module is
killed by a power of \(\mathfrak m_S\) since \(S\) is local with residue \(k\).
On a simple \(B\)-space this ideal acts by zero, by stability and Nakayama. The
tensor formula follows by moving the dual representation inside
\eqref{pi:tempered-column-1}, respecting these multiplication maps. This
already proves the order on irreducible representations and faithfulness on the heart, since an
exact functor which detects every nonzero object detects images.

\subsubsection{A tower of generic inductions}\label{pi:tempered-column-s3}

Consider the pro-object \(\mathcal I=(I_n)_{n\ge1}\) with terms the
inductions of the universal twist of \(\tau\) at zero modulo the \(n\)-th
power of the maximal ideal of \(A\). These are in \(\mathcal T\) by the compact picture and
exactness of induction. For continuous maps from a tower to a finite object
take the direct limit over its finite source stages. Then
\begin{equation}\label{pi:tempered-column-3}
D\mathcal I={\rm Ind}_{B_0}^B A
\end{equation}
as completed equivariant \(S\)-modules, with \(S\) acting through restriction
to \(A\) in the identity coordinate, and its translates in the others.
Explicitly the functions \(g\mapsto f(g)\in A\) constant on right
\(B_0\)-cosets have \((s f)(g)=(g^{-1}s)f(g)\). The pro-object corresponds to
the system of finite quotients in these topologies.

To prove this, in testing by \(U\) only \(U^{B_0}\) contributes. The other
summand gives zero on every layer by induction of restricted enhancements and the
Levi generic calculation in the generic commutant (\S\ref{pi:chambers-s2}). On
\(U^{B_0}\) the action is the tensor with the underlying vector space on the
inducing jets. Their Whittaker spaces are free lines over the twist quotients,
by heredity with a common additive character. Choose compatible generators. By the calculation
on jets (\S\ref{pi:filtered-induction-s5}) the maps on this part are the
equivariant bundle matrices evaluated in \(A\) at the inducing twist. This
includes the projected block of any map between two representations, by equivariance for
\(B_0\) acting trivially on \(S\). These are exactly the tests of
\eqref{pi:tempered-column-3} by Frobenius reciprocity. By
\cite[Theorems~10.6 and~12.2]{piEtLie} for the reflection group
\(W_0\), followed by completion at the origin, \(S\) is regular and \(A\)
is free of rank \(|W_0|\) over \(S\); the cited results over \(\C\) pass
to \(k\) through the rational form of \(\mathfrak t\) given by the
cocharacters. In particular
\eqref{pi:tempered-column-3} is projective in the equivariant module sense by
averaging. Both adic filtrations are cofinal by finiteness and the unique point
over zero.

\subsubsection{Vanishing of Ext out of the tower}\label{pi:tempered-column-s4}

For \(Y\in\mathcal T\) we claim
\begin{equation}\label{pi:tempered-column-4}
\varinjlim_n{\rm Ext}^j_{\rm sm}(I_n,Y)=0\quad(j>0),\qquad
\dim{\rm Hom}(\mathcal I,I_0)=|W_0||R_\Phi|.
\end{equation}
Here \(I_0=i_P^G\tau\) is the residue induction, hence \(I_1\) in the
indexing of the tower. Each \(I_n\) is supported on the trivial basic class, and all Ext
groups from it to the other components vanish, so we may take \(Y\) on
this class.

By second adjointness and exactness we test the inducing tower against
\(r_{\bar P}Y\). First test each simple constituent \(\sigma\) of this Jacquet
module. The central character on a free lattice \(\Lambda\) of full split rank
in the Levi center must agree with that of \(\tau\), or all groups vanish by
separation. When it agrees, \(\sigma\) is tempered. Indeed in the Jacquet
criterion for the Levi, extend each contracting direction for a smaller
parabolic in it by a sufficiently large multiple of a contracting direction for
\(\bar P\). Transitivity applies the ambient criterion and the added central
direction has absolute value one. One may clear denominators and use any finite
set of rational chamber generators.

Use the finite-index subgroup \(\Lambda\times M^1\) of the calculation
with fixed central character, \eqref{pi:central-period-3}, where \(M^1\) is the common kernel of the
valuations of rational characters on the Levi. The map of unramified twists to
the lattice characters is étale at the identity by the finite-index lattice
map. On this subgroup the tower is the fixed \(M^1\)-module of \(\tau\) times
the successive neighborhoods of its lattice character. One can equivalently
use the quotients by the \(n\)-th powers of individual lattice coordinates
vanishing at that character, by cofinality. Take the tensor resolution with the
Koszul complex of these powers. In the lattice Ext complexes into the fixed
character the differential is zero, and transition to the next powers
multiplies each positive exterior term by vanishing coordinates. Thus in the
colimit only degree zero of that factor remains. Equivalently a lattice map to
the fixed character factors through the constant residue. Passing to invariants
of the finite quotient commutes with the colimit. On the surviving part it
gives precisely the Ext from \(\tau\) to \(\sigma\) with fixed central character on
the central lattice, by the
residue map, so no choice of splitting of quotient actions on the other terms
is needed.

This last group is zero in positive degrees. For discrete \(\sigma\) use the
calculation with fixed central character just cited. Otherwise \(\sigma\) is a direct summand
of a unitary induction \(i_Q^M\nu\) from a proper Levi \(L\) with
\(\nu\) discrete, by the tempered support theorem of
\S\ref{pi:generation-s1}. In the unrestricted category adjunction of the exact functors gives
\[
 {\rm Ext}_M^j(\tau,i_Q^M\nu)
 ={\rm Ext}_L^j(r_Q\tau,\nu)=0 .
\]
Indeed on a strictly contracting element of the split center of
\(L\) every Jacquet exponent of the discrete \(\tau\) has modulus
different from one, whereas that of \(\nu\) is unitary. The
annihilating polynomials are coprime. Now use the factorization
\eqref{pi:central-period-3}, with fixed central character on the central lattice. Degree zero on an irreducible representation is
one exactly for \(\sigma=\tau\). Filtration of \(r_{\bar P}Y\) proves the
vanishing and computes degree zero by composition multiplicity.

In \(r_{\bar P}I_0\) only the normalizer terms can contribute \(\tau\). In the
other cells the geometric lemma uses a proper Jacquet module of \(\tau\), with
strict inequality on the transported central contracting direction. More
explicitly take the direction in the center of the testing Levi generic in its
contracting chamber. On the inducing Levi transported back it contracts the
radical of the intersected parabolic and pairs trivially with its Levi roots.
If that parabolic is proper, strictness survives the subsequent induction since
the direction is central in the testing Levi. If it is the full Levi, equal
ranks and dimensions give a normalizer position. Thus the desired multiplicity
is the number of positions fixing \(\tau\), namely \(|\mathcal
W|=|W_0||R_\Phi|\) by rational positions (\S\ref{pi:chambers-s1}). This proves
\eqref{pi:tempered-column-4}, including \(M=G\).

We now have an injection
\begin{equation}\label{pi:tempered-column-5}
{\rm Hom}(\mathcal I,Y)\ \longrightarrow\
{\rm Hom}_{S,B}(D\mathcal I,DY) .
\end{equation}
This follows from faithfulness on the finite stages and exactness of filtered
colimits. For \(Y=I_0\) the right side has dimension \(|W_0||R_\Phi|\) by
\eqref{pi:tempered-column-3}, since \(DI_0=k\otimes k[R_\Phi]\) by the generic
induction formula \eqref{pi:chambers-2}. Both sides are additive on direct
summands, so \eqref{pi:tempered-column-5} is an isomorphism on every irreducible representation
occurring there. All other irreducible representations have zero right side by
\eqref{pi:tempered-column-3}, as the irreducibles with \(B_0\)-invariants are
exactly the inflated ones. Exactness by \eqref{pi:tempered-column-4} and
projectivity by \eqref{pi:tempered-column-3} prove \eqref{pi:tempered-column-5}
for every \(Y\).

By the tensor adjunction on the \emph{full thick subcategory},
\eqref{pi:tempered-column-4} in positive degrees and
\eqref{pi:tempered-column-5} also hold with \(\mathcal I\) replaced by
\(F_U^G\mathcal I\) for any finite \(B\)-module \(U\). In particular no chamber
operators for nongeneric inducing data have entered the count. The
corresponding modules \(U\otimes D\mathcal I\) are projective and together
detect every irreducible representation, by adjunction and the occurrence of \(p\). This handles
precisely the enhancements requiring positions outside \(B_0\).

\subsubsection{Proof of the equivalence}\label{pi:tempered-column-s5}

Here are details of the passage to an equivalence. Use finite sums of the
preceding towers as sources \(\mathcal P\). Each finite \(Y\) receives a
surjection from one of them: lift generators of its head by
\eqref{pi:tempered-column-4}, \eqref{pi:tempered-column-5} and the detection
assertion. A map out of a tower to a finite object factors at a finite stage.
Finite length and the head criterion give the surjection there. To prove
fullness on finite \(Y,Y'\), precompose an equivariant \(S\)-map \(DY\to DY'\)
with such a surjection. Lift by \eqref{pi:tempered-column-5}, taking a common
stage at which the equality holds. The lifted map vanishes on the kernel of the
stage surjection by exactness and faithfulness of \(D\). It therefore descends.
For essential surjectivity each finite target \(N\) receives a surjection from
\(D\mathcal P\), since the projectives above cover the irreducible representations. Take a finite
stage, with kernel \(N'\). Cover \(N'\) in the same manner and lift the
composite into that stage by \eqref{pi:tempered-column-5} at some finite level.
The cokernel maps to \(N\).

For higher Ext use effacement in the first variable. Given an ambient smooth
class of positive degree, pull it back along a finite-stage surjection to its
source. At a later stage it is zero by \eqref{pi:tempered-column-4} and tensor
adjunction. The composite is still surjective. Thus on \(\mathcal T\) the
ambient Ext is a universal cohomological functor and agrees with Yoneda Ext in
\(\mathcal T\), by the identity in degree zero. The same holds for
finite-length modules on the right. To check it there, the towers of
\eqref{pi:tempered-column-3} and their tensors are cofinal quotients of
equivariant free \(S\)-modules by powers of \(\mathfrak m_S\). On underlying
modules the same Koszul powers argument as in \eqref{pi:tempered-column-4}
kills positive Ext to a residue module in the colimit. Take equivariant
invariants, exact by linear reductivity, then use a composition series for the
target. For this computation finite free equivariant resolutions exist by
lifting finite stable spans of generators and averaging, with the last
projective splitting averaged. This gives the ambient Ext comparison, including
products by naturality of the Yoneda map. Finally take a \(B\)-equivariant
system of formal parameters by splitting the cotangent projection (the scalar
action factors through a finite group). Its Koszul resolution gives
\eqref{pi:tempered-column-2}. The derived assertion follows by truncation.
\hfill\(\square\)
\space
\subsection{Projective covers and the tempered projection}\label{pi:open-projectives}

Extension by zero from the basic open, followed by localization on the
spectral open of the Deligne orbit and restriction back to the basic
open, is the projection \(\mathcal L=v^*Lv_!\) onto the tempered part. It
is defined on scalar-torsion complexes, including unbounded ones
(Proposition~\ref{pi:open-projectives-result1}). We apply it to the
completed projective cover \(Q_\sigma\) of an irreducible representation
\(\sigma\) at the semisimple parameter, through the finite scalar Koszul
tests that define the modules \(\widehat D^j(Q_\sigma)\) built from the
functor \(D\) of Theorem~\ref{pi:tempered-column-thm}. These modules are
\(S\otimes U_\sigma\) in degree zero if \(\sigma\) is tempered, and zero
otherwise. A map of covers acts by precomposition on the represented
functors \eqref{pi:open-projectives-4} and induces a map in the original
direction on the representing projectives
(Theorem~\ref{pi:open-projectives-result2}). The proof computes the
Koszul tower of \(Q_\sigma\) by its maps to finite complexes.

Use the notation of \S\ref{pi:tempered-column}, including
\(D,\mathcal T,S,B\), and the weights of dual enhancements. Let \(v\) be the entire basic open,
\(L\) localization by the extreme-line section at the completed scalar point,
and
\[
P=L v_!,\qquad R=v^*,\qquad \mathcal L=R P .
\]
In this notation \(R\) on the localized category is right adjoint to \(P\).
Start in the derived categories of scalar torsion objects, with no bound on
powers. The ambient scalar ring will be denoted by \(R_0\), its maximal ideal
by \(\mathfrak m\). All statements are local on the finite-type spectral
components at the semisimple parameter. Extension by zero on the basic open is
scalar-linear, using full faithfulness and the basic scalar action. The
analogous restriction assertion follows by adjunction.

\subsubsection{The projection on complexes}\label{pi:open-projectives-s1}

\begin{proposition}\label{pi:open-projectives-result1}
The functor \(\mathcal L\) is the left adjoint to the inclusion of the
localizing subcategory generated by \(\mathcal T\) into the scalar torsion
smooth derived category. In particular it takes finite complexes with
finite-length cohomology there to bounded complexes with cohomology in
\(\mathcal T\).
\end{proposition}

For a localized $Z$, first check the constituents of $RZ$.
Present each basic group as a stratum of the trivial class as in
\S\ref{pi:one-leg-s6}, preserving the adjoint representations and Weil
matrices defining $L$. For temperedness it suffices to exclude a
strictly positive aligned exponent for a maximal $Q$. Let $\sigma$ be an
irreducible representation of the Levi over the scalar violating the
weak inequality of \eqref{pi:one-leg-6}. Then the height $d_0$ in
\eqref{pi:one-leg-3} is positive. Already at $n=1$ the negative
projector lands in the cut at $-d_0$, the middle operator preserves that
cut, and the positive projector kills it. Thus the compressed block
vanishes on $v_!i_Q\sigma$. After tensoring
by the dual source line this is the section inverted by $L$.
Hence $P i_Q\sigma=0$. By second adjointness the opposite
Jacquet complex admits no maps from any shift of $\sigma$.

As in \S\ref{pi:one-leg-s4}, its support in each block is
a finite set of central points over the scalar,
by finiteness in \S\ref{pi:tempered-column-s2}. Elementwise
torsion suffices since a compact projective and its induction
commute in Hom with the telescopes inverting scalars. At each
central point violating the weak inequality the irreducible representations generate the point category by the
stable Koszul argument there. Thus the whole point vanishes.
The exponent criterion and central compatibility leave only
tempered constituents. Finitely generated parts have finite
length by the common ideal power on their generators.

To justify generation without boundedness, let $\mathcal U$
be the localizing category of the tempered irreducible representations. Locally
finite length with these constituents is closed under subquotients,
extensions and sums by noetherianity (\S\ref{pi:tempered-column-s2}). From $RZ$ successively
kill all maps from shifts of these irreducible representations and take the telescope.
The resulting complex is right orthogonal to $\mathcal U$ by
compactness (finite building resolutions with split center,
\cite[Theorem 1.2(b)]{piOS2}, and the noetherianity of
\S\ref{pi:tempered-column-s2}).
Its cohomology still has the indicated support. Here compactness is
used as follows. In the building resolution take a level generating the
given finite-length representation. The enlarged building has finite
dimension, finitely many orbits of cells modulo the group, compact open
cell stabilizers and, by admissibility, finite-dimensional coefficient
spaces; in characteristic zero the averaging over the stabilizers is
exact. Equivalently, use the finite projective dimension given by this
resolution and take finitely generated syzygies in a noetherian
Bernstein block. Thus the finite stages and the irreducible test objects
are compact, and the column bound below depends only on the group.

Test this complex by the finite stages of $F_U^G\mathcal I$.
The cohomology spectral sequences have a common finite column
bound by finite smooth homological dimension on the groups in
each test. In the filtered colimit over source stages all
positive columns vanish by \eqref{pi:tempered-column-4} and
tensor adjunction. Column zero detects every nonzero module
by a simple submodule and \eqref{pi:tempered-column-5}. Both
assertions extend to unions by compactness of the stages.
The abutments vanish by orthogonality, so the telescope is
zero and $RZ\in\mathcal U$.

By filtered induction, \eqref{pi:filtered-induction-6}, the unit \(1\to R P\)
is invertible on \(\mathcal T\), hence on \(\mathcal U\) by continuity. The
counit \(P R P X\to P X\) is now invertible for every scalar torsion \(X\). Its
cone has zero restriction by the triangle identity and lies in the localizing
category generated by the image of \(P\). Adjunction makes that cone right
orthogonal to this category, forcing zero. Thus for \(Y\in\mathcal U\)
\begin{equation}\label{pi:open-projectives-1}
{\rm RHom}(\mathcal L X,Y)\simeq {\rm RHom}(X,Y).
\end{equation}
The inclusion preserves sums. Compact objects consequently project to compact
objects in \(\mathcal U\), the thick closure of the finite generators. This is
precisely the bounded finite-length assertion, also by the Ext comparison
(\S\ref{pi:tempered-column-s5}). \hfill\(\square\)

\subsubsection{The functor $D$ on the open}\label{pi:open-projectives-s2}

Let \(Q_p\) be the completed projective cover of \(p\) on the trivial class. For a finite scalar
torsion complex \(Y\) the internal Hom from \(v_{0!}Q_p\) to \(v_!Y\),
localized on the spectral open, descended to the monodromy point while
retaining the Frobenius variable, and taken in \(C_d\)-invariants, has
cohomology
\begin{equation}\label{pi:open-projectives-2}
D(H^j\mathcal L Y).
\end{equation}
Here and below a finite complex has bounded finite-length cohomology at the
indicated scalar point. In particular \eqref{pi:open-projectives-2} on \(X_U\)
is \(U\) in degree zero with residue action. It identifies the \emph{whole}
\(B\)-representation.

Indeed test the internal Hom by an ambient bundle $V$ and
move it by duality:
\[
 {\rm Hom}^j(V\star v_{0!}Q_p,v_!Y)
 ={\rm Hom}^j(v_{0!}Q_p,V^\vee\star v_!Y).
\]
Use a compact projective and then its completed
idempotent. A common scalar power kills $Y$ as a morphism
by finite filtration, hence kills every target after bundle
action. Inserting powers of the section and passing to the
colimit therefore localizes the left side and inserts $L$ on
the right, by compactness before taking the projector.
The identity is natural for polynomial matrices, with dual
maps on the right. By \eqref{pi:monodromy-open-4} the projector
of any $B$-bundle $U$ on the open and all its maps are such
matrices at this scalar order after clearing section powers.
Thus the right side for $U$ becomes
\[
 {\rm Hom}^j(v_{0!}Q_p,\mathcal H_{U^\vee} P Y)
 ={\rm Hom}(Q_p,F_{U^\vee}^G H^j\mathcal L Y)
\]
by the counit and exactness on tempered extensions. This is
\eqref{pi:tempered-column-1}. Testing by all $U$ takes exactly
$C_d$-invariants on the descended rational module, equal to
$C^\circ$-invariants at torsion basic weight. There is no
further derived fiber.

\subsubsection{Completed projective covers}\label{pi:open-projectives-s3}

For a fixed form let \(Q_\sigma\) be a completed projective cover of
\emph{any} irreducible representation at the semisimple parameter. Choose generators \(t_1,\ldots,t_r\)
of the scalar maximal ideal, and put \(K_n=K(t_1^n,\ldots,t_r^n)\) in
cohomological degrees \([-r,0]\), with maps to the preceding powers equal to
the identity in degree zero. Form
\[
Y_n=Q_\sigma\otimes K_n,\qquad
\widehat D^j(Q_\sigma)=\lim_n D(H^j\mathcal L Y_n).
\]
These are finite complexes by finiteness of the block algebra
and the annihilating scalar powers. Computing on the compact
projectives themselves and then taking the completed idempotent gives the
same result by flat completion on the terms and the scalar
bound on cohomology. We keep all Koszul degrees since the
cover need not be scalar flat.

\begin{theorem}\label{pi:open-projectives-result2}
With \(U_\sigma\) the dual enhancement of a tempered irreducible representation \(\sigma\)
in the regular kernel, one has
\begin{equation}\label{pi:open-projectives-3}
\widehat D^j(Q_\sigma)=
\begin{cases}
S\otimes U_\sigma &\sigma\text{ tempered and }j=0,\\
0 &\text{otherwise}.
\end{cases}
\end{equation}
The projective identification is up to isomorphism, and is natural in the
following sense. The projective on the right represents the exact functor
\begin{equation}\label{pi:open-projectives-4}
N\longmapsto {\rm Hom}(Q_\sigma,D^{-1}N)
\end{equation}
on finite-length equivariant \(S\)-modules. In particular maps between covers
are measured by their precomposition on \eqref{pi:open-projectives-4}.
These statements apply at arbitrary basic weights.
\end{theorem}

For the proof put \(Z_n=\mathcal L Y_n\). For any finite equivariant
\(S\)-module \(N\) of finite length in this weight,
\eqref{pi:open-projectives-1} gives
\begin{equation}\label{pi:open-projectives-5}
\varinjlim_n{\rm Hom}(Z_n,D^{-1}N[i])
=
\begin{cases}
{\rm Hom}(Q_\sigma,D^{-1}N)& i=0,\\
0 & i\ne0 .
\end{cases}
\end{equation}
Indeed compute from the compact projective and then take
the idempotent. For large powers the Hom differential is zero
and further transitions kill every positive exterior term by
nilpotence.

Transport $Z_n$ by \eqref{pi:tempered-column-2} to the bounded
derived category of the finite-length equivariant heart.
Put $M=S\otimes U_\sigma$ for a tempered head and zero
otherwise. The exact functor \eqref{pi:open-projectives-4} is
represented on finite lengths by $M$. At the given weight use
the twisted crossed product for the finite group $\bar B=B/{\rm im}(Z)$. In a
nonempty weight the central character factors through ${\rm im}(Z)$,
say as $\chi$. With a set-theoretic section $t$ of $B\to\bar B$ put
$c(\beta,\beta')=t(\beta)t(\beta')t(\beta\beta')^{-1}\in{\rm im}(Z)$. The relations are
$[\beta]s=\beta(s)[\beta]$ and $[\beta][\beta']=\chi(c(\beta,\beta'))[\beta\beta']$, precisely the relations
for the prescribed equivariance. On an Artin quotient the ideal
generated by $\mathfrak m_S$ is nilpotent, and the quotient by it is
semisimple by averaging the conjugates of a projection (the projective
scalars cancel). So the radical is $\mathfrak m_S$ times the algebra,
without a splitting of $B$. The dimensions on
irreducible representations select exactly the indicated free cover by averaging
and the compatible lifting argument of
\S\ref{pi:tempered-column-s2}.

Now $M/\mathfrak m_S^n M$ gives the same colimit of Hom
functors as $D Z_n$ on this derived category. In fact on
the heart it satisfies \eqref{pi:open-projectives-5} by the
Koszul powers calculation of \S\ref{pi:tempered-column-s5}.
For a bounded target $N^\bullet$ both colimits of maps into
$N^\bullet[i]$ consequently identify, by functorial truncation,
with \eqref{pi:open-projectives-4} on $H^i N^\bullet$.
This identifies the towers as pro-objects: evaluate the natural
isomorphisms on each stage of the opposite tower at its
projection, then use naturality to compose the two compatible
families. The composites are the projection families themselves.
Apply $H^j$ termwise and take limits. Completeness of $M$
gives \eqref{pi:open-projectives-3}, naturally for precomposition
as claimed. \hfill\(\square\)

\paragraph{When no completion after restriction is needed.}

Suppose the same internal Hom with its polynomial action gives
a bounded complex with finite cohomology over $S$ after open
restriction and $C_d$-invariants. This holds for a bounded
coherent realization on the whole chart by homogeneous descent
and finiteness of reductive covariants. Taking the Koszul cones
in the second argument $Q_\sigma$ gives precisely
\eqref{pi:open-projectives-2} at $Y_n$. The $t_i$ generate a
primary ideal on $S$ by \S\ref{pi:monodromy-open-s2}. Hence
the complex is finite over the power series ring mapping its
variables to the $t_i$. Resolve by a bounded finite free complex
over that ring. On each term the Koszul tower resolves the
quotients with surjective transitions. Its limit
recovers the term by completeness, and cohomology commutes
with this derived limit by finite dimensionality at each stage.
Thus \eqref{pi:open-projectives-3} holds before further
completion. Without finiteness a summand could be invisible
to every scalar order.
\space

\section{The full matrix on the open orbit}\label{pi:flag-calculation}

The functor of \S\ref{pi:tempered-column} sees only invariant maps,
and so forgets coefficients needed to compare different orbits.
On the open orbit of a bounded parameter we recover the whole
matrix before invariants: highest sections on partial flags make
the framed internal Hom a sheaf on a flag variety
(\S\ref{pi:flag-sections}). For the generic inducing family a
recognition criterion (\S\ref{pi:flag-weights}) identifies the fine
sheaf on the reference flag with \(\mathcal O_Z\otimes_{k[\mathfrak t]}A\),
where \(Z\) is the Grothendieck--Springer resolution and \(A\) the
ordered coinvariant algebra; the remaining components are its
translates (\S\S\ref{pi:open-matrices}--\ref{pi:open-descent}). This
gives the full polynomial comparison by passage to the generic summand,
tensor operations and triangles. We then give the exact action of the
coefficients through the quotient \(B_\theta\) of the centralizer of the
semisimple parameter (\S\ref{pi:diagonal-action}) and the finiteness
statements used at each completed level (\S\ref{pi:finite}).

\subsection{Highest quotients and sheaves on flag varieties}\label{pi:flag-sections}\label{pi:flags}

Apply the Hecke operator of a strictly dominant weight \(\gamma\) to a
parabolic induction and keep only its highest quotient. (Fix a Borel
subgroup in the inducing parabolic. Strictly dominant here means strictly
positive on the simple coroots omitted from the Levi and zero on the
coroots of the Levi; a weight on a wall is regular for the coarser
parabolic that it defines.) Iterating makes
the framed internal Hom out of a projective into a graded module over
the Cartan algebra of \(\gamma\), hence into a sheaf on a flag variety of
the centralizer (\S\ref{pi:flag-sections-s3}). Forgetting a step of the
flag is a pushforward (\S\ref{pi:flag-sections-s4}), the components of
the flag variety are selected by the finite-dimensional representations
(\S\ref{pi:flag-sections-s5}), and on the reference component the fibers
have nonnegative weights (\S\ref{pi:flag-sections-s6}). We use the
construction twice, first with the localized bounded frame and then,
in \S\ref{pi:incidence-tests}, with the whole semisimple frame, and we
give it once for both. Fix a bounded parameter \(\Phi\), its centralizer
\(C\), \(H=C^\circ\),
\(T\subset H\) maximal, and the minimal parameter Levi \(M\), so that
\[
\widehat M=Z_{\widehat G}(T),\qquad C_M=Z_C(T),\qquad
T=(Z(\widehat M)^\Gamma)^\circ.
\]
Use any inducing chamber \(P\) of \(M\) and its normalized shriek Eisenstein
functor \(\mathsf E_P\). Let \(Y\) on the Levi be local for the corresponding
open and killed by a power of its invariant maximal ideal. In the application
\(Y=P_M\tau_A\) is the localized generic inducing family on the
\emph{finite} coinvariant algebra of the criterion (\S\ref{pi:flag-weights}),
with the Cartan variable acting by its twist coordinates. We will use the
weight bound only for this family. The construction also applies to an
intermediate Levi \(L\) of the parameter with its localized input. Denote by
\(P_G\) localization after extension by zero on the basic open.

\subsubsection{The framed groups}\label{pi:flag-sections-s1}

Take \(X=v_{0!}Q_p\) with the completed projective cover of \(p\) on the trivial class, of the projective
tests (\S\ref{pi:open-projectives-s2}). Write \(\mathcal F^j(Z)\) for the
framed open internal Hom from \(X\) to a local object \(Z\) with scalar bound.
Thus its defining tests for \(V\in{\rm Rep}(C)\) are
\begin{equation}\label{pi:flag-sections-1}
(V\otimes\mathcal F^j(Z))^C
={\rm Hom}^j(X,\mathcal H^G_V Z).
\end{equation}
Use left translation on regular functions as coefficient, retaining
right translation. The tensor identity makes a further representation into its vector space and its polynomial matrices act entrywise.
In particular we retain the free Frobenius logarithm $z\in\mathfrak h$
of \S\ref{pi:monodromy-open-s2}. On each scalar order the logarithm
and exponential are polynomial by Cayley--Hamilton. They stay in
the Lie algebra and group respectively by interpolating integer
powers of a unipotent matrix and by exponentiating its invariant
derivation, also over nilpotent thickenings.

On diagrams first test by the compact source. Take its
completed summand on the pages and edges by naturality for
precomposition. All groups admit the same scalar bound across line
powers by the unit comparison for induction. In the second application
use $K=Z_{\widehat G}(\theta)$ in place of $C$, omit open localization, and use
the internal Hom functor on the full chart. Only the degree estimate
at the end uses the particular source and the inducing degree.

\subsubsection{The highest quotient and its ordered products}\label{pi:flag-sections-s2}

Choose a strictly \(P\)-positive integral weight \(\gamma\) of \(\widehat G\) central as a character of \(\widehat M\), invariant under the based action, in the root
lattice of \(\widehat G\). Here this means a character on \(\widehat M\) with the
external strict inequalities. One can take a sufficiently divisible sum of the
appropriate fundamental weights. Write \(V_\gamma\) for the irreducible highest-weight representation with a compatible Borel, \(L_\gamma\) for its highest Levi
line, and \(\ell_\gamma:V_\gamma\to L_\gamma\) for the projection. Fix the
tensor frames. For \(a\in\mathbb Z\) form
\[
E_a=\mathsf E_P(T^M_{L_\gamma^a}Y),\qquad
B_a^j=\mathcal F^j(E_a).
\]
These objects are local by filtered induction \eqref{pi:filtered-induction-1},
including after line shifts. The geometric highest quotient is
\begin{equation}\label{pi:flag-sections-2}
T^G_{V_\gamma} E_a\longrightarrow E_{a+1}.
\end{equation}
Its height \(d\) is maximal, so it is a \emph{closed} quotient. Products use
Cartan multiplication. We allow at the same time a second line \(\delta\) in
the closure of this chamber, dominant and central on \(\widehat M\), with the
same integrality and invariance. Its highest face for \(P\) is still a line.
Use both integer indices and the weight \(a\gamma+b\delta\) on the Levi input.
Positive operators have degrees \((1,0),(0,1)\). We need the following two
facts.

\begin{enumerate}
\item Before
cohomology the ordered operations give a module for the polynomial algebra on the representation, or on the two representations with the two gradings, after framing. It
suffices to use this as an associative algebra.
\item In
each regular line direction the derived quotient by the variables of that
direction is zero in every degree. This also applies to a single regular line
in an intermediate parabolic.
\end{enumerate}

We first explain the finite geometric construction. Work at a geometric
divisor. For an ordered string of bounded modifications retain the incoming
reduction and the closed cut of maximum degree at each endpoint of an initial
string in chronological order. These cuts are nested. At a geometric point the
reduction extends uniquely at each step by properness and separatedness of the
flag variety over the local discrete valuation ring. Degrees add and the bounds
add, so the maximum at an endpoint is the simultaneous maximum up to that
endpoint. The closed restrictions only require this equality of open
complements, by excision. One may also retain any cut of the final degree,
counting the shifts already contributed by the translated initial input.

A coherent diagram of the required ordered face maps is obtained as follows. On
the original chain take, for each closed cut, the cofiber of extension by zero
from its open complement mapping to the identity. Inclusion of opens acts by
the transitive counits. These diagrams are functorial in the Satake sheaf. Forgetting
intermediate modifications by proper composition gives the same diagram for the
retained cuts by base change on the open terms, then on cofibers. For any
string of face maps record the chronological prefixes acted on, and the
consecutive blocks still to be multiplied. Imposing the prefix maxima on this
one chain and then forgetting the indicated positions commutes with refinement
by these base-change identifications. On a maximum the intermediate reduction
is supplied by the locally closed parabolic modification itself. For the next
packet equality off its divisor follows there by separatedness of the flag and
density of the complement of the previous effective Cartier divisor, preserved
by base change. Conversely successive parabolic modifications furnish this
datum. Thus one may integrate along the successive unipotent lifts. As for two
cumulative heights (\S\ref{pi:open-matrices-s1}), a fixed final-height constant
term first on the inner maximum gives the projection onto that inner height and
the complementary outer height. The calculation of this map is on normalized
\emph{local Satake sheaves}, before applying to the inducing input. On disjoint
divisors it is this projection by products. Over the product it is the same
projection by \cite[pp. 22--23 before and including Theorem 5.7]{iiaMS} applied
in the relative Satake heart, then pulled back to collision. The determinant
shifts and twists add by the one-leg calculation (\S\ref{pi:one-leg-s5}). Only
the finite image of the given splitting action on based data is used for
descent.

Here is the iteration of the two-cut argument behind these assertions;
it shows why each comparison stays in the relative Satake heart. At a
fixed final height \(l\), list the retained prefix endpoints
\(i_1<\cdots<i_s\), including the starting endpoint with degree zero
and the last endpoint with degree \(l\), and omitting duplicate
endpoints; a conflicting prescription at the last endpoint gives zero.
Subtract successive prescribed degrees. Each completed prefix block then
has its maximal height, and the remaining block has its prescribed
difference height. The normalized local term for this list is the
convolution of the constant terms of these blocks at those difference
heights. Indeed, split off the first block at the retained reduction:
the flag square of \S\ref{pi:open-matrices-s1} integrates first its
unipotent lifts and then those of the remaining chain, with that
reduction as input, and the remaining endpoint prescriptions are
precisely the old ones minus this prefix degree. Induction on the number
of cuts gives the assertion; with no remaining cut it is the usual
constant term at fixed height. The shifts on the two sides are equal by
additivity of the normalized degree.

Thus, at this stage, the source and the target of each refinement
comparison are sums of normalized Satake convolutions of height
summands, in the relative Satake heart. On the disjoint locus, inserting
a cut projects to the prescribed partial sum of heights, and forgetting
a free position multiplies the consecutive coefficients. The same
descriptions hold over the whole product by full faithfulness on this
heart \cite[pp.~22--23, Theorem~5.7 and the preceding paragraph]{iiaMS}.
In particular the composites agree there before restriction to a
collision. Negative Ext groups between objects of the heart vanish, so
the equalities of these local maps give coherent diagrams. For the
ungraded cuts use the diagrams of open complements on the one chain
above; passage to the cofibers at fixed height gives exactly the
diagrams just compared. Full faithfulness is used only before the
resulting maps are applied to the global inducing object.

In particular on a total maximum the constant terms multiply the fixed
lines in their frames. Free consecutive blocks use coefficient
multiplication on convolution. The maps of local heart objects have discrete
mapping spaces, so consistency of products on all refinements there is the
tensor identity. The other comparisons are the functorial restriction,
proper composition and projection-formula diagrams just constructed on the
original chain. This supplies the associative diagrams in the stable category,
including for the total cut with a prefix acted on. The highest map for a
tensor product factors through the Cartan summand since all other summands have
smaller maximum. Thus we may use the symmetric powers via Cartan projection,
with consecutive multiplications and the indicated action on the last block.
For two different generators the two orders give the same projection under the
Satake symmetry by the normalized constant-term tensor identity. The
root-lattice convention gives even total parity. This defines the module and
its diagrams of action by the polynomial algebra, through the multigraded
Cartan algebra. After applying the regular coefficient the free slots are the
vector spaces by the tensor identity, coherently by associativity on
functions. Maps out of the compact probe and finite sums give the claimed
module of complexes. The \(z\)-coordinates commute on cohomology and on the
edge by acting on the regular coefficient, and input operators commute by
naturality. In fact individual framed entries acting in the spectral category
give natural endomorphisms of the regular coefficient, inserted as the outer
factor throughout these diagrams. No derived ring with all flag equations
imposed is required.

For the second assertion put \(V=V_\gamma,\ r=\dim V,\ S_0={\rm Sym}(V)\). In
internal degree \(n\) one may replace the module by its truncation to degrees
\(a\ge n-r\) when taking the quotient by \(S_{0,+}\), by the length
\(r\) Koszul resolution with its internal degrees. Use the normalized
associative bar of this truncation. Before framing its terms have coefficients
\(S_{0,a_1}\otimes\cdots\otimes S_{0,a_j}\) acting on \(E_m\) with \(a_i>0,\ m+\sum
a_i=n,\ m\ge n-r\). This is finite. The faces merge neighbors or act on the
innermost packet. Filter by the total modification height plus \(md\). On the
last face the acted packet has maximum height, so the rest is filtered with
precisely the increased initial shift. The preceding diagram calculation gives
the associated graded faces by Levi restriction, the last acting via projection
onto the highest line.

In the Levi representation category the resulting complexes before fixing
height are therefore the degree \(n\) bar for
\[
{\rm Sym}(V|_{\widehat M})\longrightarrow
{\rm Sym}(L_\gamma)\otimes L_\gamma^{n-r}
\]
where the target is a module starting in degree \(n-r\). Compute by the
Koszul resolution. The line direction is free and the remaining
exterior algebra has highest degree \(r-1\), so degree \(n\) has zero homology.
Every total height summand is split exact in finite Levi representations by
reductivity. Thus on the first page for the finite bar-length filtration at
fixed height, even after applying the Levi operation on \(Y\), Eisenstein
series and arbitrary additive cohomology tests, the complex is exact. This
kills the realization at each height and then on the total. The argument works
with the other index fixed. It proves the second assertion.

\subsubsection{Sheaves and edge maps}\label{pi:flag-sections-s3}

Let \(\mathcal D_P^j\) be homogeneous sheafification of the graded
\(B_\bullet^j\) on the projective space of quotient lines of \(V_\gamma\). Then
\begin{equation}\label{pi:flag-sections-3}
H^i(\mathcal D_P^j)\quad\Longrightarrow\quad
\mathcal F^{i+j}(\mathsf E_P Y) .
\end{equation}
The edge sends an element in degree zero of the internal grading to its
fractions. Indeed the Koszul quotient also vanishes for the powers of the
variables, by the finite filtration of the quotient polynomial ring by
monomials. The colimit of the resulting augmented cubes with the original term
fixed is the augmented Čech complex of the localizations. It is exact. Internal
degree zero gives \eqref{pi:flag-sections-3} by the finite affine cover. This
argument has finite width even for unbounded cohomology.

These sheaves are modules on
\[
F_P=C/(C\cap\widehat P^-)
\]
as a \emph{closed orbit}, with \(z\) in the Lie algebra of the corresponding
parabolic of \(H\). At the reference flag for a minimal Levi the Cartan
projection of \(z\) acts by the ordered twist \(t\) when \(Y=P_M\tau_A\). We
verify the equations directly on sheaves. In every positive internal degree the
kernel of evaluation on the \(C\)-translates of \(\ell_\gamma^a\) kills the
graded module. In fact choose a \(C\)-equivariant projector onto that kernel in
\(V_{a\gamma}|_C\). In the height filtration for the polynomial lift of this
open operator the induced map on the highest quotient is zero, since there it
is exactly projection of that operator on the reference Levi line. Here use the
finite-order fraction calculation (\S\ref{pi:filtered-induction-s3}) prior to
the single-height step. The scalar bound on the Levi input persists through
translation and all denominators act invertibly at every height. Thus
\eqref{pi:flag-sections-2} kills the image of the projector, proving the
assertion after framing by \eqref{pi:flag-sections-1}. Products already factor
through Cartan projection. The indicated kernels are the homogeneous ideal of
the orbit because this orbit is projective, a finite union of the orbits of
\(H\) on which the stabilizers are parabolics. The same proof for multiple
lines uses the simultaneous highest quotient, so gives the multihomogeneous
ideal of the common orbit.

Use now the endomorphism \(dV_\gamma(z)\) on the open. On the Levi line it
gives \(d\gamma(t)\), by the tuple formula and the inducing scalar on the torus
of twists. In detail the Frobenius variation along \(T\) is exactly the twist,
by the calculation on jets of \S\ref{pi:filtered-induction-s5}. Hence
\eqref{pi:flag-sections-2} composed with this operator is multiplication of
\eqref{pi:flag-sections-2} by that scalar, by the same height argument. This is
the equation of stabilization of the quotient line by \(z\) and the equation of
its eigenvalue on the sheaf. It is a scheme equation: at the reference flag the
first is the linear equation of the stabilizer Lie algebra, and all its
translates give the corresponding subbundle. To see the full ordered Cartan for
\(M\), use other regular weights in the chamber as below. They span the
required derived directions rationally. Central directions are obtained by
using also a weight shifted by an invariant character of \(\widehat G\), or directly
using the one-dimensional representation and the Weil action on its leg. Invariant characters of \(\widehat G\)
span the rational dual of the connected fixed central summand by averaging.
These calculations are on homogeneous modules and their localizations. No
derived specialization of a matrix variable at a point has been made.

\subsubsection{Changing the line and forgetting one step}\label{pi:flag-sections-s4}

Let \(\delta\) define the parabolic \(Q\supset P\) with Levi \(L\supset M\).
This notation includes another regular weight in the same chamber, or the
trivial line for the whole group. The coarse input is
\[
I_L=\mathsf E_{P\cap L}^L Y.
\]
Let \(\mathcal D_Q^j\) use that input. There is a spectral sequence on the
coarse flag, for \(\pi:F_P\to F_Q\),
\begin{equation}\label{pi:flag-sections-4}
R^i\pi_*\mathcal D_P^j
\ \Longrightarrow\ \mathcal D_Q^{i+j}.
\end{equation}
Its edge is natural for multiplication by the free \(z\)-variables, the
inducing operators and changes of frame. In particular for two regular
choices it gives the same sheaves and identifies their maps from the groups without coefficients. For a relative rank-one wall of the ambient chamber the fibers are
points, finite sets or projective lines, giving \eqref{pi:flag-weights-1} of
the weight criterion (\S\ref{pi:flag-weights-s1}).

Here is the common argument, also for complexes on the ambient
flags. Use the bigraded Cartan algebra. It is the section algebra
of the graph of the projection of the two ambient flags. Indeed
its bidegree $(a,b)\ge0$ is $V_{a\gamma+b\delta}$ by highest
weights, with multiplication onto by the highest line. On the
associated sheaf in the product of projective spaces, compute one
projection by the finite \v Cech complex of the other line,
leaving the remaining grading intact. In each remaining degree the Koszul vanishing of
\S\ref{pi:flag-sections-s2} and the augmented cubes of
\S\ref{pi:flag-sections-s3} recover the term at index zero in
the eliminated direction. For the $\gamma$ direction simply
shift $Y$ by the fixed power of $\delta$. For $\delta$ on a
wall use its regularity for $Q$ with inner input
$\mathsf E_{P\cap L}^L(T^M_{a\gamma}Y)$ at fixed fine index
$a$, by the identification of cuts below. For $Q=G$ the
single variable acts by the identity. The calculation commutes
with the remaining homogeneous localizations by finite width. In particular projecting to the fine flag gives
back the fine complex, since the projection of the graph there is
an isomorphism. This argument imposes no exactness condition on
sections of a negative line.

Projecting to the coarse flag instead gives the construction for
$I_L$. Indeed the highest coarse face of $\delta$ is a single
Levi line, so its fine maximum is the very same closed cut.
The central modification transports the inner reduction. Integration
in stages on the flag square identifies the remaining terms, with
shifts adding and determinant characters multiplying. This holds
on ordered diagrams by proper composition of the retained prefix
cuts and the tensor identity on the local heart. Thus we get a
derived pushforward on the ambient flags. On cohomology the
simultaneous highest quotients impose the graph on the closed
orbits as above. The pushforward sequence is exactly
\eqref{pi:flag-sections-4}, with edge given by fractions. This
also proves independence of a regular line. An additional exact
module functor preserving the finite-dimensional representation tensor identities can
be applied to the ordered systems before sheafification: the bar
proof uses only finite operations and split exactness on each
height.

For the wall assertion, the connected part of the centralizer of the wall
direction in \(H\) is generated by \(T\) and the root groups whose roots vanish
on the wall. There is at most one pair. Its flag is then \(\mathbb P^1\), and
the reflection accounts for the nontrivial possible normalizer on that line.
Indeed \(N_{C_L}(T)/C_M\) fixes the wall pointwise and acts faithfully on the
orthogonal line. With no root there may still be a second component, giving two
points. With a root the normalizer is accounted for by the connected group and
\(C_M\) so the fiber is a single projective line. The maps of connected flags
and finite translates have these fibers by the parabolic limit under the wall
direction. All these geometric assertions use characteristic zero for the
coefficient groups.

\subsubsection{Components of the flag variety}\label{pi:flag-sections-s5}

Now take \(Y=P_M\tau_A\) and \(R_\Phi=C/(H C_M)\), \(U_0=k^{R_\Phi}\) with left
translation. The subgroup $H C_M$ is normal in $C$. Indeed representatives
preserving the chosen torus and Borel act on the based root datum
of $H$, including its torus. The kernel consists precisely of the
components meeting $Z_C(T)$. Thus $C_M$ acts trivially on the coset
set. Components of \(F_P\) are indexed by \(R_\Phi\): the parabolic
limit gives \(C\cap\widehat P^-=C_M B_H^-\), with \(B_H^-=H\cap\widehat P^-\).
For all initial line shifts the representation \(U_0\) acts by a sum of units on the
Levi. Inserting a vector \(\mathbf 1_a\) under this zero-height comparison
gives
\[
b_a:E_n\to\mathcal H^G_{U_0}E_n .
\]
On framed cohomology expand \(\mathcal F(b_1)\) in the functions \(\mathbf
1_a\), with coefficients \(e_a\). These are the projections onto the
corresponding components on sheafification and commute with the section
operations. We supply the verification.

First passing \(b_a\) through \eqref{pi:flag-sections-2} gives the same \(b_a\)
on the translated input, since the two-cut calculation
(\S\ref{pi:open-matrices-s1}) identifies the inner height-zero piece at the
outer maximum with the tensor product of its insertion and the outer Levi line.
The other order is the same tensor identification by the constant-term
symmetry. Thus the operators commute with the section actions. The sum is the
identity by the constant-function unit, and the compositions are coordinate
projections by the same comparison for two height-zero insertions. In the test
\eqref{pi:flag-sections-1} for a decomposed representation \(V=\bigoplus_a V_a\) with
indices translated by \(C\), projection using the insertion \(b_1\) and the
multiplication \(V\otimes U_0\to V\) selects the identity block on the
associated graded calculation in the two-cut proof
(\S\ref{pi:open-matrices-s1}).

To see the support on the flag explicitly take a sufficiently large Cartan
power. Its restriction to the union of closed orbits of \(H\) on the projective
space surjects onto sections there by Serre vanishing for the homogeneous ideal
of this finite union, or use the ambient polynomial space first and the Cartan
projection. Split the quotient by \(C\)-equivariance. On the section summand
use the direct sum by components and its multiplication by \(U_0\), extending
by zero on the kernel. At the reference Levi line this multiplication evaluates
the function at the identity component. Thus applying the multiplication after
inserting \(b_1\) on the input and then taking the highest quotient gives the
original quotient. In the framed calculation, for a section supported only on
component \(a\), this says multiplication by that section after \(e_a\) equals
multiplication by the section. The projections are orthogonal, so the other
\(e\)'s give zero there. These sections cover that component. Thus
\(e_a\) is its projector, on the fine flag and on the graph of the
projection in \eqref{pi:flag-sections-4}; this also proves the assertion
for either regular line. For a wall line the operators commute with the
second section action by the same two-cut calculation. Hence the finite
\v Cech diagrams, in each remaining internal degree, split by the
\(e_a\), and so do the pushforward sequence and its edge. The
\(a\)-summand is supported on the image of the fine component \(a\);
over a coarse component one takes the sum over all fine components
mapping to it. When two fine components have the same image, the
summands on that image are distinguished by the insertion from \(U_0\)
(this is how \S\ref{pi:open-descent-s2} uses them). The argument uses
only that the \(e_a\) commute with both section maps and the
functoriality of the finite diagrams; no separation by sections of the
wall line alone is required. The argument applies also to the
trivial line, and it does not compare the signs of the heights on
different translates.

\subsubsection{A weight bound on the reference component}\label{pi:flag-sections-s6}

On the reference component \(H/B_H^-\) the \(T\)-weights of the underived fiber
of \(\mathcal D_P^j\) are nonnegative for \emph{every} rational strictly
positive height of the inducing chamber in the derived apartment. The weights
on the connected fixed center of \(\widehat G\) are zero. Here and below a fiber of an
equivariant sheaf on a homogeneous space is the underived fiber under
equivariant descent.

If \(M=G\) there is no noncentral chamber direction to test, and the
degree rule for the fixed center already gives the assertion. Otherwise
choose such an integral height \(h\) after clearing denominators
and use any regular section weight \(\gamma\), \(d=\gamma(h)>0\). The
filtration by \(h\) works as for the determinant in the incidence proof
(\S\ref{pi:one-leg-s5}): take a positive multiple of a character dominant on
the omitted coroots, so comparison of distinct comparable degrees is strict.
Openness of the lower cuts follows from the same degree order and boundedness,
and the constant term normalizations continue to use the original modulus. On
the identity component summand of \(B_n^j\) for \(n\ge0\), each irreducible
representation \(V\) of \(H\) occurring in it must satisfy
\begin{equation}\label{pi:flag-sections-5}
\max {\rm wt}_h(V)\ge nd .
\end{equation}
Indeed test by the dual representation \(V^\vee\), first inducing from \(H\) to \(H C_M\) and then
to \(C\). In the first induction the additional components fix \(h\), since
they have representatives in \(C_M\). In the second use the identity selection
just proved. In \eqref{pi:flag-sections-1} this is precisely the selected
tensor test: for an invariant in \(\bigoplus_a V_a^\vee\otimes B_n^j\)
supported in the matching components, evaluation at index one reconstructs it
by translation. The two-cut projection therefore retains the dual weights of
the first induction on the graded pieces. A matching invariant exists whenever
\(V\) occurs, by the two finite-index reciprocity maps. If
\eqref{pi:flag-sections-5} failed, all final degrees would have positive
pairing with \(h\), from \(n\gamma\) plus the dual weights and initial degree
zero. They give zero at the basic source on the trivial class by the semistability
inequality (\S\ref{pi:open-matrices-s2}). The nilpotent filtered lift of the
selection is zero on this test by idempotence. This proves
\eqref{pi:flag-sections-5}. The same proof applies to jets, since the inducing
input is on the degree-zero component after localization. More precisely the
localizing section is of zero fixed-center weight, and the line shifts have
precisely their stated degree on the whole component. The ambient connected
fixed center acts trivially by the basic degree rule since both the input and
the output have weight zero for it.

We pass from \eqref{pi:flag-sections-5} to the fiber. Use the highest section
\(s\) nonzero at the reference flag. On the connected flag its nonvanishing
locus is the positive big cell, with the positive unipotent \(U^+\) acting
simply transitively. The highest vector is fixed by \(U^+\). A vector of weight
\(m<0\) for \(h\) at that flag gives a \(U^+\)-invariant section of the same
weight over this cell, by translation. In the selected homogeneous sheaf
represent it by \(a/s^n\) with \(a\) of weight \(nd+m\). This uses homogeneous
localization and exact torus weight projection. A power of \(s\) kills each of
the finitely many Lie derivatives of \(a\) for a basis of \({\rm Lie}(U^+)\).
Multiply numerator and denominator by a common such power. Now the numerator is
invariant since the group is connected unipotent in characteristic zero. It is
still nonzero and has height strictly smaller than the new \(nd\). In a
rational \(H\)-representation each such invariant is a sum of highest vectors,
contradicting \eqref{pi:flag-sections-5}. This proves the bound.

For later use the same result implies that \(H\)-invariant global sections of
each cohomology sheaf on this component are exactly its weight-zero fiber, with
no higher invariants. Compute by rational cochains of \(B_H^-\). Its torus is
reductive. Each positive cochain degree in normalized cochains of the negative
unipotent has strictly positive extra height from the augmentation ideals, so
no weight zero. At degree zero the weight-zero vectors are fixed by the
unipotent, which could only lower their height. This proves the assertion also
for infinite rational modules. Applying \eqref{pi:flag-sections-3} and taking
\(H\)-invariants identifies these spaces with the invariant pieces of the groups without coefficients in their own cohomological degree. \hfill\(\square\)
\space
\subsection{A recognition criterion on the flag variety}\label{pi:flag-weights}

We give a criterion for a graded family of equivariant sheaves on the
flag variety of a reductive group \(H\) to be the pullback of a module
along the Grothendieck--Springer resolution
(Proposition~\ref{pi:flag-weights-prop}). The hypotheses are that the
weights lie in the positive root cone, that weight zero is the given
module, and that on each rank-one partial flag the pushforward carries
a compatible action of the endomorphisms of the coinvariant algebra
over its reflection invariants. The proof takes a failing weight of
least height and derives a contradiction from one commutator. It uses
only cohomology sheaves and edge maps.

\subsubsection{Criterion}\label{pi:flag-weights-s1}

Let \(H\) be a connected reductive group over an algebraically closed
characteristic-zero field, with Lie algebra \(\mathfrak h\), torus \(T\), Weyl
group \(W\), negative Borel \(B^-\), and simple \emph{positive} roots
\(\alpha\). Use
\[
R=k[\mathfrak t],\qquad S=R^W,\qquad
A=R/S_+R,\qquad A_\alpha=R^{s_\alpha}/S_+ R^{s_\alpha}.
\]
Thus \(A=A_\alpha\oplus\alpha A_\alpha\) as modules over \(A_\alpha\). The
ordered Cartan variable is \(t\), and \(z\) denotes the free variable in
\(\mathfrak h\). On \(F=H/B^-\) consider
\[
Z=H\times^{B^-}\mathfrak b^-,\qquad
\mathcal U=\mathcal O_Z\otimes_R N ,
\]
where \(N\) is a finite free \(A\)-module. View \(\mathcal U\) as a sheaf on
the flag with polynomial operators \(z,t\), by the two projections to
\(\mathfrak h,\mathfrak t\). On the reference fiber \(z\in\mathfrak b^-\) and
\(t\) is its projection to the Cartan.

\begin{proposition}\label{pi:flag-weights-prop}
Suppose we are given the following data.
\begin{itemize}
\item A
graded family of equivariant quasi-coherent sheaves \(\mathcal D^q\) on \(F\)
with the same polynomial operators. Their reference fibers \(D^q\) are modules
over \(k[\mathfrak b^-]\) with ordered Cartan action factoring through \(A\),
where the \(R\)-action is the one induced by \(\mathfrak b^-\to\mathfrak t\)
on the variable \(z\).
All weights are in the closed positive rational root cone. The weight-zero
space is \(N\) in degree zero only, with the indicated Cartan action. Use
rational actions throughout, allowing infinite direct limits.
\item For
every simple root let \(\pi:F\to H/P_\alpha^-\) forget its rank-one flag. There
are coarse cohomology sheaves \(\mathcal D_\alpha^j\) with equivariant exact
sequences
\begin{equation}\label{pi:flag-weights-1}
0\longrightarrow R^1\pi_*\mathcal D^{j-1}
\longrightarrow\mathcal D_\alpha^j
\longrightarrow \pi_*\mathcal D^j\longrightarrow0
\end{equation}
and the edge maps respect \(z,t\). At the partial reference flag the coarse
sheaves have a compatible action of \({\rm End}_{A_\alpha}(A)\) extending the
ordered multiplications by \(A\), commuting with the rank-one Levi action and
with the free \(z\)-coordinates. On their \(T\)-weight-zero, rank-one invariant
part in degree zero this is the usual action on the \(A\)-factor of \(N\), in
some \(A\)-basis. More precisely use the block of zero central weight for the
connected center of the rank-one Levi and its trivial isotypic component, identified with
\(N\) by the edge. A choice of basis may depend on the wall.
\end{itemize}

Then multiplication on the weight-zero space is an isomorphism
\begin{equation}\label{pi:flag-weights-2}
\mathcal U\xrightarrow{\sim}\mathcal D^\bullet
\quad\text{in degree zero}.
\end{equation}
In particular there is no other cohomology sheaf. It suffices in
\eqref{pi:flag-weights-1} to have the natural two-column spectral sequence with
its edge, including the indicated action on the abutment.
\end{proposition}

\subsubsection{Two elementary flag calculations}\label{pi:flag-weights-s2}

A rational \(B^-\)-module describes the equivariant sheaf on the flag by
descent. On a partial projection the fiber calculation is derived induction
from the negative Borel in the rank-one Levi. For a finite highest weight
\(\beta\) there with \(m=\langle\beta,\alpha^\vee\rangle\ge0\), the
multiplicity complex of its irreducible representation in the projection of a module \(D\) is
\begin{equation}\label{pi:flag-weights-3}
D_\beta\xrightarrow{\,f^{m+1}\,}
D_{\beta-(m+1)\alpha},
\end{equation}
in degrees zero and one, where \(f\) is a nonzero negative simple root vector.
In degree zero the map to \(D_\beta\) evaluates on a highest vector. Indeed
derived Frobenius reciprocity reduces to invariants of the negative root
subgroup in \(V_\beta^\vee\otimes D\), then torus invariants. The
one-dimensional additive-group calculation is kernel and cokernel of its Lie
action with the dual Lie factor in degree one. For instance the kernel functor
is invariants and the cokernel is effaceable on rational representations by
embedding in the coinduced polynomial functions, where differentiation is onto
in characteristic zero. In the successive weight bases the two-term
differential has the relations \(f d_i-d_{i+1}\) and \(f d_m\) after rescaling,
with \(d_i\in D_{\beta-i\alpha}\). Eliminate \(d_1,\ldots,d_m\) to obtain
\eqref{pi:flag-weights-3}. This computation includes the whole central
character, even when the derived rank-one group is not simply connected.

For the model the partial direct image has no first cohomology and its reference fiber is
\begin{equation}\label{pi:flag-weights-4}
k[\mathfrak p_\alpha^-]\otimes_{R^{s_\alpha}}N.
\end{equation}
Here the invariant functions on the parabolic use projection to its Levi. We
recall the full calculation. For any connected reductive Lie algebra and its
full flag one has
\begin{equation}\label{pi:flag-weights-5}
R\Gamma(F,\mathcal O_Z)=k[\mathfrak h]\otimes_S R
\end{equation}
in degree zero, via \(z,t\). Indeed the membership condition for \(z\) is a
regular section of the tangent bundle on the flag times \(\mathfrak h\), since
each fiber is a linear subspace of the correct codimension. The Koszul terms on
the flag are \(\Omega_F^i\) placed in degree \(-i\), with polynomial generator
degree \(i\). Flag Hodge cohomology \(H^j(F,\Omega_F^i)\) vanishes for \(j\ne
i\) and its diagonal dimension counts Weyl elements of length \(i\). This
follows from the affine Bruhat cells, the Schubert cycle basis and the Hodge
decomposition after passage to the complex numbers. All the split flag and
polynomial data descend to characteristic zero over the rationals. Thus only
cohomological degree zero remains. Its Hilbert series is that of \(k[\mathfrak
h]\) times \(\sum_{w\in W}u^{\ell(w)}\). By Chevalley restriction and the
coinvariant theorem \cite[Theorems~10.1, 10.6 and~12.2]{piEtLie}, the
source in \eqref{pi:flag-weights-5} is free over \(k[\mathfrak h]\) with
basis series \(\prod_i(1-u^{d_i})/(1-u)^{\dim T}\), where the \(d_i\) are
the degrees of the basic invariants. Fixed central coordinates
contribute degrees one and cancel, and the remaining factor is
\(\sum_{w\in W}u^{\ell(w)}\) by the theorem of Chevalley and Solomon
\cite[Theorem~1.4]{piMWSeries}. These invariant calculations commute with
extension of scalars from the split rational form. The map is an isomorphism on
regular semisimple matrices by ordering the Cartan, hence injective by freeness
and surjective by the Hilbert series.

The algebra in \eqref{pi:flag-weights-5} is flat over \(R\) by freeness of
\(k[\mathfrak h]\) over its invariant polynomials, by Kostant's
theorem \cite[Theorem~13.1]{piEtLie} on the semisimple summand, with a
polynomial tensor factor for the center. Also \(\mathcal O_Z\) is flat over \(R\) by its local vector-space description.
Tensoring \eqref{pi:flag-weights-5} by \(N\) over \(R\) consequently gives
tensor on both sides, using a finite free resolution of \(N\). For
\eqref{pi:flag-weights-4} use the same proof on the rank-one flag, with the
parabolic radical coordinates as an affine factor via a Levi splitting. This
proves \eqref{pi:flag-weights-4}, including its naturality for the free matrix
entries. In particular the identification by \(z,t\) gives the comparison on
the partial flag without choosing a splitting equivariant for the parabolic
radical.

\subsubsection{Proof of the criterion}\label{pi:flag-weights-s3}

The positive cone has no negative root, so \(N\) in the fine fiber is fixed by
the negative unipotent. Multiplication thus gives a \(B^-\)-equivariant map
\(\phi:U\to D^\bullet\), where \(U\) is the reference fiber of \(\mathcal U\)
in degree zero. It is an isomorphism on weight zero. Suppose it fails. Among
weights of its kernel and all its cokernels choose \(\beta\) of least positive
height for a fixed integral functional strictly positive on all simple roots.
There is a simple root \(\alpha\) with
\[
m=\langle\beta,\alpha^\vee\rangle>0 .
\]
Indeed pair the positive combination expressing \(\beta\) with \(\beta\) in a
Weyl invariant positive metric. Use this wall.

Every term of weight \(\beta-i\alpha,\ i>0\), already agrees, including those
outside the cone where both are zero. The right side of
\eqref{pi:flag-weights-3} for \(U\) is hit by \eqref{pi:flag-weights-4}. It
follows by commutation with \(f^{m+1}\) that the right side is hit also for
\(D^0\), and is zero for \(D^j,\ j\ne0\). Thus the first cohomology in
\eqref{pi:flag-weights-1} is zero \emph{on the isotypic component of the
rank-one Levi of highest weight \(\beta\)}, and the edge identifies
the multiplicity spaces with the kernels in \eqref{pi:flag-weights-3}.
Comparing these kernels via \(\phi\) gives exactly the kernel and cokernels at
weight \(\beta\), by the diagram of \eqref{pi:flag-weights-3} with surjective
rows and isomorphic right ends. At least one of them is nonzero. The same edge
assertion for the trivial isotypic component holds since the negative target weight is
absent.

On this component the comparison is linear for \({\rm End}_{A_\alpha}(A)\). To check
this, \eqref{pi:flag-weights-4} is generated over the free \(z\)-variables by
\(N\). On \(\pi_*\) the map is multiplication by \(z\) from the map on the
trivial isotypic component. A polynomial lift from the parabolic to \(\mathfrak h\) always
exists. Project the finite span of such lifts to the required isotypic component by
reductivity of the rank-one Levi. The edge maps agree with multiplication from
the trivial component, and they are isomorphisms on the two components involved. Hence on
the abutment the comparison is the same multiplication from \(N\). This
commutes with the stipulated matrices because they commute with the free
\(z\)-action on the abutment and act on \eqref{pi:flag-weights-4} through the
\(N\)-factor. No lift of \(\phi\) to a derived arrow is used.

On the same multiplicity spaces consider the operator obtained by applying the
differential of \(V_\beta\) to the rank-one derived component of \(z\) and
precomposing. One can choose a linear Levi-equivariant projection from
\(\mathfrak h\) by the coarse grading and the reductive Lie splitting. This
operator commutes with the matrices on the abutment. On highest vectors at the
fine flag its formula is
\begin{equation}\label{pi:flag-weights-6}
d\longmapsto
\tfrac m2\,\alpha(t)d+z_{-\alpha} f d ,
\end{equation}
with \(z_{-\alpha}\) the coefficient of \(f\) in \(z\). Indeed the projected
variable is in the negative Borel with the prescribed Cartan. Positive roots
vanish and the coroot component of the Cartan is \(\alpha(t)\alpha^\vee/2\).
The map commutes with \(\phi\) on kernels of \eqref{pi:flag-weights-3}, by
equivariance and polynomial linearity. On the defect spaces it acts by the
first scalar alone. On a kernel \(f d=0\) by injectivity at lower height. On a
cokernel \(f d\) is already in the image at lower height, so \(z_{-\alpha} f
d\) is in the image at weight \(\beta\). These assertions use the
identification of the defects in \eqref{pi:flag-weights-3} with the defects on
the full weight spaces.

This is impossible on a nonzero defect space. In the
$A_\alpha$-basis $(1,\alpha)$ of $A$ take the matrix unit
$e_{12}$ sending $\alpha$ to $1$. Multiplication $M_\alpha$ by
$\alpha$ satisfies
\[
 [e_{12},M_\alpha]
 =\left[\begin{pmatrix}0&1\\0&0\end{pmatrix},
          \begin{pmatrix}0&\alpha^2\\1&0\end{pmatrix}\right]
 =\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
On the defect \eqref{pi:flag-weights-6} is $\tfrac m2 M_\alpha$
and commutes with $e_{12}$. Its commutator would be both zero
and invertible. This proves \eqref{pi:flag-weights-2}.
\hfill\(\square\)
\space
\subsection{The central torus of the derived directions}\label{pi:open-matrices}

The invariant calculation of \S\ref{pi:open-projectives} takes
\(C_d\)-invariants. Before recovering the full matrix in
\S\ref{pi:open-descent} we show that the central torus of the derived
directions acts trivially; when \(C^\circ\) is a torus this already gives
the whole answer on the open.

Let \(\Phi\) be a bounded L-parameter, \(C=Z_{\widehat G}(\Phi)\), \(C_d=(C\cap \widehat G_{\rm
der})^\circ\), \(B=C/C_d\), and
\[
T_*=(Z(C^\circ)\cap \widehat G_{\rm der})^\circ ,
\]
a torus normal in \(C\).

\begin{proposition}\label{pi:open-matrices-prop}
On the cohomology of the whole descended open internal Hom
\eqref{pi:open-projectives-2}, before \(C_d\)-invariants are taken, \(T_*\)
acts trivially. This holds for finite basic complexes, for every scalar
Koszul test defining \eqref{pi:open-projectives-3}, and hence for the
completed tests. If \(C^\circ\) is a torus, then \(C_d=T_*\) and the
invariant calculation of \S\ref{pi:open-projectives} is the full answer on
the open.
\end{proposition}

The proof allows disconnected \(C\) and representations on any basic class, and
does not require the Deligne operator of \(\Phi\) to be trivial. Let \(v\) be the basic open, \(P_G=L_G v_!\), \(Y\) any finite basic
complex at the semisimple parameter and \(D\) a representation of \(C\) with \(D^{T_*}=0\).
Then
\begin{equation}\label{pi:open-matrices-1}
v^*\mathcal H_D P_G Y=0 .
\end{equation}
The dual has the same condition, so by the tensor test proving the invariant
formula (\S\ref{pi:open-projectives-s2}), now with all \(C\)-bundles,
\eqref{pi:open-matrices-1} implies the assertion. The ring of the open matrix
variable has trivial \(T_*\)-action. When \(C^\circ\) is a torus, \(C_d=T_*\),
and conjugation by \(C^\circ\) on the matrix variable is trivial. In this case
the residual ring is already \(S\) of the tempered comparison
(\S\ref{pi:tempered-column}) and there is no further extension of scalars. In
the discrete case the assertion on \(T_*\) is vacuous.

Recall the insertions $b_a$ and the projections $u_a$ on the
induced object $I_*$ in \S\ref{pi:open-matrices-s1}. In particular
$u_a$ lifts on its height filtration with projection onto the
coset summand on the graded pieces.

\subsubsection{Proof of Proposition~\ref{pi:open-matrices-prop}}\label{pi:open-matrices-s2}

It suffices first to prove \eqref{pi:open-matrices-1} on an induction
\(i_Q\tau\) of the generic Levi member. We can replace \(D\) by a larger representation.
Restrict it to \(C'=C^\circ C_M\), decompose by characters of \(T_*\), and
induce each piece back to \(C\). This is possible since \(C'\) centralizes
\(T_*\), and the original representation splits off the induction of its restriction by
finite-index averaging. For one such induced representation use the corresponding coset
decomposition \(D_a\). The identity block has one nonzero character on \(T_*\).
Choose an integral cocharacter \(\lambda\) of \(T_*\) pairing strictly
positively with it. Choose \(Q\) whose chamber has \(\lambda\) in its closure.
If necessary reframe \(M,Q\) together and use the restricted Whittaker datum.
The resulting generic induction is isomorphic to the previous one, by unitary
chamber comparison (\S\ref{pi:chambers-s1}).

Every piece of \eqref{pi:open-matrices-3} selected by \(u_1\) vanishes on the
basic open. Indeed \(\lambda\) is in the derived apartment and corresponds to a
rational dominant character of \(Q\) trivial on the ambient center. In the
lattice convention it pairs with the Levi degree, measured on dual enhancements, equal to the curve degree
change by the incidence sign (\S\ref{pi:one-leg-s5}). The initial degree is
zero. In a reduction of a basic bundle the pairing must be nonpositive. For
this last assertion take a positive multiple giving a highest line in an
algebraic representation. The line subbundle of the reduction has degree at
most the common slope, which is zero for this central weight. One can take a
diagram-invariant multiple and descend by the highest-line construction on the
quasi-split presentation. It rules out all degrees in the identity block,
regardless of the other components. Thus \(v^*u_1\) admits a filtered lift zero
on every graded piece. It is nilpotent by the finite
filtration and idempotent by the insertion rule, hence zero.
By \eqref{pi:open-matrices-2} all the
others vanish. Their sum proves \eqref{pi:open-matrices-1} for this induction.

The generic member \(p\) splits off the induction. Every tempered irreducible representation on any
basic class is \(F_U^G p\) with \(U\) killing \(C_d\). Tensoring \(D\) with
\(U\) leaves the condition on \(T_*\) unchanged. This extends
\eqref{pi:open-matrices-1} to the entire finite tempered category by triangles
and to all finite basic complexes by the projection and its counit
(\S\ref{pi:open-projectives-s1}). \hfill\(\square\)
\space
\subsection{The full matrix before connected invariants}\label{pi:open-descent}

We recover the whole framed internal Hom on the bounded open, before
connected invariants are taken: it is the base change of the invariant
answer of \S\ref{pi:open-projectives} along \(S\to\mathscr R\)
(Theorem~\ref{pi:open-descent-result1}). For the generic inducing family
the recognition criterion of Proposition~\ref{pi:flag-weights-prop},
whose hypotheses we check wall by wall, identifies the fine flag sheaf of
\S\ref{pi:flag-sections} on the reference flag with
\(\mathcal O_Z\otimes_{k[\mathfrak t]}A\), where \(Z\) is the
Grothendieck--Springer resolution and \(A\) is the ordered coinvariant
algebra. The remaining components are its translates. This gives the
full polynomial comparison by passage to the generic summand, tensor
operations and triangles.

Use \(C=Z_{\widehat G}(\Phi),\ H=C^\circ,\ \mathfrak h={\rm Lie}(H),\ C_d=(C\cap \widehat G_{\rm
der})^\circ,\ B=C/C_d\) at any bounded L-parameter, with the Frobenius
logarithm as residual coordinate. Put \(S_0=k[\mathfrak h]^H=k[\mathfrak
t]^{W_0}\), \(S\) its completion at zero and \(\mathscr R=k[\mathfrak
h]\otimes_{S_0} S\). Let \(Y\) be a bounded finite-length basic complex at the
semisimple parameter, allowing all basic classes. Use \(P_G\), the projection \(\mathcal
L\) on smooth objects, and the functor \(D\) of the projective
calculation (\S\ref{pi:open-projectives-s2}). Write \(\mathcal F^j(P_GY)\) for
its framed test \eqref{pi:flag-sections-1}, before taking \(C_d\)-invariants.

\begin{theorem}\label{pi:open-descent-result1}
Polynomial multiplication gives the isomorphism of \(C\)-equivariant matrix modules
\begin{equation}\label{pi:open-descent-1}
\mathscr R\otimes_S D(H^j\mathcal L Y)
\ \xrightarrow{\ \sim\ }\ \mathcal F^j(P_GY).
\end{equation}
It is natural on cohomology and compatible with the open constant tensor
coefficients factoring through \(B\). Let \(\sigma\) be an irreducible
representation at the semisimple parameter, with completed projective
cover \(Q_\sigma\). If \(\sigma\) is tempered, with dual enhancement
\(U_\sigma\), the answer for \(Q_\sigma\) is \(\mathscr R\otimes_k U_\sigma\),
concentrated in degree zero. If \(\sigma\) is nontempered, the answer for
\(Q_\sigma\) vanishes in every degree. For a tempered \(\sigma\) itself, as
a target, the answer is \((k[\mathfrak h]/S_{0,+}k[\mathfrak
h])\otimes_k U_\sigma\) in degree zero. For an arbitrary finite target use
\eqref{pi:open-descent-1} with the cohomology of the derived projection
\(\mathcal L\). Thus the nilpotent matrix variable survives even at a
tempered irreducible representation. Projective completion
here uses the scalar Koszul tests of the projective theorem
\eqref{pi:open-projectives-3}, on every finite-dimensional representation test.
\end{theorem}

\subsubsection{The generic induction}\label{pi:open-descent-s1}

Use \(T,M,C_M\) and \(P\) of the flag construction (\S\ref{pi:flag-sections}),
and \(B_0={\rm im}(C_M\to B),\ R_\Phi=C/(H C_M)\). To avoid ambiguity about the
jet, for this proof put
\[
A=k[\mathfrak t]/S_{0,+}k[\mathfrak t].
\]
This is the coinvariant algebra of \(W_0\), an Artin local ring at zero. Take
the universal twist \(\tau_A\) of the generic discrete Levi member
\(\tau\) on this quotient. Every group here has the restricted datum. For a
chamber \(P\) use
\[
I_P=i_P\tau_A,\qquad
P_G I_P=\mathsf E_P Y_M,\qquad Y_M=P_M\tau_A .
\]
These equalities are filtered induction \eqref{pi:filtered-induction-1},
\eqref{pi:filtered-induction-6}. The invariant calculation on the inducing
tower \eqref{pi:tempered-column-3} gives
\begin{equation}\label{pi:open-descent-2}
D(I_P)={\rm Ind}_{B_0}^{B} A
\end{equation}
with scalars on the identity coset acting by their restrictions and on the
others by transport. This holds for the indicated finite quotient by exactness,
or by the same calculation at finite order with all multiplications by the
twist algebra. In particular \(I_P\) is semisimple: \(S_+\), here meaning the
maximal ideal of the completed invariant ring, kills \eqref{pi:open-descent-2}.
The residual category is the semisimple algebraic representation category in
the prescribed weight. The member \(p\) occurs.

The invariant part of the flag sequence \eqref{pi:flag-sections-3} for \(P\)
identifies the weight-zero fibers on the several connected flags with
\eqref{pi:open-descent-2} in degree zero only. Indeed the initial weight bound
(\S\ref{pi:flag-sections-s6}) and the negative unipotent cochains compute these
invariants individually, and \(H\)- and \(C_d\)-invariants here agree since the
connected fixed center acts trivially. The ordered \(A\)-module of weight zero
on the reference flag is precisely one copy of \(A\). For the last
identification the component idempotents of the component calculation
(\S\ref{pi:flag-sections-s5}) on the answer without coefficients
\eqref{pi:open-descent-2} are the coordinate projections. To verify this
evaluate \(D\) on the insertion \(b_1\) into the representation \(k^{R_\Phi}\). On the
function model of \eqref{pi:open-descent-2} it is
\begin{equation}\label{pi:open-descent-3}
f(g)\longmapsto
{\bf 1}_{\bar g}\otimes f(g),
\end{equation}
where \(\bar g\in R_\Phi\). At the identity this follows by testing
\eqref{pi:open-descent-2} on arbitrary representations of \(B\) via the Levi restriction:
the part seen by \(Q_p\) is the space of \(B_0\)-invariants, on which the
insertion is the original vector \({\bf 1}_1\). This is the tensor
identification for two representations of height zero, by the two-cut calculation
(\S\ref{pi:open-matrices-s1}). Equivariance gives \eqref{pi:open-descent-3} at
the other positions. In particular the identification of the ordered module is
independent of the chamber and carries the nilpotent \(A\)-action of the ordered module.

\subsubsection{A wall without a root of the connected
centralizer}\label{pi:open-descent-s2}

Keep a chamber for \(H\) and vary the inducing parabolic through adjacent
chambers of the finer ambient arrangement inside it. Use \(Q\) for the common
coarser parabolic, \(L\) its Levi, \(C_L=C\cap\widehat L\). Here
\(C_L^\circ=T\). For both orientations the inner object
\[
I^L=P_L i_{P\cap L}^{L}\tau_A
\]
is the localized image of a tempered finite-length module. The equivalence on \(L\), with the analogue of \eqref{pi:open-descent-2},
identifies these two objects \emph{over the ordered twist algebra}, using the
same functions on the cosets of \(C_M\) in \(C_L\). Indeed their invariant
modules are both induced from the same \(A\), the scalar at each coset being
its fixed translate. Choose the function-space identity in these
descriptions and lift it by full faithfulness, then apply \(P_L\).

By the edge comparison \eqref{pi:flag-sections-4}, in both orientations the
fine cohomology sheaves push to the same coarse sheaves after this
identification. The projection is finite, with one or possibly two points in
each fiber. In the first case this identifies the reference sheaves directly.
We give the check in the second.

The natural map \(C_L/(C_L^\circ C_M)\to R_\Phi\) is injective. Indeed an
element represented in \(H C_M\) and centralizing the wall is in \(Z_H(h_Q)
C_M=C_L^\circ C_M\), by connectedness of a torus centralizer in \(H\), where
\(h_Q\) is a defining wall cocharacter. Thus the two components have distinct
global component indices. On the coarse sequence insert the restriction to
\(C_L\) of the representation \(k^{R_\Phi}\) by \eqref{pi:open-descent-3} for the inner
induction, using the map of cosets just described. This is a morphism of
\(I^L\) into its transform by that representation, and the isomorphism of the two
\(I^L\)'s respects it by the same calculation \eqref{pi:open-descent-3} on
\(L\). The coarse line translations commute with this operation. The
identification of the action of the outer representation with this inner one is the
single-height comparison of filtered induction
(\S\ref{pi:filtered-induction-s3}). In the refined description it is the fine
insertion. To check transitivity, on an ambient presenting representation use the two
degree cuts of the \emph{same reduction} under \(P\subset Q\), first its coarse
degree and then the remaining inner degree. On a coarse grade the inner cut is
the Levi cut by integrating first the radical of \(Q\), then the radical of
\(P\cap L\). This is the flag fiber square with the normalized constant terms,
since the incoming and transported flags project to the coarse flags, and the
degrees add. For a finite list one may order these pairs lexicographically by a
sufficiently large multiple of the coarse height plus the fine height. The open
polynomial projectors lift on this finite filtration by the separate Weil
actions on the legs and the denominator argument of the filtration proof
(\S\ref{pi:filtered-induction-s2}). On imposing the coefficient just used, only
\((0,0)\) survives. Passing to the sole graded term agrees with passing first
to the sole coarse and then to the sole fine term by the nested cuts. This
proves transitivity on the insertion, including on the translated inputs. It
uses no simultaneous splitting for different heights.

Taking the coordinate of the inserted vector on the framed coarse groups
therefore preserves the projector of the reference component in both
orientations, by the component calculation and the edge. Restricting to that
projector identifies the fine sheaves there, including the free matrix action,
the ordered variables and the \(H\)-equivariance. This deals with the two-point
case without equating a fixed component with the whole pushforward.

Within a fixed \(H\)-chamber the ambient chambers are connected by such
crossings, by a generic path in the convex chamber. Thus the weights of our one
reference sheaf satisfy the initial nonnegativity in \emph{every} ambient
chamber in it. The apartment is the rational dual of the Levi degree space:
\(T\) is the connected fixed dual Levi center, and parabolic heights give the
full rational apartment modulo the ambient central summand. The hyperplanes for
\(H\) belong to the ambient arrangement since its root spaces are \(T\)-weight
spaces in the ambient Lie algebra. The weights vanish on the connected fixed
center. Taking closures and dual cones now shows that they belong to the
positive rational root cone of \(H\), including vanishing on the whole
connected center of \(H\). This also explains why using a single strictly
positive functional in the ambient group would not suffice.

\subsubsection{A wall with a root}\label{pi:open-descent-s3}

For any simple root \(\alpha\) of this \(H\)-chamber take a general point of
its wall and an incident ambient chamber. We just identified its fine flag
sheaf with ours. Now \(C_L^\circ\) has the single root pair \(\pm\alpha\), and
\(C_L=C_L^\circ C_M\). The inner version of \eqref{pi:open-descent-2} is simply
\(A\) with trivial component action, over \(k[\mathfrak t]^{s_\alpha}\)
completed at the origin. Hence
\[
{\rm End}_{A_\alpha}(A),\qquad
A_\alpha=k[\mathfrak t]^{s_\alpha}/
S_{0,+} k[\mathfrak t]^{s_\alpha},
\]
acts on \(I^L\) in the full subcategory, extending twist
multiplication. Indeed this entire matrix algebra acts on the displayed inner
module and lifts by the fully faithful equivalence. There is no need
to divide a particular standard intertwiner on the special fiber. The action
passes by functoriality to the coarse cohomology sheaves, commuting with the
action of the free matrix entries on the regular coefficient and with the
stabilizer on the coarse flag.

On the reference component the partial projection is exactly the connected
rank-one projection. No other component maps to it, by \(C_L=C_L^\circ C_M\).
The sequence \eqref{pi:flag-sections-4} of the flag calculation is the
two-column sequence of the weight criterion \eqref{pi:flag-weights-1}. Its edge
on the trivial isotypic component identifies the weight-zero invariants of the coarse
calculation with the previously found \(A\)-line, since the negative target
weight in \eqref{pi:flag-weights-3} of that criterion is absent. On this space
any unital action of \({\rm End}_{A_\alpha}(A)\) extending the ordered
\(A\)-action is the usual one up to \(A\)-basis. In fact Morita decomposition
gives \(A\otimes_{A_\alpha}N'\) with \(N'\) a direct summand of the free
\(A_\alpha\)-module of rank two and of half its length. It is free of rank one
over the Artin local ring \(A_\alpha\). This proves the assertion. Thus all
matrix hypotheses hold on coarse cohomology.

\subsubsection{End of the proof}\label{pi:open-descent-s4}

Apply Proposition~\ref{pi:flag-weights-prop} to the
reference flag. It gives the structure sheaf of the Grothendieck resolution
with ordered coefficients \(A\), in degree zero. The other components follow by
translation under \(C\). Hence \eqref{pi:flag-sections-3} of the section
calculation (\S\ref{pi:flag-sections-s3}) has just one row. On each component
there is no higher cohomology by the Koszul calculation
\eqref{pi:flag-weights-5} tensored over the Cartan with \(A\). Its answer is
\(k[\mathfrak h]\otimes_{S_0} A\) via multiplication from the invariant
sections with their ordered coordinates. Combining the components gives
\eqref{pi:open-descent-1} at \(I_P\), with full \(C\)-action: the resulting map
is intrinsically polynomial multiplication on the connected invariants.
The calculation on individual components proved this particular map invertible.
No choices of equivalences along a loop of chambers enter the answer.

Since \(p\) is a summand of \(I_P\), the same natural map is invertible there.
Every tempered irreducible representation on every basic class is obtained by a constant
representation of \(B\) on \(p\), so the assertion extends to it by the tensor identity on
the regular coefficient and the tempered comparison
(\S\ref{pi:tempered-column-s1}). Both sides of \eqref{pi:open-descent-1} are
cohomological functors with natural multiplication maps. Indeed invariants by
\(C_d\) are exact and \(\mathscr R\) is flat over \(S\) by the freeness
calculation in the weight criterion. Triangles give the comparison on the thick
closure. For any finite \(Y\) use the counit \(P_G\mathcal L Y\simeq P_GY\) and
finiteness from the projection theorem (\S\ref{pi:open-projectives-s1}). This
proves \eqref{pi:open-descent-1}.

Finally apply \eqref{pi:open-descent-1} to each scalar Koszul test on a projective, before passing to the limit. On each isotypic component for \(C\) in
a fixed output weight the polynomial comparison uses finitely many finite
projective \(S\)-modules of covariants. In detail the representations of \(B\) of the fixed
weight form a finite list. For each, the multiplicity module in \(k[\mathfrak
h]\) tensored with that representation is finite over \(S_0\) by invariant finiteness
for \(H\), and is a summand of a free \(S_0\)-module by the Reynolds operator.
Taking the remaining finite component invariants can be done \emph{after} the
limit, since they commute with it. Thus the comparison with the limit follows
from the completed invariant calculation \eqref{pi:open-projectives-3} on each
finite test. Combining the isotypic components gives precisely the asserted module,
without using an unrestricted product of them. \hfill\(\square\)
\space
\subsection{The tensor action at a fixed semisimple parameter}\label{pi:diagonal-action}\label{pi:diagonal}

We study the constant bundles on the completed chart at a semisimple
parameter \(\theta\) whose \(K\)-action factors through the quotient
\(B_\theta=K/(K\cap\widehat G_{\rm der})^\circ\) of its centralizer \(K\).
They preserve the basic image on finite-length inputs and act exactly,
by tensor product on dual enhancements
(Theorem~\ref{pi:diagonal-action-result1}). On a fixed rigid inner twist
with its pure changes we use coefficients through \(\pi_0K\).

Let \(Z=Z(\widehat G)^\Gamma\). At \emph{any} semisimple parameter \(\theta\) set
\[
K=Z_{\widehat G}(\theta),\qquad B_\theta=K/(K\cap \widehat G_{\rm der})^\circ .
\]
For an L-parameter \(\Phi\) over it write \(C=Z_{\widehat G}(\Phi),\ B_\Phi=C/(C\cap
\widehat G_{\rm der})^\circ\) and \(f:B_\Phi\to B_\theta\). The coefficient of a
finite-dimensional algebraic \(B_\theta\)-representation \(U\) is the
\emph{constant \(K\)-bundle} on the whole completed chart
\eqref{pi:diagonal-frame-1}. In particular all \(\pi_0 K\)-representations
qualify. We always use the weights of dual enhancements, so for a homogeneous weight \(d\) a member
at \(b\) goes to \(b-d\). Write \(v\) for the union of the basic opens and
\(T_U\) for this spectral action.

\begin{theorem}\label{pi:diagonal-action-result1}
On finite-length basic modules at the semisimple parameter, with finite sums across
classes, \(T_U\) preserves the image of \(v_!\), and
\[
F_U X=v^*T_Uv_!X
\]
is an exact tensor action, with both adjoints given by the dual coefficient. It
commutes with normalized induction for the corresponding placements, with \(U\)
restricted on the dual Levi. On the semisimple lists at \emph{each} \(\Phi\)
there is an equivalence with the category of dual enhancements intertwining the action
with
\begin{equation}\label{pi:diagonal-action-1}
R\longmapsto f^*U\otimes R .
\end{equation}
It takes positive standard heads to the heads prescribed by this rule. The
equivalence here is for tensor actions, including coefficient maps, not just
equality of multiplicity matrices. On a given rigid inner twist with pure changes
the same assertion holds for \(U\) factoring through \(\pi_0 K\), using the map
\(f_x\colon\pi_0C_D^+\to\pi_0K\) of \S\ref{pi:diagonal-action-s4}.
\end{theorem}

\subsubsection{One height on every Levi}\label{pi:diagonal-action-s1}

Suppose \(\theta_L\) is a Levi semisimple parameter above \(\theta\) after composition and
choose the compatible frame. Then \(K_L=K\cap\widehat L\) and the restriction
of \(U\) factors through \(B_{\theta_L}\). Moreover for a homogeneous \(U\) it
has just one weight on \(Z_L=Z(\widehat L)^\Gamma\), of central Newton
direction in \(G\). Indeed
\[
Z_L=Z\,(Z_L\cap \widehat G_{\rm der})^\circ ,
\]
and the second group lies in \((K\cap \widehat G_{\rm der})^\circ\), by the central lift
calculation of Lemma~\ref{pi:weight}. Thus the weight is zero on the
determinant height for \emph{every} parabolic with this Levi. It follows that
for each Levi input \(Y\) killed by a power of its invariant maximal ideal,
\begin{equation}\label{pi:diagonal-action-2}
T_U\mathsf E_QY\simeq \mathsf E_Q T_{U|K_L}Y .
\end{equation}
To see this take a retract of a finite ambient representation presenting \(U\)
on the full chart. Lift the projector and the arrows modulo the scalar bound as
in the finite filtration argument (\S\ref{pi:filtered-induction-s3}). Here
there are no denominators. On the grades we have the Levi restriction
because the two charts commute with inclusion. Only height zero
survives, so inclusion of the cut and projection to the grade give
\eqref{pi:diagonal-action-2}. The same comparison for the identity between any
two presentations gives independence and naturality in maps of coefficients and
input. For several input bounds compare at their maximum.

The tensor compatibility used in \eqref{pi:diagonal-action-2} is as follows.
Keep the two cumulative cuts of the summand calculation
(\S\ref{pi:open-matrices-s1}) for an inner and an outer coefficient. With the
inner projector imposed, at every total cut the isomorphism to inner height
zero respects the total filtration and gives the restricted inner projection on
its grades. Impose also the outer projector. The two polynomial lifts may be
taken on the separate packets. The intermediate and final cuts are cuts at the
endpoints of these packets. Thus each lift acts on the two-cut diagram, by the
separate Weil actions on the legs and the tensor-word construction, and on the double grades gives
the two restricted maps. One can compose them and correct the product by the
polynomial projector of the finite filtration argument, since it is idempotent
on totals and double grades. On the intermediate-only and total-only diagrams
use its induced correction. Only the two individual zero heights survive. The
inclusions of the joint lower cut into each single lower cut and projection to
the double zero grade are now isomorphisms on the indicated summands, by the
finite filtrations. Restriction first at the total or first at the intermediate
endpoint agrees there by the fixed-total constant-term projection in the
summand calculation. On either single filtration the corrected image is
identified with the desired presentation by lifting the identity and
compressing. Thus \eqref{pi:diagonal-action-2} for the tensor product is
exactly the composite of the two comparisons. We use two cuts at a fixed scalar
order. It uses no functorial choice of idempotents on all intermediate cuts.
The unit is the height-zero identity.

\subsubsection{Preservation of the basic open}\label{pi:diagonal-action-s2}

We argue by semisimple rank on the quasi-split presentation, using all basic
classes simultaneously. A torus has no nonbasic strata. Assume the assertion of
basic preservation on finite complexes for all proper Levis. For a finite basic
complex \(X\), put \(A=T_U v_!X\). It has a scalar bound by the basic action,
finite triangles and commutation of coefficients. Take a nonbasic stratum
\(c\), with Newton Levi \(L\) and basic Levi reduction \(c_L\). For an irreducible representation \(\eta\) on that stratum whose normalized Levi semisimple parameter projects to
\(\theta\), use the sharp extension formula \eqref{pi:one-leg-2} with paired
renormalizations. It gives
\[
T_{U^\vee} i_{c\sharp}^{\rm ren}\eta
=T_{U^\vee}\mathsf E_Q v_{c_L!}\eta
\simeq\mathsf E_Q T_{U^\vee|K_L}v_{c_L!}\eta .
\]
By induction on rank the last Levi operation is basic. Its degree change is
central in \(G\) in the rational Newton space, by the one-weight calculation.
The Newton Levi and strict inequalities are unchanged. Hence the last object is
again a sharp extension on a nonbasic stratum by the same formula. It has no
maps to \(v_!X\) in any degree, by adjunction to the restriction. Dual
adjunction therefore gives vanishing of every map from \(\eta\) into
\(i_c^{{\rm ren},*}A\), in every shift.

All other scalar points are separated by the action on the sharp embedding.
Explicitly, in any Bernstein block the restriction has cohomology supported on
the finite list of central points mapping to the ambient scalar, by
testing with the sharp extensions of a compact projective generator and using
the finite Frobenius-power calculation in one leg, full faithfulness
(\S\ref{pi:one-leg-s4}). At each such point every irreducible representation was tested above. The
corresponding point acyclization is generated by these irreducible representations by the Koszul
proof there. Thus the restriction is zero even without a boundedness
hypothesis. Vanishing on all these strata gives \(A=v_!v^*A\) by excision on
bounded opens and exhaustion.

Moreover the result on the basic groups is again a bounded finite-length
complex. The finite inputs are compact by finite projective resolutions as in
the projection theorem (\S\ref{pi:open-projectives-s1}), and \(v_!\) preserves
compactness by its continuous restriction adjoint. The coefficient is a retract
of a finite ambient bundle on the completed chart. Applied to the
scalar-bounded input it therefore gives a retract of a compact
object, by full faithfulness of scalar completion on that subcategory.
Compactness descends along the fully faithful continuous \(v_!\). On each basic
group a compact has bounded finitely generated cohomology by the projective generators and Bernstein noetherianity
(\S\ref{pi:tempered-column-s2}). Its scalar bound implies
finite length by the same finite-center argument. Only finitely many components
occur. This proves the rank induction for preservation and finiteness.
Restricting the tensor action along \(v_!\) gives its tensor constraints and
dual adjunctions on the finite derived category. In particular
\eqref{pi:diagonal-action-2} and the two basic formulas
\eqref{pi:filtered-induction-4} give
\begin{equation}\label{pi:diagonal-action-3}
F_U i_Q\simeq i_Q F_{U|K_L} .
\end{equation}
The two degrees in \eqref{pi:diagonal-action-3} use the unique central Newton
reductions. This also applies when the Levi input is in a different standard
placement, after conjugating the defining semisimple parameter and enhancement together.

\subsubsection{Exactness by using both inductions}\label{pi:diagonal-action-s3}

First take a tempered irreducible representation \(X\) on any basic group. All cohomology of \(F_U
X\) is tempered. We give the support argument because exactness of an action on
the \emph{localized} subcategory would not suffice for this step.

Let \(Q\) be a proper testing parabolic at the output, and \(\eta\) any irreducible representation of the Levi whose real central exponent violates an opposite tempered inequality. We
need only the central points mapping to the ambient semisimple parameter, since
the opposite Jacquet of the output is supported there by the scalar argument.
By dual adjunction and \eqref{pi:diagonal-action-3},
\begin{equation}\label{pi:diagonal-action-4}
{\rm RHom}(i_Q\eta,F_U X)
\simeq {\rm RHom}(i_Q F_{U^\vee|K_L}\eta,X).
\end{equation}
The Levi result has bounded finite-length cohomology at the same Levi semisimple parameter.
In particular every constituent has the same real split central exponent by the
central compatibility. The degree change transports the Levi to the
central Newton reduction at the input, with the same rational parabolic type.
Such a reduction exists because the coefficient weight on \(Z_L\) is central in
\(G\). By second adjointness the right hand side is zero: every such exponent
is separated from those on \(r_{\bar Q}X\) by the opposite tempered
inequalities. These inequalities are on the split center of the same Levi type,
independent of the inner adjustment inside that Levi. If there are several
weights of a general coefficient, apply this separately. Testing all irreducible representations at
each forbidden central point as above kills that point in the opposite Jacquet
complex. Thus no cohomology violates an opposite inequality, and the ambient
central character remains unitary since the semisimple parameter is unchanged. This proves
the assertion.

On a complex with only these tempered factors the open localization unit after
basic restriction is invertible by the tempered comparison
(\S\ref{pi:filtered-induction-s4}) and triangles. Therefore
\begin{equation}\label{pi:diagonal-action-5}
F_U X\simeq v^*L_G T_Uv_!X
\simeq v^*\mathcal H_{f^*U}L_G v_!X .
\end{equation}
The restriction in the second step is the one on the \(e\)-frame of the
chart at \(\theta\) (\S\ref{pi:diagonal-frame}), with unchanged Frobenius
variable. By the regular kernel at bounded parameters and the tempered equivalence
\eqref{pi:tempered-column-2} this is semisimple in degree zero and acts on dual
enhancements by tensoring. The identifications are tensor compatible: localization is
linear in coefficients and its unit identifies the whole bounded list fully
faithfully with its localized image. They work on tempered extensions by the
same argument.

For a real central twist the comparison passes through the graph of a
map to a torus, on whose factor the coefficient \(U\) acts through its
central weight. The following lemma makes this precise.

\begin{lemma}[Tensor coefficients on a graph]\label{pi:graph-coefficient}
Write the real central twist of \S\ref{pi:standard-order-s2} as
\(f_0^*\chi\), for a homomorphism \(f_0\colon L\to T_0\) to a split torus
\(T_0\) and a character \(\chi\) of \(T_0(F)\), and identify the
centralizers in \(\widehat L\) of the two semisimple parameters by
central multiplication of the parameter. Let \(U\) be homogeneous of
weight \(d\), and let \(i=(1,f_0)\colon L\to L\times T_0\) be the graph.
Then
\begin{equation}\label{pi:graph-degree}
\widehat i^*U=U\boxtimes(d\circ\widehat f_0),\qquad
(b,f_{0*}b)\longmapsto (b-d,f_{0*}(b-d)),
\end{equation}
the second map being the effect of \(U\) on the basic classes along the
graph. Consequently the comparison of \(F_U\) with the twist by
\(f_0^*\chi\) is natural in \(U\) and compatible with tensor products.
\end{lemma}

\begin{proof}
The dual of \(i\) is \(\widehat L\times\widehat T_0\to\widehat L\),
\((k,t)\mapsto k\,\widehat f_0(t)\). Its second factor lands in the fixed
center \(Z(\widehat L)^\Gamma\), on which \(U\) acts by its weight \(d\); hence \(\widehat T_0\) acts on
\(\widehat i^*U\) by \(d\circ\widehat f_0\), the character of weight
\(f_{0*}d\). Apply the endpoint comparison of
\S\ref{pi:central-period-s4} to the external product of the input at
\(b\) and of \(\chi\) at \(f_{0*}b\). The torus modification subtracts
\(f_{0*}d\) from the degree \(f_{0*}b\) of the second factor and leaves the
smooth character \(\chi\) unchanged. Thus the restriction at the output
is again along the graph, and it tensors the output by \(f_0^*\chi\).
This proves \eqref{pi:graph-degree}.

For naturality and tensor compatibility, write \(e_a\) for the monomial
of weight \(-a\) in the regular functions on \(\widehat T_0\); it
represents the line in degree \(a\). Multiplication by the monomial of
weight \(f_{0*}d\) takes \(e_a\) to \(e_{a-f_{0*}d}\). Two such
translations compose to the translation by the sum of the weights, and
the unit acts as the identity. On the factor \(L\) use the simultaneous
output base change for the two modifications
(\S\ref{pi:central-period-s4}). Coefficient maps preserve the weight
spaces, so these comparisons commute with the projectors onto summands,
and summing over all weights proves the assertion.
\end{proof}

We apply Lemma~\ref{pi:graph-coefficient} with \(L=G\) and with the
inducing Levi subgroup. It transports the tempered calculation above to
real central twists of tempered irreducible representations.

It follows by \eqref{pi:diagonal-action-3} that positive standards and their
opposite inductions are both sent to degree zero, as sums of inductions of the
same kind at the same real position. To prove exactness on an arbitrary irreducible representation
\(\pi\), use the two exact sequences
\[
0\to N\to I_!T\to\pi\to0,\qquad
0\to\pi\to I_*T\to N'\to0
\]
of the positive quotient calculation (\S\ref{pi:positive-quotient-s2}), with
the twist in the two \(I\)'s. Every factor of \(N,N'\) has strictly smaller
maximum norm there. There are finitely many possible norms at the semisimple parameter, by
the polar orbit calculation (\S\ref{pi:polar-support-s2}). Induct in increasing
order. The first sequence excludes positive cohomology of \(F_U\pi\), the
second excludes negative cohomology. Central positions start with the twisted
tempered case. This proves exactness by length, also for the dual coefficient.

Now \(\pi\) is the image of the arrow between the two inductions. Its transform
is the image of an arrow between sums of the corresponding inductions. Each
such image is semisimple by the pairing \eqref{pi:positive-quotient-5}: after
grouping equal tempered types the arrows are the canonical one-copy arrows
times matrices. Thus the functor and its dual preserve semisimple
objects. They consequently commute with maximal semisimple quotient. Indeed a
map from the transformed object to any semisimple target factors uniquely
through the transformed head by dual adjunction and this same assertion for the
dual. This characterizes the comparison and makes it compatible with all
coefficient maps, compositions and tensor products.

Identify the list at \(\Phi\) by its polar Levi list, applying the positive
standard and then taking the head. This is an equivalence on the semisimple
categories by irreducibility, absence of repetitions and preservation of scalar
maps, with the inflation of enhancements in induction
\eqref{pi:ordinary-kernel-3}. Equation \eqref{pi:diagonal-action-3}, the
twisted bounded calculation and the head comparison intertwine this equivalence
with \eqref{pi:diagonal-action-1}. In particular the operator on an individual
irreducible representation uses its \emph{dual} enhancement on the right of
\eqref{pi:diagonal-action-1}. This proves the basic theorem. \hfill\(\square\)

\subsubsection{A rigid inner twist and pure changes}\label{pi:diagonal-action-s4}

Fix an inner identification \(x\) and a finite band \(D\) as in the rigid
theorem (\S\ref{pi:rigid-kernels}). Use pure changes \(x+a\), with the
corresponding basic objects of \(G_x\), and restrict the coefficients to
\(U\in{\rm Rep}(\pi_0K)\). Their central degree is torsion. For an
L-parameter \(\Phi\) the action on dual enhancements in \eqref{pi:diagonal-action-1} now uses
\[
f_x:\pi_0 C_D^+\longrightarrow\pi_0 K .
\]
The following comparison concerns these chosen objects, with their pure transports.

For torus center choose the basic lift \(b\) and rigid central adjustment \(y\)
of the rigid comparison \eqref{pi:rigid-weights-3}. Use the lifts \(b+a\) and
the same adjustment for the pure changes: this is twisting the chosen basic and
rigid objects by the same pure torsor on their common form. The equivalence of
bundle stacks for a change of basic object is Hecke equivariant by
\cite[Corollary~III.4.3, p.~101, and proof of Theorem~IX.7.2,
p.~335]{iiaFS}. It
respects the tuple operations since it identifies the modifications with their
leg projections and successive compositions. It therefore compares the entire
finite retract. In the character comparison \eqref{pi:rigid-weights-1} the
rational correction is identical for \(b+a\) and \(b+a-d\), since \(d\) is
torsion. The adjustment by \(y\) is also common to the two endpoints. Hence
these changes of enhancement commute with tensor by \(U\), including maps, after
passing to the common finite cover and descending. This proves the claimed
tensor identification for these basic objects.

For general center take a suitable enlargement (\S\ref{pi:rigid-kernels-s1})
\(i:G\to H\) for the semisimple parameter, including its Levi positions, and work also on
the corresponding inner groups. At the aligned lift the centralizers of the
semisimple parameter and of every L-parameter map onto the original ones with connected
central kernel. Thus their component groups agree. The maps on fixed dual
centers have the same property by the common adjoint group and the induced
quotient torus. This identifies pure changes. For the actions on
semisimple lists write \({\rm res}\) for restriction along \(i\) on the indicated endpoints. We have
\begin{equation}\label{pi:diagonal-action-7}
T_U v_! \,{\rm res}\, X'
\simeq i_{\rm Bun}^*T_{U'}v'_! X'
\quad\text{on the fixed output degree},
\end{equation}
where \(U'\) is the pullback along the isomorphism of component groups, and on
the left we use the corresponding input degree. Indeed the endpoint calculation
before localization (\S\ref{pi:central-period-s4}) uses the entire output base
change, so \eqref{pi:diagonal-action-7} holds there before basic restriction.
The homogeneous degree determines the input degree. The tuple pullback in the
charts takes finite inertia, Frobenius variation and logarithm to the
projected ones by their defining formulas. Thus the projector of \(U\) pulls
back to that of \(U'\) on the lifted grade. The same calculation with the two
successive output changes proves the tensor comparison, as the underlying Hecke
maps and the matrices on the two slots compose. The preimage of the basic open
is basic by the common adjoint bundle.

Every irreducible representation under consideration is obtained by irreducible restriction at the
lifted semisimple parameter, by the suitable enlargement argument
(\S\ref{pi:rigid-kernels}). Hence \eqref{pi:diagonal-action-7} proves basic
preservation and degree zero on these irreducible representations, then on arbitrary finite-length
inputs by triangles. On the semisimple lists restriction is fully faithful by
the irreducible bijection and Schur's lemma. The isomorphisms of the groups \(\pi_0(C^+_D)\)
with their prescribed central character in the rigid theorem intertwine \(f_x\)
with the lifted map. This proves the asserted equivalence for
\eqref{pi:diagonal-action-1} on the rigid inner twist.

For compatibility of \eqref{pi:diagonal-action-3} with this restriction, the
two flag bundles of reductions of an extended bundle are identical. In the
output comparison one can add that flag before making the base change. Heights
are measured by the same determinant character of the common radical, and the
Levi modification is carried to the extended one. Thus the lower open cuts pull
back to the same cuts, and the projection to the graded term uses the same
compact integration along unipotent lifts. By excision the two comparison
arrows commute with the base change. The same holds for two successive cuts,
then for separate Weil actions on the legs, projectors and their coefficient maps. On the basic
terms this gives the restriction on the common rational flag and is
exactly the square with \eqref{pi:diagonal-action-3}. For a change of basic
object use the corresponding reduction with central Newton point, so the two
flags and the relative degrees are again identified. This checks compatibility
with positive heads as well.
\space
\subsection{Completed projectives and finite cuts}\label{pi:connected-support-s2}\label{pi:finite}

This subsection collects the finiteness statements used at each
completed level: completion of compact basic projectives, preservation
of completed projectives by the tensor action of
\S\ref{pi:diagonal-action}, and the passage to completions on finite
diagrams (\S\ref{pi:compact-comparison-s1}).

Let $\widehat R$ be the completed invariant ring of
\S\ref{pi:diagonal-frame}, $\mathfrak m$ its maximal ideal.
Fix finitely many basic classes and let $Q_0$ be a sum of
compact basic projectives detecting their simple modules at this
semisimple parameter. We first describe their scalar extension. There are finitely many irreducible members
on the indicated classes by Theorem~\ref{pi:ordinary}, orbit finiteness and fixed
weights. Use one compact projective generator of each relevant Bernstein block.
Other detecting choices give the same argument with summands and finite sums.
The block algebras are finite over the scalar ring as in the projective
construction (\S\ref{pi:tempered-column-s2}). On compact objects before taking
summands, base change to the completed ring tensors Hom groups by \(\widehat
R\). Indeed for a compact source the comparison holds first for a perfect
scalar complex and then by colimits for every complex, followed by flatness of
completion for the cohomology assertion. The free images are compact in the
module category by the forgetful adjunction. Basic extension stays fully
faithful on this base by the same calculation on generators. The endomorphisms
of the free generator are the completed block algebra, in degree zero
only. The resulting basic category on these blocks is the derived category of
that algebra by the compact generator.

For a finite ambient bundle \(W\) the object \(T_W v_! Q_0\) is compact by dual
adjunction. Its restrictions are compact with only finitely many nonzero strata
by \cite[Theorem 3.1(iii)]{iiaMS}, or \cite[Proposition VII.7.4]{iiaFS} in the
lisse setting. For the relative coefficient category use the compact generators
of \cite[Theorem 3.1]{iiaMS} and its proof extended to the coefficients as in the
external calculation (\S\ref{pi:filtered-induction-s2}). They generate by the
conservative forgetful functor. Their finite stratum restrictions are again
compact after extension, and the assertion passes to the thick closure. On each
stratum the bounded finitely generated cohomology lies in finitely many
Bernstein blocks. Their algebras are finite over the ambient scalar image by
the same Frobenius-power argument with the ambient faithful representation,
using the sharp calculation (\S\ref{pi:one-leg-s4}) for the normalized stratum
scalars. In particular with any \emph{finite} coefficient retract on the
completed chart these restrictions are bounded with cohomology finite over
\(\widehat R\), by flat base change and summands.

The exact tensor action at a fixed semisimple parameter carries these completed projectives to
completed projectives extended by zero. Indeed use the previous
paragraph for a finite coefficient of \(B_\theta\). Tensor with a scalar Koszul
complex for generators of \(\mathfrak m\). On the input this gives a
finite-length complex, by finite generation, and agrees with the uncompleted
Koszul test by flatness. After acting, all its nonbasic restrictions vanish by
basic preservation (\S\ref{pi:diagonal-action-s2}). Each nonbasic restriction
before cutting therefore vanishes by Nakayama applied to the highest nonzero
cohomology of a bounded finite complex, since the Koszul complex ends in degree
zero. The resulting basic object is compact. Its maps to each irreducible representation in every
nonzero degree vanish by dual adjunction and exactness of the dual action on
the finite-length category. The object is thus projective in degree zero: take
a bounded complex of finite projectives over the completed semiperfect block
algebra, cancel isomorphisms between indecomposable summands of consecutive
terms and test the remaining radical differentials against the irreducible representations.

\subsubsection{Completion and finite cuts}\label{pi:compact-comparison-s1}

Here and below completion may be performed once on finite diagrams.
Let $I=(a_i)$ be the maximal ideal of the ambient scalar algebra
$A$ at the fixed point. Maps of compacts have bounded cohomology
finite over $A$, also for a Levi, by testing sharp stratum generators
against the restrictions just computed. This persists for finite
filtrations by finite limits. Three consequences will be used.

\emph{Exact passage.} In the large category use
\[
 \Gamma_I A=\bigotimes_i{\rm fib}(A\to A[1/a_i]),\qquad
 D^\wedge=\underline{\rm Hom}_A(\Gamma_I A,D).
\]
Writing the source as the colimit of dual Koszul complexes
identifies this with the limit of Koszul quotients by powers.
The unit is an equivalence after the finite Koszul test, since
that test commutes with Hom and powers kill it. The target is
right orthogonal to objects inverting any $a_i$. Conversely a
Koszul-zero object is killed by $\Gamma_I A$ by passage to powers.
Expanding the cofiber of $\Gamma_I A\to A$ puts it in the localizing
subcategory generated by localized compact generators. This
describes completion as localization.

For a compact $D$ it gives $\widehat A\otimes_A D$ by testing on
compact generators and the finite Koszul limit of
\S\ref{pi:open-projectives-s3}. Forgetting the completed action
on completed compacts is fully faithful by localization and free
adjunction on the generators, then thick closure. Hence a continuous
exact functor preserving compacts and the killed subcategories
extends by completing its output. Compositions, natural arrows
and triangles persist since the units have killed cones.

For passage from a Levi subgroup to the ambient group the order of
completion and projection matters, since several Levi points may lie
above one ambient point. First use the ambient scalar ideal on the
target and its pullback on the source, thus retaining all Levi points
above the ambient point. For each pulled-back generator the localized
source generators are sent to objects killed by completion of the
target, since the source telescope maps to the telescope of the
corresponding ambient scalar. For a filtered functor use this on each
grade and the finite filtration triangles. Only after completion
restrict to a chosen local factor on the source: the completed finite
scalar algebra splits by the Chinese remainder theorem, and the topology
on each factor is its maximal-ideal topology by equality of radicals.

For shriek Eisenstein functors the criterion holds on basic
generators by the unit comparison of \S\ref{pi:filtered-induction-s2},
and on sharp generators by induction in stages from the basic
Newton reduction. Indeed the telescope of an inverted scalar uses
only its successive arrows. For a finite cut apply the same proof
on the grades and use triangles. Compactness follows by coefficient
duality and \cite[Theorem 3.1.2]{piHHS}. Stratum functors used on
compacts satisfy the criterion by stratum scalar compatibility.

\emph{Jets.} On each finite block above the ambient point,
completion splits into local factors indexed by the Levi lifts.
The induced topology on each is its own by finiteness and equality
of radicals. Thus one may test using powers of any regular parameter
system on an ordered twist ring $R$ finite over the scalar image.
For a fixed finite-dimensional representation take the mapping complex into the
image of the ordered family. The endomorphisms of the family
act on this complex, which has bounded cohomology finite over
the complete scalar ring and hence over $R$. Cutting the family
by the powers of its parameters gives the same Koszul cones
on this complex by exactness. Thus the limit on maps recovers
the complex by \S\ref{pi:open-projectives-s3}. In each degree
the tower has Mittag--Leffler cohomology by finite length, so
the finite tests detect classes. Here we commute the functors
with finite cones only. In particular an
insertion commuting with scalar arrows extends by continuity on
Hom and summands. To test its vanishing it suffices to postcompose
with the target projections, moving each projection to the source
by naturality.

\emph{Projectors.} Every finite $K$-module $D$ is a summand of
an ambient representation. Polynomial tuple matrices act on finite cuts,
inducing the prescribed Levi matrices on their grades. To lift
a completed matrix simultaneously on total and grades use density
from \S\ref{pi:diagonal-frame}. The image of filtered Hom in this
finite sum of Hom modules is closed since all are finite over the
complete local ring. For a projector correct the lift by the
polynomial for $t^d,(1-t)^d$ relatively prime, with $d$ the
filtration length, by \S\ref{pi:filtered-induction-s3}. Split it
on the filtered object. In the chamber notation of
\S\ref{pi:chamber-tests} this gives
\begin{equation}\label{pi:compact-comparison-2}
 T_DY_p(1)\quad\text{with graded pieces}\quad
 \bigoplus_{\mu\text{ at that height}}Y_p(D[\mu]).
\end{equation}
One may split fixed-center weights too. With a single height
the identification is natural and independent of presentation
by applying the lift to intertwiners and compressing. We use only
individual filtrations and this canonical one-grade comparison.
\space

\section{Independence of the coefficient prime}\label{pi:normal}

We show that the enhancements of Part~I, the regular and the local
arithmetic kernels, and the simultaneous actions of
\S\ref{pi:simultaneous} do not depend on the prime \(\ell\) of the
coefficients. For a bounded parameter whose connected centralizer is a
torus, the Euler trace detects the projection to the characters
supported on elliptic components (\S\ref{pi:toral-euler}). Induction
from proper Levi subgroups determines the orthogonal complement, and
determines the whole space when the connected centralizer has roots
(\S\ref{pi:coefficients}).
The simultaneous actions are then unique up to isomorphism
(\S\ref{pi:transport}).

\subsection{An Euler trace at elliptic elements}\label{pi:toral-euler}

When the connected centralizer of a bounded parameter is a torus, we
compute the alternating trace of an elliptic element on the framed
groups of a compact object in terms of the standard classes of its
basic restriction (Proposition~\ref{pi:toral-euler-prop}). We use this
trace in \S\ref{pi:coefficients}. The contributions of the nonbasic
strata are computed by replacing a shriek extension by a sharp one.

\subsubsection{Statement}\label{pi:toral-euler-s1}

Fix a bounded L-parameter \(\Phi\), its semisimple parameter \(\theta\),
\(Z=Z(\widehat G)^\Gamma,\ K=Z_{\widehat G}(\theta)\), raising space \(V\), open
orbit \(Ke\subset V\) with stabilizer \(C=Z_{\widehat G}(\Phi)\). Suppose that
\[
T=C^\circ\text{ is a torus},\qquad
T_d=(C\cap \widehat G_{\rm der})^\circ,\quad B=C/T_d .
\]
Then \(\mathfrak t=\mathfrak z\oplus\mathfrak v\) with \(\mathfrak z={\rm
Lie}(Z),\ \mathfrak v={\rm Lie}(T_d)\). Call \(a\in C\) elliptic here if
\(\det(1-a\mid\mathfrak v)\ne0\).

For a bounded finite-length smooth complex \(X\) on a basic class \(b\) at
\(\theta\), write \(D_b(X)\in R(B)_{-b}\) for the alternating class in the
\emph{standard basis}, retaining just the tempered standards and replacing
these by their dual enhancements. Thus the representation with enhancement
\(\lambda\) contributes \(\lambda^\vee\) when it is a tempered standard. Extend
by sums over basic classes, writing \(D(X)\). The definition also works without
the torus hypothesis.

Let \(Y\) be compact on \({\rm Bun}_G\), killed by a power of the scalar ideal
at \(\theta\), and \(v\) the basic open. Write \(L\) for the bounded open
localization (\S\ref{pi:monodromy-open-s1}). For any finite algebraic
\(K\)-module \(W\) let \(T_W\) denote the constant coefficient in the completed
chart \eqref{pi:diagonal-frame-1}.

\begin{proposition}\label{pi:toral-euler-prop}
For every elliptic \(a\in C\),
\begin{equation}\label{pi:toral-euler-1}
\begin{aligned}
\sum_j(-1)^j{\rm tr}\big(a\mid\mathcal F^j(LY)\big)
&=D(v^*Y)(a),\\
D(v^* T_WY)(a)&={\rm tr}(a\mid W)\,D(v^*Y)(a)
\qquad (a\text{ elliptic}).
\end{aligned}
\end{equation}
Here \(\mathcal F^j\) are the framed groups
(\S\ref{pi:flag-sections-s1}) with generic source; their total
dimension is finite whether or not an elliptic component exists.
\end{proposition}
 There is no
restriction to torsion \(b\). A coefficient of central weight \(d\) takes the
summand at \(b\) to \(b-d\). The second line extends additively to virtual
\(W\). For \(T_d=1\) every component is tested.

We recall two finiteness details. All restrictions of \(Y\) have bounded
finite-length cohomology and only finitely many are nonzero, by compact
restriction and Bernstein finiteness (\S\ref{pi:connected-support-s2}). A
finite-dimensional representation of \(K\) is a summand of a constant representation of \(\widehat G\) on the completed
chart, by reductivity and restriction of regular functions. Use the resulting
idempotent on the scalar-bounded object. It preserves compactness, since the
finite ambient operation does by dual adjunction. On the bounded open it
restricts to the constant representation \(W|_C\) of \(C\) by the inclusions of frames. The
tensor identity in the definition of \(\mathcal F^j\) therefore gives the
second line from the first.

\subsubsection{Vanishing on induced and nonbasic inputs}\label{pi:toral-euler-s2}

We need a vanishing on basic restriction. For a nonbasic stratum \(c\) take an
irreducible representation \(\eta\) there with normalized semisimple parameter mapping to \(\theta\).
Then
\begin{equation}\label{pi:toral-euler-2}
D(v^*i_{c\sharp}^{\rm ren}\eta)(a)=0
\qquad(a\text{ elliptic}).
\end{equation}
The same vanishing holds for proper normalized parabolic induction of
finite-length representations mapping to \(\theta\), on any inner form
and on any rigid inner twist; for a rigid inner twist of band \(D_0\),
\(D\) is defined in the standard basis with dual rigid enhancements and
evaluated at any lift of \(a\) to \(p_{D_0}^{-1}C\).

We first prove the assertion on induction. Expand the finite-length inducing class
in Levi standards and apply \eqref{pi:standard-order-3}. All terms for
one Levi standard have the same composite L-parameter. An unbounded
composite contributes no tempered standard. A bounded composite is
conjugate to \(\Phi\) by uniqueness of the bounded completion. After
alignment write \(\widehat M\) for the resulting proper parameter Levi
and \(C_M=C\cap\widehat M\). There is a nonzero cocharacter \(y\) of
\((Z(\widehat M)^\Gamma\cap\widehat G_{\rm der})^\circ\): take a rational
interior direction defining the parabolic, subtract its central
projection in the ambient apartment and clear denominators; the
resulting direction still defines the same proper parabolic. In
particular \(y\) lies in \(T_d\), and every element of \(C_M\) fixes
\(y\).

Write \(B\) for the ambient enhancement group (the group \(C/T_d\) on an
inner form, \(\pi_0(p_{D_0}^{-1}C)\) on a rigid inner twist), \(B_M\) for
the enhancement group of the Levi and \(B'\) for the image of \(B_M\) in
\(B\). On an inner form \(B'\) contains the image of the fixed center,
hence has finite index; on a rigid inner twist both groups are finite.
If the inducing enhancement \(\rho\) is nontrivial on the kernel of
\(B_M\to B'\), all the multiplicities in \eqref{pi:standard-order-3}
vanish by irreducibility. Otherwise write \(\rho'\) for the
representation of \(B'\) through which \(\rho\) factors. By
\eqref{pi:standard-order-3} and Frobenius reciprocity the class of the
dual enhancements is
\[
 {\rm Ind}_{B'}^B\bigl((\rho')^\vee\bigr).
\]
Indeed every constituent has the prescribed ambient central character,
by compatibility of the reducing objects, since the ambient fixed
center, or its inverse image under \(p_{D_0}\), maps through the Levi;
and dualization commutes with this finite-index induction.

Put \(\widetilde C=C\) on an inner form and \(\widetilde C=p_{D_0}^{-1}C\)
on a rigid inner twist, and let \(\widetilde C\) act on \(\mathfrak v\) by
conjugation through its projection to \(C\). This action descends along
\(\widetilde C\to B\). Indeed, in the first case the kernel \(T_d\) acts
trivially; in the second the kernel is connected, so it maps into the
torus \(T=C^\circ\), which centralizes \(T_d\). The image \(B'\) fixes
the differential of \(y\), a nonzero vector of \(\mathfrak v\), since every
element of \(C_M\) fixes \(y\). Hence every conjugate of \(B'\) fixes a
nonzero vector. For an elliptic \(a\in C\) take \(a\) itself in the first
case and any lift of \(a\) to \(\widetilde C\) in the second. Its image in
\(B\) fixes no nonzero vector of \(\mathfrak v\), so it fixes no coset in
\(B/B'\), and by the formula for the character of an induced
representation its trace on \({\rm Ind}_{B'}^B((\rho')^\vee)\) is zero.
This proves the
assertion on induction, also on components that do not meet the chosen
Levi. We now treat the sharp extension \eqref{pi:toral-euler-2}.

Use the lattice \(\Lambda=X_*(A_G)(\varpi)\) in the split center, with
character \(\omega\) prescribed by \(\theta\). Write \({\rm EP}_\omega\) for
Euler characteristic of smooth Ext on representations on which \(\Lambda\) acts
\emph{exactly} by \(\omega\). On simple
classes at \(\theta\) in one degree \(b\) the following is an identity of
bilinear forms, extended additively with a tempered second argument \(X'\):
\begin{equation}\label{pi:toral-euler-3}
{\rm EP}_\omega(X,X')=
\frac1{|\pi_0 C|}\sum_{\bar s\in\pi_0 C}
\det(1-s\mid\mathfrak v)\,D_b(X)(s^{-1}) D_b(X')(s).
\end{equation}
Here \(s\) is any lift. Indeed all weights on \(T\) are the same for the indicated representations, by \(T=Z^\circ T_d\). For tempered irreducible representations use the Ext
formula \eqref{pi:tempered-column-2}. The tangent in that formula is
\(\mathfrak t\). On tensor products of dual and direct representations of this weight
with its exterior powers, taking \(B\)-invariants amounts to averaging over
\(\pi_0 C\). Remove the common factor \((1+t)^{\dim\mathfrak z}\) of the Ext
polynomials by the factorization \eqref{pi:central-period-3} with fixed central character on the central lattice
\emph{before} evaluating at \(t=-1\). For a proper positive standard $i_Q(\tau\chi_y)$
the Ext groups into $X'$ vanish already before imposing the
central character \(\omega\) on \(\Lambda\). By derived second adjointness these are Ext groups
into $r_{\bar Q}X'$. If the real central exponent $y$ occurred in
$r_{\bar Q}X'$, then testing at $y/\|y\|$ in
\eqref{pi:positive-quotient-1} would give $m(X')\ge\|y\|>0$, whereas
$m(X')=0$ for a tempered $X'$.
Separating the central characters on the finitely many generalized
eigenspaces proves vanishing, hence also with central character \(\omega\) by
factorization. On such standard modules \(\Lambda\) acts by \(\omega\), since it
does on the inducing irreducible representation. This proves \eqref{pi:toral-euler-3} by
the change of basis. Classes of complexes will use the sum on cohomology.

If all these pairings vanish, then \(D_b(X)(a)=0\) at every elliptic \(a\).
Indeed take the virtual tempered combination with the same \(D_b\) in the
second argument. Use a complex realization and choose the lifts in a maximal
compact subgroup of \(C\) meeting each component. Equivalently, for a lift
whose component has order \(m\), its \(m\)-th power in \(T\) is invariant under
it. Multiply the lift by an invariant torus element cancelling the positive
absolute-value part of that power by an \(m\)-th root in the real positive
torus. Then its eigenvalues on every algebraic representation have modulus one. The
product in \eqref{pi:toral-euler-3} is the absolute square. The determinant on
the real cocharacter space is nonnegative, strictly positive on precisely the
elliptic components. The common torus character gives vanishing on every lift.

Here is the family calculation giving the zero pairings for the sharp
extension in \eqref{pi:toral-euler-2}. The source group of this operation
is a Levi form with at least one extra split central direction. Choose a valuation \(\nu\) of a rational
character, zero on \(\Lambda\) and nonzero on that split center, using the
rational isogeny on split valuations. Replace \(\eta\) by the family
\(\widetilde\eta=\eta\otimes k[z,z^{-1}]\) with action multiplied by
\(z^{\nu(g)}\). As a smooth module \emph{over \(k\)} it is finitely generated.
Indeed a central element acts as a nonzero scalar times \(z^m\) with \(m\ne0\).
Include all residue powers modulo \(|m|\) with a finite generating set and use
that element and its inverse. The family is compact by Bernstein noetherianity
and finite smooth homological dimension, as in the projection proof
(\S\ref{pi:open-projectives-s1}).

Its image \(H\) under \(v^*i_{c\sharp}^{\rm ren}\) is
compact too. Sharp is left adjoint to restriction with paired normalization,
and restriction preserves sums. Use compact stratum restriction as above.
Thus the
cohomology of \(H\) is bounded and finitely generated. On each cohomology
module \(\Lambda\) acts by \(\omega\), by the action of the lattice itself
(\S\ref{pi:central-period-s1}) and adjunction for sharp. No structure with higher coherences for the action of \(\Lambda\) on \(H\) is
required.

The cone of \(z-1\) on \(H\) is the fixed image of \(\eta\). It has bounded
finite-length cohomology at \(\theta\) by stratum scalars
(\S\ref{pi:one-leg-s3}) and compactness. For each \(H^j\) of the family, kernel
and cokernel of \(z-1\) therefore have finite length at \(\theta\), by the cone
sequence. On both, \(\Lambda\) acts by \(\omega\). Their pairings \({\rm EP}_\omega\) against any
tempered irreducible representation are equal by the exact sequence with two identical middle terms
\(H^j\). To justify finiteness for those terms, Ext into the
irreducible representation is finite in total by a finite resolution by finitely
generated projectives. The factorization with fixed central character used in
\eqref{pi:toral-euler-3} still applies to finitely generated modules on which
\(\Lambda\) acts by \(\omega\), by exactly the same finite-index restriction and lattice resolution.
Summing the cokernel minus kernel contributions with signs gives zero. This
proves \eqref{pi:toral-euler-2}.
\hfill\(\square\)

\subsubsection{Reduction to a common open}\label{pi:toral-euler-s3}

On a basic extension \(Y=v_!X\) the first assertion of \eqref{pi:toral-euler-1}
holds on \emph{all} components. It suffices to check standards. For a proper
positive standard $X$, the opposite Jacquet argument in
\S\ref{pi:toral-euler-s2} gives vanishing of
maps in all degrees to all tempered irreducible representations. Consequently
$Lv_!X=0$. Indeed this object corresponds by
Proposition~\ref{pi:open-projectives-result1} and the projection
counit to a bounded complex with finite-length tempered cohomology.
If nonzero it would have a nonzero map to a shifted tempered irreducible representation, given by a simple quotient of its last cohomology.
Adjunction rules this out. For
tempered irreducible representations the full answer is the dual enhancement concentrated in degree zero
by the central directions calculation (\S\ref{pi:open-matrices}) and the
invariant test \eqref{pi:open-projectives-2}. In particular no argument about
noncentral Weyl walls is needed for this torus case. The finite total dimension
for a simple quotient of a standard then follows by induction on the maximum
\eqref{pi:positive-quotient-1}, strictly smaller on the kernel
by \S\ref{pi:positive-quotient-s2}. Extension
and truncation give the assertion.

For arbitrary \(Y\) use the decomposition by strata with shriek
extensions, then truncation and composition series. This uses compact
restriction, the scalar calculation above and the finite support of a compact
object. We may thus prove the result for \(i_{c!}^{\rm ren}\eta\) by induction
from the more semistable strata. We may \emph{instead} prove it for
\(i_{c\sharp}^{\rm ren}\eta\) at any step. Indeed the natural arrow sharp to
shriek is the identity upon restriction to \(c\), and its cone is compact and
supported strictly further towards the basic, with the same scalar bound up to
powers. For the triangle and the two parabolics use \cite[Corollary
2.2.5(1),(5), pp. 13--14 and the triangle on p. 18]{piHHS}. One can see support
directly by testing sharp against direct images from strata outside the
generalizations of \(c\). The induction is well founded. In a fixed degree the
dominated Newton polygons have bounded slopes with bounded denominators in a
faithful representation, hence only finitely many Newton points, and the Newton
point and degree distinguish the classes. The right side in
\eqref{pi:toral-euler-1} vanishes for the shriek extension by disjointness and
for sharp by \eqref{pi:toral-euler-2}.

In the notation of the geometric setting \eqref{pi:one-leg-2} the two objects
are \(\mathsf E_{Q^\pm}v_{L!}\eta\) from a proper Newton Levi \(L\) with
opposite parabolics. Align the Levi semisimple parameter with \(\theta\), writing
\(K_L=K\cap\widehat L\) and \(V_L\) for the corresponding raising space. Let $y$ be the height cocharacter for one of the
parabolics and let $d$ be the corresponding height of the line
$\Delta$ of \eqref{pi:monodromy-open-1} in the Levi frame.
This is a single integer since the Levi central torus acts
trivially on the base, which has a unique closed orbit. For
the opposite parabolic the height is $-d$.

If $d\ne0$, use the extension with positive height. By the
filtered retract calculation of \S\ref{pi:filtered-induction-s3},
the term with $\Delta^n$ in the telescope has just one
graded piece, at height $nd$. Its arrow to the next term
preserves the increasing filtration and hence is zero on
totals. The telescope vanishes, proving the assertion on this
extension and thereby on the other by the inductive triangle.

If $d=0$, the same calculation with
\eqref{pi:filtered-induction-3} computes the telescope by
restricting the section to the Levi before applying
$\mathsf E_Q$. It vanishes if $Ke$ misses $V_L$. Indeed the
nonvanishing locus on the closed scalar fiber requires the
raising element in $Ke$ by \eqref{pi:monodromy-open-2} and
\eqref{pi:diagonal-frame-1}. In its absence a power of the
restricted section vanishes on each prescribed scalar thickening
by noetherianity. Otherwise choose $e\in V_L$ by conjugacy.
In this frame \(y\) centralizes the whole \(\Phi\), since \(K_e=C\).
Hence \(\Phi\) is a bounded Levi datum too. Its Levi orbit is open by taking
\(y\)-fixed parts of the surjective orbit differential. We have
\[
C_L=Z_C(y)\supset T,
\]
of finite index in \(C\). In particular the torus hypothesis is inherited.

\subsubsection{A trace on a single coset}\label{pi:toral-euler-s4}

In this last case take either of the two parabolics, now denoted \(Q\). By the
open comparison \eqref{pi:filtered-induction-1} with its intermediate Levi
proof (\S\ref{pi:chambers-s3}),
\[
L\mathsf E_Q v_{L!}\eta=\mathsf E_Q P_L\eta,
\qquad P_L=L_Lv_{L!}.
\]
This is the height-zero calculation just made, valid also for the
noncentral Newton degree of the input.
The projection counit (\S\ref{pi:open-projectives-s1}) identifies \(P_L\eta\)
with \(P_L(v_L^*P_L\eta)\) and the latter input is a bounded finite complex of
tempered constituents. Thus by triangles we may replace \(P_L\eta\) by
\(\mathcal H_R^L P_Lp_L\), where \(p_L\) is the generic member and
\(R\) an irreducible representation of \(B_L\), used as a dual enhancement, of
\emph{any} occurring weight. Here we
used the open action on the tempered list and the same counit. We prove that
\begin{equation}\label{pi:toral-euler-4}
\mathcal F^*(\mathsf E_Q\mathcal H_R^L P_Lp_L)
\ \text{is finite with zero trace at }a
\text{ in each degree}.
\end{equation}

Put \(I=\mathsf E_Q P_Lp_L=P_G i_Q p_L\) by the basic comparison on the trivial class. The
framed groups of \(I\) are finite by the basic case. Put \(D'={\rm Ind}_{C_L}^C
R,\ A_0=k^{C/C_L}\) with left translation and \(m:D'\otimes A_0\to D'\)
multiplication by coordinates. The comparison for \(A_0\) on \(I\) has only
height zero, since \(T\) acts trivially on the cosets. Insert the
\(C_L\)-invariant vector \({\bf1}_{C_L}\) on the Levi side, giving
\(b:I\to\mathcal H_{A_0}I\). Take
\[
u=\mathcal H_m\,\mathcal H_{D'}(b)
\quad\text{on }\mathcal H_{D'}I.
\]
We use the two cumulative cuts (\S\ref{pi:open-matrices-s1}) to lift this arrow
to the finite height filtration. The proof there up to and including the lift
of multiplication uses only that the inner coefficient has height zero and the
inserted vector is a Levi map. In detail the intermediate height on the double
modification contributes only at zero after compressing to \(A_0\), on each
final cut. Thus the inner comparison can be inverted on those cuts, the Levi
vector inserted there, and the final projector and \(m\) applied by the
single-filtration lifting of bundle maps. On final graded objects the result is
the Levi projection onto \(R\) at \(C_L\), grouped by height. This uses neither
normality of \(C_L\) nor permutation operators from intertwiners.

Replace the lift by the polynomial idempotent equal to zero modulo \(X^n\) and
one modulo \((X-1)^n\) for \(n\) larger than the filtration length, as in the
filtration ideal calculation (\S\ref{pi:filtered-induction-s3}). Its filtered
image has just one nonzero grade, since \(R\) has one central Levi weight.
Hence its total is the input in \eqref{pi:toral-euler-4}. In particular its
framed groups are summands of \(D'\otimes\mathcal F^*(I)\). In this last space
the action of \(u\) is
\[
\sum_{x\in C/C_L}{\rm pr}_{D'_x}\otimes b_x
\]
where the \(b_x\) are the components of the framed map for \(b\). This follows
by the tensor identity, including its naturality for \(m\). Every polynomial in
\(u\) preserves the indicated coset blocks. An elliptic \(a\) has no fixed
coset: otherwise a conjugate centralizes \(y\), whose projection in \(\mathfrak
v\) is nonzero since the Levi is proper. Therefore the trace of \(a\) times the
polynomial projector is zero in every degree. This proves
\eqref{pi:toral-euler-4}. It also completes the induction for
\eqref{pi:toral-euler-1} by additivity of the alternating framed character.
\hfill\(\square\)
\space
\subsection{Independence of the coefficient prime}\label{pi:coefficients}\label{pi:prime}

The construction of Part~I uses \(\ell\)-adic sheaves for a chosen prime
\(\ell\ne p\). We show that the resulting enhancements, and hence the regular and
the local arithmetic kernels, do not depend on \(\ell\)
(Theorem~\ref{pi:coefficients-result1}). The proof compares alternating
traces of Hecke operators before any localization, through a motivic
coefficient category common to all \(\ell\), and then separates the enhancements inside a packet by the Euler trace of \S\ref{pi:toral-euler}.

Fix the complex smooth theory, positive square root, reciprocity, compatible
tame coordinates, Whittaker datum and the identification of every form being
tested. We use the relative realization of Hamann--Hansen--Scholze, notation on
p. 8~\cite{piHHS} for the action on the bundle category, as in the construction
on ordered legs (\S\ref{pi:filtered-induction-s2}). For each \(\ell\ne p\)
choose an identification of the algebraically closed characteristic-zero
coefficient field with \(\mathbb C\), transporting the fixed conventions.

\begin{theorem}\label{pi:coefficients-result1}
For any connected reductive group over a local function field the assignment
\begin{equation}\label{pi:coefficients-1}
(\Phi,b,\lambda)\longmapsto
\pi_{\Phi,b,\lambda}
\end{equation}
is the same for all these realizations, including \(\ell=2\) if \(p\ne2\). This
holds for the full inverse as well, and for the rigid enhancements at any fixed
rigidification. The corresponding regular and local arithmetic kernels agree up to
isomorphism as smooth objects with their enhancement actions. This includes the
central and level operations in the product rule (\S\ref{pi:local-product}) up
to the choices specified there.
\end{theorem}

There are two separate issues. One is the range of primes in the construction.
The other is comparing enhancements inside a packet. We take a common trace
\emph{before applying any open localization}. A virtual operation suffices,
even at a singular tempered induction with nonabelian component group.

The range used for the arithmetic detection is established in
\S\ref{pi:coefficients-s1}. We now compare the individual enhancements.

\subsubsection{A common trace}\label{pi:coefficients-s2}

Write \(v_b,v_c\) for any two basic immersions. Use a complex admissible smooth
representation \(X\) of \(G_b(F)\), a pro-\(p\) compact open \(U\subset
G_c(F)\), a finite ambient dual representation \(V\), and an endomorphism \(a\)
specified by a polynomial matrix in finitely many entries of the universal
tuple, equivariant in the framed presentation. Use the same polynomial and a
common discretization. If an entry is only specified on a framed component,
lift it on the needed tuple by exact invariants as in the polynomial
calculation (\S\ref{pi:filtered-induction-s2}), and keep this lift when making
the comparison. For \(h\) in the complex \(U\)-Hecke algebra, the number
\begin{equation}\label{pi:coefficients-2}
\sum_i(-1)^i{\rm Tr}\left(h\,a\ ;\
H^i(v_c^* T_V v_{b!}X)^U\right)
\end{equation}
is common to all realizations. The spaces in \eqref{pi:coefficients-2} are
finite dimensional and vanish outside a finite interval for a fixed test. The
statement also holds for finite direct sums, composites, and endomorphisms made
with fixed smooth equivariance maps and group isomorphisms respecting the
chosen data. In this last case take an endomorphism of the level being
tested itself.

\emph{The common coefficients.} Put \(A=\mathbb Z[1/p]\), \(k=\overline{\mathbb
F}_q\), \(\mathcal R=D_{\rm mot}(k)\), and let \(\mathcal T=D_{\rm
MT}(k)=D_{\rm qc}(MG_k)\) be the subcategory of mixed Tate constants. Choose
the point of \(MG_k\) over \(A\) given by \(k^\times\simeq\mathbb Q/A\), and
the compatible point over it for a divisor from the uniformizer and roots, as
in \cite[\S4.1, pp. 15--16]{iiaMS}. Use coefficients
\[
\mathcal D=\mathcal R\otimes_{\mathcal T}D(\mathbb C).
\]
The right arrow from \(\mathcal T\) here means the point followed by extension of scalars. The unit of \(\mathcal D\) has endomorphism ring
\(\mathbb C\) in degree zero. Indeed the inclusion of mixed Tate constants has
a colimit-preserving right adjoint since the Tate generators are compact in the
ambient category. The right adjoint is \(\mathcal T\)-linear by the projection
formula on invertible twists and generation. Base change preserves this
adjunction and its invertible unit. Hence \(D(\mathbb C)\to\mathcal D\) is
fully faithful. Compact coefficient generators are dualizable before this
change by \cite[Theorem 3.1(iii)--(iv) and the prim identification following
it]{iiaMS} for the trivial group. After the change the free images are still
compact generators and dualizable. Indeed the chosen point over \(A\) is
affine, being the trivialization of the gerbe of an affine group, followed on
the source by an affine scalar change. Base change is formation of modules over
the corresponding algebra. The same compact generation argument applies on
bundles.

For every \(\ell\) the étale realization followed by the chosen field
identification factors through this same \(\mathcal D\). The
\emph{commutative square over \(\mathbb Z_\ell\)} in
\cite[proof of Lemma~B.10, p.~65]{iiaLH} identifies the pullback on mixed
Tate coefficients with the point just chosen. We verify this square for
every \(\ell\ne p\). By the description of \(MG_k\) in
\cite[p.~13]{iiaMS}, one must identify the invertible module and its
compatible reductions against \(\mu_n(k)\) for \(n\) prime to \(p\). Over
\(\mathbb Z_\ell\) it suffices to do this for the powers of \(\ell\), since
the factor of \(n\) prime to \(\ell\) is a unit. The chosen
identification of the prime-to-\(p\) roots of unity supplies generators
\(\zeta_{\ell^n}\) with \(\zeta_{\ell^{n+1}}^\ell=\zeta_{\ell^n}\). Under
realization the Tate line modulo \(\ell^n\) is \(\mu_{\ell^n}\), with exactly
this trivialization, and tensor powers and duals give the prescribed
compatible point on the Tate twists at every finite level. Taking the
limit gives the square over \(\mathbb Z_\ell\), and the chosen roots of the
uniformizer give the compatible point on the divisor. In particular this
works for \(\ell=2\) when \(p\ne2\). The restriction
\cite[\S6.1, footnote~11]{iiaLH} concerns the global stack of local
systems, which does not enter this square. We tensor the whole sheaf theory
in this way. The basic categories are the smooth categories with the changed
constants by \cite[Theorem 3.1(ii)]{iiaMS}. A complex smooth \(X\) is
introduced \emph{now}, by extension along \(D(\mathbb C)\to\mathcal D\). It
specializes to that same complex smooth representation for every realization.
No integrality assumption on its unramified characters is needed.

\emph{The maps.} By \cite[Theorems 4.2, 5.7 and pp.~24--25]{iiaMS}
Hecke operations before realization take values in the external divisor
categories, with evaluation at the chosen point and independent Weil actions on the legs. The
discretized Weil subgroup of \cite[\S4.1]{iiaMS} acts by fixed lifts, including wild inertia
and Frobenius. After relative realization the very same fiber and Weil actions give
the tuple operations, by \cite[Lemma~B.10]{iiaLH} and the construction of the action. The
square root untwists the Tate grading on simple roots in the pinned convention.
Concretely on a highest weight \(\nu\) give its weight \(\mu\) the relative
Tate exponent \(\langle\mu-\nu,\rho^\vee\rangle\), where \(2\rho^\vee\) is the
sum of positive coroots on the dual side. The missing scalar on the highest
line uses \(\langle\nu,\rho^\vee\rangle\) with the chosen square root. This is
the same at every prime. One may sum over pinned translates and take individual
summands at the geometric point. Arbitrary constant intertwiners are available
there. Equivalently, decompose a map by differences of the two Tate gradings,
shift by a scalar Tate line on each homogeneous part and take all pinned
translates, then use the trivialization and identity translate. Each
homogeneous part still intertwines the root maps, whose degrees agree on the
two sides. Tensor products of matrix coefficients and duals with the creation
and contraction maps now give \(a\), exactly as on the ordered legs. This
construction uses the relative action.

\emph{Taking the trace.} Put \(C_U={\rm c\!-\!Ind}_U^{G_c(F)}{\bf1}\),
\(L=T_{V^\vee}v_{c!}C_U\). The operation at level \(U\) is the internal Hom
from \(L\) to \(v_{b!}X\), by adjunction and rigidity. The source \(L\) is
compact by the cited compactness criterion and the colimit-preserving Hecke
adjoint. By Bernstein--Zelevinsky duality and the projection formula the level
object is
\begin{equation}\label{pi:coefficients-3}
\underline{\rm RHom}(L,v_{b!}X)
=\pi_{b!}(v_b^*D_{\rm BZ}L\otimes X),
\end{equation}
where \(\pi_b\) maps the classifying stack to the point. For the coefficient
change in \eqref{pi:coefficients-3}, first take free images of the original
compact generators. Internal Hom from such an original compact commutes with
sums by testing against compact coefficient generators, whose tensors with the
compact are compact. It is linear over coefficients by the projection formula
on dualizable generators. Thus \cite[Theorem 3.1(iv)]{iiaMS} extends to free
modules, then by colimits to the second variable and by finite cones and
retracts in the first. The same argument applies after each realization. It
gives compatibility on the maps as well.

The restriction \(v_b^*D_{\rm BZ}L\) is compact. It lies in the thick closure
of compact inductions from pro-\(p\) opens \(U'\) with compact coefficient
\(M\), by \cite[Theorem~3.1(iii)]{iiaMS} and the preceding change of
coefficients. On such an induction the right side of
\eqref{pi:coefficients-3} is \(M\otimes X^{U'}\) by smooth homology and
averaging, with the fixed measure convention. This is dualizable since \(X\) is
admissible. It commutes with every coefficient change in question. Both
properties persist through the thick closure. We have therefore produced a
dualizable object with the stipulated endomorphism over \(\mathcal D\). Its
categorical trace in \(\mathbb C\) specializes to \eqref{pi:coefficients-2} by
symmetric monoidality. The Hecke algebra maps come from the compact
induction. For group isomorphisms use the pullbacks of the same bundle and
modification diagrams and the given smooth maps. This proves the trace
assertion. We apply duality after the common scalar change.

\subsubsection{Projectors and virtual lifts}\label{pi:primary-projection-s4}

Use $K=Z_{\widehat G}(\theta)$ and the raising space $V$ of
\eqref{pi:diagonal-frame-1}. For a finite $K$-module $W$ we
can realize $T_W$ by a polynomial matrix specifying the desired
summand just at the closed tuple. Let
\(A\) be an ambient representation containing the desired \(K\)-module on restriction. A
\(K\)-equivariant projector there extends on the closed orbit \(\widehat G/K\) and lifts
to an equivariant polynomial matrix \(p\) by exact invariants. Its
characteristic polynomial over the scalar completion has two coprime blocks
lifting the roots zero and one (discard empty blocks). Use the projector to the
one block by Bézout and Cayley--Hamilton. On scalar-bounded inputs this is just
the generalized one part. In the completed chart let \(q\) denote the constant
projector with that value at the closed tuple and \(p_1\) the lifted projector.
The comparison
\[
p_1q+(1-p_1)(1-q)
\]
is an isomorphism: its determinant is invariant, equal to one at the closed
tuple, hence a unit over the complete scalar base. It intertwines the
projectors. All matrices act at the prescribed scalar bound by polynomial lifts. In particular this proof uses no generalized projector on a
universal family away from that point.

At a bounded completion write $K=Z_{\widehat G}(\theta)$,
$C=Z_{\widehat G}(\Phi)$ and $B=C/C_d$. Every class of $R(B)$ of a given
central weight lifts to a class of $R(K)$ of that weight whose
restriction to $C$ is its inflation. The reason is that the origin and
the raising element $e$ are joined by the line of the points $te$, which
$C$ fixes pointwise.

Indeed \(Ke=K/C\) is open in \(V\), by boundedness and
Lemma~\ref{pi:unique-open}. Start with a representation \(U\) of
\(B\). On this orbit take the homogeneous bundle with fiber \(U\) at
\(e\), inflated to \(C\), and extend it to a \(K\)-equivariant coherent
sheaf \(\mathcal E\) on \(V\): push it forward along the open immersion,
take finitely many sections generating it over the quasi-compact orbit,
and take the submodule generated by their finite-dimensional \(K\)-span.
The prescribed central weight is unchanged, since \(Z\) acts trivially on
\(V\). For the inclusion \(i_0\) of the origin put
\[
  W=\sum_j(-1)^j[H^j(Li_0^*\mathcal E)]\quad\text{in }R(K).
\]
This is a finite sum. In fact \(\mathcal E\) has a bounded resolution by
equivariant vector bundles: surject onto it from a free module on a
finite-dimensional \(K\)-space of generators and repeat on the kernels;
after at most \(\dim V\) steps the remaining syzygy is projective over the
polynomial ring, by its global dimension. All terms can be taken in the
prescribed central weight.

Restrict this resolution term by term to the affine line along
\(t\mapsto te\), now with \(C\)-equivariance. Each term has constant
fiber class in \(R(C)\): the action on the base is trivial, and by
reductivity each isotypic multiplicity module is a direct summand,
finite projective over \(k[t]\), hence of constant rank; only finitely
many types occur, by taking a finite \(C\)-span of generators. The
alternating class at \(t=0\) is \({\rm Res}^K_CW\). At \(t=1\) it is the
inflation of \(U\), because \(\mathcal E\) is locally free near \(e\).
Hence these classes agree. The alternating class is constant along the
line even where the individual Tor groups jump. Taking differences
proves the assertion for virtual classes, including the case \(V=0\).

\subsubsection{Separating the tempered enhancements}\label{pi:coefficients-s3}

Take a bounded \(\Phi\), its semisimple parameter \(\theta\), \(K=Z_{\widehat G}(\theta)\),
\(C=Z_{\widehat G}(\Phi)\), \(B=C/(C\cap \widehat G_{\rm der})^\circ\). For any finite length \(X\)
of semisimple parameter \(\theta\), the Euler class of
\begin{equation}\label{pi:coefficients-4}
v_c^*T_Wv_{b!}X
\end{equation}
is independent of the prime for every virtual algebraic representation \(W\) of \(K\). For
a representation \(W\), choose the projection at the closed tuple and its polynomial
realization as a projector onto a generalized eigenspace (\S\ref{pi:primary-projection-s4}). The full
ambient finite-dimensional representation on this input has bounded finite-length basic cohomology
by compactness, the scalar comparison and finite fibers
(\S\ref{pi:finite-fibres}). Its polynomial endomorphism has only generalized
eigenvalues zero and one by the characteristic polynomial at that scalar point
and the scalar bound. A single polynomial is one on the one block and zero on
the zero block at \emph{both} primes being compared, by taking a sufficiently
large exponent for these two finite tests. It is the projector onto the generalized
eigenspace of eigenvalue one at both, by the cited realization. Apply \eqref{pi:coefficients-2} with this
polynomial and arbitrary \(h\) at every \(U\). These alternating traces
determine a finite-length class. Indeed take a level meeting every irreducible representation in
the two finite lists, then use the distinct finite-dimensional simple modules
of its Hecke algebra. Their characters are independent by the semisimple
quotient of its image on their sum. Additivity gives \eqref{pi:coefficients-4}
for virtual \(W\).

Let \(p_\theta\) be the generic tempered member. It is common by the
forward theorem on semisimple parameters and generic uniqueness
(\S\ref{pi:weights-and-seeds-s4}). Here the common semisimple assignment
is \cite[Theorem~1.1 and Corollary~6.3]{iiaMS}; together with the fixed
complex Whittaker datum it identifies \(p_\theta\) without comparing any
enhancements. The range of the preceding local construction at each
prime, including \(\ell=2\ne p\), is the separate argument of
\S\ref{pi:coefficients-s1}. Let \(\operatorname{pr}_{\rm temp}\) retain
just the tempered terms in the \emph{standard basis of smooth classes}, without
replacing them by their enhancements. This linear map uses only complex
normalized induction, temperedness and the positive quotient
(\S\ref{pi:positive-quotient}). In particular it is common without knowing a
single enhancement. We now need only the elliptic values of this projection in the
case of a toral connected centralizer. Here is why they suffice.

For a fixed $c$, let $P_\ell$ take each irreducible dual enhancement
$U$ of weight $-c$ to the class of its tempered member. Give
the two complexified spaces the Hermitian metrics with simple
bases orthonormal. The $P_\ell$ are isometries onto the same
space by Theorem~\ref{pi:bounded-translation} and uniqueness of
bounded completion. We prove their equality by induction on
absolute semisimple rank, treating all fields and forms at once.
Empty weight spaces require no comparison.

Suppose first $C^\circ$ is a torus. Denote by $E$ the subspace
of virtual characters of dual enhancements supported on the elliptic components
of \eqref{pi:toral-euler-1}. In the given metric restriction to
these components and extension by zero is orthogonal projection
$\operatorname{pr}_E$. Indeed integrate over a compact form,
using that a homogeneous character varies on the connected
torus only by the common central character. For $U$ choose any
virtual lift $W$ as above. The preceding trace gives a
\emph{common} tempered class $A(U)$ for the chosen lift, and
\begin{equation}\label{pi:coefficients-5}
 \begin{split}
 A(U)&=\operatorname{pr}_{\rm temp}
          [v_c^*T_Wv_{0!}p_\theta]_{\rm Euler},\\
 \operatorname{pr}_E P_\ell^{-1} A(U)&=\operatorname{pr}_E U .
 \end{split}
\end{equation}
The second equality is precisely the toral trace
\eqref{pi:toral-euler-1} applied to the trivial dual enhancement. No
projection on the nontempered \emph{composition factors} would
justify it. Extend the choices linearly.

For general $C^\circ$ let $E=0$ if it has roots. We claim in
both cases that $E^\perp$ is spanned by the characters induced
from proper parameter Levis $L$, using the image $B'$ of $B_L$
in $B$. Each such induction is supported on components meeting
$Z_C(y)$ for a defining cocharacter $y$ noncentral in $\widehat G$.
When $C^\circ$ is toral these components cannot be elliptic.
Conversely take a character orthogonal to all the inductions.
By Frobenius reciprocity it vanishes on all these images. All
irreducibles of $B'$ of the required weight are allowed by the
central lift in \S\ref{pi:chambers-s3}. A nonelliptic component
in the toral case fixes a nonzero integral direction in
$(C\cap \widehat G_{\rm der})^\circ$. If $C^\circ$ has roots, in
\emph{every} component choose a representative preserving a
Borel pair of $C^\circ$. It fixes the nonzero sum of positive
coroots. In either case centralizing that direction in $\widehat G$ gives
a proper parameter Levi, by the dominant position argument of
Lemma~\ref{pi:weight}. One representative tests the whole
component since $C^\circ=Z^\circ C_d$. This proves the claim.

On each of these induced representations \eqref{pi:chambers-4} identifies
$P_\ell$ with unitary induction of the lower-rank classes.
Thus the restrictions of $P_\ell$ to $E^\perp$ agree. The image
of $E$ is now a common orthogonal complement. In the toral case
project $A(U)$ onto this complement for $U\in E$. By
\eqref{pi:coefficients-5} the result is $P_\ell U$ for every
$\ell$. This proves equality also on $E$, including the rank-zero
case where there is no proper induction.

\subsubsection{General parameters and the arithmetic kernel}\label{pi:coefficients-s4}

Apply the bounded result on the polar Levi and take its prescribed
central twist, normalized induction and simple head. The polar identification
(\S\ref{pi:ordinary-kernel}) uses exactly these operations and the same map of
centralizers. It also covers the case of the whole Levi. For a rigid enhancement use
the torus-center correction (\S\ref{pi:rigid-weights}) and a suitable
enlargement (\S\ref{pi:rigid-kernels-s1}) chosen once in the complex theory.
Its lifting of semisimple parameters and its relevance tests are common. The transported enhancement upstairs is common by \eqref{pi:coefficients-1}, and the restriction and
central-character comparison on the chosen rigidification are smooth complex
operations. This proves the full assertion on enhancements, hence on inverses by
bijectivity. Peter--Weyl gives the regular kernel with both actions.

For the local arithmetic kernel use the right filtered intersection rule
(\S\ref{pi:arthur-fibre}) in the complex coefficient varieties. Its strata,
input local systems and ordered pair of nilpotents are the same by
\eqref{pi:coefficients-1}. A further commuting logarithm restricts this same action
to its stabilizer. On each row level change is inclusion
of fixed vectors or normalized averaging in the same smooth
representation. A central sector is taken by the same character
projector after the common scalar correction. These operations
therefore agree on the kernels with complex coefficients without choosing bases
in their multiplicity spaces. The separate comparison with
geometric arrows is proved in \S\ref{pi:evaluation}.
\hfill\(\square\)
\space
\subsection{Uniqueness of the simultaneous actions}\label{pi:transport}

We complete the construction of \S\ref{pi:simultaneous}: a change of
alignment of the parameter is implemented on the reference space, with
an explicit commutation character, and the whole simultaneous system is
unique up to isomorphism, in particular independent of the coefficient
prime (Proposition~\ref{pi:transport-prop}).

Fix the reference group \(P\), the basic object \(b_P\) with its frame, the
reference parameter and all alignments of the simultaneous construction
(\S\ref{pi:simultaneous}).

\begin{proposition}[Simultaneous transport]\label{pi:transport-prop}
\begin{enumerate}[(i)]
\item Changes
of parameter alignment by conjugation have operators on the reference space,
projective until the central lifts are specified. The commutation factor with
the smooth reference action is the \emph{inverse} of the character given by the
connecting cocycle \(g^{-1}{}^{\Phi(w)}g\) at the smooth abelianization.
\item With
the reference data fixed the simultaneous regular and arithmetic systems are
independent up to isomorphism of the working coefficient prime and of the normalizations of the Whittaker functionals on the quasi-split form
chosen for the maps of \S\ref{pi:kernel-maps}. The isomorphism intertwines the operators in
\eqref{pi:simultaneous-1} of the simultaneous result (\S\ref{pi:simultaneous})
at once, not only their individual pairs.
\end{enumerate}
\end{proposition}

The proposition concerns the simultaneous regular kernels and,
separately, the local arithmetic kernels obtained from the regular
systems by \eqref{pi:kernel-maps-5}. The comparison of the spaces of maps in
\S\ref{pi:evaluation} uses chosen identifications of the objects, as in
Theorem~\ref{pi:matrices}. The proof of (ii) compares the whole system
over the orbits before the joint fiber is applied.

We first compute the sign from a torus diagram. Then we use only cyclic cuts to
check uniqueness. Existence of the multiplication is already proved by the
geometric maps, so no additional factor with a prescribed inverse commutator is
required.

\subsubsection{A sign from two factorizations of a torus map}\label{pi:transport-s1}

Take an exact sequence of tori
\[
1\longrightarrow N\xrightarrow{i}T
\xrightarrow{\delta}D\longrightarrow1 .
\]
For \(a\in D(F)\) put \(d_a=\delta^{-1}(a)\), a right \(N\)-torsor. Let
\(t\in\widehat T\) with \(z=\widehat i(t)\) fixed by the Weil action. Write
\[
t/{}^w t=\widehat\delta(d(w)),\qquad y=\chi_{[d]}:D(F)\to\mathbb C^\times
\]
using the torus parameter convention of the regular kernel. Then, viewing
\(d_a\) as a basic weight,
\begin{equation}\label{pi:transport-1}
d_a(z)=y(a)^{-1}.
\end{equation}

Use the basic maps for the tori \(T\times N,T,D\), with basic objects
\((1,d_a),1,1\), where \(1\) denotes the trivial torsor. Put \(m(h,n)=h i(n)\)
and \(r(h,n)=h\). Identify the push by \(m\) with the trivial \(T\)-torsor by
multiplication of the lift with the first coordinate, and use the standard
identification for \(r\). Thus \(\delta m=\delta r\) on groups, but the first
identification on the trivial \(D\)-torsor differs by \(a\). Take first the
trivial parameter on \(D\), next the cocycle \(d\), and indicate the second
calculation by primes. For the maps between the underlying lines, composition
with \(\beta_\delta\) in the basic proposition (\S\ref{pi:kernel-maps}) gives
\[
\beta_m=\beta_r,\qquad
\beta'_m=y(a)\beta'_r .
\]
Indeed changing the output identification acts by the target smooth
representation. The pullbacks of the two parameters to \(T\) are related by
conjugation by \(t\). On \(T\times N\) the conjugators are \((t,z)\) for \(m\)
and \((t,1)\) for \(r\), with exactly the same two endpoint parameters. Their
actions differ by the positive central loop \(d_a(z)\) on the second factor.
Commuting the two squares of \eqref{pi:kernel-maps-1} of the basic proposition
with these parameter transports now gives \(y(a)d_a(z)=1\). This proves
\eqref{pi:transport-1} for arbitrary \(D\), without reducing to induced tori or
choosing a geometric representative for a coinvariant weight. The torus input
here is its smooth character and the action of the enhancement group at its basic
weight. Neither requires \eqref{pi:transport-1}.

\subsubsection{A group acting on the regular systems}\label{pi:transport-s2}

Use \(\theta_P\) for the reference semisimple parameter, \(K_P\) for its dual centralizer,
\(D_P=P/P_{\rm der}\), \(E_P=Z((\widehat P)_{\rm der})\), where \((\widehat P)_{\rm der}\)
is the derived subgroup of the dual group \(\widehat P\) (not the dual of
\(P_{\rm der}\), which is adjoint). Thus \((\widehat P)_{\rm der}\) is
simply connected, since \(Z(P)\) is a torus, \(E_P\subset\widehat D_P=Z(\widehat P)\), and \((\widehat P)_{\rm der}/E_P\) is the
common adjoint dual. Let \(\bar K\) be the centralizer of the projected
semisimple parameter there. For \(\bar g\in\bar K\) lift to \(g\in (\widehat P)_{\rm der}\) and put
\[
d_g(w)=g^{-1}{}^{\theta_P(w)}g\in E_P,\qquad
y_g=\chi_{[d_g]}\text{ on }D_P(F).
\]
Here the action is twisted conjugation, including the diagram action. The
discrepancy is a cocycle, products of lifts multiply the cocycles and changing
a lift changes it by a coboundary. The image \(Y\) is finite. Indeed for any
\(w\) the discrepancy in \(E_P\) is constant on a connected component of the
preimage of \(\bar K\), of which there are finitely many.

Use surjections \(\delta:T\to D_P\) of tori whose kernel \(N\) is a torus, and put
\(H_T=P\times_{D_P} T\), \(t_T:H_T\to P\). Use any basic object lifting \(b_P\)
with fixed identification. Such a lift exists by surjectivity on geometric
cocharacters and then coinvariants, since both derived groups are simply
connected. Denote the centralizer of the pulled semisimple parameter by \(K_T\). In
\[
\widehat H_T=(\widehat P\times\widehat T)/\widehat D_P,
\qquad a\longmapsto(a,\widehat\delta(a)^{-1})
\]
every element of \(K_T\) over \(\bar g\) is \([g,t]\), with
\begin{equation}\label{pi:transport-2}
t/{}^w t=\widehat\delta(d_g(w)).
\end{equation}
It exists precisely when \(y_g\) kills \(\delta T(F)\). Two choices for fixed
\(g\) differ by the fixed dual center, acting by the given weight. If
\(y_g=1\), absorb a coboundary in \(\widehat D_P\) into \(g\) to see that the
element is the image of \(K_P\) times a fixed central element. Conjugation by
\([g,t]\) preserves the image of \(K_P\) since \(g\theta_P g^{-1}\) and
\(\theta_P\) differ centrally.

For this paragraph and the next sections work on the whole operator space \(V\)
of \(\theta_P\). At \(w_0\in V\) write \(\mathscr V(w_0)\) for the regular
kernel on \(P\) at this point, extended along the retraction of \S\ref{pi:orbits}. We apply
\eqref{pi:kernel-maps-5} to the positive enhancement spaces of this system,
retaining the smooth multiplicities (\S\ref{pi:kernel-maps-s3}). It carries \(P_{b_P}(F)\) on each fiber and \(K_P\) acting between fibers.
Write \(\Pi(p)\) also for these smooth actions. The maps of that result for
\(t_T\) identify the systems of regular kernels on \(H_T\) at every point with \(\mathscr
V\). They therefore transport the entire \(K_T\)-action to maps
\[
R_T(u):\mathscr V(w_0)\longrightarrow \mathscr V(\bar g w_0),
\qquad u=[g,t]\in K_T .
\]
They agree with the \(K_P\)-action on its image, commute with the smooth
restriction to the lifted \(H_T\), and are multiplicative on all successive
arrows. Formula \eqref{pi:transport-1} implies
\begin{equation}\label{pi:transport-3}
R_T(u)\Pi(p)=y_g(\bar p)^{-1}\,\Pi(p)R_T(u),
\qquad p\in P_{b_P}(F),
\end{equation}
with \(\bar p\) its abelianization.

Here are the details for an arrow that moves the point. In the inner
group itself the torsor of lifts of \(p\) to \(H_T\) is exactly \(d_{\bar p}\) for
\(\delta\). It acts by the central subgroup \(N\) in \(H_T\). On \(H_T\times
N\) take again multiplication and projection. Their composites to \(P\) agree,
and the lift torsor times the old basic object is identified with it by the
lifted automorphisms, with image \(p\) on \(b_P\). The dual arrows for
multiplication and projection are \((u,\widehat i(t))\) and \((u,1)\), since
the extra coordinate is restriction to \(N\). Both act between the same two
points of \(V\). Apply the two squares of the basic maps on systems, as for
\eqref{pi:transport-1}. In the reference coordinates the multiplication
comparison differs from the projection comparison by \(\Pi(p)\) at each
endpoint. The two dual arrows before transport differ by \(d_{\bar p}(\widehat
i(t))\), since the second coordinate is a central loop. Thus
\(R_T(u)\Pi(p)=d_{\bar p}(\widehat i(t))\Pi(p)R_T(u)\), which gives
\eqref{pi:transport-3}. The two individual L-parameters on \(P\) need not be
equal.

\subsubsection{Tori with prescribed image}\label{pi:transport-s3}

We give the construction also for a product of cyclic conditions. For any
subgroup \(Y'\le Y\) there is such a \(T\) with
\begin{equation}\label{pi:transport-4}
\delta T(F)=\bigcap_{y\in Y'}\ker y .
\end{equation}
Use a finite Galois quotient \(\Gamma\) splitting \(D_P\) and carrying the finite
cocycles of the chosen generators. The latter exist already in \(E_P\) and factor
through a finite quotient, since finite Weil quotients extend to the Galois
group. Embed \(\widehat D_P\) into a product \(U\) of regular permutation tori by
a lattice surjection, with quotient \(B\). By Shapiro \(H^1(\Gamma,U)=0\), so
the boundary from \(B^\Gamma\) realizes all the chosen classes. It kills the
identity component by surjectivity on invariant Lie algebras.

For one fixed point of \(B^\Gamma\) lifting a generator write it as \(\exp(2\pi
i\lambda)\) and subtract the average of \(\lambda\), changing only the
connected fixed component. Put \(n=|\Gamma|\). On the augmentation lattice of
the kernel \(A_0\) of product on the regular permutation torus the rule
\[
\sum a_\gamma e_\gamma
\longmapsto -\sum a_\gamma\gamma\lambda
\]
is integral since \(\gamma\lambda-\lambda\) is integral. It is equivariant, and
sends \(n^{-1}\sum e_\gamma-e_1\) to \(\lambda\) after scalar extension. Thus
the fixed \(\mu_n\) in \(A_0\) maps onto the cyclic group of the desired
component. With \(l\) generators multiply the maps and take \(\widehat
T=U\times_B A_0^l\). Then \(\widehat T/\widehat D_P=A_0^l\) and the image of the
boundary on fixed points is exactly \(Y'\) in \(H^1(W_F,\widehat D_P)\). This
proves the claimed annihilator via torus reciprocity. The point image is open
by smoothness, and characters separate the discrete quotient by divisibility of
\(\mathbb C^\times\). This proves \eqref{pi:transport-4}.

\subsubsection{Uniqueness}\label{pi:transport-s4}

Take \(U_0\to D_P\) as in \eqref{pi:transport-4} for \(Y\) itself, using \(U_0\)
now for a torus over \(F\). Fix the lifted basic object. In a comparison of two
systems with the same reference data, identify their families of regular kernels on \(P\)
first, with both actions. This can be done separately at one point of each
\(K_P\)-orbit by independence of the individual enhancements
(\S\ref{pi:coefficients}), then equivariantly on the orbit since the stabilizer
action is the same. Use the same lifted basic objects for the two systems. We
claim the identifications can be chosen to intertwine \(R_{U_0}\) as well.

Use as indices the \(K_P\)-orbits together with one positive enhancement on each, transported throughout that orbit. At a point the
decomposition consists of pairwise distinct smooth and pairwise distinct dual
simples, paired once. For \(u\in K_{U_0}\), \eqref{pi:transport-3} and
conjugation on the image of \(K_P\) transport a summand to a single summand. In
fact \eqref{pi:transport-3} twists the smooth action by a fixed character and
the dual action transports by conjugation. Hence two choices of \(R_{U_0}(u)\)
differ by a scalar on each such summand, by Schur's lemma. The permutation of
summands is the same in both. The ratios are multiplicative along paths and
equal one on \(K_P\)-arrows and on the fixed center by construction.

We check a loop on an index. Compose with a \(K_P\)-transport so that \(u\)
fixes its point \(w_0\) and its summand \(V_\eta\otimes M_\eta\). Let \(y=y_g\)
and choose \(T_y\to D_P\) as in \eqref{pi:transport-4} for \(\langle y\rangle\).
Use the same lift \(g\) in \eqref{pi:transport-2} to choose \(u_y\in K_{T_y}\).
The two operators can be compared on the common group for \(U_0\times_{D_P} T_y\),
with basic object the fiber product over \(b_P\). Indeed the dual actions of
the two groups map to this one, and their images there differ only by a fixed
central element, since they have the same adjoint image. By composition of the
basic maps to \(P\) the comparisons on \(\mathscr V\) with the common group are
identities. Thus the two \emph{ratios} at \(u,u_y\) coincide. In particular it
suffices to check \(u_y\).

At the selected point the two \(H_{T_y}\)-kernels are isomorphic for the smooth
and full positive stabilizer actions, again by the independence of the individual enhancements.
Choose any such intertwiner \(A\), in the reference coordinates. It commutes
with the common image of \((K_P)_{w_0}\), so it preserves each summand and
there is of the form \(A_\eta\otimes1\). The algebra
\[
{\rm End}_{(H_{T_y})_{b_{T_y}}(F)} V_\eta
\]
is commutative. Indeed the smooth image is the kernel of \(p\mapsto y(\bar p)\)
by \eqref{pi:transport-4}, with cyclic quotient in \(P_{b_P}(F)\). Conjugation
on this endomorphism algebra therefore splits into characters of a finite
cyclic group. Each nonzero eigenspace is a line of invertible intertwiners by
irreducibility on \(P_{b_P}(F)\). Their degrees form a cyclic subgroup and
powers of a single generator span the algebra. Since \(u_y\) fixes the summand,
its operator is \(B_\eta\otimes r_\eta\) for an implementer of conjugation on
the dual simple, by Schur's lemma. The smooth operator \(B_\eta\) is in this
commutative algebra, as is \(A_\eta\). Thus \(A\) commutes with the first
operator there. Since it intertwines the two operators, they are equal on that
summand. This proves that every loop ratio is one, including when \(y\) has
order divisible by \(p\).

In each orbit of indices under the enlarged actions choose an initial scalar,
then transport it by the ratios. Triviality on loops gives a well-defined
scalar on every index, constant on the chosen \(K_P\)-systems. Rescaling the
identifications by these scalars gives the claim. In particular the only
freedom on the full matched family of regular kernels is one scalar per connected set of
these indices.

For any other \(T\to D_P\) whose kernel is a torus, and \emph{any} lifted framed basic
object, pass to \(U_0\times_{D_P} T\) with the two specified objects over \(b_P\).
Every element of \(K_T\) has an adjoint image admitting a lift to \(K_{U_0}\).
After passage to this common group they differ by a fixed central scalar as
above. Thus the same identification intertwines \emph{all} the \(R_T\). This
argument does not require the image of \(T(F)\) to equal the annihilator of its
intersection of conditions with \(Y\).

\subsubsection{From regular systems to all the operators}\label{pi:transport-s5}

For \(G\) with torus center the group \(H_G\) of the reference diagram
\eqref{pi:simultaneous-2} is precisely an \(H_T\) with \(T=T_G\). Indeed
\(T_G\to D_P\) has kernel \(Z(G)\) by the isomorphism on derived groups, and the
natural map to the pullback is the identity on this kernel and on \(P\). Thus
the comparison of the systems of regular kernels just proved intertwines
\eqref{pi:simultaneous-4} of that diagram, even if \(\mu_G\) is nontrivial. For
the assertion take the chosen point and triple. For the joint
assertion apply the covariant functor \eqref{pi:kernel-maps-5}. It commutes
with the comparisons just constructed because they intertwine all transporters
on the local systems on the orbits, including those between different \(K_P\)-orbits. They
are algebraic for the equivariant bundle structures since they are homogeneous
maps on each orbit, and may first be taken with finite smooth multiplicities.
This gives one comparison on the reference arithmetic space intertwining every
\(R_G\). It would not be sufficient here to check stabilizers only on the
single orbit of the joint test.

For any center take a suitable enlargement, first on basic objects with their
pushed-forward data. The dual map is surjective on the required centralizers by
the choice of enlargement (\S\ref{pi:rigid-kernels-s1}). Thus equality
\eqref{pi:simultaneous-1} of the simultaneous theorem detects the whole action
downstairs. For rigid objects use the common scalar factors in
\eqref{pi:simultaneous-6} of that theorem and the same enlargement on the
component groups \(\overline S_D\). This proves the claimed independence for all
the pairs of Theorem~\ref{pi:simultaneous-result1}. It
applies as well to restriction at the additional logarithm and to compact-level
actions.

\subsubsection{Changing the parameter alignment}\label{pi:transport-s6}

Fix the projected representative of the L-parameter or of the local Arthur
parameter. If the alignment changes by
\(h\) in a dual group, its adjoint image centralizes that representative. Lift
it to \(u\in K_{U_0}\) in \eqref{pi:transport-2}. For an L-parameter it
fixes the chosen point and the triple, and its operator on the reference fiber
is \(R_{U_0}(u)\). For a local Arthur parameter the lift centralizes both
triples and acts on the reference local arithmetic kernel by the
transported action for \(H_{U_0}\). Two lifts differ by a fixed central
scalar. Products of lifts give products of operators.

On the regular kernel \eqref{pi:transport-3} uses the cocycle of the
L-parameter. For a local Arthur parameter the discrepancy is computed on its
bounded Weil part. Indeed the commutator of a lift with either triple is
central, so it defines a homomorphism from \(\SL_2\) to the center, which
is trivial. Thus neither diagonal cocharacter contributes to the cocycle.
Apply \eqref{pi:kernel-maps-5} to the comparison of regular systems in
\S\ref{pi:transport-s5}. This functor is linear and covariant on positive
enhancement spaces, since it takes two linear duals, and it retains the
smooth maps on the multiplicity spaces. The same torus scalar therefore
occurs in \eqref{pi:kernel-maps-1} on the local arithmetic kernel, where
\eqref{pi:transport-3} reads
\[
 R_{U_0}(u)\Pi(p)=y_g(\bar p)^{-1}\,\Pi(p)R_{U_0}(u).
\]
On a summand preserved by \(u\) the action on the joint fiber is
contragredient to the action on its dual.

For \(G\) with torus center, the image of \(h\) in \(\widehat H_G\) is
\([g,t]\). Conjugating the aligned parameter replaces \(\mu_G\) by
\(\mu_G(y_g\circ\delta)^{-1}\) as a smooth character, since the discrepancy
from \(t\) is a coboundary. Here \(\delta:T_G\to D_P\). Equation
\eqref{pi:transport-3} therefore implements the change of smooth formula. For
the dual action use \(U_0\times_{D_P} T_G\) as above. Although \([g,t]\) need not
itself centralize the old parameter, its conjugation on the common group agrees
with conjugation by the image of \(u\), since their adjoint images coincide.
The pulled reference parameter on \(H_G\) is unchanged in the construction.
Thus the same reference operator implements the change on the dual actions. For
arbitrary centers lift \(h\) to the suitable enlargement, transporting the
lifted parameter by that lift. The assertion follows by restriction and the
surjectivity used above. The scalar corrections on the rigid preimage are
unchanged under conjugation by the lift. For a loop the fixed action
is the positive one in \eqref{pi:simultaneous-4} or \eqref{pi:simultaneous-6}
of the simultaneous theorem, which chooses its central scalar. This proves the
transport assertion. \hfill\(\square\)
\space

\section{The two maps at a wall}\label{pi:arrows}

At a critical rank-one wall the two parabolic inductions of a projective
admit maps in opposite directions whose two composites are the equation of
the wall. The inertia logarithm on one induced projective and the first
Chern class of a determinant line on the other factor through the two
resulting cones, in opposite orders. We need the intervening maps to be
isomorphisms, since a factor vanishing on the wall would be lost in the
evaluation at the Deligne and Arthur nilpotents (\S\ref{pi:evaluation}).
We prove this for the inertia map (\S\ref{pi:rank-one-translation}) and
for the geometric map (\S\ref{pi:positive-wall}), then resolve every
projective cover by parabolic inductions (\S\ref{pi:geometric-generators})
and compute the maps from the generic projective in all chambers
(\S\ref{pi:chamber-tests}).

\subsection{The two maps at a rank-one wall}\label{pi:rank-one-translation}

At a critical wall of rank one the two parabolic inductions \(A_\pm\) of a
completed projective of the Levi are related by two maps whose
composites are the equation \(s\) of the wall, and the inertia map on
\(A_+\) factors through their cones, the intervening map being an
isomorphism once the outer cone arrows are fixed
(Theorem~\ref{pi:rank-one-translation-result1}). Two elementary tests
suffice: the tangent dimension of the discrete member determines the
order of the divisor, and when the inertia weight is imprimitive a
central character on the punctured line controls the intermediate
degrees.

\subsubsection{Setup and assertion}\label{pi:rank-one-translation-s1}

Use an ambient group \(G\) and a maximal proper rational Levi \(M\), on an inner
form with reduction to a basic \(M\)-class of ambient central Newton point. In
particular one may take the trivial basic classes of \(G\) and \(M\). Let \(Z=Z(\widehat G)^\Gamma,\ Z_M=Z(\widehat
M)^\Gamma,\ A=Z_M^\circ\). Assume a semisimple parameter \(\theta\) at this
placement with real exponent \(H\) central in \(\widehat M\) and noncentral in
\(\widehat G\). After removing this exponent the bounded Weil part has connected
centralizer \(A\) in \(\widehat M\). This is the situation on an active wall of
a full chamber for a maximal torus of \(K\). All arguments
below use only the hypotheses just given. Remove a common ambient real central
twist. Use the norm convention \(\theta=r|\cdot|^H\), so the chamber of \(H\)
gives the \emph{positive Langlands standard}. Denote that parabolic by \(P_-\)
and the opposite by \(P_+\) to keep the names \(A_-,A_+\). The signs in these
names refer to the open-generator convention.

We have \(K=Z_{\widehat G}(\theta)=Z_{\widehat M}(\theta_M)\), since the real part is
intrinsic and its centralizer is \(\widehat M\). Thus \(K^\circ=A\) and \(A\)
is central in \(K\). In the connected centralizer of \(r\) a Cartan containing
\(H\) lies in \(K^\circ\). This connected group has maximal torus \(A\) and
contains \(Z^\circ\) in its center of codimension one in \(A\). Thus its
nonzero-weight spaces, if any, are a single pair of opposite root lines. The
space \(V\) of the chart at the semisimple parameter (\S\ref{pi:diagonal-frame}) is zero or one-dimensional. If \(V=0\) the two
inductions below are isomorphic, by the standard order. Assume now \(V\ne0\),
write \(\chi_V\) for this line as a character of \emph{all} of \(K\), and also for
tensor action by its constant bundle. With this choice the tautological
logarithm gives a map \(v:1\to\chi_V\). The nonzero vectors form one open orbit;
for \(e\in V\smallsetminus0\) its stabilizer is \(K_e=\ker\chi_V\). This is the
centralizer of the L-parameter at \(e\), since the
stabilizer in the grading group is reductive here, with identity component
\(Z^\circ\). The remaining real exponent is central, and the open parameter
after the stated adjustment is bounded discrete. In fact the grading of its
completion accounts for the noncentral part of \(H\), since the difference
belongs to \({\rm Lie}(K_e)\). The zero orbit gives the L-parameter with
trivial Deligne triple.

Let \(\mathfrak a={\rm Lie}(A),\ R=k[[\mathfrak a]]\) (functions completed at
the origin), \(s=d\chi_V(z)\), \(R_c=R/(s)\). Let \(D_i\) be the completed
projective of a Levi member \(\tau_i\) at this semisimple parameter, and set
\(A_{\pm,i}=i_{P_\pm}D_i\), extending by zero from the basic stratum when used
geometrically. All geometric formulas are on this scalar completion, as
in completed compact tests (\S\ref{pi:connected-support-s2}). Suppress \(i\)
when fixed.

\begin{theorem}\label{pi:rank-one-translation-result1}
For a critical wall there are generators of the two rank-one \(R\)-modules of
arrows
\begin{equation}\label{pi:rank-one-translation-1}
j:A_+\longrightarrow A_-,\qquad k':A_-\longrightarrow A_+,
\qquad k'j=s,\quad jk'=s .
\end{equation}
Put \(C=\operatorname{cone}(j),\ E=\operatorname{cone}(k')\), with cone in the
cohomological convention. They are the non-tempered and discrete heads in their
common central families over \(R_c\). On the bundle category the inertia
morphism has a unique factorization through the two cone arrows
\begin{equation}\label{pi:rank-one-translation-2}
A_+\ \longrightarrow\ E\
\xrightarrow{\ \sim\ }\ \chi_V C[-1]\
\longrightarrow\ \chi_V A_+ .
\end{equation}
Uniqueness refers to the intervening degree-zero map at the given cone arrows.
The middle arrow is an isomorphism. The result holds with every component
character and central reduction as above, and for every index \(m\) in
\(\chi_V|_{Z_M}=m\beta\) (\S\ref{pi:rank-one-translation-s4}).
\end{theorem}

\subsubsection{The two projectives}\label{pi:rank-one-translation-s2}

The scalar ring on both sides is $R$ by
\S\ref{pi:diagonal-frame}, since $K$ fixes $A$ pointwise and
the Levi has no vector direction. The untwisted L-parameter of the Levi
is discrete. Proper inducing support would enlarge its centralizer
torus, so its members are cuspidal. By \eqref{pi:tempered-column-2}
each component gives one free generator over $R$: the connected
derived intersection for the Levi is trivial and the matrix action
is trivial. This generator is the universal twist by
\S\ref{pi:filtered-induction-s5}, since the split central
parameters have invertible differential and every jet has one
residue generator and the length of its base. Induction is scalar linear on the family.
Indeed compact levels in the compact model are free over
the twist torus. The matrix equality with the restricted
scalar functions holds on the dense unitary locus by
semisimplicity, hence on the entire family and its jets.
Induction preserves projectives by exact opposite Jacquet
adjunction. Take the chosen lift as
in \S\ref{pi:compact-comparison-s1}.

Write $\Delta_{\pm,i}=i_{P_\pm}\tau_i$, equal in class. By
\S\ref{pi:positive-quotient-s2} the positive standard $\Delta_{-,i}$
has a unique head $C_{i,0}$, the only factor at the maximal norm,
once. This accounts for the zero orbit. If $V=0$ both residues
are simple with the same cover. Otherwise there is precisely
one further factor, as follows.

First the two Jacquet tests at the original Levi position with
real part $H$, one for each orientation, each have length one.
Only the identity cell survives since proper Jacquet modules of
$\tau_i$ vanish and a returning reflection changes $H$. Every
constituent uses at least one test: embed it in an induction
from its cuspidal support and transport that support back to
the fixed Levi and real orientation. There are just the two
parabolics since the Levi is maximal.

Second, for the generic input Whittaker heredity supplies
one generic constituent, tempered by \S\ref{pi:weights-and-seeds-s4}
since the open completion is bounded. For any allowed input
the irreducible dual enhancement $U_i$, a representation of $K$, kills
$(A\cap \widehat G_{\rm der})^\circ$ by central Newton reduction.
Thus $U_i$ factors through $B_\theta$, since $K^\circ=A$. The exact
action of Theorem~\ref{pi:diagonal-action-result1} and its
compatibility with induction \eqref{pi:diagonal-action-3} transport
this calculation. The
additional member $E_{i,0}$ is discrete with dual enhancement $U_i|_{K_e}$,
irreducible because $K=AK_e$ with $A$ central. Distinct enhancements remain distinct at the fixed weight of $A\subset Z_M$. Hence
$\ker(\Delta_{-,i}\to C_{i,0})=E_{i,0}$.

\subsubsection{The order of the divisor from
self-extensions}\label{pi:rank-one-translation-s3}

Opposite Jacquet adjunction at the given germ gives
\begin{equation}\label{pi:rank-one-translation-3}
{\rm Hom}(A_{\epsilon,i},A_{\epsilon',j})
=\begin{cases} R&i=j,\\0&i\ne j,\end{cases}
\qquad \epsilon,\epsilon'\in\{+,-\},
\end{equation}
with no higher maps. This is the identity Jacquet cell on every
twist quotient. The end rings show indecomposability. The minus
head is $C_{i,0}$. The inclusion of $E_{i,0}$ into $\Delta_{-,i}$
uses the $P_-$ Jacquet test by first adjunction, hence gives the
plus head by second adjunction. This pair is a whole summand.
Indeed any proper inducing Levi has connected fixed center
inside $K$ strictly larger than $Z^\circ$, hence equal to $A$.
Its centralizer is $\widehat M$. Transport by
\S\ref{pi:inner-support-s3} gives one of the tested positions.
Other components are orthogonal by \eqref{pi:rank-one-translation-3}
and the remaining irreducible representations are cuspidal with different support.

For opposite generators both composites equal one scalar $d$
by associativity and freeness. It is a nonunit by distinctness
of the heads. Modules at the plus vertex alone are exactly
$R/(d)$-modules by this multiplication table. In particular
the discrete central twist family forces $d\in(s)$. Indeed on
each central jet the other vertex vanishes by a composition
series and the plus vertex is free of rank one by the same
length argument as above. Scalars restrict by translation
along $\operatorname{Lie} Z^\circ$, the hyperplane $s=0$.
If $d\in\mathfrak m_R^2$, the whole tangent space of $R$ would
give self-extensions of $E_{i,0}$ at that vertex. These remain
distinct in the smooth category since the middle terms are killed
by $\mathfrak m_R^2$. But \eqref{pi:tempered-column-2} gives
dimension $\dim Z^\circ=\dim\mathfrak a-1$, by trivial central
tangent action and scalar endomorphisms. Hence $d$ is a unit
times $s$, giving \eqref{pi:rank-one-translation-1}.

The cones are cokernels because both composites are the
non-zero-divisor \(s\) on the free projective tests. Their tables are
\begin{equation}\label{pi:rank-one-translation-4}
\begin{array}{c|cc}
& C & E\\ \hline
{\rm RHom}(A_+,-)&0 & R_c\\
{\rm RHom}(A_-,-)& R_c &0
\end{array}
\end{equation}
concentrated in degree zero. Thus both are free over \(R_c\) in the appropriate
vertex and specialize there to \(C_{i,0},E_{i,0}\). Central twisting of these
irreducible representations gives the same modules by the preceding argument. In particular any use
of their derived specialization over \emph{\(R\)} retains the extra term from
the transverse equation.

\subsubsection{A step of minimum degree}\label{pi:rank-one-translation-s4}

Write
\[
\ker\big(X^*(Z_M)\longrightarrow X^*(Z)\big)
=\mathbb Z\beta,\qquad \chi_V|_{Z_M}=m\beta,\quad m>0 .
\]
Indeed this kernel is the image in coinvariants of the lattice on the omitted
simple coroots, a single permutation orbit with coinvariants \(\mathbb Z\). The
incoming finite-group homology is torsion so has zero image. Equivalently
dualize the quotient of fixed centers using Kottwitz characters. The sign of
\(\beta\) is chosen positive on \(H\), since \(V\) has norm weight one. Thus
\(Z_M/Z\) is a one-dimensional torus with primitive character \(\beta\). We measure
coefficient degrees on dual enhancements, so tensoring by a representation of \(Z_M\)-weight
\(a\beta\) changes the Levi basic class \(c\) to \(c-a\beta\) in the isocrystal
convention.

Use the following two facts about a coefficient \(U\) of \(K\) of this weight for \(a>0\).

\begin{itemize}
\item Acting
on an induction from \(M\), the representation moves inside the same parabolic by the
single-height argument for the tensor action \eqref{pi:diagonal-action-2}, with
that weight in place of weight zero. Indeed \(K=K_M\), and the determinant
height lies in \(A\). Lift the projector by the finite filtration argument and
keep its only nonzero grade. On the Levi the operation is basic and exact, by the tensor action at the semisimple parameter there since \((K\cap\widehat M_{\rm der})^\circ=1\). This
is a calculation on scalar-bounded inputs.
\item Write
\(u\) for extension by zero on the ambient basic open. Then \(T_U
u\Delta_{-,j}\) is a nonbasic shriek extension and \(T_{U^\vee}u\Delta_{-,j}\)
a nonbasic sharp extension, with the paired normalizations. In fact if the
degree is \(c+t\beta,\ t>0\), the dynamic parabolic of its Newton direction is
\(P_-\), and if \(t<0\) it is \(P_+\). With the isocrystal Newton vector,
induction for the dynamic parabolic gives sharp extension, and induction for
its opposite gives shriek extension, as in \eqref{pi:one-leg-2} and
\cite[Remark 2.2.4 and Corollary 2.2.5(1),(5)]{piHHS}. The same holds for any finite-length inducing
object in these positions. In particular for every basic complex \(Y\)
\begin{equation}\label{pi:rank-one-translation-5}
{\rm RHom}(u\Delta_{-,j},T_UuY)=0
\end{equation}
by dual adjunction and sharp adjunction to star restriction. We write \(u\)
explicitly on the residue calculations.
\end{itemize}

\begin{lemma}\label{pi:rank-one-translation-result2}
For \(a=1\) and \(Y=C_{i,0}\) or any supercuspidal representation of the given ambient
scalar on this class, \(T_UuY\) is basic, with only tempered cohomology. The
same holds for bounded complexes with these factors.
\end{lemma}

Test each nonbasic restriction by sharp extensions of irreducible representations
as in \S\ref{pi:diagonal-action-s2}. The same connected-center
argument as for \eqref{pi:rank-one-translation-3} forces Newton
Levi $\widehat M$ with one of its two orientations. The
transported Levi degree is $c+t\beta$, $t\ne0$, by the ambient
degree. Move the coefficient to the sharp source by duality.
Its degree becomes $c+(t+1)\beta$ with parabolic unchanged.
For $t\ne-1$ it stays nonbasic sharp and has no maps to $uY$.
At $t=-1$ we get the parabolic induction along $P_+$ by
\eqref{pi:filtered-induction-4}. This has no maps to a cuspidal
by second adjunction or to $C_{i,0}$ by the plus row of
\eqref{pi:rank-one-translation-4} and the twist Koszul resolution
of each $\Delta_{+,j}$. Thus the result is basic.

The minus tests vanish by \eqref{pi:rank-one-translation-5}.
Indeed testing by a specialized induction applies the dual twist
Koszul complex to the test by its projective. Use Nakayama in
the last nonzero degree by \S\ref{pi:finite}. These covers detect
all nontempered factors. Pass to bounded complexes by truncation
and composition series. \hfill\(\square\)

\subsubsection{Why the intermediate degrees are
supercuspidal}\label{pi:rank-one-translation-s5}

Let \(P\) denote localization after basic extension to the open
\(V\setminus0\), as in the projective projection
(\S\ref{pi:open-projectives-s1}). In the discrete case at hand restriction back
to the basic open recovers every finite tempered complex, with its full action of representations. Here \(P\Delta_{-,i}=0\): all maps from that standard to every shifted
tempered irreducible representation vanish by its projective resolution using \(A_{-,i}\) and
\eqref{pi:rank-one-translation-4}. The projection is bounded tempered on this
input, so it vanishes by adjunction and the unit assertion there. The exact
sequence for this standard consequently gives
\begin{equation}\label{pi:rank-one-translation-6}
PC_{i,0}\simeq PE_{i,0}[1].
\end{equation}
The right side is a single known dual enhancement shifted, with the \emph{same} \(Z_M\cap
K_e\)-character for every \(i\) at this reduction, since its dual enhancement is
\(U_i|_{K_e}\) and all \(U_i\) have Levi central weight \(-c\). By the
proper-support argument for \eqref{pi:rank-one-translation-3} these are all
non-supercuspidal tempered members at the given semisimple parameter on this class.

For \(m>1\) choose \(z_*\in Z_M\) whose image under \(\beta\) is a primitive
\(m\)-th root of unity. This is possible by primitivity on \(Z_M/Z\), and
\(z_*\in K_e\) because \(\chi_V|_{Z_M}=m\beta\). It is central in \(K\). Thus every
intermediate degree \(j\beta,\ 0<j<m\), changes that common character at
\(z_*\).

Factor the desired degree into \(m\) successive steps by taking finite
algebraic representations of \(K\) of \(Z_M\)-weight \(\beta\). Such representations exist: a
character of the closed central subgroup occurs in a finite submodule of the
regular representation by restriction of regular functions and semisimplicity.
Moreover \(\chi_V\) is a summand of a tensor of \(m\) such representations. Choose \(m-1\) of
them with product \(D\) and use \(\chi_V\otimes D^\vee\) last. For \(m=1\) simply
take \(\chi_V\).

Starting at \(uC_{i,0}\), the lemma gives a basic tempered complex after one
step. At step \(j<m\) its localization is the tensor of
\eqref{pi:rank-one-translation-6} by the first \(j\) restricted representations, by
spectral linearity and the tempered action \eqref{pi:tempered-column-2}. Indeed
on the homogeneous open the constant bundle of a \(K\)-module is the bundle of
its restriction to \(K_e\), and \(K_e^\circ=Z^\circ\). Therefore the common central
test at \(z_*\) excludes \emph{every} \(E_{k,0}\) in tempered cohomology. This
uses full faithfulness on the tempered part, so a hidden summand outside the
localization cannot affect the assertion. All the cohomology is now
supercuspidal, and the lemma applies again. Induction on the number of steps
gives
\begin{equation}\label{pi:rank-one-translation-7}
\chi_V uC_{i,0}\text{ basic and tempered}.
\end{equation}
There is no intermediate test when \(m=1\).

\subsubsection{The map over the completed ring}\label{pi:rank-one-translation-s6}

By \S\ref{pi:finite}, derived scalar residue detects both support
and isomorphisms on the finite stratum restrictions by Nakayama.
Thus $\chi_V C$ is basic: its residue has the two terms from
\eqref{pi:rank-one-translation-4} with $\chi_V uC_{i,0}$ and its shift,
both basic tempered by \eqref{pi:rank-one-translation-7}.
Likewise $\chi_V A_-$ has zero basic star restriction by the nonbasic
shriek calculation. Consequently
\[
{\rm RHom}(A_+,\chi_V A_-)=0,\qquad
{\rm RHom}(A_-,\chi_V C)=0 .
\]
For the second assertion take the projective test on the basic object.
It is finite over \(R\) degree by degree and its reduction vanishes since it
sees no tempered constituent. These vanishings give isomorphisms
\[
{\rm RHom}(E,\chi_V C[-1])\ \xrightarrow{\sim}\
{\rm RHom}(A_+,\chi_V C[-1])\ \xrightarrow{\sim}\
{\rm RHom}(A_+,\chi_V A_+)
\]
by the two triangles. Let \(f\) correspond to the \emph{given} \(v\) in the last group.

Pass to the derived scalar residue and then localize to the open orbit. The two
outer arrows of \eqref{pi:rank-one-translation-2} become invertible because the
specialized \(A_-\) localizes to zero, and this holds also after tensoring by
\(\chi_V\). The composite \(v\) is invertible there by the definition of the open.
Hence \(f\) is invertible after these two operations. Before localization both
specialized ends are basic with tempered cohomology by
\eqref{pi:rank-one-translation-4} and \eqref{pi:rank-one-translation-7}. The
localization is fully faithful on these objects, so the specialized map itself
is invertible. Scalar detection now gives \eqref{pi:rank-one-translation-2} on
the whole completion. This proves the theorem. \hfill\(\square\)

In particular any exact comparison killing $A_+$ and $\chi_V^{-1}A_+$
inverts the composite $A_-\to C\to \chi_V^{-1}E[1]\to \chi_V^{-1}A_-[2]$
by the two triangles. To use the geometric insertion itself we
must still check that its intervening scalar is a unit.
\space
\subsection{The geometric map at a wall}\label{pi:positive-wall}\label{pi:wall}

The module of degree-two maps \(A_-\to\chi_V^{-1}A_-\) is cyclic over the
ring of the wall, and we show that the map defined by the first Chern
class of a determinant line, the geometric map, generates it
(Theorem~\ref{pi:positive-wall-result1}). If the map failed to generate,
the identities of both projectives would lift over inertia after reduction,
and their commutators with a central translation would contradict the
nonzero derivative normal to the wall.

\subsubsection{Statement and construction}\label{pi:positive-wall-s1}

Use the pair of the wall calculation (\S\ref{pi:rank-one-translation-s1}),
renaming the ambient group there \(L\). It may itself be a Levi in \(G\). Use
one algebraic representation \(D\) of \(G\) factoring through its adjoint group,
for example its action on the Lie algebra of its adjoint group, with weights
spanning all absolute root directions. Take its relative determinant line on
modifications, in either of the two mutually inverse conventions. Put
\(\mathfrak d={\rm Lie}(\widehat G_{\rm der})\). Use the coefficient
\(V_{\rm ad}=\mathfrak d\), the coevaluation for \(V_{\rm ad}\), cup by the first Chern class of
this line on the first step, and the trace-orthogonal retraction
\[
V_{\rm ad}\otimes V_{\rm ad}^\vee=\operatorname{End}(V_{\rm ad})\longrightarrow
\mathfrak d\qquad(\text{left inverse of }dV_{\rm ad}).
\]
The subscript keeps this coefficient apart from the line \(V\) of the chart
at the wall and its character \(\chi_V\).
This construction uses the Killing form in coefficient characteristic zero and
is invariant under the pinned action. On \(L\) use the \emph{same} \(V_{\rm ad},D\)
restricted to their respective Levi groups, the same retraction, then project
onto \(\mathfrak d_L={\rm Lie}(\widehat L_{\rm der})\) along the other root
spaces and the Levi center. Denote the resulting map by
\[
x^L:1\longrightarrow T_{\mathfrak d_L}(1)[2].
\]
Use the arrow over the moving leg, writing \(x^L\) also for its geometric
value. For computations on the fiber trivialize the Tate line. At a semisimple
parameter this value belongs to the constant coefficient \(V^*\), on which
\({\rm Ad}\,\theta\) acts by the inverse norm. Indeed the Weil action on the leg fixes the map including its Tate twist. A deep logarithm
of inertia therefore kills its image, so the finite part fixes it. The residual
Frobenius projectors select eigenvalue \(q\) before the twist. The unipotent
correction acts trivially there, by the calculation of the chart (\S\ref{pi:diagonal-frame}). This assertion uses the cohomology class of
the arrow itself; the unipotent matrix need not be the identity on the
coefficient ring.

Write \(U=A_+\), \(W=A_-\), \(j:U\to W,\ k':W\to U\),
\(C=\operatorname{cone}(j),\ E=\operatorname{cone}(k')\), \(\chi_V\), \(R,\ s,\ R_c=R/(s)\)
as in \S\ref{pi:rank-one-translation}. The space \(V^*\) for \(L\) is the
line \(\chi_V^{-1}\).

\begin{theorem}\label{pi:positive-wall-result1}
The geometric map on \(W\) is a generator of
\[
\operatorname{Hom}^2(W,\chi_V^{-1}W)\simeq R_c .
\]
Equivalently it factors as
\begin{equation}\label{pi:positive-wall-1}
W\longrightarrow C \xrightarrow{\sim} \chi_V^{-1}E[1]
\longrightarrow \chi_V^{-1}W[2]
\end{equation}
with the indicated quotient and connecting morphisms. Moreover on applying a
finite coefficient of the wall group the arrow is given by tensoring
\eqref{pi:positive-wall-1}. On a parabolic induction in \(G\) the geometric
degree-zero graded component of the ambient insertion, projected to \(\mathfrak
d_L\), is \(x^L\). Here degree zero refers to the parabolic cut, not the
cohomological degree.
\end{theorem}

\subsubsection{Comparison of cups}\label{pi:positive-wall-s2}

We give details to separate the derived comparison from the tensor statement on
the Satake heart. Use the one-leg setting (\S\ref{pi:one-leg-s5}). On a common
pole bound, take the determinant of the finite lattice quotients for \(D\),
dividing one by the other. The determinant exact sequence makes this
independent of the bound, multiplicative in successive modifications, and
compatible with the descent of a graph. Its Chern map exists before the leg
evaluation: send the line cocycle to reduced units and use the identification
with \(\mathbf Z(1)[1]\) of \cite[\S5.2, Theorem 5.16 and Proposition
5.17]{iiaBerk}. Modulo \(\ell^a\) it gives the Kummer boundary since raising
1-units to the \(\ell^a\)-power is invertible. This also specifies the
convention after realization, including naturality for automorphisms of a line.

For a \emph{single} cup on the entire modification the parabolic constant term
carries it to cup for the restricted determinant. A parabolic modification
gives a common filtration of the two lattices, with successive lattice pairs
those for the restricted Levi representations on graded spaces. Apply
multiplicativity of determinant and the projection formula on the parabolic
Grassmannian. For several modifications the following two rules hold at a
geometric leg.

\begin{enumerate}
\item Cup on
a fixed factor commutes with moving another Satake factor past that factor
by the Satake symmetry.
\item On the
constant term of a convolution, cup on a fixed step becomes the cup on that
step of the restricted representations, with the restricted determinant.
\end{enumerate}

For both rules start with two legs, placing the modification that carries the cup at the
first one, and use the filtered comparison for the objects on the full product.
For the second rule take the normalized local constant term. The objects on the
two sides are identified by \cite[Proposition VI.9.6]{iiaFS} and \cite[pp.
21--23, Theorem 5.7]{iiaMS}. On disjoint legs the arrows agree by the separate
lattice description and the single cup rule. Their difference at a geometric
collision is zero, for the following reason. Fix one geometric divisor and take
the other on a small disc about the same lift, avoiding other translates. In
equal characteristic the uniformizer on the moving divisor varies in a
punctured disc, and the distinct Frobenius translates have distinct radii. One
can shrink to a closed ball about the fixed value. Use ordered bounded
modifications and proper composition, so the arrow is a map on the same
relatively universally locally acyclic complex \(A\). Use this also after
constant term, since its normalized output is a relative Satake object.

Write \(i\) for the central point, \(j_0\) for its open complement on the disc.
Use the same subscripts on pullback to the modification space. By localization
the difference factors through the complex with support at the central fiber of
the target. For a relatively universally locally acyclic target the map of that
complex to the target is tensoring the base support map with the target. This
follows by taking fibers in base change for \(j_{0*}\), as in \cite[Corollary
IV.2.29 and its proof]{iiaFS}. The same proof in the relative formalism
uses the duality identity \(\underline{\rm Hom}(D_{/S}A,f^!M)=A\otimes f^*M\)
for a suave object and its base changes, with \(M=j_{0*}1\), and \(!\)-pullback
commuting with this direct image. It can be applied on smooth presentations
with their descent maps. The restriction of \(i_*i^!1\to1\) to \(i\) is zero.
Indeed precompose with \(p^*i^!1\to i_*i^!1\) for the projection \(p\) of the
ball to the geometric field. The map so obtained to \(1\) is determined by
restriction to any point by ball invariance, and vanishes at a point of the
complement. This proves both rules, as equalities after geometric
restriction.

Coevaluation, retraction, and all degree-zero intertwiners already have the
tensor comparisons. This proves the claimed restriction of the insertion. By
rule 1 it can cross Satake factors on the geometric fiber. For a spectral
coefficient use a retract of a finite-dimensional representation on the chart. The comparison
respects the idempotent: a matrix arrow out of the unit evaluated on the input
commutes with the insertion by naturality and interchange with its Satake factor. General matrices reduce to this assertion by duality. Equivalently first
move the insertion past the whole presenting representation, then use naturality on the
presenting projector. These are geometric identities, also after scalar
completion: they hold on the geometric leg, that is, after the Weil action on
the leg is forgotten. The comparison of \S\ref{pi:positive-wall-s3} that
retains one generator of inertia is made only after the constant projection
between units.

\subsubsection{The mixed Chern class on the inducing object}\label{pi:positive-wall-s3}

Let \(\mathfrak a_0={\rm Lie}(A)\cap\mathfrak d_L\), where \(A=(Z(\widehat
M)^\Gamma)^\circ\). It is the one transverse line. Choose a split central
cocharacter \(\lambda\) of \(M\) noncentral in \(L\) whose degree on \(A\) is
proportional to \(d\chi_V\). The rational map of the split center to the twist
degree space is an isomorphism by the central isogeny and finite-group
averaging, so one can clear denominators. Set \(a=\lambda(\varpi)\) for a
uniformizer. In particular \(\lambda\), as a weight on the dual side, vanishes
on the connected fixed center of \(\widehat L\).

Take the constant term of \(x^L\) for the inducing parabolic and project the
zero grade to \(\mathfrak a_0\). The two Satake sheaves underlying this
projection are units, with the indicated constant coefficient on the target. Their map is
a degree-two class on the unit, by full faithfulness of the closed identity
modification on a bounded chart. Its action on the inducing bundle is tensoring
by the pullback of that class. On a basic input restrict to the infinite cyclic
group generated by \(a\), and on the moving divisor to a tame lift \(\tau\)
with nonzero Kummer coordinate. Normalize the coordinate by \(\varpi\). On
these two cyclic groups the class is the product of their two degree-one
generators with coefficient
\begin{equation}\label{pi:positive-wall-2}
\omega\in\mathfrak a_0,\qquad
\langle\lambda,\omega\rangle
=\pm\sum_{\chi\ {\rm in}\ D}\langle\chi,\lambda\rangle^2
\ne 0 .
\end{equation}
Here we use the constant term with trivial weight on the output. The two
half-modulus corrections cancel, with no modification of inertia.

We justify the extra assertion on descent in \eqref{pi:positive-wall-2}. For
this calculation between units we may compare the constant term of the
coevaluation construction with that same construction on the restricted representations, retaining \emph{one} cyclic generator. Their geometric maps agree by the
preceding rules. On the local Satake sheaf after étale
evaluation the ambiguity of lifting equality to one cyclic action is a quotient
of the geometric degree-one group, by the length-one cyclic resolution. For the
projected maps this group is zero: it is degree one on the classifying stack of
the positive loop group of \(M\) at the geometric disc. The group is connected
by reduction to the connected constant group, since the kernels of the
successive jet projections are connected. The Čech complex in degree one has the normalized degree-zero term on
that group modulo constants, which is zero, and the geometric point has no
degree-one term. Equivalently use the semisimple geometric Satake heart. This
comparison is \emph{before} pulling back the unit to the basic group, where
degree one can be nonzero.

More explicitly the value used here is the restriction of a class to a point
with two automorphisms. The input coefficient is constant on the identity
correspondence. Pull back the local unit class along the torsor of disc
trivializations of this input, with its central automorphism, and use the point
of the divisor with its chosen lift of inertia. In the relative category the
resulting two cyclic cochains are computed by this étale evaluation.
Indeed the bundle product and the leg evaluation of the filtered comparison
(\S\ref{pi:filtered-induction-s2}) restrict on the basic class to coefficients with the group action, and evaluation at the geometric divisor
with the designated Weil element is the fiber with that automorphism. This
comparison for the class itself can be made modulo each \(\ell^n\) on the
diagram of Satake sheaves, by the étale specialization of \cite[\S\S4--6, in
particular p. 26]{iiaMS}. Pullback of the unit class and its automorphisms
commutes with this realization. For the cyclic equality allow denominators and
use characteristic-zero coefficients on the geometric Satake sheaf. The complexes of the two
cyclic groups on the final constant coefficient have finite free terms over the
integral coefficient ring before inverting \(\ell\). Thus the Kummer
calculation there realizes the characteristic-zero value. This use of
realization does not infer vanishing of a morphism of general relative
complexes from conservativity on objects.

On the first modification of Levi degree \(\mu\), the action of \(a\)
multiplies the relative determinant by
\[
\varpi^{\,\pm\sum_{\chi\ {\rm in}\ D}
\langle\chi,\lambda\rangle
\langle\chi,\mu\rangle}.
\]
In fact the \(\lambda\)-eigenspaces of \(D\) are \(M\)-spaces. The difference
of lengths of the two quotients in each space is the valuation of its
determinant character on the modification. The unit acting in the graph ring
acts on the determinant of each finite quotient by its value on the divisor
raised to the length, by the graph parameter filtration. This is valid on every
relative-position piece and the exponent only depends on the Levi degree. The
uniformizer has the usual tame Kummer character at this geometric divisor. One
may pass to splitting components in this computation, taking a corresponding power
of \(\tau\) and dividing by its index. The central action fixes the
modification positions when applied to both bundles. Taking a local
\(\ell^n\)-th root of the line, the failure of a root of this scalar to be
fixed by \(\tau\) computes precisely the mixed component of the Kummer
boundary. In particular the mixed difference on the convolution is pulled back
from the moving divisor separately on each first central degree. There is no
need for a global root of the line. This operation commutes with the creation and contraction maps by naturality of the difference under the central
automorphism.

The infinitesimal operator that acts diagonally on the first
representation is therefore \(dV_{\rm ad}(\widetilde\omega)\), where \(\widetilde\omega\) pairs with every \(\mu\) by the displayed bilinear
expression. It belongs to the fixed Levi center by Levi Weyl and diagram
invariance, and lies in \(\mathfrak d\) for the determinant representation of
the adjoint group. We take \(D\) factoring through that group throughout. The
retraction recovers \(\widetilde\omega\), then the two projections give
\(\omega\). Its pairing with \(\lambda\) is unchanged because \(\lambda\) kills
the removed fixed central directions. This proves \eqref{pi:positive-wall-2}.
Only the mixed term can contribute since each cyclic group has cohomological
dimension one.

Let \(D_0\) be an inducing projective. In maps from \(D_0\) to the
fiber of this constant-coefficient insertion on \(D_0\), on inertia, the
identity has lifts \(e\) by projectivity. Their differences are
\(\operatorname{End}(D_0)\otimes\mathfrak a_0\) on the inertia edge. For any
lift, with \(F_0\) this fiber functor, one has
\begin{equation}\label{pi:positive-wall-3}
F_0(a)e-ea=\pm a\otimes\omega .
\end{equation}
Here the notation \(a\) includes its endomorphism of \(D_0\). Restriction to
\(\langle a\rangle\) detects that endomorphism space, and the edge still
injects by vanishing of negative Hom. Indeed after the two-term inertia
calculation, pull the source back from constant cochains. On the inertia
degree-one component the mixed class gives the extension with matrix
of \(a\) equal to
\(\left(\begin{smallmatrix}a&a\otimes\omega\\0&a\end{smallmatrix}\right)\)
on \((D_0\otimes\mathfrak a_0)\oplus D_0\), with the first diagonal entry
acting also on the indicated coefficient. A lift induces an equivariant
splitting there. Translation by the coefficient functor acts diagonally,
whereas precomposition with \(a\) on an equivariant splitting gives the
triangular action. Their difference is \eqref{pi:positive-wall-3}, with the
sign depending on the fiber convention.

\subsubsection{Maps between the two inductions, with inertia}\label{pi:positive-wall-s4}

For \(X,Y\in\{U,W\}\) we have
\begin{equation}\label{pi:positive-wall-4}
{\rm RHom}(X,\chi_V^{-1}Y)=
\begin{cases}
R_c[-2]&X=Y=W,\\
0&\text{otherwise}.
\end{cases}
\end{equation}
Indeed \(\chi_V^{-1}U\) is nonbasic shriek and \(\chi_V U\) is nonbasic sharp by the degree
test (\S\ref{pi:rank-one-translation-s4}), since the dynamic parabolic for the
\(\chi_V\)-translation is the one defining \(U\). Thus no basic source maps to
\(\chi_V^{-1}U\), and \({\rm RHom}(U,\chi_V^{-1}W)={\rm RHom}(\chi_V U,W)=0\). The claims on completed
inputs follow from the residue cases by compact stratum detection as in the
negative map (\S\ref{pi:rank-one-translation-s6}). On the remaining test the
two triangles give
\[
{\rm RHom}(W,\chi_V^{-1}W[2])
\simeq {\rm RHom}(C,\chi_V^{-1}E[1])
\simeq {\rm RHom}(C,C)=R_c
\]
using \(E\simeq \chi_V C[-1]\) and the projective table there. The first isomorphism
from right to left uses the two \emph{outer maps} in
\eqref{pi:positive-wall-1}.

In maps from \(X\) to \(T_{\mathfrak d_L}Y(1)\) take inertia cochains and the
generalized Frobenius part with eigenvalue reducing to 1. Denote the resulting
cohomology by \(\mathcal H^i(X,Y)\). Then
\begin{equation}\label{pi:positive-wall-5}
\mathcal H^1(X,Y)=\operatorname{Hom}(X,Y)\otimes\mathfrak a_0,
\qquad
\mathcal H^2(X,Y)\xrightarrow{\sim}\operatorname{Hom}^2(X,\chi_V^{-1}Y).
\end{equation}
The second map forgets descent and selects the line.
Use the discretized inertia of \cite[\S\S4 and 6]{iiaMS}.
After wild averaging take the two-term resolution for a tame
generator $\tau$, equivalently the pro-$\ell$ generator after
prime-to-$\ell$ averaging. Nontrivial finite eigenvalues give
acyclic terms and on the rest $\tau-1$ differs from its nilpotent
logarithm by an invertible factor. Geometric Frobenius on the
second column uses $1+\tau+\cdots+\tau^{q-1}$ followed by
Frobenius by cocycle pullback. This cancels the twist on the
inertia edge with the Kummer convention of
\eqref{pi:positive-wall-2}. Thus at residual value one the two
columns use $\chi_V^{-1}$ and $\mathfrak a_0$ respectively, with unipotent
operators retained. By \eqref{pi:positive-wall-4} and projectivity
the only contributions have geometric degrees two and zero
respectively. This proves both edge identifications as bimodule
maps on all four pairs, since $K$ fixes the constant line.

Use the fiber \(F(Y)\) of the moving insertion \(x^L_Y\). Maps from
\(X\) to that fiber on inertia give on the same Frobenius part an exact
sequence
\begin{equation}\label{pi:positive-wall-6}
0\longrightarrow\mathcal H^1(X,Y)\longrightarrow
\mathcal D(X,Y)\longrightarrow\operatorname{Hom}(X,Y)
\xrightarrow{x^L}\mathcal H^2(X,Y).
\end{equation}
Here $\mathcal D$ means degree zero on this fiber,
using descent of the insertion. The initial zero is negative
vanishing. To justify completion, start with compact
projectives. Left and right scalar actions agree on geometric
Hom by naturality with coefficients, and on smooth Hom.
Their difference ideal thus has square zero on the two inertia
pieces and cube zero on the displayed extension. All pieces are
finite by \S\ref{pi:finite}. The two topologies are cofinal by
binomial expansion, so flat completion is exact, also in the
inducing calculation. Residual Frobenius selection is exact by
Hensel projectors for the product of the annihilating monic
polynomials on the pieces. Both actions preserve this selection,
so completed summands are allowed. No splitting on the moving
fiber has been used.

On \(U\) the identity has a lift \(e_U\) by
\eqref{pi:positive-wall-4}--\eqref{pi:positive-wall-6}. With \(t\) the action
of \(a\) induced from the Levi, \eqref{pi:positive-wall-3} gives
\begin{equation}\label{pi:positive-wall-7}
t_*e_U-e_U t=\pm t\otimes\omega
\quad\text{in }\mathcal H^1(U,U).
\end{equation}
To see this retain the height filtration for the moving packet. The insertion
starts in the zero grade of the unit and respects the cuts by restriction of
coefficient maps on the final modification, as in the filtered comparison
(\S\ref{pi:filtered-induction-s2}). For a test from \(U\) the strictly positive
grades have zero Hom in every degree by the semistable degree inequality. The
same vanishing on inertia follows from the two rows. Thus one may lift the
fiber calculation to the cut at zero and project to its last grade, then to the
constant \(\mathfrak a_0\). This is the projected map calculated in
\eqref{pi:positive-wall-2}--\eqref{pi:positive-wall-3}. The map on the first
group in \eqref{pi:positive-wall-5} for this test is the identity on the
constant line: the constant inclusion on the geometric edge is the semisimple
coefficient projector with one surviving grade, namely this same Levi
inclusion, since \(K=K_M\). The finite filtered projector argument of the cuts
(\S\ref{pi:filtered-induction-s3}) applies to that geometric edge. The arrow
\(t\) is induced, so the projection respects its two actions. Compare the
projected lift with one induced from \eqref{pi:positive-wall-3}. Their
difference on the constant edge commutes with the central scalar \(t\). This
proves \eqref{pi:positive-wall-7}, also on the indicated summand by completing
the two calculations. No filtration compatibility of \(j\) or \(k'\) is used.

\subsubsection{The derivative at the closed point}\label{pi:positive-wall-s5}

We detect the obstruction to lifting the identity of \(W\) on the closed
fiber, and the order of the operations matters. Reduce the mapping
\emph{complexes} defining \eqref{pi:positive-wall-6} by derived tensor product
with the residue field \(k\) of \(R\), acting by precomposition, and take the
residual Frobenius part at \(1\). Write \(\overline{\mathcal D}\) for degree
zero of the reduced fiber, \(\overline{\mathcal H}^i\) for the reduced inertia
cohomology and \(\overline{\operatorname{Hom}}=k\otimes_R\operatorname{Hom}\).
Note that \(\overline{\mathcal D}\) need not be the reduction of
\(\mathcal D\).

The arrows still act on this construction. The endomorphism algebra of
\(U\oplus W\) is concentrated in degree zero by
\eqref{pi:rank-one-translation-3}. Restricting the mapping functors to these
sources gives complexes of right modules over this algebra, with \(R\) in its
center; here the derived endomorphism algebra may be replaced by its
truncation through degree zero, and then by its zeroth cohomology, to which
that truncation is quasi-isomorphic. As above, completion on the source side
uses flat extension from projective generators followed by passage to the two
summands, and postcomposition acts by module maps. Hence the two actions of
arrows still commute after the finite Koszul complex of a regular system of
parameters is applied, and the other residual Frobenius parts stay separated
at each cone. We never identify the left and right scalar actions on lifts.

Write \(A(X,Y)\) for the residual inertia complex whose cohomology
\(\mathcal H^i(X,Y)\) occurs in \eqref{pi:positive-wall-5}. Its truncation
triangle has the outer terms \(\mathcal H^1(X,Y)[-1]\) and
\(\mathcal H^2(X,Y)[-2]\). The first group is free over \(R\) by
\eqref{pi:positive-wall-5} and \eqref{pi:rank-one-translation-3}. By
\eqref{pi:positive-wall-4} the second vanishes except at \((W,W)\), where it is
\(R_c=R/(s)\), resolved by \(R\xrightarrow{\,s\,}R\) in degrees \(-1\) and
\(0\). Applying \(k\otimes_R^{\mathbf L}(-)\) on the source side therefore gives
\[
 0\longrightarrow k\otimes_R\mathcal H^1
 \longrightarrow\overline{\mathcal H}^1
 \longrightarrow\operatorname{Tor}_1^R(k,\mathcal H^2)
 \longrightarrow0,\qquad
 \overline{\mathcal H}^2=k\otimes_R\mathcal H^2 ,
\]
and there is no other cohomology. These maps are natural for the two actions
of arrows, by functoriality of truncation and by the module structure of the
preceding paragraph. For the target \(Y\) without the insertion the residual
inertia complex is \(\operatorname{Hom}(X,Y)\) in degree zero: inertia acts
trivially on the constant leg, and the degree-one inertia edge has Frobenius
eigenvalue \(q\), which is different from \(1\). This group is free of rank one
over \(R\). Reducing the fiber triangle in the same way therefore gives, for
every pair \(X,Y\in\{U,W\}\), an exact sequence
\[
 0\longrightarrow\overline{\mathcal H}^1(X,Y)
 \longrightarrow\overline{\mathcal D}(X,Y)
 \longrightarrow\overline{\operatorname{Hom}}(X,Y)
 \xrightarrow{\,x^L\,}\overline{\mathcal H}^2(X,Y).
\]
On each of the three pairs other than \((W,W)\) the first term is naturally
\(\overline{\operatorname{Hom}}(X,Y)\otimes\mathfrak a_0\). On \((W,W)\) it has
the additional quotient \(\operatorname{Tor}_1^R(k,R_c)\), which comes from
\(\mathcal H^2(W,W)\) in degree two and lies in total degree one. We use no
splitting of this quotient.

Suppose now that \(x^L_W\) does not generate \(R_c\). Then its reduction
vanishes, so the last arrow of the sequence on \((W,W)\) kills the identity of
\(W\), and we may choose a lift \(e_W\in\overline{\mathcal D}(W,W)\) of it. On
\((U,U)\) use the image of the lift \(e_U\) of \S\ref{pi:positive-wall-s4}. For
an arrow \(f:X\to Y\) over \(R\) put
\[
 \partial(f)=f_*e_X-e_Y f\in\overline{\mathcal H}^1(X,Y).
\]
The two middle terms cancel on composing, so that
\(\partial(gf)=g_*\partial(f)+\partial(g)f\). In particular
\[
 \partial(s\,1_U)=k'_*\partial(j)+\partial(k')j=0 .
\]
Indeed both products involve only the two off-diagonal groups and the group of
\((U,U)\), so the extra term on \((W,W)\) does not enter; in the reduced
bimodule \(\overline{\operatorname{Hom}}\otimes\mathfrak a_0\) each product is
a multiple of the reduction of \(k'j=s\), which is zero. By the same product
rule \(\partial\) vanishes on \(sR\,1_U\), and it vanishes on constant scalars
by linearity. The action of \(a\) on the universal twist is
\(t=t_0\exp(cs)\) with \(t_0,c\ne0\), by the choice of \(\lambda\). Thus
\(t\in t_0+sR\), which forces \(\partial(t)=0\), whereas
\eqref{pi:positive-wall-7} gives \(\partial(t)=\pm t_0\otimes\omega\ne0\).
This contradiction shows that \(x^L_W\) generates \(R_c\), and proves
\eqref{pi:positive-wall-1}. \hfill\(\square\)
\space
\subsection{Resolving a projective cover by parabolic inductions}\label{pi:geometric-generators}

Every completed projective cover on a basic class is built by cones,
sums and summands from parabolic inductions of twisted generic
projectives of Levi subgroups at elliptic semisimple parameters
(Lemma~\ref{pi:geometric-generators-result1}). The key point is that at
a nonelliptic semisimple parameter every irreducible representation of \(G_b(F)\) lies in the Eisenstein summand
of Hamann, Hansen and Scholze \cite{piHHS}.

Work at a semisimple parameter $\theta$ with
$K=Z_{\widehat G}(\theta)$ and $Z=Z(\widehat G)^\Gamma$. Call $\theta$ elliptic
if $K^\circ=Z^\circ$. Equivalently it factors through no proper
Levi. Indeed a torus strictly larger than the fixed connected
center gives a proper Levi by taking a generic rational direction
and making it dominant. Conversely a proper Levi supplies just
such a torus. This notion concerns the semisimple parameter alone.

\subsubsection{Maps to an irreducible representation of an inner form}\label{pi:geometric-generators-s1}

Use the characteristic-zero orthogonal decomposition into the
cuspidal and Eisenstein summands of the bundle category
\cite[Theorem 1.3.2 and discussion following it]{piHHS}.
The latter is generated under colimits by proper shriek
inductions. The former has basic support and zero Jacquet modules. We use
the quasi-split presentation, including its basic strata for the inner
forms. The coefficient field \(k=\overline{\mathbb Q}_\ell\) of
\S\ref{pi:one-leg} is exactly that of \cite[Theorem 1.3.2(3)]{piHHS}, with
the relative realization on p.~8 there, and the chosen identification of
\(k\) with \(\mathbb C\) merely transports these assertions. In particular
both summands are closed under retracts, and projection to either summand
preserves compactness, since it is a direct summand of the identity.

We claim that the extension by zero of an irreducible representation $\pi$ at a
nonelliptic $\theta$ lies in the Eisenstein summand.
Finite Hecke coefficients preserve this summand by the ordered
filtration of \S\ref{pi:filtered-induction}. Here it suffices to
start with basic inputs since shriek extension from a Newton
stratum is itself induction from its basic Newton group and
induction is transitive. The dual coefficient then preserves the
orthogonal summand as well. This applies also to the open localizations and representations of \S\ref{pi:tempered-column-s1}.
Indeed on a scalar torsion object the constant bundles of the
frame are summands of ambient representations and generate the
quasi-coherent coefficients by exact tests on isotypic components on the chart. Both summands are closed under colimits and retracts.

The basic extension of $\pi$ is indecomposable by restriction, so it lies entirely in one
summand. Suppose it is cuspidal. Then \(\pi\) is supercuspidal by \cite{piHHS} and
exact Jacquet restriction. By Theorem~\ref{pi:ordinary} and the discrete-series criterion it becomes
tempered after a central real twist. We can make this adjustment on the ambient
bundle category. Unramified characters from rational characters act by pullback
from tori, and commute with induction and restriction with the corresponding
Levi twists by the projection formula. Their real span gives all central real
directions. Ellipticity of the semisimple parameter is unchanged.

At the adjusted semisimple parameter let \(p\) be the generic member of the unique
bounded completion. Put \(P\) equal to basic extension followed by localization
to the open orbit of this completion. By the open action and its order on
irreducible representations (\S\ref{pi:tempered-column-s1}) some coefficient of \(P\pi\) has \(Pp\)
as a direct summand, by tensoring the dual enhancement by its dual. Moreover
\(Pp\ne0\) by full faithfulness there. It follows that \(Pp\) lies in the
cuspidal summand. The original basic extension of \(p\) is indecomposable and
localization also preserves the Eisenstein summand, so this extension itself
must be cuspidal. But a generic irreducible representation at a nonelliptic semisimple parameter is not
supercuspidal. In fact choose a proper Levi in which the semisimple
parameter is elliptic, take the generic member there and induce. By heredity and generic
uniqueness (\S\ref{pi:weights-and-seeds-s4}) the resulting generic constituent
is \(p\). This contradicts \cite{piHHS}. Thus \emph{every} irreducible representation of \(G_b(F)\) at a nonelliptic
semisimple parameter lies on the Eisenstein side.

\subsubsection{Passage to projective tests}\label{pi:geometric-generators-s2}

\begin{lemma}\label{pi:geometric-generators-result1}
Every completed smooth projective cover on a basic class,
extended by zero, is obtained by finite sums, cones, shifts and
summands from
\begin{equation}\label{pi:geometric-generators-2}
 \mathsf E_P^G u_{c,!}^{M}D_{\rho},\qquad
 \widehat M=Z_{\widehat G}(T),\qquad K_M=Z_K(T),
\end{equation}
where $T$ is a maximal torus of $K^\circ$. Use all parabolic
positions, including $G$ when $\widehat M=\widehat G$, and the aligned
lift $\theta_M$. Here $D_\rho$ is the translate of the generic projective by a representation of $K_M$ of character $-c$ on
$Z_M=Z(\widehat M)^\Gamma$, in the indicated basic degree.
\end{lemma}
\begin{proof}
A compact smooth generator extended by zero splits into its
two orthogonal projections. They are compact as retracts. On
passing to the scalar completion the splitting remains
orthogonal, since maps of compacts undergo flat base change.
A projective cover is a summand of finite sums of such completed
generators. It has local endomorphism ring and maps nontrivially
to its simple head. For a nonelliptic semisimple parameter it must therefore
come from the Eisenstein projection. Indeed maps from the
cuspidal projection to the head vanish already before completion,
and the head has the residue scalar action.

Proper shriek induction preserves compacts
\cite[Theorem 3.1.2]{piHHS}. Hence the compact Eisenstein
projection belongs to the thick closure of the inductions of
compact Levi inputs, by taking compacts in the category generated
under colimits. Resolve each such input on its finite set of
strata by localization and write every shriek term as induction
from a basic class by the opposite Newton parabolic
\cite[Corollaries 2.2.5 and 2.2.14]{piHHS}. Combine the inductions
in stages. After completion split the finite algebra of every
contributing basic block into the factors over the chosen
point, using \S\ref{pi:connected-support-s2}. The completed
terms are built from the projective covers at those lifts.
The scalar passage for these functors is detailed in
\S\ref{pi:compact-comparison-s1}. Induction on semisimple
rank now ends at basic covers at elliptic semisimple parameters.

The connected fixed Levi center of any surviving elliptic lift is a maximal
torus of \(K^\circ\): any larger torus would still centralize it and hence lie
in that Levi, contradicting ellipticity there. Conjugacy and the rational based
transporter (\S\ref{pi:inner-support-s3}) give exactly the placements in
\eqref{pi:geometric-generators-2}. The argument concerns the semisimple
parameter alone. Conversely \(K_M=Z_K(T)\) has connected component \(T\), which is the
fixed connected center of that Levi by construction. The real direction
centralizes the whole section and is central in \(K^\circ\), hence in \(T\).
After removing it the space \(V\) of the chart of the Levi is zero by boundedness. Its
derived connected stabilizer is trivial. By the tempered extension calculation
(\S\ref{pi:tempered-column-s1}) and the exact tensor action at a fixed semisimple parameter on completed
projectives (\S\ref{pi:connected-support-s2}), the completed category in this
Levi consists of the separate power series projectives with the representations of \(K_M\),
including the central degrees. Indeed \(K_M\) centralizes \(T\), so the
coefficient action on the matrix variables is trivial. At the residue the
action on the generic irreducible representation gives each dual enhancement \(\rho\) once. Projectivity and the
dual coefficient adjunction against irreducible representations give exactly the corresponding
completed cover. This gives exactly \eqref{pi:geometric-generators-2}.
\end{proof}
\space
\subsection{Maps from the generic projective in all chambers}\label{pi:chamber-tests}

Let \(X\) be the basic extension of the generic projective at a semisimple
parameter \(\theta\), and let \(Y_p(\rho)\) be the parabolic induction, for the
chamber \(p\), of a twisted generic projective of the minimal Levi, as defined
below. For every chamber \(p\) the complex \({\rm RHom}(X,Y_p(1))\) is a free
line in degree zero over the twist ring \(R\) \eqref{pi:chamber-tests-1}. For
a coefficient \(\rho\) homogeneous of weight \(\mu\) the test vanishes if
\(\mu(h)>0\), where \(h=-H\) is the logarithmic direction of geometric
Frobenius, and for the chambers refining \(-h\) it vanishes whenever
\(\mu(h)\ne0\) (Theorem~\ref{pi:chamber-tests-result1}). At this latter
endpoint the framed modules of the inductions from \(L_0\) in
\eqref{pi:chamber-tests-5}, in particular that of \(Z_-\), are supported on
\(N=0\).

Use \(K=Z_{\widehat G}(\theta),\ T\subset K^\circ,\ \widehat M=Z_{\widehat G}(T),\ K_M=Z_K(T)\)
at any semisimple parameter as in the generator calculation
(\S\ref{pi:geometric-generators-s2}), on the quasi-split presentation. Write
\(Z=Z(\widehat G)^\Gamma\), \(Z_M=Z(\widehat M)^\Gamma\). We allow disconnected \(K\)
and arbitrary dual enhancements. Write \(\theta=r|\cdot|^H\), with bounded \(r\), and
take \(h=-H\). Remove a common real central twist when measuring directions.
Thus the real part of geometric Frobenius has logarithmic direction \(h\) in
base \(q\). Put \(\widehat L_0=Z_{\widehat G}(h)\), so \(K\subset\widehat L_0\) and
\(\theta_{L_0}\) is bounded up to central twist. The vector space \(V\) of
logarithms on the completed chart (\S\ref{pi:diagonal-frame}) has negative
\(h\)-weights, its opposite \(V^+\) has positive \(h\)-weights, and \(\mathfrak
k\) has weight zero. These statements just use absolute values on the three
spaces. Denote the two opposite outer parabolics given by \(h,-h\) by
\(P_h,P_{-h}\). Thus \(P_{-h}\) is \emph{standard in the positive Langlands
direction}. When \(h\) is real one can work with its rational face, taking a
rational point fixed by \(K\) for any required algebraic height. Indeed the
fixed central apartment and the face are rational, and the zero and strict root
inequalities agree. Tests at the original \(h\) itself use the real values on
the lattice, even if irrational.

Let \(p\) denote a full chamber of the relative roots in \(T\), with parabolic
\(P_p\) of Levi \(M\). For the generic Levi projective \(D_1\) at
\(\theta_M\) and \(\rho\in{\rm Rep}(K_M)\), set
\[
Y_p(\rho)=\mathsf E_{P_p}T^M_\rho u_{M!}D_1,\qquad
R=k[[\mathfrak t]],\qquad X=u_{0!}Q .
\]
Here \(Q\) is the cover of the unique generic irreducible representation at \(\theta\) and
\(u_{0!}\) denotes the basic extension from the trivial class. On a homogeneous \(\rho\),
write \(\mu\) for its \(T\)-weight. Central degree \(-\rho|_{Z_M}\) in the
isocrystal convention is the positive degree \(\rho|_{Z_M}\) of \(\rho\), as a dual enhancement, on the
curve. Use
the normalization in the basic restriction formulas
\eqref{pi:filtered-induction-4}.

\subsubsection{The generic cover}\label{pi:chamber-tests-s1}

Let \(Q_0\) be the corresponding generic projective of \(L_0\) on the fixed lift. Then
\begin{equation}\label{pi:chamber-tests-1}
Q\simeq i_{P_h}Q_0,\qquad
{\rm RHom}(X,Y_p(1))\simeq R
\end{equation}
in degree zero. On an adjacent critical crossing from the \(h\)-side to the
opposite side the inner arrow \(j\) in the wall theorem
\eqref{pi:rank-one-translation-1}, followed by outer induction, acts invertibly
on this \(R\)-line. More generally with \(\rho\) trivial on \(Z_M\) the
line in \eqref{pi:chamber-tests-1} is tensored by \(\rho^{K_M}\).

First the Whittaker dimension of an admissible finite-length module agrees with
the inverse-datum dimension of its smooth dual, also without a unitarity
hypothesis. Both are additive by exactness. On every positive standard use
heredity, duality of normalized induction, and the unitary identity after
removing the central real twist on the Levi, since the smooth dual of an admissible unitary representation
is its complex conjugate on compact invariants. The standards span by positive subtraction
(\S\ref{pi:positive-quotient}). This proves the assertion. At any scalar point
the functor of Whittaker coinvariants on the finite-length part is represented
by the completed generic projective: the exact functor has dimension one at
just the generic irreducible representation by generic uniqueness
(\S\ref{pi:weights-and-seeds-s4}). On a finite scalar quotient it is tensor
with its right module on the regular module, since finite presentations
suffice. This module is projective by exactness. The residues determine its
dual projective, and the identifications on successive quotients can be lifted
by projectivity and Nakayama. This argument only uses dimensions, with no
preferred generator of a Whittaker line.

All the irreducible representations at the lift to \(L_0\) are tempered up to that common
central twist, since the space \(V\) of its chart is zero. In fact every supercuspidal
support at this lift comes from an elliptic semisimple parameter of its inducing Levi.
The real part is central on the whole group \(L_0\), hence so on every aligned
Levi. The supercuspidal is discrete after untwisting, with zero Deligne element
by boundedness of its semisimple parameter. Theorem~\ref{pi:ordinary} now implies ellipticity. In particular these
members occur in unitary inductions after untwisting.

Induction by \(P_h\) carries \(Q_0\) to a compact projective on the ambient
completed block by exact opposite Jacquet adjunction and finiteness of the map
on block centers. It has the same endomorphism algebra as \(Q_0\). To check
this use the Jacquet module for \(P_{-h}\) on that induction and project to the
fixed \(L_0\)-point. The identity cell gives exactly the input. In every
other cell any surviving inducing constituent has real part transported from
\(H\) by that position. Indeed for any irreducible input one may first take the full
induction from its elliptic supercuspidal support. The geometric lemma on this
full induction leaves only transports of the whole supercuspidal Levi.
Equivalently on a Jacquet module of the irreducible representation inside \(L_0\), all the
surviving subquotients have real part \(H\) in the refined position since the
transported unitary support has zero real part after untwisting. By scalar
compatibility the \(L_0\)-point after the remaining induction can agree with
the fixed lift only if the transport carries \(H\) to \(H\), up to
\(\widehat L_0\). Its Weyl stabilizer is the Weyl group of this Levi, so the
double coset is the identity. This proves the assertion on irreducible representations and
extensions. The unit identifies the surviving term by second
adjointness (the open opposite cell, with its normalized integral). One may
equivalently use the endomorphism count on successive finite inducing
quotients: the Jacquet filtration has the single term, so the comparison via
induction is injective by faithfulness and onto by the same dimension. For
completed projectives take the limit, using finiteness and the cofinal
topologies of the compact comparison (\S\ref{pi:connected-support-s2}). Thus
the induced projective is indecomposable.

The induction of the generic irreducible representation in \(L_0\) for \(P_h\) has the ambient
generic irreducible representation as quotient. Its dual is positive standard and contains the
corresponding generic subquotient by the dimension assertion. By \cite[\S6,
Theorem 6.9]{piSo1}, with positive characteristic allowed on p.
31~\cite{piSo1}, this is a submodule. Dualize and use uniqueness. This proves
the first assertion of \eqref{pi:chamber-tests-1}. When the real part is
central, it is the identity assertion.

For the other assertion of \eqref{pi:chamber-tests-1} use the basic
comparison. The input on \(M\) is the universal supercuspidal twist at the
generic position. The finite twist quotients have exact Whittaker coinvariants
of the length of the quotient and one generator, by reduction to the residue
and heredity. With \(\rho\) of trivial Levi degree use the independent summands
of the elliptic Levi, of which precisely the trivial representation contributes. Taking
the limit gives \eqref{pi:chamber-tests-1}. At a critical wall the inner \(j\)
has cone the non-tempered head family \(C\) in the generic wall calculation.
Its residue has no Whittaker coinvariants, since the generic member there is
the bounded one. Thus \(j\) is invertible on the Whittaker lines, also after
further induction by heredity. For instance on the residue of the two inducing
projectives the cone has two cohomology groups with that same nongeneric irreducible representation. This proves the integral assertion by Nakayama.

\subsubsection{Vanishing in all chambers}\label{pi:chamber-tests-s2}

\begin{theorem}\label{pi:chamber-tests-result1}
For every \(p\) and every homogeneous \(\rho\),
\begin{equation}\label{pi:chamber-tests-2}
\begin{aligned}
{\rm RHom}(X,Y_p(\rho))=0 &\qquad \text{if }\mu(h)>0,\\
{\rm RHom}(X,Y_p(\rho))=0 &\qquad \text{if }p\text{ refines }-h
\text{ and }\mu(h)\ne0 .
\end{aligned}
\end{equation}
\end{theorem}

The proof is a descending induction on the outer parabolic degree at
each crossing of a wall.

Unless the weight on \(Z\) is trivial the test is zero by components. Work in
the degree-zero component. For every \(c\in\overline p\) we have
\begin{equation}\label{pi:chamber-tests-3}
{\rm RHom}(X,Y_p(\rho))=0
\quad\text{if }\mu(c)>0
\end{equation}
by the semistable reduction inequality (\S\ref{pi:open-matrices-s2}). For a
real \(c\) use rational approximation. This is valid for arbitrary finite jets
of the input and for its completed test, by restriction of the correspondence
over the basic open. In particular \eqref{pi:chamber-tests-2} starts at every
refinement of \(h\) and its second assertion follows from the first and
\eqref{pi:chamber-tests-3}.

The geometric positive operation \(x^G_X\) is zero. Indeed it belongs to
\(V^+\), whose weights are strictly positive at \(h\). The source is a summand
of \(Y_{p_+}(1)\) for a refinement of \(h\): this follows from
\eqref{pi:chamber-tests-1} and the occurrence of the generic member in the
unitary inner induction at \(L_0\), after removing the central real twist. On
the latter \(Y_{p_+}(1)\), apply the finite parabolic cuts to \(V^+\). All
pieces have zero basic restriction by \eqref{pi:chamber-tests-3}, with the
coefficient projector taken by the filtered comparison
(\S\ref{pi:filtered-induction-s3}). Equivalently first take the full outer
\(P_h\) and then the inner induction. This proves the asserted zero.
Consequently for any geometric target the positive operation on maps
\emph{from} \(X\) is zero by naturality. This applies to maps in all degrees,
also after further coefficient operations.

For a prescribed chamber start in a refinement of \(h\) with the prescribed
signs on every ambient root vanishing at \(h\). Take a minimal gallery between
the two chambers. Every wall crossed is nonzero at \(h\). In the common outer
parabolic \(P'\) let \(L\) be the enlargement of \(M\) by that wall. Then
\(K_L=K_M\): the real direction in \(L\) has centralizer \(\widehat M\) there.
In particular all representations of \(K_M\) can be used as single-height inner
\(L\)-coefficients. The two inner inputs before applying \(T^L_\rho\) are the
two projectives of the rank-one calculation, by the central Newton
comparison and the placement of \(H\). On a noncritical wall they are
isomorphic over \(R\). This carries all the tests by the single-height
comparison and transitivity. On a critical wall write \(p,q'\) for the adjacent
chambers, \(p\) on the \(h\)-side, so the two inner objects are \(U,W\) in that
order. Write \(\alpha\) for the \(T\)-weight of \(\chi_V^{-1}\), with
\(\alpha(h)>0\). Use \(q'\) for the name of a chamber to distinguish it from
the residue cardinality.

Suppose \eqref{pi:chamber-tests-2} holds on \(p\) for all these coefficients.
For \(\mu(h)>0\), the map of cohomology induced by
\begin{equation}\label{pi:chamber-tests-4}
\mathsf E_{P'}T_\rho^L x_W^L:\quad
Y_{q'}(\rho)\longrightarrow Y_{q'}(\rho\otimes\chi_V^{-1})[2]
\end{equation}
is an isomorphism on maps from \(X\). Indeed the factorization of the positive
arrow \eqref{pi:positive-wall-1} has two outer arrows with cone given up to
shift by \(U\) or \(\chi_V^{-1}U\). Their tests vanish since both \(\mu(h)\) and
\((\mu+\alpha)(h)\) are positive. All arrows here are on compact objects, with
the inducing twist ring retained.

Choose an integral height \(c\) in the relative interior of the common outer
face. For a wall of rank one modulo the center in the ambient group we may use
the zero height. We know the \(q'\) vanishing when \(\mu(c)>0\) by
\eqref{pi:chamber-tests-3}. Assume now it is known at \emph{every greater
value} than \(\mu(c)\) with weight positive on \(h\). We show the map on
cohomology of \eqref{pi:chamber-tests-4} is zero.

At this step take finite twist jets \(W_n\) obtained from the supercuspidal
twist by killing the \(n\)-th powers of a full regular parameter system in
\(R\). Work with the outer induction of \(T_\rho^L W_n\). On the ambient
adjoint packet apply the filtered insertion and select \(V^+\). The unit
source is in degree zero for the outer filtration. The selection is allowed by
the filtered projector construction on the finite scalar bound. Thus the
map lifts to the cut at zero. Its image in the total target on maps from \(X\)
is zero by the source vanishing. \emph{Every grade above zero has zero test as
well.} In fact such a grade comes from \(V^+|_{K_L}\) with a \(T\)-weight
\(\gamma\) satisfying \(\gamma(c)>0\). Since \(\gamma(h)>0\), after the inner
single-height comparison its test is the \(q'\)-test on a jet with weight
\(\mu+\gamma\), zero by the descending hypothesis. Decompose multiplicities as
\(K_M\)-modules throughout. Vanishing on completed objects implies vanishing on
these jets, which are finite successive cones of the twist parameters. The
graded description follows from \eqref{pi:filtered-induction-2} of the filtered
comparison (\S\ref{pi:filtered-induction-s2}) for the outer induction and then
the inner one. Selection by the finite projector simply selects the restricted
grade of the coefficient.

Hence the inclusion of the cut at zero into the total induces an isomorphism on
the test. The projection of the insertion to grade zero is therefore zero on
that test. At \(c\)-weight zero the positive subspace consists exactly of the
line \(V^*\) of \(L\). The projection is the inner insertion on \(T^L_\rho
W_n\) by comparison of cups (\S\ref{pi:positive-wall-s2}). It commutes with the inner representation. Thus it is the jet version of \eqref{pi:chamber-tests-4} as a
geometric operation. This proves the required zero on finite jets.

Postcompose with the projections to the target jets.
By naturality on $W\to W_n$ and the inner tensor identity these
are the zero jet operations precomposed by the source projections.
They jointly detect the map by \S\ref{pi:compact-comparison-s1},
also for the basic restriction used at the initial chamber.

This proves that \eqref{pi:chamber-tests-4} acts both invertibly and by zero on
the completed test. Thus that test is zero. Descending induction is valid since
the \(c\)-values are integers, bounded above on possible nonzero tests, and at
\(c=0\) there are no higher grades. This finishes the gallery and proves
\eqref{pi:chamber-tests-2}. \hfill\(\square\)

\subsubsection{The opposite endpoint}\label{pi:chamber-tests-s3}

Use the framed spectral module
\[
\mathcal W(Y)=\underline{\rm RHom}(X,Y),\qquad
(D\otimes\mathcal W(Y))^K={\rm RHom}(X,T_DY)
\quad (D\in{\rm Rep}(K)).
\]
It is a module for the coordinate ring \(\mathcal B\) of the completed
incidence \eqref{pi:diagonal-frame-1}, with the residual operator \(z\) and
vector operator \(N\). Indeed take the regular coefficient with the commuting
translation and its multiplication, or the right adjoint of the action on the
fixed compact \(X\) from quasi-coherent modules on the affine quotient. These
agree by testing on free equivariant modules. They are exact on triangles,
commute with sums by compactness, and have the tensor identity for every finite
\(K\)-module by rigidity. The action on complexes uses the spectral action on the chart. In characteristic zero the equations there give a
classical complete intersection. In particular a module with cohomology in
degree zero only is identified in the derived category by the module
with its operators.

Put \(Z_-=u_{0!}i_{P_{-h}}Q_0\). For any completed projective \(D_0\) at
the \(L_0\)-lift, on any basic degree in \(L_0\), we have
\begin{equation}\label{pi:chamber-tests-5}
\mathcal W(\mathsf E_{P_{-h}} u_{L_0!}D_0)
\simeq i_*\mathcal W_0(u_{L_0!}D_0), \qquad
\mathcal W(Z_-)\simeq i_*\mathscr R,\quad
\mathscr R=k[\mathfrak k]\otimes_{k[\mathfrak k]^K}
\widehat{k[\mathfrak k]^K}_0 .
\end{equation}
Here $i$ includes $N=0$ and $\mathcal W_0$ uses $Q_0$ on $L_0$.

\emph{The weight-zero test.}
For any inducing input $Y$ at the chosen lift supported in
$h$-degree zero and any representation $D$ of $K$ of $h$-weight zero,
\[
 {\rm RHom}(X,T_D\mathsf E_{P_{-h}}Y)
   \simeq {\rm RHom}(u_{L_0!}Q_0,T_D^{L_0}Y).
\]
Use finite scalar tests first. Since $K\subset\widehat L_0$,
the outer cut has just one grade for each irreducible representation
and moves it inside. Only degree zero on
$Z_{L_0}=Z(\widehat L_0)^\Gamma$ contributes on either side.
Indeed, for a reduction of the semistable bundle in the trivial
ambient basic class, the dominant inequalities together with the zero
pairing with the interior direction $-h$ force equality in each
omitted direction. The ambient degree
is zero and the kernel of $X^*(Z_{L_0})\to X^*(Z)$ is free
on the omitted coroot orbits by \S\ref{pi:rank-one-translation-s4}.
On the right use components. In that degree
\eqref{pi:filtered-induction-4} computes the outer basic
restriction as the parabolic induction $i_{P_{-h}}$ of the inner basic restriction.
The identity follows by exact Whittaker heredity with the
open-cell normalization of \eqref{pi:chamber-tests-1}, natural
also on complexes by exactness. This argument allows nonbasic
$Y$. It respects $z$ since these free entries have weight zero
and are Levi entries in the single grade. It passes to the
completed tests by \S\ref{pi:compact-comparison-s1}.

Apply this to $Y=u_{L_0!}Q_0$. Every other $h$-weight on the
left vanishes by \eqref{pi:chamber-tests-2}, since $Q_0$ splits
off the induction on the trivial basic class of $L_0$ from
the minimal Levi subgroup $M$, and all terms after
filtration have the same $h$-weight. Hence $N$ acts by zero.
On the right the bounded open is the entire completion after
untwisting, with zero vector space and trivial generic enhancement.
Thus \eqref{pi:open-descent-1} gives $\mathscr R$ in degree
zero with no further completion by \S\ref{pi:open-projectives-s3}.
The two invariant rings agree, and using connected invariants
for completion has the same effect by finiteness of the component
group and the unique point over the origin. This proves the
second assertion of \eqref{pi:chamber-tests-5}. Since $\mathscr R^K$
is the scalar ring, any generator gives the comparison
by multiplication, up to a unit.

Every $D_0$ is a sum of transforms of $Q_0$ by representations trivial on $(K\cap\widehat L_{0,\rm der})^\circ$, by
\S\ref{pi:connected-support-s2} and temperedness after untwisting.
Such a homogeneous representation crosses the outer induction by the
one-grade rule, shifting the surviving weight by its own
$h$-weight. The tensor identity on both sides gives the first
formula as an isomorphism of objects. Maps between inducing
inputs are compared in Section~\ref{pi:comparison}.
\space

\section{Maps between projective covers}\label{pi:comparison}

The internal Hom \(\mathcal W\) out of the generic projective turns
representations at a semisimple parameter \(\theta\) into equivariant modules over
the ring \(\mathcal B\) of the derived scheme of commuting pairs
\((z,N)\in\mathfrak k\times V\). We show that it is fully faithful on
completed projective covers (Theorem~\ref{pi:compact}). On a parabolic
induction in one chamber, \(\mathcal W\) is computed by a Koszul model
on a flag variety of \(K\) (\S\ref{pi:incidence-tests}); the two maps
of \S\ref{pi:arrows} carry this computation through all chambers
(\S\ref{pi:chamber-comparison}), and resolving the source by parabolic
inductions with the target fixed gives the theorem
(\S\ref{pi:compact-comparison}).

\subsection{The derived incidence model and a lifting lemma}\label{pi:incidence-tests}

On each flag variety of \(K\) we compare the sheafified framed module
\(\mathscr D_p(\rho)\) of a parabolic induction with an explicit Koszul
model \(\mathscr U_p(\rho)\) for the derived incidence of commuting pairs
(\eqref{pi:incidence-tests-2}). Both have the same lowest weight part
\eqref{pi:incidence-tests-6}, and a lifting lemma
\eqref{pi:incidence-tests-7} produces a unique comparison map
\(\phi_p(\rho)\) \eqref{pi:incidence-tests-8}. The action of a homogeneous
line is used on complexes, the tensor comparison for a further inducing
coefficient only on cohomology sheaves; in particular no compatible
family of splittings of spectral idempotents on cuts is required.

\subsubsection{The objects}\label{pi:incidence-tests-s1}

Use the notation of the chamber tests (\S\ref{pi:chamber-tests}). In formulas
with \(k[\mathfrak k]\) extend by the flat completion at zero of the full
invariant algebra \(k[\mathfrak k]^K\). Use
\begin{equation}\label{pi:incidence-tests-1}
\mathcal B=k[\mathfrak k,V]\otimes\Lambda(V^\vee[1]),
\qquad d\epsilon(z,N)=[z,N]
\end{equation}
in vector notation. This is a presentation of the ring acting on
\(\mathcal W\). Before flat extension \(K\) has finitely many orbits on \(V\)
by the graded triple argument (\S\ref{pi:polar-support}). Over an orbit of
dimension \(a\), the Lie fibers in the zero scheme have dimension
\(\dim\mathfrak k-a\). Hence the \(\dim V\) equations have full codimension in
a polynomial ring and form a regular sequence. Thus
\eqref{pi:incidence-tests-1} resolves the classical coordinate ring. Use the
spectral category of the one-leg calculation (\S\ref{pi:one-leg-s3}) with the
flat full chart. Applying \(\mathcal W\) to a diagram gives modules for
\eqref{pi:incidence-tests-1} via this resolution. This uses the entire spectral
action, not the mere vanishing of individual equations on cohomology of tests.

For a chamber \(p\) let
\[
\mathcal F_p=\widehat G/\widehat P_p^-,\quad
F=K/B_p\subset\mathcal F_p,\quad B_p=K\cap\widehat P_p^-,
\quad \mathfrak b_p={\rm Lie}(B_p),\quad
V_p=V\cap\widehat{\mathfrak n}_p^- .
\]
Thus \(B_p=K_M\ltimes U_p^-\), where \(U_p^-\) is the corresponding negative
maximal unipotent of \(K^\circ\). This follows by the parabolic limit under an
interior cocharacter, since \(Z_K(T)=K_M\) and no nonzero root vanishes there.
Also \(V\) has no zero \(T\)-weight since the space \(V\) of the chart of the inner
semisimple parameter in \(M\) is zero. The orbit is closed, with components the projective flags of
\(K^\circ\). We also use a \emph{common coarse flag} \(\mathcal
F_{P'}=\widehat G/\widehat{P'}^-\) at a wall crossed in \eqref{pi:chamber-tests-2} of
the chamber tests (\S\ref{pi:chamber-tests-s2}). There \(K_L=K_M\), and the map
of \(K\)-orbits is an isomorphism: the parabolic limit has the same Levi and
the same negative roots in \(K^\circ\). In particular all these flags work for
the whole, possibly disconnected, group.

For \(\rho\in{\rm Rep}(K_M)\) homogeneous of \(T\)-weight \(\mu\), let
\begin{equation}\label{pi:incidence-tests-2}
\mathscr U_p(\rho)=i_*\bigl(
K\times^{B_p}
(k[\mathfrak b_p,V_p]\otimes\Lambda(V_p^\vee[1])\otimes \rho)
\bigr),\qquad d\epsilon_p=[z,N].
\end{equation}
Here \(i_*\) means the closed pushforward from \(F\) with action of
\eqref{pi:incidence-tests-1} by restriction. The parabolic of the stabilizer
acts on the coefficient through \(K_M\). The formula also defines its
pushforward to the common coarse flag. The component of \([z,N]\) discarded in
\eqref{pi:incidence-tests-2} vanishes on the indicated subbundles. For the
remaining equations we retain the entire Koszul complex, including any
negative cohomology. The ordered Cartan
action is by \(t\), the Cartan projection of \(z\) in the Borel frame. The
finite extension from completed invariants gives the full \(R=k[[\mathfrak
t]]\).

\subsubsection{The sheafified framed module}\label{pi:incidence-tests-s2}

For a parabolic \(P\) of Levi \(L\) in these calculations, take a compact
inducing input \(Y\) on the lift. The fine case is \(P=P_p,\ L=M,\ Y=T^M_\rho
u_{M!}D_1\). On the coarse flag use the corresponding inner induction and its
arrows, including the two inner projectives and their \(K_L\)-translates. Write
\(\mathscr D_P(Y)\) for the following equivariant complex of
\eqref{pi:incidence-tests-1}-modules on \(\mathcal F_P\). Denote the fine one
by \(\mathscr D_p(\rho)\).

Choose an integral regular parabolic line \(\gamma\) as in the highest section
construction (\S\ref{pi:flag-sections-s2}), including its based and tensor
conventions. Use the graded system
\begin{equation}\label{pi:incidence-tests-3}
\mathcal W\big(\mathsf E_P T^L_{n\gamma}Y\big),
\qquad n\in\mathbb Z,
\end{equation}
with action of the section algebra \(\bigoplus_{a\ge0}V_{a\gamma}\) by the
highest quotient. The \(\widehat G\)-representations in such formulas are restricted to
\(K\). The quotient-line convention has fiber of weight \(+\gamma\) at the
reference flag. The construction also works for \(P=G\), with the trivial line
and flag a point. Sheafify \eqref{pi:incidence-tests-3}. Then
\begin{equation}\label{pi:incidence-tests-4}
\begin{aligned}
R\Gamma(\mathcal F_P,\mathscr D_P(Y)(n))
&\simeq \mathcal W(\mathsf E_P T^L_{n\gamma}Y),\\
R\pi_*\mathscr D_p(\rho)&\simeq
\mathscr D_{P'}\big(\mathsf E^L_{P_p\cap L}
T^M_\rho u_{M!}D_1\big)
\end{aligned}
\end{equation}
for the projection to the common coarse flag. These are assertions on complexes
over \eqref{pi:incidence-tests-1}, natural in the inducing input. In the second
one we can use \(T^L_\rho U\) or \(T^L_\rho W\) on the corresponding side, with
the single-grade identification. On sheaves the pushforward in this
second formula is the isomorphism of closed orbits. We give construction
details.

Apply the ordered construction of
\S\S\ref{pi:flag-sections-s2}--\ref{pi:flag-sections-s4} before
taking cohomology. On uncompleted inputs the consecutive highest
quotients use only constant ambient representations. Applying $\mathcal W$
gives a module for the Cartan algebra in $\mathcal B$-modules
by tensor adjunction and flat frame descent. This way no lift
of the intermediate cuts to the incidence algebra is needed.

For completed inputs first do this on the scalar Koszul towers
of \S\ref{pi:compact-comparison-s1}. For $M$ and a crossed $L$
the ring is the same $R$, since $K_L=K_M$ centralizes $T$.
On the free inducing family the derived quotients are twist jets. Take the inverse limit of graded diagrams, testing
each degree and each isotypic component separately. The jet assertion there
recovers the completed calculation. The finite one-grade
isomorphisms are compatible with consecutive projections, which
suffices for a map of towers since the indexing category is free
on these arrows. The bar vanishing persists in the limit since
each internal degree uses finite fibers and finite-dimensional representation slots.
Now apply the graph calculation of \S\ref{pi:flag-sections-s4}
to the resulting graded objects. It gives
\eqref{pi:incidence-tests-4} without interchanging homogeneous
localization and an inverse limit.

\subsubsection{Cohomology sheaves and the tensor rule}\label{pi:incidence-tests-s3}

All cohomology sheaves of \(\mathscr D_P(Y)\) are modules on the \emph{classical} closed orbit \(K/(K\cap\widehat P^-)\). At the reference flag,
\(z,N\) lie in the nonpositive Lie subspaces. Their images in the Levi act by
its own \(z_L,N_L\) in the sense below. For a finite \(K_L=K\cap\widehat L\)
representation \(D\) on the inducing frame write \([D]\) for the corresponding
homogeneous bundle through the Levi quotient of the stabilizer. Then
\begin{equation}\label{pi:incidence-tests-5}
[D]\otimes\mathcal H^j\mathscr D_P(Y)
\ \simeq\ \mathcal H^j\mathscr D_P(T_D^L Y).
\end{equation}
The rule respects tensor and is natural in \(Y\) on these sheaves. In
particular at a crossed wall it respects \(j,k'\) on the two inducing
objects. For the arrow \(1\to\chi_V\) given by the inner logarithm the induced map
in \eqref{pi:incidence-tests-5} is \emph{multiplication by the projection of
\(N\)} to the wall line, with any other inner representation tensored on. Here a
sheafification of the cohomology of \eqref{pi:incidence-tests-3} equals the
cohomology sheaf of its sheafification by exactness of homogeneous
localization.

Use the orbit ideal calculation of \S\ref{pi:flag-sections-s3}
on the full chart, for both $dV_{a\gamma}(z)$ and $dV_{a\gamma}(N)$.
The highest quotient sees the ordered character differential for
$z$, and zero for $N$ by its nonzero norm weight. These are the
linear stabilizer equations of the quotient flag. In a fine chamber
they give $N\in V_p$ and Cartan component $t$ of $z$ by varying
regular lines and central characters. Check them first at finite
scalar orders, then in each completed graded group before taking
fractions.

For \eqref{pi:incidence-tests-5} first take an ambient representation of the Levi
$E$ of one central weight. Its homogeneous bundle $\mathscr E$
on $\mathcal F_P$ has, for $m$ large, sections with highest Levi
face $E\otimes L_\gamma^m$: add $m\gamma$ to each highest weight
and use negative-radical coinvariants. One can take all translates
on the finite splitting cover and then the geometric summand.
The highest quotient for this section space thus acts on
\eqref{pi:incidence-tests-3} with index shift $m$ and new input
$T_E^L Y$. Products induce tensor products of evaluations at the
reference flag since both maxima must be attained on the chain.
Sheafifying these tail multiplications gives the claimed map.
It is invertible: insert bundle coevaluation for $E,E^\vee$, use
the map for $E^\vee$ on $T_E^L Y$, then evaluate on the inducing
side. Both composites are identities by the two triangle identities
in the normalized tensor convention.

For an intertwiner on the closed orbit, lift its map on sections
at high twist $K$-equivariantly. Restriction is onto by Serre
vanishing for the orbit ideal and splits by reductivity. The
filtered lift acts on the highest quotient by the prescribed
evaluation. This proves naturality since those sections generate.
One may first split by the fixed Levi center so corresponding heights
agree. All representations of $K_L$ occur by restriction of regular functions
and splitting, proving the formula independently of presentation.
Finally on these section spaces apply the differentials of $z,N$.
The nonpositive radical dies on the top face. Subtract the known
line differential and retract the differential of a faithful representation
of the Levi using reductivity. This gives both matrix projections,
including the projection to $\chi_V$ with arbitrary other slots.

\subsubsection{The lowest weight}\label{pi:incidence-tests-s4}

Use an integral direction \(a\) strictly in the chamber \(p\). Write \(f\) for
the reference flag. Then
\begin{equation}\label{pi:incidence-tests-6}
\begin{aligned}
{\rm wt}_a(\mathcal H^j\mathscr D_p(\rho)|_f)&\ge\mu(a),\\
(\mathcal H^j\mathscr D_p(\rho)|_f)_{a=\mu(a)}
&=
\begin{cases}
\rho\otimes R & j=0,\\
0 & j\ne0 .
\end{cases}
\end{aligned}
\end{equation}
The right identification uses the line in the chamber tests
\eqref{pi:chamber-tests-1}, or intrinsically that line itself in place of
\(R\). This is an underived fiber on the homogeneous support. A derived fiber of
the ambient sheaf would have normal terms. The lower bound, without the
equality assertion, holds for every direction in the closure.

By \eqref{pi:incidence-tests-5} take $\rho=1$. Apply
\S\S\ref{pi:flag-sections-s5}--\ref{pi:flag-sections-s6} with
$(K,K^\circ,K_M)$ in place of $(C,H,C_M)$. Indeed the
identity-coset insertion selects the reference component on
each graded group. An irreducible representation of $K^\circ$ there at index $n\ge0$
of maximal $a$-weight below $n\gamma(a)$ would in its dual
test have strictly positive inducing degrees after the cut,
excluded by \eqref{pi:chamber-tests-3}. The same highest-section
denominator argument gives the nonnegative fiber bound. Central
weights are fixed by degree and passage to the closed chamber
follows by continuity.

For any equivariant sheaf on \(F\) with nonnegative fiber weights, its
invariant derived sections are the \(K_M\)-invariants of its weight zero in
degree zero only. Indeed normalized rational cochains of \(U_p^-\) in positive
cochain degree add strictly positive weights from the augmentation ideals, and
taking \(K_M\)-invariants is exact. The same holds for any direction with
strictly negative weights on the unipotent, including the coarse direction at
the crossings. In the hypercohomology calculation this is valid row by row
because the projective Čech calculation has finite width. Consequently the
invariant part of the lowest weight in \eqref{pi:incidence-tests-6} for the
unit coefficient is precisely the \(R\)-line of \eqref{pi:chamber-tests-1}, in degree zero, by
\eqref{pi:incidence-tests-4}. A weight zero at a strictly interior \(a\) is the
trivial \(T\)-weight by all the inequalities, including those for the central
directions.

To rule out any extra component representation in this lowest space, repeat
with the tensor of the regular module of \(K/K^\circ\), a constant coefficient
of zero height. By the one-grade comparison and \eqref{pi:chamber-tests-1} of
the chamber tests the resulting invariant test is the free \(R\)-module of rank
\([K:K^\circ K_M]\), in degree zero. The known trivial part alone gives this
same module since the finite group \(K_M/T\) embeds in \(K/K^\circ\). It splits
off by averaging. A complementary summand contributes zero since a direct
summand of a finite free module over the local domain with rank zero vanishes.
The regular module detects every irreducible representation of \(K_M/T\). This proves
\eqref{pi:incidence-tests-6}, and in particular shows that computing just the
\(K_M\)-invariants of the lowest space \emph{without} the extra test would be
insufficient. The comparison \eqref{pi:incidence-tests-5} on the coarse flag,
together with \eqref{pi:incidence-tests-4}, identifies the lowest actions of
the inner \(j,k'\) on translated inputs with their actions tensored by
\(\rho\), since for \(\rho=1\) evaluation on invariant sections is the entire
lowest part.

\subsubsection{Lifting lemma}\label{pi:incidence-tests-s5}

Work on a fine or a crossed coarse ambient flag \(\mathcal F\). Write
\(\mathscr U\) for the model without coefficients \eqref{pi:incidence-tests-2} there. Fix
an integral height \(a\) such that the following normal spaces at \(f\) all
have strictly positive height:
\[
T_f\mathcal F/T_f F,\qquad
\mathfrak k/\mathfrak b_p,\qquad V/V_p .
\]
Require also strict negativity on the unipotent of the stabilizer. This holds
for the fine height on the fine flag, and on a common coarse flag for that same
fine height. Indeed tangent weights on the ambient flag come from the positive
radical, and the discarded roots in \(V\) are positive. On the coarse flag it
holds also for the \emph{coarse} height when \(p\) is the side retaining the
wall line: that side retains all nonpositive vectors for this height. In the
case of the zero height used this way, the normal spaces and the unipotent are
zero.

Let \(\mathscr D\) have cohomology sheaves on the classical incidence of
\(\mathscr U\), all weights at the reference flag at least \(b\) for \(a\). Let
\(D\) be a representation of \(K_M\) of pure height \(b\). There is an isomorphism
\begin{equation}\label{pi:incidence-tests-7}
{\rm Hom}^{j}_{\mathcal F,\mathcal B,K}
(\mathscr U(D),\mathscr D)
\ \xrightarrow{\ \sim\ }\
{\rm Hom}_{K_M}\bigl(D,(\mathcal H^j\mathscr D|_f)_{a=b}\bigr).
\end{equation}
It reads the map on the constant generators after taking cohomology sheaves. In
particular these generators, and not a chosen lifting of the equations on the
target, specify the map.

First impose the classical incidence equations of the flag and of the two vector
subspaces, before discarding exterior generators. This is derived base change
from a regular immersion in the smooth polynomial space, with
subsequent flat scalar extension. Its algebra \(\mathcal B'\) is
\eqref{pi:incidence-tests-1} on the incident subbundles with all exterior
generators retained: the initial Koszul algebra has finite free terms over the
vector coordinate ring. By adjunction the mapping object out of this module,
with coefficient \([D]\), is the exceptional restriction of the target
tensored with \([D]^\vee\) and followed by invariant sections. For the
coefficient here one can work directly on the closed classical incidence, by
extension of scalars from its structure sheaf to \(\mathcal B'\). The finite
Koszul calculation gives the sheaf Ext terms on each cohomology sheaf of the
target, namely that sheaf with \([D]^\vee\) and exterior powers of the normal
bundle. They have nonnegative weights. Every strictly positive exterior count
contributes zero in all invariant cohomology by the unipotent calculation. The
surviving term gives \eqref{pi:incidence-tests-7} for this stage. This argument
uses a finite number of columns even for unbounded cohomology.

In \(\mathcal B'\) the conormal \(E_p=(V/V_p)^\vee\) gives exterior generators
which are cycles since \(z\) preserves the subbundle. Quotient by them with the
free relative resolution adjoining divided powers of \(E_p[2]\), with
differential from the new generators to those cycles. This is a global
resolution: the inclusion of the conormal is canonical and locally one can
split the bundle sequence to see exactness of the exterior resolution. In
mapping out of each new positive count the previous computation acquires a
strictly positive symmetric power of \(E_p^\vee\), so gives zero. The mapping
complex is the limit over the finite stages with equivalences on all transition
maps after the initial term. This proves \eqref{pi:incidence-tests-7}, with the
edge described there.

In particular \eqref{pi:incidence-tests-6} gives a unique comparison
\begin{equation}\label{pi:incidence-tests-8}
\phi_p(\rho):\mathscr U_p(\rho)\longrightarrow
\mathscr D_p(\rho)
\end{equation}
inducing the identity on the initial generators after fixing a generator of the
line. Its pushforward to any crossed coarse flag is characterized by
the same condition with fine height, by \eqref{pi:incidence-tests-4},
\eqref{pi:incidence-tests-7} and the isomorphism on the supports. Changing a
regular line does not affect the criterion. On the model the part of least
height is exactly \(\rho\otimes R\) in degree zero, since all other function
and exterior variables have strictly positive height. Every change of generator
by a unit is allowed via the Cartan action on \eqref{pi:incidence-tests-2}.
\space
\subsection{The chamber formula}\label{pi:chamber-comparison}

We prove that the comparison map of \S\ref{pi:incidence-tests} is an
equivalence for every chamber (Theorem~\ref{pi:chamber}). For each chamber
input \(Y_p(\rho)\) this computes the framed module as the derived global
sections of the Koszul model in \eqref{pi:chamber-comparison-1}, a model of
commuting pairs on the flag variety; the derived statement is the one used
later. The proof treats the bounded case, then the chamber opposite to the
real part, and then crosses the walls of a gallery one at a time.

Keep the notation and hypotheses of \S\ref{pi:incidence-tests}, at an
arbitrary semisimple parameter \(\theta\),
including all basic classes in the inducing Levi. Let \(B_p=K_M\ltimes U_p^-\)
be the stabilizer in \(K\) of the negative flag and \(F=K/B_p\), possibly
disconnected. Use the same flat extension in \(k[\mathfrak k]^K\) at the
origin.

\begin{theorem}\label{pi:chamber}
For every \(p,\rho\), the map \(\phi_p(\rho)\) of the lifting lemma
\eqref{pi:incidence-tests-8} is an equivalence. In particular as equivariant
complexes over \(\mathcal B\),
\begin{equation}\label{pi:chamber-comparison-1}
\mathcal W(Y_p(\rho))\simeq
R\Gamma\left(F,\ K\times^{B_p}
\left(k[\mathfrak b_p,V_p]\otimes\Lambda(V_p^\vee[1])
\otimes\rho,\ d\epsilon_p=[z,N]\right)\right).
\end{equation}
This is an isomorphism of objects respecting the ambient polynomial
action; in particular these complexes are coherent, with cohomology in
the degrees \([-\dim V,\dim K^\circ/B_p^\circ]\).
\end{theorem}

It is enough to take homogeneous \(\rho\). For each chamber the
identification uses a generator of the line \eqref{pi:chamber-tests-1},
which may be changed by a unit of \(R\) acting through the Cartan action.

\subsubsection{Bounded semisimple parameter}\label{pi:chamber-comparison-s1}

First suppose \(\theta\) is bounded up to central twist. Remove the twist. Then
\(V=0\) and the bounded open is the whole chart. Write \(S_0=k[\mathfrak
t]^{W(K^\circ,T)}\). Choose homogeneous polynomial generators \(f_i\) of
\(S_0\) of positive degree and set \(A_m=R/(f_i^m:i)\), \(m\ge1\). These finite
twists on the elliptic inducing family form a cofinal system by the reflection
invariant theorem. At \(A_1\) use the calculation \emph{on the flag} in full
open descent (\S\ref{pi:open-descent-s4}). It gives for \(\rho=1\) the
structure sheaf of the incidence \(z\in\mathfrak b_p\) with ordered Cartan in
\(A_1\), in cohomological degree zero only, by multiplication from the
weight-zero line. The proof there used the full coinvariant family to detect
the root walls.

For $A_m$ filter by powers of the positive ideal of $S_0$.
Freeness over $S_0$ gives copies of $A_1$ on the grades, indexed
by monomials in the $f_i$ of individual powers below $m$.
The inducing family is exact on this filtration. Thus again
we have only degree zero. Multiplication by one compatible
generator of the line in \S\ref{pi:chamber-tests-s1}
defines the comparison by incidence and the ordered Cartan
relations. It induces the preceding isomorphism on each copy
since the model is flat by the projection
$\mathfrak b_p\to\mathfrak t$. Use \eqref{pi:incidence-tests-5}
for the other representations. The resulting sheaf isomorphisms respect
line operations and reductions.

Pass to the limit on global twists in each isotypic component for $K$
as in \S\ref{pi:incidence-tests-s2}. Indeed model sections
reduce derivedly by the same flatness and Koszul projection
formula. Their tested cohomology is finite over $R$ by proper
projection to $\mathfrak k$ and finiteness of reductive
covariants. Hence \S\ref{pi:compact-comparison-s1} applies
on both sides with these cofinal jets. Sheafifying the resulting
graded cohomology recovers the model in degree zero by affine
localization. The map is \eqref{pi:incidence-tests-8} by its
value on the lowest generators.

\subsubsection{The chamber opposite to the real part}\label{pi:chamber-comparison-s2}

Let $p_-$ refine $-h$, so $V_{p_-}=0$. For the unit coefficient
in internal degree $n$ only $h$-weights at least $n\gamma(h)$
occur in \eqref{pi:incidence-tests-3}. Otherwise testing by
the dual gives strictly positive total $h$-weight on every
grade, excluded by \eqref{pi:chamber-tests-2}. Here $h$ is
central in $K$, and we can read real values on torus weights.
Sections of weight $\gamma(h)$ cover the closed orbit.
Fractions on these charts thus have nonnegative $h$-weight.
The bound \eqref{pi:incidence-tests-6} extends to $-h$ by
continuity from rational heights in this chamber and gives
the opposite inequality. Only weight zero survives.

By line independence choose $\gamma=\delta+\gamma_0$, where
$\gamma_0$ is regular for the inner flag in the root lattice
of $\widehat L_0$ and $\delta$ central on that Levi and
sufficiently positive on the omitted roots of $P_{-h}$. Multiply
and average to make the lines integral and based. The
$-h$-highest face of the sections in degree $n\ge0$ is the
inner section space times the character $n\delta$. Every
weight-zero fraction has numerator in the corresponding
weight $n\gamma(h)$, by the torus projection.

Cancel $n\delta$ in a tensor test by using $D\otimes(-n\delta)$
for any $D$ of $h$-weight zero. This moves the cancelling
character inside the outer induction by the one-grade rule.
The weight-zero test of \S\ref{pi:chamber-tests-s3} gives
exactly the inner graded groups and the $z$-entries, with
initial shift $n\gamma_0$. It also gives inner multiplication:
the highest quotient in stages first selects the outer face,
then the inner highest quotient by transitivity in the flag square.
The first projection is the identity on the retained section
space. Composing with the tensor test on the two cuts of
\S\ref{pi:open-matrices-s1} therefore gives the inner section
map after cancellation.

The bounded calculation in $L_0$ now identifies the sheaves
with the model in degree zero. The closed orbit and $z$-incidence
are unchanged and $N=0$ by incidence. Apply the cohomology
tensor rule for $\rho$ and the initial generator criterion
of \eqref{pi:incidence-tests-8}. This proves the comparison
on the full flag.

\subsubsection{Crossing a critical wall}\label{pi:chamber-comparison-s3}

On each critical component fix the generators of
\eqref{pi:rank-one-translation-1}, so that \(k'j=jk'=s\) for the linear
equation \(s\) of the wall. In particular the cokernels below are
killed by \(s\) itself. From an endpoint just treated take a minimal
gallery to the desired chamber,
starting with the same signs as that chamber on roots vanishing at \(h\). We
never cross a zero wall. Use the common coarse flag of the flag calculation
(\S\ref{pi:incidence-tests-s1}) at each step. Pushforward detects equivalence
on the fine comparison, since it is an isomorphism of the two closed
\(K\)-orbits and is exact on the cohomology sheaves there. A noncritical
crossing changes neither the subspaces nor the inner projective up to
isomorphism. Use the same inner identification with its \(\rho\)-transforms.
The comparisons on the two coarse calculations then agree after matching the
line, by the lifting lemma with the new fine height: the coarse flag,
its \(K\)-orbit, the Borel, the retained \(V\)-subspace and the initial
generator condition are the same on the two sides. This proves that step.

At a critical step write \(q'\) for the chamber already treated, \(p\) for the
new one, on the \(h\)-side. Use \(\mathscr U_\pm(\rho),\mathscr D_\pm(\rho)\)
for the two model and actual pushforwards, with \(+\) for \(p\), \(-\) for
\(q'\). The inner projectives are \(U,W\), respectively. The line
\(\chi_V\) has weight \(-\alpha\), negative on \(p\), positive on \(q'\), and zero
at the outer height \(c\) in the relative interior of the common wall. Choose
the generators identified by \(j\) in the comparison
\eqref{pi:chamber-tests-1}. Then \(k'\) acts by \(s=d\chi_V(t)\) on these lines. Use
\eqref{pi:incidence-tests-8} on the coarse flag for every coefficient.

The projection \(V_p\to \chi_V\) has kernel \(V_{q'}\). The inner logarithm and the
model vector projection give a square
\begin{equation}\label{pi:chamber-comparison-2}
\begin{array}{ccc}
\mathscr U_+(\rho)&\xrightarrow{v}&\mathscr U_+(\rho \chi_V)\\
\downarrow&&\downarrow\\
\mathscr D_+(\rho)&\xrightarrow{v}&\mathscr D_+(\rho \chi_V).
\end{array}
\end{equation}
Here juxtaposition means tensor. The lower arrow uses the exact coarse diagram
on the projected inner map, and its cohomology is computed by the matrix
projection \eqref{pi:incidence-tests-5}. The square commutes in the derived
category for the following reason. Apply the lifting lemma
\eqref{pi:incidence-tests-7} from the upper left to the lower right with the
\emph{coarse} height \(c\). On this side the discarded normal weights are
strictly positive for \(c\), the two input weights have the same \(c\)-value,
and the lower-right cohomology has the requisite lower bound by
\eqref{pi:incidence-tests-6} there. Thus the two composites need agree only on
their constant generators as maps into the cohomology sheaf. Traversing the
square downward first gives the projected \(N\) multiplying the generator, by
\eqref{pi:incidence-tests-5} there. Traversing it across first gives that same
result by \(\mathcal B\)-linearity and the initial-generator condition for
\(\rho \chi_V\). Indeed on the classical incidence the projected coordinate is
locally a linear combination of ambient coordinates with regular coefficients
in a flag trivialization. No equality on a derived fiber or equivariant
splitting of the subspace sequence is needed. This proves commutation. Choose a
homotopy to obtain a map of the two cones.

On writing \(G_U,G_D\) for the cones of the top and bottom maps, there are triangles
\begin{equation}\label{pi:chamber-comparison-3}
\begin{array}{rclcl}
\mathscr U_-(\rho)[1]&\longrightarrow&G_U&\longrightarrow&
\mathscr U_-(\rho \chi_V)\longrightarrow
\mathscr U_-(\rho)[2],\\
\mathscr D_-(\rho)[1]&\longrightarrow&G_D&\longrightarrow&
\mathscr D_-(\rho \chi_V)\longrightarrow
\mathscr D_-(\rho)[2].
\end{array}
\end{equation}
On the model the linear coordinate of \(\chi_V\) is regular in the underlying graded
polynomial-exterior algebra. Its cone gives the quotient by that coordinate,
with the line twist. The extra exterior generator from \(\chi_V^\vee[1]\) is now
closed since its differential was \(s\) times the coordinate: all other vector
grades have strictly negative outer degree and \(z_L=t\). Quotienting also by
that generator gives the right term. Its ideal gives the left term by
multiplication, with the inverse line cancelling. This description is intrinsic
by the dual inclusion of the quotient line and is a triangle of \(\mathcal
B\)-modules. In particular the composite from the left term to \(\mathscr
U_+(\rho)[1]\) is \(s\) on constant generators up to sign, by the differential
of this lift of the exterior generator. The map from \(\mathscr U_+(\rho \chi_V)\)
to the right term is the quotient.

On the actual side apply the exact coarse construction to the genuine
factorization through \(E\simeq \chi_V C[-1]\) (\S\ref{pi:rank-one-translation-s6}),
tensored with \(\rho\). The triangle for the composite gives exactly
\eqref{pi:chamber-comparison-3}. The composite from the left term to \(\mathscr
D_+(\rho)[1]\) is induced by \(k'[1]\) up to sign, and that from \(\mathscr
D_+(\rho \chi_V)\) to the right term by \(\chi_V j\). These identities follow from the two
outer maps of that factorization. The assertion is independent of the unit of
its middle isomorphism. We have used the actual \(v\), not an arbitrary map
with the same cone.

The map \(G_U\to G_D\) extends to a map of \eqref{pi:chamber-comparison-3}.
Indeed every shifted map from the upper left term of
\eqref{pi:chamber-comparison-3} to the lower right vanishes by the lifting
lemma with the \emph{fine \(q'\)-height}, since \(\chi_V\) is strictly positive
there. Choose the resulting lift to the fiber and pass to cofibers. On the left
compare the two composites into \(\mathscr D_+(\rho)[1]\) on initial
generators. The model followed by its vertical comparison gives \(s\) times the
identity up to sign. On the actual side \(k'\) acts on the lowest space by
\(s\) by the lowest-weight calculation (\S\ref{pi:incidence-tests-s4}).
Cancellation is valid on \(\rho\otimes R\) since \(s\) is a non-zero-divisor.
Hence the left vertical map agrees, up to sign, with the comparison for \(q'\).
On the right precompose with \(\mathscr U_+(\rho \chi_V)\). The model quotient is
the identity on the initial generators. On the actual side \(\chi_V j\) is the
identity with the chosen lines, using the same lowest-weight calculation and
the tensor identity on cohomology sheaves. These computations use the weight
subspaces of the underived fibers in the \(T\)-weights of \(\rho\) and \(\rho
\chi_V\), respectively. Both sides have precisely the indicated space at those
weights by their own fine inequalities. By \eqref{pi:incidence-tests-7} of the
lifting lemma the resulting two vertical maps on the ends are the known
equivalences for \(q'\), up to units. Therefore \(G_U\to G_D\) is an
equivalence.

\subsubsection{Vanishing of the cone}\label{pi:chamber-comparison-s4}

Let \(C_\rho\) denote the cone of the left vertical map of
\eqref{pi:chamber-comparison-2}. Taking total cofibers in
\eqref{pi:chamber-comparison-2} gives \(C_\rho\simeq C_{\rho \chi_V}\). The argument
works for \emph{every} \(\rho\). Hence
\begin{equation}\label{pi:chamber-comparison-4}
C_\rho\simeq C_{\rho \chi_V^{-m}}
\qquad(m\ge0).
\end{equation}
For an integral interior $p$-height $a$ the underived fibers of
the model and actual cohomology sheaves on the right have weights
at least $\mu(a)+m\alpha(a)$, by the model generators and
\eqref{pi:incidence-tests-6}. The same bound holds on the
\emph{underived fiber of each cohomology sheaf} of the cone.
Indeed write $I$ for the ideal of the closed orbit on the
common coarse flag. For the comparison at $\rho \chi_V^{-m}$ the
cohomology sequence gives
\[
 0\longrightarrow\operatorname{coker}\mathcal H^j(\phi)
 \longrightarrow\mathcal H^j(C_{\rho \chi_V^{-m}})
 \longrightarrow\ker\mathcal H^{j+1}(\phi)\longrightarrow0 .
\]
The two ends are sheaves on the orbit, where taking the
equivariant fiber is exact by homogeneous descent. Both
therefore satisfy the bound. Taking the underived fiber of
the displayed sequence is right exact, which suffices for
the same lower bound on the middle term.

By \eqref{pi:chamber-comparison-4} this is a bound on a fixed
rational torus module for every $m$. Since $\alpha(a)>0$,
that module is zero. Homogeneity gives
$\mathcal H^j(C_\rho)/I\mathcal H^j(C_\rho)=0$.
But $I^2\mathcal H^j(C_\rho)=0$ by the same sequence at $m=0$.
Thus each cohomology sheaf vanishes, with no boundedness or
finite generation assumption on the cone.

The gallery proves the theorem by \eqref{pi:incidence-tests-4} of the actual
flag calculation (\S\ref{pi:incidence-tests-s2}). Coherence in
\eqref{pi:chamber-comparison-1} follows from proper projection of the closed
incidence over the affine base, finite exterior length, and coherent
direct image. The cohomological degrees lie in
\[
[-\dim V,\ \dim K^\circ/B_p^\circ],
\]
independent of the coefficient. By Lemma~\ref{pi:geometric-generators-result1}
the image of every basic projective test is therefore bounded
coherent. The uniform interval here is for the chamber objects.
\hfill\(\square\)
\space
\subsection{Maps between projective covers}\label{pi:compact-comparison}

We now compare the maps between completed projective covers with maps of
equivariant modules over the ring \(\mathcal B\) of commuting pairs
(Theorem~\ref{pi:compact}). For each finite-dimensional representation of
\(K\) we compare the equivariant mapping complexes in
\eqref{pi:compact-comparison-1}. Together these comparisons recover the full
rational \(K\)-module of maps, since testing against the irreducible
representations recovers its isotypic components, and composition is
recovered by the same tests with two coefficient slots. This is the form in
which the matrix of maps enters the evaluation at the Deligne and Arthur
nilpotents and the comparison on the curve.

Keep the notation \(\theta,K,T,M,K_M,h,L_0,P_{\pm h}\) and the generic
projective \(X\) of \S\ref{pi:chamber-tests}. Write
\(\mathcal W=\underline{\rm RHom}(X,-)\) on the completed chart, with
the equation algebra \(\mathcal B\) of \eqref{pi:incidence-tests-1}.

\begin{theorem}\label{pi:compact}
\begin{enumerate}[(i)]
\item The unit map \(\mathcal B\to\mathcal W X\) is an isomorphism.
\item Let \(P,Q\) be completed projective covers of irreducible representations on
inner forms, extended by zero, and \(D\) a finite-dimensional
representation of \(K\). Then
\begin{equation}\label{pi:compact-comparison-1}
 {\rm RHom}(P,T_D Q)
 \longrightarrow
 {\rm RHom}_{\mathcal B,K}(\mathcal W P,D\otimes\mathcal W Q)
\end{equation}
is an isomorphism, compatible with composition, with tensor products
of coefficients and their maps, and with the polynomial matrices.
\item The same holds with \(Q\) replaced by a chamber object
\(Y_p(\rho)\), or by the parabolic induction of a twisted generic
projective of a chosen Levi lift.
\end{enumerate}
\end{theorem}

Varying \(D\) recovers the full matrix between two levels before
invariants, and moving a tensor factor across Hom by duality gives the
same assertion with coefficients on both sides. The proof tests the cone
of \eqref{pi:compact-comparison-1} on a resolution of the source by
parabolic inductions (Lemma~\ref{pi:geometric-generators-result1}).

\subsubsection{The initial chamber}\label{pi:compact-comparison-s2}

We need one fact before crossing a wall. If $p$ refines $h$,
then
\begin{equation}\label{pi:compact-comparison-3}
 Y_p(\rho)\in\operatorname{thick}\langle T_D X:
                       D\in{\rm Rep}(K)\rangle .
\end{equation}
It suffices to do this in $L_0$. Indeed $\mathsf E_{P_h} X_0=X$
by \eqref{pi:chamber-tests-1}, and the one-grade rule commutes
each irreducible representation through this induction since
$K\subset\widehat L_0$. Thus suppose the semisimple parameter is bounded
up to central twist. All the basic covers are then translates
of $X$ by \S\ref{pi:connected-support-s2}, since the space $V$ of the chart
is zero. In particular we have $Y_p(1)$ in every position.

Use a rational Weyl- and diagram-invariant metric on the
absolute apartment. The following triangular calculation is
useful. An induction of a basic Levi projective with Newton
point $\nu$ has support of norm at most $\|\nu\|$. At that norm
only the image stratum occurs, with projective restriction in
degree zero in the paired normalization. For $Y_p(\rho)$
the norm is $\|\mu\|$ since the Newton vector is $-\mu$.

Indeed in a chamber whose closure contains $-\nu$ this follows
by stages through $Z_G(\nu)$ from \eqref{pi:filtered-induction-4}
and opposite Newton induction. Induction preserves
projectivity by exact Jacquet adjunction. From any chamber
one reaches such a position crossing only walls off $\nu$,
by moving to a nearby point of $-\nu$ with the original signs
on walls through it. In the intermediate Levi the two terms
at a crossing are the sharp and shriek extensions at the image
stratum with the same normalization
\cite[Corollaries 2.2.5 and 2.2.14]{piHHS}. The comparison
is an isomorphism there. Its compact cone has smaller Newton
norm by strict dominance. Resolve this cone into shriek terms
on its finitely many strata, express them by opposite Newton
induction and apply the assertion for smaller norms after
outer induction. This works simultaneously for the Levi
positions, since all Newton points have bounded denominators.

For a prescribed $\rho$ of weight $\mu$, choose a finite
$K$-module $D$ containing $\rho$ at $\mu$ with no weight of
larger norm. Make $\mu$ dominant for $K^\circ$ and take
its highest-weight module $E$. Each element of $K_M$ fixes
$T$ pointwise and preserves the Borel, so acts on $E$ by the
intertwiner fixing a highest vector. The intertwiners are
algebraic by their linear equations with unique solution and
multiply by uniqueness. On $t\in T$ this is $\mu(t)^{-1} E(t)$.
Tensor with $\rho$ and extend the $K^\circ$-action to
$K^\circ K_M$, since the two actions agree on $T$.
Induce through the finite coset space to $K$. The weight
bound follows by convexity and normalizer invariance.

Induct on the norm to obtain shriek extensions of all stratum
projectives. Given the smaller ones, apply
\eqref{pi:compact-comparison-2} to $T_D Y_p(1)$. On a stratum
of norm $\|\mu\|$ the filtration splits by the projectivity
just proved. Thus the restriction of $Y_p(\rho)$ occurs as a
summand. The shriek extension of the whole restriction is
already available by localization, since everything of smaller
norm is available and the distinct maximal strata in the
finite support are disjoint closed pieces there.

These summands supply every required projective cover.
In the basic Newton group of the stratum realize its head
as a quotient of induction from supercuspidal support by
adjunction. The inducing semisimple parameter is bounded up to
the same twist, by a faithful representation. Hence it is
elliptic in its Levi by Theorem~\ref{pi:ordinary}, since the norm
space is zero and a supercuspidal is discrete after twisting.
Refining the opposite Newton parabolic by this inner parabolic
gives one of the indicated chamber placements by the torus
argument of \S\ref{pi:geometric-generators-s2}. Its top
restriction surjects onto the head using the inducing cover.
The desired cover splits off by semiperfectness. This proves
the induction and thus \eqref{pi:compact-comparison-3} by
localization on the support of $Y_p(\rho)$.

\subsubsection{The endomorphism module of the generic
source}\label{pi:compact-comparison-s3}

For general \(\theta\) take any \(p_+\) refining \(h\). Then \(V_{p_+}=V\). On
each connected flag the algebra in the chamber formula
\eqref{pi:chamber-comparison-1} is the pullback of the whole exterior
presentation over \(\mathfrak k\) to the Grothendieck resolution for
\(K^\circ\). It is termwise flat over the free matrix variable before that
pullback. By the section calculation \eqref{pi:flag-weights-5} and the
projection formula the result for \(Y_{p_+}(1)\) on that component is
\begin{equation}\label{pi:compact-comparison-4}
\mathcal B\otimes_{S} R,\qquad
S=\widehat{k[\mathfrak k]^{K^\circ}}_0 .
\end{equation}
On translated components use the corresponding transported Cartan. In
particular it is finite free over \(\mathcal B\) and in degree zero since the
ambient equations are a regular sequence. It is generated in \(h\)-weight zero
because \(h\) is central in \(K\), acts trivially on the flags, \(z\) and the
Cartan, and the coordinate functions of \(N\) have strictly positive
\(h\)-weight. In \eqref{pi:compact-comparison-4} the
component group need not fix the ordered Cartan. The source \(X\) is a summand of that
induction by the comparison (\S\ref{pi:chamber-tests-s1}), so
\(\mathcal W(X)\) is a graded projective summand of the indicated free modules.

On \(h\)-weight zero the natural map \(\mathcal B\to\mathcal W(X)\) is the
corresponding unit map for \(X_0=u_{0!}Q_0\) in \(L_0\). To verify this apply a
finite-dimensional representation of \(h\)-weight zero. By \(X=\mathsf E_{P_h} X_0\) and the outer one-grade
rule the resulting target is the induction of the inner transform. The same
degree equality as in the endpoint calculation \eqref{pi:chamber-tests-5}
retains only trivial outer fixed-center degree, using now \(h\) instead of
\(-h\). There basic restriction is the induction of the basic
restriction of that inner transform. Maps from \(Q=i_{P_h}Q_0\) are the inner
maps by the matching Jacquet cell of the comparison
\eqref{pi:chamber-tests-1}, also for complexes at the lift by exactness. This
isomorphism carries the identity to the identity, and respects the
\(z\)-entries by the one-grade calculation. On that inner chart the bounded
calculation gives the free matrix ring \(\mathscr R\) generated by that
identity: use full open descent \eqref{pi:open-descent-1} and its natural
polynomial multiplication from the invariant module. The invariant generic
projective is the free trivial module over \(S\) by the projective test
\eqref{pi:open-projectives-3}--\eqref{pi:open-projectives-4}. Its identity
gives a generator. Thus
the unit is an isomorphism at \(h\)-weight zero.

Reduction of \eqref{pi:compact-comparison-4} modulo the \(N\)-coordinates is
exactly its weight-zero part. The same holds for any summand given by a
weight-preserving idempotent. Therefore the unit is an isomorphism modulo those
coordinates on two projectives. Its cokernel vanishes by least-weight
induction, and so does the kernel, since projectivity of the target gives
exactness after reduction. For real \(h\), a nonzero subquotient here still has
a least occurring weight: the finite list of positive generator weights has
only finitely many nonnegative combinations below any fixed number. This proves
the unit assertion of Theorem~\ref{pi:compact}. In particular
the comparison of maps out of $T_D X$ is the defining
adjunction on both sides, with value
$(D^\vee\otimes\mathcal W(-))^K$.

\subsubsection{Crossing with a fixed target}\label{pi:compact-comparison-s4}

Fix a target $Z'$ of the theorem, including its finite-dimensional representation. Let \(\Delta(Y)\) be the cone of
\[
{\rm RHom}(Y,Z')\longrightarrow
{\rm RHom}_{\mathcal B,K}(\mathcal W Y,\mathcal W Z').
\]
It is exact contravariantly. The second term is bounded below on all the
\(Y_p(\rho)\), uniformly in \(\rho\), by the common cohomological bound
(\S\ref{pi:chamber-comparison-s4}) and the module \(t\)-structure. The target
has bounded coherent image by Theorem~\ref{pi:chamber} and
Lemma~\ref{pi:geometric-generators-result1}. For the parabolic
test use that the inducing generic source splits off the
initial chamber with trivial representation in its Levi. Apply
\eqref{pi:compact-comparison-2} there and induce in stages.

For every interior integral \(a\in p\) there is a constant \(C(Z',a)\) such that
\begin{equation}\label{pi:compact-comparison-5}
{\rm RHom}(Y_p(\rho),Z')=0
\quad\text{if }\mu(a)<-C(Z',a).
\end{equation}
It suffices to check a compact target before completion and then use finite
cones and summands. By \cite[Theorem 1.2.1(3)]{piHHS}, the right adjoint
calculation is shriek constant term for the opposite parabolic. On the finitely
many strata of the target the degree of the reduction for the opposite dominant
character is bounded above. Indeed a suitable multiple of that character gives
a highest line in an algebraic representation. Its degree is bounded by the
largest associated slope on each of these finitely many Newton points, with the
finite central degrees retained. This bounds \(-\mu(a)\) by the same sign
convention as in the semistable inequality (\S\ref{pi:open-matrices-s2}). For a
source with another ambient degree maps vanish automatically. This proves
\eqref{pi:compact-comparison-5} for inputs on that entire Levi degree,
hence for the completed summands as well.

By \eqref{pi:compact-comparison-3} and the adjunction,
$\Delta$ vanishes on all initial chambers.
Move from a refinement of \(h\) to any given chamber without crossing a zero
wall. Suppose all \(\Delta\) vanish on the previous chamber. A noncritical step
is an isomorphism. At a critical step into \(q'\) use \(\chi_V^{-1}\), of weight
\(\alpha\), negative in \(q'\). In the two wall triangles the outer induction
of each translated \(U\) is killed by \(\Delta\). Therefore the composite
\[
Y_{q'}(\rho)\longrightarrow Y_{q'}(\rho\chi_V^{-1})[2]
\]
induces an isomorphism on \(\Delta\), by the cone translation
(\S\ref{pi:rank-one-translation-s6}). Contravariance gives for every
\(m\ge0\)
\[
H^j\Delta(Y_{q'}(\rho))\simeq
H^{j-2m}\Delta(Y_{q'}(\rho\chi_V^{-m})).
\]
For \(a\in q'\) the shifted weight \((\mu+m\alpha)(a)\) tends to minus
infinity. The first term defining the cone therefore vanishes by
\eqref{pi:compact-comparison-5}, and the second term is zero in the required
low degrees by its uniform lower bound. This proves vanishing for the new
chamber. By
Lemma~\ref{pi:geometric-generators-result1} the cone vanishes
on the original basic projective. The map throughout was application of $\mathcal W$,
so the comparisons respect composition and the
coefficient operations. This proves Theorem~\ref{pi:compact}.
\hfill\(\square\)
\space

\section{Jacquet modules and duality}\label{pi:ends}

We compute the framed module of a parabolic induction of a free module
(\S\ref{pi:free-induction}). For a completed compact basic complex \(D\)
put \(Y=\mathcal W_G D\). For each integral direction \(\lambda\) of that
subsection the weights of
\(H(Y\otimes_{\mathcal P}^{\mathbf L}k_{\mathfrak o})\) lie in
\([-b_{-\lambda},b_\lambda]\), where \(\mathcal P\) is the ambient
polynomial ring with its invariant completion. To compute the Jacquet
complex we retain the entire fixed subspace: in the notation of
\S\ref{pi:jacquet-fibre},
\[
 (Y\otimes_{\mathcal P}^{\mathbf L}\mathcal P_0)_{b_\lambda}
       \otimes\det V_-[-d_-]\simeq\mathcal W_L(r_{Q_b}D),
\]
with the normalized left Jacquet functor and the projection to the
specified Levi point; the right side is zero when there is no central
Newton reduction (Theorem~\ref{pi:jacquet-fibre-result1}). For a
projective cover the upper end at a vector \(v\) records the
multiplicities of the constituents of the positive standard modules
\eqref{pi:jacquet-fibre-8}. Duality determines the other end
(\S\ref{pi:basic-duality}).

\subsection{Parabolic induction of free modules}\label{pi:free-induction}\label{pi:induction}

We compute the framed module of the parabolic induction of a twisted
generic projective of a Levi subgroup: it is the relative induction
\(I_Q\) of the corresponding free module over the Levi equation
(Proposition~\ref{pi:free-induction-result1}). In \S\ref{pi:jacquet-fibre}
this isomorphism identifies an extremal weight with the framed module of a
normalized Jacquet module.

Let \(\lambda\) be an integral direction in \((K\cap \widehat G_{\rm der})^\circ\) with
\(K=Z_{\widehat G}(\theta)\). Conjugate it into a maximal torus \(T\), and use the
parabolic \(Q\) of sign \(+\lambda\), so \(\widehat Q^-\) has nonpositive
weights. Use the fixed Levi lift to \(\widehat L=Z_{\widehat G}(\lambda)\). This
includes any rational placement after transport and scaling. Put
\[
K_0=Z_K(\lambda),\qquad P=K\cap\widehat Q^-=K_0\ltimes U^- .
\]
Subscripts on \(\mathfrak k,V\) refer to \(\lambda\) on \emph{point} spaces.
Let \(\mathcal B_0,\mathcal B_{\le}\) denote the polynomial and exterior
presentations of the chart \eqref{pi:incidence-tests-1} for the zero and
nonpositive subspaces of both factors. In particular the exterior generators
are the duals of \(V_0,V_{\le}\), respectively, in degree \(-1\). There are
maps
\[
\mathcal B\longrightarrow\mathcal B_{\le}
\longleftarrow \mathcal B_0 .
\]
The right map comes from projection to the zero grades. The invariant
polynomials of \(z\) restrict through that projection by the parabolic limit.
Their restriction to the Levi invariant algebra is finite, since both invariant
rings are finite group invariants on the same Cartan, and the zero fiber has
just zero as reduced point. Thus the scalar completions are the indicated ones
on either side. The two end algebras are classical up to quasi-isomorphism. The
middle one retains its exterior presentation.

For a \(K_0\)-equivariant Levi module \(Z'\) put
\begin{equation}\label{pi:free-induction-1}
\Xi(Z')=i_*\bigl(K\times^P
(\mathcal B_{\le}\otimes_{\mathcal B_0}^{\mathbf L} Z')\bigr),
\qquad I_Q(Z')=R\Gamma(\widehat G/\widehat Q^-,\Xi(Z')) ,
\end{equation}
where \(i\) uses the closed orbit \(K/P\) in the flag and the map out of
\(\mathcal B\). The action on \(Z'\) is inflated from \(K_0\). Denote by
\(X_L\) the completed generic projective extended by zero in \(L\) with
the restricted datum. The same \(T,M\) and elliptic Weil inducing position can
be used there.

\begin{proposition}\label{pi:free-induction-result1}
Fix one Whittaker identification for induction on the trivial
class. For every finite-dimensional representation \(D\) of \(K_0\) there is
an isomorphism
\begin{equation}\label{pi:free-induction-2}
\mathcal W_G(\mathsf E_Q T_D^L X_L)
\simeq I_Q(\mathcal B_0\otimes D),
\end{equation}
natural in the matrix and vector maps, for the full \(K_0\)-action with no
component twist.
\end{proposition}

\subsubsection{Free generators on the partial flag}\label{pi:free-induction-s1}

Fix a $\lambda$-weight $c$. The functor $\Xi$ is fully faithful
on perfect Levi modules of weight $c$. Indeed the relative
presentation adjoins polynomial variables followed by exterior
generators of strictly positive function weights. It is semifree
over $\mathcal B_0$ by the exterior filtration, with weight
zero equal to $\mathcal B_0$. Thus at the reference flag the
cohomology sheaves of $\Xi(Z')$ have weights at least $c$
and their part of weight $c$ is $H^\bullet Z'$. They are
supported on the classical incidence. The lifting calculation
\eqref{pi:incidence-tests-7} gives
\begin{equation}\label{pi:free-induction-3}
 {\rm Hom}^j(\Xi(\mathcal B_0\otimes E),\Xi(Z'))
     ={\rm Hom}_{K_0}(E,H^j Z')
\end{equation}
on the constant generators of weight $c$. The discarded point
directions and flag normals have positive weights and the
radical has negative weights, exactly as there. This is the map
induced by $\Xi$. The claim follows by taking cones and
summands, and the image is thick.

We use only inner chambers $p_L$ refining the real Frobenius
direction in $L$. For these $\mathcal W_L Y^L_{p_L}(\rho)$
is perfect over $\mathcal B_0$. Indeed the chamber formula
\eqref{pi:chamber-comparison-1} retains all of $V_0$.
It is derived extension of the coherent proper direct image
on the matrix Grothendieck resolution with its flag bundle,
by the projection formula on the exterior presentation.

For use also in \S\ref{pi:jacquet-fibre}, every bounded
equivariant coherent complex on the ambient polynomial space
of matrices, with or without the vector variables, is perfect.
At the origin the local ring is regular since its completion
is unchanged by invariant completion. A nonempty invariant
closed locus meets the closed scalar fiber by averaging its
ideal over the reductive group, since the invariant ring is
local. There the central real grading contracts the vectors
while fixing the matrices, and nilpotent matrices specialize
to zero. Apply this to the nonperfect locus. Equivariantly use
finite free generators with coefficients. A sufficiently late syzygy
is projective and a splitting can be averaged.

\subsubsection{Refining the flag}\label{pi:free-induction-s2}

The ordered complex $\mathscr D_Q(Y)$ of
\S\ref{pi:incidence-tests-s2} is exact in the inducing argument.
Its sections give $\mathcal W_G\mathsf E_Q Y$. The cohomology
rule for inducing matrices applies with $K_0$ in place of
$K_M$ by the same highest-face construction of
\S\ref{pi:incidence-tests-s3}. Use the entire highest Levi
module, then restrict sections to the closed orbit for the
$K_0$-projector. On completed inputs apply
\S\ref{pi:compact-comparison-s1} to the finite cuts. At fixed
internal degree and finite coefficient each test agrees with
the scalar Koszul towers by finiteness. Form the graded
object before the finite Čech calculation on the flag.

For each of the above inner chambers we have
\begin{equation}\label{pi:free-induction-4}
 \mathscr D_Q(Y^L_{p_L}(\rho))\simeq
              \Xi(\mathcal W_L Y^L_{p_L}(\rho)).
\end{equation}
Push the chamber formula on the fine flag to the partial flag,
using the ordered pushforward in \eqref{pi:incidence-tests-4}.
Over the reference flag the finer conditions are the Levi
conditions on the zero projection. The bracket there depends
only on the two zero projections. Thus the fine exterior
presentation tensors the Levi model with $\mathcal B_{\le}$
over $\mathcal B_0$. The radical acts trivially on the inner
flag and the projected data. The relative semifree filtration
and projection formula now give the assertion on all components.

Since $X_L$ splits from $Y^L_{p_L}(1)$, the filtration
\eqref{pi:compact-comparison-2} in $L$ puts
$\mathscr D_Q(T_D^L X_L)$ in the thick image of $\Xi$ for
$D$ homogeneous of weight $c$. Write it as $\Xi(Z_D)$.
The argument uses only the objects in
\eqref{pi:free-induction-4}, so no maps between the fine
chamber models need to be chosen.

\subsubsection{The first weight}\label{pi:free-induction-s3}

Put $Y=T_D^L X_L$. For every finite-dimensional representation $E$ of $K_0$ of weight
$-c$, we obtain
\begin{equation}\label{pi:free-induction-5}
\begin{aligned}
(E\otimes H^j Z_D)^{K_0}
&\simeq H^j R\Gamma(\widehat G/\widehat Q^-,\mathscr D_Q(T_E^L Y))^K\\
&\simeq {\rm Hom}^j(X,\mathsf E_Q T_E^L Y)
 \simeq {\rm Hom}^j(X_L,T_E^L Y)\\
&=(E\otimes H^j\mathcal W_L Y)^{K_0}.
\end{aligned}
\end{equation}
The first equality uses the cohomology tensor rule. All weights
after tensoring are nonnegative and positive normalized
cochains on the negative radical add strictly positive weight.
Thus only the first weight and reductive invariants contribute.
For the last isomorphism of the second line, split the degrees on
\(Z_L=Z(\widehat L)^\Gamma\). A summand can contribute only on trivial ambient
degree and with pairing zero against \(\lambda\). Equality at this interior
parabolic direction forces equality for every omitted simple direction by the
semistable inequalities. The basic Levi slope is zero and the whole class is
trivial by the torsion-free kernel of \(X^*(Z_L)\to X^*(Z(\widehat G)^\Gamma)\).
Furthermore the Levi bundle in the reduction is semistable by basic restriction
\eqref{pi:filtered-induction-4}. Thus only the basic restriction of the input
contributes, even though its coefficient transform need not be basic on \(L\).
The induction on it is normalized \(i_Q\).

Identify the two resulting projective tests by
Whittaker heredity. Indeed the projection of the left Jacquet
of the generic cover to this lift represents the first test.
It is projective by exactness of induction, finite by commutation
of induction with sums and the finite block map. Its simple
dimensions are those of the generic cover of $L$, by
\S\ref{pi:chamber-tests-s1}. Choose this isomorphism once,
so it is natural on all inducing complexes and arrows.

Vary $E$ in \eqref{pi:free-induction-5}. Keeping the slots
for $z_L,N_L$ identifies their actions on both sides
by the inducing matrix rule, since taking first weight on
$\Xi$ retains the zero-block coordinates. This compares the
classical $\mathcal B_0$-modules, including completed covariants.
By the unit of Theorem~\ref{pi:compact} the answer is
$\mathcal B_0\otimes D$ concentrated in degree zero.
Consequently $Z_D$ is this free object, naturally on the
free tests. Indeed their mapping complexes on either side
have only degree zero by the unit adjunction and reductivity.
Truncation and passage to zeroth cohomology therefore preserve
the comparison with composition. Distinct weights have no
arrows since $\lambda$ acts trivially on $\mathcal B_0$.
Taking sections proves \eqref{pi:free-induction-2}.
\hfill\(\square\)
\space
\subsection{Jacquet modules as extremal weights}\label{pi:jacquet-fibre}\label{pi:jacquet}

For a completed compact basic complex and a cocharacter \(\lambda\) of
\((K\cap\widehat G_{\rm der})^\circ\) we bound the \(\lambda\)-weights of the
derived fiber of its framed module at the origin of the ambient polynomial
space. On the whole fixed subspace the upper extremal weight, with the
determinant and shift of Theorem~\ref{pi:jacquet-fibre-result1}, gives the
framed module of the normalized left Jacquet module. Both assertions follow
from one lowest-weight calculation. At a vector \(v\) the same calculation
gives the two ends \(U_v\), \(L_v\) of the fiber. For a projective cover the
upper end recovers the multiplicities of the constituents of the positive
standard modules by \eqref{pi:jacquet-fibre-8}.

In the notation of the relative comparison
(\S\ref{pi:free-induction}), take the integral derived direction \(\lambda\),
the parabolic \(Q\), Levi \(L\) with fixed placement, and \(\mathcal
B,\mathcal B_0,\mathcal B_{\le}\). Write \(\mathcal P,\mathcal P_0,\mathcal P_{\le}\) for the
corresponding ambient polynomial rings on both the matrix and vector variables
(on the whole space, on its zero-weight subspace and on its
nonpositive-weight subspace), with the same invariant
completion. Finite equivariant
coherent complexes over these polynomial spaces are perfect there, by the
zero-point argument in the proof before global sections
(\S\ref{pi:free-induction-s1}), or by restriction from \(\mathcal P\) when explicitly so
constructed. Set
\[
b_\lambda={\rm wt}_\lambda\det V_-^\vee,\qquad
d_-=\dim V_-,\qquad \mathfrak o=(z,N)=(0,0).
\]
The subscripts are the point weights of \(\lambda\). We use \(r_{Q_b}\) for
normalized Jacquet \emph{left} adjoint to \(i_{Q_b}\) on the basic group,
distinct from the opposite Jacquet used to find the positive head.

\begin{theorem}\label{pi:jacquet-fibre-result1}
Let \(D\) be any completed compact basic complex on a class \(b\),
extended by zero, and \(Y=\mathcal W_G D\). For all such \(\lambda\),
\begin{equation}\label{pi:jacquet-fibre-1}
-b_{-\lambda}\ \le\ {\rm wt}_\lambda
H(Y\otimes_{\mathcal P}^{\mathbf L} k_{\mathfrak o})\
\le b_\lambda .
\end{equation}
Put
\[
{\rm Jac}_\lambda Y=
(Y\otimes_{\mathcal P}^{\mathbf L} \mathcal P_0)_{b_\lambda}
\otimes\det V_-[-d_-].
\]
There is an isomorphism of coherent complexes for \(\mathcal B_0,K_0\)
\begin{equation}\label{pi:jacquet-fibre-2}
{\rm Jac}_\lambda Y
\simeq\mathcal W_L(r_{Q_b}D).
\end{equation}
On the right use the central Newton reduction, the indicated completed Levi
point, and basic extension by zero there. If there is no such reduction, set
the right side to zero. The upper inequality in \eqref{pi:jacquet-fibre-1} is
strict when that Jacquet complex vanishes. No inequality along a nonzero
ambient central character is imposed. All exterior algebras below use
generators in cohomological degree \(-1\).
\end{theorem}

\subsubsection{The first-weight rule}\label{pi:jacquet-fibre-s1}

Let \(Y\) for the moment be any bounded coherent equivariant \(\mathcal
B\)-module. Use the smooth ambient restriction itself, so the zero exterior
generators on the fixed space give the \(\mathcal B_0\)-action after
restriction. Indeed the full derived extension from \(\mathcal P\) to \(\mathcal P_0\) of the
presented algebra has the retained zero operators with exactly these
differentials. Put
\[
C(Y)={\rm RHom}_{\mathcal B}(Y,\mathcal B_{\le}),\qquad
A(Y)={\rm RHom}_{\mathcal P}(Y,\mathcal P_{\le})
\otimes\det V_{\le}^\vee[\dim V_{\le}] .
\]
These are internal complexes. \(C(Y)\) carries the parabolic \(P=K_0\ltimes
U^-\) action, with \(\mathcal B_0\) acting from the target. Initially take
\(K_0\) for the comparison with \(A(Y)\). For any integer \(m\) the following
is the first-weight rule.

\begin{itemize}
\item If the
cohomology of \(A(Y)\) has weights at least \(m\), so does \(C(Y)\), and
restriction identifies their weight \(m\) parts.
\item The
same bound on \(A(Y)\) is equivalent to that bound on its derived fiber at
\(\mathfrak o\). Its weight \(m\) under this bound is unchanged by derived
restriction to \(\mathcal P_0\). In particular when \(m=0\) there is a canonical
identification
\begin{equation}\label{pi:jacquet-fibre-3}
C(Y)_0\simeq{\rm RHom}_{\mathcal B_0}({\rm Jac}_\lambda Y,\mathcal B_0) .
\end{equation}
\end{itemize}

Here are proofs with the duality and convergence conventions. Let
\(D_{\le}\subset\mathcal B\) keep all polynomials and the exterior generators
of \(V_{\le}^\vee\) using the \(\lambda\)-splitting. Their differentials are
the corresponding components of the full equation. Then \(D_{\le}\otimes_{\mathcal P}
\mathcal P_{\le}=\mathcal B_{\le}\). The perfect exterior pairing into its top wedge
identifies the last object with \({\rm RHom}_{\mathcal P}(D_{\le},\mathcal P_{\le})\otimes\det
V_{\le}^\vee[\dim V_{\le}]\). The pairing is a chain pairing since the
differential lowers exterior degree. Adjunction gives \(A(Y)\) as the internal
Hom over \(D_{\le}\).

For the remaining generators resolve the relative diagonal of \(\mathcal B\)
over \(D_{\le}\) by adjoining divided powers on the differences of the two
copies of the exterior generators for \(V_+^\vee\). Those differences are
cycles because their differentials agree in the tensor over \(D_{\le}\).
Writing one copy and the differences as variables gives the usual exterior
resolution, with the divided-power generators in degree \(-2\). The extension
from \(D_{\le}\) is semifree. Tensor the resolution with the source on the
second side and apply Hom into the given target. Restriction to divided-power
count zero is the comparison to \(A(Y)\), and the other successive terms are
\[
A(Y)\otimes {\rm Sym}^j V_+[-2j],
\qquad j>0.
\]
Thus every later count strictly raises the lowest weight. Mapping out of the
infinite resolution is a limit of the finite stages. In each cohomological
degree the new terms eventually vanish since \(A(Y)\) is bounded by ambient
perfectness. This proves convergence and the first assertion. Equivalently on
each fixed weight the positive counts stop. The splitting was only used after
restriction to \(K_0\).

For the second assertion \(\mathcal P_{\le}\) has nonnegative function weights, its part
of weight zero is \(\mathcal P_0\), and the cohomology of \(A(Y)\) is finite over
\(\mathcal P_{\le}\). It has a lower bound, with each fixed weight finite over \(\mathcal P_0\).
Killing the positive coordinates by Koszul complexes adds strictly
positive function weights away from the term of count zero. Thus the least
cohomology weight survives unchanged on \(\mathcal P_0\). A nonzero coherent
\(K_0\)-equivariant complex there has nonzero derived fiber at the origin: its
nonempty closed invariant support meets the origin by central contraction of
\(V_0\) and nilpotent matrix contraction as in the relative proof
(\S\ref{pi:free-induction-s1}), and the last nonzero cohomology there survives
by Nakayama. Killing these weight-zero variables changes no weights. This
proves the equivalence, including the zero case.

In weight zero under the nonnegative bound, restriction to \(\mathcal P_0\) retains in
the source exactly weight \(b_\lambda\). The determinant and shift in \(A(Y)\)
split into the negative factor \(\det V_-^\vee[d_-]\) and the zero factor
\(\det V_0^\vee[\dim V_0]\). Move the first to the source by taking its dual.
The second is the top exterior pairing for \(\mathcal B_0\). This proves
\eqref{pi:jacquet-fibre-3} as a module statement: the adjunction over
\(D_{\le}\) used the dual action by precomposition, and the zero-block
operators on restriction are the same operators in that top pairing for
\(\mathcal B_0\). More explicitly one may base change the \(D_{\le}\)-linear
Hom into its relative coinduced module to \(\mathcal P_0\) using perfectness over \(\mathcal P\).
The exterior algebra on the negative variables then has zero differential and
the remaining factor is the Levi complex. Forgetting the negative exterior
action by its own top pairing is \(\mathcal B_0\)-linear, since the zero factor
acts on the second tensor factor with the graded tensor signs. This verifies
compatibility also with the algebra acting on the free target in
\eqref{pi:jacquet-fibre-3}.

\subsubsection{Proof of Theorem~\ref{pi:jacquet-fibre-result1}}\label{pi:jacquet-fibre-s2}

Now take \(Y=\mathcal W_G D\) as in the theorem. For every finite
\(K_0\)-module \(E\) of pure weight \(e\), Theorem~\ref{pi:compact} and free relative induction
\eqref{pi:free-induction-2} give
\begin{equation}\label{pi:jacquet-fibre-4}
{\rm RHom}(D,\mathsf E_Q T_E^L X_L)
\simeq {\rm RHom}_{\mathcal B,K}(Y,I_Q(\mathcal B_0\otimes E))
\simeq R\Gamma(P,C(Y)\otimes E).
\end{equation}
The last adjunction uses the homogeneous bundle and derived rational group
cochains. It can be checked on an equivariant semifree resolution of \(Y\) with
finitely many generators in each degree bounded above and the bounded exterior
target. In each Hom degree this gives finite sums of rational modules. Thus the
group calculation is on rational representations.

The left side vanishes if \(e>0\). The source is on a basic class, and the
target would require a reduction with strictly positive degree against the
dominant character corresponding to \(\lambda\), impossible by the semistable
inequality (\S\ref{pi:open-matrices-s2}). The character can be multiplied to be
integral, and the basic slope pairs to zero because \(\lambda\) is in the
derived apartment. The input need not be basic on \(L\). For \(e=0\) the same
equality argument as in the first-degree comparison
(\S\ref{pi:free-induction-s3}) forces the central Newton reduction of \(b\),
unique if present, with semistable Levi bundle. The restriction is induction on this form of the basic restriction of the input. All other degrees
of \(Z_L\) have zero test on either side. Hence for \(e=0\) the left side is
\begin{equation}\label{pi:jacquet-fibre-5}
{\rm RHom}_L(r_{Q_b}D,T_E^L X_L) ,
\end{equation}
naturally on the free tests, using the given lifted point. Indeed this is
left Jacquet adjunction after basic restriction. The completed Jacquet
of a projective is projective, first by exact induction commuting
with sums and then by the completed summand on the finite block map. For a
finite complex apply the comparison on its terms. A missing reduction or zero
projected Jacquet gives zero throughout \eqref{pi:jacquet-fibre-5}.

Suppose the least weight of \(A(Y)\) is \(m<0\). By the first-weight rule it is
also the least weight of \(C(Y)\), with the same nonzero cohomology. Take \(E\)
dual to a simple \(K_0\)-constituent there. It has weight \(-m>0\). The
normalized positive cochains of \(U^-\) add strictly positive weights, hence
\eqref{pi:jacquet-fibre-4} retains exactly the \(K_0\)-invariants of that
lowest degree tensored with \(E\). This contradicts the vanishing. Here one can
first take the rational cohomology of the radical on each cohomology group,
then reductive invariants. The internal complexes are bounded below by the
diagonal resolution. Thus \(A(Y)\) has nonnegative weights. Its derived ambient
fiber is the dual of the fiber in \eqref{pi:jacquet-fibre-1}, with the
determinant of weight \(b_\lambda\) and its shift. This proves the upper
inequality in \eqref{pi:jacquet-fibre-1}. Apply the same argument to
\(-\lambda\) for the other inequality. If \eqref{pi:jacquet-fibre-5} vanishes
identically the identical argument excludes \(m=0\) as well, giving strictness.
This proves the weak bounds without another detection at a pair of opposed
flags.

For \(e=0\), \eqref{pi:jacquet-fibre-3} and the very same radical calculation give
\[
{\rm RHom}_{\mathcal B_0,K_0}({\rm Jac}_\lambda Y,\mathcal B_0\otimes E)
\simeq
{\rm RHom}_{\mathcal B_0,K_0}
(\mathcal W_L(r_{Q_b}D),\mathcal B_0\otimes E).
\]
This is an equivalence of modules of maps on the weight-zero free category. The
first-weight comparison used the internal Hom into \(\mathcal B_{\le}\) before
tensoring with \(E\), preserving its \(\mathcal B_0\)-action by
\eqref{pi:jacquet-fibre-3}. The geometric step used the natural identification
on those same free objects in \eqref{pi:free-induction-2} of free induction
(\S\ref{pi:free-induction}). The right object has weight zero because the
central Newton degree pairs trivially with \(\lambda\). Consequently the free
tests recover the internal dual on both sides, by equivariant free generation
on the chart. Internal dual into \(\mathcal B_0\) is involutive on
bounded coherent modules by the top exterior pairing and perfectness over
\(\mathcal P_0\). Dualizing proves \eqref{pi:jacquet-fibre-2}. In particular
\eqref{pi:jacquet-fibre-2} compares complexes and not just their Euler classes.
\hfill\(\square\)

\subsubsection{The two ends of a fiber}\label{pi:jacquet-fibre-s3}

For \(v\in V\) write \(C_v\) for the centralizer of the L-parameter at \(v\), \(T_v=\mathfrak k v\)
for the orbit tangent, \(N_v\) for an equivariant complement, \(\mathfrak
l=\mathfrak k_v\) and \(n=\dim N_v\). Use the real part before the Deligne
grading (\S\ref{pi:polar-support-s1}), modulo the ambient split center, for
\(\lambda\). Replace it inside the same face by an integral multiple of a
rational point fixed by \(C_v\). Indeed the real point belongs to the center of
\(C_v^\circ\), fixed by the components, and the signs and equalities for all
roots are rational in a containing torus. This gives the positive parabolic of
the standard module. By the raising calculation there all weights of \(N_v\)
are strictly positive. Put \(d={\rm wt}_\lambda\det N_v\). On the open take
\(n=d=0\), whether or not \(\lambda=0\).

Restrict \(Y\) in the derived sense in the \emph{vector variable} to \(v\). The
algebra there reduces to
\[
k[\mathfrak l]\otimes\Lambda(N_v^\vee[1])
\]
with zero differential and the induced invariant completion. Indeed the matrix
equations in \(T_v\) are independent linear coordinates cutting out \(\mathfrak
l\), and the other equations vanish. Use \(C_v\)-equivariant splittings. Let
\(F_v(Y)\) be the cohomology after this restriction and further derived tensor
over the reduced presentation's \emph{polynomial matrix factor} \(k[\mathfrak
l]\) with its residue at zero. Set
\begin{equation}\label{pi:jacquet-fibre-6}
U_v(Y)=F_v(Y)_0,\qquad
L_v(Y)=\det N_v\otimes F_v(Y)_{-d}[-n] .
\end{equation}
Ambient derived fiber at \((0,v)\) has cohomology
\begin{equation}\label{pi:jacquet-fibre-7}
\Lambda(T_v^\vee[1])\otimes F_v(Y).
\end{equation}
To see this retain the module action after eliminating the independent
equations, so the matrix complement acts through zero. Resolve the matrix
residue by coordinates and split off their exterior complex for this
complement. The isomorphism of the complement with \(T_v\) uses the orbit
differential. The computation can equally be made after flat completion at
\((0,v)\).

By \eqref{pi:jacquet-fibre-1} the weights of \(F_v(Y)\) are in \([-d,0]\). In
detail, for any integral derived direction fixing \(v\) the two bounds in
\eqref{pi:jacquet-fibre-1} hold at \((0,v)\) as well. Along the fixed line
\((0,tv)\) apply upper semicontinuity to each weight in a perfect complex. The
nonzero fibers are isomorphic for this calculation, since the real part of the
\emph{semisimple parameter} scales the entire vector space uniformly and is central in
\(K^\circ\), fixed by \(K\). A rational cocharacter with the same property
exists by the linear equations on the fixed center, with a common nonzero
vector weight if \(V\ne0\). Remove the two exterior extremes of \(T_v^\vee\) in
\eqref{pi:jacquet-fibre-7} to leave the two extremes of \(N_v^\vee\). This proves
the assertion. Both spaces in \eqref{pi:jacquet-fibre-6} are trivial under
\((C_v\cap \widehat G_{\rm der})^\circ\). Indeed perturb \(\lambda\) in both directions
along any cocharacter in this connected group. It commutes with \(\lambda\) and
still fixes \(v\). For sufficiently small perturbations all normal weights
remain positive. On the upper end both signs must then give nonpositive
weights. On the lower end the same argument applies after adding the perturbed
determinant weight. These tests suffice by reductivity and include \(N_v=0\). The
ambient central character remains the weight \(-b\) of the dual enhancements.

\emph{Multiplicities at the upper end.} For the basic projective
\(P_\pi\) at any irreducible representation on this semisimple parameter,
\begin{equation}\label{pi:jacquet-fibre-8}
U_v(\mathcal W_G P_\pi)
\simeq \bigoplus_\tau
R_\tau^\vee\otimes
k^{[\,i_{Q_b}\tau:\pi\,]}
\end{equation}
in degree zero, as representations of the \emph{whole} \(C_v\). Here \(\tau\)
runs through the twisted tempered inducing irreducible representations at this precise polar
parameter on the central Newton reduction, with no terms when it is absent.
Here \(R_\tau^\vee\) is the dual enhancement of \(\tau\), the dual of its
enhancement \(R_\tau\) in the kernel \eqref{pi:regular}, inflated by the polar identification
(\S\ref{pi:ordinary-kernel-s2}). The multiplicities \([i_{Q_b}\tau:\pi]\) are
evaluated in \S\ref{pi:ordinary-stalks}.

Indeed \(T_{v,-}=V_-\), \(T_{v,0}=V_0\). The largest permitted weight \(b_\lambda\) in
\eqref{pi:jacquet-fibre-7} takes exactly the top power of \(T_{v,-}^\vee\), none of
\(T_{v,+}^\vee\), and weight zero in \(F_v\). The correction in \({\rm Jac}_\lambda\)
removes this top wedge including its shift. On the Levi side \(v\) has open
orbit in \(V_0\) with reductive stabilizer \(C_v\) by polar resolution
(\S\ref{pi:polar-support-s2}). Consequently taking ambient fixed-space fiber
after \eqref{pi:jacquet-fibre-2} gives
\[
\Lambda(V_0^\vee[1])\otimes U_v(Y)
\simeq
\Lambda(V_0^\vee[1])\otimes F_{v,L}(\mathcal W_L r_{Q_b}D).
\]
The common graded exterior factor cancels by the coefficient of degree zero and
recursion from the top degree in the representation ring. This step gives an
isomorphism of graded representations by semisimplicity.

For a Levi completed projective, \(F_{v,L}\) here is exactly the residue of the
Levi matrix module of \eqref{pi:open-descent-1}, applied to the projected
Jacquet projective on \(L\). Indeed the
vector map on the open is the bundle of stabilizer Lie algebras before
completion. Its derived restriction in the base variable is equivariant descent at \(v\), by flatness of the homogeneous torsor. The
remaining matrix tensor is derived over that stabilizer's matrix ring. The
framed calculation for the internal Hom restricts to the open by compactness,
since on the affine atlas tensoring with the regular coefficient
tests all representations. A principal localization is a filtered colimit
and a quasi-compact open is computed by a finite \v Cech complex.
These operations commute with the probe on the atlas, including
for principal coordinates that are not invariant. Scalar Koszul
reductions there compute the projective tests. Test the descended complex
against each finite-dimensional irreducible \(C_v\)-module \(D'\) by the
functor \(((D')^\vee\otimes -)^{C_v}\), which is exact since \(C_v\) is
reductive. On the open the matrix space at \(v\) is \(\mathfrak
c_v={\rm Lie}\,C_v\), and the covariants of a finite equivariant module are
finite over the invariants, as in \S\ref{pi:open-descent-s4}, also after flat
invariant base change. By bounded coherence (\S\ref{pi:compact-comparison})
each test therefore has bounded cohomology, finite over the completed scalar
ring. The ring \(k[\mathfrak c_v]^{C_v^\circ}\) is finite over \(k[\mathfrak
k_0]^{K_0}\): include a Cartan subalgebra of \(\mathfrak c_v\) in one of
\(\mathfrak k_0\), which is possible since \(C_v\subset K_0\), and pass to the
quotients by the finite Weyl and component groups. On these Cartan quotients
only the origin lies over the invariant origin, so the completion of
\(k[\mathfrak c_v]^{C_v^\circ}\) at zero is its base change to the completed
scalar ring. Thus the scalar Koszul limit of \S\ref{pi:open-projectives-s3}
recovers each test without further completion, as shown at the end of that
subsection. Reassembling the isotypic summands as in
\S\ref{pi:open-descent-s4} gives the whole rational \(C_v\)-module. Central twist removal makes
no change to this calculation. For clarity, one can apply the graph comparison
(\S\ref{pi:central-period-s4}) on each finite scalar test to the generic source
and the second basic input, with the torus character fixed. The generic
projective twists to the generic projective, since the character is trivial on
the maximal unipotent. Mapping out of it tests only basic restriction. For each
ambient representation the torus modification carries the same character to the
translated degree of \eqref{pi:graph-degree}. The variable tuple is multiplied by the central cocycle, so
all maps of tensor words are transported by that change of frame, leaving the stabilized representations, the vector and the matrix logarithm unchanged. Direct
summands and localization give the comparison for arbitrary tests on the chart.
Equivalently use the twisted unit argument (\S\ref{pi:standard-order}) at every
scalar order. More precisely, let \(P\) be a twisted tempered projective
and \(\mathscr R_L\) the ring \(\mathscr R\) of \eqref{pi:open-descent-1}
for the Levi subgroup \(L\). Before the residue at the zero matrix is
taken, the matrix module of \(P\) is \(\mathscr R_L\otimes_k R_\tau^\vee\)
in degree zero, free over \(\mathscr R_L\). The derived tensor product with the residue field at
the zero matrix therefore leaves exactly \(R_\tau^\vee\) in degree zero.
The remaining projectives give zero.

Finally the multiplicity of \(P_\tau^L\) in the projected Jacquet of \(P_\pi\) is
\[
\dim {\rm Hom}_L(r_{Q_b}P_\pi,\tau)
=\dim{\rm Hom}_{G_b}(P_\pi,i_{Q_b}\tau)
=[i_{Q_b}\tau:\pi].
\]
This proves \eqref{pi:jacquet-fibre-8}. \hfill\(\square\)
\space
\subsection{Duality}\label{pi:basic-duality}

Bernstein--Zelevinsky duality on projectives corresponds to duality of
\(\mathcal B\)-modules, twisted by the Chevalley involution
(Theorem~\ref{pi:basic-duality-result1}). Consequently the lower end of a
fiber is dual to an upper end, so both are concentrated in degree zero,
and contragredients of the members of the regular kernel are computed
by the involution \eqref{pi:basic-duality-4}.

Use the Chevalley involution \(\vartheta\) of \(\widehat G\) preserving the based datum,
acting on the based torus by \(-w_0\), extended by the identity on the Weil
group. It is defined on central covers as well. A prime means passage to
\(\vartheta\theta\) \emph{and} the inverse Whittaker character on the same
radical. All basic and rigid objects with their identifications stay fixed.

\begin{theorem}\label{pi:basic-duality-result1}
For a completed basic projective \(P\), set \(Y=\mathcal W P\), and use
\(\mathbb D\) for geometric Bernstein--Zelevinsky duality on completed
compacts. Then
\begin{equation}\label{pi:basic-duality-1}
D_{\mathcal B}Y:={\rm RHom}_{\mathcal B}(Y,\mathcal B)
\simeq\vartheta^*\mathcal W'(\mathbb D P).
\end{equation}
Here \(\vartheta\) on the chart acts by its differential on both variables. In
the notation of the polar endpoint (\S\ref{pi:jacquet-fibre-s3}),
\begin{equation}\label{pi:basic-duality-2}
L_v(\mathcal W P_\pi)^\vee
\simeq \vartheta^* U_{\vartheta v}
(\mathcal W' P_{\pi^\vee}) .
\end{equation}
In particular \emph{both} ends are concentrated in degree zero at every orbit.
\end{theorem}

The proof works with the free modules of
\S\ref{pi:free-induction}.

\subsubsection{Duality on free modules}\label{pi:basic-duality-s1}

On compacts the involutive anti-equivalence \(\mathbb D\) represents the pairing
\[
L(A,B)=p_\natural(A\otimes B)={\rm RHom}(\mathbb D A,B),
\qquad p:{\rm Bun}_G\to *,
\]
in the solid formalism of \cite[Proposition VII.7.6]{iiaFS}. In the relative
theory the pairing uses lower shriek with the trivial dualizing complex as in
\cite[Theorem 3.1(iv)]{iiaMS}, with the same switch by Theorem 5.7 there. The
duality preserves the basic open and there is smooth algebra duality.
On scalars it interchanges the indicated points by Proposition
IX.5.3~\cite{iiaFS}. It extends to the completed compact comparison by change
of scalars and retracts as in the completion argument
(\S\ref{pi:compact-comparison}). In a finite matrix of compact inductions from
compact opens on a basic group it transposes the matrix with inversion of the
Hecke functions. On simple tests the projectors on
\(\pi,\pi^\vee\) have equal rank, by the perfect pairing of the
finite-dimensional invariant spaces. Completion and idempotent splitting
preserve this calculation. Consequently \(\mathbb D P_\pi=P_{\pi^\vee}\),
without a shift. In particular \(\mathbb D X\simeq X'\) for the generic
source. Indeed the calculation on standard modules (\S\ref{pi:chamber-tests})
gives inverse-datum genericity under smooth duality, including unbounded simple
quotients, by additivity. Choose one such projective identification.

For an ambient coefficient \(E\) the Hecke formula on free tests is
\begin{equation}\label{pi:basic-duality-3}
\mathbb D(T_E X)
\simeq T_{\vartheta_* E^\vee}X' .
\end{equation}
We need this as a contravariant functor on the full category of tests. We
specify the direction on arrows.

\begin{itemize}
\item In
\cite[Theorem IX.2.2 and proof]{iiaFS} the pairing moves \(T_E\) from the first
to the second variable by the switch \emph{without a dual}. The switch is
precomposition by \(\vartheta\) up to the inner adjustment in \cite[Proposition
VI.12.1]{iiaFS}. The sum of the positive coroots in the dual group at a
square root of \(-1\) gives a lift of this adjustment fixed by the diagram
action. Use this same tensor identification throughout.
\item The
comparison in the pairing commutes with the separate Weil operations on
different legs, with the same Weil elements. In fact form it relative to the
product of divisor spaces. The two sides compute relative homology of the same
Hecke correspondence, with its endpoint pullbacks switched and the
corresponding Satake sheaf. This follows by the projection and base change
formulas of \cite[Proposition VII.3.1]{iiaFS}. The switch on the modifications
is over the base, commutes with the relative dual defining the solid Satake sheaves
and respects fusion and intertwiners. The comparison of Satake sheaves descends with the
pinned action by the indicated invariant adjustment. By \cite[Corollary
IX.2.3]{iiaFS} both legs with these operations come from their Weil
actions. Relative homology after tensoring by the other constant input retains
this descent by base change. Pullback from the Weil classifying space is fully
faithful by \cite[Proposition IX.1.1]{iiaFS}, also for the trivial group on the
base. This gives the stated compatibility. One may use the finite regular diagram representation to include geometric intertwiners, taking the desired geometric
summands before and after the operation.
\item Taking
the adjoint on the second variable introduces the dual in
\eqref{pi:basic-duality-3}. Thus an arrow of coefficient bundles goes to the
transpose of its transported matrix. For a group word, the transpose is the
\emph{inverse word acting in the dual representation}. The tuple point itself
is transported by \(\vartheta\), with no inversion of its Weil argument. The
same computation for a matrix entry of a product follows by using separate
legs, inserting the two intertwiners, and moving evaluation and coevaluation
across the pairing.
\end{itemize}

Here these arrows determine the test category. On the framed tuple scheme of
the chart at \(\theta\) (\S\ref{pi:diagonal-frame-s1}) the coordinate algebra
is generated by entries of the finitely many group variables of the discrete
quotient, including inverses. An equivariant matrix between ambient representations
lifts through these defining equations by reductivity. Thus before completion
it is a sum of the indicated matrix coefficients with two exterior coefficients, by
taking tensor products of the entries. One can first project to the desired
diagram cosets, whose action is fixed. At finite invariant orders the same
lifting argument applies. The covariants are finite over invariants, so these
maps are dense after completion. The maps of tests are continuous there by
finite scalar change (\S\ref{pi:compact-comparison}). This argument uses the
action of the whole chart, not only the action at closed points. Every finite-dimensional
representation of \(K\) is a summand of an ambient restriction by extending matrix
coefficients from the closed reductive subgroup. Hence
\eqref{pi:basic-duality-3} and its arrow rule hold on all free tests. There are
no additional higher maps to specify on this subcategory. Indeed \(\mathcal B\)
is classical by the orbit codimension calculation
(\S\ref{pi:incidence-tests-s1}), and the free equivariant Hom complexes are
concentrated in degree zero by reductivity. This holds for the geometric tests
by the unit adjunction. Truncation through degree zero followed by zeroth
cohomology gives the comparison of the enriched subcategories with their
categories. Consequently \eqref{pi:basic-duality-3} with its maps
gives the equivalence on tests needed to compare modules of maps.

\subsubsection{The lower end}\label{pi:basic-duality-s2}

Testing \(D_{\mathcal B}Y\) by a free module \(E\) gives
\[
\begin{aligned}
{\rm RHom}_{\mathcal B,K}(Y,\mathcal B\otimes E^\vee)
&\simeq {\rm RHom}(P,T_{E^\vee}X)\\
&\simeq {\rm RHom}(T_{\vartheta_* E}X',\mathbb D P)\\
&\simeq {\rm RHom}_{\mathcal B,K}
(\mathcal B\otimes E,\vartheta^*\mathcal W'\mathbb D P).
\end{aligned}
\]
The two outer comparisons follow from Theorem~\ref{pi:compact}. By the preceding arrow calculation these agree
as modules on the free category. These modules determine the objects by
equivariant free generation on the affine quotient chart, proving
\eqref{pi:basic-duality-1}.

The top exterior pairing identifies \(D_{\mathcal B}\) with ambient perfect
duality tensored by \(\det V^\vee[\dim V]\), keeping the action by
precomposition with the graded signs. In particular it commutes with derived
specialization of the vector variable, using the specialized algebra. After
eliminating the regular orbit equations that algebra is a polynomial matrix
factor with exterior part \(\Lambda(N_v^\vee[1])\). Apply the same pairing there
and then specialize the matrix factor at zero. This proves
\[
F_v(D_{\mathcal B}Y)
\simeq F_v(Y)^\vee\otimes\det N_v^\vee[n].
\]
The determinant line has weight \(-d\). Thus taking weight zero gives the dual
of the normalized lower end. Since the involution transports the triple and the
polar direction, \eqref{pi:basic-duality-1} gives \eqref{pi:basic-duality-2}.
The concentration now follows by the Jacquet calculation
\eqref{pi:jacquet-fibre-8} on both semisimple parameters. \hfill\(\square\)

\subsubsection{Contragredients on every form}\label{pi:basic-duality-s3}

For each member of a regular kernel with enhancement \(\alpha\), on a fixed basic class
or identified rigid object \(x\), one has
\begin{equation}\label{pi:basic-duality-4}
\pi_{\Phi,x,\alpha,\mathfrak w}^{\vee}
\simeq
\pi_{\vartheta\Phi,x,\vartheta_*\alpha^\vee,
\mathfrak w^{-1}}.
\end{equation}
First let \(\Phi\) be bounded and the form basic. Its orbit is open, so \(N_v=0\)
in \eqref{pi:basic-duality-2}. The upper and lower spaces coincide on that
orbit and give the dual enhancements of the corresponding projectives by open descent
(\S\ref{pi:open-descent}). Smooth contragredience preserves temperedness by
unitary conjugation. Thus \eqref{pi:basic-duality-2} gives the enhancement
after transport, proving \eqref{pi:basic-duality-4} in this case. For any polar
Levi the real central twist in the smooth dual is inverted, and the Levi
Chevalley operation inverts the central parameter. The dual of the two opposite
inductions and their image in the regular kernel \eqref{pi:ordinary-kernel-4}
reverses the arrow and dualizes the inducing datum. It therefore takes the
positive head to the positive head for the opposite parabolic and negative
twist. Indeed normalized induction commutes with smooth dual by pairing in the
compact model, and the image is the unique simple quotient in the new
direction. This proves \eqref{pi:basic-duality-4} on all inner forms. To
identify the parameter and datum here, transport the opposite parabolic to
standard by the Weyl element \(w_0^G w_0^L\), preserving the positive simple
system in the Levi. The composite with \(-w_0^L\) is \(-w_0^G\). Use a pinned
representative on the dual side, with the restricted based isomorphism as in
the parabolic position calculation (\S\ref{pi:standard-order-s3}). The dual
conjugations involved in pinning that isomorphism are harmless up to
simultaneous conjugacy. On the smooth side this is transport of the fixed
reduction with its identification, with the Whittaker character on the
quasi-split Levi carried by the based isomorphism. It does not require the
absolute representative to be a point of the inner form.

For rigids, \eqref{pi:basic-duality-4} commutes with the finite correction and
torus change \eqref{pi:rigid-weights-1}, \eqref{pi:rigid-weights-3}. The
involution inverts both the Newton character on the larger cover and the
character pulled from the rigid torus. Taking duals and transporting leaves the
combined correction unchanged. It inverts the central group, so the positive
central character returns to that of the \emph{same} rigid object. Under a
suitable enlargement (\S\ref{pi:rigid-kernels-s1}) the involutions commute with
the dual projection and the discrepancy characters in the quotient torus are
inverted. Thus this same enlargement works on the other semisimple parameter. The
irreducible restriction at this enlargement commutes with smooth duality.
Indeed the restricted smooth dual maps nontrivially to the dual of the
restriction by the pairing and both are simple by descent on a semisimple parameter
(\S\ref{pi:rigid-kernels-s3}). This proves \eqref{pi:basic-duality-4}.
\space

\section{Projective covers and intersection complexes}\label{pi:recognition}

We identify the framed module of the projective cover of an irreducible
\(\pi\) with a module built from the graded symbol of the intersection
complex of the orbit of \(\pi\) (\S\S\ref{pi:graded-symbol},
\ref{pi:endpoint-recognition}). A maximal orbit in the support of the
projective has a nonzero upper end; the two norm inequalities show that
the orbit of \(\pi\) is already maximal; vanishing of odd stalks lets the
identification on that orbit lift, so the geometric module splits off,
and indecomposability finishes the proof. The multiplicities of the
standard modules follow (\S\ref{pi:ordinary-stalks}).

\subsection{The geometric module of an orbit}\label{pi:graded-symbol}

From the graded symbol of an intersection complex on an orbit closure in
\(V\) we build an equivariant \(\mathcal B\)-module \(P_i\)
\eqref{pi:graded-symbol-1} and compute the two ends of its fibers
\eqref{pi:graded-symbol-3}. Adding a second grading to the cohomological
degree recovers the stalk degree, whose parity enters the lifting argument
of \S\ref{pi:endpoint-recognition}.

Use the complex group \(K\), vector space \(V\), and matrix equation \(\mathcal
B\) of the chart (\S\ref{pi:incidence-tests-s1}), initially without
scalar completion. We may use the finite character cover \(K'\) in the central
weight construction (\S\ref{pi:arthur-fibre-s3}). Let \(O_i\) be an orbit of
dimension \(o_i\), and \(\rho_i\) a finite equivariant system there of Hodge
type zero. Let \(I_i\) denote its perverse intersection extension,
\(B_i=I_i[-o_i]\), \(M_i\) its graded right symbol \emph{before} the shift, and
\(S_{i,v}^k=H^k((B_i)_v)\). We include the full stabilizer action. Write
\(i^*\) for the index of the dual system \(\rho_i^\vee\) on the same orbit.

\subsubsection{The module and its two gradings}\label{pi:graded-symbol-s1}

Let \(u\) be the cotangent variable, \(w\) the vector variable, and \(z\) the
matrix. Define \(P_i\) by the complex
\begin{equation}\label{pi:graded-symbol-1}
M_i\otimes\Lambda V\otimes k[\mathfrak k],\qquad
\partial=-\iota_u+ (z w)\wedge,\qquad
\epsilon_\alpha=\iota_\alpha .
\end{equation}
Here \(zw\) means the infinitesimal action. For symbol order \(s\), exterior
rank \(r\) and polynomial matrix order \(m\), set
\begin{equation}\label{pi:graded-symbol-2}
q=2s+r+o_i,\qquad g=2m-2(s+r).
\end{equation}
The first is cohomological degree. In the auxiliary grading \(g\) give the
functions of \(w\) degree zero, the linear functions of \(z\) and the equation
generators \(\epsilon_\alpha\) degree two. Formula \eqref{pi:graded-symbol-1}
treats the identity map and \eqref{pi:graded-symbol-2} includes the projective
shift. The equation generators anticommute, and their anticommutator with
\(\partial\) is \(\alpha(zw)\). The square of \(\partial\) vanishes by the
infinitesimal moment relation (\S\ref{pi:arthur-fibre-s2}). The differential
has degrees \((1,0)\), so \eqref{pi:graded-symbol-1} defines an actual
equivariant \(\mathcal B\)-module. When implementing a shift of a differential
module one can instead start with \(q=2s+r\) and shift by \([-o_i]\), using the
graded shift signs. The two conventions are isomorphic by the corresponding
degree signs.

The cohomology is bounded coherent. Filter by \(s+r\) in decreasing order, a
finite filtration in every cohomological degree since \(r\) is bounded. The
first differential is the Koszul contraction in the cotangent coordinates. Its
homology has only finitely many orders and ranks, since it is finite over
\(k[V]\) before adjoining \(z\). Thus the first page lies in a fixed finite
range of \(q,s+r\), with finite modules over the ambient polynomial ring. The
same calculation works after flat invariant completion. The fine grading \(g\)
on maps will be used before this completion.

\subsubsection{The two ends}\label{pi:graded-symbol-s2}

At \(v\in\overline O_i\) write \(a=\dim Kv,\ b_i=o_i-a\). Use
\(N_v,\lambda,n,d,C_v\) of the polar calculation (\S\ref{pi:jacquet-fibre-s3}),
using the inverse image of \(C_v\) and a multiple of \(\lambda\) when
necessary. Use the same \(g\) on the normal determinant in the endpoint
definition as on vector coordinates, namely zero. Then \(F_v(P_i)\) has
contraction weights in \([-d,0]\) and its two normalized endpoints have only
even \(q\). In terms of the \emph{sum} \(h=q+g\) one has
\begin{equation}\label{pi:graded-symbol-3}
U_v(P_i)_{h=k}\simeq S^k_{i,v},\qquad
L_v(P_i)_{h=2b_i-k}\simeq (S^k_{i^*,v})^\vee.
\end{equation}
These are isomorphisms of stabilizer types, summing over the other grading.
Both vanish off the closure. On the leading orbit the object, after removal of
its boundary, is the free module over the stabilizer matrix space with
the leading representation in \(q=g=0\) on generators, supported on that orbit.
The unipotent radical acts trivially on those generators.

First we verify the available parity theorem. Write
\(\theta=\theta_u|\cdot|^A\) using the absolute part of the semisimple parameter
itself, so the residual part \(\theta_u\) is bounded. In \(H=Z_{\widehat G}(\theta_u)^\circ\), the
Lie algebra of \(K\) and \(V\) are the degree zero and degree one spaces for
\(A\). Indeed the absolute part first separates the real weights, then the
bounded action must fix each required vector. The connected group \(K^\circ\)
is the connected centralizer in \(H\) of \(A\), by equality of Lie algebras. We
may remove the center of \(H\) in the grading, and replace \(A\) by a rational
vector with the same equalities for all roots at zero and one and no new
equalities, by rational linear algebra. Scale it to an integral cocharacter of
the simply connected derived cover, using a further multiple to lift into the
acting cover on the degree-zero group when needed. This makes \(V\) a fixed
positive degree \(j\) in an integral grading. More precisely the simply
connected derived \emph{ambient} group acts on its Lie algebra. For
equivariance of local systems use its connected degree-zero subgroup, whose map
to \(K^\circ\) may itself require a finite central cover. Such a cover can be
dispensed with as follows for the systems used here.

Take the character cover with \(\mu=l\nu_b\) in the basic weight convention
(\S\ref{pi:rigid-weights-s1}). Its character is trivial on \(\widehat G_{\rm der}\).
Hence the derived ambient map lifts with root coordinate one. This includes the
case \(\mu=1\). More generally the same holds for any character of \(\widehat G\). Its
connected degree-zero subgroup has the same orbits as \(K^\circ\), since the
extra central torus of \(H\) acts trivially in the adjoint representation and
the derived map is surjective up to that torus. Thus after forgetting
components each leading finite system is a sum of equivariant systems on these
orbits. Reduce the integral grading modulo an integer larger than twice the
range of its degrees, so that both the zero part and degree \(j\) stay
unchanged. All elements of that degree are nilpotent by contraction (or degree
raising). Apply \cite[\S14 and Theorem 14.10(a)]{piLY2} over characteristic
zero. Their extension is unshifted on the orbit as specified on p.
1~\cite{piLY2}. This gives \(S^k_{i,v}=0\) for odd \(k\), also for complex
coefficients by constructible comparison on the finite systems and passage to
idempotents. The argument applies to the connected factors on each component,
hence with the full equivariance. By intermediate extension \(k<b_i\) at every
boundary orbit, and \(k=0\) on the leading orbit.

\subsubsection{Weight zero on a contracted slice}\label{pi:graded-symbol-s3}

We give the filtered calculation for \eqref{pi:graded-symbol-3}. Let \(W\) be
an affine space with strictly positive integral contracting point weights
\(a_l\). Let \(I\) be a pure intersection extension from a finite type-zero
system on an invariant smooth open dense in its support, with equivariance for
this contraction. Use its filtered right module \(\mathcal M\). In algebraic de
Rham, with the last term in degree zero, the following assertions hold.

\begin{itemize}
\item All
the cohomology groups of the graded de Rham complex on \(W\) have nonpositive
contraction weights.
\item In
contraction weight zero the spectral sequence from the order filtration
degenerates on the first cohomology page. Thus the groups of the graded complex
in degree \(j\), summed over order, give the associated graded of \(H^j(I_0)\),
where the subscript denotes the stalk at the origin.
\end{itemize}

For the proof use a rational permutation system before taking the required
complex summand. A point support gives the assertions by the delta module. For
any other irreducible support one can realize the required extension as a
summand of the projective direct image from a smooth line bundle \(D\) over a
smooth projective variety \(Y\), with scalar action on the line. Here are
details accounting for the action. Take a finite equivariant cover trivializing
the local system \(\rho_i\), for instance the transports of a frame of the permutation
system. The connected torus lifts by equivariance. Use the finite power map
\(w_l=t_l^{a_l}\), pull back the cover, take the reduced components dominating
the open, and normalize over the cones in \(t\)-space. One can shrink to dense
opens where these finite maps are étale, by separability, including when a
coordinate vanishes identically. The permutation representation of the
composite contains the original by transfer. All choices of components may be
made invariant under the connected torus, and the action extends over
normalization.

Away from the vertex this is a finite equivariant map to a punctured cone with
scalar action. It descends along the principal scalar bundle to a
finite map to the projectivized cone. Take a projective resolution of its
source, and let \(D\) be the pulled-back tautological line. Its map to \(W\) is
projective by closed incidence in \(Y\times\mathbb A_t^{\dim W}\) and the
finite power map. Generically it realizes the required permutation cover with
extra summands allowed. The strict support decomposition on the image therefore
contains the required type-zero object.

Use projective strictness, the filtered decomposition and the graded de Rham
comparison \cite[Theorem 16.1, Corollary 16.4 and Theorem 28.1]{iiaSchnell}
on the pure direct image of the constant object on \(D\). On the total image both calculations are made upstairs with the dimension
shift of \(D\). Under affine projection \(D\to Y\) the fiber coordinate and its
differential have weight \(-1\). Thus the forms have only nonpositive weights.
In weight zero precisely the forms from \(Y\) remain, as a complex with its
filtration by form degree. This gives finiteness and degeneration in this
weight by projective Hodge theory on \(Y\).

To pass to a summand use the natural truncation triangles of the strict
filtered direct image. Their connecting maps vanish after the cohomology
operations above because the triangles split by the filtered decomposition
theorem. They are equivariant, so this gives additivity on weights without a
choice of equivariant splitting. The strict support summands are invariant by
connectedness. On the generically finite part the finite-system splitting used
here is itself equivariant and extends by uniqueness. Thus each summand has the
asserted weight bound and finite first page at weight zero. The order
filtration is bounded below and exhaustive, and above its last nonzero graded
cohomology all further filtration inclusions are cohomology isomorphisms in
this weight. Filtered unions are exact. Consequently the sum of dimensions of
that first page in any degree dominates the corresponding final dimension for
each summand, with equality for the total. This proves degeneration on each
one. The underlying cohomology is the stalk at zero by contraction, as can be
seen by the radial product outside zero and nested radial neighborhoods, using
algebraic de Rham comparison for regular holonomic modules. The scaling action
on that stalk is trivial by connectedness. The resulting associated graded
identification respects any reductive slice symmetries commuting with the
action, since the original filtration, spectral sequence and stalk map do. The
auxiliary resolution need not carry these symmetries.

\subsubsection{Computing the ends}\label{pi:graded-symbol-s4}

Take a \(C_v\)-stable complement \(N_v\) and the slice \(v+N_v\). The action map
from \(K^\circ\times(v+N_v)\) to \(V\) is smooth, since it is submersive at
\((1,v)\), and left translation and contraction by \(\lambda\) reduce any
failure to this point. Its intersection extension pullback is the smooth group
factor times the slice extension with perverse normalization. Indeed the
inverse image of the leading orbit is a product, with the translated system,
and is dense on the pulled back support by smoothness. Use smooth pullback of
Hodge modules \cite[Theorem 30.1 and the preceding formula, p.~41]{iiaSchnell}
with the right canonical line. Equivalently
take local orbit coordinates in the group transverse to the stabilizer and the
slice. Their action map is étale at the point. In formal coordinates the orbit
variables may be chosen by exponentiating a stable complement, keeping
\(C_v\)-equivariance. The symbol is the product of the smooth tangent symbol in
order \(-a\) with the slice symbol \(M^{N_v}\). The normalized slice perverse
object has stalk \(S^k_{i,v}\) in degree \(k-b_i\).

First compute
\[
T_i=M^{N_v}\otimes^{\mathbf L}_{k[N_v\oplus N_v^\vee]} k_{(0,0)} .
\]
Keep the original cohomological degree \(j\) in derived tensor and the total
order \(p\) counting one for each cotangent Koszul generator and zero for base
generators. Killing the cotangent coordinates gives exactly the graded de Rham
calculation on the affine slice. Next kill the base coordinates. All nonempty
exterior terms for this second step have strictly negative contraction weights.
Thus the upper bound is zero, and at weight zero the terms of degree
\(j=k-b_i\), summed over \(p\), give \(S^k_{i,v}\) as reductive types by the
preceding calculation.

For the other end use right filtered duality
\cite[(29.2) and Theorem 29.3, p.~40]{iiaSchnell}. After specialization of the Rees variable to zero the
dual symbol is the perfect dual over \(k[N_v\oplus N_v^\vee]\) tensored with \(\det
N_v^\vee[n]\), up to cotangent negation. This follows by the two right actions on
the canonical-line dualizing module, the second giving the negation on symbols.
Strictness identifies it with the graded dual Hodge module. Its local system
is the dual one, with the twist \((b_i)\), raising the right order by \(b_i\). Derived
specialization at zero commutes with perfect duality. Hence all weights are at
least \(-d\), and at \(-d\) the terms for \(i\) are the duals of the
weight-zero terms for \(i^*\), tensored by \(\det N_v^\vee\), in \(j=b_i-k-n\).
The order change is immaterial for the sum \(h\).

We explain why for \(F_v(P_i)\) these very groups are to be read as
\begin{equation}\label{pi:graded-symbol-4}
q=j+2p+b_i,\qquad g=-2p .
\end{equation}
Use the preceding étale product in \eqref{pi:graded-symbol-1}. In the vector
field \(zw\), use the \(a\) tangent entries in place of matrix coordinates
complementary to \(\mathfrak k_v\), since their coefficient matrix is
invertible there. Project the exterior factor to top tangent rank and set these
tangent entries equal to zero. This is a chain map. Tangent contraction
vanishes on the zero-section tangent symbol and wedge into top rank from a
smaller rank contains a killed coordinate. It is a quasi-isomorphism already
after filtering by \(s\) in decreasing order, so only wedge remains in the
first differential. In that complex filter further by normal exterior rank.
Tangent wedge then computes the top Koszul complex of the independent
coordinates on coefficients extended polynomially in them. Both filtrations are
finite in each degree. This proves the assertion. All operations at the joint
fiber may be made after flat local completion.

The remaining matrix variables are those of \(\mathfrak k_v\), and the residual
wedge entries are linear in them. Specializing these variables derivedly to
zero leaves just the normal cotangent complex. Indeed each term is extended in
the matrix variables, and the finite Koszul resolution of the matrix point
gives the termwise reduction by filtering the double complex, which is bounded
below and of finite Koszul width. One may kill the base variables last by
associativity, as the after-elimination matrix coordinates at the vector point
are the fixed remaining coordinates. The tangent line of the right module
has canceled the top exterior determinant. It contributes \(-2a+a=-a\) to
\(q\) and zero to \(g\). On the slice each cotangent Koszul generator
contributes \(-1\) to \(j\) and one to \(p\), each base Koszul generator \(-1\)
to \(j\) alone. This is \eqref{pi:graded-symbol-4}, including the shift
\(o_i\). At the lower end \eqref{pi:jacquet-fibre-6} of the endpoint definition
(\S\ref{pi:jacquet-fibre-s3}) cancels the determinant and raises degree by
\(n\), without changing \(g\). We obtain exactly \eqref{pi:graded-symbol-3},
and evenness follows from parity of \(k\).

On the leading orbit the transverse module is the right delta symbol,
polynomial in the normal cotangent directions with base set equal to zero.
After tangent elimination its Koszul complex leaves just the leading
representation, in the stated degrees. This identification keeps the entire
stabilizer, since on the orbit the determinant cancellation is canonical in the
tangent filtration and the normal augmentation is the quotient at zero
cotangent. Equivalently the zero-orbit-normal support computation of
\eqref{pi:graded-symbol-1} is intrinsic in the conormal bundle with the leading
line of the right convention (\S\ref{pi:arthur-fibre-s2}). This proves all
assertions. \hfill\(\square\)
\space
\subsection{Projective covers as geometric modules}\label{pi:endpoint-recognition}

We identify the framed module of the projective cover of an irreducible representation
\(\pi\) with the geometric module of the orbit of \(\pi\)
(Theorem~\ref{pi:endpoint-recognition-result1}). Both objects satisfy a
parity condition on the ends of their fibers; for such objects maps lift
from invariant opens, and a comparison on the open orbit extends.

Work in the completed equivariant coherent category of the matrix equation
(\S\ref{pi:incidence-tests-s1}). Use the same character cover throughout on the
given basic weight. An object \(D\) is \emph{even} if at every \(v\) the fiber
\(F_v(D)\) of the polar calculation (\S\ref{pi:jacquet-fibre-s3}) has weights
in \([-d,0]\) and its normalized ends \(U_v,L_v\) have only even cohomological
degrees. We will need two kinds of objects.

\begin{itemize}
\item For an
irreducible representation \(\pi\) at \(b,\theta\) take \(D_\pi=\mathcal
W(P_\pi)\otimes\epsilon\) on the cover, with basic extension implicit. Here
\(\epsilon\) is the character removing the connected central weight
(\S\ref{pi:arthur-fibre-s3}). It is trivial on the lifted derived contracting
directions. By Jacquet \eqref{pi:jacquet-fibre-8} and duality
\eqref{pi:basic-duality-2} it is even, and the ends are concentrated in
degree zero.
\item Take
the scalar completion of the geometric module \(P_i\) of the graded
construction \eqref{pi:graded-symbol-1} for the orbit \(O_i\) of \(\pi\), with
finite equivariant local system \(\rho_i=\alpha_\pi^\vee\otimes\epsilon\) for its
enhancement \(\alpha_\pi\). This is irreducible since the cover is
surjective on the stabilizer and the retraction of \S\ref{pi:orbits} is surjective. By the
sum of degrees \eqref{pi:graded-symbol-3} this object is also even.
\end{itemize}

\begin{theorem}\label{pi:endpoint-recognition-result1}
For every irreducible representation \(\pi\) at \((b,\theta)\), with orbit \(O_i\), there is
an isomorphism of coherent objects
\begin{equation}\label{pi:endpoint-recognition-1}
D_\pi\simeq \widehat P_i ,
\end{equation}
with the shift of the graded construction \eqref{pi:graded-symbol-1} and
no further shift.
\end{theorem}

The proof only needs the lifting of degree-zero maps between even
objects (\S\ref{pi:endpoint-recognition-s1}) and the positivity of the
additional grading on a single endomorphism ring
(\S\ref{pi:endpoint-recognition-s2}).

\subsubsection{Hom with support}\label{pi:endpoint-recognition-s1}

For two even objects \(D,E\), equivariant Hom with support over any invariant
closed union of vector orbits has no odd cohomology. The same holds inside any
invariant open of the vector space. In particular every degree-zero map on an
invariant open lifts to a degree-zero map on the whole space.

Use the internal derived Hom over \(\mathcal B\) viewed over the \emph{vector}
space. It is bounded below. Its derived fiber at \(v\) is the internal Hom over
the derived fiber algebra. Indeed the vector point has a finite Koszul
resolution, so tensor by that resolution can be taken into the second argument.
Derived adjunction proves the claim without perfectness over \(\mathcal B\).
One may work with bounded-above equivariant resolutions having finitely many
free summands per degree and bounded representatives of the targets. This also
verifies compatibility with restriction to invariant opens.

Write \(C=C_v,\ \mathfrak l=\mathfrak k_v,\ \mathcal P=k[\mathfrak l]\) with invariant
base change understood. Upon restriction to the reductive group \(C\) the fiber
algebra is \(\mathcal P\otimes\Lambda(N_v^\vee[1])\), as in the endpoint definition. All
stabilizer groups in this proof are pulled back to the fixed finite cover if
used. The contraction weights on \(\mathfrak l\) are nonpositive with zero part
\(\mathfrak c\) and strictly negative part the radical Lie algebra by the
triple limit (\S\ref{pi:polar-support-s1}). Hence \(\mathcal P\) has nonnegative
weights. It is polynomial in positive weight coordinates over its weight-zero
ring \(\mathcal P^0\), the invariant base change of \(k[\mathfrak c]\). This follows by
the parabolic limit on matrix invariants. Nonempty invariant closed supports in
\({\rm Spec}\,\mathcal P^0\) meet the origin. Indeed \(k[\mathfrak c]^C\) is finite over
the image of the ambient invariant ring by restricting to a Cartan embedded in
a Cartan of \(K\), then using finiteness for the full Cartan over its Weyl
invariants and averaging. Its zero fiber has only the invariant origin as
reduced point. After completion a nonempty invariant closed subset meets the
closed invariant fiber by exactness of invariants, the affine quotient and
locality of the finite completed invariant ring. In that fiber the matrices are
nilpotent in \(\mathfrak c\), and their closures contain zero. The same
detection holds in \({\rm Spec}\,\mathcal P\) by contracting the radical. In particular
the origin detects finite equivariant modules by completion or derived residue.
The argument includes disconnected \(C\).

For the perfect matrix complex
\[
H={\rm RHom}_{\mathcal P}(D_v,E_v),
\]
taken over the stabilizer matrix ring \(\mathcal P\), where the subscript on
the objects first specializes only the vector, all
weights are at least \(-d\). At the matrix origin its derived residue is the
Hom of the two \(F_v\)'s, so at \(-d\) it uses exactly
\begin{equation}\label{pi:endpoint-recognition-2}
U_v(D)^\vee\otimes L_v(E)\otimes\det N_v^\vee[n].
\end{equation}
This proves the assertion on the residue and gives parity \(n\bmod 2\) there.
For the assertion on the whole complex use the following details. The matrix
complexes are perfect over \(\mathcal P\): before specialization the objects are perfect
over the regular ambient ring, and after eliminating the independent matrix
equations the remaining modules have bounded coherent cohomology over \(\mathcal P\).
For these perfect complexes the least weight of cohomology
survives unchanged on setting the positive coordinates equal to zero by the
Koszul argument of the first-weight rule (\S\ref{pi:jacquet-fibre-s1}). Each
fixed weight is finite over \(\mathcal P^0\), so the residue detects the least one.
Under the lower bound the weight \(-d\) piece agrees with the same piece on
that zero section of the positive coordinates. Over the local ring of \(\mathcal P^0\)
at the origin its minimal free complex has generators of parity \(n\), by
\eqref{pi:endpoint-recognition-2}. Thus its differential is zero. Detection
over \(\mathcal P^0\) excludes wrong parity anywhere. In the uncompleted, additionally
graded calculation the same conclusion follows from homogeneous minimal
resolutions over the polynomial ring on \(\mathfrak c\), where linear
coordinates have auxiliary degree two.

Restore the exterior action by the relative diagonal resolution as in the dual
calculation (\S\ref{pi:jacquet-fibre-s1}). The terms by symmetric count are
\(H\otimes{\rm Sym}^jN_v[-2j]\), with the normal space \(N_v\), whose
contraction weights are strictly positive. Every positive count strictly raises the lowest
permitted weight, or is zero for \(N_v=0\). The filtration converges degree by
degree since \(H\) is bounded. Thus the bound and the entire lowest term
survive.

To compute support at one orbit make it closed in the current open. Filter by
powers of the ideal of the orbit in the smooth vector space. For the \(l\)-th
graded piece of this filtration local cohomology uses the derived fiber just
computed tensored by
\[
\det N_v\otimes{\rm Sym}^l N_v[-n].
\]
Indeed the ideal quotients are symmetric powers of the conormal and regular
immersion duality gives the relative determinant and degree \(n\). Pass to the
filtered union in the source of the support calculation by taking the colimit
of the resulting Homs. Equivariant cohomology commutes with this union, by a
finite affine cover and exact invariants for the ambient reductive group.
Descent on the orbit gives derived invariants for \(K_v\). All weights are now
nonnegative, with equality possible only at \(l=0\) and lowest fiber weight.
Normalized positive cochains of the unipotent radical add strictly positive
weights by its negative Lie weights, using exponential coordinates. Taking
fiber cohomology first, then these cochains and exact \(C\)-invariants, retains
only weight zero in cochain degree zero. The determinant and shift in
\eqref{pi:endpoint-recognition-2} cancel. Thus the result is even. The finite
filtration by orbits proves the assertion for closed unions and the support
triangle proves the lifting assertion. This proof also works before scalar
completion for the additionally graded examples, using the positive matrix
grading to detect the least term at the origin.

\subsubsection{One grading for all maps}\label{pi:endpoint-recognition-s2}

We shall use the same calculation twice, to recognize individual
objects and to track arrows after evaluation. Before scalar
completion take any finite list of the polynomial $P_i$ on one basic
class, allowing repetitions. On maps $P_i\to P_j$ use
\[
                        H=q+g+o_i-o_j .
\]
This is additive under composition. At an orbit of dimension $a$ put
$b_i=o_i-a$. In \eqref{pi:endpoint-recognition-2} the determinant
and shift cancel against support duality. Normal coordinates have
$g=0$ and positive exterior counts have disappeared. The surviving
complex over $\mathfrak c$ is graded free up to quasi-isomorphism,
by the parity argument above with equivariant homogeneous lifts of
its generators at zero. Thus \eqref{pi:graded-symbol-3} gives only
\begin{equation}\label{pi:endpoint-recognition-3}
 H=-k+2b_j-k'+2m+o_i-o_j=b_i+b_j-k-k'+2m,\qquad m\ge0 ,
\end{equation}
where $k,k'$ are stalk degrees of $i,j^*$ and $m$ is matrix
polynomial degree. The orbit filtration preserves $H$. Intermediate
extension gives $k\le b_i$, strictly on the boundary, and similarly
for $k'$. In cohomological degree zero, $H=0$ therefore
comes only from constant intertwiners of the local systems on
a common orbit. Identities and copy maps realize them all.

The degree-zero endomorphism algebra of the sum is finite over
$A=k[\mathfrak k]^K$. Indeed finite free terms in each relevant degree
give coherent Hom cohomology. Covariants are finite over the invariant
ring, which contains no vector variables by central scaling. The
calculation commutes with flat invariant completion. Modulo $A_+$,
the positive $H$ ideal is nilpotent by finite dimension, with quotient
the product of full matrix rings on copies. Since $A_+$ lies in
the radical after completion by geometric series, this describes the
entire radical by inverse image. In particular every single completed
$P_i$ has local end ring.

\subsubsection{The restriction to a maximal orbit}\label{pi:endpoint-recognition-s3}

Let \(D=D_\pi\). Its projected support in the vector space, in the sense of the
strata where its coherent cohomology is nonzero at some matrix, is closed and
is detected at matrix zero. Indeed on a vector orbit the matrix support is in
the stabilizer Lie algebra by the equation. For each cohomology sheaf its
restriction there is detected by the matrix argument above and
Nakayama at points of its support. The locus of the support at zero matrix is
closed in the vector space. This proves the assertion stratum by stratum.

At any maximal orbit of this support remove the other maximal closures and the
boundary of the chosen orbit. On the resulting open the cohomology is supported
on just this orbit, possibly with thickening. We claim \(U_v(D)\ne0\) there and
that the object is the free stabilizer matrix module generated by
\(U_v(D)\). We include the proof because derived restriction across the orbit
alone could otherwise miss the thickening.

Use the local orbit and slice coordinates of the endpoint proof
(\S\ref{pi:graded-symbol-s4}) at the point \((0,v)\). In the equation
algebra eliminate the tangent matrix entries by the corresponding regular
exterior equations. This is a quasi-isomorphism: the independent entries form
a Koszul resolution, and the remaining exterior generators can be
filtered by rank. What is left is the stabilizer matrix variable and the normal
base variable, besides smooth orbit coordinates. Restriction in the latter
coordinates is underived on cohomology by the equivariant product under the
action, with the matrix transported by conjugation. Work in the completed local
ring at this pair of origins. The transverse cohomology is finite over the
stabilizer matrix power series ring since it is supported at normal base zero.

Set the stabilizer matrix to zero by derived tensor. The resulting complex
\(D_0\) has finite-dimensional nonzero cohomology by Nakayama. Killing the
normal base next by derived tensor gives \(F_v(D)\), by the same
independent-equation elimination and associativity of the two Koszul
operations. Indeed the orbit variables have already been specialized and the
remaining matrix coordinates agree on the slice origin with the stabilizer
coordinates. If \(H(D_0)\) has highest weight \(u\) and lowest weight \(l\),
then \(u\) occurs in that fiber by the empty term of the normal Koszul
resolution, and \(l-d\) occurs by the full exterior term. Every other term at
either extreme is excluded by the strict signs of the normal weights. For
\(n=0\) use the identity. The bounds therefore force \(u=l=0\) and
\(H(D_0)=U_v(D)\). This is in degree zero.

The transverse complex over the complete regular matrix ring is consequently
free in degree zero, by a minimal complex or by lifting residual generators and
Nakayama. The generators have contraction weight zero. Formal equivariant lifts
can be made order by order by reductivity of \(C_v\). No negative weights
occur, since all matrix functions have nonnegative weights. Normal base
coordinates have strictly negative weights, so their action on this module is
zero. This removes the thickening, and rules out any other cohomological
degrees at the completed point. These conclusions hold on the entire orbit by
matrix detection applied to each unwanted cohomology sheaf and to the orbit
ideal times the remaining one. Indeed local completion is faithfully flat at
that point.

By homogeneous descent we now have a finite module over \(\mathcal P\) with the full
\(K_v\)-action. It has no negative weights by the least-weight argument above.
Lift the residual generators \(U_v(D)\) equivariantly for \(C_v\) in weight
zero. The radical acts trivially on these lifts since its Lie weights are
negative. Thus the lifts give a \(K_v\)-equivariant map from the free matrix
module, an isomorphism by completion at the origin and detection on kernel and
cokernel. This proves the claim in the heart and hence on the open.

We now find a maximal orbit without assuming any closure
order for the smooth standards. At a point $u\in O_i$ the
standard with head $\pi$ contributes to $U_u(D)$ by
\eqref{pi:jacquet-fibre-8}. Thus $O_i$ is in the support.
Choose a maximal support orbit $Kv$ with $O_i\subseteq\overline{Kv}$.
The preceding argument gives $U_v(D)\ne0$, so $\pi$ occurs in a
positive standard at $v$. With the metric of
\eqref{pi:polar-support-3}, and with $m(\pi)$ the maximal exponent
\eqref{pi:positive-quotient-1} of $\pi$, we get
\[
  \|Y_u\|=m(\pi)\ \le\ \|Y_v\|\ \le\ \|Y_u\|.
\]
The equality holds since the exponent $y$ of $\pi$ in
Proposition~\ref{pi:positive-quotient-prop} has norm $m(\pi)$, and the
first inequality is
\eqref{pi:positive-quotient-3} on the given form. The absolute metric induces the metric there since
the twist vectors are fixed by the based action and central
in their inducing Levis. The last inequality would be strict
for a proper specialization. Consequently $Kv=O_i$. At equality
the unique extremal Jacquet copy belongs to the head, by
\S\ref{pi:positive-quotient-s2}. Thus $U_u(D)=\rho_i$ with
multiplicity one, including the character correction.

Delete the boundary of $O_i$ and the closures of all other
maximal support orbits. This is an invariant open containing
$O_i$. On it both $D$ and $\widehat P_i$ are the same free
stabilizer matrix module on $O_i$ by the description just
proved and the geometric leading restriction.

\subsubsection{Lifting the isomorphism}\label{pi:endpoint-recognition-s4}

Lift the open isomorphism and its inverse by the support calculation. The
composite on \(\widehat P_i\) is a unit since the local endomorphism ring maps
to the endomorphisms of the nonzero open restriction and the composite maps to
one. For clarity, in a local ring the complement of a nonunit is a unit and
cannot map to zero under this unital restriction. Thus \(\widehat P_i\) splits
off \(D_\pi\). The latter is indecomposable by Theorem~\ref{pi:compact} and the projective cover. Pullback to
the finite cover with the common character is fully faithful by descent. This
proves \eqref{pi:endpoint-recognition-1}. \hfill\(\square\)
\space
\subsection{Multiplicities of standard modules}\label{pi:ordinary-stalks}

The multiplicity of an irreducible representation \(\pi\) in a standard module is read off from
the stalks of the intersection complex of the orbit of \(\pi\)
(Theorem~\ref{pi:ordinary-stalks-result1}), on inner forms and on rigid inner twists.
As a consequence, parabolic induction respects the closure
order of orbits (Corollary~\ref{pi:ordinary-order}).

Fix a local function field in any characteristic, a connected reductive group
with the fixed quasi-split presentation and Whittaker datum, and a single
identified inner form or rigid inner twist. Work with the coefficient conventions of Theorem~\ref{pi:ordinary}. Use a semisimple parameter
\(\theta\), its centralizer \(K\), and the vector space \(V\) of the chart
(\S\ref{pi:diagonal-frame}). For any irreducible representation
\(\pi\) over it write \(O_\pi\) for the corresponding vector orbit and
\(\alpha_\pi\) for its enhancement. Let \(\Delta_\pi\) be its positive
standard, allowing the identity induction.

At a basic class \(b\) use the character cover (\S\ref{pi:arthur-fibre-s3})
with \(\mu=l\nu_b\) in additive character notation and root character
\(\epsilon\). At a rigid object use the full pullback \(K_D^+\) for its finite
band and take \(\epsilon=1\). Denote either group above \(K\) by \(\widetilde
K\). Use
\[
\rho_\pi=\alpha_\pi^\vee\otimes\epsilon,\qquad
B_\pi={\rm IC}(\overline{O_\pi},\rho_\pi)[-\dim O_\pi],
\]
where the enhancement is inflated along the retraction of \S\ref{pi:orbits}. The finite system and the
perverse normalization of the intersection extension are part of the formula.
Thus \(B_\pi\) is unshifted on its own orbit.

\begin{theorem}[Equivariant Kazhdan--Lusztig multiplicities]\label{pi:ordinary-stalks-result1}
For every \(v\in V\) there is an isomorphism of representations of \(\pi_0\widetilde K_v\)
\begin{equation}\label{pi:ordinary-stalks-1}
\boxed{\quad
\bigoplus_j H^j((B_\pi)_v)
\simeq \bigoplus_{\gamma:\ O_\gamma=Kv}
\rho_\gamma\otimes k^{[\,\Delta_\gamma:\pi\,]} .
\quad}
\end{equation}
On the right use the chosen representative \(v\) for each enhancement, and \(k\)
is the coefficient field. The odd stalks are zero, and
standard modules at a different semisimple parameter do not contain \(\pi\). In
particular with \(v=e_\gamma\),
\begin{equation}\label{pi:ordinary-stalks-2}
[\Delta_\gamma:\pi]=
\dim{\rm Hom}_{\pi_0\widetilde K_v}
\left(\rho_\gamma,\ \bigoplus_j H^j((B_\pi)_v)\right).
\end{equation}
\end{theorem}

The formula keeps the multiplicities of the orbits and the action of the
full, possibly disconnected, stabilizer.

\noindent\emph{Proof.} On inner forms take the upper end of the isomorphism
\eqref{pi:endpoint-recognition-1}. Recall the order of the argument that
produced it. The multiplicities in the Jacquet fiber \eqref{pi:jacquet-fibre-8}
are computed there as dimensions of spaces of maps from projective covers into
parabolically induced representations, and the other end comes from duality
\eqref{pi:basic-duality-2}. So both ends are known to be even
(\S\ref{pi:endpoint-recognition}) before any multiplicity of a standard module
has been identified with an intersection stalk, and it is the independent
parity statement on the geometric side (\S\ref{pi:graded-symbol-s2}) that
allows the lifts of \S\ref{pi:endpoint-recognition-s4}.

On the geometric side the upper end is the left side of
\eqref{pi:ordinary-stalks-1} by \eqref{pi:graded-symbol-3}. There the stalk
index of the upper end is the sum \(q+g\), whereas the isomorphism of coherent
objects retains \(q\) and forgets the additional grading \(g\); the even stalk
degrees must therefore be summed before the multiplicity is extracted, which
is why \eqref{pi:ordinary-stalks-1} is stated for the total stalk.
The comparison with a stalk here first gives its associated graded on a finite
filtration in each degree. This gives exactly the stated representation since
finite actions in characteristic zero are semisimple. On the smooth side it is
the Jacquet fiber \eqref{pi:jacquet-fibre-8} twisted by \(\epsilon\). The polar
Levi here uses the real part before the Deligne grading, so the twisted
tempered inducing irreducible representations are precisely the standards with L-parameter
at \(v\), by the polar formula for the regular kernel
\eqref{pi:ordinary-kernel-3}--\eqref{pi:ordinary-kernel-4}. Their dual enhancements
correspond to the duals of the stated enhancements. The unipotent radical of
\(K_v\) is connected and lifts uniquely under the central cover. Thus the
comparison with the reductive triple centralizer gives all components. In
particular for an empty list on the right the entire stalk vanishes. The
irreducibility and distinctness of the \(\rho_\gamma\)'s follow from the
surjection onto the full centralizer modulo the connected derived kernel and
the common twist. This proves \eqref{pi:ordinary-stalks-1} and
\eqref{pi:ordinary-stalks-2} on inner forms. The assertion for different
semisimple parameters follows from normalized parabolic compatibility.

Here is the passage to the direct rigid convention. For the rigid object of a
basic class use finite comparison \eqref{pi:rigid-weights-1} on a common
enlarged band. On its centralizer the map to the character cover is
\(k\mapsto(p_{D'}k,\epsilon_b(k))\). It pulls the local system back to the dual of
the rigid enhancement on \emph{every} orbit. The same holds for the stalk
actions by uniqueness of the equivariant intermediate extension. This pulls the
entire equality \eqref{pi:ordinary-stalks-1} to the required one, even if the
map into the character cover misses components. Descent to the chosen band is
faithful by surjectivity of the transition on the full preimages. For a torus
center the change of rigid inner twist in finite comparison
\eqref{pi:rigid-weights-3} multiplies the two sides by the same inverse
character, defined on the whole group over \(K\). A constant equivariant system
commutes with the extension. All standards and their simple constituents are
the same under the fixed smooth identification.

In general take the suitable enlargement on this semisimple parameter
(\S\ref{pi:rigid-kernels-s1}) and one lifted semisimple parameter. The common vector space
and corresponding orbits have identical stabilizer component groups by
\eqref{pi:rigid-kernels-3} there, also for the full inverse images. All systems
and stalks identify with their pullbacks. Smooth descent
(\S\ref{pi:rigid-kernels-s3}) is exact and bijective on these irreducible representations. The
positive standards restrict to the corresponding standards since the flags
agree, restriction commutes with normalized induction and the inducing members
restrict irreducibly in the polar Levis. Suitability for them follows already
from suitability at the ambient semisimple parameter. All composition factors of an
upstairs standard lie on that single lifted semisimple parameter. Thus exact restriction
preserves every entry in \eqref{pi:ordinary-stalks-1}. This proves the theorem.
\hfill\(\square\)

\subsubsection{Closure order for induction}

\begin{corollary}\label{pi:ordinary-order}
In the notation of \S\ref{pi:standard-order}, for an irreducible representation
$\pi$ at the ambient semisimple parameter and with raising element $e_\pi$,
\begin{align}
 [i_M^G\sigma:\pi]\ne0&\ \Longrightarrow\
 Ke\subseteq\overline{Ke_\pi},\label{pi:standard-order-1}\\
 [i_M^G\sigma:\pi_{\Phi,\lambda}]
 &=\dim\Hom_{B_M}(\rho,\lambda|_{B_M}).\label{pi:standard-order-2}
\end{align}
\end{corollary}
\begin{proof}
For a positive standard both assertions about its support
and its head follow from \eqref{pi:ordinary-stalks-1}. Since
$i_M^G\sigma$ is a quotient of $i_M^G\Delta_\sigma$,
\eqref{pi:standard-order-3} gives the inclusion. In the Levi
every constituent of the kernel of $\Delta_\sigma\to\sigma$
is on a strictly larger orbit. The inclusion stays strict
in the ambient closure order. Indeed apply
\eqref{pi:polar-support-2} in the ambient adjoint representation
restricted to the Levi. The Levi summand gives a strict loss,
and its invariant complement a nonnegative one.
Thus none of these kernel constituents can contribute on
$Ke$ after induction. Reading off that orbit in
\eqref{pi:standard-order-3} gives the second formula.
\end{proof}
\space

\section{Evaluation at the Deligne and Arthur nilpotents}\label{pi:evaluation}

On the augmentation, the geometric map of a wall, defined by the Chern class
of a determinant line, is an invertible linear change of the degree-two
coordinates of the equations of the chart (\S\ref{pi:positive-coordinate}).
We prove the same identity on the joint open orbit for the framed morphism
cohomology of the completed projective covers. Evaluation at the pair
\((N,e_A)\) of the Deligne and Arthur nilpotents, together with a chosen
nilpotent logarithm commuting with the parameter, then recovers every matrix
between the joint fibers of Theorem~\ref{pi:joint-result}, first on inner
forms (\S\ref{pi:joint-matrices}) and then on rigid inner twists
(\S\ref{pi:rigid-matrices}).

\subsection{The geometric map in the coordinates of the chart}\label{pi:positive-coordinate}\label{pi:coordinate}

The geometric map \(\xi\) of \S\ref{pi:positive-wall} has degree two and
takes values in the subspace \(V^*\subset\widehat{\mathfrak g}\) on which
\({\rm Ad}\,\theta\) acts by the inverse norm (\S\ref{pi:arthur-fibre-s1}),
which the invariant form identifies with \(V^\vee\). On the augmentation
module \(\mathcal P=k[\mathfrak k]\) it is a linear change \(T_z\) of the
degree-two variables \(x\) of the chart \eqref{pi:positive-coordinate-3},
and we prove that this change of coordinates is invertible
(Theorem~\ref{pi:positive-coordinate-result1}). The proof localizes the
cohomology at a point where \(T_0\) would fail to be invertible and applies
Nakayama's lemma on the flag variety of a wall.

Use \(K,\mathcal B\) and \(\mathcal W\) of compact comparison
(\S\ref{pi:compact-comparison}) at a semisimple parameter \(\theta\), and all
basic degrees on this quasi-split presentation. Write \(w\in V\) for the vector
and \(z\in\mathfrak k\) for the residual matrix. We use \(\xi\) for the
geometric insertion of the wall theorem (\S\ref{pi:positive-wall-s1}), with the
determinant chosen there, and \(x\in V^\vee\) for the degree-two equation
point, with \(V^\vee\) identified with \(V^*\) as above. At a geometric
point trivialize the Tate line. The lift including the twist fixes the
insertion under the Weil action on the leg, so on the framed cohomologies
its values are in \(V^*\) and
\begin{equation}\label{pi:positive-coordinate-1}
[w,\xi]=0,\qquad z^t\xi=0 .
\end{equation}
Indeed invariance under the deep tame generator gives the first equality by
taking the finite nilpotent logarithm, and invariance under the finite inertial
part follows. For Frobenius use the separated eigenspaces of the chart
(\S\ref{pi:diagonal-frame}), then the logarithm on the retained block. The
series are actual matrices on the invariant completion by finite covariants
there.

By comparison of cups (\S\ref{pi:positive-wall-s2}) \(\xi\) crosses finite
coefficient representations and is natural on all compact maps, including maps with coefficients, on geometric cohomology. It commutes also with its own entries there.
To see the latter use naturality on the insertion arrow itself and interchange
with its adjoint representation. The degree is even. Each identity on compact
maps extends to the completed tests by the finite-module completion of the
compact comparison (\S\ref{pi:compact-comparison-s1}) and passage to retracts.
In taking the full chart one can first use all finite ambient representations and then
summands, with the commuting translation retained. In particular at the two
ends of any framed map the two operations agree as a map to the further tensor
factor.

\subsubsection{The augmentation and its endomorphism ring}\label{pi:positive-coordinate-s1}

Put \(\mathcal P=k[\mathfrak k]\) with invariant base change at zero. Use it as a
\(\mathcal B\)-module by setting \(w\) and the exterior generators to zero.
This is \(\mathcal W(Z_-)\) for the \emph{actual} opposite induction of the
endpoint \eqref{pi:chamber-tests-5}. Its internal endomorphism cohomology is
\begin{equation}\label{pi:positive-coordinate-2}
\mathcal D=\mathcal P[x]/(z^t x)
\end{equation}
with \(|x_i|=2\). Framed Hom below is internal, before taking invariants. This
comparison with geometric maps follows from Theorem~\ref{pi:compact}
since $Z_-$ is a basic projective by Jacquet adjunction. In particular precomposition is the module action of
\eqref{pi:positive-coordinate-2}.

For details, write \(\epsilon\) for the generators of the equation. Adjoin to
\(\mathcal B\) exterior \(p\) and divided powers \(l\) with
\[
|p|=-1,\quad |l|=-2,\qquad
dp=w,\qquad dl=\epsilon-zp
\]
in vector notation. This is a semifree resolution of \(\mathcal P\), by replacing
\(\epsilon\) by \(\epsilon-zp\) and using the exterior contraction and Koszul
resolution successively. Use the \emph{negative} derivatives in $l,p$ of degrees two and one. They give a map from the graded commutative
differential algebra
\[
\mathcal P[x]\otimes\Lambda(\delta),\qquad
d\delta=-z^t x,\qquad dx=0
\]
to its endomorphisms. Postcomposing with the augmentation identifies the
derivatives on basis monomials with the coefficient duals, proving the
quasi-isomorphism with products. The equations form a regular sequence by
finite orbits on \(V^\vee\), applying the graded triple argument
(\S\ref{pi:polar-support-s2}) in the opposite grading and the same dimension
count as for \(\mathcal B\). The derivatives in \(l\) are the equation
operators from the exterior diagonal: in the relative resolution lift \(p\) to
its coefficient copy and \(l\) to its coefficient copy plus the divided
generator for the difference of the two \(\epsilon\)'s. The differentials agree
and the two indicated derivatives coincide on this lift. This proves
\eqref{pi:positive-coordinate-2} with the stated sign convention.

In particular for some equivariant matrix \(T_z\) over \(\mathcal P\),
\begin{equation}\label{pi:positive-coordinate-3}
\xi_{Z_-}=T_z x .
\end{equation}
Indeed choose a linear polynomial representative in degree two by reductivity,
including the components. The matrix at zero is independent of the lift since
the relations in \eqref{pi:positive-coordinate-2} have zero coefficients there.

\begin{theorem}\label{pi:positive-coordinate-result1}
The matrix \(T_0\) is invertible. Hence \(T_z\) is invertible over
\(\mathcal P\), and at every nilpotent \(z\) it restricts to an automorphism of
the linear space \(\{x: z^t x=0\}\).
\end{theorem}

The second assertion follows from the first, since the determinant of
\(T_z\) is invariant and \eqref{pi:positive-coordinate-1} on the
augmentation shows that \(T_z\) preserves that space. The rest of this
subsection proves that \(T_0\) is invertible.

\subsubsection{Maps from the augmentation on a flag variety}\label{pi:positive-coordinate-s2}

For each target $Y$ of Theorem~\ref{pi:compact} put
\[
H_{\mathcal P}(Y)=\bigoplus_j H^j\underline{\rm RHom}_{\mathcal B}
(\mathcal P,\mathcal W Y).
\]
We retain the grading until taking localization, then only its parity.
This is a finite \(\mathcal D\)-module. One direct proof uses the displayed resolution,
filtering by dual divided-power count. The first page is the finite Koszul
calculation on \(w\) with coefficients in \(\mathcal W Y\), tensored with
\(\mathcal P[x]\) over \(\mathcal P\). Before adjoining \(x\) the Koszul cohomology is bounded
and finite over \(\mathcal P\), since \(w\) is killed. Thus the page is finite over
\(\mathcal P[x]\). The differential of count increment \(r\) changes the remaining
complex degree by \(1-2r\). Only boundedly many pages can contribute. Each
total degree has a finite filtration by using a bounded representative for the
target. Lifting a finite set of homogeneous generators degree by degree now
proves the finiteness assertion, since \(x\) acts by increasing count one and
lifting errors proceeds within that finite filtration in each degree. The
relations \eqref{pi:positive-coordinate-2} hold by precomposition.

For a parabolic \(P'\) at a crossed wall and its inner object \(Y\), apply this
construction to the actual complex \(\mathscr D_{P'}(Y)\) of the incidence test
\eqref{pi:incidence-tests-3}--\eqref{pi:incidence-tests-4} on the common coarse
flag. Here \(Y\) is a wall projective, with any of its inducing representations allowed.
We obtain a coherent parity-graded sheaf \(\mathscr H_{\mathcal P}(Y)\) on that flag times
\({\rm Spec}\,\mathcal D\), by the same calculation locally. The required bounded
coherence of \(\mathscr D_{P'}(Y)\) follows from the fine-to-coarse push and
the chamber comparison (\S\ref{pi:chamber-comparison}), including the
equivalence on the flag. This sheaf is the sheafification of the cohomology
groups
\begin{equation}\label{pi:positive-coordinate-4}
H_{\mathcal P}(\mathsf E_{P'} T_{m\gamma}^L Y)
\qquad(m\in\mathbb Z)
\end{equation}
over the Cartan section algebra. Indeed apply the resolution above to the
family giving that flag complex. By \eqref{pi:chamber-comparison-1} of the
chamber comparison (\S\ref{pi:chamber-comparison}) the amplitudes of all those
vector-matrix complexes have fixed bounds independent of \(m\), since changing
the twist only tensors by a line in the same flag calculation. Good
truncation for the nonpositive equation algebra can thus be used uniformly.
Each Hom degree uses finitely many resolution terms, so forming fractions
commutes with it. Equivalently first take sheaf Hom by the displayed resolution
and then sections. Finite Čech width gives the same calculation, with terms in
\eqref{pi:positive-coordinate-4} as abutments by the actual ordered action.
This gives in particular the following two facts.

\begin{itemize}
\item If the
groups \eqref{pi:positive-coordinate-4} all vanish after a localization of
\(\mathcal D\), the sheaf vanishes there by fractions. Conversely if this sheaf vanishes
there, the groups in \eqref{pi:positive-coordinate-4} vanish there. For the
latter use the hypercohomology sequence of the twisted Hom complex. Its Čech
direction has finite width. Taking direct sums by parity and localizing its
pages preserves that filtration and its abutment. The \(x\) operators are
actual derivatives on the source resolution, so the sequence carries their
action.
\item The
tensor identity for inducing representations and highest-section multiplication of the
sheaf calculation \eqref{pi:incidence-tests-5} holds on \(\mathscr H_{\mathcal P}\). In
that proof the comparisons of products on cohomology use only the highest faces
on the target, tensor adjunction on the framed source, and naturality in inner
inputs. These apply with the compact geometric source \(Z_-\) in place of \(X\)
by \eqref{pi:positive-coordinate-2}. The projection to the closed \(K\)-orbit
is obtained by the same highest-section ideal: its sections act by zero on the
last quotient, before taking Hom. This proves
\begin{equation}\label{pi:positive-coordinate-5}
\mathscr H_{\mathcal P}(T_E^L Y)=[E]\otimes\mathscr H_{\mathcal P}(Y)
\end{equation}
for a finite-dimensional representation \(E\) of \(K_L=K\cap\widehat L\), which
equals \(K_M\) at this crossing; these are the coefficients of
\eqref{pi:incidence-tests-5}, and they include the line
\(\chi_V^{-1}\) of the wall. The assertion passes from restrictions of
representations of the dual Levi to their summands by the naturality in
idempotents of \eqref{pi:incidence-tests-5}. All these maps commute with the source action of
\eqref{pi:positive-coordinate-2}. Scalar passage on each finite-dimensional representation and in
each degree uses the same finite Hom modules as in the completed flag
construction (\S\ref{pi:incidence-tests-s2}). Only after those comparisons do
we sum degrees and localize.
\end{itemize}

\subsubsection{Projection of the insertion}\label{pi:positive-coordinate-s3}

On the closed flag the map on \eqref{pi:positive-coordinate-5} given by
inducing the inner insertion and selecting the line \(\chi_V^{-1}\) of the
critical wall is multiplication by the projection of \(T_z x\) to \([\chi_V^{-1}]\). In
particular all its entries are in the ideal generated by the entries of \(T_z
x\) in the ring \eqref{pi:positive-coordinate-2}, after local trivialization.
This is a calculation of maps of sheaf cohomology, which we now verify.

Let \(A\) be a finite ambient representation. On the ambient packet for \(A\)
form the arrow obtained from \(\xi\) by the Lie differential \(dA\). On framed
cohomology out of \(Z_-\) it acts by the matrix \(dA(T_z x)\), by naturality
with that source and \eqref{pi:positive-coordinate-3}. On each parabolic grade
it acts by the differential on the corresponding Levi packet of the zero-grade
part of the insertion, using the same determinant and retraction on
restriction. To check this latter statement one can present the arrow as
coevaluation, the cup in its fixed slot, and intertwiners
including \(dA\). On a parabolic grade the arrows have the Satake
tensor restriction. Cup in a fixed slot of the convolution restricts by the
two cup comparisons (\S\ref{pi:positive-wall-s2}). Therefore the composite is
precisely the restricted construction in that slot, tensored with the other representation. Its image in the restricted adjoint comes from the zero parabolic
degree, since the input to the insertion is the unit. Any component along the Levi center acts by zero at this lift,
since the insertion takes values in \(V^*\), on which \({\rm Ad}\,\theta\) acts
by the inverse norm, and a finite pinned action has no such eigenvalue on the
Levi center.

In particular for \(A\) the section representation of a high twist of a Levi
representation \(E\), the arrow on the closed maximum is the inner differential
on that highest face. For \(A\) just the high line sections the differential on
the line is zero. Applying the highest quotient to the section map gives on
\eqref{pi:positive-coordinate-4} exactly the compatibility used for
\eqref{pi:positive-coordinate-5}. In detail multiply an input by a section,
then apply the inner differential on its highest quotient. The result is
multiplication of that same input by the ambient matrix applied to the section,
since the highest projection is a map on the filtered comparison and the
foregoing computation is its graded action. The matrix entries on the input are
the coordinates \eqref{pi:positive-coordinate-3}. This proves the claimed ideal
containment first for the differential on \(E\) after canceling the high line,
since the sections generate. Equivalently the zero on the generating line means
the ambient Lie entry preserves the quotient flag on the sheaf, and the
differential on \(E\) is the action of its Levi projection there. Use a
faithful Levi representation, splitting by central weights, and apply the
Levi-equivariant linear left inverse to its Lie differential inside the sum of
the endomorphism spaces. Such an inverse exists by reductivity. Project finally
to \(\chi_V^{-1}\) on the Levi frame by \eqref{pi:positive-coordinate-5}. This gives the
claim, also with every further inner spectator. This reasoning requires only
the cohomology identity with the geometric cup and tensor comparisons,
with finite-order passage as for the outer cut calculation
(\S\ref{pi:chamber-tests-s2}).

\subsubsection{Proof of Theorem~\ref{pi:positive-coordinate-result1}}\label{pi:positive-coordinate-s4}

Suppose \(x_1\ne0\) is killed by \(T_0\). Localize parity sums at the
maximal ideal \(\mathfrak m=(z,x-x_1)\) of \eqref{pi:positive-coordinate-2}.
All entries of \(T_zx\) lie in \(\mathfrak m\). We claim
\begin{equation}\label{pi:positive-coordinate-6}
H_{\mathcal P}(Y_p(\rho))_{\mathfrak m}=0
\quad\text{for all }p,\rho .
\end{equation}
Use the chamber notation of the tests (\S\ref{pi:chamber-tests}),
\(h\) negative on \(V\). For any refinement of \(h\) the model in chamber
comparison \eqref{pi:chamber-comparison-1} is perfect over \(\mathcal B\).
Indeed \(V_p=V\), so over the flag it is the base change from imposing
\(z\in\mathfrak b_p\) only, by the finite Koszul resolution of the
matrix subbundle. After sections this is obtained by tensoring \(\mathcal B\)
with a perfect matrix complex, using projectivity of the flag or the finite
resolution by vector bundles. The internal Hom from \(\mathcal P\) to \(\mathcal B\) is
bounded by the relative top exterior pairing and the ambient Koszul resolution
of \(w=0\). The same is true into any of these perfect models. A homogeneous
\(x\)-coordinate nonzero at \(x_1\) thus acts nilpotently on the cohomology,
proving \eqref{pi:positive-coordinate-6} at the start.

For a prescribed chamber start with matching signs on roots vanishing at \(h\)
and cross a minimal gallery as in the degree induction
(\S\ref{pi:chamber-tests-s2}). The noncritical isomorphisms preserve
\eqref{pi:positive-coordinate-6}. At a critical crossing the \(h\)-side inner
projective \(U\) is already known to give \eqref{pi:positive-coordinate-6}
after outer induction with \emph{all} representations, including the twists by
\(\gamma\). Apply the localized cohomology functor to the two cone triangles of
the wall unit \eqref{pi:positive-wall-1}. The inner operation on the other
projective \(W\) thus induces an isomorphism
\begin{equation}\label{pi:positive-coordinate-7}
\mathscr H_{\mathcal P}(T_\rho^L W)_{\mathfrak m}
\longrightarrow
\mathscr H_{\mathcal P}(T_{\rho\otimes\chi_V^{-1}}^L W)_{\mathfrak m}[2] .
\end{equation}
Indeed this holds on \eqref{pi:positive-coordinate-4} for each index before
sheafification by the two outer-arrow cones and the middle wall isomorphism.
The operations commute with the line arrows by naturality in the inducing
object and the tensor identity on the wall. Localization is exact, with the
shift read in parity.

By \eqref{pi:positive-coordinate-5} the target is the source tensored by a
line, and by the preceding calculation the image lies in \(\mathfrak m\) times
the target. Thus that coherent sheaf vanishes on the closed fiber over the
local ring by Nakayama. Its support is closed and the flag is projective, so it
vanishes everywhere over the local ring. The source vanishes as well. The
reverse implication for \eqref{pi:positive-coordinate-4} proves
\eqref{pi:positive-coordinate-6} on the new side with all representations. A point flag
needs only the same local-ring argument. This closes the induction.

But the opposite induction \(Z_-\) is a summand of a chamber induction refining
\(-h\), by the comparison \eqref{pi:chamber-tests-1} inside \(L_0\)
and transitivity, using the generic summand there. Its test is \(\mathcal D_{\mathfrak
m}\ne0\) by \eqref{pi:positive-coordinate-2}. This contradiction proves the
theorem. \hfill\(\square\)
\space
\subsection{The matrices between joint fibers}\label{pi:joint-matrices}

This is the main theorem on maps. Evaluating the framed morphism
cohomology between completed projective covers at \((N,e_A)\), with all
coefficients retained, gives exactly the matrices between the joint fibers
(Theorem~\ref{pi:matrices}); the geometric map becomes the Arthur coordinate
because its change of coordinates is invertible
(\S\ref{pi:positive-coordinate}).

Use any finite family of basic classes at a fixed semisimple parameter
\(\theta\), allowing nonzero split central weights. On each class use completed
projective covers \(P_\pi\) extended by zero. Write \(Z(P)=\mathcal W P\) and
use the framed compact morphism cohomology, with \emph{all} coefficients
retained. Explicitly it is the rational \(K\)-module whose tensor with \(D\)
followed by \(K\)-invariants computes maps from \(P\) to \(T_D Q\), summed over
the original degrees. Multiplication uses the tensor law. This is equivalent to
retaining the full regular coefficient on the ambient frame and descending to
the fixed slice, since its induced space has group \(\widehat G\) and stabilizer
\(K\) by the presentation of the chart (\S\ref{pi:diagonal-frame}). In particular we
do not first take invariant maps on an individual basic group.

By Theorem~\ref{pi:compact} this is the
internal derived Hom cohomology from \(Z(P)\) to \(Z(Q)\) over \(\mathcal B\),
with composition. Work with the direct sum by parity and specialize
this \emph{cohomology} at
\[
w=N,\qquad \xi=e_A,\qquad z=z_0,
\]
in the notation of \S\ref{pi:arthur-fibre-s1} and the actual
insertion (\S\ref{pi:positive-coordinate}). Here \(z_0\) is any nilpotent in
\(\mathfrak h_0=\operatorname{Lie}Z_{\widehat G}(\psi)\), so it centralizes the
bounded Weil part \(r\) as well as both triples. Put \(a=(N,e_A,z_0)\), and let
\(\mathcal L_a\) denote this point fiber. Let \(E_\pi=E_{\pi,\psi}\) be the joint fiber, before dualizing,
given by \eqref{pi:arthur-fibre-3}, with the auxiliary cover and the
inverse auxiliary twist inside the fiber, and placed entirely in parity
\(\dim O_\pi\bmod 2\); for a zero summand \(E_\pi=0\). Write
\(H_*=K_{N,e_A}\) for the stabilizer of \((N,e_A)\) and
\(H_0=Z_{\widehat G}(\psi)\) for the centralizer of the two triples in
\(Z_{\widehat G}(r)\). The
stabilizer \((H_*)_{z_0}\) of \(z_0\) acts at the evaluated point, and the
Arthur limit gives a retraction \((H_*)_{z_0}\to Z_{H_0}(z_0)\)
(\S\ref{pi:joint-matrices-s3}). The evaluated bundle of \(P_\pi\), with the
determinant \(\det T_N^*(KN)\) of the cotangent space of the orbit of \(N\)
removed, has fiber
isomorphic to \(E_\pi\) as a representation (\S\ref{pi:joint-matrices-s3});
we call this bundle \emph{normalized}.

\begin{theorem}\label{pi:matrices}
Choose for every \(\pi\) in the given family an equivariant isomorphism
\(u_\pi\) of the fiber of the normalized evaluated bundle of \(P_\pi\) with
\(E_\pi\). Using the same \(u_\pi\) at both ends of every map gives
isomorphisms
\begin{equation}\label{pi:joint-matrices-1}
\mathcal L_a(P_\pi,P_{\pi'})
\simeq {\rm Hom}_k(E_\pi,E_{\pi'})
\end{equation}
for all \(P_\pi,P_{\pi'}\) in the family, compatible with identities,
composition, parity and the action of \((H_*)_{z_0}\), which acts on the right
through the retraction \((H_*)_{z_0}\to Z_{H_0}(z_0)\), also when \(z_0=0\).
The central weight on \(E_\pi\) is \(-b_\pi\), where \(b_\pi\) is the basic
class of \(\pi\). Two systems of isomorphisms
obtained from different choices of the \(u_\pi\) differ by equivariant changes
of bases of the individual \(E_\pi\).
\end{theorem}

Index the family by \(i\), and let \(o_i\) be the dimension of the orbit
\(O_i\) of the \(i\)-th representation, as in \S\ref{pi:graded-symbol}. The
rectangle from \(i\) to \(j\) has parity \(o_j-o_i\). The uniqueness statement concerns only the systems
coming from the identifications \(u_\pi\). The proof has three steps
(\S\S\ref{pi:joint-matrices-s1}--\ref{pi:joint-matrices-s3}).

\subsubsection{Equation operators and the bundle calculation}\label{pi:joint-matrices-s1}

Let \(R=k[V,\mathfrak k]\), with invariant extension as needed. For a module
\(Y\) the formal expression
\begin{equation}\label{pi:joint-matrices-2}
\mathsf K(Y)=(Y[x],d_Y+\epsilon_x),\qquad
(d_Y+\epsilon_x)^2=\langle x,zw\rangle=W
\end{equation}
uses the linear combination of the exterior actions with degree-two
coefficients. Maps between such objects have the commutator
differential, whose square is zero. We detail the resolution to justify
products and localization at nonhomogeneous ideals.

Resolve both modules by bounded-above semifree modules, with
finite equivariant generators per degree by noetherianity.
For such a resolution $A$ use the relative diagonal
\[
 \mathcal B\otimes_R\Gamma(l)\otimes_R A,\qquad
 dl=\epsilon^{\rm left}-\epsilon^{\rm right},\quad |l|=-2 .
\]
It resolves $A$ by the exterior differences and is homotopically
projective by the divided-count filtration with induced projective
quotients. For such resolutions $A,A'$ use, in degree $t$ of
the Hom of \eqref{pi:joint-matrices-2}, the complex of series
\[
 \prod_{\alpha\in\mathbb N^{\dim V}}
 x^\alpha\,{\rm Hom}^{t-2|\alpha|}_R(A,A')
\]
with the commutator differential, where the coefficients are
graded $R$-linear maps. Composition is convolution, finite in
each coefficient. On the diagonal resolutions substitute
$x=-\partial_l$ as in \eqref{pi:positive-coordinate-2}, applying
the coefficient map on the last factor. On $l^{[\beta]}\otimes a$
only the terms with $\alpha\le\beta$ are nonzero, so every series
defines a map.
This substitution respects composition, and commuting with the
exterior differences gives precisely the extra commutator with
$\epsilon_x$. Postcomposition with the augmentation of the
target identifies the complex of series, term by term on the
divided basis, with
\[
 {\rm Hom}_{\mathcal B}
 (\mathcal B\otimes_R\Gamma(l)\otimes_R A,A'),
\]
up to the sign $(-1)^{|\alpha|}$ on the coefficient of index
$\alpha$. Postcomposition from maps of diagonal resolutions is a
quasi-isomorphism since the source is homotopically projective.
Thus these complexes compute the derived maps and their
products, with $x$ central. The construction is natural under
linear changes of coordinates, hence equivariant. For the
rational action compute against a bounded representative of the
target: if its terms vanish below degree $b$, a map of degree
$t$ on a generator of degree $i$ has only coefficients with
$2|\alpha|\le i+t-b$, so in each total degree only finitely many
generator degrees and divided counts occur.

We use one lifting argument twice. For curved complexes with
the same square, a comparison inducing a quasi-isomorphism
modulo the deformation variables admits lifting of maps from
projective resolutions up to homotopy. Indeed Hom into its
cone has square-zero differential, with acyclic successive
quotients by variable order. Solve for a primitive one order
at a time. Between projective resolutions the lift of an
equivalence remains a homotopy equivalence: on the cone correct
a lifted contraction by the inverse of its commutator with
the differential, which is the identity modulo the variables.
For $x$ solve these equations and form this inverse in the
complex of series just described: the differential preserves the
filtration by the order in $x$, and the successive corrections
converge coefficient by coefficient. Thus we can
use finite projective curved models comparing to the same
module modulo $x$. To compare, map both resolutions into
a bounded representative and lift one through the other.
If the expression receiving the finite model is only bounded
below, first lift that map through a good truncation from
above. Finiteness of the source and the lower bound again
bound the orders. Hom between finite models is polynomial,
so we can take the parity sum before arbitrary localization.

For \(P_\pi\) use recognition (\S\ref{pi:endpoint-recognition}) and remove its
auxiliary character. Thus \eqref{pi:joint-matrices-2} for the corresponding
geometric complex is
\begin{equation}\label{pi:joint-matrices-3}
M_i(w,u)\otimes\Lambda V\otimes k[z,x],\qquad
\iota_{x-u}+(zw)\wedge .
\end{equation}
Include the equivariant untwist by $\epsilon^{-1}$ in $M_i$,
canceling the deck action on any common cover. Projection
to exterior rank zero and $u=x$ maps this complex to
$M_i(w,x)[z]$ with zero differential since $W$ annihilates it.
At $z=0$ it resolves the module by the monic equations $x=u$.
Assign old degree $-r$ to exterior rank $r$ and order equal to symbol order plus the $x$-degree plus $r$.

Over $k[w,x]$ lift a bounded graded projective resolution of
$M_i(w,x)$ to this exterior resolution. Deform its differential
and the lift together in $z$-degree $l$, with old degrees
$1-2l,-2l$ respectively and order $l$ (the wedge has old
degree $-1$ and order one). The errors of square $W$ and
commutation form a cycle in the cone from endomorphisms of
the projective resolution to its Hom into the exterior one:
commute the differential with its square and use the target
square. The cone is acyclic by projectivity. Solve in the
indicated homogeneous part and average. Old degrees bound
the orders, so the corrections terminate. Modulo $x$ filter
by decreasing order, finite in each new degree by the old
bounds. On graded pieces this is the initial quasi-isomorphism
reduced modulo $x$, still an equivalence since both old
complexes are bounded and $k[x]$-flat termwise. Thus the
finite model works for $x$ and also resolves $M_i(w,x)$
modulo $z$.

On the joint open orbit \(\Omega=K(N,e_A)\) of the moment scheme the symbols
restrict to vector bundles \(U_i\) by \S\ref{pi:arthur-fibre-s2}. Work first
before invariant completion, on an affine neighborhood in the ambient
\((w,x)\)-space in which the moment zero scheme is contained in \(\Omega\), and
shrink it so that the bundles are trivial on the zero scheme. By smoothness
and the rank of the moment differential we can choose components
\(q_1,\ldots,q_c\) of the moment map that generate its ideal as a regular
sequence. Writing the other components in that ideal gives a triangular
linear change of the \(z\)-coordinates over this neighborhood, with
\[
 W=\sum_{\nu=1}^c q_\nu z'_\nu .
\]
Use the common model on an exterior algebra on \(c\) letters, each of old
degree \(-1\), with differential
\[
 d_\Lambda=\sum_\nu\bigl(q_\nu\iota_\nu+z'_\nu\, e_\nu\wedge\bigr),
\]
and take as many copies as the rank of the relevant \(U_i\). Modulo \(z\) this
is the Koszul resolution of the same sheaf as the finite model above.

We specify the comparisons, since arbitrary parity maps lifting an
identification at \(z=0\) could introduce functions of the remaining matrix
variables. Give a term of old degree \(j\) and \(z\)-degree \(m\) the
\emph{comparison degree} \(j+2m\), before the two object shifts; both
differentials have comparison degree one. A comparison of degree zero between
the resolutions modulo \(z\) lifts to one of comparison degree zero, uniquely
up to a homotopy of comparison degree \(-1\). Indeed, the Hom differential
squares to zero since the two curvatures agree. In positive \(z\)-degree \(m\)
the obstruction to lifting a map has old degree \(1-2m\), and the obstruction
to lifting a homotopy between two such maps has old degree \(-2m\); both
cohomology groups vanish, since the resolutions represent sheaves in degree
zero. Lift successively in \(m\). Boundedness in old degree makes these lifts
polynomial. This proves the claim, also for changes of the equations or of
frames, and lifting the reverse comparisons gives homotopy inverses.

In the common model the ordered products of wedge and contraction operators
form a basis of the endomorphisms. Supercommutation with \(d_\Lambda\) sends these
generators to \(q_\nu\) and \(z'_\nu\), respectively, so on the ordered basis
the endomorphism complex is the Koszul complex of the regular sequence
\(q,z'\), with parity retained. Its cohomology is the coordinate ring of
\(q=z'=0\) times the identity, in even parity; for several copies we obtain
matrices over this ring with their product. Lifts of a change of bundle frame
can be taken to be lifts of its entries in the \((w,x)\)-ring times the
identity. More intrinsically, by the uniqueness just proved, a class of
comparison degree zero on the rectangles between unshifted models is
determined by its map on the resolved sheaves at \(z=0\), and such classes
generate all rectangles over the coordinate ring. Hence the local
identifications glue, respect composition and are equivariant, also on
overlaps with a different choice of moment components.

On the moment zero scheme the condition \(z'=0\) says that \(z\) annihilates
the image of the moment differential, which by the symplectic pairing means
that \(z\) lies in the stabilizer Lie algebra. We have thus obtained on
cohomology, \emph{before} point specialization,
\begin{equation}\label{pi:joint-matrices-4}
\underline{\rm Hom}(U_i,U_j)\quad\text{pulled back to}\quad
\{(w,x,z):(w,x)\in\Omega,\ z\in\mathfrak k_{w,x}\}.
\end{equation}
The two shifts put this rectangle in parity \(o_j-o_i\), since each internal
order adds an even number. Flat invariant extension preserves the
calculation, and the base remains reduced: it is obtained from a vector
bundle on a smooth orbit by a regular base change, the completion of an
excellent localized invariant algebra.

\subsubsection{The geometric map equals the Arthur coordinate}\label{pi:joint-matrices-s2}

The comparison of the two operations on the augmentation suffices.
We give the argument, since equality of point characters alone would
not control specialization. For each projective cover, with $Y=Z(P)$, the
entries of $\Delta=\xi-T_zx$ are jointly nilpotent on its framed
cohomological endomorphisms.

Use the central grading $\lambda=h_A h_D^{-1}$ of $K$. Vector
functions and exterior generators have weight two, matrix functions
weight zero. Each entry of $\Delta$ has bidegree $(2,-2)$ in
cohomological degree and weight. We retain all homogeneous maps
here. Finite equivariant generators per resolution degree against
a bounded target realize them on the full chart. Put
\[
 \mathcal E=\underline{\rm REnd}_{\mathcal B}(\mathcal P),\qquad
 U(Y)=\underline{\rm RHom}_{\mathcal B}(Y,\mathcal P).
\]
Two properties of this contravariant functor explain the nilpotence.

\emph{Detection.} It detects individual homogeneous maps of bounded
coherent objects. The double Hom comparison for targets $\mathcal P$ is the
free $\mathcal E$-module identity, hence holds for their graded thick
closure. The quotient of a target by weights $\ge m$ belongs to that
closure. Indeed cohomology weights are bounded below, and each single
weight is a bounded coherent complex over the regular matrix ring
$\mathcal P$, acted on through the augmentation. Regularity and finite
global dimension follow by regular invariant completion of the polynomial
matrix ring. For a fixed degree and weight shift the maps to the
discarded tail vanish for large $m$. Use a bounded-above resolution
with finitely many homogeneous generators per degree and a target
bounded below on terms. Only finitely many generators can contribute,
all with output weights below $m$.

\emph{A uniform interval.} Add weight to cohomological degree,
retaining the weights. Separate weight parities first, translating
the odd part by one so that signs are unchanged. This reversible
change makes the signed derivative model of
\S\ref{pi:positive-coordinate-s1} a resolution of the graded ring $\mathcal D$ of \eqref{pi:positive-coordinate-2}, with exterior
derivatives in degree $-1$. Now $U(Y)$ has bounded cohomology. To
see this, compute $Y\otimes^{\mathbf L}_{\mathcal B}\mathcal P$ with the
$p,l$ resolution there, filtering by divided count. Count zero is
vector Koszul homology after taking cohomology, bounded and finite
over $\mathcal P$, hence supported in finitely many weights. Each divided
generator has bidegree $(-2,2)$. All pieces thus use one interval
and only finitely many counts occur per weight on cohomology.
Pass to the filtered union and take the weightwise $\mathcal P$-dual by
adjunction, using finite global dimension.

After this change each entry acts on $U(Y)$ in degree zero with
a weight shift and induces zero on cohomology. Indeed on every map
to $\mathcal P$ move $\xi$ to the target by naturality with coefficients and $x$
by the diagonal resolution. There \eqref{pi:positive-coordinate-3}
identifies them after the indicated linear change. On complexes
in $[a,b]$ a product of $b-a+1$ such maps is zero. Its successive
factors send the truncation through $j$ into that through $j-1$,
since the composite to the truncation from $j$ is determined by
$H^j$. Detection gives the assertion back on $Y$.

Both operations are central by the same naturality. On the full
matrices of \eqref{pi:joint-matrices-4} a central even operation is
scalar. The base is reduced, so
\begin{equation}\label{pi:joint-matrices-5}
                  \xi=T_zx\qquad\text{over }\Omega .
\end{equation}

\subsubsection{Evaluation at \((N,e_A)\)}\label{pi:joint-matrices-s3}

Recall $H_*=K_{N,e_A}$ and $H_0=Z_{\widehat G}(\psi)$, the centralizer
of the two triples in $Z_{\widehat G}(r)$. The Arthur limit on $H_*$ retracts it onto $H_0$.
Indeed a stabilizer preserves the weight filtration of the raising
operator in a faithful representation. The limit commutes with
both raisings, the Arthur grading and the fixed total grading,
hence with both triples and the bounded Weil part. The kernel is
unipotent and connected. Since the Arthur cocharacter fixes $z_0$,
the limit preserves the subgroup fixing $z_0\in\mathfrak h_0$,
and so gives the retraction $(H_*)_{z_0}\to Z_{H_0}(z_0)$ of
Theorem~\ref{pi:matrices}. It is split by the inclusion
$Z_{H_0}(z_0)\subset(H_*)_{z_0}$, and its kernel is a closed subgroup of
the unipotent kernel above, hence connected in characteristic zero.

First work over any geometric point $z$ of
$\operatorname{Lie}H_*$ with the invariant base change understood.
Consider the linear space
\[
 L_z=(T_N KN)^\perp\cap\ker(z^t:V^\vee\to V^\vee).
\]
The points $x\in L_z$ with $(N,x)\in\Omega$ are dense in $L_z$,
since they form an open containing $e_A$. On this open the
geometric module of the trivial system on $KN$ on the trivial class has a nonzero
bundle by recognition and its leading symbol. Its identity in
\eqref{pi:joint-matrices-4} is therefore a faithful test for
scalars at $(N,x,z)$. Apply \eqref{pi:positive-coordinate-1}
and \eqref{pi:joint-matrices-5} to this identity. We obtain
$T_zx\in L_z$. By linearity and invertibility $T_zL_z=L_z$.
In particular $(N,T_z^{-1}e_A)$ lies in the moment zero scheme
$Z_0$ for every such $z$. This step uses a leading summand even
when all summands of the family being evaluated vanish.

At $z=0$ the automorphism of the conormal space is
$K_N$-equivariant, so preserves its unique open orbit.
For general $z$ consider the closed locus
\[
 \{z\in\operatorname{Lie}H_*:
                 (N,T_z^{-1}e_A)\in Z_0\setminus\Omega\},
\]
over the same invariant base. It is $H_0$-invariant and preserved by the Arthur limit
on $z$, since it acts on the changed covector by the same
cocharacter followed by inverse weight-two scaling. Therefore a
nonempty locus meets $\mathfrak h_0$ and then zero by the invariant
support argument of \S\ref{pi:endpoint-recognition-s1}. Indeed the
same Cartan finiteness applies to $H_0\subset K$ and the remaining
nilpotents contract under $H_0^\circ$. At zero the locus is empty,
so $(N,T_z^{-1}e_A)\in\Omega$ throughout.

We spell out the passage to the actual coordinates. The finite
curved models give finite cohomology over the model coordinates.
Inside the endomorphism algebra of the sum adjoin the central
entries of $\xi$ to the image of this coordinate ring. The
extension is finite with the same underlying spectrum, since
the differences from $T_zx$ generate a nilpotent ideal.
It is finite over the actual coordinates as well, since
$x=T_z^{-1}(\xi-\Delta)$ and there are only finitely many
nilpotent generators. Thus the vanishing of the differences on
the indicated open may be checked there before quotienting by
the actual point ideal.
At each geometric point above $(w,\xi)\in\Omega$ the matrix $z$
fixes both entries by the equations of the chart. Conjugate that pair
to $(N,e_A)$. The preceding calculation puts the model pair
in $\Omega$ too. Thus on this open of the common spectrum
\eqref{pi:joint-matrices-5} is an equality of operators by
\eqref{pi:joint-matrices-4}. There $x=T_z^{-1}\xi$, so imposing
the actual point ideal is exactly imposing the model point ideal,
including on the off-diagonal rectangles.

At our point we therefore evaluate at $x_1=T_{z_0}^{-1}e_A$.
We have just proved $(N,x_t)\in\Omega$ for $x_t=T_{t z_0}^{-1}e_A$.
Here $T_z$ and its inverse are algebraic on the line since all
invariant parameters vanish, and the subgroup $(H_*)_{z_0}$ fixes
this family by equivariance. Remove the
common determinant $\det T_N^*(KN)$ from the bundles, which does
not change Hom. On the finite-system cover their normalized actions,
before the inverse auxiliary twist, factor through components by
\eqref{pi:arthur-fibre-2}. The ranks
of the finite isotypic projectors are constant along this line.
Indeed the common stabilizer acts over the identity of the base;
after the determinant correction the identity component of its
inverse image in the cover acts trivially on every fiber, so the
averaging idempotents of its component group split the bundles into
subbundles. The same argument applies to $H_*$ on the open subset of
the affine line $x=(1-u)x_0+ue_A$ lying in $\Omega$ at $N$: it
contains both endpoints, is connected and is fixed pointwise by
$H_*$. The inverse auxiliary twist inside \eqref{pi:arthur-fibre-3}
then gives the prescribed representations $E_\pi$, through the retraction
$(H_*)_{z_0}\to Z_{H_0}(z_0)$, since its kernel is connected and
unipotent and the characters are trivial on it.

It remains to pass from the fibers to the matrices. Write $u_i$ for
the chosen equivariant isomorphism of the normalized fiber of object
$i$ with $E_i$, and send a bundle matrix $B_{ji}$ to
$u_jB_{ji}u_i^{-1}$. The middle factors cancel in every composite,
and replacing each $u_i$ by $u'_i$ changes the result by conjugation
with $u'_iu_i^{-1}$ at the endpoints. On repeated copies use direct
sums of these maps, and on the images of transported projectors
their restrictions; zero fibers contribute zero rectangles. This
proves Theorem~\ref{pi:matrices}.
\hfill\(\square\)

\subsubsection{Contraction before evaluation}\label{pi:pre-eval}

\begin{corollary}\label{pi:contraction}
Let $A$ be the framed endomorphism cohomology of one projective cover. There is an $H_0$-invariant polynomial $p(w,\xi)$
nonzero at $(N,e_A)$ such that $A[1/p]$ is even and, writing
$z=\sum z_iY_i$ in a basis $(Y_i)$ of $\mathfrak k$,
\[
                    \sum_i z_i\,Y_i(f)=0\qquad(f\in A[1/p]),
\]
where $Y(f)$ denotes the derivative of $f$ under the frame action of
$Y\in\mathfrak k$, including the transport of coefficients.
\end{corollary}
\begin{proof}
Choose $p$ equal to one at the pair and zero on $Z_0\setminus
\Omega$, and average over $H_0$. On this open the preceding proof
gives \eqref{pi:joint-matrices-4} before specializing $z$. The
parity difference is zero. The stabilizer Lie algebra acts trivially
on the endomorphism fiber since determinant and character cancel.
Its element $z$ also fixes the arguments of a section, including
$z$ itself and the arguments of $p$. This gives the identity on the
reduced bundle.
\end{proof}

\subsubsection{Maps and the radical}\label{pi:joint-matrices-s4}

\begin{proposition}\label{pi:joint-matrices-result1}
Fix one basic class. On its completed projective covers at the given
semisimple parameter the covariant matrix functor of \eqref{pi:joint-matrices-1} factors
through the quotient by the categorical radical. More precisely, with the same
choices of representatives and identifications as in
\eqref{pi:joint-matrices-1}, its value on \(P\) is naturally
\begin{equation}\label{pi:joint-matrices-6}
\bigoplus_{\pi}
E_\pi\otimes {\rm Hom}(P,\pi)^\vee .
\end{equation}
Here Hom is the smooth Hom, extended to the completion. Maps act
on the second factor by dual precomposition, including in the presence of the
extra logarithm. The proposition concerns the degree-zero arrows without coefficients.
Their radical is computed \emph{before} passing to the larger algebra of framed
arrows.
\end{proposition}

\begin{proof}
By \S\ref{pi:endpoint-recognition-s2} it suffices to kill polynomial
maps of positive $H=q+g+o_i-o_j$, since the scalar maximal ideal
evaluates to zero. Work on one basic class so the auxiliary
characters cancel.

First set \(z=0\) in the model. In \eqref{pi:joint-matrices-2} give \(x\)
degrees \((2,-2)\). In the finite resolutions for \eqref{pi:joint-matrices-3},
a generator of old degree \(d\) and internal order \(p\) on object \(i\) has
\((q,g)=(d+2p+o_i,-2p)\). A coefficient of matrix order \(m\) adds \(2m\) to
\(g\). The corrections of old degree \(1-2m\) and order \(m\) have exactly
differential bidegree \((1,0)\), and the comparison corrections have bidegree
\((0,0)\). The diagonal resolution and the homotopy comparisons above can all
be taken in these gradings by solving for homogeneous lifts. Consequently a map
of degree \(H\) reduces at \(z=0\) to a map of \emph{old degree \(H\)} between
the old resolutions of \(M_i(w,x)\) and \(M_j(w,x)\).

On \(\Omega\), restricting \eqref{pi:joint-matrices-4} to \(z=0\) is computed
by reducing such a map and taking its induced map on old degree-zero
cohomology. Indeed, in the exterior resolutions for \(q,z'\), every cohomology
class is a matrix times the identity, and reduction at zero gives that same
matrix on the resolved modules. A commutator boundary reduces to a homotopy.
The changes to these resolutions modulo \(z\) are the old comparison maps of
degree zero. One may take the component of old degree zero after reduction even
for a parity sum, since the reduced differential has old degree one. A
positive-\(H\) map therefore gives zero over every \((w,x,0)\)
on \eqref{pi:joint-matrices-4}.

Finally let \(s\) be the invariant section of \eqref{pi:joint-matrices-4}
given by a map of positive \(H\), and regard its values as points of the total space of
\(\mathcal F=\underline{\rm Hom}(U_i,U_j)\) over \(\Omega\), forgetting the
matrix variable. Every \(K\)-orbit in this total space is closed. Indeed, the
connected stabilizer of a pair acts trivially on the fiber of \(\mathcal F\),
by the common determinant and character cancellations in the proof of
\eqref{pi:joint-matrices-1}, so the orbit of a vector under the stabilizer of
its pair is finite. Pulling back along the smooth surjection \(K\to\Omega\)
based at the pair trivializes the bundle and takes the \(K\)-orbit to the
product of \(K\) with this finite set, and closedness descends along this open
surjection.

Now \(z_0\) is nilpotent in \(\mathfrak h_0=\operatorname{Lie}H_0\), and
\(H_0^\circ\) is reductive. Complete \(z_0\) to a triple in \(\mathfrak h_0\)
to obtain a cocharacter \(\kappa\) of \(H_0^\circ\) with
\({\rm Ad}(\kappa(t))z_0=t^2z_0\), and take \(\kappa=1\) if \(z_0=0\). Since
\(\kappa\) fixes \(N\) and \(e_A\), equivariance of \(T\) gives
\[
 \kappa(t)(N,x_1,z_0)=(N,x_{t^2},t^2z_0)\qquad(t\ne0).
\]
By \S\ref{pi:joint-matrices-s3} the right side extends over the whole line
inside the domain of \eqref{pi:joint-matrices-4}, with constant scalar
parameter. Since \(s\) is invariant, its values along this curve lie in the
\(K\)-orbit of \(s(N,x_1,z_0)\) in \(\mathcal F\), and they specialize inside
this closed orbit to \(s(N,x_0,0)\), which is the zero vector over
\((N,x_0)\) by the preceding paragraph. The orbit of a zero vector is the zero
section. Hence \(s(N,x_1,z_0)=0\). The curve contracts \(z_0\) in the
reductive group at the \emph{original} pair and lets the model covector move,
so no reductive complement at a changed pair is needed.

This kills the radical. The quotient on these tests is the category of
the multiplicity spaces \({\rm Hom}(P,\pi)^\vee\) by projective covers, finite
sums and idempotent splitting. Evaluating at the covers gives
\eqref{pi:joint-matrices-6} after choosing their top identifications.
\end{proof}
\space
\subsection{The matrix on a rigid inner twist}\label{pi:rigid-matrices}

We prove the analogue of Theorem~\ref{pi:matrices} on a rigid inner twist,
with the joint fibers \(E^r_\pi\) of the rigid construction
(Theorem~\ref{pi:rigidmatrices}), by descent from a common central cover.

Fix a rigid inner twist \(x\) of \(G\), its identification and a sufficient common
finite band \(D\). Allow any finite list of compatible pure changes \(x+c\).
The maps are computed on the bundle category of this rigid inner twist, with
the corresponding basic changes. Use the same adjoint
representation and determinant on the common adjoint group throughout. For a
member on the chosen list put
\begin{equation}\label{pi:rigid-matrices-1}
E_\pi^r=(\det T_N^*KN)^{-1}
\otimes M(O_\pi,\alpha_\pi^\vee)_{(N,e_A)}
[\dim O_\pi\bmod 2] ,
\end{equation}
in the finite convention of \S\ref{pi:rigid-weights-s2}: the dual rigid
enhancement is already a finite local system for the inverse image
\(K_D^+\) of \(K\) in \(\widehat G_D\), so no
auxiliary cover and no untwist occur. The shift denotes parity. Here
\(\alpha_\pi\) is the rigid enhancement of \(\pi\), in the positive
convention of Theorem~\ref{pi:rigid-joint}, and the local system in the
symbol is its dual \(\alpha_\pi^\vee\). The coefficient of \(\pi\) in the
local arithmetic kernel is \((E_\pi^r)^\vee\). Use zero outside the
semisimple parameter. The evaluated morphism cohomology \(\mathcal L_a\) is as in
\S\ref{pi:joint-matrices}, with its coefficient representations on this
rigid inner twist. The subscript of \(\mathcal L_a\) denotes the evaluation
point \(a=(N,e_A,z_0)\).

\begin{theorem}\label{pi:rigidmatrices}
For the completed projective covers there are simultaneous isomorphisms
\begin{equation}\label{pi:rigid-matrices-2}
\mathcal L_a(P_\pi,P_{\pi'})
\simeq {\rm Hom}_k(E_\pi^r,E_{\pi'}^r)
\end{equation}
preserving composition, units, parity, summand projectors and the
action of the stabilizer of \((N,e_A)\), restricted as there at any
extra nilpotent Frobenius logarithm. The isomorphisms are those of
Theorem~\ref{pi:matrices} on the common lift, with its chosen
identifications of the fibers, transported through the central
corrections of
\S\S\ref{pi:rigid-matrices-s1}--\ref{pi:rigid-matrices-s3}. The kernel of the rigid cover
acts trivially on \eqref{pi:rigid-matrices-2}, though it need not act
trivially on \eqref{pi:rigid-matrices-1}.
\end{theorem}

The proof compares compact generators after the character on a central
lattice is fixed (\S\ref{pi:rigid-matrices-s2}).

\subsubsection{The central variables}\label{pi:rigid-matrices-s1}

With torus center use the basic lift $b$ of
\S\ref{pi:diagonal-action-s4}. Changing $b$ to $b+c$ preserves
its Newton character since a pure change is torsion. Modifications,
tuple maps and the adjoint determinant agree, and
\eqref{pi:rigid-weights-2}--\eqref{pi:rigid-weights-3} multiply all
joint fibers by the same correction. It cancels in every Hom, proving
the result by Theorem~\ref{pi:matrices}.

Otherwise use a suitable enlargement $G\subset H$ at the semisimple parameter,
with induced quotient $Q$ and aligned lifts of both data
(\S\ref{pi:rigid-kernels-s1}). Then $K_H\to K$ is onto, and its
kernel $T_0=\widehat Q^\Gamma$ is central and connected. Split the abelian part
equivariantly for the finite diagram group. This gives
\begin{equation}\label{pi:rigid-matrices-3}
\mathfrak k_H=\mathfrak k\oplus\mathfrak t_0,
\qquad V_H=V,\quad V_H^\vee=V^\vee .
\end{equation}
Choose split central cocharacters of $H$ whose projections form a
rational basis of the valuation lattice of $Q(F)$. This is possible
by averaging over the splitting group. Their uniformizer values
$l_i$ generate a lattice $\Lambda$. Write $\omega$ for its common
character at the lifted semisimple parameter and impose
\[
           \mathfrak a=(t_i)_i,\qquad t_i=\omega(l_i)^{-1}l_i-1 .
\]
By \S\ref{pi:central-period-s1} these are scalar functions on all
the tests. Their logarithms are linear in the invariant
abelian coordinates and pair with $\mathfrak t_0$ by the chosen
valuation basis, by split reciprocity. Thus they cut out a graph
over the original coordinates and vanish at nilpotent matrices.

This sequence is regular on \emph{each} Hom cohomology with finite-dimensional coefficients
upstairs. Indeed in the geometric modules \(P_i\) of \eqref{pi:graded-symbol-1}, which
compute these Hom spaces by \S\ref{pi:endpoint-recognition}, the extra directions act by zero vector fields. Hom is therefore
extended polynomially in these variables before completion, by
finite resolutions in each degree and exact $K_H$-invariants.
After completion this is a power series extension of a finite
module by \S\ref{pi:endpoint-recognition-s2}. Translate by the
graph. No flatness in the other variables is needed.

\subsubsection{Restriction with fixed lattice character}\label{pi:rigid-matrices-s2}

For upstairs projectives $P',R'$ write $P'_0=P'/\mathfrak a P'$
and similarly for $R'$. Compact inductions are free over the lattice
algebra since $\Lambda$ acts freely on their cosets. Hence derived
lattice quotient agrees with quotient, also on summands
and after flat scalar completion. For a finite coefficient $A'$
the Koszul cones now give
\begin{equation}\label{pi:rigid-matrices-4}
\frac{{\rm Hom}(P',T_{A'}^{\rm bas}R'[j])}
{\mathfrak a\,{\rm Hom}(P',T_{A'}^{\rm bas}R'[j])}
\simeq {\rm Hom}_{\omega}
(P'/\mathfrak a P',H^j T_{A'}^{\rm bas}(R'/\mathfrak a R')) .
\end{equation}
Use the specialization of the free central character of \S\ref{pi:central-period-s1}
for $k[\Lambda]\to k_\omega$. The proof there applies to this
sublattice: the valuation map is injective on it, the residue
has a finite Koszul resolution and the basic projective Hom
spaces are free before completion. Central multiplication agrees
at the two ends of a modification. In the category with fixed central character on the central lattice
the basic source $P'_0$ is projective, so maps out of it compute
the right side. By free adjunction this calculation before taking
cohomology is just the original Hom complex with the Koszul
cones on the \emph{target} $R'$. Regularity on each cohomology
group, proved above, gives the left side with no exterior terms.

In particular the quotient map in \eqref{pi:rigid-matrices-4}
is specialization of arrows. Under adjunction it sends an
arrow to its composite with the target projection. On a
composite one can move that projection past the intermediate
basic counit by naturality. This gives the composite of the two
specializations. The same test with the projection compares
tuple maps and the geometric determinant insertion. We use no
identification of Ext with fixed central character on the central lattice
with unrestricted Ext between
the two already specialized objects.

At each endpoint write $r$ for restriction on the actual groups
$G'\subset H'$. The quotient $C=Q(F)/{\rm im}\Lambda$ is compact
by the valuation condition and $H'(F)\to Q(F)$ is onto by
suitability. Before completion $rP'_0$ is compact projective.
Indeed extend $\omega^{-1}$ to an unramified character of $Q(F)$
by divisibility. After this twist use the closed embedding of
$G'(F)$ in $H'(F)/\Lambda$. A compact induction restricts to a
finite sum of compact inductions from open compact intersections,
one per double coset, by compactness of $C$. For any $B'$ of
the fixed character,
\begin{equation}\label{pi:rigid-matrices-5}
{\rm Hom}_{G'}(r P'_0,r B')
=\bigoplus_{\chi\in C^\vee}
{\rm Hom}_{H'}(P'_0,B'\otimes\chi).
\end{equation}
This is adjunction since inducing the restriction gives $B'$
tensored with locally constant functions on $C$. Decompose the
latter by finite Fourier analysis and use compactness of $P'_0$.

Here we may complete and select the chosen lift on \emph{both}
untwisted arguments. To justify this, on each support torus
the projected scalars together with the lattice characters give
a finite map, by the integrality argument of
\S\ref{pi:tempered-column-s2}. Indeed a faithful dual representation
downstairs supplies weights modulo $\widehat Q$ after a Frobenius
power killing the diagram. The $l_i$ supply the missing rational
directions. Both weights and inverses are integral by the two
characteristic polynomials, giving finiteness also for intermediate
Weyl invariants and after lattice quotient. Projected scalars act
downstairs by \S\ref{pi:central-period-s4}. For $B'$ simple or
a transform cohomology as above, finite generation in finitely
many blocks follows from \S\ref{pi:connected-support-s2} and the
finite Koszul calculation, and survives restriction by the compact
induction argument. The left side is thus finite over the projected
scalars. Only finitely many summands on the right occur, since all
twists preserve those scalars. Completion splits both arguments
into the local factors over the semisimple parameter, with their completions by finiteness. On the chosen pair only $\chi=1$
survives. Suitability separates every other twist by a scalar
acting equally on the two arguments.

Testing on irreducible representations and using \S\ref{pi:rigid-kernels-s3} now
identifies the restricted covers by their tops. For $A'$ pulled
back from $A$, output base change in \S\ref{pi:central-period-s4}
identifies $rT_{A'}^{\rm bas}R'_0$ with $T_A^{\rm bas}rR'_0$.
Basicness pulls back through the common adjoint group and the
degree is unique by surjectivity on fixed dual centers. Apply
base change to the whole modification, inserting any intermediate
basic counit by open base change. Thus the restriction isomorphism
also preserves products.

\subsubsection{The descended frame}\label{pi:rigid-matrices-s3}

The chain comparison just used preserves contractions, independent
Weil arguments, the adjoint coefficient, the lattice quotients for
its determinant and the retraction by the common trace pairing.
It therefore preserves the actual positive coordinate. No extra
coefficient is lost. After \eqref{pi:rigid-matrices-4} the central
$T_0$ acts trivially on every rectangle since the weight difference
is torsion. Every finite $K$-test is a summand of an ambient $\widehat G$-test
by restriction of regular functions. Its projector and intertwiners
are limits of tuple matrices on finite covariants by
\S\ref{pi:diagonal-frame}. These pull back to the same maps upstairs.
Exact invariants commute with this quotient by invariant
parameters. Hence the tests recover the whole rational module,
its polynomial action and its products on the graph of
\eqref{pi:rigid-matrices-3}.

The graph contains the fixed nilpotent point, so evaluation
commutes with this quotient. The torus-center case and
\eqref{pi:rigid-kernels-3} now give \eqref{pi:rigid-matrices-2}
with the same local systems and determinant. Even before
evaluation Corollary~\ref{pi:contraction} descends. The polynomial
uses only the common vector spaces, the triples lift uniquely,
and the extra central directions act trivially on endomorphisms.
\hfill\(\square\)

\subsubsection{Level maps}\label{pi:rigid-matrices-s4}

In degree zero with trivial coefficient the two comparisons give
the end ring of a sum of covers as a quotient by
$\mathfrak a$. This ideal kills every top, so the semisimple
quotient is unchanged. Consequently \eqref{pi:joint-matrices-6}
holds with $E_\pi^r$, naturally on sums and summands and with the
extra logarithm. In particular compact induction at $U$ contributes
$(\pi^U)^\vee$ by adjunction, with all inter-level arrows.
\space

\section{The sign of a joint fiber}\label{pi:involution}

The parity of the dimension of the orbit of \(\pi\), relative to the orbit of
the Deligne nilpotent, enters the Euler trace on the summand of \(\pi\) in
\(\cK_\psi\). For transfer we need this relative sign to be the scalar by
which \(h_A(-1)\) acts on the whole joint fiber. We realize the joint fiber
as vanishing cycles (\S\ref{pi:arthur-morse}), prove the trace formula and
reduce the comparison of the two signs to simple factors
(\S\ref{pi:arthur-sign}), and prove it for classical factors, retaining
the central covers (\S\ref{pi:classical-sign}); type \(G_2\) is treated in
\S\ref{pi:arthur-sign-s8}. The two signs are different objects, which coincide
in the cases of Theorem~\ref{pi:arthur-sign-result1}; neither
is Arthur's global character \(\varepsilon_\psi\).

\subsection{Joint fibers as vanishing cycles}\label{pi:arthur-morse}

We identify the joint fiber with the vanishing cycles of the slice
sheaf at the Deligne nilpotent along the linear function defined by the
Arthur nilpotent, splitting it into the eigenspaces \(H_\pm\) of
\(c=h_A(-1)\), of weights \(b_0\) and \(b_0-1\), equivariantly for the
centralizer of \(\psi\) and its finite covers
(Theorem~\ref{pi:equivariant-symbol}).
The proof compactifies the graph of the function over a weighted
projective space. The same calculation gives the trace formula of
\S\ref{pi:arthur-sign} at every element of finite order; purity is needed
only in the single-triple argument.

\subsubsection{The slice}\label{pi:arthur-morse-s1}

Use the pair $(v,x)$ of \S\ref{pi:pair} and the perverse
intermediate extension $I$ from $O$ of a finite system of type
zero. Take a rational permutation system on the full cover,
then complex idempotents. Put
\[
\begin{aligned}
 d&=\dim Kv,\quad b_0=\dim O-d,\quad W=V\cap\ker{\rm ad}(f_D),\\
 P&=I|_{v+W}[-d],\quad \ell(w)=x(w),
\end{aligned}
\]
with $f_D$ opposite to $v$. Lift $a(t)=h_A(t^{-1})$ through
the triple, taking root coordinate one on a character cover.
It commutes with the inverse image $S'$ of the centralizer $S$ of $\psi$ since
commutators in the finite kernel are constant along the torus.

\begin{theorem}[Equivariant vanishing cycles]\label{pi:equivariant-symbol}
With the right filtration there are isomorphisms of $S'$-modules
\begin{equation}\label{pi:arthur-morse-1}
L=(\det T_v^*Kv)^{-1}\otimes({\rm gr}^F I^r)_{(v,x)}
\ \simeq\ (\phi_\ell[-1]P)_0
\ \simeq\ H_+\oplus H_- .
\end{equation}
Both $c=a(-1)$ and the monodromy act by $\pm1$ on $H_\pm$, which are pure
of weights $b_0$ and $b_0-1$ respectively before idempotents are taken.
These are isomorphisms of representations of $S'$ (not only equalities of
dimensions), with both monodromy eigenspaces retained, and they also hold
after restriction to the subgroup of $S'$ fixing a further commuting
nilpotent logarithm.
\end{theorem}

In \eqref{pi:arthur-morse-1} both sides are untwisted by the same character
of \eqref{pi:arthur-fibre-3}, which is trivial on $c$. The proof occupies
\S\S\ref{pi:arthur-morse-s2}--\ref{pi:arthur-morse-s4}.

\subsubsection{Transversality}\label{pi:arthur-morse-s2}

By strings $V=T_vKv\oplus W$. A lowest Deligne weight $-j$
on $W$ has Arthur weight $-j-2$, so $a$ contracts the slice
with weights $2+j$ and scales $\ell$ by weight two. The action
$K'\times(v+W)\to V$ of the covering group is smooth everywhere
by contraction and translation. Comparing its pullback with
the product by equivariance, $P$ is zero or a pure perverse
intermediate extension of weight $b_0$: the relative dimensions
are $\dim K'-d$ and $\dim K'$ respectively
\cite[Theorem 15.1, Example 15.4, \S30]{iiaSchnell}. Likewise
the ratio $\det\mathfrak k_v^*/\det\mathfrak k^*$ gives precisely
the inverse orbit determinant in $L$, equivariantly by conjugation
on the group. The smooth pullback rule adds $d$ to the old order.
Thus the slice symbol near $(0,\ell)$ is a bundle on the conormal
of zero, by transversality and the scheme calculation of
\S\ref{pi:arthur-fibre-s2}. If $x=0$ then $W=0$ and use
$\phi_0[-1]P=P$.

Otherwise at $w\ne0$, $\ell$ is nonzero on
\begin{equation}\label{pi:arthur-morse-2}
                       W\cap\mathfrak k(v+w).
\end{equation}
If it vanished, the same would hold at $w_t=a(t)w$. Extend
$\ell$ uniquely to annihilate the orbit tangent there. The
extension tends to $x$ by solving with fixed orbit columns
complementary to $W$ at $v$. These pairs are on the moment
scheme and therefore eventually on the open orbit of \((v,x)\),
contradicting transverse isolation of $v$ in $Kv\cap(v+W)$.
The kernels of $\mathfrak k\to V/W$, $A\mapsto A(v+w)$, form
a vector bundle. Choose a local section giving derivative one
on $\ell$. Its flow on the slice acts by varying group elements
by integration in $K'$. This gives a product along the base,
also for the filtered module by uniqueness from the leading
system.

\subsubsection{The boundary}\label{pi:arthur-morse-s3}

With $q_j$ the point weights of $a$, compactify the graph by
\[
 B=\{([t:w],z)\in\mathbb P(1,q_1,\ldots,q_n)\times\mathbb A^1:
                 \ell(w)=zt^2\}\longrightarrow\mathbb A^1_z .
\]
Take the pure intermediate extension $Q$ from $t\ne0$ in a
smooth projective ambient space over the line by a divisible
Veronese. The weight blocks give equivariance for $S'$ and $a$.

In the finite chart $u_j=1$ over $w_j\ne0$, the radial field
at infinity has nonzero $j$-component and zero $\ell$-derivative.
Thus in \eqref{pi:arthur-morse-2} we can impose vanishing of
that component and still choose a field $D$ with $D\ell=1$
locally. Average $\partial_z+t^2D$ under the finite stabilizer.
The field remains tangent to $\ell(u)=zt^2$, fixes $t$, and has
base derivative one. Its flow at $v+u$ is still by Lie algebra
elements since the residual roots act by $a$. On $t\ne0$ conjugate
by $a(t^{-1})$ to recover the original chart. The flow preserves
the local system and gives a product on the quotient and hence
on $Q$ by uniqueness. For the ambient germ lift its action on
coordinate functions, keeping the base derivative one. This
preserves the defining ideal and straightens the product.
Thus neither cycles nor symbol over a nonzero multiple of $dz$
come from infinity. To see the descent explicitly: on the finite
chart the local product preserves the divisor $t=0$, so it induces
the product both for the intermediate extension from its complement
and for the extension by zero. The averaged flow commutes with the
finite stabilizer, so the product descends to the quotient;
equivalently, take the finite direct image and the invariant
projector. Any nonzero multiple of $dz$ pulls back to that same base
covector, which is excluded on the chart. This also proves the local
constancy along the base of the extension by zero, used below for
compact traces.

\subsubsection{Three modules on the line}\label{pi:arthur-morse-s4}

By \cite[Theorem 16.1 and \S28, Laumon's formula, p.~39]{iiaSchnell} the perverse direct
images $Q^i$ have weight $b_0+i$ and their right symbols are
the cohomology of derived cotangent pullback followed by proper
pushforward. Over $\zeta\,dz$ with $\zeta\ne0$ only the chart contributes. Straightening its graph eliminates the free
normal derivatives and leaves $(w,\zeta)\mapsto(w,\zeta\ell)$.
More explicitly, write $\eta$ for the cotangent coordinates on the
cotangent bundle of the slice. Near $(0,\zeta\ell)$ the symbol is free
over $w=0$ by the slice bundle description, and its restriction along
$\eta=\zeta\ell$ has no higher Tor, since the functions
$\eta_j-\zeta\ell_j$ are independent coordinates on that support
times the punctured line. The intersection maps isomorphically to the
punctured cotangent fiber at zero. Thus only $Q^0$ contributes, with
fiber $L$ at $\zeta=1$.

Pullback along $u\mapsto u^2$ trivializes the variation off zero
including the filtration by equivariance. By strict support there
are only the constant perverse module, the point and the odd
summand of the square map, each with a constant multiplicity.
Their symbol ranks at $(0,dz)$ are $0,1,1$ by the equation
$2u\zeta=0$ of \S\ref{pi:arthur-fibre-s6}. The shifted cycles
give the same answers by specialization: the point has trivial
monodromy and the difference of the two nearby points changes
sign, exactly the action of $a(-1)$. On the symbol of the odd
summand the remaining top form $du$ changes sign under the deck
involution, and on the point summand the connected scaling torus acts
trivially on the point coefficient; these are the same two scalars as
on the cycles. Only $Q^0$ can thus have cycles, and by proper base
change these are the slice cycles at zero.

To keep the full action of $S'$, note that all maps in this
calculation lie over the identity of the base. On the three simple
modules just described, equivariant endomorphisms act on the
respective multiplicity spaces, and both functors, the symbol at
$(0,dz)$ and the shifted cycles, discard the constant summand and take
one copy of each of the other two multiplicity spaces. This proves Theorem~\ref{pi:equivariant-symbol} with
the stated weights, subtracting the two support dimensions zero and
one.
\hfill\(\square\)
\space
\subsection{The relative sign and the action of \(h_A(-1)\)}\label{pi:arthur-sign}

For a joint fiber \(E_i\) we compare the \emph{relative sign}
\(\delta_i=(-1)^{o_i-d}\), the parity of the dimension of the orbit of
\(\pi_i\) relative to the orbit of the Deligne nilpotent, which enters the
Euler trace \eqref{pi:arthur-sign-1}, with the involution \(c=h_A(-1)\) of
\(E_i\). The trace formula holds for every pair of triples. Under the
factorwise hypotheses of Theorem~\ref{pi:arthur-sign-result1}, namely that
every simple factor of the fixed Lie algebra is classical or of type \(G_2\)
or satisfies condition (ii) there, the involution acts on the entire fiber
by \(\delta_i\). These are the cases needed for transfer.

\subsubsection{The trace formula}\label{pi:arthur-sign-s1}

Work first with a connected reductive complex \(H\), an integral grading \(h\)
and \(K=Z_H(h)\), \(V=\mathfrak h_2\). For the joint problem use \(h=h_D-h_A\)
additively, and raising elements \(v=e_D,\ x=e_A\) for the two commuting
triples. Thus \(x\in V^\vee\) using an invariant form. Put
\[
\begin{aligned}
S&=Z_H(D,A),\quad c=h_A(-1),\quad d=\dim Kv,\\
W&=V\cap\ker {\rm ad}(f_D), \quad\ell(w)=\langle x,w\rangle .
\end{aligned}
\]
Here \(f_D\) is opposite to \(v\). Allow finite-order symmetries preserving the
graded model, both triples, the pairing and the data on a sheaf. Use the
leading type-zero simple intersection complexes \(I_i\) in perverse degrees,
with support dimension \(o_i\). Put \(B_i=I_i[-o_i]\), \(E_i\) the
determinant-normalized symbol at \((v,x)\) (the joint fiber, not its dual), and \(\delta_i=(-1)^{o_i-d}\). The
desired sign is \(c|E_i=\delta_i\). For the finite central covers use the
actual lifts of the two triples. Connected central character corrections in the
joint construction \eqref{pi:arthur-fibre-3} are trivial on the triples.

For an equivariant complex \(B\) put \(f_s(B)(z)=\sum_j(-1)^j{\rm tr}(s\mid H^j
B_z)\) on the fixed space for a finite-order symmetry \(s\). Then
\begin{equation}\label{pi:arthur-sign-1}
\delta_i\,{\rm tr}(s\mid E_i)
= f_s(B_i)(v)-
\int_{\{w\in W^s:\ell(w)=1\}}
f_s(B_i)(v+w)\,d\chi_c .
\end{equation}
The right side is a global compact Euler integral. For an empty level it uses
zero. We can now integrate along an entire vector space.

Indeed use the preceding compactification with extension by zero.
Its flows show that shifted cycles of the compact direct image
come only from the slice origin. Take the difference of compact
Euler traces at zero and one, identifying the nonzero fibers by
$a$ commuting with $s$. For finite symmetries only the fixed
simplices contribute after equivariant subdivision adapted to the
sheaf. Thus this is integration of the fixed stalk trace. On the
zero level only the origin contributes: stratify by the first
nonzero moving coordinate and integrate its value over
$\mathbb C^\times$, whose Euler value is zero and whose fibers
have constant Euler integral by scaling. We will use the same
localization for any commuting torus, also with negative weights.
The shift from $B_i$ to the perverse slice gives $\delta_i$ by
\eqref{pi:arthur-morse-1}. For $x=0$ the assertion is immediate.

\subsubsection{Exchanging the two operators}\label{pi:arthur-sign-s2}

Use the perverse Fourier--Sato transform
\[
 \mathcal F I=
 Rp_{2!}\bigl((p_1^{-1}I)_{\{\operatorname{Re}\langle w,\xi\rangle\le0\}}\bigr)[n],
 \qquad n=\dim_{\mathbb C} V ,
\]
from \(V\) to \(V^\vee\), where \(p_1,p_2\) are the two projections of
\(V\times V^\vee\) and the subscript means restriction to the closed
half-space followed by extension by zero. For this real conic convention see
\cite[Chapter III, \S3.7]{piKaS} or \cite[Definition 2.1 and Theorem
2.2]{piScha}; here scalar dilations are covered by the grading cocharacter.
We use the perverse equivalence and the rotation of conormal multiplicities
of \cite[\S3.5, (3.12)]{piCOk}. To put a connected graded model in that
setting, take a split group with dual group \(H\) and the unramified
semisimple parameter \(h(|\cdot|^{1/2})\) in the dual factor. Its
centralizer is \(Z_H(h)\), and the spaces on which its adjoint action is by
the norm and by the inverse norm are the grades \(2\) and \(-2\). The same construction works for the connected fixed group of a
finite symmetry, whose grading centralizer is the connected fixed grading
group. Write
\(d'=\dim Kx\) and
\[
Q=\mathfrak k/(\mathfrak k_v+\mathfrak k_x).
\]
Then with the reversed grading
\begin{equation}\label{pi:arthur-sign-2}
E_{\mathcal F I_i}(-x,v)\simeq E_i(v,x)\otimes\det Q.
\end{equation}
The isomorphism holds equivariantly for any finite group of symmetries
preserving the graded Lie algebra, both triples and the pairing, with a
compatible action on the input; compatibility includes the action on the
equivariant structure. For the component action it suffices to compare the
characters on finite-order representatives, and the lifts of such
representatives through finite central covers again have finite order.
Changing the sign of the indicated coordinate by a grading of the
corresponding triple commutes with every such symmetry.

We use the normalization in \eqref{pi:arthur-sign-1}. Write \(n_s,d_s,d'_s\)
for the three dimensions computed on fixed spaces. For the orbit dimensions
take the connected fixed grading group, by exactness of finite invariants on
the orbit differentials. Equation \eqref{pi:arthur-sign-1} for the
\emph{perverse} trace function reads
\[
{\rm tr}(s\mid E_i)=(-1)^{d+d_s}
m_{v,s}(f_s(I_i)),
\]
where \(m_{v,s}\) takes the conormal multiplicity with perverse sign in the
fixed graded space. Indeed the fixed slice and linear form are those of the
fixed algebra by the string decomposition. Its pair of nilpotents is again generic on
its conormal by the moment calculation (\S\ref{pi:arthur-fibre}). On that model
apply \eqref{pi:arthur-sign-1} at the identity, where the symbol dimension is
the generic conormal multiplicity. Extend by linearity since orbit indicators
are spanned by the intersection-complex traces using the trivial
local systems. The fixed trace is constant on these orbits by equivariance.
The finite trace formula in the real half-space likewise gives \(f_s(\mathcal F
I_i)=(-1)^{n-n_s}\mathcal F_s f_s(I_i)\), with the fixed transform on
functions. Thus the reversed trace has ratio sign
\((-1)^{d+d_s+d'+d'_s+n-n_s}\) in the sense of multiplication, also for zero
trace.

The form \(\langle Yx,Zv\rangle\) on \(\mathfrak k\) is symmetric by the moment
equation. It has radical \(\mathfrak k_v+\mathfrak k_x\) since \(\mathfrak k_v
x\) equals the annihilator of \(\mathfrak k v\) by the open conormal.
Consequently \(\dim Q=d+d'-n\), with the analogous formula for \(Q^s\). The
form is nondegenerate on \(Q\), hence all eigenvalues other than \(1,-1\) occur
in reciprocal pairs. Its determinant character has the computed sign
\((-1)^{\dim Q-\dim Q^s}\), proving \eqref{pi:arthur-sign-2} by characters.

\subsubsection{The single-triple calculation}\label{pi:arthur-sign-s3}

If \(x=0\), \(Kv\) is open and the sign holds since only the summands on the open
orbit contribute. For \(v=0\), \(x\) is open on \(V^\vee\). Then the sign holds for
all systems, including systems of nonreal character.

For $v=0$ take $H$ connected. By \eqref{pi:arthur-sign-2}
with $Q=0$, a nonzero $E_i$ is the irreducible leading fiber
of $\mathcal F I_i$ on the dual open, hence determines $I_i$.
There is an automorphism $\sigma$ of $H$, in the inner class of
a Chevalley involution, which fixes $A$ pointwise and induces
inversion on the conjugacy classes of $\pi_0S$, where
$S=Z_H(A)$; its square can be a nontrivial inner automorphism.
Start with a Chevalley involution inverting a maximal torus
through $h_A$, restore $h_A$ by the Weyl
element of the triple, and carry the resulting raising element to
$x$ within its open orbit under $Z_H(h_A)^\circ$. The lowering
element is then fixed as well, being unique. For a finite-order
$s\in S$ choose the torus to contain $s$ as well, which is possible
since $Z_H(h_A)$ is connected. The initial involution then sends
$s$ to $s^{-1}$ and preserves $Z_H(s)^\circ$. This group contains
the triple, so both adjustments can be made inside it, using the
open raising orbit there. The resulting automorphism still sends
$s$ to $s^{-1}$. It differs from $\sigma$ by an inner automorphism
fixing $A$ pointwise, that is, by conjugation by an element of
$S$. Finite-order elements meet every component of $S$. Thus
pullback by $\sigma$ takes every finite component type to its
complex conjugate.

Hence $\sigma^*I_i\simeq\overline{I_i}$ by Fourier inversion,
since Fourier commutes with conjugation of coefficients and the
paired linear changes. Take the simultaneous multiplicity of
the input deck type and this output type in the rational Morse
calculation. It is one-dimensional by irreducibility. Coefficient
conjugation exchanges Hodge indices and conjugates both types,
whereas $\sigma$ conjugates the same types preserving the indices:
it transports the grading, slice and line with their type-zero
variations and hence their pure extensions. The multiplicity
therefore has equal Hodge indices. Its weight is even, so the two
weights $o_i,o_i-1$ of \eqref{pi:arthur-morse-1} give precisely
$c|E_i=(-1)^{o_i}$.
\hfill\(\square\)

\subsubsection{When the slice has only weight two}\label{pi:arthur-sign-s4}

In a tensor of strings of highest weights $j,k$ for $D,A$,
the slice $W$ uses the lowest Deligne line and Arthur weight
$-j-2$. Its $a$-weight is $2+j$. Put
\[
 H_0=Z_H(D)^\circ,\quad K_0=Z_{H_0}(h_A),\quad
 W_0=(\Lie H_0)_{-2}^{h_A},\quad W=W_0\oplus W_+ ,
\]
where $W_+$ is the sum of the higher weights. Thus $W_+=0$
unless some tensor has
\begin{equation}\label{pi:arthur-sign-5}
 j>0,\qquad k\ge j+2,\qquad k\equiv j\bmod2 .
\end{equation}

If $W=W_0$, the sign follows at once from the single-triple
case on $H_0$. Indeed the transverse restriction of $I_i$ with
shift $[-d]$ is an intermediate extension from the leading
locus of dimension $o_i-d$. This follows by smooth pullback
under $K\times(v+W)\to V$, of relative dimension $\dim K-d$,
using equivariance and openness as in \S\ref{pi:arthur-morse-s2}.
It is $K_0$-equivariant, with $c\in Z_{H_0}(A)$.
On the finitely many $K_0$-orbits take its simple summands,
all with that same support dimension. Their Morse spaces at
$(0,x)$ sum to $E_i$ by \eqref{pi:arthur-morse-1}.
The single-triple calculation gives the sign $(-1)^{o_i-d}$
on every summand.

\subsubsection{Even restriction and two traces}\label{pi:arthur-sign-s5}

For an integral grading and any commuting cocharacter \(q\), put \(H'=Z_H(q),\ V'=V^q,\ K'=K\cap
H'\). Define
\[
R_qB=p_!(B|_{V_{\ge0}(q)}),\qquad p:V_{\ge0}(q)\to V'.
\]
For unshifted systems as above one has
\begin{equation}\label{pi:arthur-sign-6}
R_q B_i\simeq\bigoplus_{j,r} B'_j[2r]^{n_{ijr}},
\qquad n_{ijr}\ge0,
\end{equation}
where the prime now refers to \(H'\). In particular all \(n_{ij}=\sum_r
n_{ijr}\) are nonnegative.

We verify the even restriction argument. It suffices to work on simply
connected simple groups. For a connected reductive group pull back under the
product of those groups with the connected central torus. This does not change
orbits. The stabilizers on the cover map onto the original ones, so simple perverse sheaves
downstairs pull back to simple perverse sheaves. Descent of the assertions follows by taking
the types trivial on the kernel, since a finite central kernel contributes only
its degree-zero invariants in characteristic zero. The same applies to the
Levi. One can multiply both cocharacters and the chosen grade by a common
positive integer to lift them. Products use external tensor products. In
particular these assertions also apply to grading cocharacters on an
intermediate Levi.

Two points in \eqref{pi:arthur-sign-6} need proof: the splitting in the
equivariant category, and the parity of the shifts.

\emph{The equivariant splitting.} Write \(Y=V_{\ge0}(q)\) and
\(\iota:Y\hookrightarrow V\). The action of \(q\) on \(V\) commutes with
\(K'\). Apply hyperbolic localization to the pure type-zero construction,
using the rational finite cover before taking summands. In the direction
\(t\to0\) the functor is \(p_!\iota^*\), and it preserves purity by
\cite[formula~(1) and Theorem~8]{piBra}. We make the equivariant splitting
explicit. Embed \(K'\) in \({\rm GL}_l\), and let \(U\) be the space of
injections \(\mathbb C^l\to\mathbb C^M\), for \(M\) large. On the smooth
variety \(U\times^{K'}V\) scale only \(V\) by \(q\). The fixed and attracting
spaces are the associated bundles for \(V'\) and \(Y\). The input there is
again a shifted pure intermediate extension, as is seen on local
trivializations, and it is weakly equivariant for the scaling. By smooth base
change, hyperbolic localization on this variety is the pullback of
\(R_qB_i\) to \(U\times^{K'}V'\), and by purity it is a sum of shifts of
semisimple perverse sheaves. This applies to the whole finite system and then
to each projector.

The splitting of the perverse truncation triangles can be tested on these
approximations. For fixed bounded equivariant complexes, pullback to the
approximation is fully faithful on degree-zero maps for \(M\) sufficiently
large. Indeed, the fiber of the projection to the quotient stack is \(U\),
whose reduced cohomology vanishes through degree \(2(M-l)\), as one sees by
choosing successive orthonormal vectors in the complex Stiefel manifold. In
local trivializations the cone of the unit for pullback and pushforward is
therefore concentrated in degrees tending to \(+\infty\) for a fixed bounded
input, and adjunction gives the assertion. Pullback commutes with perverse
truncation up to the common smooth shift, so applying faithfulness to the
finitely many connecting maps gives the splitting upstairs in the equivariant
category. The perverse terms are semisimple already after forgetting
equivariance, by the same purity argument on \(V\). Since \(K'\) is connected,
morphisms between equivariant perverse sheaves are equivariant: the two
pullbacks of a morphism to \(K'\times V'\), compared by the actions, agree at
the identity, and a degree-zero morphism between such constant families is
determined there by connectedness and the vanishing of negative perverse Hom.
This also splits the perverse terms equivariantly.

\emph{The parity of the shifts.} Let \(P\subset K\) be the parabolic subgroup
of the nonnegative \(q\)-weights, with Levi subgroup \(K'\). For a test
complex \(C=B'_j\) use the proper map \(\varphi:K\times^PY\to V\), and let
\(C_1\) be the complex on its source induced from \(p^*C\), with no shift.
Then
\[
\begin{aligned}
 {\rm Hom}_{K'}(C,\mathbb D R_q B_i[-m])
 &\simeq {\rm Hom}_{P}(p^*C,\iota^!\mathbb D B_i[-m])\\
 &\simeq {\rm Hom}_{K}\bigl(\varphi_! C_1,\mathbb D B_i[-m-2\dim(K/P)]\bigr),
\end{aligned}
\]
where the Hom groups are taken in the equivariant derived categories and
\(\mathbb D\) is Verdier duality on the indicated spaces. The first line uses
duality, adjunction and the contractible unipotent radical of \(P\). For the
second, restriction to the fiber over \(1P\) carries
\(\varphi^!\mathbb D B_i\) to \(\iota^!\mathbb D B_i[2\dim(K/P)]\), by the
smooth base directions and equivariance; this is the shift of
\cite[Proposition 6.2(a)]{piLY1}.

To see that the right side vanishes for odd \(m\), take the given positive
grade \(\eta\) and reduce the integral grading modulo an integer greater than
twice the maximum of \(\eta\) and all absolute degrees. The group in degree
zero and the space in grade \(\eta\) are unchanged, and the latter is
nilpotent by contraction. Use the positive spiral of \cite[\S2.5(a),
\S4.1(b)]{piLY1} for \(h+\varepsilon q\), with \(\varepsilon>0\) rational and
sufficiently small; in each residue degree it keeps the weights at least that
degree. At zero and at \(\eta\) this gives \(P\) and \(Y\), and the split
quotient has exactly the old grading of \(H'\), since only the \(q\)-zero
weights remain integral. Thus \(\varphi_!C_1\) is precisely unnormalized
induction, with spiral sign equal to the sign of \(\eta\). Both
\(\varphi_!C_1\) and \(B_i\) have even stalks by \cite[Theorem
14.10(a),(c)]{piLY2}, using the constructible comparison over \(\mathbb C\)
on the finite covers and their summands. Filter by the finitely many orbits.
On each orbit the second argument, before the shift, has even costalks by
duality, and the first has even stalks. The stabilizer has only even
cohomology of its classifying space with any of the component coefficients,
by unipotent contraction, torus cohomology with Weyl invariants and exact
finite invariants. The cohomology spectral sequences on the orbits, followed
by the orbit filtration, give the required vanishing.

Finally, a summand \(B'[u]\) of \(R_qB_i\), with leading orbit of dimension
\(o'\), pairs with the unshifted complex for the dual system at
\(m=2o'-u\) by the identity. Hence \(u\) is even, which proves
\eqref{pi:arthur-sign-6}.

Now take \(q\) in the simultaneous centralizer of the two triples. For
finite-order \(s\in S\cap H'\), localize the integral
\eqref{pi:arthur-sign-1} by the torus of \(q\). Only the fixed slice remains.
One can use the same homogeneous-coordinate argument as for
\eqref{pi:arthur-sign-1}, allowing negative weights. On fixed vectors the stalk
trace of \(R_qB_i\) is the original trace by the identical localization on the
contracting fiber. Since the fixed slice is the one in \(H'\), one obtains
\begin{equation}\label{pi:arthur-sign-7}
\delta_i\,{\rm tr}(s\mid E_i)
=\sum_j n_{ij}\delta'_j\,{\rm tr}(s\mid E'_j).
\end{equation}
Since \(s\in S\cap H'\subset K'\), the \(K'\)-equivariant
decomposition \eqref{pi:arthur-sign-6} gives the identity action
on the multiplicity spaces in this trace.
The term \(\delta'_j=(-1)^{o'_j-\dim K'v}\) uses the \emph{smaller} orbit. The
use of unshifted inputs removes all other signs. If the smaller signs hold,
evaluate at \(1\) and \(c\):
\[
\dim E_i
=\Big|\sum_j n_{ij}\delta'_j\dim E'_j\Big|
\le\sum_j n_{ij}\dim E'_j
=\delta_i\,{\rm tr}(c\mid E_i)
\le\dim E_i .
\]
Thus \(c\) acts by \(\delta_i\) and every contributing \(j\) has
\(\delta'_j=\delta_i\). On the smaller centralizer of the two triples the actual fibers restrict
with multiplicities \(n_{ij}\) by \eqref{pi:arthur-sign-7}. No injectivity on
components is needed. A generic \(q\) in a maximal torus of the centralizer of the two triples
reduces to a pair with finite simultaneous centralizer modulo center in
\(H'\): any such torus there is contained in the chosen one up to conjugacy, and the latter is
central in \(H'\).

To apply this to the original Weil data take the connected centralizer of the
bounded part in the dual, using its fixed Lie algebra. The grading and both
triples lie there. Its grading centralizer gives the identity component of the
acting group by the absolute-value calculation of
\S\ref{pi:arthur-fibre-s1}. On passing to it the orbits split into components
of the same dimension and the finite systems decompose. Intermediate extension,
symbol and the Morse test are additive for this decomposition.
For the covers used here the restriction to the simply connected
derived factors is defined on the groups themselves. Indeed their
map into \(\widehat G\) lifts uniquely through the rigid isogeny, and
on the character cover the root coordinate is one because
\(\mu\) is trivial on the derived group. Restrict these lifts to
the grading centralizers. They give the same base orbits since
the remaining connected center acts trivially there, and give
the actual endpoints of the lifted triples by uniqueness. Thus
we may check the scalar on the simple summands of the restricted
systems, retaining \emph{all} central weights. On products
the dimensions add and the normalized fibers tensor. This reduction is valid
even when disconnected symmetries permute the factors. \hfill\(\square\)

\subsubsection{Reversal of the sign}\label{pi:arthur-sign-s6}

For \emph{any} connected graded model here, \(\zeta=h(-1)\) acts by a scalar
\(\omega_i(\zeta)\) on \(I_i\) since it is central in \(K\) and acts trivially
on \(V\). Then
\begin{equation}\label{pi:arthur-sign-8}
\omega_i(\zeta)
=(-1)^{n+o_i+o(\mathcal F I_i)} .
\end{equation}
To see this induct on semisimple rank. At rank zero \(V=0\). For \(y\) on the
dense support orbit choose a triple with raising \(y\), of degrees \(2,0,-2\)
for \(h\). Indeed, as in the proof of Lemma~\ref{pi:orbits-lemma}(ii), let
\(h(t)\) act on the completions of \(y\), correcting its action on the two
off-diagonal entries by \(t^{-2}\) and \(t^2\), respectively; the torsor of
completions under the unipotent radical of \(Z_H(y)\) has a fixed point, by
successive vector quotients and torus averaging. For \(y=0\) take the trivial
triple. The chosen grading \(h_y\) commutes with \(h\). Put \(q=h-h_y\), which
centralizes the triple. If
\(q\) is central in \(H\), \(y\) is open by the raising differential. Use the
single-triple calculation on \(\mathcal F I_i\) at zero and the dual covector
\(y\), with grading \(-h_y\) on the underlying space of that transform. The
nonzero open fiber on transforming back is that of \(I_i\). Also \(q(-1)\) acts
trivially on its system since it lies in a connected torus fixing everything.
This gives \eqref{pi:arthur-sign-8}.

Otherwise the model for \(H'=Z_H(q)\) has smaller semisimple rank, with
\(n'=\dim V^q\). On equivariant classes one has
\begin{equation}\label{pi:arthur-sign-9}
[R_q^\vee\,\mathcal F I_i]
=(-1)^{n-n'}[\mathcal F_{V^q} R_q I_i] .
\end{equation}
Here \(R_q^\vee\) uses the positive cut on the dual space. For a finite-order symmetry \(s\) in a stabilizer of a fixed-space test point, localization on the
contracting fiber replaces the left side by the ambient Fourier stalk trace
itself. In the half-space formula on the fixed set of \(s\), localize
again by \(q\), since the testing covector is \(q\)-fixed. The real inequality
depends only on the zero component. On the complement of the fixed locus
integrate the first nonzero moving coordinate over \(\mathbb C^\times\), with
constant compact Euler values by scaling. The surviving input is precisely the
trace of \(R_q I_i\) as in \eqref{pi:arthur-sign-7}. The shifts of the two
Fourier transforms give the sign in \eqref{pi:arthur-sign-9}. All these tests
recover equivariant classes by the finite character tables.

The class \(R_q I_i\) is nonzero by its trace at \(y\), using \(s=1\). By \eqref{pi:arthur-sign-6}, a perverse simple \(I'\) occurring there
has coefficient of sign \((-1)^{o_i-o(I')}\). On the left of
\eqref{pi:arthur-sign-9} the corresponding \(\mathcal F_{V^q}I'\) has sign
\((-1)^{o(\mathcal F I_i)-o(\mathcal F_{V^q}I')}\). Fourier is a bijection on
simple perverse sheaves. Equality of signs in \eqref{pi:arthur-sign-9} gives exactly the
induction step of \eqref{pi:arthur-sign-8}, as \(\zeta\) acts by the original
scalar on \(I'\).

For the two triples put \(c_D=h_D(-1)\). Then
\[
\det(c_D|Q)=(-1)^{\dim Q},\qquad \dim Q=d+d'-n .
\]
Indeed in a tensor of highest weights \(j,k\) of the same parity the
weight-zero space for \(h_D-h_A\) has dimension \(1+\min(j,k)\). The kernels of
the two raisings there span a single boundary line. If \(j=k\) they agree,
otherwise just one occurs. The quotient contributes dimension \(\min(j,k)\),
even when \(c_D\) acts by \(+1\). Opposite parities give zero. In
\eqref{pi:arthur-sign-2} substitute \(c_D=c\,\zeta\). The action of \(\zeta\)
on the reference determinant is trivial. By \eqref{pi:arthur-sign-8} the factor
multiplying the original involution is thus
\[
(-1)^{d+d'+o_i+o(\mathcal F I_i)}.
\]
It follows that the sign for \(I_i\) is equivalent to that for \(\mathcal F
I_i\) with the two operators exchanged. In particular \eqref{pi:arthur-sign-5}
may be tested in \emph{either} order. If either triple has height at most two
on the invariant algebra then the sign holds, since with that triple second the
excluded constituent would require height at least three. \hfill\(\square\)

\subsubsection{The cases needed for transfer}\label{pi:arthur-sign-s8}

\begin{theorem}\label{pi:arthur-sign-result1}
Suppose that in each simple ideal of the Lie algebra fixed
by the bounded Weil part one of the following holds.
\begin{enumerate}[(i)]
\item The ideal is classical or of type $G_2$.
\item With one of the two orderings of the triples there
is no summand satisfying \eqref{pi:arthur-sign-5}.
\end{enumerate}
Then on the whole normalized symbol, including for the finite
central covers and every basic weight,
\begin{equation}\label{pi:sign}
 h_A(-1)|E_i=(-1)^{o_i-d}\,{\rm id}_{E_i}.
\end{equation}
This holds on the dual as well, and after restriction to the
centralizer of a further commuting logarithm.
\end{theorem}
\begin{proof}
Pass to connected factors as in \S\ref{pi:arthur-sign-s5}.
In case (ii) use the transverse restriction and reversal just
proved. This includes a single triple in every type.
In $G_2$ two nonzero commuting triples have independent
cocharacters spanning a Cartan. Their raisings are root vectors,
since each is an eigenvector for this full Cartan. The two
roots are orthogonal by commutation, so one is long. Its
coroot has height at most two on the adjoint algebra by the
root length inequality. This gives (ii).

For classical factors we give the flag calculation below.
It suffices by \eqref{pi:arthur-sign-7} to do it with finite
simultaneous centralizer modulo center, in increasing rank.
The simply connected factors carry all their central weights.
The character used to adjust a basic weight restricts trivially
to the lifted triples. This gives the stated scalar on each
connected summand, with the same sign on permuted summands.
\end{proof}

In the classical transfers the bounded fixed algebras have
classical factors. Indeed decompose the defining space for the
bounded linear part into irreducibles tensored with multiplicity
spaces. The commutant on the Lie algebra is the sum of the
matrix algebras on the latter, subject to the adjoint relation
of the form. It pairs two matrix factors or imposes a symmetric
or alternating form on one. For a unitary datum first restrict
to the Weil group of the quadratic extension defining the datum. The other coset acts
on this commutant by negative transpose up to conjugacy, with
square one. The same description follows, since a matrix giving
such an involution on a fixed factor is proportional to its
transpose. Scalar quotients have no effect on the derived
calculation. For a group of type $G_2$ the connected fixed
algebra has rank at most two, so its factors are covered as well.
\space
\subsection{The sign for classical factors}\label{pi:classical-sign}

We prove \(c|E_I=(-1)^{o-d}\) on classical factors, which completes the
proof of Theorem~\ref{pi:arthur-sign-result1}: first for products of type~A
(\S\ref{pi:classical-sign-s2}), then for one rectangle of Deligne and Arthur
weights on an isometry group and on its spin cover
(\S\S\ref{pi:classical-sign-s3}--\ref{pi:classical-sign-s4}), and finally for
several rectangles (\S\ref{pi:classical-sign-s5}).

We use the convention \(v=f_D,\ x=e_A\) with grading \(h_D+h_A\) and lowering
space \(V\). This is the convention of the sign reductions
(\S\ref{pi:arthur-sign}) after reversing the first triple and negating the
degree convention. Put \(c=h_A(-1)\). On a simple perverse sheaf \(I\) with support of
dimension \(o\) and \(d=\dim Kv\) we want \(c|E_I=(-1)^{o-d}\). Throughout
\(S_a\) denotes the \(a\)-dimensional irreducible representation of \({\rm SL}_2\). A rectangle is
\(S_a^D\otimes S_b^A\). Use all central weights, including those nontrivial on
the kernel of a covering.
\subsubsection{The flag operation and its multiplicity}\label{pi:classical-sign-s1}

On a full flag variety \(X\) with tautological lines \(D_i=F_i/F_{i-1}\),
possibly times another base, allow the category twisted by a root of order
\(l\) of \(\bigotimes D_i^{e_i}\) times a fixed line from the base. This means
working on the root gerbe and requiring a fixed primitive character on the
scalar kernel. Use sheaves for \(l=1\). Adding multiples of \(l\) to
exponents amounts to tensoring the choice of root by a line. Call the residues
colors. The constructions work equivariantly and can be verified in local
trivializations.

For adjacent unlike colors forget that step by $p:X\to X_i$.
On the complement of the relative diagonal in $X\times_{X_i}X$ each
line in the plane identifies with the quotient by the other.
Pull back, exchange the roots by this identification and push
forward with compact supports and shift $[1]$. This is a perverse
equivalence. In fact the determinant of the lines is a difference
coordinate, giving nontrivial Kummer monodromy of exponent
$e_i-e_{i+1}$ up to sign. Holding the first flag fixed shows
cleanness for every input by punctured-disc vanishing. For the
two affine-line projections the shifted smooth pullback is
perverse, and the star pushforward is perverse in degrees at most
zero and the shriek pushforward in degrees at least zero by
\cite[Theorem 3.69(1),(2)]{piMaS}. The two agree by cleanness,
since one may first extend across the missing section and then use
the proper projective-line projection. These bounds can be tested
locally on trivializations of the target root gerbe. In either reverse composition, distinct endpoints leave the
middle line on a twice punctured projective line with nontrivial
Kummer system, hence zero compact cohomology. Equal endpoints
give a constant affine line canceling both shifts, relatively
with trivial orientation.

On stalk Euler functions this is
\begin{equation}\label{pi:classical-sign-1}
                           f-p^*p_!f .
\end{equation}
The second term is smooth in the vertical direction, so the
characteristic-cycle multiplicity at any covector nonzero on
that direction is unchanged, by linearity of the Morse formula
\cite[Example 3.27 and Definition 3.34]{piMaS}. The regular flag
covectors below are nonzero on every such line. Passing to frame
charts preserves the open conormal, normalized multiplicities
and dimension differences by smooth descent since vertical frame
directions are orbit directions. Root gerbes trivialize locally.
In particular a contributing simple perverse sheaf cannot descend up to smooth
shift from a partial flag. If the twist descends, the support has
dense open fiber over the dense partial orbit and the leading
system descends there, smooth pullback and uniqueness of middle
extension would give just such descent. For connected homogeneous
fibers trivial fiber monodromy suffices by the fundamental group
sequence and degree-zero equivariant direct image.

\subsubsection{All type A factors}\label{pi:classical-sign-s2}

For \({\rm SL}_N\) the torus reduction of \S\ref{pi:arthur-sign-s5} leaves
a single rectangle \(N=ab\). Otherwise the determinant-one multiplicity group
has a positive-dimensional torus. By reversal (\S\ref{pi:arthur-sign-s6}) take
\(a\ge b>1\), the remaining single-triple cases already proved. We give the
actual nonvanishing rule for each central character of order \(l\mid ab\).
There is precisely one contributing system, with a one-dimensional fiber, if
\(l\mid a\) or \(l\mid b\). Otherwise there is none.

Grade by half the total weights in descending order. The dimensions are
\(1,\ldots,b-1\), followed by \(a-b+1\) copies of \(b\), then \(b-1,\ldots,1\),
by the two strings. The lowering arrows have maximal individual rank at \(v\)
since all first strings contain the plateau. On this open chart identify
plateau spaces by the isomorphisms. Up to frames it is a pair of full flags
\(F,G\) in the middle space \(T\): images on the increasing part and kernels on
the quotient part. The flag \(G_i\) is the kernel for the quotient of dimension
\(b-i\). At \(v\) the two flags coincide, in decreasing second weight, since
the highest first-string starting grades have the highest ending grades. The
covector descends to opposite regular covectors. Vary the arrow entering the
first plateau space by left multiplication. Trace pairing gives the
endomorphism \(f_D e_A\) there. The second raising followed by first lowering
links every successive second weight nontrivially by the string coefficients,
so this is a single Jordan block with all adjacent entries nonzero. The sum of
the two covectors vanishes by the diagonal action.

For the fixed central character \(z\mapsto z^{ab t/l}\), \((t,l)=1\), use
the cover of the frame group defined by \(u^l=\prod_j\det g_j\). This cover
is generated by the determinant-one subgroup with \(u=1\) and the connected
scalars \((z,z^{ab/l})\); the latter act trivially on stabilizer
coefficients. For \(z^{ab}=1\) the local system is dual to the enhancement, so
\((z,1)\) acts by \(z^{-abt/l}\). As \((z,1)(1,z^{ab/l})=(z,z^{ab/l})\), the
deck element \((1,\eta)\) acts by \(\eta^t\) for \(\eta=z^{ab/l}\), and these
\(\eta\) exhaust \(\mu_l\). Conversely the two prescriptions agree on the
intersection and so extend the given system uniquely. Dividing by the nonmiddle frames gives the root of
\[
(\det T)^a\prod_{i=1}^{b-1}
\det F_i\,(\det G_i)^{-1} .
\]
Indeed each incoming space contributes its image determinant and each outgoing
one its quotient determinant. Each plateau frame contributes \(\det T\). With
\(e_i=b-i\) the two color lists, using opposite exponents on the second flag,
are \(a+e_i\) and \(e_i\) modulo \(l\).

A pair of flags has relative permutation \(w\), matching line \(i\) with line
\(w(i)\). Its orbit has dimension \(\dim{\rm Flag}(T)+\ell(w)\), by the common
triangular stabilizer, so its excess over the diagonal orbit is \(\ell(w)\).
The stabilizer of a pair is a torus times a connected unipotent
radical up to semidirect product. Thus a primitive system is allowed precisely
when \(a+e_i=e_{w(i)}\bmod l\) for each \(i\), and then it is unique of rank
one. This is the root condition on each of the torus factors, as nontrivial
winding of the root would contradict primitivity. The color multisets agree
exactly in the two divisibility cases: remove complete residue cycles and note
the unique starting residue of a remaining nonempty proper interval.

Sort both lists into the same order by stable exchanges of unlike neighbors.
At every such exchange the leading permutation changes by that adjacent
transposition on its side. Indeed the transform and its inverse are relative,
so have the same projected support closure. Over the dense partial orbit the
possible full flags form a distinguished point and an affine complement,
determined by the other flag on the forgotten plane. Of the two resulting
permutations only the one matching the current colors is possible, and it
switches after exchange. After sorting, a descent within a block of equal
colors on the first flag would be the open affine-line choice. Its system and
twist descend to the partial flags since the fiber is contractible and
exponents can be made equal. This is impossible by the regular covector test.
All blocks therefore match increasingly, giving the diagonal orbit. Conversely
its unique line contributes with multiplicity one, preserved by
\eqref{pi:classical-sign-1} on reversing the sort. Any chart simple extends
uniquely by middle extension since the chart is invariant open. This proves the
nonvanishing statement.

The parity of \(o-d\) is the sign exponent of the original stable matching. For
\(l\mid a\) the matching is the identity. For \(l\mid b\) it rotates each
\(l\)-block by \(-a\) and has sign \((-1)^{(b/l)(l-\gcd(a,l))}\). In either
case the sign is \((-1)^{(b-1)ab t/l}\). In the second case both exponents are
even for odd \(l\), and for even \(l\) both have parity \((b/l)a\). The element
\(c\) acts by the scalar \((-1)^{b-1}\) on the standard space and acts
trivially on the orbit tangent. Its prescribed central character therefore
gives exactly this sign. This proves the scalar for type A, using the two-trace
reduction (\S\ref{pi:arthur-sign-s5}) in increasing rank. \hfill\(\square\)

\subsubsection{A rectangle on an isometry group}\label{pi:classical-sign-s3}

For a single rectangle on a symplectic or orthogonal space \(U\), assume again
\(a\ge b>1\) by reversal. In the orthogonal case the sides have like parity and
the half-grades are integral. The arrows from positive grades are free, the
rest determined by skew adjointness. The reference arrows from positive grades
are injective. On this chart we have, up to their frames, one complete flag in
the grade-zero space \(T\) of dimension \(b\), with its symmetric form. The
remaining group is \(SO(T)\) before considering the spin cover. In the
symplectic case the sides have opposite parity, \(a\ge b+1\), and the
half-grades are half-integral. The middle arrow from grade \(1/2\) is a
symmetric form on \(T=U_{1/2}\), nondegenerate at \(v\) since all first strings
contain both middle positions. Work on this open of forms with incoming arrows
injective. Trivializing the form by transport of the flag leaves \(O(T)\). The
full form space just adds a homogeneous base, along which the pulled-back
covector kills the group directions by commutation.

In both cases the reference flag \(F^0\) is self-dual: each second weight
occurs once in \(T\) and opposite weights pair. The descended covector on the
flag is again regular by left variation of the last incoming arrow. The trace
gives \(f_D e_A\) on \(T\) up to a nonzero common factor, since the reflected
arrow contributes the same trace by adjointness. Consecutive second weights are
joined nontrivially. In fact the source first weights in a nontrivial step are
at least two above the bottom, also on the symplectic middle space since \(a\ge
b+1\). This verifies the regular test on these charts. The scalar projection of
\(c\) on \(U\) is \((-1)^{b-1}\), trivial on the orbit tangent, so it suffices
to calculate its action on the system.

\paragraph{Positions and the forgotten plane.}

Under \(O_b\) the flag orbits correspond to involutions \(w\). In a basis
adapted to the flag reduce the Gram matrix to that permutation matrix by upper
triangular congruence. Pair the first vector with the first vector giving
nonzero pairing. Normalize a self-pair and split it off, or normalize a pair,
make its partner isotropic by the first vector, and clear the two from the
remaining columns. Columns before the partner need only the first column in
clearing. Continue on the complement. The ranks of the pairings of prefixes
distinguish the involutions. In \(SO_b\) an orbit with a fixed letter remains
one orbit, by reflection of that vector. One without a fixed letter splits into
two orientations since its stabilizer has determinant one.

The stabilizer has connected unipotent kernel over the diagonal group of one
hyperbolic torus per pair and the signs of the fixed letters, subject in
\(SO_b\) to product one. Its orbit codimension in the flag variety is
\begin{equation}\label{pi:classical-sign-2}
h(w)=\frac{\ell(w)+k(w)}{2},
\end{equation}
where \(k(w)\) counts transpositions. Indeed group and flag have equal
dimension. There is one diagonal Lie parameter per pair. Above the diagonal
only inversions can occur and each such entry pairs with its opposite at
\((w(j),w(i))\), while the self-paired entries are zero.

If two adjacent positions include a partner outside the two, the forgotten
plane has a distinguished line and the two fiber choices are that line and its
affine complement. In the reduced basis the line is given by the ordered
kernels of pairing with the other prefixes. In detail the block on those two
letters preserves the filtration ordered by their partners in the other partial
blocks. The two partners are in different blocks, including the case of one
fixed letter. There is a nontrivial triangular shear, from the skew entry
paired with its negative at the transposed partner positions, with that partner
entry allowed by the same ordering. Exponentiating gives translations on the
complement. The two positions are related by conjugating \(w\) by the adjacent
transposition. The ascent \(w(i)<w(i+1)\) is the open choice: the conjugation
increases the inversion number by two there. If both letters are fixed or
paired to each other, orthogonal reduction gives a nondegenerate symmetric
plane. The two isotropic choices give the paired case, and the open complement
gives the fixed case by diagonalization. The two points can split by
orientation. In both descriptions open and closed relative orbit dimensions
differ by one.

\paragraph{Isometry systems without spin twist.} Here take \(SO_b\)- or \(O_b\)-systems before any spin twist. With an
outside partner the ascent is impossible at a contributing system by the
affine-line descent and regular test. Thus for some \(0\le k\le r=\lfloor
b/2\rfloor\) the involution pairs the first \(k\) letters with the last \(k\)
in reverse order and fixes the rest. Indeed if the first letter is fixed then a
first subsequent moving one would be paired forward, an excluded ascent at that
boundary. If the first is paired to \(j<b\), the position \(j\) with partner
one gives an excluded ascent to its successor. Remove the outer pair and
repeat.

For two adjacent fixed letters the simultaneous sign change on them acts by
minus one. Otherwise the system would descend on that open partial orbit: the
fiber is a projective line minus two points, its loop generator lifting to a
path in \(SO_2\) ending at minus identity in that plane by the weight-two ratio
coordinate. The stabilizer components here are abelian, so triviality of that
sign makes the fiber monodromy trivial. Descent and the regular test exclude
it, even when the missing points are permuted.

By \eqref{pi:classical-sign-2} the codimension is \(k(b-k)\), compared with
\(r(b-r)\) at the self-dual flag. For \(b\) odd both are even and \(c\)
projects to the identity. For \(b\) even the difference has parity \(r-k\). The
scalar \(-1\) on \(T\) is a product of an element in the connected hyperbolic
tori of the pairs and \(r-k\) simultaneous sign changes on consecutive fixed
positions. This gives exactly the desired sign. \hfill\(\square\)

\subsubsection{A rectangle on the spin cover}\label{pi:classical-sign-s4}

For \(U\) orthogonal take now the nontrivial character on the kernel of \({\rm
Spin}(U)\to SO(U)\). With the same \(T,F^0\), use \({\rm Spin}(T)\) on the flag
and additionally the root of order two of
\[
\bigotimes_{j>0}\det F_{\dim U_j}.
\]
Impose the negative character on each of the two kernel signs. Indeed the
restriction to \(SO(T)\) is its spin cover, and on the positive frame groups
one takes a square root of the product of their determinants, identifying the
two central kernel signs. A loop rotating a single hyperbolic plane in any one
factor has the nontrivial endpoint, which determines this cover on the product
by the fundamental groups. This includes \(SO_2\). The formula after descending
frames follows by their trivializations of the tautological determinants. Since
the full determinant is equivariantly trivial and each smaller positive
dimension occurs once, the exponents on the lines alternate modulo two. Denote
the colors in this alternating word by \(P,Q\), starting with \(P\), of
respective counts \(p=b-r,r\). Use arbitrary permutations of that word as
auxiliary twisting data.

A position \(w\) admits a genuine system precisely when \emph{each
transposition has unlike colors}. Indeed on a hyperbolic torus the spin path
has odd winding, and the root path has winding of parity the sum of the two
exponents. The character negative on both signs is trivial along the connected
lift exactly under this condition. The unipotent part has a unique connected
lift. On \(u>0\) remaining fixed letters the component extension of even
subsets has commutator \((-1)^{|B\cap B'|}\) on lifts of two subsets. This
follows by reordering the orthogonal Clifford generators, as the root extension
is abelian. After prescribing the two kernel signs the twisted group algebra
has center supported exactly on the radical of this pairing: each basis element
transforms by the corresponding commutator character. The radical is zero for
odd \(u\) and generated by the full set for even \(u\). By finite
semisimplicity the numbers of genuine irreducibles are therefore one and two,
respectively. If \(u=0\) each of the two orientations admits a unique line by
the connected stabilizer calculation. Thus each allowed involution accounts for
one enhancement when \(b\) is odd and two when \(b\) is even.

Under an unlike adjacent exchange the rule on involutions is as follows.

\begin{itemize}
\item Two
fixed letters become paired to each other, and such a pair becomes two fixed
letters.
\item With
an outside partner conjugate the involution by the adjacent transposition.
\end{itemize}

Indeed the operation and its inverse are relative, preserving the projected
support closure, hence the dense partial orbit in the full orthogonal
description. The closed relative system always has nonzero open transform by
integration from the isolated choices, also when the two isotropic points
split. For an outside partner the transposition condition permits just the
conjugated choice after the color exchange for an actual paired letter, and an
exchanged fixed letter remains allowed. More explicitly, matching the same
outside partner at the unswapped letter would now give equal colors. In the
nondegenerate plane case both choices are allowed. There are equally many
enhancements above either involution, counting both orientations together, so
injectivity and the reverse transform give the stated interchange. The same
count is valid if the orthogonal partial orbit splits under \(SO\), by taking
the union over its orientations. In all cases the dimension changes by one.

Sort to \(P^pQ^r\) using unlike exchanges. With equal-color neighbors and an
outside partner, the affine-line exclusion is still valid, since the twisting
line descends. All pairs run between the blocks, so a fixed position before the
first block's paired run or after the second block's paired run would give a
forbidden ascent at the boundary. Partners within each run must decrease. Thus
again only the \(r+1\) involutions with \(k\) outer pairs can contribute.

For each \(k\), temporarily take the twisting word
\begin{equation}\label{pi:classical-sign-3}
P^k Q^{r-k} P^{p-k} Q^k .
\end{equation}
On it the reversal involution at \(F^0\) is allowed, and its orbit is closed,
being a component of the projective variety of self-dual flags. Sort
\eqref{pi:classical-sign-3} keeping the outer pairs fixed. In the middle the
word starts as \(Q^uP^{u+e}\), \(u=r-k,\ e=p-r\), with reversal matching. Move
the \(P\)'s left in their order. A central fixed \(P\), if present, crosses
only paired \(Q\)'s. Each other \(P\) first crosses the already released
\(Q\)'s while still paired, meets its own partner and becomes fixed, then
crosses only still paired \(Q\)'s. The rule above leaves precisely the desired
\(k\) pairs. When there are two orientations, sorting the two closed systems
thus exhausts the two enhancements for the sorted position. Only the closed system
through \(F^0\) had nonzero multiplicity at the fixed covector, namely one.
By \eqref{pi:classical-sign-1} this remains true on sorting and on undoing the
original alternating sort. This proves that exactly \(r+1\) genuine systems
contribute before further central selection, all with fiber a line.

It remains to check the lift of \(c\), since in even dimension the count alone
cannot identify its action. The second torus at \(F^0\) has weights
\(\lambda_i=b+1-2i\) on the graded lines. Follow the path \(t=\exp(\pi i u)\),
\(0\le u\le1\), in the torus of \(SO(T)\) through this grading and use its lift
starting at the identity. For line exponents \(\epsilon_i\in\{0,1\}\) take the
accompanying root scalar
\[
z_\epsilon=
\exp\left(\frac{\pi i}{2}\sum_i \epsilon_i\lambda_i\right).
\]
Its square is the action of the scalar matrix at the endpoint on the twisting
line at every flag. Together these data act over the identity on the flag
variety and commute with equivariance. On the closed system through \(F^0\)
this action is one by the lifted connected stabilizing path. For the original
word this is the actual action of \(c\). Indeed along the original path each
cumulative subspace at \(F^0\) is identified with its frame source by \(v\).
The determinant root thus has the prescribed endpoint after removing even
exponents with their line factors. On the full chart the endpoint is scalar, so
this computes the same lift everywhere.

Transporting the same scalar through an exchange intertwines its action, since
the off-diagonal line comparison commutes with the common scalar matrix. But
the new endpoint prescription differs by a minus sign, as the exponents differ
by one and the adjacent weights by two. This root sign acts negatively.
Therefore \(c\) in the original word acts by \((-1)^{o-d}\), since each
exchange changed the dimension by one starting at the closed orbit through
\(F^0\). There is no tangent correction on a scalar. \hfill\(\square\)

\subsubsection{Separating overlapping rectangles}\label{pi:classical-sign-s5}

We prove the sign on \emph{all classical groups} of the graded model. We give
the geometric calculation for several rectangles. We combine the two isometry
types and obtain the auxiliary spin system from the type A calculation.

By the two-trace reduction it remains to work with finite centralizer of the two triples
modulo center. On a symplectic or orthogonal standard space \(U\) this leaves
distinct, multiplicity-one rectangles of the same form type as \(U\). Indeed a
multiplicity of the opposite form type gives a symplectic multiplicity group,
and a repeated rectangle of the correct type gives a positive-rank orthogonal
group. Thus in the orthogonal case all half-grades are integral, and in the
symplectic case all are half-integral. In applying this reduction to classical
Levi groups one also uses type A. Connected central tori act trivially on the
leading finite systems. A one-dimensional orthogonal summand has zero lowering
space and trivial involution, even when retaining a scalar covering kernel.

We use two local rules for right filtered symbols, with the perverse shifts on
smooth inverse images understood. Under smooth inverse image the fiber at a
pulled-back covector is multiplied by the relative top cotangent line. Under
direct image by a smooth closed embedding one just restricts the covector to
the tangent of the source and takes the symbol fiber there. Indeed
locally the first operation tensors with the right constant top-form module.
The second adjoins polynomial normal derivatives with their order filtration by
the right transfer module, with no normal determinant. These rules follow from
\cite[\S27, p.~38, and \S30, Theorem 30.1, p.~41]{iiaSchnell} and are equivariant, including at a finite-order
symmetry. Thus the first line factor cancels from the normalized fiber whenever
all those smooth directions occur in the orbit tangent. Products of systems
give tensor products. In local bundle descriptions one may use a chart obtained
by exponentiating a stabilizing-element-invariant complement in the group Lie
algebra, or take the ratio of the two intrinsic determinant sequences.

\paragraph{Enlarging the second side.}

Choose \((a,b)\) with \(a+b\) maximal and \(b\ge a\), reversing the whole
diagram first if needed. Replace it by \((a,b+4)\), using a superscript \(+\)
for this enlargement. We show that the sign for all the systems of the enlarged
diagram implies the sign on the original diagram. Each particular simple \(I\)
with nonzero fiber will be tested by one larger simple.

Let \(M=(a+b+2)/2\) be the new top half-grade. The two highest second rows, of
second weights \(b+3,b+1\), span an isotropic space \(L\) of dimension \(2a\)
whose lowest half-grade is \((b-a)/2+1>0\). In Levi coordinates
\[
U^+=L\oplus U\oplus L^\vee .
\]
The remaining middle rows realize the old \(U\) as a graded space with the same
first triple. The new \(v^+\) is block diagonal, and \(x^+\) preserves \(L\)
and \(L^\perp\). Its projected middle operator gives the old second raising:
the internal successive coefficients are nonzero and the second weights are the
original ones. Rescale the weight vectors to normalize the coefficients. The
invariant form pairing opposite rows is then unique up to a common factor by
the adjacent skew-adjoint recurrence, so an overall rescaling gives an
isometry. Transport the entire old system with this isometry, including
orientation if necessary. On \(L\) the projected operators give \((a,2)\) with
the second grading shifted by the scalar \(b+2\).

Let \(F\) be the flag of graded subspaces of the dimensions of \(L\), the
homogeneous space of the enlarged grading group for its stabilizer of \(L\).
This is a product of Grassmannians since only positive grades are occupied. Use
the incidence
\begin{equation}\label{pi:classical-sign-4}
\{(L',y):L'\in F,\ y L'\subset L'\}
\longrightarrow V^+ .
\end{equation}
It is a vector bundle over \(F\), with fiber at \(L\) the direct sum
\(V_L\oplus V\oplus N\) of the general linear lowering space, the old one and
the degree \(-2\) radical of the isometry parabolic preserving \(L\). Its
projection to the two Levi parts is equivariant through the Levi. Near \(v^+\),
\eqref{pi:classical-sign-4} is a closed embedding. In fact the spaces at grades
\(M,M-1\) belong entirely to \(L\) and generate it by the lowering operator,
since the old top grades are at most \(M-2\). Take the invariant open set where
the spans of their successive images in each grade have rank at least the
required dimension. Within it impose the opposite closed rank bounds. The
resulting matrices of constant rank give subbundles, stable under \(y\) by
construction and in the fixed Grassmannians. This inverts the incidence in
families: any \(L'\) on it must contain the spans, hence agree with them. This
also handles \(a=1\).

All \(N\)-directions occur in the orbit tangent at \(v^+\). Indeed the
transpose kernel for bracketing the degree-zero radical with \(v^+\) consists
under trace pairing of degree \(+2\) elements of the opposite radical commuting
with \(v^+\). Such an element maps \(L\) into \(U+L^\vee\) and vanishes on the
two generating spaces because their target grades would be \(M+1,M\). It
vanishes on \(L\) by commutation, hence everywhere by the opposite block shape
and skew adjointness. This proves surjectivity. The tangent also contains all
flag directions modulo the fiber, and its remaining Levi images are exactly the
two Levi orbit tangents. Hence
\begin{equation}\label{pi:classical-sign-5}
d^+=\dim F+\dim N+d_L+d .
\end{equation}
The covector \(x^+\) annihilates the flag directions by commutation and the
\(N\)-directions by preservation of \(L\). The Levi covectors are the projected
operators above, up to a nonzero trace factor on the linear block which is
harmless by cotangent scaling.

On the linear block choose a simple perverse sheaf \(I_L\) with one-dimensional normalized
fiber and the required sign. In the isometry cases without spin twist take the trivial
system on the orbit of \(v_L\) and its intermediate extension. In the genuine
case the spin preimage on the Levi uses the double cover by the square root of
the total frame determinant on \(L\) together with the old spin group,
identifying the two central kernel signs. This follows by the same rotation in
one hyperbolic plane as above. We need a genuine system on the linear block. By
type A (\S\ref{pi:classical-sign-s2}) with \(l=2\) such a system with nonzero
one-dimensional fiber exists since the second side is two. If \(a=1\), the two
one-dimensional grades give one arrow with \(v_L=0\). Use the nontrivial
square-root system on the nonzero arrow, with conormal multiplicity one at zero
by the punctured-disc calculation. The involution sign follows from the
single-triple calculation. In all cases the scalar shift by \(b+2\) lifts along
the connected scalars since \(\dim L=2a\). It acts trivially on systems and
orbit tangents. Thus the actual second endpoint on \(L\) acts by
\((-1)^{o(I_L)-d_L}\). A choice just of the system on \(v_L\) would fail in the
genuine case for odd \(a\).

Take the external product \(I_L\boxtimes I\), which descends under the kernel
identification in the spin case. Pull back with smooth shift along \(N\), then
form the equivariant bundle over \(F\) with its smooth shift. Locally it is a
middle extension from a smooth dense locus with irreducible system: the product
system is irreducible already on a flag fiber, where one may take a section of
the affine bundle. The support contains the reference point. Restrict to the
open of \eqref{pi:classical-sign-4}, push along its closed embedding there and
extend by intermediate extension to the whole space. The result \(I^+\) is
therefore simple. The dimension of its support is \(\dim F+\dim
N+o(I_L)+o(I)\). By \eqref{pi:classical-sign-5} and the two symbol rules,
\begin{equation}\label{pi:classical-sign-6}
\begin{aligned}
o(I^+)-d^+&=o(I)-d+o(I_L)-d_L,\\
E_{I^+}&=E_{I_L}\otimes E_I
\quad\text{for the second involution}.
\end{aligned}
\end{equation}
Indeed the smooth determinant cancels by the orbit tangent calculation. The
lifted cocharacter path restricts to the product of the indicated lifts on
\(L,U\) by uniqueness starting at the identity. There is no independent spin
sign to choose. The nonzero auxiliary line now proves the enlargement
implication. \hfill\(\square\)

\paragraph{Recovering a long summand.}

Suppose now the chosen rectangle has first side \(B\) so large compared with
its second side \(a\) that the plateau contains a positive half-grade \(r\)
strictly above all other top grades. Use \(s=0\) in the orthogonal case and
\(s=1/2\) in the symplectic case, with \(r\) in the same congruence class. The
plateau condition is \(r\le(B-a)/2\). On a graded lowering operator \(y\)
impose the open condition that
\[
y^{r-s}:U_r\to U_s
\]
be injective with nondegenerate image \(T_s\). At zero use the given form, at
\(1/2\) the symmetric form defined by the middle arrow of \(y\). This condition
holds at the reference point by the long string decomposition. Even if that
last symmetric form is degenerate on the entire space, \(U_s=T_s\oplus
T_s^\perp\). Define
\[
T_j=y^{r-j}U_r,\qquad
T'_j=(y^{j-s}|_{U_j})^{-1}T_s^\perp
\quad(s\le j\le r).
\]
Above \(r\) keep only the long summand and in negative grades use the dual
splittings. Since \(T_j\) maps isomorphically to \(T_s\) these are
complementary spaces. The arrows preserve the decomposition by construction,
including the middle arrow by orthogonality and the negative arrows by skew
adjointness. Conversely the splittings are recovered by these very formulas
from every pair of block operators in this open condition, since the long
dimension on the plateau is constant and the other block is absent at \(r\).

Consequently this invariant open is a homogeneous bundle of products of the two
lowering spaces with just the indicated open restriction. The grading group
acts transitively on the decompositions by basis changes at positive grades
and, in the orthogonal case, isometries of the middle decomposition with
determinant adjusted in one nonzero summand. On a fixed fiber pass to the
product of the connected grading groups, retaining the shared scalar kernel in
the spin case. A simple perverse sheaf restricts, after removing the smooth base, to a sum of
external products of simple perverse sheaves on the two open factors. Indeed the stabilizer of
the splitting differs from those groups by at most finite components and the
common central identification. On the homogeneous leading locus restrict the
finite systems and then use the local product description of middle extension.
Each support has dimension the old dimension less the dimension of the base.
The reference orbit loses the same amount. Extend outside these opens by middle
extension when testing the factor theorem. The raising covector is block
diagonal, kills the base directions and the second endpoint is the product of
the two lifted endpoints. By the smooth determinant cancellation the normalized
fiber is the sum of those products of normalized fibers. A genuine system gives
genuine actions of both scalar kernels whenever these are present. Thus the
sign follows from the signs on the single rectangle and the remaining diagram.

Induct on the number of distinct rectangles in the finite-centralizer case.
Choose a maximal sum and put the longer side second as above. Finitely many
enlargements by four make that side as long as needed for separation after
reversing the whole diagram. Apply the single-rectangle result and the
hypothesis for fewer rectangles, reverse back and then apply
\eqref{pi:classical-sign-6} at each previous size. The enlargement steps
require no induction hypothesis in a larger dimension. This proves the sign for
the finite-centralizer diagrams, and the torus argument of \S\ref{pi:arthur-sign-s5} gives the result for all classical factors, their
products and central refinements. \hfill\(\square\)
\space

\section{Characters of local arithmetic kernels}\label{pi:characters}

For every element \(s\) of finite order in the centralizer of \(\psi\), with
its fixed lift to a cover when one is needed, we write the trace of
\(\delta_\psi s\) on the local arithmetic kernel, where \(\delta_\psi\) is
the relative sign, as an integral linear combination of the virtual
characters \(X(y,s)\) of \eqref{pi:marked-characters-4}
(\S\ref{pi:marked-characters}). In the basis of standard modules the
coefficients also involve the traces of \(s\) on enhancements, so they need
not be integers. To recover the trace of \(s\) itself, one first expands in
irreducible representations and then multiplies the coefficient of \(\pi_i\)
by its relative sign \(\delta_i\). In the cases of
Theorem~\ref{pi:arthur-sign-result1} the operator \(\delta_\psi\) is
\(h_A(-1)\). We then show that on the quasi-split form, in weight zero, the
Aubert involution is the transpose of the Fourier transform of perverse
sheaves on the chart, up to a sign and a determinant twist
(\S\ref{pi:interchange}), and we compare the joint fibers under the exchange
of the Deligne and the Arthur triple on every inner form and rigid inner
twist (\S\ref{pi:exchange}).
\subsection{The character at an element of finite order}\label{pi:marked-characters}

For an element \(s\) of finite order in the centralizer of \(\psi\), we
express the trace of \(\delta_\psi s\) on the local arithmetic kernel as an
integral combination of the virtual characters \(X(y,s)\) of
\eqref{pi:marked-characters-4}, which are explicit combinations of standard
modules (Theorem~\ref{pi:marked-characters-result1}). The coefficients
\(u_s(Y)\) of the virtual characters are the signed Euler expressions
\eqref{pi:marked-characters-3} on the fixed slice. They are determined by the
two triangular conditions \eqref{pi:marked-characters-2} in the connected
fixed algebra, whereas the virtual characters still use the full actions on
the enhancements. Conversely, signed trace identities at all elements \(s\)
determine the actions on the dual joint fibers
(Proposition~\ref{pi:label-recovery}).

\subsubsection{Two norm bounds}\label{pi:marked-characters-s1}

Use \(h=h_D-h_A,\ z=h/2,\ v=e_D,\ x=e_A\) as in
\S\ref{pi:arthur-fibre-s1}. Let \(s\) be a finite-order representative in the lifted centralizer of \(\psi\). Take the Lie algebra \(\mathfrak h\) fixed by the
bounded Weil part and the projection of \(s\). It is reductive since one takes
compact fixed points after compatible compact realization (equivalently the
connected centralizer of the reductive closure). Both triples lie there. Its
graded data are
\[
E=\mathfrak h_2=V^s,\qquad E^*=\mathfrak h_{-2}=(V^\vee)^s,\qquad
L=Z_H(h)^\circ,\quad C=Lv,\quad C'=Lx
\]
for the connected fixed group \(H\). Here \({\rm Lie}(L)=\mathfrak h_0\). There
are finitely many \(L\)-orbits on both sides by graded completion. The
connected lift of \(L\) centralizes \(s\), since the commutator takes
values in a finite kernel.

For \(Y=Ly\) on either side take a graded completion with Dynkin element
\(h_y\), so that \(y\) raises for its own triple. Use an invariant positive
form on real Cartan directions, for instance the adjoint trace on each simple
summand with positive constants, extended orthogonally to the center. Set
\[
n(Y)=\|h_y/2\|^2
=\|z\|^2-\|\,\varepsilon z-h_y/2\,\|^2,
\qquad \varepsilon=+1\text{ on }E,\quad -1\text{ on }E^* .
\]
The remaining direction centralizes the triple, so is orthogonal to its derived
Lie algebra. This is the usual residual real exponent in that direction. We
need
\begin{equation}\label{pi:marked-characters-1}
\begin{aligned}
Y\subsetneq\overline{Y_1},\quad Y\ne Y_1
&\ \Longrightarrow\ n(Y)<n(Y_1),\\
y\in E,\quad w\in E^*,\quad [y,w]=0
&\ \Longrightarrow\ n(Ly)+n(Lw)\le\|z\|^2 .
\end{aligned}
\end{equation}
For \(v,x\) there is equality by orthogonality of the two commuting triples.
Compare \cite[Theorem 1.1 and \S\S6.3--6.6]{piCOk}. We give a proof of
precisely the bounds needed here just using filtrations.

In the adjoint representation on any simple ideal, an \(\mathfrak{sl}_2\)
string of length \(m\) contributes \((m^3-m)/12\) to \(n\) with unit trace
normalization. Equivalently sum \(\tfrac12 j\,\operatorname{rk}({\rm
ad}\,y)^j\) over \(j\ge1\), by summing \(j(m-j)\) up to \(m-1\). These ranks
are sums of ranks on the individual grades, each nonincreasing
under specialization. Already for \(j=1\) the rank on
\(\mathfrak h_0\) is \(\dim Ly\), strictly decreasing on the
boundary. Thus some simple ideal gives a strict decrease and
none gives an increase, as in \eqref{pi:polar-support-2}.
This proves the first assertion in either grading.

For the second, put \(r=h_y-h\). The element \(w\) belongs to the kernel of the
raising operator \(y\) and has \(h\)-weight \(-2\). Its \(h_y\)-components are
highest vectors of nonnegative weight, so all its \(r\)-weights are at least
two. Consequently \(N={\rm ad}\,w\) raises the decreasing \(r\)-filtration by
at least two. On the other hand for its own Dynkin element \(h_w\), \(N^j\)
induces an isomorphism between the graded pieces of weights \(-j,j\) of the
decreasing \(h_w\)-filtration, for each \(j>0\).

Simultaneously split these two filtrations as vector space flags, by taking
successive complements in their intersections. No commutation of their grading
operators is required. Write \((a_i,b_i)\) for the resulting weights of
\(r,h_w\), respectively. The isomorphism from \(-j\) to \(j\) takes the induced
first filtration at level \(t\) into the level \(t+2j\). Hence if the two
\(a_i\)-lists are ordered within these pieces, each entry in the target exceeds
the corresponding source entry by at least \(2j\), by comparing filtered
dimensions. Multiplying the sum of these inequalities by \(j\) and adding gives
\[
\sum_i a_i b_i\ \ge\ \sum_i b_i^2 .
\]
Cauchy--Schwarz gives \(\sum_i a_i^2\ge\sum_i b_i^2\), including the zero case.
Applying this on each simple ideal gives \(\|r\|^2\ge\|h_w\|^2\). Subtracting
the orthogonal first-triple part of \(h\) proves
\eqref{pi:marked-characters-1}.

\subsubsection{The coefficients}\label{pi:marked-characters-s2}

On either side use the free lattice of evaluations \(b_Y\) on orbit-constant
functions. Define \(T\) on the first lattice by
\[
Tb_Y=(-1)^{\dim E}\sum_Z
\chi_c\{\xi\in Z:{\rm Re}\langle y,\xi\rangle\le0\}\, b'_Z ,
\qquad y\in Y.
\]
The entry without the sign equals \({\bf1}_Z(0)-\chi_c(Z\cap\{\langle
y,-\rangle=1\})\) by scaling, since the punctured closed half-plane has compact
Euler value \(-1\). The system
\begin{equation}\label{pi:marked-characters-2}
\begin{aligned}
u_s-b_C&\in {\rm span}\{b_Y:n(Y)>n(C)\},\\
Tu_s&\in {\rm span}\{b'_Z:n(Z)\ge n(C')\}
\end{aligned}
\end{equation}
has a unique solution, integral even when solved over \(\mathbb C\). With \(W\)
the slice in the trace theorem (\S\ref{pi:arthur-sign-s1}), its coefficients
are
\begin{equation}\label{pi:marked-characters-3}
u_s(Y)={\bf1}_Y(v)-
\chi_c\{w\in W^s:\langle w,x\rangle=1,\ v+w\in Y\}.
\end{equation}
In particular only \(Y\) with \(C\subset\overline Y\) enter, with coefficient
one at \(C\).

For the proof use the signed conormal functionals \(m_Y\) on constructible
Euler functions. With the convention here take the characteristic-cycle
coefficient of the conormal to \(Y\) times \((-1)^{\dim Y}\), so an unshifted
unit at its own smooth stratum gives one. These functionals form an integral
basis, with \(m_Y-b_Y\) supported strictly above \(Y\) in closure order.
Fourier transpose takes \(m_Y\) to \(\pm m'_{pY}\) where \(p\) pairs dense
orbits of the same conormal component under cotangent rotation. This is
\cite[Proposition 7.1 and Corollary 7.2]{piCOk}, specifically local index
triangularity and rotation (3.12). The hypotheses concern the conic orbits of
the connected complex grading only. One can use the split group with dual \(H\)
and the trivial bounded part for these geometric statements. Perverse Fourier
on the opposite space gives the half-space matrix above on transposing stalk
evaluation. Antipodal signs do not change the orbits. The conormal bijection
uses the commuting equation: the union of conormals is the zero moment variety,
the same in both orders. The pair \((v,x)\) is open in the component on both sides
by the moment calculation (\S\ref{pi:arthur-fibre}) in \(\mathfrak h\). Thus
\(pC=C'\).

Now \(m_C\) meets both bounds by \eqref{pi:marked-characters-1}. A difference
of solutions is a combination of \(m_Y\) with \(n(Y)>n(C)\) by triangularity.
Its transform has only primed conormal terms of norm strictly below \(n(C')\)
by \eqref{pi:marked-characters-1}, impossible by the second requirement and
primed triangularity unless the difference is zero. Finally the normalized
Morse functional of \(C\) is exactly \eqref{pi:marked-characters-3} by the
global compact trace formula \eqref{pi:arthur-sign-1} at the identity in this
fixed Lie algebra. Indeed on a perverse simple the Morse dimension is the
characteristic-cycle multiplicity by the right symbol calculation
(\S\ref{pi:arthur-fibre-s2}). Removing its orbit shift contributes the sign in
that formula. These unshifted Euler functions already span by taking the
trivial systems in closure order. This proves \eqref{pi:marked-characters-3}.
The proof also gives the unique projected solution if compatible finite
symmetries fuse orbits and preserve the metric: they permute the two triangular
bases and the conormal bijection, and the half-space entries add on unions.
Such projection before inserting \(s\) is allowed only if the virtual characters \(X(y,s)\) of \S\ref{pi:ordinary-stalks-s2}
agree on the fused parts.

\subsubsection{The character identity}\label{pi:ordinary-stalks-s2}

For a fixed form write $\alpha_i$ for the enhancement of $\pi_i$,
$O_i$ for its orbit and $H_{i,y}$ for the even stalk
in \eqref{pi:ordinary-stalks-1} with the auxiliary character
removed. The element $s$ acts at $y\in V^s$ through the full
stabilizer, using its lift on the band. Evaluation at $s^{-1}$ in \eqref{pi:ordinary-stalks-1} gives a virtual character
\begin{equation}\label{pi:marked-characters-4}
 X(y,s)=\sum_i\tr(s^{-1}\mid H_{i,y})[\pi_i]
       =\sum_{\gamma:O_\gamma=Ky}
               \tr(s\mid\alpha_\gamma)[\Delta_\gamma].
\end{equation}
We use the positive standard with head $\pi_\gamma$. The second
equality uses the dual on the local system, so it holds also for
non-self-dual enhancements. The unipotent radical of the
stabilizer contributes nothing. Either description is constant
on the connected fixed orbit $Y=Ly$.

\begin{theorem}\label{pi:marked-characters-result1}
Write $\delta_\psi$ for the operator on the local arithmetic
kernel given on the summand of $\pi_i$ by the relative sign
$\delta_i=(-1)^{\dim O_i-\dim Kv}$. On any inner form or rigid inner twist
$x_0$ we have in smooth classes and on characters
\begin{equation}\label{pi:marked}
 \boxed{\quad \tr(\delta_\psi s\mid\cK_{\psi,x_0})
 =\sum_Y u_s(Y)\!
   \sum_{\gamma:O_\gamma=K y_Y}
             \tr(s\mid\alpha_\gamma)[\Delta_\gamma] .\quad}
\end{equation}
In the cases of Theorem~\ref{pi:arthur-sign-result1} the
insertion on the left is $cs$, with $c=h_A(-1)$.
\end{theorem}
\begin{proof}
Apply \eqref{pi:arthur-sign-1} at $s^{-1}$. Its fixed
slice and level are those of \eqref{pi:marked-characters-3}.
The integrand uses the trace of the ambient intersection
complex on the fixed locus. On an inner form undo the common
auxiliary character in both the stalk and the symbol. On a
rigid inner twist the systems on the entire inverse image of $K$
already use the dual rigid enhancements by \eqref{pi:rigid-weights-2}.
The same lift of $s$ acts on all the stalks and on the symbol.
This gives
$\sum_Y u_s(Y)\tr(s^{-1}\mid H_{i,y_Y})
=\delta_i\tr(s\mid E_i^\vee)$. Thus before changing basis
\begin{equation}\label{pi:marked-characters-5}
 \sum_Y u_s(Y) X(y_Y,s)
     =\sum_i \delta_i\tr(s\mid E_i^\vee)[\pi_i] .
\end{equation}
At this stage one can compute the row separately on the ideals
of the fixed Lie algebra. Indeed the orbit indicators on a
product are exterior products and the conormal multiplicity
factors by the product formula for normal Morse data. Equivalently
the tensor product satisfies both triangular conditions in
\eqref{pi:marked-characters-2}, since the norms add.
Finally substitute the second expression of
\eqref{pi:marked-characters-4}. The last assertion is
\eqref{pi:sign}.
\end{proof}

In every type, to recover the trace at any prescribed
element, including $cs$, use that element itself as $s$,
expand the standards in irreducible representations and multiply the $i$-th
coefficient by $\delta_i$. The order of these operations
matters when a standard has several constituents.
Every component has a finite-order representative by taking
torsion in a diagonalizable closure of a semisimple representative.
The fixed central weight accounts for the connected part of the
quotient by Lemma~\ref{pi:weight}. Thus these tests determine
the entire local arithmetic kernel, by character independence on the
finite cover and linear independence of the classes of irreducible representations.
The distribution version also determines those classes. Take
invariants by a common small compact open and use the distinct
matrix factors of the Hecke algebra image on the finite list.

The following criterion turns such signed trace identities into
isomorphisms of the actions on the dual joint fibers; it is used for the
split classical groups in \S\ref{pi:classical-arthur}.

\begin{proposition}[Recovering an action from signed traces]\label{pi:label-recovery}
Let \(A\) be a finite group acting on the multiplicity spaces, with a
central element \(c\) of order dividing two, and keep any prescribed
central character on the cover. Let \(\pi_i\) be pairwise inequivalent
irreducible representations, indexed by the union of the two finite supports
below. Put \(V_i=E_i^\vee\), and let \(W_i\) be a second family of
finite-dimensional \(A\)-modules with the prescribed central character; in
both families the missing terms are zero. Suppose that the restrictions of
the characters \(\Theta_{\pi_i}\) to a space of test functions are linearly
independent, and that on this space, for every \(s\in A\),
\begin{equation}\label{pi:label-traces}
 \sum_i\tr(cs\mid W_i)\Theta_{\pi_i}
   =\sum_i\delta_i\tr(s\mid V_i)\Theta_{\pi_i}.
\end{equation}
Then \(W_i\simeq V_i\) as \(A\)-modules for every \(i\), and \(c\) acts by
\(\delta_i\) on every nonzero \(V_i\). The same conclusion holds for the
restrictions to a subgroup of \(A\) containing \(c\) if only its elements are
tested. If the test functions are invariant under an outer automorphism, the
signs \(\delta_i\) are constant on its orbits, and only the sums of the
characters over the orbits have linearly independent restrictions, the
conclusion holds for the sum of the modules over each orbit.
\end{proposition}
\begin{proof}
Linear independence of the restricted characters gives
\(\tr(cs\mid W_i)=\delta_i\tr(s\mid V_i)\) for every \(i\) and every
\(s\in A\). For an irreducible representation \(\tau\) of \(A\) let
\(\omega_\tau(c)=\pm1\) be the scalar by which \(c\) acts on \(\tau\). Then
\(\tr(cs\mid W_i)=\sum_\tau\omega_\tau(c)[W_i:\tau]\tr(s\mid\tau)\), and
orthogonality of the characters of \(A\) gives
\[
 \omega_\tau(c)[W_i:\tau]=\delta_i[V_i:\tau].
\]
Both multiplicities are nonnegative, so either both vanish, or they are
equal and \(\omega_\tau(c)=\delta_i\). This proves the assertion, and the
same argument applies to a subgroup containing \(c\). On test functions
invariant under an outer automorphism, exchanged characters take the same
value. Grouping the terms of \eqref{pi:label-traces} by orbits, linear
independence of the restricted orbit sums gives the same identities for the
direct sums of the modules over each orbit, and the argument applies to
them.
\end{proof}

To apply this criterion one first removes the same Kottwitz sign from both
sides and uses the same transfer factors, lifts and measures in both
expansions; formula \eqref{pi:marked-characters-5} supplies the expansion on
the geometric side. The identity is needed at every \(s\in A\): a single
stable trace tests only one element of the group.
\space
\subsection{The Aubert involution and the Fourier transform}\label{pi:interchange}

On the quasi-split form, in weight zero, the Aubert involution of the
Grothendieck group is the transpose of the Fourier transform of equivariant
perverse sheaves on the chart, up to an explicit sign and determinant
(Theorem~\ref{pi:aubert}). For a single triple this exchanges the regular
kernel of \((r,\gamma)\) with the local arithmetic kernel of \((r,1,\gamma)\)
(Corollary~\ref{pi:aubert-single}). Working with individual stalks, we can
compare operators modulo all properly induced characters; no uniqueness
theorem for a stable line in an elliptic quotient is needed.

Write $R(G)$ for the complexified finite-length Grothendieck group, with
irreducibles orthonormal. Use normalized functors and the sign convention
\[
 {\mathsf A}_G=\sum_{P=MU\ {\rm standard}}(-1)^{\dim A_M}i_P r_P ,
\]
where $A_M$ is the split center. For a semisimple parameter $\theta$ use $K,V$ as in
\S\ref{pi:pair}. Write $n=\dim V$, $\mathfrak k=\Lie K$ and
$\delta_K=\det(\Ad|_{\mathfrak k})$. Choose a maximal compact subgroup
meeting every component of $K$ and an invariant Hermitian identification
$\iota:V\longrightarrow V^\vee$, antilinear on vectors. Pullback is linear on
coefficients. Use perverse Fourier--Sato transform $\cF$ with the closed
nonpositive half-space convention of \S\ref{pi:arthur-sign-s2}.

\begin{theorem}\label{pi:aubert}
Use $I_i={\rm IC}(\overline{O_i},\alpha_i^\vee)$ with the enhancement $\alpha_i$ of $\pi_i$, and identify functionals on the perverse Grothendieck group
of weight zero with characters on this semisimple parameter by
\[
       \ell\longmapsto\sum_i(-1)^{\dim O_i}\ell(I_i)[\pi_i].
\]
Then $\mathsf A_G$ preserves the semisimple parameter and is the transpose, under this
identification, of
\[
              (-1)^{n+\dim K}\,\delta_K\otimes\iota^*\cF.
\]
\end{theorem}

\begin{proof}
Denote the proposed transpose by $B$, taking the direct sum over all
semisimple parameters. It is an isometry. Indeed Fourier is a perverse equivalence
on the equivariant systems here, and $\iota$ transports the group by
compact conjugation, preserving the orbit stratifications. For a real
grading one can choose a rational point on the same face of the finitely
many root equalities and inequalities defining degrees zero and one,
and clear denominators. Thus the grading supplies the necessary dilations.
The component determinant is trivial on the fixed center and compact
conjugation preserves weight zero. The choices have no effect on classes.
Compact forms are conjugate, and positive invariant metrics differ by
a positive equivariant map joined to the identity through such maps.
These preserve the orbits since a connected group of equivariant
automorphisms acts trivially on the finite set of orbits. Equivariant
systems are transported with the same stabilizer action along the path.

Consider the virtual character $X(v,s)$ of \eqref{pi:marked-characters-4},
for $s\in K_v$ of finite order. By \eqref{pi:ordinary-stalks-1} it is the
functional of alternating stalk trace at $s^{-1}$ in the displayed
identification. These virtual characters span. Every component has a finite-order
representative, by taking a semisimple part and then torsion in its
diagonalizable closure. Use character independence on the component
groups, inversion and the standard basis.

In a Levi placement containing the semisimple parameter and $s$, with $v$
in the corresponding space $V_M\subset V$ of the Levi, we have
\begin{equation}\label{pi:aubert-induction}
                   i_M^G X_M(v,s)=X_G(v,s).
\end{equation}
Indeed take a graded completion in the fixed Levi, then sum the restriction
multiplicities of \eqref{pi:standard-order-3} against the traces at $s$.
No weight is omitted. By the fixed-center calculation in
Lemma~\ref{pi:weight},
\[
 Z(\widehat M)^{W_F}
 =Z(\widehat G)^{W_F}\big(Z(\widehat M)^{W_F}\big)^\circ .
\]
Thus every restricted enhancement has
weight zero on the full fixed center, since the connected part belongs
to the identity component of the stabilizer.

Conjugate $s$ into the compact subgroup, transporting $v$ with it. Put
$E=V^s$ and $L=Z_K(s)^\circ$. On these virtual characters the formula for $B$ is
\begin{equation}\label{pi:aubert-column}
 B X(v,s)=(-1)^{\dim L}
 \int_{\{y\in E:\ {\rm Re}\langle y,\iota(v)\rangle\le0\}}
                              X(y,s)\,d\chi_c .
\end{equation}
Indeed compactly supported alternating trace localizes on fixed points
by subdivision into fixed and cyclically permuted cells. The shift cancels
$(-1)^n$, and inverse eigenvalues pair on $\mathfrak k$, giving
$(-1)^{\dim K}\delta_K(s^{-1})=(-1)^{\dim L}$. The integrand is constant
on the finitely many $L$-orbits, by graded completion in the connected
centralizer of the bounded Weil part and $s$.

For a Levi placement choose a defining cocharacter commuting with
$\theta,s,v$. Its circle and $s$ can be made compact simultaneously.
Euler integration in \eqref{pi:aubert-column} localizes to the fixed space
of this circle. Indeed on the complement all circle orbits have Euler
characteristic zero, and one can stratify by orbit type. The centralizer of
the circle in $L$ has the same rank as $L$, hence the same dimension modulo
two. Restriction gives the Levi metric. By \eqref{pi:aubert-induction},
$B$ commutes with induction.

Let $U$ be the span of all properly induced characters. We show that
$B$ acts by $(-1)^{\dim A_G}$ modulo $U$. If $L_v$ contains a cocharacter
noncentral in $\widehat G$, its centralizer defines a proper Levi placement.
Indeed its parabolic is preserved by the whole semisimple parameter, and after
conjugating the pair to standard position the semisimple parameter lies in the standard
$L$-Levi. The quasi-split form realizes this placement. Both $X(v,s)$ and its transform belong to $U$.

Otherwise complete $v$ in the fixed graded algebra. The real exponent left
after removing half of the Dynkin grading commutes with the triple and with
$s$. It is central in $\widehat G$, since a noncentral real direction in
the stabilizer torus would give a noncentral rational one. Hence $Lv$ is
open in $E$ by the string decomposition. Its stabilizer is reductive. In
fact weight-zero elements killed by raising lie in trivial strings, so the
stabilizer Lie algebra is the centralizer of the triple in the fixed
algebra. Its connected group is exactly the connected Weil-fixed ambient
center, since any larger reductive group containing it has a noncentral
cocharacter. Consequently
\[
                      \dim L-\dim E=\dim A_G .
\]

Compute the coefficient of the open orbit first on the free lattice of
orbit evaluations on $E$, before substituting the virtual characters $X(v,s)$. The integral
in \eqref{pi:aubert-column} with sign $(-1)^{\dim E}$ is the transpose
of normalized Fourier on orbit Euler functions. It is an integral
isomorphism by Fourier inversion. Orbit indicators are Euler functions
of extensions by zero. Every nonopen orbit has a noncentral stabilizer
cocharacter by the preceding exponent argument. Its fixed space misses
the open orbit, whose stabilizers have only central cocharacters.
Circle localization therefore preserves the span of nonopen evaluations
for this transform and its inverse. Here one may move the point within
its $L$-orbit to make the circle compact. The open coefficient is a unit.

It is positive. The open orbit is affine by reductivity of its stabilizer,
so extension by zero of the constant sheaf shifted by $\dim E$ along
this affine open immersion is perverse. Normalized Fourier takes it to
a perverse sheaf whose open restriction is a local system shifted by
$\dim E$, possibly zero. Pairing with the open evaluation therefore
identifies the unit with a rank, as in \cite[Lemma 9.5]{piCOk}. Restoring
the sign in \eqref{pi:aubert-column} gives
$(-1)^{\dim L+\dim E}=(-1)^{\dim A_G}$. The other evaluations map into
$U$, proving the assertion even in the presence of relations among the
virtual characters \(X(v,s)\).

Finally $\mathsf A$ is a signed permutation of irreducible representations by
\cite[Theorem 3.3 and Corollary 3.4]{iitBBK}. Recall why our sign makes it
commute with induction. In the geometric lemma for induction from the
simple subset $I$, fix a shortest right coset representative $w$ modulo
$W_I$ in the relative Weyl group. The allowable left subsets $I'$ are
all subsets of the simple left ascents of $w$. The Jacquet subset in $I$
is $\{\alpha\in I:w\alpha\in I'\}$, using indivisible roots. After
inducing back only this subset matters, by conjugacy and independence
of the parabolic on characters. Alternation cancels unless every left
ascent belongs to $wI$. Then $w=w_0w_{0,I}$. Indeed every simple root
pulls back either to a simple root of $I$ or to a negative root outside
its span, so $w$ makes every positive root outside the Levi negative.
For the surviving representative the subsets of $I$ occur once with
sign $(-1)^{\dim A_{\varnothing}-|I'|}$, as required.

Induct on semisimple rank, starting with the whole-group sign for a torus.
By commutation and induction $\mathsf A=B$ on $U$ and both carry $U$
onto $U$. By the alternating sum and the preceding calculation,
$(\mathsf A-B)u\in U$ for every $u$. Its inner product with
$\mathsf A w=Bw$ is zero for all $w\in U$ by the two isometries.
Positive definiteness finishes the proof.
\end{proof}

\begin{corollary}\label{pi:aubert-single}
Let $r$ be bounded and $\gamma$ a single commuting triple. Write
$v=e_\gamma$, $\theta=r h_\gamma(\abs{\cdot}^{1/2})$, and let $s$ be an element of finite order in the centralizer of $(r,\gamma)$. For the local Arthur parameter $\psi'=(r,1,\gamma)$
write $c=h_\gamma(-1)$. Then on the quasi-split form
\[
  \mathsf A_G X(v,s)
   =(-1)^{\dim Z_K(s)}\tr(cs\mid\cK_{\psi',1}).
\]
Here the index \(1\) in \(\cK_{\psi',1}\) denotes the trivial basic class,
of additive weight \(0\) as in Proposition~\ref{pi:spherical-prop}.
In particular the underlying permutation of the Aubert involution carries the
support of the regular kernel of \((r,\gamma)\) onto the support of
\(\cK_{\psi',1}\), preserving the multiplicities at the identity, which are
positive.
\end{corollary}

\begin{proof}
Conjugate the exchanged triple by its Weyl element so that the semisimple parameter
is again $\theta$ and the pair of nilpotents is $(0,f_\gamma)$, up to a sign
removable by the grading torus. Choose a compact form containing the
bounded symmetries and the compact triple. With the Hermitian form from
compact conjugation and the invariant pairing we have $\iota(v)=f_\gamma$.
In \eqref{pi:aubert-column} the zero fiber of the linear form contributes
$X(0,s)$ by dilation. Over the punctured closed half-plane the integral
is minus the integral over the fiber at one, since the base has compact
Euler characteristic $-1$ and the grading acts transitively on nonzero
values. This is precisely \eqref{pi:marked-characters-3} with first
triple trivial. Apply \eqref{pi:marked}. On the side of $(r,\gamma)$ the orbit of $v$ is
open, so the standard modules are irreducible by \eqref{pi:standard-order-1} and
\eqref{pi:standard-order-2}. On the other side $c$ is scalar on each
coefficient by \S\ref{pi:arthur-sign-s8}. Taking absolute coefficients
at $s=1$ gives the last assertion.
\end{proof}

\begin{example}[The subregular triple in the cubic comparison]\label{pi:fold-sign}
Take split $G_2$ and the split group of type $D_4$ with the eight-dimensional
orthogonal model, in weight zero. The calculation is unchanged by a
central isogeny when the data lift. Embed $G_2$ in the eight by adding a
fixed line to its seven. For the subregular triple the seven, with its
commuting $S_3$, is $\delta+P[3]$, where $\delta$ is sign, $P$ is the
two-dimensional standard and $[j]$ denotes the $j$-dimensional triple
representation. To see this take the principal triple in the long-root
$\SL_3$. The seven restricts to $1+3+3^\vee$ and the adjoint to
$\mathfrak{sl}_3+3+3^\vee$ by the root weights. The latter has strings
$[5]+3[3]$, giving nilpotent centralizer dimension four. The center of
$\SL_3$ acts by the two nontrivial cubic characters on the two threes.
The element of the normalizer inducing inverse transpose exchanges them
and centralizes the principal orthogonal three. Indeed choose the pinned
diagram involution on $\SL_3$ up to inner conjugacy. The square of its
representative lies in the center of $\SL_3$ and is fixed under inversion,
hence is one. Determinant one on the seven forces the remaining sign.

Let $\Gamma$ be the image of the bounded Weil part in this $S_3$. Before
taking $\Gamma$-invariants, the weight-zero Lie algebra of the eight is
$\End(P)\oplus\bigwedge^2(1+\delta+P)$, by the weights $2,0,-2$.
To obtain the answer for $G_2$ subtract two copies of $\delta+P$, since
$\mathfrak{so}_8$ restricts to $\mathfrak g_2$ plus two sevens
($\bigwedge^2 7=14+7$ by the cross product). Thus at $s=1$
\[
 \begin{array}{c|rrrr}
 \Gamma &1&C_2&C_3&S_3\\ \hline
 \dim K_{D_4}&10&4&4&1\\
 \dim K_{G_2}&4&2&2&1\\
 (-1)^{\dim K}&+1&+1&+1&-1
 \end{array}
\]
Here $c$ acts trivially, since every length is odd and any central lift
acts trivially in weight zero. The signs in the two dimension
sums agree for every $\Gamma$. The trace of an extension to a triality
coset and its matching on orbital integrals are computed in
\S\ref{iit:cubic} (Lemma~\ref{iit:aubert}).
\end{example}

\subsection{Exchanging the two triples}\label{pi:exchange}

Exchanging the Deligne and the Arthur triple gives a bijection between the
irreducible representations at the two semisimple parameters, under which
the joint fibers change by an explicit character \(\omega\)
(Proposition~\ref{pi:swap}). It works for two nontrivial triples on every
inner form and rigid inner twist. To realize a prescribed line \(\ell\) as
the dual joint fiber \(E_{\pi,\psi}^\vee\), it suffices to find a member of
the L-packet on the other side whose enhancement restricts to
\(\omega\otimes\ell\) on the common centralizer, with the same conventions
for covers and central weights. To prescribe \(E_{\pi,\psi}=\ell\) itself,
use \(\omega\otimes\ell^\vee\) instead.

\begin{proposition}\label{pi:swap}
Put $\psi^*=(r,\gamma_A,\gamma_D)$ for $\psi=(r,\gamma_D,\gamma_A)$.
On each fixed inner form or rigid inner twist there is a bijection $\pi\mapsto\pi^*$
of the sets of irreducible representations with the two semisimple parameters such that
\begin{equation}\label{pi:swap-fibre}
 E_{\pi^*,\psi^*}^\vee \simeq E_{\pi,\psi}^\vee\otimes\omega,\qquad
 \omega=\det(\mathfrak k)|_S\,\det(Q),\qquad
 Q=\mathfrak k/(\mathfrak k_v+\mathfrak k_x).
\end{equation}
Use the same centralizer $S$ of $\psi$, with the same cover if required.
The comparison is ungraded and can be restricted at a commuting
logarithm. The permutation commutes with transport by conjugation
and by central twists preserving the fixed data.
\end{proposition}
\begin{proof}
Before conjugating the semisimple parameters into a common frame their centralizers
are already equal, and the new space of the chart is $V^*$, identified with
$V^\vee$ by the invariant form. Indeed the bounded
part and real grading of the first semisimple parameter are $r$ and $(h_D-h_A)/2$
in additive notation. The second just negates that grading. Thus the
zero space and its full grading group are unchanged and the two other
spaces are exchanged.

Use the simple perverse systems of \S\ref{pi:ordinary-stalks} and send
$I$ to $\delta_K\otimes\cF I$, equivariantly for this same group.
On a rigid cover the prescribed inverse central character is preserved,
since the center acts trivially on the spaces and on $\mathfrak k$.
For a basic object use the same character cover and root $\epsilon$
on both sides. The auxiliary central action too is unchanged. The
correspondence between these simple systems and the irreducible
representations with the given semisimple parameter is bijective by Theorem~\ref{pi:ordinary}, Theorem~\ref{pi:rigid} and the
stabilizer retraction. On a common cover a change of root twists the
systems by a component character of the whole grading group, which
passes through Fourier. Inversion of Fourier, with the sign on the
argument removed by a grading element, gives the inverse permutation.

Equation~\eqref{pi:arthur-sign-2} applies on the actual finite systems.
The sign on the first new operator is removed by $h_A(\sqrt{-1})$,
which centralizes $s$ also on the cover by connectedness of
the lifted triple. Undoing the same auxiliary twist on both sides
therefore gives the comparison on the joint fibers before dualizing. Both
determinants are quadratic by the invariant symmetric forms, so taking
duals gives \eqref{pi:swap-fibre}. Restricting this equality retains the
fixed action at a logarithm. Conjugation acts contragrediently on
the paired vector spaces, preserving the pairing that defines the Fourier
transform. Central
twists leave the adjoint model fixed. Hence Fourier and the determinant
commute with these transports already on systems. The assertion for
the sets of irreducible representations follows from \S\ref{pi:transport}.
\end{proof}

For a useful evaluation write the fixed Lie algebra as
\[
  \widehat{\mathfrak g}^{\,r}=\bigoplus_{a,b\ge1} M_{ab}\otimes[a]\boxtimes[b],
\]
where $[a]\boxtimes[b]$ is the representation of the two triples and
$M_{ab}$ carries the joint action. Then
\begin{equation}\label{pi:swap-sign}
                    \omega=\prod_{a\equiv b\pmod 2}\det M_{ab}.
\end{equation}
Indeed $\omega$ equals the determinant on $\mathfrak k_v+\mathfrak k_x$.
Weight zero for the difference grading requires equal weights in the
two strings, possible just when the lengths have the same parity.
Among these vectors the kernel of the first raising operator is a
line if $a\le b$ and zero otherwise. Interchange the inequality for
the second. The lines coincide at equality. Thus the sum contributes
one copy of $M_{ab}$ exactly in the indicated cases.

For example, suppose an involution changes the sign on just one block
$i$, and the negative part of the fixed Lie algebra consists of the
off-diagonal spaces
$([a_i]\otimes[a_j])\boxtimes([b_i]\otimes[b_j])$, one for each
matching $j\ne i$. This is the calculation for mutually orthogonal
copies of a common self-dual bounded type in an isometry algebra.
If the two blocks have $a_i+b_i\equiv a_j+b_j\bmod 2$, all the
Clebsch--Gordan pairs have matching parities, contributing
$\min(a_i,a_j)\min(b_i,b_j)$ to the exponent of $-1$. Otherwise
there is no contribution. One may first evaluate the determinant
on the isometry algebra for an improper symmetry preserving the
data and then restrict to the proper group. No choice of an operator
on an outer coset occurs in this calculation.

In particular suppose $\omega\ell$ extends to the enhancement
of a member of the L-packet of $\psi^*$ on this form. By
\eqref{pi:arthur-fibre-5} and its rigid counterpart, the inverse
permutation provides a member $\pi$ with $E_{\pi,\psi}^\vee\simeq\ell$. If
the member of the L-packet of $\psi^*$ is fixed by a group of twists
preserving the data, so is $\pi$.
\space

\section{Stable characters and inner forms of the general linear group}\label{pi:stable}

The character identities needed for transfer start with the sum of the
characters of a bounded L-packet, each weighted by the dimension of its
enhancement. We prove that this sum is stable and that on an inner form or
rigid inner twist it equals the quasi-split sum times the Kottwitz sign
(\S\S\ref{pi:stability}--\ref{pi:inner-stability}); the same then holds
for sums of standard modules and for the signed traces of local arithmetic
kernels (\S\ref{pi:inner-stability-s5}). On an inner form of a general linear
group the local arithmetic kernel has at most one nonzero summand, which we
determine (\S\ref{pi:linear}).

\subsection{Stable sums and the Kottwitz sign}\label{pi:stability}

We state the stability of the dimension-weighted sum of a bounded L-packet
(Theorem~\ref{pi:stability-result1}), compute the Kottwitz sign from the class
of the inner form (\S\ref{pi:inner-stability-s1}), prove the identity on the
elliptic set for a discrete parameter by a minuscule modification
(\S\ref{pi:inner-stability-s2}), and show that an identity on the strongly
regular set extends to all compact smooth tests (\S\ref{pi:stability-s1}).
The proof of the theorem is completed in \S\ref{pi:inner-stability}, which
compares two cuspidal traces and removes their non-tempered terms together.

\begin{theorem}\label{pi:stability-result1}
Let $\Phi$ be bounded for the quasi-split group $G$.
For an inner form or a rigid inner twist $x$, write
$e_x=(-1)^{{\rm rk}_F G-{\rm rk}_F G_x}$ for the Kottwitz sign and put
\begin{equation}\label{pi:stability-1}
 S_{x,\Phi}=\sum_\lambda\dim\lambda\,\Theta_{\pi_{\Phi,x,\lambda}},
 \qquad S_{G,\Phi}=S_{0,\Phi}.
\end{equation}
The sum runs over the enhancements \(\lambda\) with the central weight of \(x\); an empty sum is zero.
At matching strongly regular semisimple elements,
\begin{equation}\label{pi:inner-stability-1}
 S_{G,\Phi}(t)=e_x S_{x,\Phi}(t_x).
\end{equation}
In particular the sums are stable. The signed identity holds
on arbitrary compact smooth tests with the same stable orbital
sums, using compatible torus measures and zero on missing
classes. A common real central twist is allowed.
\end{theorem}

\subsubsection{The Kottwitz sign}\label{pi:inner-stability-s1}

We compute the sign directly. It also gives the rank itself. Use the adjoint
group and write \(P^\vee,Q^\vee\) for the absolute coweight and coroot
lattices. Lift the adjoint class of \(x\) in \((P^\vee/Q^\vee)_\Gamma\) to
\(\mu\in P^\vee\), and write
\[
\mu=\sum_i s_i\alpha_i^\vee,\qquad
r_O=\sum_{i\in O}s_i\pmod{\mathbb Z}
\]
for each orbit of the based action on the simple roots. Then
\begin{equation}\label{pi:inner-stability-2}
{\rm rk}_F G-{\rm rk}_F G_x
=\#\{O:r_O\ne0\},\qquad
e_x=(-1)^{\langle2\rho_G,\mu\rangle}.
\end{equation}
Both assertions are invariant under reversal of the inner-class convention.

The $r_O$ are well defined modulo coroots and diagram
differences. An adjoint twist admits a parabolic of type $I$
exactly when its class lifts to
$(P^\vee/\sum_{i\in I}\mathbb Z\alpha_i^\vee)_{\Gamma,{\rm tors}}$
by the flag criterion, the split radical and Lemma~\ref{pi:weight}
at Newton point zero. Rationally the omitted orbit sums are
coordinates on these coinvariants before taking torsion.
Thus each omitted $r_O$ must vanish, and all such orbits
can be omitted at once by subtracting an integral multiple
of one coroot per orbit. Their number is the maximal split
central rank of an occurring adjoint Levi, attained at a
minimal parabolic. The original center adds equally to both
ranks. Finally opposition commutes with the diagram and acts
by negation modulo coroots. Paired $r_O$ cancel and a fixed
one is zero or $1/2$. Since $\langle2\rho_G,\alpha_i^\vee\rangle=2$,
this gives the parity in \eqref{pi:inner-stability-2}.

\subsubsection{The elliptic identity for semisimple and general linear
groups}\label{pi:inner-stability-s2}

First let \(G\) be semisimple or a split general linear group, \(\Phi\)
discrete bounded, \(x=b\) basic and the matching elements elliptic modulo
center. We prove \eqref{pi:inner-stability-1} on this set.

Lift $-b$ before coinvariants to a dominant minuscule $\mu$,
allowing a central component. Indeed whenever a positive root
pairs to at least two, subtract its coroot and take a dominant
translate. The norm on the discrete derived projection decreases
strictly. Apply $v_b^* T_{V_\mu} v_{0!}$ to the quasi-split dimension
sum. In \eqref{pi:toral-euler-1} take $V_\mu|_K$ and the extension
by zero of that sum, compact by the finite building resolution
and the open immersion. All components are elliptic since $T_d=1$.
Here $C^\circ=Z^\circ$, $B=C$. Tensoring the regular representation
of $C/Z$ by $V_\mu|_C$ gives multiplicity
$\dim(R\otimes V_\mu^\vee)$ at each irreducible $R$ of the resulting
central weight by regular reciprocity. Thus on the elliptic set
the trace is $\dim(V_\mu) S_{b,\Phi}(t_b)$ since all discarded
standards are properly induced. In the semisimple case one can
use \eqref{pi:stable-action-3} directly.

On the geometric disc trivialize at the output, using the
basic unramified identification. In the smooth proper minuscule
bound the fixed positions on the regular chart are $W\mu$.
For each, modifying the embedded torus keeps the Newton point
central by anisotropy modulo center. The degree rule puts the input
on the trivial class, with transported rational automorphism $t_\lambda$
stably conjugate to $t$. Conversely the input modification
gives the fixed output. By the open-position trace
calculation of \S\ref{pi:stable-action-s2} each weight gives
one shifted constant term with the same torus stabilizer and
transported Haar measure. Thus the trace on an input character
$\Theta$ is
\[
 (-1)^{\langle2\rho_G,\mu\rangle}
     \sum_{\lambda\in W\mu}\Theta(t_\lambda).
\]
For the dimension sum all values agree by
\eqref{pi:stable-action-1} applied to the regular translate
of the generic member, or by the characteristic polynomial
in the split linear case. The weight multiplicities are one.

For the integral trace use \S\ref{pi:stable-action} in the
semisimple case. On $\mathrm{GL}_n$ twist unitarily and unramifiedly
to finite central character, undoing the twist by equality of
determinant and reduced norm. Restriction to $\mathrm{SL}_n$ is
a finite semisimple sum of unitary discrete series with admissible
lattices by that case. Restore the central character on
$N=Z(F)\mathrm{SL}_n(F)$, compatibly on the intersection. Smooth
induction back contains the input by adjunction and has an
admissible lattice since $N$ is closed with compact quotient by
valuation and units. At each level use finitely many values
in fixed lattices. To descend the input to a finite coefficient
field take a detecting level. Its simple Hecke module in these
invariants is defined up to isomorphism over a finite splitting
extension of the finite-dimensional image algebra, by the
socle decomposition. Its translates generate the required
model by the simple level correspondence. Intersections with
the induced lattices are full at every level and pro-$p$
averaging is exact. This works even for nonopen $N$.

Canceling the dimension and applying \eqref{pi:inner-stability-2} proves
\eqref{pi:inner-stability-1} at these points. For \({\rm GL}_n\) all basic
classes of a given slope denominator \(d\) have form \({\rm GL}_m(D)\),
\(md=n\), for the corresponding division algebra \(D\) of degree \(d\). There
is one discrete member on each such class. Formula \eqref{pi:inner-stability-1}
gives the sign \((-1)^{n-m}\). Every elliptic regular element matches in both
directions since every degree \(n\) separable field splits \(M_m(D)\) by the
local invariant formula and embeds as a maximal subfield. At this stage we will
need the equality only on this elliptic set.

\subsubsection{From strongly regular elements to all tests}\label{pi:stability-s1}

For any finite-length $V$, compact smooth $f$ and nonzero
invariant regular $D$ vanishing off the strongly regular semisimple set,
\begin{equation}\label{pi:stability-2}
 {\rm tr}\,V(f{\bf1}_{|D|\le q^{-n}})\longrightarrow0 .
\end{equation}
Near $a$ compact modulo the split center, Lemma~\ref{pi:compact-cutoff}
applies. Indeed the powers modulo the center have compact closure.
Intersect the finitely many conjugates of a compact open under
these powers and take a power inside the resulting open image.

For general $g$ choose its valuation parabolic $P=MN$ with
$g$ contracting on $N$. A $p$-power is semisimple. The valuations
of its characters in a rational maximal torus give, up to scale,
a cocharacter central in the connected centralizer since its
roots have valuation zero. Thus it is independent of the torus
and preserved by $g$. Take the contracting sign. In $M$ some
power has valuation canceled by a split central element, so
$g$ is compact modulo the split center there.

Use \eqref{pi:cyclic-pairs-C} with $x=g$. Through equality of
probability traces the proof requires only bounded adjoint
powers on the middle space and contraction in the two opposite
directions. In particular for $z$ in a sufficiently small
$B_0=K_{0,j_0}g$ and $j\ge j_0$, the probability trace on $K_j z K_j$
is
\[
 d_j(z)={\rm tr}\,V_N({\bf1}_{K_{0,j}z}/{\rm vol}_M K_{0,j})
\]
with \emph{unnormalized} Jacquet module, including singular $z$.

In the coarse chart $B=K_{j_0} g K_{j_0}$ pull $d_j$ back along the
middle projection. This is the probability trace on each
fine double coset. Indeed each such coset is conjugate by some
$k\in K_{j_0}$ to $K_j z K_j$ by the coarse chart and normality.
By the fine chart its points are $\mathrm{Ad}(kuw)m$ for $u,w$
in the fine radical boxes and $m\in K_{0,j}z$. Factor $kuw$
in $K_{+,j_0}K_{-,j_0}K_{0,j_0}$ order. The middle projection is
$m$ conjugated by the last factor, which normalizes $K_{0,j}$,
so the value remains $d_j(z)$.

Take $j$ deep enough for the invariant cutoff to be constant
on the fine cosets in both spaces. Its probability trace on
$B$ is its integral against this pullback. By invariance and
the coarse probability chart this equals its integral against
$d_j$ on $B_0$, hence its trace there in $V_N$. Choose $B_0$
inside a compact-modulo-center chart and apply the first case
in $M$, where $D$ remains nonzero by a geometric maximal torus.
Cover the support of $f$ by finitely many such boxes of
constancy. Subtract earlier boxes from each to get compact
open pieces. Each piece is a finite union of fine double
cosets for a fixed sufficiently deep level, independent of
$n$. Each coset, after conjugation, is itself a box of the
above kind. Apply the argument on that box with the further
level chosen for the cutoff. This proves \eqref{pi:stability-2}.

It follows that stability on strongly regular semisimple points implies the
test assertion for any such finite linear combination of traces. For the
complementary cutoffs use the locally constant regular characters, regular
conjugation charts and their common Jacobian on the stable classes as in the
orbital calculation (\S\ref{pi:cyclic-pairs-s1}). On the compact regular
supports a finite cover of invariant coordinates suffices. The common density
is integrated against the stable orbital sum. Pass to the limit by
\eqref{pi:stability-2}. The same proof works with compatible invariant cutoffs
on inner forms.
\space
\subsection{Proof of the stability theorem}\label{pi:inner-stability}

We prove Theorem~\ref{pi:stability-result1} by a global argument. For a
discrete bounded parameter on a semisimple group with small splitting group,
we globalize with prescribed inner forms at two places
(\S\ref{pi:inner-stability-s3}), isolate one cuspidal projection
(\S\ref{pi:stability-s2}) and remove the non-tempered terms on both sides
at once (\S\ref{pi:stability-s3}). Central maps and an auxiliary general
linear factor reach groups with induced center (\S\ref{pi:stability-s4}),
and the general case follows by central extension, parabolic induction and
descent to rigid inner twists (\S\ref{pi:inner-stability-s4}). Finally we
deduce the stability of sums of standard modules and of signed traces of
local arithmetic kernels (\S\ref{pi:inner-stability-s5}).

\subsubsection{Globalization with prescribed local classes}\label{pi:inner-stability-s3}

First suppose $G$ semisimple with based splitting group $\Sigma$
trivial, cyclic of order two or three, or $\mathfrak S_3$.
Let $b$ be basic, hence pure, and $\Phi$ discrete bounded.
The stable subspace of the quasi-split discrete span at its semisimple parameter,
on the elliptic set, is the line $S_{G,\Phi}$. Indeed the
matrix of \eqref{pi:stable-action-1} on that span is
$(\dim\alpha\,\dim\beta/|A|)_{\alpha,\beta}$,
$A=C/Z$, by Theorem~\ref{pi:ordinary} and regular multiplication.
The restriction is injective by \S\ref{pi:stable-action-s3}.
Use the sum of the cellular Euler tests with those dimension
weights as the initial test at $v$. Its stable regular elliptic
orbital sum is nonzero somewhere by the elliptic orbital formula.

In the identity case of \S\ref{pi:cyclic-pairs-s3} globalize the
pinned action over $K$ with $K_v=F$ and splitting extension
$L/K$ of group $\Sigma$ with full decomposition at $v$. We retain
the split Coxeter place $c$ of that argument for density and
localization. At a different split place $w$ prescribe a pure
class $b_w$ of opposite global degree to $b$, possible since
the split fundamental group surjects on the coinvariants.
Prescribe zero elsewhere.

Local classes determine a global pure twist if it exists. In fact
extend any inner form centrally by an induced torus split by $L$
to make the derived group simply connected (embed its covering
kernel in a permutation torus). Brauer reciprocity lifts a locally
trivial class, Hilbert 90 keeps the lift locally trivial and simply
connected vanishing reduces the assertion to the abelianization
torus $R$. By \cite[Theorem 5.2]{piDHt} its obstruction is dual to
$\ker_{\rm loc} H^2(K,X^*(R))$. Restriction to $L$ vanishes by
Chebotarev, using the character description with coefficients
$X^*(R)\otimes\mathbb Q/\mathbb Z$. The class thus inflates from
$\Sigma$ and inflation is injective at $v$ by full decomposition
($H^1$ of the split lattice vanishes in both arguments).
Twisting gives uniqueness.

At $v,w$ every elliptic torus realizes the prescribed twist.
Indeed $H^1(T)\to H^1(G)$ is onto by right exactness of
coinvariants, both already torsion. At $w$ use a matching pair
of small regular elliptic tests with nonzero stable sum, obtained
by submersion in such a chart.

\subsubsection{One common cuspidal projection}\label{pi:stability-s2}

We describe the changes to \S\ref{pi:cyclic-pairs-s3} for an
arbitrary central quotient of a product. In the big cell only
weak approximation for the Borel torus needs proof. For a
cyclic group of prime order $l=2,3$ divide its character lattice
by the primitive fixed lattice. The quotient is free over the
Euclidean ring $\mathbb Z[\zeta_l]$. Lifts of a basis have only
their norm relations with the fixed lattice. The resulting matrix
modulo $l$ reduces to an identity block and zeros (elementary
operations and signs lift, multiples of $l$ are absorbed by changing
lifts). This gives regular, cyclotomic and trivial summands.
Use approximation and Hilbert 90 on the norm-one
factors. For $\mathfrak S_3$ take norms of approximations at
all lifts over each Sylow fixed field and combine the two
coprime powers.

Include the two elliptic charts among the prescriptions there.
Use the absolute product Weyl group $W$ at the chosen lifts
and the images of the reflection tori from the simply connected
cover, avoiding all nontrivial Weyl fixed sets in the smooth
image tori. Thus the rational point has full torus group $W$
over $L$, normally generated by inertia at the unmarked
reflection places. As there, isolate its invariant by the spare
test, fix the levels and form the bounded field compositum with
component and Jordan bounds on every adjoint projection.
Normal generation and Chebotarev give $c$ split there with
simultaneous Coxeter return and strongly regular reduction.

\emph{The test and the number of rational classes at $c$.}
Use the full finite reductive group with actual cocharacters
$Y$ and product Coxeter element $\omega$. In the finite test
(\S\ref{pi:coxeter-test-s1}) multiply the root polynomial by
\[
 \prod_{1\ne u\in W}\sum_{\lambda\in\Lambda}
            |1-((u-1)\lambda)(a)|^2
\]
for a finite Weyl-invariant set of character generators $\Lambda$.
This kills the entire nonfree set and preserves nonvanishing at
our reduction. Its frequency count stays bounded. Thus the
translate and second moment estimates there apply, including
the exclusions for distinct root values across factors and free
powers on each adjoint projection (the excluded characters
pull back nontrivially). Surviving elements have torus
centralizer, as required by the Deligne--Lusztig character formula used in the
finite test (\S\ref{pi:coxeter-test-s1}, \cite[Theorem 4.2]{piDL}).
The inflated cuspidal combination kills proper radical averages
on every translate and excludes proper induction by Iwasawa
and finite cuspidality. By \S\ref{pi:tame-depth} and
\cite[Theorems 4.1.6 and 4.3.7]{piEt}, contributing Langlands parameters have this
tame inertia. Its trivial stabilizer forces Coxeter return.
Ellipticity excludes any parabolic reduction even before
semisimplification.

Sum the translates by the split adjoint torus indexed by
$P^\vee/Y$ for the coweight lattice $P^\vee$. These preserve
the invariant image, Haar measure and forward parameter
(the conjugations act trivially on the based datum).
Each reduction fixes just its hyperspecial vertex as in
\S\ref{pi:coxeter-test-s3}. The vertex stabilizer is still
hyperspecial since at the origin the extended affine stabilizer
is the finite Weyl group. The distinct vertex types modulo $G$
therefore give distinct rational classes. The number of rational classes
by the orbit computation below and Tate--Nakayama is
\[
 \left|{\rm im}\left(
   Y_{\rm sc}/(1-\omega)Y_{\rm sc}\to Y/(1-\omega)Y\right)\right|
 =[Y_{\rm sc}:(1-\omega)Y]=[P^\vee:Y].
\]
Indeed $1-\omega$ carries the fundamental coweights to a
triangular basis of the coroot lattice $Y_{\rm sc}$. Thus the
individual integrals agree on each invariant meeting the support
and are nonzero on the prescribed one.

\emph{Rational classes.} For any contributing global rational representative
with torus \(T\), let \(T_{\rm sc}\) be its inverse image on the simply
connected cover. Over the global field \(K'=K\) and over each completion
\(K'=K_u\) the rational classes in that stable class are indexed by
\[
I(K')={\rm im}\big(H^1(K',T_{\rm sc})\to H^1(K',T)\big).
\]
Indeed \(G_{\rm sc}/T_{\rm sc}\to G/T\) is an isomorphism by the faithfully
flat quotient, and simply connected first cohomology vanishes. The orbit
sequence for the two actions gives the assertion, including inseparable central
kernels. At \(c\) this gives the coinvariant count above by Tate--Nakayama.
Globally \(T_{\rm sc}\) is anisotropic at \(c\). Hence
\begin{equation}\label{pi:stability-3}
I(K)\longrightarrow
\bigoplus_{u\ne c} I(K_u)
\end{equation}
is onto: lift the finitely many nonzero entries to the simply connected tori
and use torus localization away from one elliptic place
(\S\ref{pi:cyclic-pairs-s2}) there. Its kernel is finite by the corresponding
finiteness for \(T\) itself. There is no need to identify an arbitrary globally
locally trivial class of \(G\).

For each represented invariant unfolding as in
\S\ref{pi:cyclic-pairs-s2} now gives the torus quotient volume,
the kernel order in \eqref{pi:stability-3}, the common individual
orbital at $c$ and the product of the other stable sums.
Indeed $c$ forces cuspidality and elliptic regularity, and
Lang and smooth lifting give one integral class almost
everywhere. This proves stability with arbitrary spherical
multipliers outside the prescribed places. On the initial quasi-split tests
isolation leaves just our invariant with nonzero contribution.

We check that the same pure twist works for all contributing
invariants. Given matches at $v,w$, lift their twisting classes
to $H^1(T)$ by their transporters, starting with zero elsewhere.
The localization obstruction pairs against $\widehat T^{\Gamma_K}$.
It can be canceled in $I(K_c)$. Indeed the annihilator of
$I(K_c)$ in $\widehat T^{\Gamma_c}$ is $Z(\widehat G)^{\Gamma_c}$
by local duality and the elliptic coinvariant surjection.
Its intersection with the global fixed group is
$Z(\widehat G)^{\Gamma_K}$ since the actions differ by Weyl
elements. The pairing there vanishes by the opposite degrees.
Extend the resulting character of the subgroup in the finite
quotient and use torus localization. Applying this first to
the isolated invariant constructs the twist. Uniqueness above
identifies the others with it.

Conversely every strongly regular invariant on the twist has a
quasi-split representative by \S\ref{pi:cyclic-pairs-s1}
(see also \cite[proof of Lemma 3.1]{piBHT}). Matching identifies
$T_{\rm sc}\to T$, hence all localization factors and volumes.
Identify the forms off $v,w$ integrally almost everywhere.
Vary any compact regular test on the twist at $v$ and match it
by regular charts on the quasi-split group with zero stable sum
elsewhere. With $w$ fixed, both cuspidal traces agree for all
these pairs and all common good spherical multipliers. This
comparison requires no transfer of the initial Euler test.

\emph{Density and central ambiguity.} At the initial levels each contributing Langlands parameter is dense on
$\Gamma_L$ in $\widehat G$. Indeed the normalizer argument
of \S\ref{pi:cyclic-pairs} gives every simple adjoint projection:
the regular power condition makes the bounded component
quotients unramified above $c$, so splitting forces Coxeter
return into the connected normalizer. Stability of the Lie
algebra under the common inertia with distinct root values then
gives every root line, hence the whole Lie algebra.

Good values identify the restriction up to conjugacy by the
split-place argument of \S\ref{pi:cyclic-pairs-s2} with all
lifts. Even for nonadjoint $\widehat G$ the dominant root-lattice
weights detect every diagram automorphism. After conjugation
the two Langlands parameters coincide on $\Gamma_L$. Their ratio centralizes
the dense image of $\Gamma_L$, so it is a cocycle
$\eta\colon \Sigma\to Z(\widehat G)$. The image of each coset of
$\Gamma_L$ is dense in the corresponding coset $\widehat Gp$.
Chebotarev density and the equality of the good values
therefore give $f(jp)=f(\eta(p)jp)$ for every $j\in\widehat G$ and
the character $f$ of every representation of
$\widehat G\rtimes \Sigma$.

Let $\mathcal T$ be the pinned maximal torus of $\widehat G$. For a
$p$-fixed weight of $\mathcal T$ take its dominant Weyl translate $\mu$,
which is still $p$-fixed and has the same restriction to the
center. Extend the irreducible representation of highest weight
$\mu$ to $\widehat G\rtimes \Sigma_\mu$, where $\Sigma_\mu$ is the
stabilizer of $\mu$ in $\Sigma$, by fixing its highest weight vector,
and induce to $\widehat G\rtimes \Sigma$. On $\mathcal Tp$ the coefficient of
$\mu$ in the trace of this representation is one. Indeed a
different dominant translate of $\mu$ under $\Sigma$ has the same
norm, so its weight polytope cannot contain $\mu$, by strict
convexity and the uniqueness of the dominant weight in a Weyl
orbit. Hence every $p$-fixed weight is trivial on $\eta(p)$, and
$\eta(p)\in(1-p)\mathcal T$ by duality of tori. The class of $\eta$ in
$H^1(\Sigma,\mathcal T)$ therefore restricts trivially to the cyclic Sylow
subgroups of $\Sigma$, and it vanishes by restriction and
corestriction. A cobounding element of $\mathcal T$ maps into
$\mathcal T_{\rm ad}^\Sigma$. This torus is connected in the permuted
simple-root coordinates, and it is covered by $(\mathcal T^\Sigma)^\circ$ by
exactness on invariant Lie algebras. Dividing the cobounding
element by a $\Sigma$-invariant lift of its image makes it central,
so the correction is central.

Choose a good spherical family with nonzero projected trace on the
original quasi-split tests, including the Euler test. At any finite
union of levels realize the projection by spherical interpolation.
Uniqueness for these good values persists on both forms and on
deeper levels since only the initial system needs the density test.
By cuspidal forward compatibility and \S\ref{pi:finite-fibres}
the two projections at $v$ are finite combinations $X_0,X_b$
of simple characters at a single semisimple parameter. To see independence
of level use a common level detecting all those irreducible representations and
linear independence there as in \S\ref{pi:cyclic-pairs-s2}.
It is the semisimple parameter of $\Phi$ since different central scalars
give zero Euler pairing. The combinations are separately stable
and equal on matching regular points by the common Jacobian.
This comparison used matching tests at $w$ and no transfer
of the Euler test at $v$.

\subsubsection{Removing the non-tempered terms}\label{pi:stability-s3}

Remove $i_Q((r_{\bar Q}X)_\nu)$ on each side at each largest
positive norm across the two sides, as in
\S\ref{pi:cyclic-pairs-s4}. Use the common absolute metric.
We check both stability and equality in this procedure.

For matching Levi elements, including two on the same form,
translate by the common split center far into the contracting
cone for $\bar Q$. The split centers and weights on the radical
agree under inner twisting. One can shrink the cone away from
extra Weyl fixed directions since the pointwise stabilizer of
the center is the Levi Weyl group. The resulting points are
matching and strongly regular in the groups.

The Jacquet traces can then be compared exponent by exponent. For a fixed
regular $m$ in the Levi subgroup $M$ and a sufficiently deep translate $a$,
the contracting parabolic of $am$ is the inverse image in $\bar Q$ of the
contracting parabolic of $m$ in $M$: the eigenvalues on the radical have
absolute value less than one, those on the opposite radical greater than
one, and those in $M$ are unchanged. Apply the unnormalized character
formula of \S\ref{pi:cyclic-pairs-s4} with field degree one (see also
\cite[Theorem 7.4]{piMS1}) in the group and in $M$. By transitivity the
second application removes the refinement inside $M$, and in normalized
notation
\[
 \Theta_X(am)=\delta_{\bar Q}(am)^{1/2}\,
                   \Theta_{r_{\bar Q}X}(am).
\]
The two modulus factors agree. On a lattice of split translations the
remaining traces are finite sums of characters in $a$, by additivity on a
composition series. A deep vector and its sums with the basis vectors
generate a monoid in the cone that spans the lattice as a group, and
successive Vandermonde separation on a deep translate of this monoid
equates the coefficients of the characters. Grouping the characters of
equal absolute value and evaluating at the identity gives the equality of
the Jacquet traces for each real exponent $\nu$.

Conversely the rational flags contributing to the induction
characters correspond under a stable transporter. Its Galois
discrepancies belong to the torus and fix all geometric flags
containing it. In each such flag the Levi containing the torus
is unique. After rational transport to the chosen pairs the
remaining transporter respects the Levi identification, since
a parabolic and its Levi have joint normalizer the Levi.
Corresponding terms therefore have equal Levi traces and equal
ratios of half discriminants. A type absent on the twist
contributes no flag on either side at matching points.

The subtraction terminates by \eqref{pi:positive-quotient-3}
and finiteness at the semisimple parameter. Every correction vanishes on
elliptic points and pairs to zero with the Euler test. The
survivors are discrete by Lemma~\ref{pi:unique-open} and
Theorem~\ref{pi:ordinary}. Thus the quasi-split combination is
$a S_{G,\Phi}$ with $a\ne0$. At every inner elliptic regular
point the other combination is $a e_b S_{b,\Phi}$ by
\S\ref{pi:inner-stability-s2} and quasi-split rationality.
Elliptic independence on that form gives equality as
distributions. Canceling $a$ proves \eqref{pi:inner-stability-1}
on the whole strongly regular set.

This proves the same statement for restrictions of scalars,
and the elliptic statement for restricted general linear groups,
by Proposition~\ref{pi:shapiro}. Rational classes and ellipticity
identify by the torus correspondence. The split rank agrees by
invariance of induced cocharacter modules and the signs agree by
\eqref{pi:inner-stability-2}.

\subsubsection{Groups with induced center}\label{pi:stability-s4}

Under a map $f:G_1\to G_2$ inducing an adjoint isomorphism,
project a discrete parameter $\Phi_2$ to $\Phi_1$ and push $b_1$
to $b_2$. With the induced map on the forms,
\begin{equation}\label{pi:stability-4}
 S_{b_2,\Phi_2}(f(t))=S_{b_1,\Phi_1}(t).
\end{equation}
By \eqref{pi:central-branching-4} the multiplicity on restriction
is computed by decomposing the pulled-back enhancement. Weighting by
dimensions gives precisely its dimension at the prescribed
weight. Restriction of characters works on the common regular
locus even in the inseparable case by \S\ref{pi:stable-action-s4}.
Twists through tori multiply the values at matching points by
the same character by \S\ref{pi:central-branching-s4}.

\emph{Induced center.} Let \(D\) be simply connected absolutely simple and
quasi-split, with pinned field \(L/F\). Its group is among the small groups
just treated. Embed \(Z(D)\) in an induced torus \(R=\prod_i{\rm
Res}_{F_i/F}\mathbb G_m\) split by \(L\) by choosing a surjection from a
permutation character lattice. Set \(P_D=(D\times R)/Z(D)\) with the
antidiagonal convention. Its center is \(R\) and its abelianization is
\(R/Z(D)\). Choose \(n\ge1\) killing the geometric character group of \(Z(D)\).
The \(n\)-th power map on \(R\) factors through \(R/Z(D)\), giving \(d:P_D\to
R\). Use
\begin{equation}\label{pi:stability-5}
U=\prod_i{\rm Res}_{F_i/F}{\rm GL}_n,\quad
L_1=P_D\times_{R}U,\qquad
H_1=L_1/\{(z,(z_i1_n)_i):z\in R\},
\end{equation}
where the second map to \(R\) is determinant. The
projection to \(P_D\) has connected kernel the product of the special linear
factors. The derived group of \(L_1\) is the product of \(D\) and those factors
since it contains that semisimple subgroup with torus quotient. The displayed
graph is a central torus of the full central dimension by this computation.
Thus \(H_1\) is semisimple and quasi-split with splitting group a quotient of
the same small group, by the product Borels. These are assertions on group
schemes, so apply also in characteristic dividing \(n\).

Let \(b\) be a
basic class on \(P_D\). The projection \(L_1\to P_D\) induces an isomorphism on
fundamental groups by the simply connected derived groups and the common
abelianization. Lift \(b\) to \(L_1\). Its projection \(b'\) to the linear
group has determinant class \(d(b)\). Its Newton point lies in the central
graph because that graph has full central dimension. Thus we get a pure class
on \(H_1\). All statements persist under restriction of scalars.

Fix a discrete bounded parameter on \(P_D\) and a strongly regular \(t\). On
each linear factor we require a discrete series of prescribed inverse central
character (the corresponding component of the inverse on \(R\)) nonvanishing at
a regular elliptic \(h_i\) with determinant \(d(t)_i\) and nonzero trace. We
give the verification. Over \(F_i\) take the division algebra of invariant
\(1/n\). Reduced norm is onto by the unramified subfield norm on units (residue
norm and successive residue traces) and a cyclic generator on valuations. Its
fiber over the required determinant is a translate of the smooth geometrically
integral norm-one group with a rational point. Avoid the discriminant and trace
zero sets by density in a local smooth chart. They are proper by diagonal
matrices over an algebraic closure. The resulting element has irreducible
separable characteristic polynomial since it generates a field and its
eigenvalues are distinct. Its companion matrix gives \(h_i\).

A smooth unitary character of the center can be adjusted to be trivial at a
central uniformizer by a unitary unramified twist of reduced norm. In the
compact quotient by that uniformizer the element's conjugacy class has trivial
stabilizer under central translation, by its nonzero trace. A finite quotient
retains stabilizer contained in the kernel of the adjusted character: otherwise
take a limiting conjugacy by compactness, with central element outside the open
kernel. Take the quotient small enough in its kernel for the character to
descend on the central image. Project the finite class indicator to the desired
central character. The value there is nonzero since all stabilizing translates
have character one. Hence some irreducible with that character is nonzero
there. Inflate and undo the twist to obtain \(\sigma_i\). It is
unitary discrete modulo center by compactness of the quotient.
By Theorem~\ref{pi:bounded-translation} its full parameter is
bounded discrete, hence irreducible on the defining space. Its
centralizer is scalar, so on each form the dimension sum
is a single character with coefficient one. The elliptic identity
of \S\ref{pi:inner-stability-s2} therefore gives
\[
 \Theta_{\pi_i}(z h_i)=(-1)^{n-1}\Theta_{\sigma_i}(z h_i')
 \qquad(z\in F_i^\times),
\]
where \(h_i'\) is the chosen division algebra element and \(\pi_i\)
the split member. Taking \(z=1\) gives nonvanishing, then dividing
gives the prescribed central character. For \(n=1\) take the
character itself.

Let \(\Omega\) be the resulting bounded discrete parameter on \(U\)
by restriction of scalars. The projected product parameter on \(L_1\) factors after conjugacy
through the dual of \(H_1\): its central graph character is trivial by
construction and torus reciprocity. More explicitly the projection to
\(\widehat R\) is a coboundary, corrected by lifting the cobounding element to
\(\widehat L_1\). Its kernel is \(\widehat H_1\) by the central torus sequence.
The two central maps preserve boundedness and discreteness by the common
derived Lie algebras. For matching $t,t_b$ choose $h_{b'_i}$ matching the $h_i$.
The two tuples lie on the two forms of $L_1$, since the
defining relation uses reduced norms on the twist and
$d(t)=d(t_b)$. They match, and remain strongly regular on
$H_1$. Indeed any Weyl symmetry up to the graph torus would
rescale each $h_i$, hence has trivial graph coordinate by
nonzero trace. Apply the semisimple comparison to $H_1$ and
pull back to $L_1$. By \eqref{pi:stability-4} we can instead
compute each side by restriction from $P_D\times U$. The sign
is $e_b e_{b'}$ by the adjoint groups. The auxiliary factors
are nonzero on the quasi-split side and differ by $e_{b'}$ on the
other by \S\ref{pi:inner-stability-s2}. Cancel them to obtain
\eqref{pi:inner-stability-1} on $P_D$, also for restriction of
scalars. Products follow by \S\ref{pi:central-branching-s4}.

\subsubsection{Arbitrary center, bounded induction and rigid descent}%
\label{pi:inner-stability-s4}

For a general $G$ use \eqref{pi:simultaneous-2} with reference
$P$ the product of the preceding $P_D$ over the absolute simple
factors, grouped by restriction of scalars. Each induced torus
in this construction is split by the pinned field of that factor,
so the preceding small splitting-group argument applies. The
reference lift $\Psi$ exists by \S\ref{pi:simultaneous-s1} and
is bounded discrete by construction and the common derived Lie
algebra. Take $b_H=b\times_a b_P$. On $H_G$ the two projected
parameters differ by $\mu_G$ through its abelianization. Use
\eqref{pi:stability-4} for $t_G$ and twist. This proves the
discrete identity on $H_G$, since matching elements have the
same image in that torus. Lift $t_b$ on the actual form through
$q_G$ by Hilbert 90 and take a quasi-split rational representative
of its stable class upstairs. Project and use
\eqref{pi:stability-4} for $q_G$. Stability on the quasi-split group
follows by the same comparison for the trivial class $b$ with arbitrary
matching lifts. More explicitly, having lifted one element, the
stable transporter carries it to a rational lift of any stably
conjugate element since its discrepancy is toral and the kernel
central. These arguments apply first with strongly regular adjoint
image and then by density in the transported tori.

For arbitrary bounded \(\Phi\) take the minimal parameter Levi \(M\). On any
inner form admitting the rational parabolic use the unique reduction
of Lemma~\ref{pi:weight}. The sum there is induced from the corresponding
Levi sum by bounded branching \eqref{pi:chambers-4} and the same
dimension calculation as in \eqref{pi:stability-4}, since
Lemma~\ref{pi:weight} fixes the Levi weight on the entire restriction. The two signs agree since the split ranks of
a group and of the Levi of a rational parabolic agree. Apply the discrete
identity to each Levi pair in the matching flags of \S\ref{pi:stability-s3}. If the
parabolic does not exist on the twist the quasi-split sum vanishes at every
matching point by the same flags and the inner list is empty by relevance. This
proves the bounded result on inner forms.

With torus center the rigid comparison (\S\ref{pi:rigid-weights-s3}) uses a
basic lift on the same form, retaining dimensions, since the finite character
correction is one-dimensional. For an arbitrary rigid object push it and the
identification to a suitable enlargement (\S\ref{pi:rigid-kernels-s1}) for the
semisimple parameter, with a bounded lifted parameter. The full groups \(B_\Phi\) at the band
identify as in descent on the semisimple parameter (\S\ref{pi:rigid-kernels-s3}), with
irreducible restriction on the smooth list. Thus each dimension and the
restriction of the sum agree. Use the common adjoint group and the given points
under inclusion, with density as above. This proves
\eqref{pi:inner-stability-1}. Every strongly regular invariant on the inner
form occurs on the quasi-split group, so \eqref{pi:inner-stability-1} gives
stability there as well. Finally use the cutoff \eqref{pi:stability-2} on both
sides with the same invariant polynomial. One can choose it on the adjoint
group, since the additional omitted Weyl loci are proper. Integration with the
same torus Jacobians on the matching charts, followed by the limit, gives the
test assertion. A common real central twist has equal values on matching classes.
\hfill\(\square\)

\subsubsection{Sums of standard modules and signed traces}\label{pi:inner-stability-s5}

Two consequences require no additional transfer theorem. For an arbitrary
L-parameter \(\Psi\) define the virtual character
\[
S^{\rm std}_{x,\Psi}=\sum_\lambda\dim\lambda\
\Theta_{\Delta_{x,\Psi,\lambda}}
\]
with its \emph{positive standards}, including on the quasi-split group. For a local Arthur
parameter $\psi$ let $S^{\rm Art}_{x,\psi}$ denote the trace of
$\delta_\psi$ on the local arithmetic kernel, thus the trace of
$h_A(-1)$ in the cases of Theorem~\ref{pi:arthur-sign-result1}.
Then
\begin{equation}\label{pi:inner-stability-3}
S^{\rm std}_{0,\Psi}(t)=e_x S^{\rm std}_{x,\Psi}(t_x),\qquad
S^{\rm Art}_{0,\psi}(t)=e_x S^{\rm Art}_{x,\psi}(t_x).
\end{equation}
Both distributions are stable on their respective groups. The signed identities
hold on matching compact tests as in \eqref{pi:inner-stability-1}. The second
includes the summands outside the L-packet.

Indeed the polar Levi rule (\S\ref{pi:ordinary-kernel-s2}) and rigid Levi rule
(\S\ref{pi:rigid-kernels-s5}) identify the standard sum with induction of the
corresponding bounded sum times the common real twist. Enhancements have the same
dimensions, and the conventions include zero if the Levi is unavailable. The
same matching flags and Kottwitz signs as above give the first assertion. Apply the character identity \eqref{pi:marked} at \(s=1\). Its
coefficients use just the two triples and the common orbit calculation,
independently of form and central weight. At each orbit its inner parenthesis
is the first sum in \eqref{pi:inner-stability-3}, with one L-parameter
at that semisimple parameter. Apply the first identity term by term. The relative sign is its own inverse, so this trace is the same on the joint fibers and on their duals. For a common extra logarithm that commutes with the
presentation use the same element on restriction. This proves the assertions.
\space
\subsection{Inner forms of the general linear group}\label{pi:linear}

On an inner form \({\rm GL}_m(D)\) of \({\rm GL}_n\) we identify the
correspondence of Theorem~\ref{pi:ordinary} with the classical one
(Proposition~\ref{pi:linear-result1}) and show that the local arithmetic kernel
of a local Arthur parameter is zero or a single irreducible representation
times a line, with an explicit L-parameter (Theorem~\ref{pi:linear-result2}).

Let \(F\) be a local function field of any characteristic, with the coefficient and Frobenius conventions. Let \(D/F\) be central division of
degree \(d\), \(n=md\). Fix the basic class of \({\rm GL}_n\) with form
\({\rm GL}_m(D)\), writing its integral central weight as \(h\in\mathbb Z\) in
the sense of the enhancement convention, with no sign constraint on \(h\).
Thus \(\gcd(h,n)=m\), and we write \(h=mt\). For the split class zero take
\(d=1,t=0\). Here \(S_j\) is the \(j\)-dimensional irreducible representation of \({\rm
SL}_2\).

\subsubsection{The correspondence on inner forms}\label{pi:linear-s1}

For any full linear parameter \(\beta\) (an L-parameter or an Arthur parameter), group its mutually
inequivalent simple factors with degrees \(q_j\) and multiplicity spaces
\(M_j\). Write \(C=\prod_j{\rm GL}(M_j)\) and \(g=\gcd_j q_j\). The determinant
of the ambient action on \(C\) is \(\prod_j\det_j^{q_j}\). Its kernel has
component group \(\mu_g\), measured by \(\prod_j\det_j^{q_j/g}\), since this
exponent vector is primitive. Hence \(C/(C\cap{\rm SL}_n)^\circ\) is a torus,
with this primitive character a coordinate, taking a scalar \(z\) to
\(z^{n/g}\). The positive weight \(h\) has an enhancement exactly when \(d\mid q_j\)
for every \(j\), then a unique line with action
\begin{equation}\label{pi:linear-1}
\alpha_{\beta,h}=\prod_j\det_j^{t q_j/d}.
\end{equation}
On the determinant-one cover this restricts to the unique character with
prescribed scalar action \(z^h\) on \(\mu_n\). On the unrefined
component group for the split class the enhancement is trivial. On equivalent rigid inner twists use the central character correction (\S\ref{pi:rigid-weights-s3}).

\begin{proposition}\label{pi:linear-result1}
On the split group the correspondence of Theorem~\ref{pi:ordinary} agrees with the
Laumon--Rapoport--Stuhler normalization \cite{piLRS} and its usual extension to every
irreducible. On the fixed inner group it is discrete Jacquet--Langlands
followed by the positive quotient rule, with the enhancements
\eqref{pi:linear-1}.
\end{proposition}

Indeed, by \cite[Theorem~I.9.6(viii)--(ix) and the sentence immediately
following it, p.~36]{iiaFS}, on the split group the assignment of semisimple
parameters is the usual one. In particular, on a supercuspidal representation
over our function field it is the parameter of
Laumon--Rapoport--Stuhler~\cite{piLRS}. To see the monodromy
conclusion explicitly, on a unitary discrete series with supercuspidal segment
of length \(a\), the semisimple parameter is the sum of the twists of its
irreducible bounded Weil type \(R\) by the exponents
\[
-(a-1)/2,\; -(a-1)/2+1,\ldots,(a-1)/2 .
\]
This follows from normalized induction and the segment description~\cite{piLM}
with the corresponding central twist. The bounded completion is \(R\otimes
S_a\) by uniqueness, and \eqref{pi:linear-1} leaves no choice. A bounded
parameter is a sum of such terms, and the bounded Levi rule gives the
corresponding induction with multiplicity one, because the quasi-split enhancements are
trivial. Arbitrary L-parameters follow by real twists and the positive
head (\S\ref{pi:ordinary-kernel-s2}). This also fixes the direction on a
reducible principal series.

For a discrete inner parameter the inner stable identity
\eqref{pi:inner-stability-1} gives the Jacquet--Langlands sign
\((-1)^{n-m}\) on every matching regular pair, first at unitary data then by a
common twist. The stronger pointwise assertion beyond elliptic elements is
available here since the inner identity was completed using only its
\emph{elliptic} linear special case for cancellation. General linear regular
elements match exactly by separable reduced characteristic polynomial. If
necessary remove the proper extra Weyl loci in the adjoint group by density in
the common torus. Thus the discrete assignment is \cite[Theorem 5.1]{piBad}.
Every coherent multiset of relevant Jordan blocks gives one tempered
induction after removal of its real twists, by bounded branching and
\eqref{pi:linear-1}. In detail the enhancements of all blocks are lines and the compatible Levi
weight on a block of size \(j\) is \(hj/n\), so the restriction multiplicity is
one. Restoring the real centers in decreasing order gives exactly the usual
positive quotient, and irrelevant multisets give zero. This proves the
proposition.

Write \(T_D\) for the map on standard classes taking the induction of discrete
series and their twists to the corresponding inner induction when every
degree is divisible by \(d\), and to zero otherwise. The standard basis makes
this unambiguous. By the first identity \eqref{pi:inner-stability-3},
\begin{equation}\label{pi:linear-2}
\Theta_{T_D(P)}(t_D)=(-1)^{n-m}\Theta_P(t_0)
\end{equation}
on matching regular elements for every virtual \(P\). This normalization
already includes the common Kottwitz sign.

\subsubsection{The local arithmetic kernel}\label{pi:linear-s2}

Write the local Arthur parameter, with repetitions, as
\[
\psi=\bigoplus_i R_i\otimes S_{a_i}^D\otimes S_{b_i}^A,
\qquad r_i=\dim R_i,\quad k_i=d/\gcd(d,r_i),
\]
where \(R_i\) is an irreducible bounded Weil representation. The superscripts
refer to the Deligne and the Arthur triple; the superscript \(D\) is unrelated to
the division algebra \(D\).

\begin{theorem}\label{pi:linear-result2}
The local arithmetic kernel on this basic class vanishes unless
\begin{equation}\label{pi:linear-3}
\text{for every }i,\qquad
k_i\mid a_i\quad\text{or}\quad k_i\mid b_i .
\end{equation}
If \eqref{pi:linear-3} holds it is one irreducible representation times the retained line
\(\alpha_{\psi,h}\) in \eqref{pi:linear-1}. Its L-parameter is as
follows. In each summand omit the index and set \(w_0=1\) if \(k\mid a\).
Otherwise permute cyclically by \(-a\) within each successive interval of \(k\)
indices in \(1,\ldots,b\). Put
\[
L_j=a+w_0(j)-j,\qquad z_j=(j+w_0(j)-b-1)/2 .
\]
Take over all summands the direct sum of
\begin{equation}\label{pi:linear-4}
R|\cdot|^{z_j}\otimes S_{L_j}^D
\qquad (L_j>0).
\end{equation}
The character at the Arthur involution \(c=h_A(-1)\) of the local arithmetic kernel
is \(T_D(P)\), where \(P\) is the split product of the unitary Speh
representations specified by these rectangles.
\end{theorem}

\emph{The split computation.} On each Weil line the space \(V\) of the chart is a chain of
linear maps between multiplicity spaces. Thus the centralizer \(K\) of the semisimple
parameter is a product of general linear groups and the orbit stabilizers are connected. For
example their groups of units are opens in the endomorphism algebras of the
chains. There is one simple equivariant perverse sheaf per orbit, the extension
of the trivial system. Let \(p\) pair the conormal components under cotangent
rotation. Perverse Fourier transform is a bijection on these simple perverse sheaves. Its
support orbit for the sheaf of \(B\) contains \(pB\) in its closure by the
rotation of characteristic cycles, with the conventions of the conormal
calculation (\S\ref{pi:marked-characters-s2}). For the linear
cycles see also \cite[Theorem 3.3, \S4.3 and (4.15)]{LW}, undoing
the final automorphism in the twisted transform. Both assignments are bijections,
so the sum of all orbit dimensions shows that the two assignments coincide.

Write \(C_0=K e_D\) at the pair \((e_D,e_A)\). If a sheaf from \(B\) contributes then
\(C_0\subset\overline B\) and \(pC_0\subset\overline{pB}\), by the same
rotation, since a nonzero symbol at the smooth open point gives nonzero
rank on the component. The norm inequality \eqref{pi:marked-characters-1} is an
equality on \(C_0,pC_0\), is valid for \(B,pB\), and is strictly monotone under
a strict orbit drop in either coordinate. Hence \(B=C_0\). The leading module
is the trivial line by \eqref{pi:arthur-fibre-5}, the rule for the summands in the
L-packet.

For a single rectangle the corresponding standard quotient is the Speh
\(u(\delta_a,b)\), where \(\delta_a\) has parameter \(R\otimes S_a\). The
product \(P\) is unitary irreducible by \cite[Theorem 1(b), Corollary 1, pp.
5--7]{piBa2}, in the split case over an arbitrary nonarchimedean local field.
It is the Langlands quotient of the standard module of \(\Phi_\psi\) also for
several rectangles. Indeed induce the
separate quotient maps. The resulting product is a quotient of the product of
the standards. In the Grothendieck group this is the standard module for the union of
their Jordan blocks. To verify the leading constituent, expand each quotient in
standards. Its other terms have smaller squared norm of the real centers by the
positive order (\S\ref{pi:positive-quotient}). These norms add for the trace
metric when taking a union, so cannot change the coefficient one of the
combined leading quotient. This proves the assertion without requiring the
original factors to be positively ordered relative to one another.

\emph{Transfer and the surviving term.} By the second identity
\eqref{pi:inner-stability-3}, \eqref{pi:linear-2} and independence of
finite-length characters, the trace at \(c\) on the local arithmetic kernel of the inner form equals
\(T_D(P)\). Indeed every regular element on the inner group has a split match.
Pairing with arbitrary regular tests and then using the cutoff
(\S\ref{pi:stability-s1}) gives equality of distributions. By
\eqref{pi:linear-1} every occurring inner multiplicity space is a multiple of
the \emph{same} line, so the trace cannot cancel nonzero members. A nonzero
\(T_D(P)\) is a single irreducible representation up to sign by \cite[\S2.5, Theorem 2.5]{iibBR}
for unitary representations in positive characteristic. Its hypothesis of
nonzero restriction to the matching set is equivalent to \(T_D(P)\ne0\) by
\eqref{pi:linear-2}, the cutoff and independence. This use only determines the
number of members and their multiplicity. We determine occurrence, the
individual parameter and the sign next.

Use \cite[Theorem 1(ii), (1.1), pp. 2--3]{piLM}, on the \emph{split} group. In
increasing order the rectangle has segments with starts \(j-(a+b)/2\) and ends
\(j+(a-b-2)/2\), for \(1\le j\le b\). Take a common twist of the cuspidal if
the grid is half-integral. The starts and ends are strictly ordered, so the
ladder theorem applies after reversing both orders. Matching start \(j\) with
end \(w(j)\) gives length \(a+w(j)-j\) and center \((j+w(j)-b-1)/2\), with
coefficient \({\rm sgn}(w)\). Reversing both orders and inverting the
permutation preserve its sign. A negative length kills the term and zero gives
the unit.

The surviving permutations require \(w(j)\equiv j-a\bmod k\), including at zero
lengths. The residues in \(1,\ldots,b\) have a common multiplicity with an
excess one on a cyclic initial interval of length \(b\bmod k\). If this
interval is nonempty it has a unique starting point and cannot be invariant
under a nonzero translation. This proves necessity in \eqref{pi:linear-3}. When
\eqref{pi:linear-3} holds the fixed \(w_0\) has nonnegative lengths and is
the unique matching increasing in each residue. For any inversion inside one
residue, interchange the images. The larger length decreases and the smaller
increases by the same amount, strictly inside their old extremes, so
admissibility persists and the sum of cubes strictly decreases. Sorting thus
gives \(w_0\) as unique minimizer.

The multiset of exponents of the semisimple parameter is unchanged by the
matching: at each lattice
location the number of covering intervals is the number of starts up to it
minus the number of ends strictly below it, valid also for lengths zero. A
string of length \(L\) and center \(z\) contributes \(Lz^2+(L^3-L)/12\) to its
squared norm, with an additional factor \(r\) on this Weil line. Thus the
product of the \(w_0\)'s gives the \emph{unique} maximal norm of the real
centers. This is the absolute trace metric and the same inequality
applies to the simple constituents by the strict Langlands order. Consequently
the simple head of that term has coefficient \(\prod_i{\rm sgn}(w_{0,i})\),
even with repeated Weil types. This proves nonvanishing, identifies the member
by \eqref{pi:linear-4} and computes its sign.

Finally \eqref{pi:linear-1} gives at \(c\) the factor \((-1)^{(b-1)t r a b/d}\)
on a compatible rectangle. It is \(+1\) when \(k\mid a\). Otherwise \(k\mid b\)
and the permutation sign is \((-1)^{(k-1)ab/k}\). For odd \(k\) the exponents
are even since \(b\) is odd or \(b/k\) is even. For even \(k\) both \(t\) and
\(r/\gcd(d,r)\) are odd and \(b\) is even, giving equality. Thus the sign is
exactly the retained action of the Arthur involution. This proves the theorem.
\hfill\(\square\)
\space

\section{Enhancements and Arthur packets of split classical groups}\label{pi:labels}

Transfer at \(s\) reduces to bounded parameters
(\S\ref{pi:marked-transfer}). For the split classical groups we then
identify the enhancements of the regular kernel with the sign characters of
the Whittaker-normalized classical tables. Lengthening the Jordan blocks
reduces this to an elliptic calculation on a fixed set of tests
(\S\ref{pi:classical-labels}), which is carried over from close local fields
of characteristic zero (\S\ref{pi:classical-fields}). As a consequence the
local arithmetic kernel on the quasi-split form agrees with the Arthur--Mœglin
packets (\S\ref{pi:classical-arthur}). The even orthogonal groups are
compared on tests invariant under the outer automorphism, with a separate rule
selecting one of two outer mates.

\subsection{Reduction of transfer at \(s\) to bounded parameters}\label{pi:marked-transfer}

An endoscopic character identity at \(s\) for local arithmetic kernels
follows from the corresponding identities for bounded parameters on the same
tests, by analytic continuation in the real part of the parameter
(Proposition~\ref{pi:bounded-transfer}). This one argument serves standard
endoscopy on the split classical groups, transfer to pure inner forms and the
comparisons at \(s\) of \S\ref{iib:transfer}; it also applies to the
standard modules of the mixed tables, with their rule for tempered induction.

Take an inner form or a rigid inner twist $G_x$ and an element $s$ of finite order as in
\S\ref{pi:ordinary-stalks-s2}. Let $H$ be a quasi-split group
(possibly a product), with a fixed embedding of the parameter data
of $H$ taking a local Arthur parameter $\psi_H$ to $\psi$. Assume the following
compatibilities.
\begin{enumerate}[(i)]
\item On the Lie algebras fixed by the bounded parts the map
identifies the graded derived calculation for $H$ with that for
the $s$-fixed algebra in \S\ref{pi:marked-characters-s1}. It carries
the two triples to the two triples. Central summands in degree zero
are immaterial. Pair the opposite spaces by corresponding forms.
\item At a connected orbit $Y$ in that calculation use a graded
triple in the fixed group. The resulting L-parameter maps
to the one given by the same triple on $G$. Its real direction
maps to the target real direction modulo any fixed central
twist. The same embedding, including its bounded corrections,
is used when the real direction is multiplied by a complex
variable. Include a central twist in this variation if present.
\end{enumerate}
For a defining-space involution these conditions amount to keeping
both eigenspaces and the prescribed twists. Block diagonality gives
the fixed Lie algebra. Even on exchanged components of the unitary $L$-group negative
transpose carries each sign block to its dual since the signs are
self-inverse. Quadratic determinant corrections disappear from the
Lie algebra but must be kept on the varying parameters. In particular,
if an even orthogonal block has discriminant character $\delta$ and the
other defining block has odd dimension and determinant one, multiply the
\emph{whole} odd block by $\delta$ in a target of determinant one. This
changes its determinant to $\delta$ and leaves its adjoint action
unchanged; multiplying only the lines other than the middle line would
leave the determinant equal to one, which is wrong for nontrivial $\delta$.

\begin{proposition}[Reduction to bounded parameters]\label{pi:bounded-transfer}
Let $f_H,f_x$ be a pair of smooth compact tests. Allow fixed linear
averages of tests, for instance the even outer average. Suppose that
for each $Y$ the bounded character comparison
\[
 S_{H,\Phi_H(w)}(f_H)=
 \epsilon_x\sum_\eta {\rm tr}(s\mid\eta)
                 \Theta_{\pi_{x,\Phi(w),\eta}}(f_x)
\]
holds on a set of generic purely imaginary $w$ with a limit point.
Here $\Phi(w)$ and $\Phi_H(w)$ use the variation in (ii) from the
bounded polar Levi data, the enhancements \(\eta\) have the prescribed central weight,
and $\epsilon_x$ is a fixed normalization, including the Kottwitz
sign when required. For a constant family use its bounded identity.
Then the same identity holds for positive standards at $w=1$.
If both data satisfy the hypotheses of Theorem~\ref{pi:arthur-sign-result1},
we obtain
\begin{equation}\label{pi:transfer-joint}
 S^{\rm Art}_{0,\psi_H}(f_H)=
 \epsilon_x\sum_{\pi}
 {\rm tr}(cs\mid E_{\pi,\psi}^\vee)\Theta_\pi(f_x),
 \qquad c=h_A(-1).
\end{equation}
In general the same assertion holds with $\delta_\psi s$
as insertion on the right, retaining the relative sign on the
left. It suffices to assume the bounded comparisons on the connected
orbits where \eqref{pi:marked-characters-3} is nonzero.
\end{proposition}
\begin{proof}
For one orbit write $wY_0$ for the varying exponent. At generic
imaginary $w$ the full centralizer is exactly that in the polar
Levi. Indeed after a Frobenius power clearing the diagram and
centralizing inertia, simultaneous eigenvalues in a faithful
representation have the form $a_iq^{-mw b_i}$ with $|a_i|=1$
and $b_i$ the real grades. Distinct grades can collide only on
a locally finite set. Every symmetry therefore preserves the
grading. This also covers a central direction.

The comparison of enhancements in \S\ref{pi:ordinary-kernel-s2} uses just
this equality and the fixed central Newton lift. The element $s$ stays in the Levi. By \eqref{pi:chambers-4} or
\eqref{pi:rigid-weights-5} the two sums are induced from the Levi sums at $s$, zero throughout if the required lift is absent.
Use a suitable enlargement for a rigid object. The same argument
for standard modules in a mixed table uses its tempered
restriction rule. In compact sections a fixed test involves
finitely many fixed spaces and valuations, so the two traces are
finite sums of exponentials even for incommensurable grades.
The identity theorem gives the standard comparison at $w=1$,
without irreducibility at specialization.

Finally the indicator and the affine section in
\eqref{pi:marked-characters-3} on $H$ are exactly those in the
$s$-fixed space by (i). If several connected orbits give one full
orbit, add the coefficients of their indicators by additivity of
compact Euler characteristic. Keep the calculation indexed by the
connected orbits until the corresponding virtual characters have been
identified. Apply \eqref{pi:marked} first at the identity on $H$,
substitute the standard identities just proved, and apply
\eqref{pi:marked} on $G_x$ at $s$. This proves the comparison
with relative signs. Where \eqref{pi:sign} applies we obtain
\eqref{pi:transfer-joint}. On outer-invariant tests this gives the
sum of the coefficients over each outer orbit, as in
Proposition~\ref{pi:label-recovery}.
\end{proof}

When \eqref{pi:sign} holds the insertion on the right of
\eqref{pi:transfer-joint} is \(cs\). To obtain the trace of \(s\) itself,
apply the proposition to the element \(cs\), with its own endoscopic datum and
fixed space. This is the form needed in \S\ref{iib:transfer}, where the trace
does not contain \(c\).

For central $s$ the standard comparison is the central
scalar times \eqref{pi:inner-stability-3}. For the split classical
data and the indicated pure forms the smooth comparisons are
\eqref{pi:classical-transfer-2} and \eqref{pi:pure-labels-3}.
The pinned twisted comparison \eqref{pi:twisted-transfer-1}
supplies the identities for standard and stable sums in its range, including
the fixed nonsplit even target. For a symmetry carrying the lift to a
multiplier twist, \eqref{pi:transport-3} gives the covariance of the
corresponding operator.
\space
\subsection{Enhancements from one discrete parameter}\label{pi:classical-labels}

We compare the enhancements of the regular kernel with the sign characters
of the Whittaker-normalized classical tables by one argument for the split
symplectic and special orthogonal groups, including the pure orthogonal forms
of \S\ref{pi:pure-labels}. Lengthening a Jordan block by two preserves the
enhancement (Proposition~\ref{pi:classical-labels-result1}); repeated
lengthening reaches a discrete parameter whose Jordan blocks have strictly
superincreasing sizes, where one translation operator separates all the
signs by its eigenvalues (\S\ref{pi:classical-labels-s2}). The same
lengthening on the classical side is a Jacquet module calculation
(\S\ref{pi:classical-labels-s3}), and the enhancements then descend along
the chain (\S\ref{pi:classical-labels-s4}).
Work with the actual sign group of the complex dual $\widehat G$ at the
fixed central character. In even dimension compare on outer
orbits, keeping compatible placements until the last step.

\subsubsection{Lengthening one Jordan block}\label{pi:classical-labels-s1}

First let the bounded $\Phi$ consist of Jordan blocks $R\otimes S_a$ of good parity
with the symmetry of the defining representation, $R$ an irreducible
bounded Weil representation and $S_a$ the $a$-dimensional irreducible representation of the Deligne
${\rm SL}_2$.
The multiplicity groups are orthogonal. Their determinant signs
generate the character group, subject to the ambient determinant
relation for special orthogonal $\widehat G$, since every character of a
subgroup of a sign group extends. Replace one copy by the length
$a+2$, assumed absent on this line. This gives $\Phi^+$ on adding
$\dim R$ hyperbolic directions to the smooth group. Multiplying
the two new signs, omitting an empty factor, surjects onto the
old group, respecting the determinant equation and sending the
scalar to the old scalar. Write $\eta^+$ for inflation, $\rho$
for the linear cuspidal of $R$ and $x=(a+1)/2$.

\begin{proposition}\label{pi:classical-labels-result1}
With the induced Whittaker data and the indicated Levi placement,
\begin{equation}\label{pi:classical-labels-1}
[\,\rho|\det|^x\rtimes\pi(\Phi,\eta'):
\pi(\Phi^+,\eta^+)\,]
={\bf1}_{\eta'=\eta}.
\end{equation}
This counts composition factors. A different semisimple parameter gives zero.
\end{proposition}
\begin{proof}
The polar rule of \S\ref{pi:ordinary-kernel-s2} gives the old
enhancement $\eta'$ on the standard module. Its vector $v$ has two detached
endpoints at $-x,x$ with connected linear centralizer. Reattaching
them to the chosen Jordan block gives the bounded open on this semisimple parameter:
the form on the extended Jordan block restricts nondegenerately to the
middle degrees and pairs the endpoints hyperbolically.

On the $R$-line let $W_p$ denote the multiplicity in degree $p$.
After removing the form on $R$, put
\[
 B_p(y)(u,u')=\langle u,y^{2p}u'\rangle,\qquad
                  u,u'\in W_{-p},\quad p\ge0
\]
on its integral or half-integral grid. This form is symmetric by
skew adjointness and good parity. By the string isomorphisms it is
nondegenerate on the open and at $v$ except for $p=x$, even with
longer Jordan blocks present. The determinant of its orthogonal frame
torsor gives an equivariant system $D_p$ on its nondegeneracy open,
trivial in dimension zero. On the bounded orbit its character is
the product of signs at lengths $\ge 2p+1$, by restriction to
$W_{-p}$. At $v$ the same holds for the old Jordan blocks if $p\ne x$.

Thus a sign at length $2p+1$ is $D_pD_{p+1}$. Inflation replaces
the selected sign by $D_{x-1}D_{x+1}$, inserting the trivial sign
at an empty length if necessary. No other old sign involves $D_x$.
The resulting rank-one system extends across $v$ on a smooth open
with fiber $\eta$. Therefore the unshifted intersection stalk is
just $\eta$ in degree zero. Apply \eqref{pi:ordinary-stalks-2}.
An improper centralizer element exists exactly for an odd-dimensional
Jordan block, equivalently for the corresponding degree-zero orthogonal
type since opposite degrees have determinant one together. The
number of orientations is unchanged. Simultaneous outer transport
preserves the signs and gives the other placement when needed.
\end{proof}

\subsubsection{Separating the signs on the quasi-split group}\label{pi:classical-labels-s2}

Order occurrences by increasing length on each line. Prescribe
strictly increasing final lengths of the same parity, at least
the original ones, so large that their weighted sizes
$m_i=(\dim R_i)a_i^{\rm final}$ satisfy $m_i>\sum_{j<i}m_j$
in one such total ordering. Work backwards towards these destinations
in steps of two. Later Jordan blocks are already beyond the destination
and earlier ones are no longer than the moving one. Thus every
step is legal, and the final parameter $\Lambda$ is discrete with
unchanged determinant and the old exponent on every copy.

On the quasi-split list use $A$ for the signs modulo center and put
$X_s=\sum_\eta\eta(s)\Theta_{\pi_\eta}$. Enlarge to rank at least
five. For $\widehat G$ odd orthogonal, symplectic or even orthogonal use
respectively the defining module, primitive exterior square or
exterior square $V$. These highest short-root modules kill the
center. On the strongly regular elliptic set let $M_V$ sum the
translations by the torus weights of $V$ with multiplicities. By
\eqref{pi:stable-action-3}--\eqref{pi:stable-action-4} this is
tensor multiplication on dual enhancements. Hence
\begin{equation}\label{pi:classical-labels-2}
M_V X_s= {\rm tr}(s\mid V) X_s .
\end{equation}
The eigenvalues are $t_s=\sum_i\pm m_i$ in the first case and
$(t_s^2-\sum_i m_i)/2$ in the exterior cases, less one for the
primitive part. The strict inequalities recover the signs from
$t_s$, and from its square up to the allowed common reversal.
Impose the determinant equation where applicable. These eigenvalues
are simple on the packet span by elliptic independence. Thus any
assignment of enhancements to the same members satisfying this equation with the
same Whittaker normalization agrees: the generic coefficient fixes the
scale of each eigenvector. The argument works on outer averages
with pinned invariant data. The outer action transports kernel and
Whittaker data and preserves the determinant characters, so either
fixes each member or pairs two independent lists sign by sign.

\subsubsection{The mixed Jacquet calculation}\label{pi:classical-labels-s3}

The corresponding mixed tempered table satisfies
\begin{equation}\label{pi:classical-labels-3}
\pi^{\rm en}(\Phi^+,\eta^+)
\text{ occurs in }
\rho|\det|^x\rtimes\pi^{\rm en}(\Phi,\eta).
\end{equation}
Use some compatible representatives, with residual even dimension
at least four. We use the following results, in the following order of extraction.

For the quasi-split list use \cite[\S\S1--3, (5.2), (5.6) and
Proposition 5.7]{piXu}. Take $b=1$, $A=B=(a-1)/2$, $\zeta=+$
also for $a=1$. Moving the last copy gives order (P) for both
lists. Take a single strictly dominating discrete list, repeating
the signs. These are precisely the two pullbacks under multiplication
across copies. For odd orthogonal dual take the determinant-one
representative modulo reversal. The correction of \cite[Definition 5.2]{piXu}
is trivial since it would require an even $b$. For the other pure
class use \cite[\S3.6, (2) and the following paragraph, pp.~10--11]{piMR}
on good-parity tempered lists. There all the lengths, on all cuspidal
lines together, are ordered decreasingly, and the orders for $\Phi$ and
$\Phi^+$ can differ across lines: a block of length $a+1$ on another line
comes before the moving block in one and after it in the other. We
therefore treat the two targets separately. For each of them order the occurrences by
decreasing length, breaking ties on each cuspidal line in the same way for
both targets, with the moving occurrence first among the occurrences of
its length. For each of the two orders choose its own increments $2T_j$,
with $T_1\gg\cdots\gg T_\ell$. On both discrete lists the character is
pulled back by multiplying the signs over each set of repeated copies.

In both prescriptions, on each cuspidal line the smallest Jordan block acts
first, and the largest is leftmost in functional composition
\cite[proof of Proposition~8.5]{piXu},
\cite[Lemma~3.1.3]{piMoe}. The extractions on an individual Jordan block
are read downwards, from $(a^{\rm dom}-1)/2$ to $(a^{\rm target}+1)/2$
inclusive. For an irreducible cuspidal representation $\sigma$ of a
general linear group write $J_\sigma$ for the extraction of $\sigma$ from
the linear factor of the normalized Jacquet module, on
semisimplifications. This operation preserves nonnegative classes.

We need the following commutation of these operations on classes. Let
$\sigma,\tau$ be distinct cuspidal representations that are not linked.
Take the Jacquet module with their two linear factors joined, and
decompose its class with respect to the joined general linear group and
the residual group. By transitivity of Jacquet modules, a constituent
that contributes to either order of extraction has linear cuspidal
support $\{\sigma,\tau\}$. There is exactly one irreducible
representation of the joined linear group with this support, namely
$\sigma\times\tau=\tau\times\sigma$ \cite[Theorems~4.2 and~6.1]{piZe},
and by the geometric lemma \cite[Theorem~1.2 and \S1.6]{piZe} each of
its two ordered extractions has multiplicity one. Hence $J_\sigma$ and
$J_\tau$ commute, including the multiplicities of the residual
constituents. In even orthogonal dimension the residual space has
dimension at least four here, also after both extractions. Restriction
from the full orthogonal group then involves a single parabolic double
coset, with the same unipotent radical, so the calculation passes to
outer orbits without a terminal summand.

For the other pure class we now put the two calculations over a common
discrete parameter. Index the occurrences by $i$, keeping their
identities when lengths change. On each cuspidal line their increasing
order is the same for the two targets, by good parity, the absence of the
length $a+2$ on the moving line and the convention for ties; their orders
across different lines may differ. Write $d_i^0$ and $d_i^+$ for the
lengths of the occurrence $i$ in the two discrete lists just chosen, for
$\Phi$ and for $\Phi^+$. Both are strictly increasing in this order on
each line. Choose lengths $c_i>\max(d_i^0,d_i^+)$ of the same respective
parities, strictly increasing on each line, and let $\Phi^\sharp$ be the
resulting discrete parameter, on an enlargement by hyperbolic planes in
the same Witt tower. The characters $\eta$ of $\Phi$ and $\eta^+$ of
$\Phi^+$ pull back to one character $\eta^\sharp$ of the sign group of
$\Phi^\sharp$, since multiplication
over copies followed by multiplication over the two parts of the moving
block is multiplication over all its original copies. The determinant
relation and the scalar are unchanged.

For $e\in\{0,+\}$ first lower each $c_i$ to $d_i^e$ in steps of two, line
by line, and on each line from the smallest occurrence to the largest. At
a step $L\mapsto L-2$ we have $L>2$, and the length $L-2$ is vacant on
that line: the smaller occurrences have already reached strictly smaller
destinations, and the larger ones are still above $L$. Thus every
intermediate parameter is discrete. For the current parameter $\Phi'$,
its shortening $\Phi'^-$ and the character $\eta^\sharp$ transported to
them, the calculation following (1) in the proof in
\cite[\S3.4, p.~9]{piMR} gives
\[
 J_{\rho_i|\det|^{(L-1)/2}}[\pi^{\rm en}(\Phi',\eta^\sharp)]
 =[\pi^{\rm en}(\Phi'^-,\eta^\sharp)],
\]
where $\rho_i$ is the linear cuspidal representation of the occurrence
$i$. In even dimension we keep the restriction convention fixed above.
Then apply \cite[\S3.6, (2)]{piMR} from the list of lengths $d_i^e$ to its
own target.

Arrange the two resulting words in the same order of lines; this uses
only commutations of letters on different lines. On each line join the
two downward strings of each occurrence, taking the occurrences from the
smallest to the largest. This is possible: if $i$ precedes $j$ on the
line, the string of $j$ from $c_j$ to $d_j^e$ has all its exponents at
least $(d_j^e+1)/2$, whereas the string of $i$ from $d_i^e$ to its length
in the target has all its exponents at most $(d_i^e-1)/2$, and the gap is
at least two since $d_j^e\ge d_i^e+2$. All the required interchanges are
therefore allowed by the commutation just proved. We obtain one downward
string per occurrence from the common enlarged member
$\pi^{\rm en}(\Phi^\sharp,\eta^\sharp)$, as on the quasi-split list.

The word for $\Phi$ is obtained from the word for $\Phi^+$ by inserting
the single letter $\sigma=\rho|\det|^x$ at the end of the moving Jordan
block. Every later letter on the same cuspidal line has exponent at least
$x+2$, since the moving copy was the last among equal Jordan blocks and
the length $a+2$ was absent. Letters on different lines are not linked
to $\sigma$ either: the base cuspidal representations are unitary, and a
real power relating two of them would have exponent zero. Commuting the
inserted letter to the end and applying the two prescriptions to the same
enlarged member gives
\[
 J_\sigma[\pi^{\rm en}(\Phi^+,\eta^+)]=[\pi^{\rm en}(\Phi,\eta)]
\]
in the convention fixed above.

It remains to pass from classes to an actual map. Take the summand of
the Jacquet module on which the Bernstein center of the linear factor
acts through the point of $\sigma$, that is, its generalized eigenspace
for this point. On a module of finite length the finitely many distinct
central characters are separated by a single central operator, so this
summand is a quotient as well as a submodule. The point fixes the actual
cuspidal support, a singleton, so every linear constituent of the summand
is $\sigma$. The equality of classes just proved shows that the summand is
nonzero and that each of its residual constituents belongs to the
prescribed orbit; for outer averages this follows by positivity, after
choosing a representative upstairs with nonzero summand. A simple quotient
of the summand therefore has the form
$\sigma\boxtimes\pi^{\rm en}(\Phi,\eta)$ for compatible representatives,
and normalized Frobenius reciprocity embeds the enlarged member in the
induction of \eqref{pi:classical-labels-3}.

\subsubsection{Descending the enhancements}\label{pi:classical-labels-s4}

Given bijections, without enhancements, on this finite chain reflecting
occurrences, it suffices to identify the enhancements of the final discrete
parameter.
Indeed \eqref{pi:classical-labels-3} and
\eqref{pi:classical-labels-1} force each preceding enhancement. The
empty and dimension-one residual data and split binary torus need
only their trivial component quotient. To reduce to good parity
remove dual pairs, including half the multiplicity of each
wrong-symmetry self-dual type. Their linear and symplectic
centralizers are connected and contribute no determinant sign.
Restore them by unitary induction. Use \S\ref{pi:ordinary-kernel}
and the rule following \cite[Proposition 5.7]{piXu} on the
quasi-split side. On the other pure form realize $s$ on the
good residual group and put the dual pairs on its positive block.
Transfer commutes with induction with equal Kottwitz signs by
\cite[\S\S2.1, 3.6]{piMR}. Fourier inversion of the induced virtual characters
gives the same rule for enhancements. An unsupported central character gives
an empty list. Finally apply the result in each polar Levi and
take positive heads, transporting the placements together.
\space
\subsection{Close local fields}\label{pi:classical-fields}

We compare the split classical groups over \(F=\mathbb F_q((t))\) with the
same groups over close local fields of characteristic zero, where the tempered
endoscopic classification is known. The Kazhdan isomorphisms of Hecke algebras
of fixed level \cite{piKaz,piGa1,piGa2} carry each bounded L-packet onto the corresponding packet,
preserving inductions and the Whittaker normalization
(Theorem~\ref{pi:classical-fields-result1}); together with the elliptic
equation (\S\ref{pi:classical-fields-s5}) this identifies the enhancements on
the two sides (Theorem~\ref{pi:classical-fields-result2}).

Let the local function field be \(F=\mathbb F_q((t))\), of any positive
characteristic. Use the split
Chevalley groups \({\rm Sp}_{2n},{\rm SO}_{2n+1},{\rm SO}_{2n}\), their
standard Levis and complex smooth representations. Use the mixed-characteristic
\emph{tempered} local endoscopic classification, with the Whittaker
normalization, in even orthogonal dimension modulo the pinned outer involution
on both sides. Work along any sequence of characteristic-zero fields \(F_i\)
with chosen isomorphic truncations of precision tending to infinity, matching
uniformizers and pinned data. The Weil copies are Deligne's via the
corresponding truncated triples, up to simultaneous conjugation
\cite[\S2.1, (2.1)]{piGa1}. They preserve
tensor operations, Frobenius degree and inertia at each fixed ramification
bound. One may enlarge every fixed level and precision used below. Assertions
on a tail for every such sequence give the corresponding sufficiently-close
statement by contradiction.

\begin{theorem}\label{pi:classical-fields-result1}
For any fixed finite list of bounded parameters, the fixed-level Kazhdan maps
carry each entire quasi-split packet bijectively to the endoscopic packet of its
Deligne copy, as a set, \emph{without} enhancements, preserving the Whittaker normalization.
They preserve normalized inductions of any finite list of fixed
representations, including their submodule lattices, and carry the polar head
to the corresponding polar head. The assertion for the even group is on outer
orbits. These are the representation-theoretic statements used in the comparison
criterion (\S\ref{pi:classical-labels-s4}); the criterion uses in addition the
elliptic equation for the transported virtual characters \(X_s\)
(\S\ref{pi:classical-fields-s5}).
\end{theorem}

\subsubsection{Hecke algebras of fixed level and occurrence}\label{pi:classical-fields-s1}

Here is the common fixed-level argument, also for the nonsplit
even factors needed in \S\ref{pi:stable-corners-s2}. For split
groups take $K_m$ principal of depth $m\ge1$ and use
\cite[\S2.3, Theorem 2.3 and Corollary 3.15]{piGa1}. Double cosets
match by Cartan translation with the two integral factors modulo
level. For pinned quadratic descent use the complex Hecke algebra
comparison of \cite[\S\S6.1--6.8 and A.10--A.13]{piLH3} with the
continuous representatives of Theorem 6.8. In either case inversion
and volumes in level units follow from the identity coefficients.
The maps commute with any fixed deepening, compact averaging and
pinned outer transport: check on finitely many generators of the Hecke algebra of level \(K_m\) by copying
their compact decompositions. Openness gives persistence of each
fixed inclusion and compactness in bounded charts gives coverage.
For pure twists we supply the required geometric comparison
separately in \S\ref{pi:pure-corners-s1}.

Hecke entries divided by volumes recover the fixed matrix
coefficients on all cosets. Since fixed vectors and fixed duals
generate the two irreducible representations, this preserves the $L^2$ and all
$L^{2+\epsilon}$ tests for compact center, and compact support
modulo center, allowing uniformizer translations on linear factors.
For linear cuspidals use \cite[Theorem 7.7 and the preceding
paragraph]{piGa1} with sufficient depth, restricting the Iwahori
maps by Corollary 3.15 and using \S\ref{pi:linear}.

For $P=MU$ take representatives $g_a$ of $P\backslash G/K_m$.
They persist by properness of the flag variety and smooth local
sections on translated big cells. In the split case use integral
flags. A compact section has coordinates in
$\tau^{{\rm pr}_M(P\cap g_aK_m g_a^{-1})}$. For finitely many
Hecke generators decompose their supports into right cosets,
multiply by each flag representative and factor into $p g_b k$.
All are finite chart conditions with bounded denominators. The
averaged Levi matrices, modulus and unramified variables therefore
copy. Finite generation follows from Bernstein finiteness,
as in \cite[\S4.1]{piGa2}.

One fixed level detects every constituent of an induction from
cuspidals, uniformly in unramified twists. Each constituent has
a cuspidal Jacquet subquotient at an associate Levi and these are
detected at a common level by the finite Weyl list. Choose small
boxes factoring in both radical orders. In smooth coordinates
adapted to the three tangent summands shrink a lattice until the
higher terms in multiplication and inversion are strictly contracting
after the linear part, in both fields. Lift a nonzero Jacquet
invariant by Levi averaging. Translate by a split central element
whose inverse contracts the opposite radical until the lift is fixed
by its box. Averaging in $U,M,\bar U$ order preserves the nonzero
Jacquet image. This proves detection.

With every constituent detected by $e$, each subquotient is generated
by its $e$-space by exactness. Taking generated span inverts the
correspondence between submodules and their \(e\)-parts since $ehD=eheD$ for $D\subset
eV$. Maps transfer by the same argument on graphs. Thus occurrences,
heads and socles copy. Transitivity and exactness give the assertion
for arbitrary fixed inducing irreducible representations by realizing them in cuspidal
inductions. This includes linear segments by their distinguished
submodules, then the Langlands quotients. The split binary torus
uses reciprocity and inversion.

\subsubsection{Testing the tempered member itself}\label{pi:classical-fields-s2}

Let \(\pi\) be any one fixed quasi-split tempered member and \(R\) the Weil representation
obtained by composing the semisimple parameter of \(\pi\) with the standard
representation, its \emph{standard semisimple parameter}. Its transfer \(\pi_i\) is tempered. We
show that the standard semisimple parameter \(R'_i\) of the endoscopic
parameter of \(\pi_i\) is the copy \(R_i\). Take the group of the same series
with a Levi \({\rm GL}_r\times G\) and a unitary linear supercuspidal twist
with parameter \(A\). Use \(z=q^{-s}\) on that linear factor. The opposite
composition scalar has the same divisor in the two fields.

For split Levis this follows from \cite[Theorem 6.1]{piGa1}.
Here is the uniform argument. Over $\mathbb C(z)$ the rational
intertwiner line at a common level with nonzero fixed vectors is cut out by finitely
many matrix equations by generic irreducibility. They copy by the
flag calculation. To normalize the operator, choose the value at one
compatibly with the level. Deepen the common congruence subgroup $K_m$ so
that it factors as $(N\cap K_m)(M\cap K_m)(\bar N\cap K_m)$ for $P=MN$,
and so that a nonzero vector $v$ of the inducing module is fixed by
$M\cap K_m$; the same then holds for the copied vector. Thus
$PK_m=P(\bar N\cap K_m)$, and its intersection with $\bar N$ is exactly
$\bar N\cap K_m$, so the section supported in $PK_m$ with value $v$ at
one is constant, with value $v$, on this box. Normalize the integral on
this section: its value at one after intertwining is $v$ times the volume
of the box, by the big cell factorization. This fixes the scalar. The
reverse operator is treated in the same way, with the reverse
factorization of $K_m$, up to measure constants independent of $z$.

Write \(J\) for the scalar of the opposite composition. From now on take the
divisor of the Plancherel function \(\mu\), so that
\(\operatorname{div}\mu=-\operatorname{div}J\) in both fields. Over \(F\) use
\eqref{pi:plancherel-1} on the inducing representation itself. For an
eigenvalue \(\alpha z\) of \(D_\chi\) the corresponding factor is
\[
 \frac{(1-\alpha z)(1-(\alpha z)^{-1})}
      {(1-q^{-1}\alpha z)(1-q^{-1}(\alpha z)^{-1})}.
\]
Over \(F_i\) the matching formulas are as follows.

\begin{itemize}
\item For
symplectic and even special orthogonal groups use \cite[Theorem 4.2(9),
Theorems 4.4(12), 4.5, \S9 and Theorem A.2(3)--(4)]{piCZ}. In even dimension
the last theorem is the \emph{weak} special orthogonal formulation. The full
orthogonal operator restricts to the connected parabolic operator on each old
summand, since both radicals are unchanged, so there is no doubling of the
divisor.
\item For
odd special orthogonal groups use \cite[\S4.2 and Lemma 4.3]{piIsh} on the
split group. Compose the two normalized operators with last parabolic equal to
the first. Apply the composition identity at all unitary twists of this bounded
Levi parameter, hence as a rational identity. The two normalizing factors have
divisors of \(L(0)/L(1)\) on the two opposite dual radical spaces. The epsilon
ratios are units.
\end{itemize}

These yield the same paired determinant expression with \(R'_i\) by telescoping
the Deligne strings as in the proof of \eqref{pi:plancherel-1}. In the dual
radical the extra summand beyond the tensor with \(R\) is
\(\operatorname{Sym}^2 A\) for the odd orthogonal group and \(\bigwedge^2 A\)
for the other two, with variable \(z^2\), by writing the isometry algebra on
two dual isotropic blocks and the residual space. Its contribution is identical
under the linear comparison. Subtract it. The remaining divisor is
\[
(2-[q]-[q^{-1}])\sum_{\alpha}[\alpha^{-1}],
\]
where \([q]\) in the operator means dilation, and \(\alpha\) runs through the
geometric Frobenius eigenvalues on \((R^\vee\otimes A)^I\) with multiplicities.
The same description holds in the other field. On each infinite \(q\)-orbit the
operator is injective on finite support, by looking just beyond an extreme
coefficient. Thus all these eigenvalue multisets agree under Deligne transport.

Use one test for every irreducible Weil summand \(B\) of \(R\), removing a real
norm twist to get \(A\) and restoring it in the variable. The multiplicity of
one with the restored twist is \(\dim\operatorname{Hom}_{W_F}(R,B)\), since
Frobenius is semisimple. The resulting multiplicity lower bounds on the mixed
side already exhaust the dimension. This proves \(R'_i\simeq R_i\) without
ramification bounds on unknown mixed parameters. A trivial or torus residual
group needs no test.

The bounded completion of a linear semisimple parameter is unique (successively remove
strings with extreme real exponent). The multiplicity-space forms are then
unique up to isometry over \(\mathbb C\). Orientation is immaterial for the
even orbit statement, and the scalar \(-1\) corrects determinant in odd
orthogonal dimension. We have proved inclusion in the desired packet.

\subsubsection{Counting and the Whittaker normalization}\label{pi:classical-fields-s3}

For the mixed tempered bijection on the quasi-split form use
\cite[\S2.3, Desideratum~2.1(2)--(4) and Remark~2.2]{piAt1}, with its
equivalence convention for even orthogonal groups. The generic member for the
chosen Whittaker datum has trivial enhancement by
\cite[Theorem~17.3]{piCun}, which proves statement (4) of
\cite[Conjecture~17.1]{piCun} in this case. For the character identities
(2)--(3) of that statement use the same theorem, with the restriction
convention of \cite[Definition~17.4]{piCun} for orthogonal groups as in
\S\ref{pi:classical-arthur-s1}. See also \cite[p.~2 and Theorems~2.4
and~3.1]{piAt1} for the existence of the generic member and its trivial
enhancement. For the extension by positive heads use the Langlands
classification, as in \cite[\S2.3, Desideratum~2.1(5)]{piAt1}. The
quotient of the multiplicity sign group relevant to the quasi-split form is
identical over the two fields. On the equal-characteristic side the regular kernel
(\S\ref{pi:ordinary-kernel}) gives exactly its character list. In even
dimension an improper automorphism of the parameter acts trivially on these
characters: on the good parts it acts by orthogonal conjugation in each
multiplicity space, on the other parts the centralizer is connected. If there
are two orientations the simultaneous pinned outer operation interchanges them
sign by sign, by functoriality under the pinned isomorphism. The Kazhdan maps
commute with that operation. Hence the inclusion is an injection on finite
lists of \emph{equal cardinality} and so is onto. In particular every required
mixed member occurs at the chosen fixed level. The same holds for all
representatives of each outer orbit since that level is outer invariant.

Only \emph{nongenericity in one direction} is needed. Here is the proof. Choose
\(K_m\) detecting the given irreducible representation \(V\), and a pinned nondegenerate character
\(\chi\) on the positive radical \(U\) of the Borel, with matching additive
characters on every fixed fractional-ideal quotient eventually. A nonzero
Whittaker functional on a copy must be nonzero on some \(tV^{K_m}\) by Iwasawa
and normality, using the corresponding spaces there. Necessarily \(\chi(t(U\cap
K_m)t^{-1})=1\). This imposes fixed lower valuation bounds on the simple roots
of \(t\), since the congruence projections are exactly the simple ideals.
Subtract nonnegative integral multiples of the separate fundamental coweight
rays, made integral in the split group lattice, to bring each valuation into a
bounded interval still above its lower bound. Modulo torus units in \(K_m\)
this leaves a \emph{finite} list \(t_0\) in the semisimple case, copied to all
the fields. For the residual dominant translation \(z_0\),
\[
\Lambda(t_0 z_0 v)=\Lambda(t_0 e_{K_m} z_0 v),
\qquad v\in V^{K_m}.
\]
Indeed \(z_0 v\) is fixed by the opposite congruence radical and torus, and the
remaining positive average preserves this value. Thus some finite test \(t_0
V^{K_m}\) must be nonzero under the functional.

If \(V\) is nongeneric over \(F\), every vector in those finitely many spaces
is zero in the twisted coinvariants. Some single sufficiently large compact
open \(U_1\) in the exhaustion of \(U\) kills them all by \(\chi\)-averaging:
use finite bases and the filtered colimit of the compact coinvariants. One can
take \(U_1\) a torus dilation of the integral radical. These finitely many zero
vector relations transfer. In fact the averages of translates of
\(K_m\)-vectors are finite sums over a finite quotient by an open stabilizer
and character kernel. Their terms are fixed at one deeper principal level, so
the relations are matrix equations in the Hecke algebra of that level on the image of the
\(K_m\)-idempotent. Split root coordinates, the compact measures and the
bounded character values match there. This precludes mixed genericity. Since
each of the two lists has exactly one generic member for its datum, the
generic members correspond and the two Whittaker normalizations agree.

The polar assertion now follows from the fixed induction calculation. In even
dimension retain the actual parabolic before taking simultaneous outer orbits,
in particular the two terminal placements and the full split torus when
present. One may put the last real coordinate nonnegative by that outer
operation. The positive linear blocks and the residual tempered data then give
the usual unordered-orientation formulation.

\subsubsection{Rational classes on a fixed chart}\label{pi:classical-fields-s4}

For an embedding $j:T\to G$ of a maximal torus the signed permutation lattice
$X_*(T)$ is a sum of inductions of the trivial or sign lattice
of each coordinate stabilizer. In the latter case the factor is
$\operatorname{Res}_{L/F}\operatorname{Res}^1_{E/L}\mathbb G_m$
for a separable quadratic $E/L$. Call such orbits negative. Local
duality gives one bit of $H^1(F,T)$ per negative orbit and none
else, since the coinvariants on the factors are $\mathbb Z/2$ or
$\mathbb Z$. The rational classes at a strongly regular $t$ are
the kernel on these bits by the transporter sequence. There is
no condition for $\mathrm{Sp}$ and the sum is even for semisimple
$\mathrm{SO}$ by its even-sum coroot lattice. For these semisimple groups
ellipticity means that every orbit is negative, since a positive orbit
supplies a split direction and a negative orbit has no invariant
cocharacter. For a binary torus, the special orthogonal group of a plane,
the map on torus cohomology is the identity and the rational fiber is a
singleton; ellipticity modulo its center is automatic in that case.
Weight translations in
\eqref{pi:stable-action-4} thus use coordinate sums modulo two
on each orbit. In type \(D\) with a single negative orbit there is only one
class in the kernel, and retaining the extra ambient bit would double the
count; with two negative orbits their simultaneous flip is the nonzero class.
In residue characteristic two the sign lattices are still integral and the
quadratic extensions here are separable.

We record the comparison of embeddings and pairings once for all
these classes and the absolute factors below. Choose embeddings
$j_a$ realizing them in a common finite Galois diagram.
A separable integral primitive polynomial copies at increasing
precision. Irreducibility persists since bounded factorizations
would have a limiting factorization by compactness of the
coefficient boxes. Hensel at the distinct roots copies the
automorphisms and subfields, with multiplication determined by
uniqueness. Valuations on fixed nonzero elements persist by norms.
Over the ring of converging sections on a tail this is a finite
étale Galois algebra: the determinant splitting its tensor square
is invertible at the limit. The scheme of embeddings of the given
type is smooth by descent of $G/T_{\rm sp}$ with the right Weyl
action. Thus the embeddings, torus points and then geometric points
of their torus torsors lift by smooth charts and Hensel at a
fixed nonzero minor. This works also with a continued pure cocycle.
Root and Weyl inequalities persist, and the same ratios of these points
give converging transporter cocycles on a common small torus ball.

A converging multiplicative two-cocycle on this finite diagram has
eventually constant local Brauer invariant. Its crossed product of
degree $d$ is at the limit isomorphic to a cyclic algebra of the
same degree for the unramified field with a fixed uniformizer
power and Frobenius, by the local invariant theorem. Both extend
as Azumaya algebras since the multiplication determinant for the
algebra times its opposite stays invertible. Their isomorphism
scheme is smooth, being étale locally a $\mathrm{PGL}_d$-torsor,
so the isomorphism lifts. This includes $p\mid d$.

For a dual component or a finite dual Weil cocycle take the
connecting lattice cocycle of degree one or two by the exponential
sequence. Cup with the torus cocycle or torus point respectively,
using \cite[\S\S3.1--3.3, (3.3.1)--(3.3.2)]{piKot1} with common
reciprocity. The fixed lattice cochains give exactly the converging
two-cocycles above. Thus Tate pairings and finite torus characters
copy. Testing against each dual norm-one component identifies
every bit including zeros. The kernel count exhausts the copied
classes. In particular this argument needs no division by two.

\subsubsection{From mixed character identities to the elliptic
equation}\label{pi:classical-fields-s5}

Apply this to the discrete parameter \(\Lambda\) with separated lengths in the
calculation of \S\ref{pi:classical-labels-s2}. For every \(s\) in its sign
quotient, the mixed virtual character satisfies
\[
M_V X^{\rm en}_{s,i}
=\operatorname{tr}(s\mid V)X^{\rm en}_{s,i}
\]
on the strongly regular elliptic set of the mixed group. Indeed apply
\cite[Theorem 4.1(2), (4.2)]{piXu} with trivial Arthur factor. At a fixed
invariant the transfer of a stable distribution has, term by term, the
rational-class character obtained by mapping the endoscopic element to the dual
torus of the matched class. This is the Weyl integration calculation and
variation of transfer factors in Hansen--Kaletha--Weinstein, (A.1.2)--(A.1.4)
and Lemma A.1.1~\cite{piHKW}, here just for the group and itself. Equivalently
on small regular charts the orbital tests on the different classes enter a
matching stable orbital sum with these ratios and identical densities. The
torus element is conjugate to the lift of \(s\) in the dual up to center,
inversion and, for the outer average, improper transport. The weight sum on
this character is the trace in \(V\) in every case. The weights kill the center
and the representation is self-dual and invariant under the indicated outer
operation. Terms with no match vanish throughout the stable class. In even
dimension apply the identity to symmetrized tests, which just averages the
formula with its outer transport. No statement about a preferred orientation is
used.

Use finitely many elliptic invariants giving full column rank
on the original discrete span by \S\ref{pi:stable-action-s3},
and include all their rational classes. Shrink one probability ball
per torus until the original characters are constant on every class.
For each embedding $j_a$ multiply this ball by a transverse box in
$(u,t)\mapsto u j_a(t)u^{-1}$. Strong regularity gives invertible
differential. On small fixed lattices the nonlinear remainder after
the inverse linear part is strictly contracting, also on the mixed
tail. Thus these are corresponding compact open tests with constant
absolute Jacobian. Normalization cancels that Jacobian and the
transverse volume. Integrate the mixed equation over the common
torus ball. The translated classes correspond by the preceding
calculation and each average returns by the isomorphism of Hecke algebras of level \(K_m\).
This gives the eigenvector equation on the separating set, hence
on the packet span since $M_V$ preserves it. This uses no uniform
constancy radius for the mixed characters.

\subsubsection{Conclusion}\label{pi:classical-fields-s6}

\begin{theorem}[Enhancements over close fields]\label{pi:classical-fields-result2}
For any fixed L-parameter of these split groups and all sufficiently close
fields, the Kazhdan correspondence carries its quasi-split members to the
members with the \emph{same enhancements}, in the Whittaker normalization, in
the mixed local endoscopic correspondence of the Deligne copy. This includes
the positive heads, and in even dimension it holds on outer orbits. The
statement extends to any finite list with all prescribed finite induction
comparisons.
\end{theorem}
\begin{proof}
Choose the finite chains of lengthenings of
\S\ref{pi:classical-labels-s2} for the good-parity parts of the bounded Levi
data, and apply Theorem~\ref{pi:classical-fields-result1} to all their
placements at once. The elliptic equations of \S\ref{pi:classical-fields-s5}
identify the separated terminal characters with the fixed Whittaker
normalization. At each reverse step \eqref{pi:classical-labels-3} gives
occurrence and \eqref{pi:classical-labels-1} singles out the old enhancement.
The induction rule of \S\ref{pi:classical-labels-s4} restores the remaining
dual pairs, and taking the positive head gives the prescribed enhancement of
the L-parameter. Only finitely many levels and ramification bounds enter for a
fixed list.
\end{proof}

The comparisons of Theorem~\ref{pi:classical-fields-result2} concern actual
representations at fixed levels. The identities for arbitrary matching test
functions over \(F\) are proved in Section~\ref{pi:matching}, and the packets on
the nontrivial pure inner forms are compared in \S\ref{pi:pure-labels}.
\space
\subsection{Arthur coefficients of the split classical groups}\label{pi:classical-arthur}

We show that on the split classical groups the local arithmetic kernel on the
quasi-split form agrees, under the Kazhdan maps to close fields of
characteristic zero, with the Arthur--Mœglin packets normalized by the Whittaker
datum, including the characters of the component group
(Theorem~\ref{pi:classical-arthur-result1}). The proof expands the stable
distribution of an Arthur parameter in standard modules with the coefficients
of \S\ref{pi:marked-characters} (\S\S\ref{pi:classical-arthur-s1}--\ref{pi:classical-arthur-s2}),
does the same at every element \(s\), and transports the result back to the
function field (\S\ref{pi:classical-arthur-s3}). In even orthogonal dimension
Proposition~\ref{pi:even-selection} determines which of two outer mates
carries the nonzero total (\S\ref{pi:classical-arthur-s4}). Use split symplectic and special orthogonal groups,
with the even special orthogonal comparison on the invariant tests, counting
one trace per outer orbit. The field \(F\) and its copies \(F_i\) are as in the
comparison (\S\ref{pi:classical-fields}). Smooth transfer over \(F\) is
proved in Section~\ref{pi:matching}.

\subsubsection{The stable distribution in characteristic zero}\label{pi:classical-arthur-s1}

Let \(H\) be a quasi-split classical group over a nonarchimedean local field of
characteristic zero, symplectic or special orthogonal, allowing nonsplit even
discriminant. Let \(j\) be the standard linear realization, including the
discriminant action. Use the signed stable distribution \(D_\Psi\) of an Arthur
parameter \(\Psi\), evaluated at the Arthur involution \(c\), and write \(S_Y\)
for the unweighted sum of the \emph{standard modules} of the parameter with
orbit \(Y\) at the semisimple parameter of \(\Psi\). All quasi-split enhancements have dimension one here. Let \(u(Y)\) be the conormal coefficient
\eqref{pi:marked-characters-3} at the identity, adding coefficients over orbits
joined by the full, possibly disconnected, centralizer of the semisimple parameter, including the orthogonal outer convention.
Then
\begin{equation}\label{pi:classical-arthur-1}
D_\Psi=\sum_Y u(Y) S_Y .
\end{equation}
The proof uses the following results in characteristic zero.

\begin{itemize}
\item For
split symplectic and split odd special orthogonal groups use \cite[Proposition
7.1, Proposition 8.4, Theorem 11.1 and (11.2)]{piCOk}, on the quasi-split
component only. By (7.5) and the sign in (8.2) their standard expansion is the
signed characteristic-cycle functional at the leading orbit expanded in stalk
evaluations. On the indicator of \(Y\) this is exactly \(u(Y)\), by the normal
index calculation in the proof of \eqref{pi:marked-characters-3}. A
disconnected orbit uses the conormal multiplicity at one smooth point, with the
indicator of the entire orbit. The Arthur \({\rm SL}_2\) can be conjugated by
its Weyl element to use \(h_D-h_A\) here. This preserves the parameter, \(c\),
the trace pairing and the orbit calculation.
\item For
all three series use the mixed endoscopic identities with the positive
extension on the linear group, and uniqueness of the stable distribution in the
invariant convention with that twisted lift. For the twisted identity
see \cite[Theorem 2.2.1]{introArthur}, as stated in \cite[Theorem 4.1(1), (4.1)]{piXu}.
The identity in (4.2) there is stated for good parity.
For arbitrary parameters use \cite[\S\S4.3, 17.4--17.5, Theorem
17.3 with (17.4)]{piCun}. More precisely, their theorem gives
(1) of their Conjecture 17.1 for the quasi-split group, and (2)--(4)
for arbitrary Arthur parameters on the quasi-split realization; on the
other pure inner forms its assertion for (2)--(4) concerns tempered
parameters only. We use the quasi-split assertions, with restriction
and division by two when passing from the
induced orthogonal convention to the outer average. In (2) one
can use the given semisimple representative even if a dual pair
lies in its negative eigenspace. The transferred distribution
depends only on its component. On the linear group the difference of the two
extensions restricts to twice the positive trace on the nonidentity component,
with the compensating transfer normalization explained after that conjecture.
In our connected test convention there is no factor two.
\end{itemize}

Write \(I(\xi)\) and \(L(\xi)\) for the linear standard and head of a self-dual
full parameter \(\xi\), and \([\,]^+\) for the twisted character for the pinned
contragredient involution. Take the extension preserving the Whittaker
functional on the standard and its descent on the head. At a fixed linear
semisimple parameter the twisted standards for \emph{all} self-dual parameters form a
basis, triangular in the traces of the corresponding irreducible representations, with leading entry one.
Indeed exchanged constituents have zero twisted trace, the head occurs
once, and the chosen extension fixes its coefficient. Independence follows from
the matrix algebras on the vectors fixed by one compact open subgroup, for a
finite set of distinct irreducible representations, since the extending maps there are invertible. In particular the first
of these results gives
\begin{equation}\label{pi:classical-arthur-2}
[L(j\Phi_\Psi)]^+
=\sum_Y u(Y)[I(j\Phi_Y)]^+
\end{equation}
for the two non-even series, including zero coefficients on incompatible
self-dual standards. Here \(\Phi_\Psi\) retains the Deligne triple and
evaluates just the Arthur triple on the norm. These linear parameters are
distinct by the multiplicity-space forms, with determinant corrected by the
scalar in odd orthogonal dimension.

\subsubsection{Disjoint lines and even orthogonal dimension}\label{pi:classical-arthur-s2}

For completeness the following verifies the signs in the passage to the even
series. Partition the linear cuspidal support into integral lines (twist by
integer powers of the absolute determinant) joined to their duals. Then the
matrix of twisted standards in twisted irreducible representations, \emph{and its inverse}, are
tensor products over these parts.

Here is a proof. For two disjoint parts with supports \(P,Q\), block exchange
\(B\times A\to A\times B\) on products of the relevant modules is regular,
invertible and natural. On full inductions from cuspidal entries this follows
by factoring the unnormalized integral into the individual crossings.

Consider one crossing, of a cuspidal \(\sigma\) of \({\rm GL}_a\) with
support in one part and a cuspidal \(\tau\) of \({\rm GL}_b\) with support
in the other. Since the two parts are disjoint, \(\sigma\not\simeq\tau\)
and the singleton segments \(\{\sigma\}\) and \(\{\tau\}\) are not
linked. Write \(P_0=M_0N_0\) for the parabolic subgroup of
\({\rm GL}_{a+b}\) with Levi \(M_0={\rm GL}_a\times{\rm GL}_b\), and
\(\bar P_0=M_0\bar N_0\) for its opposite. Put
\(\sigma_z=\sigma\otimes|\det|^{u}\) with \(z=q^{-u}\), so that
\(\sigma_1=\sigma\). Before the blocks are permuted, the crossing is the
integral
\[
 M(z)f(g)=\int_{\bar N_0}f(\bar ng)\,d\bar n
\]
from \(i_{P_0}(\sigma_z\boxtimes\tau)\) to
\(i_{\bar P_0}(\sigma_z\boxtimes\tau)\). It is rational in \(z\) in the
compact model \cite[\S5.4, (5.2)--(5.3)]{piGa1}. At \(z=1\) both induced
modules are irreducible by \cite[Theorem 4.2]{piZe}, since the two singleton
segments are not linked.

A pole of \(M(z)\) at \(z=1\) would give a nonzero leading intertwiner at
\(1\). Indeed, choose a flat section nonzero at \(1\). Its translates
generate the source at \(1\). At each compact open level finitely many
averages of these translates give a basis near \(1\), by a nonvanishing minor
in the compact model. Thus the pole order on this one section bounds the
orders on all sections. Evaluation at the identity after the leading
intertwiner would give, by Frobenius reciprocity, a nonzero \(M_0\)-map
\[
 r_{\bar P_0}i_{P_0}(\sigma\boxtimes\tau)\longrightarrow\sigma\boxtimes\tau .
\]
It vanishes on the image of the sections supported in the open cell
\(P_0\bar N_0\). Indeed, on a section compactly supported modulo \(P_0\) in
\(P_0\bar N_0\) the value of \(M(z)f\) at the identity is an integral over a
compact set, regular at \(z=1\). By the geometric lemma \cite[\S\S1.2,
1.6]{piZe} and cuspidality, the only other possible subquotient of the Jacquet
module occurs for \(a=b\) and is \(\tau\boxtimes\sigma\). It admits no
nonzero map to \(\sigma\boxtimes\tau\), since \(\sigma\not\simeq\tau\).
This excludes a pole. Now take a compact open subgroup \(C\) of
\(\bar N_0\cap{\rm GL}_{a+b}(\mathcal O_F)\) and the section supported in
\(P_0C\) with constant value \(v\ne0\) on \(C\). Then
\(M(1)f(1)={\rm vol}(C)\,v\ne0\). Thus \(M(1)\) is a nonzero map between
irreducible modules, hence an isomorphism. The same argument for the opposite
integral gives the opposite isomorphism, and the two compositions are nonzero
scalars by Schur's lemma.

For the subquotients, deform by a twist of the whole block. In the compact model the subspaces and maps are constant,
and the integrals commute with the maps by continuation from convergence.
Regularity and the scalar inverse identities therefore descend.

Products of two irreducible representations with these supports are irreducible. In the Jacquet module
on the two-block Levi, projection to ordered supports \(P,Q\) gives the
original tensor once by the geometric lemma. Each constituent contributes:
embed it into some ordered cuspidal induction by adjunction and minimal Jacquet
restriction, commute disjoint entries to put \(P\) first, and use adjunction
again. Exactness then gives length one. Sorting exponents by these crossings
identifies the product of standards with the total standard and the product of
heads with the total head.

Pinned pullback reverses the two blocks and restricts to pinned contragredience
on each. Compose the two extending maps with block exchange. There is
\emph{one} normalizing scalar for all pairs of standards with these supports.
In fact all standards on one support have the same generic factor of
multiplicity one: they occur inside full inductions of the same cuspidals,
whose classes are independent of order and whose Whittaker coinvariants are
one-dimensional by heredity. Each standard itself has one-dimensional Whittaker
coinvariants. The generic factor inherits the normalized extension by
exactness. On the product the two generic factors account for its entire
Whittaker line, so naturality of exchange identifies the scalar with that on
their fixed product. After division by this common scalar the action is exactly
the normalized action: the endomorphism ring of a standard with simple head of
total multiplicity one is scalar, since a nonzero quotient cannot lie in its
radical. Descent gives the same assertion on heads. Filter the standards
equivariantly. On products of self-dual simple factors the scalar relative to
the designated extension is the product of the two scalars, by the head
comparison. Exchanged pairs give zero since duality preserves the partition.
This proves the claimed tensor product, including signs, and inversion
preserves it.

The geometric coefficients for the full orthogonal group multiply over these
same parts. Both arrows, the form, the group action and the conormal test split
over the partition, since arrow exponents differ by one and the dual parts have
been joined. Characteristic cycles of external products multiply, as do the
normalizing signs. Equivalently apply the two bounds and tensor Fourier
transform on orbit indicators with the additive norm. There is one full
orthogonal orbit per compatible linear parameter by the isometry classification
on the multiplicity spaces.

Apply \eqref{pi:classical-arthur-2} to one orthogonal part as follows. In even
dimension append one quadratic or trivial character on a disjoint integral
line, available among the trivial and unramified quadratic characters. At most
one can lie on this part, since the two are unitary and self-dual. In odd
dimension append nothing. Twist the resulting odd-dimensional parameter by its
own determinant. This makes its determinant one and changes none of the orbit
or conormal calculations. The quadratic twist through determinant commutes with
the pinning, is trivial on the Whittaker subgroup, and preserves both linear
extension conventions. Apply the split symplectic formula, undo the twist and
cancel the singleton using tensor factorization. The singleton has one
standard, equal to its head. This proves \eqref{pi:classical-arthur-2} on each
part and hence on the entire even parameter. A one-dimensional odd orthogonal
factor uses the trivial rank-zero formula.

Finally a stable sum of standard modules transfers to its twisted
\emph{standard} trace also in the even series. To see the extension from the
mixed bounded identity, vary the real exponents by a common complex multiplier
\(w\). Use normalized induction on both sides, pairing opposite linear layers
by inverse isomorphisms under the pinning and using the Whittaker map on the
middle. In compact sections these maps are fixed. They preserve the Whittaker
functional by open-cell heredity: choose the pinned representative of the
longest relative cell, fixed by the pinning by the braid relations. The
involution preserves Haar measure there and the paired factors have reciprocal
scalars. At imaginary \(w\) the linear induction is irreducible tempered. The
classical sum is the bounded packet sum for generic imaginary \(w\) by
tempered induction. At \(w=1\) these are exactly the two standards. On any
fixed matching tests all traces are finite sums of exponentials by compactness,
so the identity continues. Stability continues by the same argument. The
proposed right side of \eqref{pi:classical-arthur-1} therefore has twisted lift
\eqref{pi:classical-arthur-2}, and mixed uniqueness on the invariant quotient
proves \eqref{pi:classical-arthur-1}. For a binary torus the Deligne and
Arthur triples are trivial and \eqref{pi:classical-arthur-1} is immediate.

\subsubsection{Every component and the return to the function
field}\label{pi:classical-arthur-s3}

Use a sign representative \(s\) of each component centralizing the two triples
and the Weil part. These exhaust the components by the determinant description
on good multiplicities. Take the representatives before dividing by the ambient
center. In the quasi-split calculation that center acts trivially. Use the
endoscopic group \(H_s\) with dual the connected centralizer, and the
corresponding \(\Psi_s\). In the odd special orthogonal series the two defining
spaces are symplectic. In the symplectic series the orthogonal spaces are odd
and even, and in the even special orthogonal series both are even. Use the Weil
action on each block, correcting an odd orthogonal block by its determinant
character to give determinant one, and keeping the discriminant action of an
even block. Omit empty factors. The odd-block scalar correction cancels on its
Lie algebra. These are precisely the fixed Lie spaces for \(s\), on both
grading sides, so \eqref{pi:classical-arthur-1} on the product uses the
coefficients \(u_s\) (\S\ref{pi:marked-characters-s2}).

On the mixed group bounded standard endoscopic transfer gives the identity
\begin{equation}\label{pi:classical-arthur-3}
S_Y(f^{H_s})=X_{\rm std}(y_Y,s)(f)
\end{equation}
for the composite L-parameter, where \(X_{\rm std}\) is the sum at \(s\) \eqref{pi:marked-characters-4}. Here and below test the even factors on the
invariant algebra. Apply the continuation of standards in the proof of
Proposition~\ref{pi:bounded-transfer}. The finite discriminant
twists preserve the polar directions and \(s\) preserves each real layer. At generic imaginary twists the nonzero layers
pair only with their exact opposites and are disjoint from the
residual list, so the mixed tempered induction rule retains exactly
the Levi signs. A split torus factor uses its full unramified
variable.

For precision about fusion, any source conjugation centralizes the sign within
the two blocks. If a pair of source orbits is joined by an improper orthogonal
conjugation, the corresponding terms on the right of
\eqref{pi:classical-arthur-3} agree. In odd total orthogonal dimension one can
compensate by the improper scalar on the odd block. In even total orthogonal
dimension the extension is either proper or induces the ambient outer
operation, simultaneous on enhancements and parameters and invisible on invariant
tests. The element \(s\) itself is preserved. If the starting semisimple parameter already has
two orientations choose the one placed in the fixed embedding. The weak
trace does not change under simultaneous outer transport. Thus the coefficients
of \eqref{pi:classical-arthur-1} are \emph{added} over orbits giving the same
test. In particular there is no extra orientation multiplier.

The endoscopic Arthur identities in the second of these results and
\eqref{pi:classical-arthur-1}, \eqref{pi:classical-arthur-3} give on the mixed
split group
\begin{equation}\label{pi:classical-arthur-4}
\sum_\pi {\rm tr}(cs\mid E^{\rm en}_\pi)\Theta_\pi
=\sum_{Y\subset V^s} u_s(Y) X_{\rm std}(y_Y,s) .
\end{equation}
Here \(E^{\rm en}_\pi\) denotes the endoscopic enhancement multiplicities,
taking the total at an outer orbit in the invariant convention.
Equation~\eqref{pi:classical-arthur-4} uses the stable comparison on \(H_s\)
and the endoscopic identity at the chosen \(s\).

\begin{theorem}\label{pi:classical-arthur-result1}
For any fixed Arthur parameter of the split groups over \(F\), on the quasi-split
group the local arithmetic kernel with the action on the dual fiber agrees under all
sufficiently close Kazhdan maps with the mixed Arthur--Mœglin table for its
Deligne copy, with \emph{all} enhancement multiplicities. For even special
orthogonal groups this compares one coefficient per outer orbit.
\end{theorem}

\begin{proof}
The right side of \eqref{pi:classical-arthur-4} involves finitely many
L-parameters. The semisimple parameter is fixed and there are finitely many orbits,
with finitely many enhancements on the quasi-split form. Deligne transport of the bounded Weil part
preserves its algebraic image for the purposes of centralizers and preserves
the spaces, grading, sign representatives and conormal coefficients. By
Theorem~\ref{pi:classical-fields-result2} all these standard classes
and their composition factors correspond, including on the entire finite list
of placements. The mixed equation is an equality of smooth virtual classes by linear independence of characters, in the even case by independence of outer
averages. Thus it returns on that list to exactly the character identity at \(s\) (\S\ref{pi:ordinary-stalks-s2}).

Now use the component group of signs of the parameter in the fixed
embeddings, with its central element \(c=h_A(-1)\). The coefficients on the
left of \eqref{pi:classical-arthur-4} are the mixed traces at \(cs\), and on
the same list \eqref{pi:marked-characters-5} gives the coefficients
\(\delta_i\tr(s\mid E_i^\vee)\) of the right side. Extend both lists by
zeros, keeping any additional mixed constituent as a separate index; its
coefficients on the side of the standard modules are zero for every \(s\).
The determinant signs realize every component. Proposition~\ref{pi:label-recovery}
therefore identifies the actions on the dual joint fibers with the mixed
enhancement multiplicities, including all zero terms. In the even
orthogonal comparison the relative sign is constant on an outer orbit, since
the reflection preserves orbit dimensions; so the argument uses one total per
orbit.
\end{proof}

\subsubsection{Selecting one of two outer mates in even orthogonal dimension}\label{pi:classical-arthur-s4}

Theorem~\ref{pi:classical-arthur-result1} compares one total per outer orbit.
On the function field the joint fibers are defined for each member
separately, and Proposition~\ref{pi:even-selection} determines which of two
outer mates carries a nonzero total. Its proof is geometric: it uses no
individual normalization coming from a mixed character identity.

\begin{proposition}[Selection of an even orthogonal member]\label{pi:even-selection}
Fix an Arthur parameter of the split even special orthogonal group over
\(F\) and its semisimple parameter \(\theta\), and consider an outer orbit of
two members with nonzero total in Theorem~\ref{pi:classical-arthur-result1}.
Exactly one of the two members has a nonzero joint fiber, and its joint fiber
is the entire enhancement module of the outer orbit. It is determined as
follows.
\begin{enumerate}[(i)]
\item If \(\theta\) has two orientations, it is the member at the fixed
semisimple parameter.
\item Otherwise form \(U\) from all odd-dimensional bounded irreducible
self-dual Weil types on integer grades of \(\theta\), including the whole
corresponding integer line for each type. In bases of determinant one adapted
to \(\theta\), it is the unique member \(\pi\) with
\begin{equation}\label{pi:classical-arthur-5}
y_\pi|_U\ \sim\ v|_U
\quad\text{under } Z_{{\rm SO}(U)}(\theta|_U),
\end{equation}
where \(v\) is the Deligne operator of the Arthur parameter itself.
\end{enumerate}
\end{proposition}

The test \eqref{pi:classical-arthur-5} uses only the L-parameter of the
candidate.

\begin{proof}
In case (i) the member at the other orientation of the semisimple parameter
has joint fiber zero by Theorem~\ref{pi:joint-result}. Suppose now that
\(\theta\) is fixed up to conjugacy of determinant one. The complement of
\(U\) has no improper symmetry commuting with
the semisimple parameter: opposite grades contribute determinant one, and on grade zero an
odd orthogonal Weil dimension is required. Each integer line indicated in \(U\)
contains grade zero for the semisimple parameter of a pair of triples, by the weights of the tensor
product of its two strings. Both arrow directions split over these types and
exponent classes modulo integers.

On one indicated multiplicity space the connected grading group is \({\rm
SO}(M_0)\times\prod_{j>0}{\rm GL}(M_j)\). Enlarge it by the improper operation.
A centered string is odd and has an orthogonal multiplicity space. Any
such string provides an improper stabilizer, acting trivially on the
determinant characters. All noncentered strings occur in dual pairs with
connected general linear stabilizers, modulo the connected unipotent radical.
Thus an orbit moved by the improper operation has connected stabilizer and only
the trivial system for this connected grading group. On the fixed orbits
\emph{every} simple perverse sheaf is fixed. These statements also hold on the opposite space.

For a moved orbit \(Y\) the Fourier transform of its simple perverse sheaf has leading orbit
exactly \(pY\), its conormal partner. Indeed Fourier and the conormal bijection
both permute the two lists of moved orbits. Rotation of the dense conormal puts
\(pY\) in the closure of the Fourier leading orbit. Summing dimensions over the
two permutations forces equality in every inclusion. A nonzero symbol at \((v,x)\) then implies \(v\in\overline{Y}\) and \(x\in\overline{pY}\) on this
factor. By the strict norm bound \eqref{pi:marked-characters-1} the two
containments are equalities of orbit positions: the sum of the two norms for
\(Y,pY\) is at most the attained sum for \(v,x\).

For an orbit with two members no indicated factor can have a centered string,
since its improper symmetry would fix the full parameter and all its
determinant characters. Restrict its intersection extension to the connected
grading factors. It is a sum of external products obtained from the full orbit
by total determinant-one transport, with trivial local systems on each
indicated factor. Nonzero joint fiber forces one product to contribute. The
preceding argument on all those factors gives \eqref{pi:classical-arthur-5}
with total determinant one, since the complement cannot absorb a negative
determinant. Conversely the two mates cannot both satisfy
\eqref{pi:classical-arthur-5}, since the operator has no improper
stabilizer there. At least one contributes by the nonzero total already proved.
This proves the proposition. In particular a parameter fixed by the outer
operation cannot give a positive total on such a pair.
\end{proof}
\space

\section{Smooth transfer and endoscopic character identities}\label{pi:matching}

An identity on small regular boxes says nothing about a test function whose
support meets the singular set. We therefore construct the transfer of an
arbitrary compact smooth test function from its transfers over close local
fields (\S\ref{pi:stable-corners}), and then prove the standard endoscopic
character identities for the split classical groups
(\S\ref{pi:classical-transfer}), the twisted identities for the general
linear group (\S\ref{pi:twisted-transfer}), and the identities on pure inner
forms of orthogonal groups (\S\S\ref{pi:pure-corners}--\ref{pi:pure-labels}),
keeping both the central weight and the Kottwitz sign. In each case the
identities hold for bounded parameters, for standard modules and for local
arithmetic kernels.

\subsection{Transfer of test functions with singular support}\label{pi:stable-corners}

For every compact smooth test function on a split classical group, or twisted
test function on a general linear group, whose support may meet the singular
set, we construct a compact smooth test function on the endoscopic group whose
copies over close local fields are transfers of the copies of the given one
(Theorem~\ref{pi:stable-corners-result1}). The stable tempered sums separate
stable orbital integrals (\S\ref{pi:stable-corners-s1}); two finite lists of
inertia types reduce the construction to one element of a Hecke algebra of
fixed level (\S\S\ref{pi:stable-corners-s4}--\ref{pi:stable-corners-s5}),
and stable orbital integrals are determined in the limit
(\S\ref{pi:stable-corners-s6}).

Let \(F\) be a local function field of any characteristic, with the mixed
approximations and convention of the comparison
(\S\ref{pi:classical-fields}). All groups here are quasi-split. Use the
connected groups with outer-invariant tests for even special orthogonal groups.
The target \(H\) of \emph{test functions} is a product of split symplectic,
split odd special orthogonal and quasi-split even special orthogonal groups,
including the binary tori. Use the standard sign data for split
symplectic and special orthogonal \(G\), or the single standard twisted linear
realization of one such \(H\)-factor on \(G={\rm GL}_N\) with pinned
transpose-inverse. We use \(G\) also for the underlying group of a twisted
test, by identifying the coset with it. All measures are matched in fixed
compact-open units. Use the discriminant corrections for the
embeddings and fixed matching pinned data. A split binary factor
in a sign datum is allowed. It gives a torus variable even when
the datum is nonelliptic. Ellipticity in the density argument
below concerns the tests of the elliptic summand on the target.

\begin{theorem}\label{pi:stable-corners-result1}
For each compact smooth test \(f\) on the indicated source, with no restriction
of its support to a regular set, there is a compact smooth \(h\) on \(H(F)\)
whose copies are mixed transfers of the copies of \(f\) on a tail. Its stable
orbital class is unique and independent of the approximations. The normalized
stable tempered sums on \(H(F)\) separate the stable orbital quotient. On the
constructed pair the standard or twisted character identity for bounded parameters holds.
\end{theorem}

The proof uses the mixed smooth transfer and character identities of the
local endoscopic classification. The absolute factors at function-field
points are compared with the mixed factors in
\S\S\ref{pi:classical-transfer-s1} and~\ref{pi:twisted-transfer-s2}.

\subsubsection{Stable density over close fields, in the invariant
convention}\label{pi:stable-corners-s1}

We give the spectral argument. We need only the following mixed assertion: a
compact smooth test annihilating the stable tempered packet sums has zero
stable regular orbital sums, with the stated outer convention. An invariant density theorem without stable projection would not imply it.

Use the \emph{formal} stable spectral expansion of Arthur \cite[\S\S4--6, Lemma 5.2, (6.1),
Theorem 6.1 and Lemma 6.3 (6.9)]{piAr2} at trivial prescribed central subgroup. Arthur uses
smooth transfer in characteristic zero and, separately, the matching of
unramified units away from a finite set of places in the global argument
\cite[\S3, Hypothesis~3.1 and Theorem~3.3, and \S7, p.~78]{piAr2}. For the
resulting stable spectral density on compact tests we may directly use
\cite[\S4.4.1, Theorem~4.1]{piSuno}, taking the central induced torus to be
trivial. We use Arthur's statement \emph{before} identifying
his formal stable basis with any particular parametrization. The required
consequence is that normalized inductions of stable elliptic virtual tempered
characters of the Levis, with unitary twists, separate the stable orbital
quotient. Indeed the formal stable elliptic evaluations are finite combinations
of the elliptic virtual characters by Lemma 5.2 and (6.1). Their stability is
Theorem 6.1. The other evaluations are induced from these on the Levis by the
spectral grading, and (6.9) recovers each regular stable orbital value from the
evaluations. We explain why the classical packet sums suffice, including even
groups for which one cannot simply assume an individually parametrized density
theorem.

On a semisimple classical factor any stable combination of elliptic virtual
tempered characters, averaged under the outer operation where applicable, is a
combination of \emph{discrete} packet sums. In fact expand as a finite
combination of tempered irreducible representations, using one averaged character per orbit. On any
bounded packet take the finite Fourier basis of the sign quotient. At a
strongly regular elliptic invariant the mean on rational classes kills the virtual
character at every nonidentity element, by the mixed transfer-factor variation used in the elliptic
equation (\S\ref{pi:classical-fields-s5}). For clarity, every matching term has
a torus element conjugate to \(s\) modulo the dual center. The
rational-class characters are the invariant dual torus modulo that center by
ellipticity and the exact kernel on coinvariants. A nonidentity component has
no central representative. Hence every such torus character has mean zero.
Outer averaging preserves this conclusion. The virtual character at the identity of a nondiscrete
bounded packet is properly induced and vanishes on the elliptic open. Thus the
original stable character is equal \emph{on this open} to a linear combination
of discrete packet sums. Both sides belong to the elliptic summand of tempered
characters. That summand restricts injectively, by
\cite[Corollary 6.2]{piAr1}. This proves equality of distributions. The use of the
elliptic summand here is essential.

A standard Levi is a product of linear factors and at most one smaller
classical factor. On the linear factors elliptic virtual tempered characters
are discrete modulo center by irreducibility of tempered induction and the
elliptic basis description. The elliptic spaces on products factor: the
inducing data, intertwining groups and the no-fixed-vector condition on the
relative real spaces are products. Separate coefficients on the other factors
by independent tests. Then stability applies on each factor, and the same proof
covers tori by their character theory. For the even group, whenever
the Levi has a residual even factor its improper operation is realized by the
ambient one preserving the Levi and parabolic (on the split two-plane it is
inversion). Thus on invariant ambient tests one can average that factor first.
For the two terminal parabolics without residual factor only linear data are
needed. Consequently every evaluation required above on invariant tests is a
combination of inductions of discrete packet sums. These are bounded packet
sums by tempered induction.

We make explicit the last normalization. In the non-even series sum the
tempered restriction rule over the inducing signs. For even groups use
\cite[Theorem 4.4(7)--(9), \S9 and Theorem A.2]{piCZ} on the orthogonal group.
Its full stable sum restricts to twice the connected weak trace sum: two
extensions with identical restriction in the fixed case, and the sum of the two
outer mates otherwise. For positive residual dimension restriction of induction
is induction of restriction by the single double coset. At residual dimension
zero it is the sum of the two terminal placements, identical on invariant
tests. Thus the same identity holds, one trace per orbit, including at
coincidences. This proves the mixed density assertion. It also proves it for
products by testing one variable at a time, since compact smooth tests are
finite sums of tensor products.

\subsubsection{The nonsplit even factors}\label{pi:stable-corners-s2}

For an even factor \(H\) with quadratic discriminant extension use only the
\emph{unlabeled} tempered comparison of the fixed-field theorem
(\S\ref{pi:classical-fields}). We give the necessary extension. The standard
endoscopic parameter on the defining space has determinant the given quadratic
character. Its isometry centralizer and the character count in the outer
convention are unchanged by this fixed determinant requirement. The
equal-characteristic forward standard representation includes the improper
action of the nonidentity Galois element. The maximal ambient Levi for testing
is linear times the old even group with the same discriminant. Its second
summand is the exterior square just as before. Thus the mixed divisor and the
argument with the full tempered member apply once the compact calculations are
available. For a nonsplit binary torus, use \(E^\times/F^\times\simeq E^1\) by
Hilbert 90. The character pulled back is the one determining the
two-dimensional induced Weil representation by torus reciprocity. This is
compatible with copying: the quotient map \(u\mapsto u/\bar u\) is a smooth
surjection of tori with induced kernel, and the finite-level characters of
\(E^\times\) are identified by local reciprocity. This includes inversion-fixed
characters.

The compact comparison, induction matrices and normalized
intertwining line were treated in
\S\S\ref{pi:classical-fields-s1}--\ref{pi:classical-fields-s2}.
Thus the same test of the standard semisimple parameter and the equal character count give
the required bijection without identifying individual signs on
a nonsplit even group.

\subsubsection{The positive extension on the linear group}\label{pi:stable-corners-s3}

Fix a self-dual full linear parameter. At every fixed invariant level the
pinned extension on the standard and its descent on the head copy, including
their signs. Choose a sufficiently deep principal level \(K_m\) detecting the
entire finite-length induction. Its module and the pullback by the pinning
correspond, by the flag argument (\S\ref{pi:classical-fields-s1}). The
equivariant isomorphism copies as an involution by full faithfulness on
detected modules. Its extension on the mixed standard preserves the Whittaker
line, as follows.

Use the finite torus list from the Whittaker test
(\S\ref{pi:classical-fields-s3}), allowing a central translation in \({\rm
GL}_N\), which acts by a scalar. The test only uses generation by the fixed
space, so it detects the Whittaker line of the standard, which has dimension
one by heredity. If \(A\) denotes the original normalized operator, every
vector
\[
(A-1)t_0 v,\qquad v\in I^{K_m},
\]
is zero in twisted unipotent coinvariants. A single compact character average
kills all these finite spaces. These zero relations copy in the Hecke algebra of a deeper fixed
level. Indeed \(At_0v=\theta(t_0)Av\), so only the copied matrix on
\(I^{K_m}\) and finitely many translates enter. Since \(\theta\)
preserves the pinned character, the mixed operator acts by a scalar on the
Whittaker quotient. At least one of the tested translates detects the quotient,
forcing scalar \(+1\). This proves the claimed normalization by uniqueness on
the standard as in the disjoint-line argument (\S\ref{pi:classical-arthur-s2}).
The head inherits it even if the head itself is nongeneric. Consequently for
every fixed compact twisted test the positive trace is unchanged on a tail.

For a unitary family consisting of linear strings, a fixed middle term and the
contragredient strings in reverse order, use a pinned-stable parabolic. Pair
the opposite factors by inverse maps and use the normalized action on the fixed
middle term. These operators are constant in compact coordinates. At all
unitary twists the induced representation is irreducible and the open-cell
calculation for the linear lift \eqref{pi:classical-arthur-2} proves that the
maps give the normalized extensions. When there is no middle block its scalar
is one. On any fixed test the whole trace is a common Laurent polynomial by the
finite flag matrices. Arbitrary fixed finite embedding twists can first be
absorbed into the factors.

\subsubsection{Two finite lists of inertia types}\label{pi:stable-corners-s4}

We prove two uniform assertions about the restriction to inertia
of the defining Weil representations, factor by factor. We call
this restriction the inertia type. The argument for a source works also
on a pure form once its discrete packets and its Hecke algebras of fixed level have been
compared. Only the target needs the second assertion.

\emph{1. A fixed level sees only finitely many tempered inertia types.}
Over $F$ its projective meets finitely many Bernstein components.
Forward induction compatibility fixes the inertia type on their tempered
members. For each inertia type all bounded parameters lie in finitely
many families
\begin{equation}\label{pi:stable-corners-1}
\phi(z)=\iota_M(\phi_M z),\qquad z\in(S^1)^d.
\end{equation}
with fixed discrete residual data, one unitary variable per
linear string and its forced opposite, and the split terminal
torus variable if present. Indeed a Weil irreducible is determined
up to unramified twist by an inertia orbit: the stabilizer
modulo inertia is cyclic and its irreducible multiplicity is one.
Lengths are bounded and a discrete residual list consists of
distinct self-dual strings of the required symmetry. Self-duality
fixes the square of a twist up to finitely many self-twists.
For a compact binary torus triviality on the base field similarly
bounds the unramified choices. Keep all orientations and all
coincidences. For each fixed list this count works in both
directions on a mixed tail by Deligne transport of the inertia
orbits and the same finite string choices.

Every mixed tempered irreducible representation seen by the level pulls back to a
tempered irreducible representation by the coefficient criterion. Over $F$ that irreducible representation
occurs in an induction from the preceding discrete lists. All these
inductions copy uniformly in their variables by the compact flag
matrices, since only finitely many fixed discrete data enter.
Exactness of invariants and mixed tempered induction now put the
mixed irreducible representation in a family of the same inertia type. This proves 1, including
the comparison of inertia types for such a pair of detected irreducible representations.
On a pure form keep just relevant Levis.

\emph{2. Finitely many prescribed target inertia types are detected at one
common level.} Over $F$ take the cuspidal supports of the discrete
inducing lists of these inertia types, with the linear slots included.
They give finitely many Bernstein components since the remaining
variables are unramified. Every tempered member of such a component
has the prescribed inertia type by forward compatibility. Take their
copied cuspidal supports on the mixed tail. Every mixed tempered
packet of a prescribed inertia type occurs in the resulting union by the
same count, discrete packet bijection and induction. Indeed the
fixed discrete members have the copied supports by occurrence in
the copied cuspidal inductions. Cuspidality copies by the support
criterion on matrix coefficients.

Choose one level detecting \emph{all} constituents of all these
cuspidal inductions with arbitrary twists in both fields, by
\S\ref{pi:classical-fields-s1}. Conversely any mixed tempered irreducible representation in the chosen union is detected there and pulls back to
a constituent of the corresponding induction by exactness on
the whole detected module. It is tempered and has a prescribed
inertia type over $F$, so its mixed inertia type agrees by 1. Thus the union
selects entire tempered packets, even at reducibility points.
This two-way use of the same level avoids a separate formula
for the mixed cuspidal support of a tempered member.

\subsubsection{Descending one element of the algebra}\label{pi:stable-corners-s5}

Write $Y_\phi$ for the source sum at $s$ or positive twisted trace.
For fixed $f$, mixed smooth transfer and its bounded identities
give a compact $h'_i$ with
\begin{equation}\label{pi:stable-corners-2}
S_{\phi}(h_i')=Y_\phi(f_i)
\end{equation}
for all $\phi$ on that field. For the mixed normalizations use
\cite[\S\S3--4, (3.1)--(3.2) and Theorem 4.1]{piXu}.
For the identity on the whole bounded list use
\cite[\S\S17.4--17.5, Theorem 17.3]{piCun} as in
\S\ref{pi:classical-arthur-s1}. In particular this applies
before any reduction of the parameter to good parity.
By 1 the source level bounds the contributing target inertia types
$\mathcal I$: undo the fixed twists and take the possible
direct summands. Choose a target level $K$ by 2, invariant
under the outer operations. Apply 1 to $K$ to get the larger
finite list $\mathcal I^+$.

On its families \eqref{pi:stable-corners-1} the map from the
whole $K$-algebra to Laurent polynomials
$h\mapsto S_{\phi(z)}(h)$ agrees over $F$ and on the tail.
Use stable induction at every unitary value
(\eqref{pi:chambers-4} over $F$), with the outer normalization
above. The induction matrices agree on finite algebra generators,
hence on every element. The prescription $Y_{\phi(z)}(f_i)$
is also a common polynomial. For twisted traces this was proved
in \S\ref{pi:stable-corners-s3}. For sign data polynomiality on
each field follows from \eqref{pi:stable-corners-2} even before
level control. At generic independent unitary values the new
nonselfdual pairs are mutually disjoint and avoid the fixed list.
Their connected centralizers leave only the residual part of $s$.
Apply the fixed comparison with enhancements there and induce with those
linear entries. This gives one polynomial by the flag matrices,
hence equality everywhere by density. With no variables use the
fixed comparison directly.

Choose one field on this tail and project $h'_i$ by the central
idempotent of the union in 2 for $\mathcal I$. Its compact image
retains every prescribed trace, since omitted packets have zero
prescription. For $e$ the averaging idempotent of $K$, write
the image as $\sum a_j e b_j$. Indeed otherwise the quotient
by the ideal generated by $e$ in the selected blocks would have
an irreducible representation killed by $e$, obtained from \(f\mathcal H'f\) for a nonzero idempotent \(f\)
of this algebra \(\mathcal H'\) with local units. Replace the sum by
$\sum e b_j a_j e$ by cyclicity of finite-rank traces. Average
over outer symmetries and pull this one element back to $F$.

Its copies have all the required traces by the common polynomial
maps on $\mathcal I^+$ and vanishing outside it. By mixed stable
density they are transfers. Shrink the tail for geometric copying
of the resulting fixed element. The bounded identities return to
$F$ at each fixed parameter by the packet and linear comparisons.

\subsubsection{Stable orbital integrals are determined in the limit}\label{pi:stable-corners-s6}

For any fixed strongly regular semisimple element and compact test in a classical factor, its stable orbital sum copies on a tail, with
maximal compact volume one in the torus. This holds for normalized orbitals as
well. The signed permutation calculation of rational classes
(\S\ref{pi:classical-fields-s4}) is valid also for the nonsplit even group: the
additional diagram action changes the allowed signed permutations, not the
coordinate lattice or its map to the fundamental group. For binary tori it is
enough to evaluate the test. The assertion for single orbitals uses a common
compactness argument, which we give since the test itself need not be supported
on regular elements.

Over a continued splitting field in a bounded torus frame write a conjugator as
\(t u k\) by Iwasawa, with \(t\) in the split torus, \(u\) upper unipotent and
\(k\) integral. If the conjugate of \(\delta\) is in the test support, then
\(u^{-1}\delta u\) is bounded. In successive root heights the corresponding
coordinates of \(\delta^{-1}u^{-1}\delta u\) have linear multipliers
\(1-\alpha(\delta)^{-1}\) and polynomials in the earlier coordinates. Their
inverses for the linear terms are bounded since \(\delta\) is fixed regular.
Hence \(u\) is bounded. By rationality of the conjugator the valuation of \(t\)
has bounded differences from its Galois translates, since the descended action
in the chosen frame has bounded coefficients. Average in the real cocharacter
space. Valuations of invariant cocharacters on a base uniformizer form a full
lattice in its invariant part. A rational torus translation therefore makes the
representative bounded, uniformly on a tail.

For a fixed sufficiently small right subgroup \(U\) preserving the test by
conjugation, the bounded representatives can be covered by finitely many right
cosets copied from the original field. Equality of images modulo the torus for
a pair of cosets is an open existence test on the torus with bounded witnesses,
so persists in both directions by smoothness and compactness. Each surviving
double coset contributes with volume
\[
{\rm vol}(U)/{\rm vol}(T\cap xUx^{-1}).
\]
The indicated relative volumes copy by finite open decompositions in compact
charts, since the maximal compact of the torus is the vanishing locus of all
split valuations. Absolute values of discriminants are preserved by the same
fixed regularity. This proves the orbital assertion.

Suppose a compact test on \(H(F)\) annihilates all stable tempered sums. Apply
inertia list 1 to its level. The stable Laurent polynomial comparison on the
resulting finite families implies that every mixed stable tempered sum vanishes
on the copied test on a common tail. By mixed density all its stable regular
orbital sums vanish there. The pointwise orbital assertion then proves the same
over \(F\). Conversely equal stable orbital profiles give equal stable tempered
traces by bounded stability on arbitrary supports (\S\ref{pi:stability}), with
the same reasoning on products and after outer averaging. Thus the stable class
of \(h\) in \eqref{pi:stable-corners-2} is uniquely prescribed also over \(F\).
This prescription uses only the bounded traces over \(F\)
in the fixed normalization. In particular two systems of
approximations give the same stable class.
In fact \emph{any} \(h\) having \eqref{pi:stable-corners-2} over \(F\) copies
to actual mixed transfers on a tail: subtract a constructed one and use the
forward vanishing just proved. This proves the theorem.
\space
\subsection{Standard endoscopic transfer for the split classical
groups}\label{pi:classical-transfer}

We prove smooth transfer and the standard endoscopic character identities, for
bounded parameters, for standard modules and for local arithmetic kernels, on
the split classical groups over \(F\) (Theorem~\ref{pi:classical}): the
absolute transfer factors agree with those of close local fields
(\S\ref{pi:classical-transfer-s1}), and the identities are carried back from
there (\S\ref{pi:classical-transfer-s2}).

Use the standard (untwisted) endoscopy of the split symplectic and special
orthogonal groups \(G\), with endoscopic data given by elements \(s\) with
eigenvalues \(\pm1\), over \(F=\mathbb F_q((t))\), at any \(p\), with quasi-split
endoscopic product \(H\) and its fixed standard embedding. Use outer-invariant
tests for even special orthogonal groups. The sign data have actual
\(L\)-embeddings with finite pinned Weil corrections. Use the same Whittaker
normalization in both characteristics, with corresponding reciprocity
convention. Use normalized orbitals \(I_\delta=|D(\delta)|^{1/2}O_\delta\) with
corresponding torus measures, and write \(\Delta^0\) for the corresponding
absolute transfer factor with the discriminant term removed. For definiteness
one can take the prime convention of \cite[\S\S6.2--6.3 and \S7.3,
(25)]{iibDil} with the matching mixed convention. Inverting reciprocity also
requires the corresponding change of the factor convention, as in
\cite[\S\S4--5]{piKS}.

\begin{theorem}\label{pi:classical}
For every compact smooth \(f\) on \(G(F)\) there is a compact smooth \(h\) on
\(H(F)\) with
\begin{equation}\label{pi:classical-transfer-1}
\sum_{\gamma'\sim_{\rm st}\gamma} I^H_{\gamma'}(h)
=\sum_{\delta\leftrightarrow\gamma}\Delta^0(\gamma,\delta)
I^G_\delta(f) .
\end{equation}
Use rational classes above a strongly \(G\)-regular invariant \(\gamma\), with
the corresponding outer averages when required. For every such match the
bounded, standard and Arthur identities hold:
\begin{equation}\label{pi:classical-transfer-2}
\begin{aligned}
S_{\Phi_H}(h)&=\sum_\eta {\rm tr}(s\mid\eta)
\Theta_{\Delta_{\Phi,\eta}}(f),\\
D_{\Psi_H}(h)&=\sum_\pi {\rm tr}(cs\mid E_{\pi,\Psi}^\vee)
\Theta_\pi(f).
\end{aligned}
\end{equation}
Here \(S_{\Phi_H}\) is the dimension-weighted sum of positive standard modules
on the quasi-split group \(H\), as in \eqref{pi:inner-stability-3}, including
the bounded case. In the second line \(D\) is the stable sum at the
Arthur involution on \(H\). The ambient parameters are the composites, \(s\) is
the endoscopic sign in the chosen embedding and \(c=h_A(-1)\) for the Arthur triple of \(\Psi\). We use the
function-field regular and local arithmetic kernels. This is the assertion for untwisted test
functions on the split group itself, without a pure inner twist.
\end{theorem}

\subsubsection{A finite-data comparison of the absolute
factor}\label{pi:classical-transfer-s1}

Use the lifting and cup product comparison of
\S\ref{pi:classical-fields-s4} throughout, including all finite
dual corrections in the common Galois diagram.

Now fix a regular match in \eqref{pi:classical-transfer-1}. Its admissible
diagram and all rational conjugacy classes can be continued. In detail the
diagram gives the ambient torus type. Use Raghunathan's theorem as in
\cite[Theorem 7.4]{piGil1} for the quasi-split ambient group to obtain a
rational embedding of that type, with the descended isomorphism of tori.
The Weyl identifications in the diagram are discrete. A representative and all
the rational classes copy by the signed orbit calculation
(\S\ref{pi:classical-fields-s4}). This applies on both groups and with either
orientation of an even factor. The root nonvanishing and Weyl separation
conditions are open. At these invariants the matching ambient stable class is
specified by the admissible torus isomorphism up to ambient Weyl action. The
continued lists exhaust the mixed lists by the same kernel count.

Here are the checks for the absolute normalization, using the factor
definitions cited above.

\begin{itemize}
\item Use
the pinned splitting on the simply connected derived cover and the torus
\(T_{\rm sc}\) above the chosen ambient torus. Choose its Borel frame over a
finite separable extension \emph{in the cover}. This choice lifts over the
copied fields by the smooth torus torsor of frames. There is no need to lift a
prescribed adjoint point across a central isogeny. For a symmetric root take
\(a_\alpha=z-\bar z\ne0\) over its root field with the quadratic involution
over the unoriented root field. Such a difference exists by separability, also
at two. For asymmetric roots lift freely on representatives and extend with the
signs. The splitting cocycle of \cite[\S6.2.1]{iibDil}, made of the frame, pinned Weyl
representatives and coroot values of the \(a\)-data, is an actual converging
torus cocycle. Its Tate pairing in \(\Delta_I\) copies by the preceding
calculation.
\item Use
finite-order \(\chi\)-data. On symmetric root fields extend the quadratic
character of the unoriented field. Such a finite extension of the character
exists by first taking sufficiently deep units with intersection in its kernel,
extending on the finite unit quotient and choosing a root on a uniformizer. The
norm restriction implies inverse conjugacy. The copied characters satisfy the
same restrictions, by local reciprocity and transfer on the finite Galois
diagram. Equivalently compare on the entire compact unit group and a
uniformizer by the preceding character assertion, using subsequence compactness
for uniformity. On asymmetric orbits use the trivial choice. The factors of
\(\Delta_{II}\) use evaluations on nonzero expressions involving
\((\alpha(\delta)-1)/a_\alpha\). All copy.
\item For
the torus term \(\Delta_{III_2}\) in \cite[\S6.3.4]{iibDil}, compare the two admissible dual
embeddings in the same pinned frames. The root-field character values, coset
maps, pinned dual Weyl representatives and finite embedding corrections are
identical on the common finite diagram. Indeed one can quotient by a common
normal subgroup killing the root permutations, the finitely many character
restrictions and their conjugates. The coset formulas of \cite[\S6.2.2]{iibDil} then factor
through that quotient and so does their ratio. The resulting torus character at
\(\delta\) copies by the character calculation. In the quasi-split group use
the absolute formula at its own rational torus. Any additional relative change
of representative uses just the transporter Tate pairing, already compared. No
twisting correction from a different inner group occurs.
\item The
Whittaker correction is the local epsilon constant for a difference of pinned
torus modules. The actions on the factors here are trivial or quadratic, so
over \(\mathbb C\) they decompose into trivial and quadratic characters. The
one-dimensional Gauss sums agree: the fixed conductors, uniformizer values,
unit quotients and additive characters on the relevant finite additive
quotients agree. This checks the fourth root of unity before applying the
common transfer convention.
\end{itemize}

Thus \(\Delta^0\) agrees at every copied match in the same Whittaker
normalization.

\subsubsection{The distribution identities}\label{pi:classical-transfer-s2}

Take the test constructed in smooth descent (\S\ref{pi:stable-corners}). At
each fixed invariant use \eqref{pi:classical-transfer-1} on an arbitrarily far
mixed copy. Both sides return exactly by the absolute comparison and the
bounded conjugator argument (\S\ref{pi:stable-corners-s6}). This proves
\eqref{pi:classical-transfer-1}. For bounded parameters the first identity
\eqref{pi:classical-transfer-2} holds on that pair by the same smooth descent.
For any other match the target differences have zero stable orbital sums on the
common regular open, hence give the same traces. To see the sufficiency of this
open, the extra exclusions in each regular torus chart are proper root or Weyl
equalities. By local constancy stable sums vanishing off these equalities
vanish throughout the strongly regular set.

For both lines apply Proposition~\ref{pi:bounded-transfer}
with $\epsilon_x=1$. The eigenspace embeddings and the addition of coefficients over equal virtual characters are established in
\S\ref{pi:classical-arthur-s3}. Use \eqref{pi:sign} on these
classical factors. The same continuation against a stably null
test gives stability of the two sums on $H$, first for standard modules
and then by their conormal expansion for $D_{\Psi_H}$.
\space
\subsection{Twisted endoscopic transfer from the general linear group}\label{pi:twisted-transfer}

We prove twisted endoscopic transfer from \({\rm GL}_d\), with the pinned
transpose-inverse automorphism, to the split classical groups, together with
the twisted character identities for standard modules and local arithmetic
kernels (Theorem~\ref{pi:twisted}). The twisted transfer factor \(\lambda\) is
the limit of the absolute factors over close local fields; it is defined
geometrically in \S\S\ref{pi:twisted-transfer-s1}--\ref{pi:twisted-transfer-s2},
and the identities are carried back in \S\ref{pi:twisted-transfer-s3}.
Finally \S\ref{pi:twisted-sheets} computes how \(\lambda\) depends on the
rational coefficients and descends the transfer to the projective linear group
in odd degree.

Let \(F\) be a local function field of any characteristic. Use the single
standard datum \(j:{}^LH\to{}^L{\rm GL}_d\) for split \({\rm Sp}_{2r}\) with
\(d=2r+1\), split \({\rm SO}_{2r+1}\) with \(d=2r\), or quasi-split \({\rm
SO}_{2r}\) with \(d=2r\), retaining the discriminant action. Use the even
invariant convention. Write \(X\) for the transpose-inverse coset with the
pinned alternating-sign matrix, identified with nondegenerate bilinear forms.
Use the mixed Whittaker normalization of the stable identity
(\S\ref{pi:classical-arthur-s1}), and compatible compact-open units for ambient
measures.

\begin{theorem}\label{pi:twisted}
On the very regular open there is a nowhere zero, locally constant weight
\(\lambda\) on the matching pairs. It is the eventual mixed absolute weight,
defined geometrically below, independent of all continuations. For every smooth
compact \(f\) on \(X(F)\) there exists a smooth compact \(h\) on \(H(F)\)
satisfying \eqref{pi:twisted-transfer-2} below. All such pairs satisfy
\begin{equation}\label{pi:twisted-transfer-1}
S_Y(h)=[I(jY)]^+(f),\qquad
D_\Psi(h)=[L(j\Phi_\Psi)]^+(f).
\end{equation}
Here \(Y\) is any L-parameter, \(S_Y\) the stable sum of its positive
standards, \(D_\Psi\) the trace of the Arthur involution \(c\) on the local arithmetic kernel
of \(\Psi\) on \(H\), as in Theorem~\ref{pi:classical}, and \(\Phi_\Psi\) the associated L-parameter. Use direct sums for a single connected orbit and the
convention of one trace per outer orbit in the weak comparison. On the right
take the pinned action preserving the Whittaker line of the linear standard, or
its descent to the head. Every sufficiently small invariant regular ball admits
a reverse lift of its normalized indicator.
\end{theorem}

\subsubsection{The geometry of very regular elements}\label{pi:twisted-transfer-s1}

For \(x\in X(F)\) with bilinear form \(B\), the \emph{asymmetry}
\(B^{-1}\,{}^tB\) is an isometry of \(B\) with reciprocal characteristic
polynomial. When \(d\) is odd it has the eigenvalue one, and when \(H={\rm
SO}_{2r+1}\) so does every element of \(H\) on the defining representation; the
corresponding eigenline is the \emph{compulsory line}. The \emph{moving
polynomial} is the characteristic polynomial of degree \(2r\) obtained by
removing the compulsory line on the side where it occurs: on \(H\) it is that of
the matching element in the defining representation, and on \(X\) it is that of
the asymmetry, up to the sign \((-1)^{d+1}\) and inversion as made precise
below. The eigenlines of its roots are the \emph{moving lines}, and a
\emph{moving pair} is a pair of roots \(\{\alpha,\alpha^{-1}\}\). Very regular means that the moving
polynomial is separable, reciprocal, and has no root \(1,-1\). Let
\(E=\prod E_i\) be the étale algebra of degree \(2r\) defined by the moving
polynomial, with the involution \(\tau\) induced by inversion of its root,
\(K=E^\tau=\prod K_i\), and \(U=\ker(N:E^\times\to K^\times)\), viewed also as
a torus by restriction of scalars. Write \(y\in U\) for the root. On an even orthogonal target use just
the diagram with the fixed discriminant and both orientations. The torus
identification with \(U\) uses the \emph{untwisted} eigenvalues on the target.
For a trace pairing with coefficient \(a\in E^\times\) in the order \({\rm
Tr}(a\,\tau(v)w)\) the matching relation is
\[
a/\tau(a)=(-1)^{d+1}y .
\]
For the elliptic data this is \cite[\S\S1.8--1.10]{piWa2} with scalar one.
For the split binary torus, which is not elliptic, the norm is the ratio of
the two diagonal entries, as verified in \S\ref{pi:twisted-transfer-s2}. Let
\(s\) be the endoscopic element and \(\widehat\theta\) the pinned dual
involution. In the three cases above the \((-1)\)-eigenspace of
\(s\widehat\theta(s)\) on the dual defining space has dimension \(0,0,2r\),
respectively. Indeed \(s=1\) in the first two cases. In the last case
\(s=\operatorname{diag}(-1_r,1_r)\) has \(r\) negative entries and
\(\widehat\theta(s)=-s\). The sign is also obtained by squaring the twisted action, since
\(A_d^t=(-1)^{d-1}A_d\). The choice of order of the two arguments fixes the
possible inversion of \(y\). These equations require only a separable diagram.
In particular at two use the signed \emph{list}, without a square root. Locally
take \(a_0=1+(-1)^{d+1}y\). The coefficients are \(a_0 b\), \(b\in
K^\times/NE^\times\). In odd dimension add a free line of coefficient \(m\in
Q=F^\times/F^{\times2}\). These are all the classes by the eigenline
decomposition of the asymmetry. The form pairs only reciprocal lines, the trace
model follows from trace duality, and changing a labeled basis acts by norms
and a square. The stabilizer on the sum of the moving lines is \(U\). Any extra rational sign on the
line has probability measure.

Use the same measure \(du\) on \(U\) as for untwisted
centralizers, say maximal
compact of volume one. Let \(R_X\) be the absolute determinant of \(1-{\rm
Ad}(x)\) on the ambient Lie algebra \emph{modulo the full diagonal torus}
\(T=E^\times\) with one more multiplicative factor in odd dimension. The
formula for a match is
\begin{equation}\label{pi:twisted-transfer-2}
\sum_{\gamma'\sim_{\rm st}\gamma(y)} I^H_{\gamma'}(h)
=R_X(y)^{1/2}\sum_b\int_Q \lambda(y,b,m)
\int_{U(F)\backslash{\rm GL}_d(F)}
f(g^{-1}x(y,b,m)g)\,d\bar g\,dm .
\end{equation}
Omit \(m\) and its integral in even dimension. Use Haar measure on \(Q\) with
the image of the units of mass one. The untwisted orbital integral \(I\) includes the usual
square root of the discriminant. Matching is imposed on the fixed open. The
left side in even dimension is prescribed on each orientation, without summing
the two.

For any locally constant invariant weight, the right side is \(R_X^{-1/2}\)
times the density relative to \(du\) of the pushforward of \(\lambda f\,dx\) in
the labeled invariant coordinates. We verify the assertion since it controls
the normalization at two. Use a section of \(T\backslash{\rm GL}_d\) and the
full coefficient torus. The derivative of \((g,t)\mapsto g^{-1}txg\) has toral
block the identity and other diagonal block \(1-{\rm Ad}(tx)\) up to invertible
maps of determinant of absolute value one. On two-element orbits of matrix
units its determinant uses one minus a ratio of distinct signed eigenvalues. On
a fixed off-diagonal root the multiplier of the action is a signed single
eigenvalue. This proves invertibility including at two. The absolute Jacobian
for quotient and torus measures is \(R_X\), depending only on \(y\). Small
charts have no leftover Weyl multiplier since the labels are fixed by disjoint
root neighborhoods.

The maps \(E^\times\to U\), \(a\mapsto a/\tau a\), and \(E^\times\to
K^\times\), \(t\mapsto N(t)\), are smooth with kernels \(K^\times,U\),
respectively. The first is onto on rational points and the second has open
image of finite index. Give \(K^\times\) the measure obtained by quotient in
the second map, starting with the chosen torus measure on \(E^\times\) and
\(du\). The first quotient then gives exactly \(du\). In split logarithmic
coordinates the two exact sequences have kernels \((v,v)\), \((v,-v)\), and
quotient maps difference and sum. The two determinant identifications differ
only by a sign, hence agree in absolute value after descent. This proves the
claim without choosing compatible integral models for ramified tori. Decompose
the kernel of the first map into cosets of the second image. This gives
counting measure on the \(b\)'s.

On the line the exact identity, with the same arbitrary multiplicative Haar
measure on both sides, is
\begin{equation}\label{pi:twisted-transfer-3}
\int_{F^\times} A(a)\,d^\times a
=\int_Q\int_{F^\times} A(m t^2)\,d^\times t\,dm .
\end{equation}
Indeed the square subgroup is closed by valuation and compactness of the units,
and the right side is invariant with the correct mass on the units. The inner
integral is independent of the representative. At two there are infinitely many
unit classes, already by first odd powers of a uniformizer, and each point has
mass zero. Integrating a compact open of coefficients is essential.

Combining the conjugating integrations gives the stated density. For compact
supports one can first restrict to a small compact invariant ball. The support
there is covered by finitely many compact parts of these charts. The labeled
eigenline decomposition varies continuously by the polynomial idempotents, so
on each part the section is a section of the space of decompositions and the
remaining coefficients are bounded in the multiplicative groups. The norm and
square maps modulo their kernels have compact inverse images of compacts in
their images. Thus the quotient integrals exist and compact open boxes give
locally constant profiles, also as functions of the line class before
integrating. This argument proves the formula for arbitrary smooth tests over
the ball by disjoint subdivision. In particular for an unweighted product box
the density is constant and positive on its projected ball. All its data copy
on a mixed tail: use the section, the full coefficient coset, the nonzero root
determinant and the smooth quotient \(a/\tau a\). Equivalently its constant
density is its ambient volume divided by the volume of the projected ball. This
last description does not compare the two square-class groups.

\subsubsection{The absolute transfer factor}\label{pi:twisted-transfer-s2}

Take the mixed absolute transfer prescription on a very regular chart,
expressed as in \eqref{pi:twisted-transfer-2}. The scalar on one rational class
after extracting the indicated measures is the mixed weight. To see the measure
conversion, in the convention of \cite[\S2.7]{piLMW} the multiplier before the
normalized twisted orbital is \(d_\theta^{1/2}/d_x\), with \(d_\theta\) the
absolute determinant on the nonfixed toral quotient and \(d_x\) the rational
component index. The twisted discriminant is \(d_\theta R_X\). Transport of the
target centralizer measure by the local norm multiplies the measure on the
connected stabilizer by \(|2|^r\), since each moving pair gives a square on
that stabilizer. In even degree \(d_\theta=|2|^r,d_x=1\). In odd degree
\(d_\theta=|2|^{r+1},d_x=2\). Together with the factor \(d_\theta^{1/2}\) of
the twisted discriminant, the remaining multiplier is
\(d_\theta/(d_x|2|^r)\), that is, one or \(|2|/2\), respectively. Over the mixed field \(|2|/2\) is precisely the mass
of a square class in \eqref{pi:twisted-transfer-3}: squaring has Jacobian
\(|2|\) on deep units and kernel of order two on all units. Any fixed
conversion between absolute transfer normalizations is retained in the mixed
weight, \emph{before} passage to the limit. In particular we use the
prescription giving the positive twisted trace in
\eqref{pi:twisted-transfer-1}.

\emph{The split binary torus.} The datum of the split two-dimensional
orthogonal space is not elliptic, and \cite[\S1.8]{piWa2} excludes it. For
it we give a direct proof of the normalization and of smooth transfer, valid
in both characteristics; it also supplies the mixed identity used in
\S\ref{pi:stable-corners-s5} for this datum. Here \(d=2\), \(G=\GL_2\) with
the upper triangular Borel subgroup \(B=TN\), \(C=\GL_2(\mathcal O_F)\) and
\(d(y)=\operatorname{diag}(y,1)\). The pinned involution is
\(\theta(g)=(\det g)^{-1}g\), and we identify \(f(g\theta)\) with \(f(g)\).
On the diagonal torus the norm is the ratio of the two entries. There is one
rational class over \(y\), represented by \(d(y)\theta\), and
\(U=\{\operatorname{diag}(z,z^{-1})\}\). In the mixed absolute factor the
splitting frame is the pinned one, all root orbits are asymmetric, and the
two diagonal embeddings have the same restriction to the Weil group, so trivial
\(\chi\)-data give the value one for all three factors. The difference of
the pinned character modules in the Whittaker correction is zero, since
both are one split line, and there is no middle coordinate. Thus
\(\lambda=1\) and \(R_X(y)=|(1-y)(1-y^{-1})|\).

Give the multiplicative units, \(N(\mathcal O_F)\) and \(C\) volume one,
use the resulting ambient measure, and scale \(f\) for any change of this
measure. For regular \(y\) the right side of
\eqref{pi:twisted-transfer-2} is then
\[
 R_X(y)^{1/2}\int_{F^\times} O^G_{a\,d(y)}(f)\,d^\times a .
\]
Indeed disintegrate \(U\backslash G\) over \(T\backslash G\). On
\(U\backslash T\) the determinant is a measure-preserving coordinate, and
for \(g=tk\) the twisted conjugate of \(d(y)\theta\) is
\((\det t\det k)^{-1}k^{-1}d(y)k\), so integration in this coordinate gives
exactly the displayed integral. It is invariant under \(y\mapsto y^{-1}\),
by interchanging the diagonal entries and translating \(a\). An extension
to all \(y\) is
\[
 h(y)=\int_{F^\times}|y|^{1/2}
        \int_C\int_{N(F)}
 f(k^{-1}a\,d(y)nk)\,dn\,dk\,d^\times a .
\]
For \(y\ne1\) this agrees with the preceding expression: integrate over
\(G\) in the Iwasawa order \(tnk\), note that the upper entry of
\(d(y)^{-1}n^{-1}d(y)n\) is that of \(n\) multiplied by \(1-y^{-1}\), and
use \(R_X(y)^{1/2}/|1-y^{-1}|=|y|^{1/2}\). The upper triangular elements in
the compact set of \(C\)-conjugates of the support of \(f\) lie in a compact
set of the coordinates \((a,y,n)\); the same compact bounds follow from
bounds on the entries and on the inverse entries. Integration therefore
gives a smooth compactly supported function \(h\), invariant under
inversion by density. Taking finite congruence boxes in these coordinates
shows that this extension copies on a tail, even at \(y=1\).

For a character \(\chi\) of the split torus the linear standard module is
the normalized induction of \(\chi\boxtimes\chi^{-1}\), up to ordering. Its
central character is trivial, so by the formula for \(\theta\) its positive
operator is the identity. The formula for the trace of a normalized
induction gives
\[
 [I(jY)]^+(f)=\int_{F^\times}\chi(y)h(y)\,d^\times y ,
\]
which is \(S_Y(h)\) for the parameter \(Y\) of \(\chi\). Indeed the diagonal character is \(\chi(t_1/t_2)\), and the normalized
constant term is the inner integral in \(h\) times \(|t_1/t_2|^{1/2}\). The
opposite ordering gives the same answer. For an Arthur parameter of this
torus both triples are trivial and the character is unitary, so the linear
induction is irreducible. This proves both identities
\eqref{pi:twisted-transfer-1} for the function \(h\), and local constancy
determines every match. Finally, on a sufficiently small regular ball the
two ordered eigenvalues have disjoint neighborhoods. A compact open box in
the coordinates \((a,y,T\backslash G)\) of the usual diagonalization then
contributes, by the preceding orbital formula, a constant nonzero multiple
of the indicator of the ball and of its inverse translate. Shrinking the
ball to keep the discriminant constant and dividing by this multiple gives
the required reverse lift.

\begin{lemma}[Uniformity on a box of coefficients]\label{pi:twisted-box}
Fix a labeled very regular diagram and a point of the coefficient torus
over the function field. There is a compact open neighborhood of one in
this torus such that, on every sufficiently close mixed copy, varying the
coefficients by this neighborhood leaves the mixed weight unchanged. The
same neighborhood works for the alternating reference in even degree at
residue characteristic two.
\end{lemma}

This uniformity is needed even if mixed transfer is used only to define the
constant.

\begin{proof}
We compare two points \emph{in one mixed field}, and then bound the
characters that occur in their quotient uniformly over the whole family. In
particular no diagonalizing matrix has to be continued. Throughout the proof
\(E\), \(K\), \(F\) and the coefficients denote their copies over the mixed
field.

\emph{A reference form.} Choose a reference form isometric to the pinned
form, with the given moving torus \(U\) in its connected isometry group. In
even degree take the trace form with an invertible anti-invariant
coefficient \(a_*\) on each pair; it is alternating. In odd degree apply the
surjectivity of the type map for the split odd special orthogonal group
\cite[Theorem~7.4, pp.~8--9]{piGil1} to the signed permutation of the moving
lines. The defining space consists of those lines and a single fixed line,
and trace duality gives a symmetric coefficient \(a_*\) and a middle
coefficient \(m_*\). Change basis once over the mixed field, and write
\(\theta\) for the pinned involution in this basis. Then
\[
  T=Z_{\GL_d}(U)=\Res_{E/F}\mathbf G_m ,
\]
with a further factor \(\mathbf G_m\) in odd degree; we write
\(T=\prod_B\Res_{B/F}\mathbf G_m\), where \(B\) runs through the field
factors of \(E\) and, in odd degree, \(B=F\) for the middle line. The
involution acts on \(T\) by \(t\mapsto\tau(t)^{-1}\), with inversion on the
middle factor. The map \(t\mapsto t/\tau(t)\) on the pairs identifies the
coinvariant torus \(T_\theta=T/(1-\theta)T\) with \(U\); the middle factor
disappears in this algebraic quotient, but characters are still evaluated
on the full torus \(T\).

\emph{The change of the twisted element.} Write a form as \(\delta\theta\).
The left action on forms replaces the first argument by its inverse
translate, so \(\delta=\tau(a/a_*)^{-1}\) on the pairs and
\(\delta=m_*/m\) on the line. The image of \(\delta\) in \(U\) is
\[
 (a/\tau a)(\tau a_*/a_*)=(-1)^{d+1}a/\tau a=y .
\]
For a second coefficient \((a',m')\) we therefore have
\[
  t=\delta'\delta^{-1}=\tau(a'/a)^{-1},
  \qquad t_{\rm mid}=(m'/m)^{-1}
\]
when the middle coordinate is present. These computations also give the
norm for the split binary torus, which the ellipticity convention of
\cite[\S1.8]{piWa2} excludes: there the two eigenlines are rational,
\(T=\mathbf G_m^2\), and the admissible map is the ratio, the opposite
ordering giving its inverse.

Use the absolute construction of \cite[\S5.3, p.~63]{piKS99}, with trivial
auxiliary extension of the endoscopic group. The chosen torus is already
defined over the mixed field, \(\delta\) is rational in it, and the
preceding norm is the chosen admissible identification. One may therefore
take \(g=1\) in that construction at both points, independently of the frame
used for the splitting invariant. The geometric hypercocycle there is
\((v_0^{-1},\delta^*)\), where \(v_0(\sigma)=g\sigma(g)^{-1}\) and
\(\delta^*=g\delta\theta(g)^{-1}\) (compare \cite[Lemma~4.4.A,
pp.~38--39]{piKS99}). The quotient of the two hypercocycles is \((1,t)\),
on the \emph{full} torus \(T\).

\emph{The two dual embeddings.} Let
\(\widehat H_1=(\widehat{\GL}_d^{\,\widehat\theta})^\circ\); it is
\(\mathrm{Sp}_{2r}\) for even \(d\) and \(\mathrm{SO}_{2r+1}\) for odd \(d\).
Use its induced pinning, and order the weight lines as
\(1,\ldots,r,\bar r,\ldots,\bar1\), inserting the zero weight in the middle
if present. Let \(\omega(w)\) be the permutation of these lines under an
element \(w\) of the mixed Weil group. For the symplectic and odd orthogonal
targets the embedding \(j\) has trivial Weil correction \(p(w)\), and the two
pinned dual groups coincide. For the even orthogonal target use the
symmetric matrix \(sA_d\), \(s=\operatorname{diag}(-1_r,1_r)\), where \(A_d\)
is the pinned alternating antidiagonal matrix. Then \(p(w)\) exchanges \(r\) and \(\bar r\)
on the nontrivial coset of the discriminant and is one otherwise
\cite[\S1.8, pp.~9--10]{piWa2}. The parity of the number of pairs reversed
by \(\omega(w)\) is the discriminant character, so
\(\omega_H(w)=\omega(w)p(w)^{-1}\) lies in the Weyl group of \(\widehat H\);
this includes rank one, where that Weyl group is trivial.

Use compatible \(\chi\)-data as in \S\ref{pi:classical-transfer-s1}, pinned
Weyl representatives \(n_1,n_H\) and the corresponding Langlands--Shelstad
cochains \(r_1,r_H\) \cite[\S2]{piLS87}. Suppressing the common Weil coordinate, put
\[
 m_1(w)=r_1(w)\,n_1(\omega(w)),\qquad
 m_2(w)=j_0\bigl(r_H(w)\,n_H(\omega_H(w))\bigr)\,p(w),
\]
where \(j_0\) is the defining representation and \(\omega_H=\omega\) when
\(p=1\). These are the two embeddings of the same torus, through
\(\widehat H_1\) and through the endoscopic group followed by \(j\), and they
induce the same permutation of the distinct weight lines. The order in
\cite[\S4.4, p.~40]{piKS99} is \(\xi_T=a_T\xi_1\); hence
\begin{equation}\label{pi:twisted-cocycle}
 a_T(w)=m_2(w)m_1(w)^{-1}\in\widehat T,\qquad
 a_T(ww')=a_T(w)\,{}^{\omega(w)}a_T(w'),
\end{equation}
the second identity following by multiplying the two embeddings. The dual
hypercocycle is \((a_T^{-1},s_{\rm ad})\), where \(s_{\rm ad}\) is the image
of the endoscopic element. By \cite[(A.3.13), p.~137]{piKS99}, in the
notation of \cite[\S4.3, p.~11]{piKS}, its pairing with \((1,t)\) gives
\(\langle t,a_T^{-1}\rangle_{\rm cl}=\langle t,a_T\rangle_D\) for the third
factor of the old normalization. The normalization (5.5.1) of \cite{piKS}
keeps this third factor and inverts the root factor, while (5.5.2) inverts
the third factor. The splitting and Whittaker terms are constant in either
quotient.

\emph{One bound for all the remaining evaluations.} Over the limit field
fix a finite Galois extension \(M\) that splits the labeled diagram,
contains the discriminant field and kills all the root characters and their
conjugates. Choose coset representatives in its Galois group and lift them
to the Weil group. In each cochain the character entries are evaluated on
elements \(w_iww_{i'}^{-1}\) of the Weil group of a root field, with \(i'\)
given by the coset permutation; for a symmetric orbit take both signed
representatives, using a fixed element that reverses the root. The
additional coroot signs use only the permutation of positive and negative
roots \cite[\S2.4, pp.~17--18]{piWa2}. Thus both cochains, and the quotient
\(a_T\), factor through the Galois group of \(M\), on every sufficiently
close copy.

For each field factor \(B\) of \(E\), for the field \(F\) of the middle line
and for the root fields, use the norm \(N_{M/B}\). Every root character is
trivial on the corresponding norm subgroup. So is each factor of the
character \(t\mapsto\langle t,a_T\rangle_D\) of \(T(F)=\prod_BB^\times\), by
Shapiro's lemma and reciprocity, since each coordinate cocycle is trivial on
\(W_M\). To obtain a common open subgroup of norms, choose
\(u_B\in\mathcal O_M\) with \(\operatorname{Tr}_{M/B}(u_B)\ne0\), which is
possible by separability, and put
\(d_B=v_B(\operatorname{Tr}_{M/B}(u_B))\). By \S\ref{pi:classical-fields-s4}
the coefficients of the polynomial \(P_B(X)=N_{M/B}(1+u_BX)\) continue to the
close fields, and \(v_B(P_B'(0))=d_B\) on a tail. For \(n>2\max_Bd_B\) and
\(b\in1+\mathfrak p_B^n\), Hensel's lemma at zero for \(P_B(X)-b\) gives
\(b\in N_{M/B}(M^\times)\), uniformly on that tail.

Finally, the variable expressions in the root factors are the differences
from one in type \(R_1\), the two factors with signs in type \(R_2\), and
the sum with one in type \(R_3\) \cite[\S4.3, (4.3.2)--(4.3.4),
pp.~36--37]{piKS99}. Indeed an orbit joining different moving pairs gives a
ratio of two distinct labeled entries, a root within a pair gives a single
entry, and an orbit meeting the middle line gives a single entry; the last
two use the indicated signs. Thus every expression that occurs is nonzero at
the limit. The constant denominators, including any correction by \(2\),
cancel before valuations are taken. Shrink the box of coefficients so that
\(t\) and every ratio of root expressions lie in the principal units just
obtained, each in its own field. A single shrinking suffices, since the
finitely many nonzero expressions have fixed valuations, and the absolute
discriminants are constant on the box as well. This proves the lemma, also
for the alternating reference at residue characteristic two.
\end{proof}

Now take the indicator \(f_B\) of a sufficiently small full product box at the
point, and let \(A_B>0\) be the value of the unweighted right side on its
image. On every mixed copy on a tail the actual transferred orbital profile
there is \(\lambda_{i,B} A_B\), with \(\lambda_{i,B}\ne0\) by Lemma~\ref{pi:twisted-box}
and mixed regular transfer. By smooth descent (\S\ref{pi:stable-corners-s5})
take \emph{one} target test \(h_B\) whose copies are mixed matches. Its stable
profile at the chosen point and at any continuation copies by bounded
conjugators (\S\ref{pi:stable-corners-s6}). Thus \(\lambda_{i,B}\) is
eventually equal to the value of that profile divided by \(A_B\). This proves
existence of the eventual mixed weight without knowing in advance that it
converges, and without an Arthur character calculation. It is independent of the test chosen
by stable density, independent of the field sequence by interlacing, and
independent of the box by passing to a common subbox. Taking nested boxes also
proves local constancy and invariance under the rational changes of basis.
For a change \(m\mapsto mu^2\) of line representative, continue
\(u\in F^\times\) and use the square of that continuation on every mixed
copy. This defines \(\lambda\).

\subsubsection{The character identities}\label{pi:twisted-transfer-s3}

For arbitrary \(f\) take the target \(h\) of smooth descent. At a fixed very
regular invariant restrict the support over a small compact open about it.
Every continuation over its center lies in corresponding boxes on a tail, by
compactness, the separable polynomial and the chart cover. The mixed
calculation just made for these finitely many boxes proves
\eqref{pi:twisted-transfer-2}. A regular reverse lift follows by dividing a
single box indicator by its nonzero transferred value, shrinking the projected
ball as needed. The very regular open is dense on each regular torus
chart. Thus equality on it suffices to determine the stable class of \(h\), by
local constancy of untwisted orbital sums and stable density
(\S\ref{pi:stable-corners-s6}). In particular another such \(h\) also copies to
matches on a tail.

For a fixed \(Y\) or \(\Psi\) the mixed identities on that pair return to
\(F\). On the linear side use the positive extension on the standard and head
(\S\ref{pi:stable-corners-s3}). On the target, all stable standard sums return
by the unlabeled comparison and parabolic induction in compact sections, with
the fixed discriminant embedding. For the identity for local arithmetic
kernels use the mixed expansion \eqref{pi:classical-arthur-1} and
Theorem~\ref{pi:marked-characters-result1} at \(s=1\), using
\eqref{pi:sign}. Both use the same conormal
coefficients and stable standards. This also handles a nonsplit even target
without a comparison of individual enhancements on the nonsplit group. It proves
\eqref{pi:twisted-transfer-1}.

\subsubsection{Rational coefficients and the projective quotient}%
\label{pi:twisted-sheets}

The description of the torus term in the proof of Lemma~\ref{pi:twisted-box}
shows how the weight depends on the rational coefficients \(b\) and \(m\), and
this gives the transfer for the projective group in odd degree.

\begin{corollary}\label{pi:twisted-ratios}
At fixed \(y\), the weight for a symplectic or odd orthogonal target is
independent of \(b\) and, when present, of the middle coefficient \(m\). For
the even orthogonal target and \(c\in K^\times\),
\begin{equation}\label{pi:twisted-ratios-1}
 \frac{\lambda(y,bc)}{\lambda(y,b)}
      =\prod_i\kappa_{E_i/K_i}(c_i),
\end{equation}
where \(\kappa_{E_i/K_i}\) is the quadratic character of the norm from
\(E_i\), trivial on a split pair. On scalars \(c\in F^\times\) this product is
the discriminant character of the target.
\end{corollary}
\begin{proof}
In a mixed copy the root arguments, the splitting terms and the discriminants
are fixed, so only the torus term varies. In the first two cases use identical
data in the two embeddings of \eqref{pi:twisted-cocycle}; then \(m_2=m_1\) and
the torus term is trivial. In the even orthogonal case the change of the
toral point is \(c^{-1}\in K^\times\subset E^\times\), and the dual of this
inclusion multiplies the two entries in each opposite pair. Restrict to
\(W_{K_i}\) and take the pair at the chosen embedding of \(K_i\); both
matrices preserve this plane. The first preserves its alternating form and
has determinant one. The second preserves its symmetric form; it has
determinant one on the subgroup fixing the two lines and minus one on the
coset interchanging them. Thus the product of the two entries of \(a_T\) is
the character of the quadratic algebra \(E_i/K_i\), and Shapiro's lemma and
functoriality give \eqref{pi:twisted-ratios-1}, in either convention for the
pairing. For the inclusion of scalars multiply all the entries; the result is
\(\det p(w)\), the discriminant character. These finite characters are copied
on close fields by \S\ref{pi:classical-fields-s4}, so passage to the two
eventual values proves the assertions over \(F\).
\end{proof}

\begin{corollary}\label{pi:twisted-projective}
For \(d=2r+1\), Theorem~\ref{pi:twisted} descends to the twisted projective
linear group: with quotient measures, put \(m=1\), omit the integral over
\(Q\), and replace the ambient linear group in \eqref{pi:twisted-transfer-2}
by its projective quotient. The weights and the discriminant \(R_X\) are
unchanged.
\end{corollary}
\begin{proof}
Give \(F^\times\) the Haar measure of mass one on the units, and push a test
function forward by \(f^\natural(\bar x)=\int_{F^\times}f(zx)\,d^\times z\).
Every compact smooth test function on the projective quotient is obtained in
this way, by local sections and the indicator of the units. A stabilizer in
the projective group has a unique lift acting as the identity on the
distinguished line: a similitude preserves the asymmetry and hence this line,
and its multiplier is the square of its action there. The normalized lift
belongs to \(U\).

For each representative \(m\), replace \(b\) by the class \(b'=b/m\); this
permutes the finite set of classes \(b\). Then \(x(y,b,m)\) is represented by
\(m\,x(y,b',1)\), and the weight is unchanged by
Corollary~\ref{pi:twisted-ratios}. Disintegrate \(U(F)\backslash\GL_d(F)\)
over \(U(F)\backslash\PGL_d(F)\). Conjugation by a scalar \(z\) in the fiber
multiplies the form by \(z^2\), so the two integrations in \(m\) and \(z\)
give exactly \(f^\natural\), by \eqref{pi:twisted-transfer-3}. The central
direction was already omitted in \(R_X\). Finally, the defining parameter has
determinant one, so both linear representations in
\eqref{pi:twisted-transfer-1} have trivial central character; their positive
extensions factor through the quotient, and their traces use the same
pushforward. Pushing forward a regular reverse lift gives the last assertion
of Theorem~\ref{pi:twisted}.
\end{proof}
\space
\subsection{Hecke algebras and elliptic inner products on pure inner forms of orthogonal groups}\label{pi:pure-corners}

On a pure inner form of a split odd or even special orthogonal group we
compare the Hecke algebras of fixed level with those over close local fields
(Proposition~\ref{pi:pure-corners-result1}), as the Kazhdan isomorphisms do for
split groups, and show that a discrete character is detected by averages over
small elliptic boxes (Lemma~\ref{pi:pure-corners-result2}). Both are used
for the pure character identities of \S\ref{pi:pure-labels}.

Let \(G\) be split \({\rm SO}_{2n+1}\) or split \({\rm SO}_{2n}\), semisimple,
including ranks one or two where appropriate. Let \(G_b\) be the pure inner form of a fixed
class \(b\), and use the same class over the mixed approximations of \(F=\mathbb
F_q((t))\). We need a geometric comparison on fixed levels, with no bound on a
varying discrete packet.

\subsubsection{Hecke algebras of fixed level on the pure inner form}\label{pi:pure-corners-s1}

\begin{proposition}\label{pi:pure-corners-result1}
There is a decreasing basis \(K_m^b\) of compact open subgroups of \(G_b(F)\)
such that at every fixed level the complex Hecke algebras are isomorphic on a
mixed tail. They match normalized double cosets bijectively and preserve
volumes in units of \(K_m^b\). Every fixed double coset matches any
continuation of its representative in smooth coordinates on a tail depending on
the coset. A finite number of levels, rational Levi operations and the even
outer operation can be compared together. In particular all the induction,
occurrence and matrix-coefficient assertions in the split argument
(\S\ref{pi:classical-fields-s1}) apply, using compact flag charts as in the
nonsplit argument (\S\ref{pi:stable-corners-s2}).
\end{proposition}

Here is a proof in these pure cases. It gives the geometric control in addition
to the existence of an isomorphism as in \cite[Theorem 4.1 and \S4.1]{piGa2}.
Use the usual split alcove, with translation coordinates in \(\mathbb Z^n\).
The nonzero class of the coroot quotient has length-zero representative
\[
x\longmapsto e_1+w x ,
\]
where \(w\) changes the sign of the first coordinate in odd dimension and of
the first and last in even dimension. This preserves the alcove by the
inequalities for the highest root and the simple roots (in rank one it is
\(x\mapsto1-x\), in \(D_2\) it complements both simple coordinates). Represent
\(w\) by swaps of the corresponding hyperbolic pairs, multiplying the middle
line by \(-1\) if needed in odd dimension. Multiply by the translation
represented by the appropriate uniformizer cocharacter. The resulting \(\dot
b\) has square one since \(w e_1=-e_1\), and is defined on the split group over
the base field. This realizes the class by the Kottwitz invariant and the
unramified cocycle with Frobenius value \(\dot b\). In the quasi-split case use
one. The construction uses the split smooth special orthogonal group of a
quadratic space, also at two. In taking bounded matrix limits use equations of
the connected Chevalley model in a closed faithful embedding. In even
characteristic the determinant equation alone would not select the proper
component. The Weyl representatives are the integral isometries specified
above. The pinned outer operation in even dimension interchanges the last pair,
commutes with \(\dot b\), and preserves the alcove. Adding hyperbolic planes
can be done without changing the old cocycle by keeping the indicated old axes
at the ends. For a rational Levi with linear slots use the corresponding
isotropic planes and the same residual form. Equivalently use the pure Levi
class mapping to \(b\), since the torsion of its fundamental group maps
injectively and association of the flags is rational.

Over the completed maximal unramified field write \(\sigma={\rm Int}(\dot
b){\rm Fr}\), \(I\) for the split Iwahori and \(K_m\) for the congruence kernel
of its smooth connected model modulo \(\varpi^m,\ m\ge1\). These subgroups are
preserved by \(\sigma\), by the affine-root coordinates. Take
\(K_m^b=K_m^\sigma\). Points fixed by \(\sigma\) already lie over the
unramified quadratic field since \(\sigma^2={\rm Fr}^2\). The finite groups
\(I^\sigma/K_m^\sigma\) copy, since \(I/K_m\) in the split alcove coordinates
does, with the indicated permutation, unit signs and uniformizer shifts on root
parameters. More explicitly the positive and negative root parameters have
initial depths zero and one and the torus uses integral units. Conjugation by
the length-zero representative takes each parameter at its initial depth to the
new parameter at its initial depth, with a sign. After dividing each by its
initial power the formulas are integral in the truncated ring. Any fixed point
modulo the level lifts by Lang's theorem on the kernel.

We detail the uses of fixed points. Use the split Iwahori--Bruhat decomposition
by the extended affine Weyl group \(\widetilde W\). A cell meeting the fixed
group has \(\sigma w=w\). For any such \(w\) choose a fixed normalizer lift
\(n_w\): correct a lift on the right by a torus unit using Lang's theorem,
since the error is in the split integral torus. All finite lists of these lifts
can be continued, including the fixed equations. Indeed the correction equation
on torus units lifts compatibly through all finite truncations by Lang on the
successive vector groups. At every fixed truncation the equation is the same
over the two fields. One may therefore match any increasing sequence of
available precisions before lifting. The same applies to the \(I^\sigma\)
representatives above.

For \(H=I\) or \(K_m\) the intersection \(H\cap n_wHn_w^{-1}\) has connected
congruence quotients. In the split group its coordinates are the common torus
level and the root parameters at the larger of the two lower bounds. To see the
intersection statement, both groups have ordered root decompositions for the
same order of negative roots, torus and positive roots. The second uses the
transported order before conjugation. Factorization in arbitrary root order
here follows by reduction first in the unipotent radical of the Iwahori special
fiber, then by successive congruence quotients. In the first reduction the
positive roots have the height filtration, the depth-one negative
coordinates form the opposite tangent module modulo the Borel, and the positive
group acts triangularly on those coordinates by height. Thus either ordering of
the two sets, or any interleaving, gives unique coordinates, with the unit
torus acting by invertible scalings. At higher levels the derivative in these
root coordinates is invertible. For \(K_m\) the first nonzero quotient is
already additive. Uniqueness in the common big cell over the field proves the
assertion. The intersection modulo a sufficiently deep common \(K_h\) is
therefore a product as a variety of a connected torus if present and affine
spaces. The Frobenius descent is defined on this quotient since \(w\) has a
fixed lift and \(K_h\) is stable, normal in \(I\), and contained in the
intersection for large \(h\). Lang on these groups and successive kernels,
followed by completeness, gives trivial first cohomology for the descent
equation. In particular
\[
(H n_w H)^\sigma=H^\sigma n_w H^\sigma .
\]
Indeed the discrepancy of any two-sided expression with its Frobenius translate
lies in that intersection and can be removed there. For \(K_m\) the same proof
works with \(i n_w i'\) for fixed \(i,i'\in I^\sigma\) since \(K_m\) is normal
in \(I\). It works for \({\rm Fr}^2\) as well. This proves that the rational
\(K_m^b\)-double cosets inject into the split \(K_m\)-double cosets over the
unramified quadratic field and are represented by \(i n_w i'\).

For the uniformity over \emph{all} \(w\), choose the following finite alphabet.
Include the fixed length-zero group, representatives of
\(I^\sigma/K_m^\sigma\), and lifts of longest elements of finite parabolics
generated by a single orbit of the affine simple reflections under \(\sigma\).
Every fixed \(w\) is a length-additive word in these Weyl letters. In fact its
left descents in positive length contain a whole orbit. The parabolic of the
descents is finite and its longest element for that orbit can be removed on the
left with additive lengths, by the Coxeter parabolic decomposition. Continue to
length zero. Take the normalizer lift for the word to be the product.

For an additive pair \(x,y\), split probability double cosets of their lifts
multiply to the probability double coset of the product. Indeed
\[
K_m=(K_m\cap n_x^{-1}K_m n_x)(K_m\cap n_y K_m n_y^{-1}).
\]
For each root consider its lowest positive affine translate on the alcove. It
cannot be made negative by both \(x\) and \(y^{-1}\), by the inversion-set
criterion for length additivity. Thus its entire parameter group at the initial
depth plus \(m\) lies in one of the two intersections. Use the ordered
factorization above, placing the first set before the second. The torus
congruence lies in both. The resulting support inclusion descends to the
rational cosets by the fixed-point assertion, which proves the same probability
identity there. Multiplication by the initial and final \(I\) letters is
literal translation.

Over the unramified quadratic fields the split Kazhdan maps of \cite[Theorem
2.3 and Corollary 3.15]{piGa1} identify the split Hecke algebras of level \(K_m\) and their
probability bases. One can use the split principal level \(m+1\) inside
\(K_m\), averaging by the finite subgroup quotient. Averaging a probability
double coset on both sides gives the single corresponding probability measure.
The Cartan description gives the geometric copy on the finitely many letters.
Thus equality or inequality of \emph{any two} rational double-coset words is
preserved: it can be checked in the split Hecke algebra by the injection just proved,
and all word products there are single probability elements. Every mixed coset
is represented by one of the same words. This proves a bijection of rational
bases.

Finally the rational algebra over \(F\) is finitely presented by Bernstein
finiteness, as used in \cite[\S4.1]{piGa2}. Use the finite alphabet as generators.
The finitely many relations persist since all fixed compact convolution
calculations persist. For this last assertion one can use the unramified
quadratic descent just described: on bounded matrix sets, all conditions of
membership in a fixed translated subgroup are finite congruences, with bounded
denominators. A fixed rational point continues by the finite word
representatives with the remaining congruence factors lifted at increasing
precision. Conversely any sequence in bounded sets with bounded inverses has a
subsequence limiting to a rational point by the matrix equations and descent.
This proves persistence of fixed finite coset decompositions, including
disjointness and coverage. It gives the homomorphism on the rational algebras,
which is an isomorphism by the basis bijection. Inverse cosets and volumes
follow by the identity coefficients. Compatibility at deeper levels and under
the outer action follows by testing the generators. This proves the
proposition.

\subsubsection{Detection of a discrete character by averages over
boxes}\label{pi:pure-corners-s2}

Here the elliptic scalar product is Weyl integration on regular elliptic
conjugacy classes with probability on each torus and the discriminant.
For this normalization discrete characters on each semisimple group form an
orthonormal system, by the cutoff argument (\S\ref{pi:stable-action-s3}) over
\(F\) and \cite[\S6]{piAr1} in
mixed characteristic. In even dimension a weak character means the average over
the outer orbit. Distinct orbit averages are orthogonal with squared norm the
reciprocal of the orbit size.

\begin{lemma}\label{pi:pure-corners-result2}
Let \(\pi\) be any one discrete series representation over \(F\), and \(\widetilde\pi_i\) its
copies at fixed level. Let \(D\) be a finite linear combination of discrete
characters over \(F\). Let \(D_i\) be combinations of mixed discrete characters
of uniformly bounded elliptic norm. Suppose that on each sufficiently small
fixed regular elliptic conjugacy chart the average of \(D_i\) over the copied
torus ball eventually equals that of \(D\). It suffices to assume this on a
full-measure open and to allow the tail to depend on the ball. Then
\begin{equation}\label{pi:pure-corners-1}
\langle D_i,\Theta_{\widetilde\pi_i}\rangle
\ \longrightarrow\
\langle D,\Theta_\pi\rangle .
\end{equation}
If the left sides belong to a fixed discrete subset of \(\mathbb C\) closed in
\(\mathbb C\), equality holds eventually.
\end{lemma}

\noindent\emph{Proof.} The copies are discrete by the matrix-coefficient
criterion. The averages of their characters on each fixed ball also agree, by
taking a fixed transverse conjugation box with constant absolute Jacobian and
its normalized indicator as in the split calculation
(\S\ref{pi:classical-fields-s5}). On the inner form the chosen embeddings and
the centralizing tori continue by the smooth frame argument there with the
additional unramified cocycle above. An individual torus ball can be taken
disjoint from all nonidentity Weyl translates. The elliptic measure on its
image is its Haar measure times the discriminant: the rational Weyl denominator
cancels against the translates. A finite disjoint list stays disjoint.
Otherwise there are conjugate pairs with bounded points limiting into two of
the original compact balls, and the bounded conjugator argument
(\S\ref{pi:stable-corners-s6}) gives a limiting conjugacy. Torus volumes and
discriminants agree on a tail. This proof includes nonisomorphic elliptic tori.

Choose finitely many disjoint such charts on which \(\Theta_\pi\) is constant
and which capture all but \(\epsilon^2\) of its squared norm. This is possible
by regular local constancy and the elliptic Weyl integral, using compact open
refinements and the finite integral. The orthogonal projection onto their
normalized indicators has the same norm and same coefficients for
\(\Theta_{\widetilde\pi_i}\) on the copied charts. Both residual norms are
therefore at most \(\epsilon\). The projected pairings agree by hypothesis.
Cauchy--Schwarz bounds the error by \(\epsilon(\|D\|+\sup_i\|D_i\|)\). This
proves \eqref{pi:pure-corners-1}. Discreteness of the allowed values proves the
last assertion. \hfill\(\square\)

The proof requires no uniform radius for constancy of the mixed characters, and
the \(D_i\) need not be known to occur at a common level. The proof of
Proposition~\ref{pi:pure-corners-result1} uses only a split comparison over a
fixed unramified extension and connected congruence intersections, without
division by the residue characteristic.
\space
\subsection{Endoscopic character identities on pure inner forms of orthogonal groups}\label{pi:pure-labels}

Let \(G\) be split special orthogonal over \(F=\mathbb F_q((t))\), semisimple,
and \(G_b\) a pure inner form with its identification. For this \(G\) these are
exactly the basic classes. Use pinned data along the standard Levi embeddings
and the invariant convention in even dimension. Use the actual central
character \(\kappa_b\) on the component group \emph{before} its central
quotient. Write the Kottwitz sign as \(e_b=(-1)^{\operatorname{rk}_F
G-\operatorname{rk}_F G_b}\).

\begin{theorem}\label{pi:pure-labels-result1}
For every fixed finite list of L-parameters the fixed-level
correspondence to sufficiently close mixed fields identifies the
\(G_b\)-members of the regular kernel, with their individual sign characters,
with the mixed Whittaker-normalized endoscopic table, counting outer orbits in
even dimension. The pure character identities \eqref{pi:pure-labels-3} below
hold over \(F\) on arbitrary smooth matching tests, with smooth forward
transfer. They include the identities at every element \(s\) of the centralizer of
a local Arthur parameter, using the endoscopic datum of its semisimple part,
and determine the multiplicity table in the invariant convention.
\end{theorem}

The proof uses mixed pure \emph{tempered} endoscopy only, and no mixed
classification of general Arthur packets on nonsplit inner forms.

The quasi-split comparison is already proved (Theorem~\ref{pi:classical-fields-result2}). We
give the proof for the other class. In dimension two split there is no other
basic class of torsion weight and the comparison of the torus itself is by
reciprocity. For the split symplectic groups the only pure inner form is the split group itself.

\subsubsection{Cited results and signs}\label{pi:pure-labels-s1}

Use \cite[\S\S2.1--2.2, 3.1, 3.4 and 3.6]{piMR} on pure forms with the
Whittaker transfer factor. See also \cite[Theorems 3.11 and
3.14]{piIsh} for the odd series and \cite[Conjecture
17.1(2)--(4), Remark 17.2, Theorem 17.3 and Definition 17.4]{piCun} for
the precise tempered scope, including the orthogonal convention. We use the
positive tempered members and put the Kottwitz sign on the side of the
character identity: transfer of the stable endoscopic sum is \(e_b\) times the
virtual character \(\sum_\eta\eta(s)\Theta_{\pi_\eta}\). The normalized Hasse character in \cite{piMR} is the nontrivial
character exactly on the other pure class. This is a separate sign from \(e_b\). For instance the
other orthogonal space of split even discriminant has rank loss two. Use the
rank calculation (\S\ref{pi:inner-stability-s1}) in either characteristic.

For the connected even convention, an outer-fixed irreducible representation has two extensions to
the full group and an exchanged pair has one induced irreducible representation. Restricting the full distribution at \(s\) to the identity component and dividing by two gives
exactly one averaged character per orbit, by Clifford theory and restriction of
the determinant signs to the connected parameter centralizer. More explicitly
when the parameter admits an improper centralizer element, a character of the
component group for the special orthogonal dual has two extensions to the full
sign group. Both have the same central weight and agree at the element \(s\) used here. When there is no such element the sign groups agree and the restriction
gives the two mates. This is the restriction convention of \cite[Definition 17.4]{piCun}.
This reduction applies to the mixed facts below and is consistent with the
pinned outer action on our pure group, since the representing cocycle in the
fixed-level proof (\S\ref{pi:pure-corners-s1}) is fixed by that action.

\subsubsection{A trace identity between the two pure inner forms}\label{pi:pure-labels-s2}

For a discrete bounded \(\Lambda\) put \(A=\pi_0 Z_{\widehat G}(\Lambda)\). For
\(s\in A\) use the actual sign representative on the Jordan blocks. Put
\[
X_{s,b}=\sum_{\eta|_Z=\kappa_b}\eta(s)\Theta_{\pi_\eta},
\qquad t_s=\operatorname{tr}(s\mid V),\qquad V={\rm Std}_{\widehat G}.
\]
An empty sum is zero. In even dimension the displayed characters are averaged
as above. For a strongly regular elliptic \(g_b\) with torus \(T\), write
\(g_{b,\lambda}\) for the quasi-split rational class obtained by translation by the
coinvariant of the weight \(\lambda\) of \(V\). In the signed coordinates of
the torus calculation (\S\ref{pi:classical-fields-s4}), the entire pure stable
fiber over both forms is the bit group based at any quasi-split representative.
Each defining weight toggles the bit of its negative orbit. Indeed every
elliptic orbit is negative and each weight has odd coordinate sum. Thus the
translation changes the form. It has order two, so the direction of translation
is immaterial.

In both characteristics one has
\begin{equation}\label{pi:pure-labels-2}
e_b\, t_s X_{s,b}(g_b)
=\sum_{\lambda\ {\rm in}\ V} X_{s,0}(g_{b,\lambda}).
\end{equation}
Over \(F\) use the unlocalized comparison \eqref{pi:stable-action-3} on the
individual quasi-split discrete series and the minuscule trace
(\S\ref{pi:inner-stability-s2}) \emph{before} inserting stable values at its
fixed points. The cocharacter is \(e_1\) and its minuscule positions are
exactly the defining weights. The geometric sign is \(e_b\) and
dualization does not change order-two signs. Tensoring the quasi-split sign sum by
\(V|_A\) gives \(t_s\) times the other sign sum: at any new character sum over
the \(A\)-weights of \(V\) and remove each such weight to get precisely one
quasi-split enhancement. This proves \eqref{pi:pure-labels-2}. The quasi-split side of
the comparison at this point uses the regular kernel of the bounded parameter, independently of
any mixed parameter assignment to the inner group.

In the mixed field use the endoscopic character relations just cited and the
pure-factor variation of Hansen--Kaletha--Weinstein, (A.1.2)--(A.1.4) and Lemma
A.1.1~\cite{piHKW}. For each matching stable endoscopic element, replacing
\(g_b\) by \(g_{b,\lambda}\) multiplies the factor by evaluation on \(\lambda\)
of the transported \emph{lift} of \(s\) in the dual torus. This uses the pure
transporter, so one must retain the central component. In the coordinates of the torus the
lift is conjugate to the given sign in the chosen embedding, up to simultaneous
outer transport. Sum over the weights to get \(t_s\). Taking the opposite
transporter does not change a sign. This proves \eqref{pi:pure-labels-2} with
the same parity. Replacing \(s\) by its product with the nontrivial dual scalar
changes the signs of both \(t_s\) and \(X_{s,b}\), as it must. There is no
normalization using a generic member on the inner form.

We explain the copying of all translated classes in \eqref{pi:pure-labels-2}.
Choose a rational embedding of the torus into the quasi-split group for the
stable class, available by quasi-split rationality. Use the embedding argument of the signed orbit
calculation (\S\ref{pi:classical-fields-s4}) on both sides, with the extra
unramified descent cocycle on the inner side. The pure transporter cocycle in
\(T\) uses the two embeddings and that cocycle. These all continue over one finite
Galois diagram. They give exactly the same bits by the cup product comparison
(\S\ref{pi:classical-fields-s4}), testing each bit against the nontrivial
component of the dual norm-one torus. The sum of the bits records the pure
class. The exact sequence for rational classes therefore gives every class and
the same translation rule. This argument also applies off the elliptic set,
with only the negative orbits contributing. When there are no negative orbits
there is no class on the nontrivial form in either field.

\subsubsection{From discrete data to all bounded data}\label{pi:pure-labels-s3}

Fix \(\Lambda\) with the weighted sizes of its Jordan blocks strictly superincreasing
as in the separation calculation (\S\ref{pi:classical-labels-s2}). Every
\(t_s\) is nonzero, even for the lifts of a class modulo center. On each small
elliptic ball the averages of the actual mixed \(X^{\rm en}_{s,b}\) thus equal
those of \(X_{s,b}\) on a tail. Indeed \eqref{pi:pure-labels-2} reduces this to
averages of the virtual characters on the \emph{quasi-split} form. Those averages agree by the quasi-split
comparison (Theorem~\ref{pi:classical-fields-result2}) on the normalized transverse boxes.
The probability ball is common to all the translated classes. The mixed virtual characters
have uniformly bounded elliptic norms by discrete orthogonality and the fixed
number of signs.

For a discrete series representation in our \(b\)-packet apply the averaged box lemma
\eqref{pi:pure-corners-1} with \(D=X_{s,b}\) and \(D_i=X^{\rm en}_{s,b}\). The
inner products lie in \(\tfrac12\mathbb Z\), so they eventually agree. At
\(s=1\) this identifies membership in the correct packet. Dividing by that
nonzero coefficient at each individual irreducible representation identifies every sign by the
other values of \(s\). The counts agree by the character lists, so this is a
bijection. It was unnecessary to know a detecting level for the mixed members
before this step.

For \emph{any} discrete bounded \(\Lambda\) the very same argument with \(s=1\)
identifies the packets as sets, without enhancements, since \(t_1=\dim V\). For an arbitrary
bounded parameter, use a minimal parameter Levi with the corresponding discrete
data. If it is irrelevant the packet on the given form is empty, by the central
test on both lists. Otherwise the unweighted tempered packet is the sum of
inductions of the discrete Levi packet, by bounded branching
(\S\ref{pi:chambers-s3}) and the mixed tempered relation
\cite[\S3.6 (1)]{piMR} with its proof by induction of the stable sum. The Kottwitz signs agree
for a rational Levi. In even dimension the residual inner space has positive
dimension throughout. Restriction from the full orthogonal group commutes with
induction by the single double coset, so the same averaging convention applies.
The linear comparison and fixed-level induction (\S\ref{pi:pure-corners-s1})
now identify the two lists as sets. Only the sets with their occurrences are
needed here. This proves the bijections without enhancements for all
intermediate parameters, without a Plancherel formula on the inner form.

Apply \S\ref{pi:classical-labels-s4} with these bijections.
At the enlarged end the preceding elliptic test gives every sign.
Along the chain the new planes are hyperbolic, the central
character is preserved and occurrence reflects by
\S\ref{pi:pure-corners-s1}. The same calculation at fixed level transports
the polar heads. This proves the assertion.

\subsubsection{Transfer on arbitrary compact tests}\label{pi:pure-labels-s4}

First suppose that \(s^2=1\) on the defining space, allowing \(s=1\). This
gives the two sign spaces of \(s\), either of which may be zero. For general
\(s\) we use its semisimple part, as explained below. Let \(H_s\) be the quasi-split endoscopic group of \(s\) and \(f\)
a compact smooth test on \(G_b\), invariant under the outer operation where
required. Use
the matching convention of standard endoscopic transfer \eqref{pi:classical-transfer-1} on
the pure group, multiplying the quasi-split factor by the pure transporter
pairing with the fixed lift of \(s\). This is the pure specialization of
\cite[\S7.3, (25)]{iibDil}. All strongly regular matching diagrams and absolute
factors return at each fixed point by the bit calculation above and the quasi-split
absolute comparison. Orbital volumes copy by the same bounded
conjugator proof in the descended embeddings.

Apply the proof of \S\ref{pi:stable-corners-s5}. Assertion 1
of \S\ref{pi:stable-corners-s4} applies by the discrete comparison
and the comparison at fixed level on the pure form, with relevance imposed.
For the generic source polynomial use the induction of
\S\ref{pi:classical-labels-s4} on the fixed residual list,
taking zero for an irrelevant Levi and the same $e_b$ throughout.
Assertion 2 and density involve only the quasi-split target.
This gives a single compact match, with its bounded identity, by
return of the regular profiles.

For every such match the identities are
\begin{equation}\label{pi:pure-labels-3}
\begin{aligned}
S_{\Phi_s}(h)&=e_b\sum_{\eta|_Z=\kappa_b}
\eta(s)\,\Theta_{\Delta_{\Phi,\eta}}(f),\\
D_{\Psi_s}(h)&=e_b\sum_{\pi\ {\rm on}\ G_b}
{\rm tr}\bigl(cs\mid E_{\pi,\Psi}^{\vee}\bigr)\Theta_\pi(f).
\end{aligned}
\end{equation}
Stability on $H_s$ permits every match. Apply
Proposition~\ref{pi:bounded-transfer} with $\epsilon_x=e_b$,
using the fixed spaces of \S\ref{pi:classical-arthur-s3} and zero
on irrelevant polar data. This proves both lines. Since $s\mapsto
cs$ permutes the components, Fourier inversion and independence
of averaged characters recover all the multiplicities. Changing
the lift by the central scalar changes both the pure pairing and
the virtual character on the other pure form by the same sign.

\emph{Arbitrary elements of the centralizer.} For a general element \(s\) of
the centralizer of the parameter we use the endoscopic datum of its
semisimple part. Indeed the unipotent part of \(s\) belongs to the identity
component (take its logarithm in the complex centralizer), and every trace in
\eqref{pi:pure-labels-3} keeps its value when the unipotent part is dropped.
We may therefore assume that \(s\) is semisimple. Besides its two
sign spaces, write its remaining defining space as
\[
  \bigoplus_{\{\alpha,\alpha^{-1}\},\ \alpha\ne\pm1}
         (W_\alpha\oplus W_\alpha^\vee),
\]
where \(W_\alpha\) is the \(\alpha\)-eigenspace, for one chosen member
\(\alpha\) of each pair. The parameter preserves the two summands and their
perfect pairing. The connected dual centralizer therefore acquires a factor
\(\GL(W_\alpha)\), embedded by \(g\mapsto(g,{}^tg^{-1})\) in paired bases,
and the parameter on \(W_\alpha^\vee\) is the contragredient of the
parameter on \(W_\alpha\). Each pair has determinant one and contributes no
discriminant correction to the sign spaces. These are exactly the
additional split general linear factors of \cite[\S17.4, (17.14),
Remark~17.2 and Theorem~17.3]{piCun}, and we use the mixed \emph{bounded}
identity there, with the same restriction and division convention as
above. When there is no residual space in even dimension we keep the two
terminal placements; their simultaneous outer transports agree on the
invariant tests.

We can replace the eigenvalues \(\alpha\) by roots of unity, still distinct
up to inversion and different from \(\pm1\). Indeed the ratios of the old
and the new scalars on the paired summands belong to a connected torus in
the centralizer of the parameter, so the component of \(s\) and the traces
on enhancements are unchanged. The sign spaces and all equalities and
inverse pairings among the eigenvalues are preserved. Hence the eigenspace
decomposition of the defining space, the Lie algebra fixed by \(s\) with its
grading, the endoscopic group, its embedding and the roots used for the
absolute factor are unchanged. At a matching torus the change lies in the
connected fixed points of its dual, since these block scalars are fixed by
the Weil action. The splitting pairing sees only the component of its image
in the dual of \(T_{\rm sc}\), and the relative and pure pairings see only
its component in \(\widehat T^\Gamma\); all of them are therefore
unchanged. The remaining factors use the same root data, embedding and
Whittaker normalization. This proves the reduction to elements of finite
order for the actual matching relation, including the choice of lift.

Smooth descent extends to this product as follows. On a split general
linear target, stable conjugacy of regular semisimple elements is rational
conjugacy by Hilbert 90, and the tempered packets are singletons. The proof
of mixed stable density in \S\ref{pi:stable-corners-s1} applies directly,
since every Levi subgroup is a product of general linear groups and the
elliptic terms are discrete modulo the center. The comparison of regular
orbital integrals in \S\ref{pi:stable-corners-s6} uses the same root-height
calculation, with permutation tori. For the two finite lists of
\S\ref{pi:stable-corners-s4}, an inertia type on a general linear factor is
a sum of inertia orbits of bounded total dimension. Partition these orbits, with
multiplicities, into strings, each varying by its own unitary unramified
twist, without imposing a duality condition on the chosen half; there are
finitely many partitions. Their discrete linear factors copy by
\S\ref{pi:classical-fields-s1}, and their cuspidal supports use only
finitely many Bernstein components. The same common detecting level for the
cuspidal inductions works for all twists, and conversely a constituent at
that level in one of these components has the specified inertia type, by
compatibility with induction. Thus both assertions on finite lists apply to
the added factors. An inertia type of the source bounds these choices, since each string
and its dual occur in the ambient representation.

At generic independent unitary twists the new linear strings and their
duals are distinct, disjoint from the residual list and contribute
connected centralizers. The scalar of \(s\) on each such pair therefore
contributes one to the restriction of the sign characters. The source
polynomial is the induction with the fixed residual signs, zero for an
irrelevant induction, exactly as in \S\ref{pi:stable-corners-s5}, and the
target polynomial uses the usual parabolic induction of the general linear
factors in these variables. Equality on the generic set fixes the values at
collisions, by the mixed transfer identity on the whole bounded list.
Consequently the projection to the selected blocks, the cyclic rotation into
the Hecke algebra of the fixed level and the return of stable orbital
integrals in that proof apply without change. In the comparison of absolute
factors in \S\ref{pi:classical-transfer-s1} the added embeddings are split
with no Weil correction, and the changing block scalars have already been
disposed of. This gives a smooth match and its bounded identity.

Finally, the fixed Lie algebra on a pair consists of the elements
\((X,-{}^tX)\), with the induced grading, and both triples restrict as
required. Use the induced trace pairing, with its factor two on the linear
summand, on both sides. The conormal indicators and sections therefore
coincide on the product, and the reduction to finite order permits the
direct application of Proposition~\ref{pi:bounded-transfer}. At the identity
on the linear factors the stable sum at the Arthur involution is given by
the split member of Theorem~\ref{pi:linear-result2}, with \(d=1\) and weight
zero. This proves \eqref{pi:pure-labels-3} for every element \(s\) of the
centralizer, with the endoscopic datum of its semisimple part; no separate
endoscopic group is attached to a nontrivial unipotent part.

On each sufficiently close field the distribution prescription by
transfer of the mixed stable distributions with $e_b$ gives these same
multiplicities. Indeed \eqref{pi:classical-arthur-1} and continuation
of pure tempered transfer expand the virtual characters in the same finite
list of standard modules, whose composition factors copy. This
gives positivity for these copies. Over $F$ the selection of
Proposition~\ref{pi:even-selection} still applies. Indeed, passing to the
other pure class prescribes the central weight of the determinant
characters before the central quotient, and this weight is preserved by
the reflection; the moved orbits on the indicated connected factors still
have connected stabilizers, and the calculations of dimensions and norms
are unchanged.
\space

\section{Products of local arithmetic kernels}\label{pi:products}

The global arithmetic kernel \(\cK_\psi\) of Part~\ref{part:discrete} is built
from the restricted tensor product \(\bigotimes'_v\cK_{\psi_v}\) of the local
arithmetic kernels. This section provides its local ingredients: the directions of
the maps and the normalization of the spherical lines (\S\ref{pi:interfaces}),
the central correction that makes a finite tensor product of joint fibers a
representation of the global centralizer (Theorem~\ref{pi:balance-theorem}),
and the maps between such products.
\subsection{Self-twists and spherical lines}\label{pi:interfaces}

We fix the directions of the maps used to evaluate a product of local
arithmetic kernels: how a self-twist of a parameter acts
(Lemma~\ref{pi:based}, \eqref{pi:twist-direction}), and how the spherical lines
at unramified places are identified. The tensor and restriction rules are
those of Proposition~\ref{pi:shapiro}.

\begin{lemma}[Self-twists and spherical lines]\label{pi:based}
Suppose a linear lift of a projective symmetry satisfies
$g\psi g^{-1}=\chi\psi$ on the Weil part, fixing the triples.
On the regular kernel, or the local arithmetic kernel, of $\psi$, with the
transport of \S\ref{pi:transport-s2} along the determinant, the corresponding
operator $R(g)$ satisfies
\begin{equation}\label{pi:twist-direction}
 R(g)\Pi(h)=\chi(\det h)\Pi(h)R(g).
\end{equation}
For a product of linear groups with common twist use the product
determinant. On a split bounded inducing member of weight zero, realized
in its Whittaker model, the operator is multiplication of functions
by $\chi^{-1}\circ\det$. The same holds on any split basic class for
lifts of determinant one on each block. For an arbitrary linear lift on
a split block of size $n$ and weight $h$ this operator is multiplied by
$(\det g)^{h/n}$, and for several blocks by the product of these
scalars. For the compatible unramified data of
Proposition~\ref{pi:spherical-prop} the identifications on the nonzero
hyperspecial lines can be taken to preserve chosen generators.
\end{lemma}
\begin{proof}
The connecting cocycle $g^{-1}{}^{\psi(w)}g$ equals $\chi(w)^{-1}$.
Apply \eqref{pi:transport-3} and \S\ref{pi:transport-s6}, using
reciprocity for the determinant. This gives
\eqref{pi:twist-direction} for the full multiplicity space, including
the case of a local Arthur parameter. On the bounded linear member the Whittaker functional
is fixed, since its restriction to the special group is supported
on the trivial enhancement. For the Whittaker function
$W_u(h)=\ell(\Pi(h)u)$ it follows that
\[
 W_{R(g)u}(h)=\chi(\det h)^{-1}W_u(h).
\]
Here the Whittaker calculation uses a lift of determinant one, or any
lift in weight zero. Indeed, on a split block write $g=zg_0$ with
$\det g_0=1$. By \eqref{pi:linear-1} the central element $z$ acts by
$z^h$, and $n\mid h$, so this scalar is $(\det g)^{h/n}$, independently
of the choice of $z$. On a split class the character
\eqref{pi:linear-1} is trivial on the part of the centralizer of
determinant one, as on the class zero, so the preceding argument applies
to $g_0$.
The product assertion uses the tensor functional on the inducing
blocks. The argument does not require a Whittaker functional on
a non-generic quotient.

For the last assertion take integral diagrams on the trivial basic
classes, with the compatible hyperspecial subgroups $H_i$ and Whittaker
data of Proposition~\ref{pi:spherical-prop}. For $f$ carrying $H_1$ into $H_2$, the inverse of the
comparison in \eqref{pi:kernel-maps-1} sends the $H_2$-line into
the $H_1$-line. Both are one-dimensional by \S\ref{pi:spherical}
when the Weil data are unramified and the Deligne triples trivial.
The same conclusion in the spherical case follows from
the spherical quotient calculation there. For a finite commutative
diagram of such maps use a common unramified reference as in
\S\ref{pi:simultaneous-s1}, including the intermediate integral
pullbacks. Every comparison then identifies these lines with
the same line. Unramified twisting is trivial on its integral
group and a loop in the diagram acts trivially, since the
spherical member has trivial enhancement. On a diagram of
one-dimensional spaces compatible generators exist precisely when all
loop scalars are one, by transport from a base vertex in each connected
component. Choosing one generator on the reference line therefore gives
the assertion. On a split class of nonzero weight the lines retain, in
addition, the central scalars of the chosen lifts. Elsewhere we retain the actual level projector. In
particular a nonintegral change of coordinates need not preserve a
chosen vector.
\end{proof}

On the smooth dual the group action in \eqref{pi:twist-direction}
uses inverse transpose. On evaluating a linear map on a measurement
one instead precomposes with that map. Confusing the two operations
would already reverse the character in the linear calculation.
\space
\subsection{Products over finitely many places}\label{pi:local-product}\label{pi:product}

We assemble the local arithmetic kernels at a finite set \(P\) of places into
one space with an action of a global centralizer \(S\). After a central
correction \(\lambda\) the tensor products of joint fibers become
representations of \(S\) (\S\ref{pi:local-product-s1}); and the maps between
products of completed projective covers are the tensor products of the local
maps, with a Koszul sign, compatibly with changes of level and with
enlarging \(P\) (\S\ref{pi:local-product-s2}).

At a place $v$ take the fixed inner form or rigid inner twist, the semisimple
parameter \(\theta_v=r_v h_{D,v}(\abs{\cdot}^{1/2})h_{A,v}(\abs{\cdot}^{-1/2})\) of
\(\psi_v\), and $(N_v,\xi_v)=(e_{D,v},e_{A,v})$. For an additional nilpotent
logarithm \(z_v\in\Lie Z_{\widehat G}(\psi_v)\), restrict the action to its
stabilizer, using the retraction of \S\ref{pi:joint-matrices-s3}.
For an irreducible representation $\pi$ over this semisimple parameter write
$O_\pi,\alpha_\pi$ for the orbit and the enhancement.
Its joint fiber is
\begin{equation}\label{pi:raw}
E_{v,\pi}
=(\det T^*_{N_v}(K_v N_v))^{-1}\otimes
M(O_\pi,\alpha_\pi^\vee)_{(N_v,\xi_v)},\qquad
K_v=Z_{\widehat G}(\theta_v).
\end{equation}
Here \(M\) is the associated graded of the right filtered intermediate
extension on the space \(V_v\) of the chart at \(\theta_v\), with its local system of Hodge type zero, on the full
finite cover. Take the underived fiber and retain parity \(\dim O_\pi\bmod 2\).
For enhancements on inner forms insert and remove the auxiliary character as in
the version for inner forms \eqref{pi:arthur-fibre-3}. Use the zero space for a mismatch. Thus $\bigoplus_\pi\pi\boxtimes E_{v,\pi}^\vee$ is the
local arithmetic kernel of Theorem~\ref{pi:joint-result}, including the summands outside the L-packet. At the pair \((N_v,\xi_v)\) Theorem~\ref{pi:matrices}
gives all maps between the joint fibers on inner forms.
Theorem~\ref{pi:rigidmatrices} does so for a fixed rigid inner twist
and its compatible pure changes.
Use \eqref{pi:joint-matrices-5} on both the objects and their
maps, with conjugation by the same identifications.

The direction on a right measurement is precomposition
\begin{equation}\label{pi:local-product-2}
B:E_i\longrightarrow E_j,\qquad
(f:E_j\longrightarrow M)\longmapsto f B .
\end{equation}
On \(M\otimes E_j^\vee\) this uses the transpose of \(B\). The action of a
group element on the dual uses its inverse transpose. Indeed a compact arrow
from \(P_i\) to \(T_U P_j\) requires central weights \(\chi_i=\chi_U\chi_j\) on the joint fibers,
in multiplicative notation. The dual coefficient of the regular test has weight
\(\chi_j/\chi_i\), exactly the weight of the rectangle. The group on the smooth
factor still acts on \(\pi\).

\subsubsection{The central character of a product over several
places}\label{pi:local-product-s1}\label{pi:balance}

Suppose now that \(D_\psi=Z_{\widehat G}(\tau,\phi)\) is the centralizer of a
global Arthur parameter \(\psi=(\tau,\phi)\), formed by a semisimple Langlands
parameter \(\tau\) and an algebraic homomorphism \(\phi\colon\SL_2\to\widehat G\)
commuting with it, with
\(S=D_\psi/Z_g\) finite, \(Z_g=Z(\widehat G)^\Gamma\). Take the actual localization maps, for fixed choices of local conjugation, at a
finite set \(P\) of places containing all exceptional places. These must give
homomorphisms from \(D_\psi\) into the local centralizers of \(\psi_v\) (allowing the
description by the pairs \((N_v,\xi_v)\) and the limit above), including the extra logarithms. We use
\emph{exact} images of elements under these choices, respecting their central
and adjoint images. A collection of local conjugacy classes alone does not
provide such maps. This condition is automatic for actual commuting symmetries
of given tuples of local Arthur parameters when using the stabilizer of the
pair: the commuting
operations include their Jordan decompositions and the normalized logarithms.
Projecting through the connected unipotent radical does not change components.
Component computations may therefore always be made before that projection.

Write \(A_v\) for the component groups of the centralizers of \(\psi_v\), \(A_v^r\) for their finite rigid
versions, including any indicated restriction by pullback. Put
\[
\widetilde S=\pi_0\left(
D_\psi\times_{\prod_{v\in P}A_v}\prod_{v\in P}A_v^r
\right),\qquad L=\ker(\widetilde S\to S).
\]
Equivalently one can use the groups before the extra restriction and the actual
restricted localization map. Use a fixed global inner twist of the adjoint group, with
local rigidifications. Allow finitely many changes of this
inner twist by tuples of local pure classes. For each tuple require
that the product over the places of its degree characters on
\(Z_g\) be trivial. Call this condition \emph{balance}.
Include in \(P\) every place with nontrivial adjoint class, every place
with a nontrivial rigidification, even when the group there is quasi-split,
and the supports of all the tuples. Outside \(P\) use the trivial
unramified rigidification and the compatible hyperspecial subgroup and
Whittaker datum of Proposition~\ref{pi:spherical-prop}.
At each place use a common band for these summands. Here and below
the pullback to the finite group uses the rigid actions.
For a basic representative with nonzero Newton character use
\eqref{pi:rigid-weights-1} on the positive action first, hence
tensor the pulled-back joint fiber by \(\epsilon_b\). The original
action need not factor through components.
For a tuple \(i=(\pi_{iv})_{v\in P}\) of local members let \(E_i=\bigotimes_{v\in P}E_{v,\pi_{iv}}\)
pulled back to \(\widetilde S\).

\begin{theorem}[Descent of the common central character]\label{pi:balance-theorem}
For the exact localization maps, common bands and balanced tuples above,
\(L\) is central and acts by one character \(\chi\) on every \(E_i\), and
\(\chi\) extends to \(\widetilde S\). For any such extension \(\lambda\) the
factors on \(S\), before and after dualizing, are
\begin{equation}\label{pi:local-product-3}
\mathcal E_i=E_i\otimes\lambda^{-1},
\qquad \mathcal E_i^\vee .
\end{equation}
\end{theorem}

The extension is relative data: replacing \(\lambda\) by \(\lambda\zeta\) for a
character \(\zeta\) of \(S\) multiplies \(\mathcal E_i\) by \(\zeta^{-1}\), and the
factor \(\mathcal E_i^\vee\) of the kernel by \(\zeta\).

\begin{proof}
The only global ingredient is the cohomology of inner forms. The central isogeny
defining the band at \(v\) gives a surjection \(A_v^r\to A_v\). Indeed the
inverse image of the local stabilizer maps onto the stabilizer, and the
image of its identity component is closed of full dimension in the identity
component downstairs. Consequently every component lying over the component
of a fixed central element has a representative lying over that very
element, obtained by multiplication by an element of the identity component.
Such a representative is central in the covering group, since its commutator
map on that connected group takes values in the finite kernel and is one at
the identity. Also \(D_\psi^\circ=Z_g^\circ\). This proves the assertions on the
groups and common scalar by the central character of the joint fibers \eqref{pi:raw},
since the ratio for pure changes is the inverse of their balanced product. A
scalar can be specified from the inner twist even if every tested space vanishes.

Put \(Z_*=Z(\widehat G_{\rm sc})\), where \(\widehat G_{\rm sc}\) is the simply connected cover of \(\widehat G_{\rm der}\). On \(Z_*^{\Gamma_v}\)
the action on joint fibers of the simply connected lift to the local cover is the inverse
Kottwitz character of the actual adjoint inner class. Indeed \([D_v\to
G]\to[1\to G_{\rm ad}]\) kills the band and gives this lift on dual centers by
\cite[Corollary 7.11]{iibDil}, with inversion because the joint fiber is not dualized. The
determinant line is central-trivial, and the character on the local system
acts throughout its intermediate extension. Thus this holds on every summand outside the L-packet as well.

For a global pure class the product of its local characters on the globally
fixed dual center is one. Use \cite[Proposition 4.6.2, Theorem 5.5.2
and Corollary 5.5.7]{iibBK}. For \(M=\pi_1(G)\) and a finite Galois
splitting field with group \(\Delta\), the global first cohomology uses the
torsion in the coinvariants of the kernel of summation in \(M[\text{places of
the splitting field}]\). Its localizations are the components of the image in
the coinvariants of this last module, given by the local coinvariants. Their
sum in \(M_\Delta\) is zero. This is precisely the asserted product on fixed
centers. Apply it in particular to \(G_{\rm ad}\) to get product one on
\(Z_*^\Gamma\) for the adjoint inner twist. This argument also explains the balance
condition on pure changes.

For \(l=\prod_m[d_m,e_m]\in L\) choose representatives in the defining fiber
product. Lift the adjoint images of their first coordinates to \(u_m,w_m\in
\widehat G_{\rm sc}\). Since \(S\) embeds in \(\widehat G_{\rm ad}\) (a central element of \(D_\psi\) in
\(Z(\widehat G)\) is globally fixed), \(z=\prod_m[u_m,w_m]\) belongs to \(Z_*\). It is
globally fixed. Conjugation by the image of \(\tau\) fixes each adjoint image
and can therefore change its lift only by a central factor, invisible in the
commutator. It acts on the center by the pinned action. In each local frame use
representatives over the exact first coordinates, which is possible by the
surjection on identity components. Their lifts in the local dual cover differ
from the images of the \(u_m,w_m\) only by central factors. Thus the local
entries of \(l\) are represented by the images of this same \(z\). The product
just computed gives \(\chi(l)=1\). This proves triviality on \(L\cap[\widetilde
S,\widetilde S]\), hence extendibility by the finite abelianization and
divisibility of \(k^\times\). The set of extensions is a torsor under
\(X^*(S)\). If a simultaneous reference subgroup \(B\subset\widetilde S\) maps
onto \(S\) with \(\chi|_{B\cap L}=1\), the unique extension trivial on it is
\(\lambda(lb)=\chi(l)\).
\end{proof}

At a fixed smooth member a change of Whittaker datum multiplies the joint fiber
by the datum character (\S\ref{pi:rigid-kernels-s4}) on the whole centralizer of the
semisimple parameter, hence also on the centralizer of \(\psi_v\). The same kind of \emph{common} change occurs
between two rigidifications with a fixed adjoint identification, after
inflation to one band. At torus center use one basic lift and the two central
correction torsors in the torus-center comparison
(\S\ref{pi:rigid-weights-s3}). Their inverse positive ratio is a character on
the cover of the centralizer of the semisimple parameter, uniform on pure changes. In general push both
to a single suitable enlargement and use its component isomorphisms on the
common band. Constant equivariant tensoring commutes with the extension, graded
symbol and fiber. Thus if \(E_v^{\rm new}=\beta_v E_v^{\rm old}\) on a common
cover, transport \eqref{pi:local-product-3} by
\[
p^*\lambda_{\rm new}
=(\textstyle\prod_v\beta_v)\,q^*\lambda_{\rm old}
\]
for the maps \(p,q\) to the two finite extensions. The right side is trivial on
\(\ker p\) since it has the new scalar on the full kernel over \(S\), so this
descends. For changes of Whittaker datum with the same rigid inner twists one may
instead keep the extension fixed and retain the product character explicitly.

\subsubsection{Ordered products and level
changes}\label{pi:local-product-s2}\label{pi:levels}

At each place fix the equivariant identifications of Theorem~\ref{pi:matrices}
on primitive covers, transported as in Theorem~\ref{pi:rigidmatrices} on a
rigid inner twist, and keep the same choices on overlapping lists. Let
\(P_v'\) be any summand of a finite sum of completed projective tests. Put
\[
F_v(P_v')=\bigoplus_{\pi}
E_{v,\pi}\otimes{\rm Hom}(P_v',\pi)^\vee .
\]
For every map of degree zero between projective tests with trivial
coefficient this description is natural, by
Proposition~\ref{pi:joint-matrices-result1} and its rigid version
(\S\ref{pi:rigid-matrices-s4}); such a map acts on the multiplicity spaces by
dual precomposition. For general framed arrows with coefficients use the
matrices of Theorems~\ref{pi:matrices} and~\ref{pi:rigidmatrices} on
primitive covers, and extend them by sums and the same projectors; this gives
their full action in \eqref{pi:local-product-4} below. The multiplicity space
is even. For an ordered
tuple \(P'\) put \(F(P')=\bigotimes_v F_v(P_v')\) and \(\mathcal
F(P')=F(P')\otimes\lambda^{-1}\). Write \(a_v\) for the pair
\((N_v,\xi_v)\) together with \(z_v\). For two such tests the local comparisons give
\begin{equation}\label{pi:local-product-4}
\bigotimes_{v\in P}\mathcal L_{a_v}(P_v',Q_v')
\simeq {\rm Hom}_k(F(P'),F(Q'))\simeq
{\rm Hom}_k(\mathcal F(P'),\mathcal F(Q')) .
\end{equation}
Here the source and the target are each taken at a fixed tuple of forms in
the balanced list of Theorem~\ref{pi:balance-theorem}: every \(P_v'\) and
every \(Q_v'\) is a test on one form at \(v\). For tests involving several
forms let \(e_i\) be the tensor product of the local projections to the forms
of a tuple \(i\), put \(e_{P'}=\sum_ie_i\) over the allowed source tuples, and
define \(e_{Q'}\) in the same way at the target. For such sums use
\[
 e_{Q'}\Bigl(\bigotimes_{v\in P}\mathcal L_{a_v}(P_v',Q_v')\Bigr)e_{P'}
 \simeq{\rm Hom}_k\bigl(e_{P'}F(P'),e_{Q'}F(Q')\bigr).
\]
Indeed the projections to the forms are even and equivariant, and this is the
direct sum of the individual rectangles. On both projected spaces \(L\) acts
by \(\chi\), so the same twist by \(\lambda^{-1}\) gives the comparison on
\(S\). More generally one may first decompose the unrestricted product by the
character of \(L\); on a rectangle from the character \(\chi_1\) to the
character \(\chi_2\) the group \(L\) acts by \(\chi_2\chi_1^{-1}\).
The right side carries the conjugation action of \(S\). Before forgetting
parity a homogeneous tensor of arrows \(B_v\) acts on \(\bigotimes_v u_v\) by
applying each arrow and multiplying by
\[
(-1)^{\sum_{v<w}|B_w||u_v|}.
\]
Indeed use the local matrix theorem on primitive covers, then additivity and
the same idempotents at both ends. The displayed rule gives exactly the
interchange sign on composition by counting the crossings. In homogeneous bases
it supplies all matrix units up to signs, so gives an algebra identification on
sums. The kernel \(L\) cancels since it acts by the same scalar at both ends.
Changing the chosen identifications acts on \(F_v(P_v')\) by the corresponding
equivariant change on each \(E_{v,\pi}\), tensored with the identity on the
multiplicity space. These maps are even and intertwine dual precomposition, so
their tensor product conjugates \eqref{pi:local-product-4}, compatibly with
levels, permutations and the common twist by \(\lambda^{-1}\).
Permutations use the graded interchange on the factors. One can now forget
parity. In particular with one odd-dimensional orbit at each of two places,
interchanging two odd vectors contributes a minus sign even in a line
calculation.

For a compact induction at level \(U_v\) the factor in \(F_v\) is
\((\pi^{U_v})^\vee\). On the right measurement \eqref{pi:local-product-2} it
gives \(\pi^{U_v}\), with its usual inclusions, normalized averages and
double-coset maps by adjunction. This determines level operations
already on the local matrix side. The statement concerns the action of these
maps whenever the right measurement factors through \eqref{pi:local-product-4}.

Outside \(P\) take the unramified quasi-split form and a compatible
hyperspecial and Whittaker pair (\S\ref{pi:arthur-fibre-s5}). The spherical
projection is zero unless \(r_v\) is unramified and \(\gamma_{D,v}=1\). Under
these conditions it is one trivial line of even parity, including at a
nontrivial Arthur triple. The supporting orbit is zero. Restriction at
the extra logarithm preserves this line. To enlarge \(P\), keep the
old tuples by testing these lines at the added places. The extension \(\widetilde
S_{\rm larger}\to\widetilde S_{\rm smaller}\) by forgetting new entries is
surjective, and the common scalar at the larger set is pulled back on its
kernel over \(S\), since the added factors use the trivial rigidification and
their spherical lines have trivial action on the dual covers. Pull back \(\lambda\) too. Equations
\eqref{pi:local-product-3} and \eqref{pi:local-product-4} are then compatible
with enlarging \(P\), using identities on the added lines. For a
realization as restricted tensors choose compatible generators of the smooth
spherical lines, or work with the compact spherical test itself. At a fixed
finite level there are only finitely many candidate tuples, since the free places
outside it are fixed to the unique spherical member and every other local list is
finite. This justifies the restricted tensor convention with the compatible
choices made here.
\space
\space
\space

\part{Global Arthur Parameters}\label{part:parameters}

This part starts from the discrete automorphic spectrum of a connected
reductive group $G$ over a global function field and attaches to each
of its pieces a pure elliptic Arthur parameter. V.~Lafforgue's
excursion operators \cite{VL}, extended by Xue \cite{XueFin,iiaXue} to all compactly supported
functions, act on the discrete spectrum, cuspidal and residual. Their
generalized eigenspaces are indexed by semisimple Langlands parameters
$\sigma:W(Y)\to{}^LG$ (\S\ref{iia:exc}). The lifting theorem,
Theorem~\ref{iia:forward}, asserts that every Langlands parameter $\sigma$
which occurs has the form
\[
   \sigma(w)=\tau(w)\,\phi\bigl(\diag(q^{\deg w/2},q^{-\deg w/2})\bigr),
\]
where $\psi=(\tau,\phi)$ is a pure elliptic global Arthur parameter:
$\tau$ is pure of weight zero, $\phi:\SL_2\to\widehat G$ commutes
with $\tau$, and the centralizer of $\psi$ is finite modulo the center.
Moreover $\psi$ is unique up to conjugation by the identity component
of the centralizer of $\sigma$, and the excursion operators act on the
$\sigma$-part by scalars. Cusp forms and residues of Eisenstein series
are treated alike; in particular the argument applies to discrete
eigenfunctions without compact support.

The proof has five steps.
\begin{enumerate}[(1)]
\item \emph{Projection and excursion operators}
(\S\S\ref{iia:discrete}--\ref{iia:exc}). Orthogonal projection onto
the point spectrum of a spherical Hecke algebra turns compactly
supported functions into actual discrete eigenfunctions. The
excursion operators are bounded at each fixed level, preserve cusp
forms and residues,
and decompose the discrete space into generalized eigenspaces indexed
by Langlands parameters, compatibly with the local Langlands
correspondence of
Fargues and Scholze.
\item \emph{Weights and the adjoint defect} (\S\ref{iia:weights}).
For a semisimple Langlands parameter $\sigma$ let $d(\sigma)$ be the
dimension of the invariants minus that of the $Q$-eigenspace for
$\Ad\sigma$ on $\Lie H_{\rm der}$. It is nonnegative, equals $\dim S_\psi$ if
$\sigma=\sigma_\psi$ for a pure Arthur parameter $\psi$, and when the
projection of $\sigma$ to $H_{\rm ab}=H/H_{\rm der}$ on the identity component has
finite image, its vanishing produces a pure elliptic Arthur parameter.
\item \emph{Split places} (\S\ref{iia:split}). At every sufficiently
good place split in a fixed splitting field the Satake parameter of a discrete
eigenfunction has the form $u\,m(q_x^{1/2})$, with $m$ the diagonal
of an $\SL_2$ and $u$ compact and commuting with it. The proof
compares a Lefschetz trace on paths of shtukas with the discrete
spectrum and uses the local spherical calculations of \cite{iiaRA}.
\item \emph{A common raising vector and an indivisible class}
(\S\S\ref{iia:open}--\ref{iia:atom}). On the open set where the
raising vector is regular the matrices of the Langlands parameter take the form
$\sigma(w)\exp((\deg w)X_0)$, with $X_0$ in the intersection
$\mathfrak d$ of the Lie algebra of the centralizer of $\psi$ with
$\mathfrak a=\Lie H_{\rm der}$. A nonzero discrete vector
produces a class annihilated by the quadratic form $q_0=(X_0,X_0)$
but not divisible by it.
\item \emph{Variation and ellipticity}
(\S\S\ref{iia:tests}--\ref{iia:zero}). A moving leg on the curve
varies a finite column of scalar and vector relations simultaneously
(Proposition~\ref{iia:var}), by residues at the good places
(\S\ref{iia:variation}) and a local correction at the bad places
(\S\ref{iia:marks}). If $\mathfrak d\ne0$, the indivisible class
would force an eigenvalue excluded by the normal differential at
a nilpotent orbit (Lemma~\ref{iia:euler}). Thus $\mathfrak d=0$.
\end{enumerate}
Only after ellipticity do we know that the excursion operators act by
scalars on the whole generalized eigenspace. When a pure elliptic
parameter with this finite abelian projection is given in advance in
the $\Xi$-invariant normalization, its defect is already zero, and the
lifting and the scalar action on the generalized eigenspaces over its
Hecke eigensystem follow from steps (1)--(4), without the variation
argument (Corollary~\ref{iia:supplied}); Part~IV uses this case. The remaining
sections use ellipticity: \S\ref{iia:zero} identifies the discrete
space with a module built from compactly supported functions,
\S\ref{iia:separation} separates all the simultaneous parameters over
one Hecke eigensystem, and
\S\ref{iia:restriction} computes Arthur's character $\epsilon_\psi$
from the cohomology of the adjoint sheaf and records the local data
used by the local arithmetic kernels of Part~II.

Remark~\ref{iia:inputs} lists the comparisons between global and local
objects that the proof uses: the excursion operators on the compactly
supported cohomology of shtukas, the local spherical calculations at
split places, the local comparisons of Parts~I and~II, and at the bad
places a comparison of local and global cohomology that respects the
whole diagram of the moving-leg argument, including its homotopies;
the last is proved in \S\ref{iia:geometric}
(Proposition~\ref{iia:enhanceddisc}). The converse problem, which pure
elliptic parameters occur and with which multiplicity, is the subject
of Part~IV.

\section{The discrete spectrum and the lifting theorem}\label{iia:discrete}

Consider a square-integrable automorphic form that generates an
irreducible representation. At almost every place it determines a
semisimple conjugacy class in the dual group. Two questions arise at
once. How does one choose representatives of these Frobenius classes
that are the values of a single homomorphism of the Weil group? And
if they are the values of a single Langlands parameter, why should
the different weights of that parameter come from one $\SL_2$? Both
questions concern a residual form as much as a cusp form. In
particular, imposing compact support on a spherical eigenfunction
would lose part of the problem. This section fixes the setting, states
the lifting theorem and, in \S\ref{iia:ordinary}, constructs the
projection from compactly supported functions onto the discrete
spectrum on which everything else rests.

\subsection{Setting and statement}\label{iia:space}

Let $F=\F_q(X)$ be the function field of a smooth, projective and
geometrically connected curve $X$ over $\F_q$, let $\A=\A_F$, and let
$G/F$ be connected reductive. We allow any genus, any characteristic
$p>0$, any inner form and any ramification. Fix Haar measures, giving
mass one to the quotients $N(F)\backslash N(\A)$ of unipotent radicals. For $G$ and its rational
Levi subgroups $M$ put
\[
 H_M(l)(\alpha)=\log_q|\alpha(l)|_{\A},\qquad
 \Lambda_M=H_M(M(\A)),\qquad l\in M(\A),\ \alpha\in X^*(M)_F .
\]
Fix a subgroup $\Xi$ of the center of $G(\A)$, the \emph{central lattice}, such
that $H_G$ maps its image modulo the rational central points
injectively onto a subgroup of finite index of $\Lambda_G$. We first
consider functions invariant under $\Xi$ (the trivial multiplier).

The set $\Omega=\ker^1(F,G)$ of classes of locally trivial
$G$-torsors is finite by \cite[Theorem 1.3.3(i)]{Conrad}. We work on
the full sum indexed by $\Omega$, retaining distinct summands even when
the corresponding inner twists are isomorphic. For $\xi\in\Omega$ fix a
representative torsor and local trivializations of it, integral at
almost every place. They give local isomorphisms of the inner twist
$G^\xi$ with $G$, and we write $\Gamma_\xi$ for the image of $G^\xi(F)$
in $G(\A)$.
At a compact open level $K$ put
\begin{equation}\label{iia:mass}
\begin{split}
 X_K&=\coprod_{\xi\in\Omega}\Gamma_\xi\Xi\backslash G(\A)/K,\qquad
 \mu_{[\xi,g]}=\frac{\vol K}{|\Gamma_\xi\Xi\cap gKg^{-1}|},\\
 A_K&=C_c(X_K)\subset\cU_K=\ell^2(X_K,\mu).
\end{split}
\end{equation}
The group $G(\A)$ acts by right translation $R(h)a(g)=a(gh)$, and $e_K$
denotes the probability average over $K$. Inner products are linear
in the second variable, and $[a,b]$ denotes the bilinear pairing with
the same masses. The evaluation vector and the unit vector at a point
$x$ are $k_x=\one_x/\mu_x$ and $e_x=\sqrt{\mu_x}\,k_x$. Let $\cD$ be
the closed span of the irreducible closed subrepresentations of the
Hilbert space on $\coprod_\xi\Gamma_\xi\Xi\backslash G(\A)$, put
$\cD_K=\cD^K$ and $\cD^{\sm}=\bigcup_K\cD_K$. The residual space is the
orthogonal complement of the cuspidal space in $\cD$.

Several normalizations reduce to this one. We may take a product level
and average. If a further finite group $T$ of central translations acts, the
quotient mass at the image of $x$ is $\mu_x/|T_x|$, and summing over
orbits shows that pullback divided by $\sqrt{|T|}$ is an isometry. A
finite central character projector can be applied in the same way,
with the inverse character in the bilinear dual. A multiplier that is
nontrivial on $\Xi\cap Z(G)(F)$ gives the zero space, by left
invariance. A unitary multiplier on $\Xi$ that is trivial on the
rational central points extends along $H_G$ to a unitary character of
$G(\A)$, by
extracting roots in the circle on the finite quotient
$\Lambda_G/H_G(\Xi)$. We divide this degree character out during the
whole argument and restore it at the end (\S\ref{iia:exc}, last
paragraphs); the normalization in which the multiplier is trivial is
called the \emph{$\Xi$-invariant normalization}. A different extension changes the intermediate
normalization by a character of finite order.

Once the multiplier has passed this test, only the \emph{effective
lattice}
\[
 \bar\Xi=\Xi/\bigl(\Xi\cap Z(G)(F)\bigr)
\]
matters. We use it for every sum over central translates, for the
action on degrees and for every group of coinvariants, and we write it
again as $\Xi$. It is free abelian, since $H_G$ embeds it in
$\Lambda_G$. Where central elements act by modifications, lift a basis
of $\bar\Xi$ to the original subgroup and extend multiplicatively. The
rational center lies in every $\Gamma_\xi$ and in the rational points
of every Levi subgroup that occurs. Changing a lift by a rational
central element changes the gluing by this element, and multiplication
by it on the rational bundle is an isomorphism between the two
gluings with the same disc frames. These isomorphisms compose by
multiplication and respect the modifications, the levels and
Frobenius. Hence neither the product subgroup in \eqref{iia:mass} nor
the periodized calculation depends on the lifts. In particular no
stack quotient by a redundant rational kernel is ever taken.

For coefficients take $k=\overline{\Q}_\ell\simeq\C$ with $\ell\ne p$,
and $\ell\ge3$ in the geometric comparisons, with compatible square
roots of $q$ that are positive in this realization. Put $H=\widehat
G_k$ and $\mathfrak h=\Lie H$, and let the Galois group act through
pinned automorphisms factoring through a finite quotient $\Delta$.
Put $L=H\rtimes\Delta$. The connected components of $L$ are the cosets $H\delta$,
$\delta\in\Delta$. Unless said otherwise, representations of $L$, of
$H$ or of their subgroups are finite dimensional and algebraic; they
serve as the coefficients of Hecke operators and of the legs of
shtukas. We use geometric Frobenius elements and $Q(w)=q^{\deg w}$,
so that $Q(\Fr_v)=q_v$. Shrink a good affine open $Y\subset X$ so that
the level is hyperspecial and the pinned action unramified on $Y$, and
use
\[
  W(Y)=\pi_1(Y)\times_{\widehat\Z}\Z ,
\]
topologized so that the kernel $\pi_1(Y_{\overline\F_q})$ of the
degree map is an open subgroup. The places in $Y$ are called \emph{good}, the others
\emph{bad}. A (global) \emph{Langlands parameter} is a homomorphism
$W(Y)\to L(k)$ over the prescribed map to $\Delta$, continuous on
$\pi_1(Y_{\overline\F_q})$, taken up to $H$-conjugacy. It is
\emph{semisimple} if its Zariski closure is reductive. On shrinking
$Y$ we pull Langlands parameters back. Unless a complex realization is specified,
\emph{pure of weight zero} means that in a faithful representation
every Frobenius eigenvalue at a good place is algebraic of absolute
value one in every complex embedding. For a specified realization we
require only the absolute value in that realization.

Two kinds of spectral data occur. A \emph{Hecke eigensystem} $s$ is a
family of characters of the normalized spherical Hecke algebras at
the good places, equivalently of semisimple classes in the prescribed
components of $L$. A \emph{simultaneous parameter} is a character of the algebra of
the excursion operators \eqref{iia:closed}. It prescribes a value for every regular function
on $L^n$ invariant under simultaneous conjugation and every $n$-tuple
of elements of the Weil group. By Proposition~\ref{iia:primary} it is given by a
semisimple Langlands parameter, and it determines a Hecke eigensystem, but in
general not conversely.

A \emph{global Arthur parameter} is a pair $\psi=(\tau,\phi)$ of a
semisimple Langlands parameter $\tau$ and an algebraic homomorphism
$\phi:\SL_2\to H$ commuting with $\tau$. Its \emph{Langlands
parameter} is $\sigma_\psi(w)=\tau(w)\,m(Q(w)^{1/2})$, where
$m(t)=\phi(\diag(t,t^{-1}))$. The parameter $\psi$ is \emph{pure} if
$\tau$ is pure of weight zero, and \emph{elliptic} if $S_\psi=D_\psi/Z(H)^\Delta$ is finite, where
$D_\psi=Z_H(\tau,\phi)$ is its centralizer.

\begin{theorem}[Lifting theorem]\label{iia:forward}
\begin{enumerate}[(i)]
\item There is a decomposition of smooth $G(\A)$-modules
\begin{equation}\label{iia:sum}
 \cD^{\sm}=\bigoplus_{[\sigma]}
       \bigl(\cD_{\sigma}^{\cusp}\oplus\cD_{\sigma}^{\res,\sm}\bigr)
\end{equation}
over the simultaneous parameters that occur. At each level only
finitely many terms are nonzero, and they are finite dimensional. On
the whole term for $\sigma$ the excursion operator $S_{f,\mathbf w}$ of
\eqref{iia:closed} acts by the scalar $f((\sigma(w_i))_i)$. In the
$\Xi$-invariant normalization every occurring Langlands parameter extends
continuously
to $\pi_1(Y)$, with values over a finite extension of $\Q_\ell$. For
every irreducible smooth representation $\pi$ of $G(\A)$ in the
$\sigma$-term and every place $v$, the Fargues--Scholze parameter of
$\pi_v$ is $(\sigma|_{W_v})^{\rm ss}$.
\item Every occurring Langlands parameter $\sigma$ is the Langlands
parameter of a pure elliptic global Arthur parameter $\psi=(\tau,\phi)$, that is,
\begin{align}
 \sigma(w)&=\tau(w)\,m(Q(w)^{1/2}),\qquad
      m(t)=\phi(\diag(t,t^{-1})),\label{iia:shadow}\\
 D_\psi&=Z_H(\tau,\phi),\qquad
      S_\psi=D_\psi/Z(H)^\Delta\quad\text{is finite}.\label{iia:elliptic}
\end{align}
\item For a fixed representative $\sigma$ and a fixed square root of
$q$ the parameter $\psi$ is unique up to conjugation by
$Z_H(\sigma)^\circ$.
In the $\Xi$-invariant normalization $\tau$ is pure in every embedding.
After a unitary degree twist has been restored, purity refers to the
chosen complex realization.
\end{enumerate}
\end{theorem}

In (iii), fixing $\sigma$ means fixing a homomorphism in its
$H$-conjugacy class; conjugating $\sigma$ conjugates $\tau$ and $\phi$
by the same element. The uniqueness concerns the pair $(\tau,\phi)$,
not a choice of automorphic vector. The parameter must be simultaneous:
two Langlands parameters that are conjugate at every place separately
need not be
conjugate (Example~\ref{iia:collision}), and prescribing only the
individual conjugacy classes would change the assertion.

The decomposition \eqref{iia:sum} is a direct sum of vector spaces,
compatible with change of level, averaging and central projections.
It is constructed on the full sum over $\xi\in\Omega$ in
\eqref{iia:mass} and need not preserve the individual summands.
Corollary~\ref{iib:oneorigin} groups the parameters into orbits
to recover the discrete spectrum of each summand. Terms
with different Hecke eigensystems are orthogonal. Within one Hecke
eigensystem the scalar identities and the bilinear duality alone do
not imply Hermitian orthogonality, so there we use the bilinear
pairing (Proposition~\ref{iia:primary}). A single excursion operator
separates the terms over one Hecke eigensystem
(Proposition~\ref{iia:onetuple}).

\begin{remark}[The comparisons used in the proof]\label{iia:inputs}
The proof of Theorem~\ref{iia:forward} compares global and local
objects at four different strengths. We list the results used at each
step, with the place where the comparison is made; all other citations
are to standard results.
\begin{enumerate}[(a)]
\item \emph{Excursion operators.} The compactly supported construction
and its transpose in \S\ref{iia:exc} use \cite[\S\S11--12]{VL},
\cite[\S6]{iiaXue} and \cite[\S5]{iiaLi}. The compatibility at every
place in Proposition~\ref{iia:primary} uses \cite[Corollary~5.12 and
Remark~5.13(1)]{iiaLH} and \cite[Theorem~VIII.4.1 and \S IX.0]{iiaFS};
it identifies the local components up to semisimplification.
\item \emph{Split places.} At split places we use the local results of \cite{iiaRA}: derived
spherical Satake with Frobenius (Theorem~2.2), the central sheaves and
their filtration (Theorem~2.3), the spherical Springer test objects
(Proposition~2.4), the cyclic functor and the Hecke transfer
(Propositions~2.5 and~2.6), the spectral presentation of the cyclic
calculation (Proposition~2.7), the uniform geometric and
central-character bounds (Propositions~3.3 and~3.5), the \'etale
slice and the survival of the flag test objects under Koszul
specialization (Lemma~3.4), the corrected
fibers on nilpotent orbits (Lemmas~3.6--3.7 and Proposition~3.8) and
the extreme upper estimate (Theorem~3.9); and the central sheaves of
\cite{iiaCHS}. They enter the proof of Theorem~\ref{iia:splitvalue}.
Section~\ref{iia:split} applies these local results to the whole
discrete spectrum of $G$.
\item \emph{Auxiliary split places.} Remark~\ref{iia:localinput}
specifies the theorems of Parts~I and~II used on the test objects at
these places: the compact comparison of Theorem~\ref{pi:compact}, the
chamber comparison of Theorem~\ref{pi:chamber} in the form
\eqref{pi:chamber-comparison-1}, and the positive coordinate of
Theorem~\ref{pi:positive-coordinate-result1}. At a bad place the
contraction of Corollary~\ref{pi:contraction}, with its descent in
\S\ref{pi:rigid-matrices-s3}, is used before evaluation.
\item \emph{Bad places.} Section~\ref{iia:geometric} identifies on
cohomology the independent Weil actions on the legs of the retained
slots, including a spectator on the same disc, and the geometric interchange
\eqref{iia:swap}. On one active disc
Proposition~\ref{iia:enhanceddisc} identifies, in addition, the whole
diagram defining the moving fiber complex \eqref{iia:fib} after cyclic
restriction, with both disjoint comparison homotopies and the tame
relation $\Fr_v^{-1}u\Fr_v=u^{q_v}$ of \eqref{iia:cyclic}. An
identification of the underlying objects and of the maps on cohomology
alone would not suffice (\S\ref{iia:fibre}). These comparisons are
built from \cite[\S\S3--5 and Appendix~B]{iiaLH}, \cite{iiaMS},
\cite{iiaBerk}, \cite{iiaDiam}, \cite{iiaFS} and \cite{iiaLHold}.
\end{enumerate}
From \cite{iiaGAE} we use only the argument of its Lemma~8.4, which is
reproduced in \S\ref{iia:flagrelations}.
\end{remark}

For split semisimple groups at full finite level, the cuspidal
decomposition of \cite{iiaRA} and its enhancement in \cite{iiaGAE}
motivate the argument; we use the split local calculations of the
former and a tensor argument of the latter. Two new points arise. We
need an estimate for the whole compact space rather than for cusp
forms, and a way to apply it to a discrete vector, which may have
infinite support.

The order of the proof is as follows. The projection $P_s$ onto
Hecke eigenspaces (\S\ref{iia:ordinary}) gives actual generalized
eigenvectors for the excursion operators (\S\ref{iia:exc}). At
auxiliary split places Theorem~\ref{iia:splitvalue} shows that the
Satake parameters have Arthur type. We detect a common raising vector
in \S\ref{iia:open} and keep a formal neighborhood of it, including
infinitesimal directions. The remaining variable lies in the Lie
algebra of the centralizer of $\psi$ modulo the invariant center. A discrete vector gives a class that is not
divisible by a quadratic function of this variable
\eqref{iia:indivisible}. Proposition~\ref{iia:var} and
Lemma~\ref{iia:euler} use simultaneous variations on the curve to
force divisibility in every positive dimension. This proves ellipticity and
at the same time removes the infinitesimal directions. Only then do we
identify the whole scalar quotient with the discrete space. For the
Hecke eigensystem of a pure elliptic parameter given in advance, in
the $\Xi$-invariant normalization and with finite abelian projection
on the identity component, the defect is already zero. For it the
variation is not needed: Corollary~\ref{iia:supplied} obtains the
lifting and the scalar action directly from the surjection of
\S\ref{iia:atom}. Section~\ref{iia:restriction} computes the
character of $S_\psi$ and the local components of $\psi$.

\subsection{Pseudo-Eisenstein sums and reduction theory}\label{iia:ordinary}

This subsection collects the reduction theory used for the discrete
spectrum and for Fourier inversion: pseudo-Eisenstein sums and
constant terms, the escape of deep translates into the ends
(Lemma~\ref{iia:reduction}), and the description of the discrete
space at a fixed level by one spherical Hecke algebra
(Proposition~\ref{iia:point}). Work on each summand $\xi\in\Omega$,
with the standard rational parabolic subgroups of the corresponding
inner twist. For $P=MN$ set
$X_P=N(\A)M(F)\Xi\backslash G(\A)$ and use
\[
 I_P b(g)=\sum_{\gamma\in P(F)\backslash G(F)}b(\gamma g),\qquad
 C_P f(g)=\int_{N(F)\backslash N(\A)} f(ng)\,dn .
\]
A compactly supported section on $X_P/K$ has compact lifts modulo the
rational radical, so the sum is locally finite and compactly supported on
the quotient. Unfolding gives
\begin{equation}\label{iia:unfold}
 [I_P b,f]=[b,C_P f]_{X_P},\qquad
 \ip{I_P b}{f}=\ip{b}{C_P f}_{X_P}.
\end{equation}
In the finitely many flag charts the quotient measure contains
$\delta_P(m)^{-1}dm$ and the induced flag measure. Write
$\CT_P f(m,k)=\delta_P(m)^{-1/2}C_P f(mk)$. Use central translations
of sections
\[
                  L_a b(g)=\delta_P(a)^{1/2}b(a^{-1}g).
\]
They are isometries. These conventions make normalized constant terms
and translations transitive under refinement. They also apply before
dividing by $\Xi$, in which case $I_P$ includes summation over $\Xi$.

Fix a good completely split place $o$ and let $R_o$ be its spherical
Hecke algebra. The \emph{normalized point function} of a point is its
indicator function divided by its norm. For each omitted simple root choose an integral multiple of its
relative fundamental ray of ambient degree zero. Evaluate all
these rays at an inverse uniformizer at one split place $u$, the
place used for translations; it may be chosen independently of $o$. Write
$a(n)=\prod_j a_j^{n_j}$ for
the resulting outward translations in the split center $A_M$ of $M$.

\begin{lemma}[Reduction and finite generation]\label{iia:reduction}
\begin{enumerate}[(i)]
\item For any finite list of normalized point functions of $X_P/K$,
the distinct sufficiently deep translates in the open face of $P$ sum
under $I_P$ to distinct normalized point functions of $X_K$. For
proper $P$ these escape every finite set.
\item Such families, for finitely many sections and finitely many
single points, cover $X_K$.
\item Along just one omitted ray the sums of any fixed compactly
supported section have bounded norm and escape.
\item Both $A_K$ and the spaces of compactly supported sections, even
before dividing by $\Xi$ in the latter case, are finite
$R_o$-modules.
\end{enumerate}
\end{lemma}

\begin{proof}
A deep translate has frames $n'ac$ with $c$ in a fixed compact set.
By approximation for the split radical choose representatives $n'$
in a compact set arbitrarily small away from $u$ relative to the
level. At that place $a^{-1}n'a$ tends uniformly
to one. The whole radical fiber thus gives one point at level $K$.

To check coincidences, take a rational generator $v$ of
$\bigwedge^{\dim N}\Lie N$ in the corresponding power of $\Lie G$.
This line is the full highest weight space along the open face, since
precisely the positive weight spaces enter. Its stabilizer in $G(F)$
is $P(F)$ by the Bruhat decomposition. In a coincidence
$n''a'c'=\gamma n'ac$, ambient degrees allow us to absorb finitely
many possible differences in $\Xi$ into the compact sets. If $\gamma\notin P(F)$, a minimal
nonzero lower weight component of $\gamma^{-1}v$ survives $(n')^{-1}$.
Its loss from the top weight is at least a positive multiple of
$d(a)=\min_j n_j$. A nonzero rational coordinate has product norm
one. Comparing the product norms after applying $c^{-1}a^{-1}(n')^{-1}$
and $(c')^{-1}(a')^{-1}$ to $\gamma^{-1}v$ and $v$, respectively, gives
\[
             \delta_P(a)^{-1}q^{c_0 d(a)}
                      \le C\delta_P(a')^{-1},\qquad c_0>0 .
\]
The reverse coincidence is incompatible with this at large depths. A
compact target is also impossible, since the norm of $(n'ac)^{-1}v$
tends to zero whereas a compact change of a nonzero rational vector
has a uniform lower bound. Thus coincidences are parabolic. The sum has
one contributing coset on its image and unfolding its square proves
the norm assertion.

Apply the Siegel covering \cite[\S3.4]{LL}. From any sequence of
distinct points extract a subsequence on which each simple coordinate
is bounded or tends to infinity. The latter coordinates specify $P$.
Ambient degrees are bounded modulo $\Xi$, and the ray lattice
has finite index in the relative degree lattice. Put the bounded
offsets and degree-zero torus representatives into compact sets.
Modulo the radical the left compact factor in the minimal parabolic
projects into $M$ and commutes with the divergent translations.
Removing them leaves only finitely many section points. This proves
finite coverage, since otherwise enumerating all deep families and
singletons would give a sequence missed by arbitrarily long initial
lists. For one ray sum first inside the corresponding maximal
parabolic, where the compactly supported section obtained is a finite
sum of normalized point functions. We may equally use the full lattice of cocharacters of
$A_M$ of ambient degree zero at $u$. Indeed it is a finite union of
cosets of the ray lattice. Absorb representatives into the original
finite list of sections and increase the depth by the largest
shift of a face coordinate. Identify coincident translates before
applying assertion (i).

On any Levi subgroup, cusp forms at a fixed level have common finite
support modulo the central lattice, by (i) for proper parabolic
subgroups. Before passing to the quotient by the central lattice this
holds in each degree. Compactly supported sections cuspidal in their
Levi subgroup, summed over all parabolic subgroups including $G$, span
the compactly supported functions. Indeed a linear functional on the
point basis is a function, by the bilinear pairing. If it kills these sums it kills all proper
sums by induction inside each Levi, transitivity and the finitely
many flag charts. It is then cuspidal, so pairing degree slices
with their conjugates gives zero. The same proof works with
degrees unrolled.

It remains to check finiteness on a space of cuspidal sections.
Unroll a basis of cusp forms on the quotient by the central lattice
over a free full lattice of central translations in $M$. After the
finite free enlargement to the degree lattice this is a finite sum of
Laurent families of degree twists of cuspidal eigenvectors. Indeed record a lift in degree $a$ by
its monomial, so translation by degree $d$ introduces exponent
$-d$ even across the chosen domain. The normalized action at $o$
is Satake restriction by radical integration. On each family the
map into the spherical spectrum has the form
\begin{equation}\label{iia:goodmap}
                   z\longmapsto [b\,j(z)]\in T/W_o ,
\end{equation}
where $b$ represents the fixed Levi value in a dual torus $T$ at
$o$ and $W_o$ is the absolute Weyl group. The homomorphism $j$
from the twisting torus has finite kernel, since pairing
rational characters with the split center has full rank and the
local degree multiplies it by $\deg o$. Translation by a fixed
Satake value followed by the finite Weyl quotient is finite onto
its image. This proves finiteness, also before the enlargement by
Noetherianity. Taking the compact quotients gives the claim.
\end{proof}

\begin{proposition}[Point spectrum]\label{iia:point}
The joint point spaces of $R_o$ give exactly $\cD_K$, which is finite
dimensional. At a fixed spherical character an eigenfunction is
square summable if and only if all exponents of its proper
normalized constant terms are strictly contracting on the
respective omitted rays. Write $Z_s$ for the joint eigenspace of the
spherical Hecke operators at the good places for a Hecke eigensystem
$s$, and $P_s$ for its orthogonal projection.
Then $P_s A_K=Z_s$, and the pseudo-Eisenstein sums from proper
parabolic subgroups project onto the residual part of $Z_s$. For
$z\in Z_s$ and a fixed compactly supported section $b$ on a proper
parabolic subgroup,
\begin{equation}\label{iia:decay}
   |[I_P L_{a(n)}b,z]|\le C_b(1+\textstyle\sum n_j)^N r^{\sum n_j},
                            \qquad r<1 .
\end{equation}
A compactly supported eigenfunction of $R_o$ is cuspidal.
\end{proposition}

\begin{proof}
Specialize $A_K$ and each full space of compactly supported sections
at
$x^\vee(h)=x(h^\vee)$, where $h^\vee(g)=h(g^{-1})$. Call the
resulting finite spaces $A(x)$ and $A_P(x)$. The bilinear pairing
identifies $A(x)^*$ with \emph{all} eigenfunctions of character
$x$. Summation descends to $I_P:A_P(x)\to A(x)$ and the shifts
act on its source. For each omitted ray let $E_{P,j}$ be the sum
of the generalized blocks of $L_{a_j}$ of modulus at least one.
The Hilbert point space is the dual of the finite quotient
\[
                   A(x)\Big/\sum_{P,j} I_P E_{P,j}.
\]
Indeed the pairings of a square-summable function with the
escaping families of bounded norm of Lemma~\ref{iia:reduction} tend
to zero.
On one generalized block these values are a polynomial times an
exponential, so the indicated blocks pair to zero. Conversely, binomial expansion
on the remaining joint blocks gives \eqref{iia:decay}. For a deep
normalized point function the absolute pairing is the absolute point
value times the square root of its mass. Summing the squared bounds over the
finitely many integer orthants of the cover proves square
summability. Unfolding identifies the roots appearing here with
the exponents of $\CT_P$ on the outward rays. A compactly supported
eigenfunction pairs eventually to zero on every such ray, hence
everywhere by the invertible recurrence. This proves cuspidality.

For finiteness of the set of $x$ observe that nonvanishing of this
quotient is semialgebraic. In finite presentations use nonzero
minors to select bases for the specialized spaces. The maps of
summation and the shifts have matrices on these charts by lifting
on generators. Quantify Jordan bases for the finitely many shifts
separately, impose the modulus and final rank conditions
and apply real quantifier elimination. The commuting normal operators
of $R_o$ give mutually orthogonal spaces in a separable Hilbert space, so
the set is countable. Projecting on real coordinates shows it is
finite.

The algebra $R_o$ is central in the Hecke algebra of level $K$. A
simple summand for the latter in the finite point space generates a
closed irreducible subrepresentation of $\cU$. Averaging its translates back to $K$ recovers
the summand, so an invariant orthogonal splitting either splits it
or misses its generators. Conversely, let $V$ be a closed
(topologically) irreducible summand with $V^K\ne0$. A nonzero closed
Hecke-invariant subspace of $V^K$ generates $V$ after translation and
closure, and averaging back to $K$ shows that it is all of $V^K$. The
spectral projections of the real and imaginary parts of every element
of the central star algebra $R_o$ preserve $V^K$ and commute with its
Hecke action, so each of them is zero or the identity there. Hence
$R_o$ acts on $V^K$ by scalars, and the finite calculation of the point
spaces already made gives $\dim V^K<\infty$.
This proves the assertion about $\cD_K$. The spherical Hecke algebras
at the other good places act by commuting normal operators. Density
gives surjectivity of $P_s$ on compactly supported inputs, and
unfolding identifies the annihilator of the proper pseudo-Eisenstein
sums inside $Z_s$ with its cusp forms.
\end{proof}
\space
\space
\section{Excursion operators on the discrete space}\label{iia:exc}

This section constructs V.~Lafforgue's excursion operators \cite{VL} on
compactly supported functions and carries them to the discrete
spectrum. At each fixed level they are bounded and preserve the
cuspidal and the residual parts (Lemma~\ref{iia:projection}). Their joint generalized
eigenspaces are indexed by semisimple Langlands parameters, the
bilinear pairing matches a Langlands parameter with its Chevalley dual, and at every place the
local component is compatible with the Fargues--Scholze parameter
(Proposition~\ref{iia:primary}). We end with the effect of a unitary
degree twist and with an example showing why the parameters must be
simultaneous.

\subsection{The compact construction}

Use a connected parahoric model of $G$, deep principal levels at the
points outside $Y$ and averaging retracts to the given level. In the
compactly supported cohomology of stacks of shtukas use the relative
Satake normalization and the colimit over bounded open substacks.
With no legs, the groupoid of Frobenius-fixed points is the groupoid
of rational bundles with level, modulo the central lattice $\Xi$. The
generic fiber of such a bundle is a locally trivial torsor, since for
the connected model the bundle is trivial on the completed discs. On
the summand of its class $\xi\in\Omega$ identify the generic fiber with
the fixed representative of that class. Comparing this identification
with the local trivializations gives an adelic element, well defined
up to left multiplication by the rational automorphisms of the
representative and right multiplication by the level. Conversely,
gluing with such an adelic element recovers the bundle with level and
its automorphisms. This identifies the groupoid with
\eqref{iia:mass}. The stabilizers are
finite, so its compactly supported cohomology is $A_K$ in degree zero,
and the trace pairing of the stack is the mass pairing after a common
normalization of Haar measures.

We state precisely at which level the compactly supported
construction is used. Enlarge the coefficient field, of characteristic
zero, to contain the chosen square root of $q$. The \emph{return} at a
place is the partial Frobenius that moves the legs placed there once
around their orbit. For the twisted Satake functor, fusion and the
return at a good place we use
\cite[\S\S11--12, Theorem~12.16 and (12.15)--(12.16)]{VL}. The
normalized Satake sheaves are universally locally acyclic over the good
positions. They include the finite permutation local systems on the
unit section for representations that factor through the quotient
$\Delta$.

On the \emph{whole} colimit of compactly supported cohomology, in each
degree, \cite[Lemma~6.0.9]{iiaXue} puts every finite list of classes at
the generic point into a Weil-stable module that is finite over a
tensor product of spherical Hecke algebras at good places.
Propositions~6.0.10 and~6.0.13 there factor the action first through
the product of the individual Weil groups and then through $W(Y)^I$,
and by Theorem~6.0.12 there the cohomology sheaves are ind-smooth; in
particular every specialization from the geometric generic point is an
isomorphism on their stalks in this colimit. These results hold for the
nonsplit group; they precede the assumption of \cite[\S7]{iiaXue} that
the group is split. They concern cohomology, with the other legs
allowed to be stationary. At a fixed finite cut a partial return may
require a larger target cut.

The finiteness over spherical Hecke algebras just cited is proved
on the quotient by the central lattice \cite[\S6.0.4]{iiaXue}. To use
ind-smoothness before dividing by $\Xi$, decompose by the degree of the
initial bundle. The degree components are open and closed, and $\Xi$
permutes them freely by translation, preserving the base of
positions. On an orbit of $\Xi$ one chosen degree component is
identified with the corresponding open and closed component of the
quotient, and the compactly supported direct image on the orbit before
division is the direct sum of its translates. Consequently the
cohomology systems before division are again ind-smooth, compatibly
with geometric paths. A partial return may change the degree; it
carries the corresponding component to its new degree by the original
modification, and the quotient by translations intertwines these maps.
This argument uses no finiteness of the whole sum before division over
a single spherical Hecke algebra.

For the pairing take the two bounds in the finite diagram of
\cite[(5.1)--(5.2) and Proposition~5.2.3]{iiaLi}, whose normalization
includes the Frobenius twists. Taking degree zero and passing to the
filtered colimit gives invariance under each partial Frobenius, by
Corollary~5.2.4 there, before any restriction to Hecke-finite vectors.
The compactly supported pairing on the unit end is the sum with the
stabilizer denominators of \eqref{iia:mass}.

For $f\in k[L^I]^H$ and $\mathbf w\in W(Y)^I$ the \emph{excursion
operator} is
\begin{equation}\label{iia:closed}
 S_{f,\mathbf w}=\text{contraction}\ \circ\ {\rm sp}^{-1}
            \circ\mathbf w\circ{\rm sp}\ \circ\ \text{creation}
                    \quad\text{on } A_K .
\end{equation}
Concretely, add one argument equal to $1$, replace the entries by
their ratios to this argument, and write the resulting function as a
matrix coefficient between invariant vectors. Matrix coefficients span
the coordinate ring and taking invariants is exact. On prescribed
components of $L$ one induces representations from $H$ to $L$,
projects onto a component and
transports the projection along the path; this is the finite
permutation local system of the empty modification. The tensor
relations, including evaluation and coevaluation, show that
$S_{f,\mathbf w}$ does not depend on the expression of $f$ as a matrix
coefficient.

In more detail, write $b(w)$ for the matrix of operators obtained from
\eqref{iia:closed} by omitting the contraction. A stationary
second list allows insertions to be interchanged by the independent
Weil actions on the legs. Fusion gives tensor products and repeated arguments, and
cancelling a dual pair gives $b(1)=1$ and $b(ww')=b(w)b(w')$.
Coefficient maps impose the equations of the indicated component. Thus on
the unit the excursion operators commute, multiply as functions for a
common tuple, and respect all substitutions of words. A single
Frobenius element gives the normalized Hecke operator at a good place.
The same calculations apply with stationary legs. Correspondences at
removed places commute with the excursion operators by disjoint base
change. Passing to a common smaller open and lifting from the absolute
Weil group therefore gives compatibility with translation, with change of level and
with change of the central lattice.

Let $\iota$ be the pinned Chevalley involution, trivial on $\Delta$.
For the bilinear pairing,
\begin{equation}\label{iia:transpose}
       S_{f,\mathbf w}^{\,t}=S_{f^\dagger,\mathbf w^{-1}},\qquad
       f^\dagger((g_i))=f((\iota(g_i^{-1}))) .
\end{equation}
Indeed creation and contraction exchange for the dual representation twisted by
$\iota$. Specialization preserves the pairing, geometric transport
moves across it as its inverse, and so does partial Frobenius by the
cited pairing identity. The unit ends have the mass trace. This proves
the formula on the compact colimit, including the dual projections onto components.
In the basis of unit vectors both the rows and the columns of
$S_{f,\mathbf w}$ are finite.

\begin{lemma}\label{iia:projection}
Every excursion operator \eqref{iia:closed} is bounded at a fixed level
and commutes with the orthogonal projections $P_s$ onto the Hecke
eigenspaces $Z_s$ of Proposition~\ref{iia:point}:
\begin{equation}\label{iia:pass}
                     S_{f,\mathbf w}P_s a=P_s S_{f,\mathbf w}a
                           \qquad(a\in A_K).
\end{equation}
On the Hecke eigenspaces it acts by the same finite rows, now on actual
functions. It preserves the cuspidal and the residual parts
separately.
\end{lemma}

\begin{proof}
Put $S=S_{f,\mathbf w}$. Its formal Hilbert adjoint $S^*$ preserves
compactly supported functions by \eqref{iia:transpose}, and both
commute with the star-closed spherical Hecke algebra $R_o$ at $o$.
Since $A_K$ is a finite $R_o$-module (Lemma~\ref{iia:reduction}), the
determinant trick gives a relation $T^n+\sum_{j<n}b_jT^j=0$ on $A_K$
for $T=S^*S$, with $b_j\in R_o$. Spherical convolutions are bounded.
Hence with $c=1+\sum_j\norm{b_j}$ we have $\norm{T^i a}\le C_a c^i$.
Iterating the Cauchy--Schwarz inequality,
\[
 \norm{Ta}\le \norm a^{1-2^{-l}}\norm{T^{2^l}a}^{2^{-l}}
           \le \norm a^{1-2^{-l}}C_a^{2^{-l}}c ,
\]
and letting $l\to\infty$ gives $\norm S\le\sqrt c$. The bounded
operators $S$ and $S^*$ commute with the normal Hecke operators at the
good places, hence preserve each joint eigenspace $Z_s$; this proves
\eqref{iia:pass}. Truncating at finite sets of points and using the
continuity of evaluation and the finiteness of rows shows that the
action on $Z_s$ is given by the same rows. By
Proposition~\ref{iia:point} the compactly supported eigenfunctions in
the Hecke eigenspaces are exactly the cusp forms there. Both $S$ and $S^*$
preserve them, hence also their orthogonal complements, the residual
parts.
\end{proof}

\subsection{The Langlands parameter of a generalized eigenspace}

\begin{proposition}\label{iia:primary}
There is a decomposition \eqref{iia:sum} of $\cD^{\sm}$ into joint
generalized eigenspaces of the excursion operators, indexed by
semisimple Langlands parameters defined over finite extensions of
$\Q_\ell$ inside $k$. More generally, every character of the algebra
generated by the excursion operators on $A_K$ is given by such a
Langlands parameter, unique up to conjugation. At each level the bilinear pairing pairs the $\sigma$-space and
the $\iota\sigma$-space perfectly, with inverse central characters. For
every place $v$ and every irreducible representation $\pi$ in the
$\sigma$-space,
\begin{equation}\label{iia:local}
                     {\rm FS}(\pi_v)=(\sigma|_{W_v})^{\rm ss}.
\end{equation}
\end{proposition}

\begin{proof}
\emph{The Langlands parameter.} Decompose $Z_s$ by the idempotents of the finite
commutative algebra generated by the excursion operators on it. A
character of this algebra gives a point of each affine quotient of
tuples. Fix a faithful closed representation $V$ of $L$. For a
representative of a closed $H$-orbit, the generated group has
reductive closure by \cite[Lemma 11.9]{VL}, equivalently by the
closed-orbit criterion after a finite extension of the acting group.
The span of the matrices of words is then a semisimple algebra with
nondegenerate trace pairing, since all its simple blocks occur.
Choose a tuple maximizing the dimension of this span, and words
forming a basis. On appending further entries the trace Gram
determinant stays nonzero by the word relations, so the basis already
spans the enlarged algebra. In particular the projection to the
original tuple is still semisimple, and we may align it by one
$H$-conjugation. Every appended entry is now the unique matrix in that
span with prescribed traces against the basis. Appending $w,w',ww'$
proves multiplicativity. We obtain one Langlands parameter with reductive closure,
unique up to simultaneous conjugation.

\emph{Continuity.} Take compactly supported inputs projecting onto a
basis of $Z_s$. The finitely many trace tests just used have fixed
coefficients as the last argument varies. Their created inputs lie in the
finite modules of \cite[Lemma 6.0.9]{iiaXue}. By \eqref{iia:pass},
contraction followed by $P_s$ factors through specialization at the
relevant spherical characters. In fixed degrees the geometric Weil
actions on the legs are continuous on finite lisse spans, by ind-smoothness and
factorization through the product of geometric groups. The specialized
modules and actions are defined over one finite extension of $\Q_\ell$,
generated by the fields of definition of the coefficients, the
spherical values and a
degree generator. Enlarging it by the finitely many entries of the
output maps, the character and the basis matrices gives continuity of
the Gram coordinates. No continuity of the Hilbert projection for the
$\ell$-adic topology has been used.

\emph{Characters on compactly supported functions.} Let $\mathcal E_K$
be the algebra generated by the excursion operators on $A_K$, and let
$\chi:\mathcal E_K\to k$ be a character. The algebra $\mathcal E_K$ is
commutative, and it contains the image of $R_o$, since a single
Frobenius element gives the normalized Hecke operator at a good place.
Thus $\mathcal E_K$ lies in $\End_{R_o}(A_K)$. As $A_K$ is a finite
module over the noetherian ring $R_o$ (Lemma~\ref{iia:reduction}(iv)),
$\mathcal E_K$ is finite over the image of $R_o$, and $A_K$ is a finite
faithful $\mathcal E_K$-module.
Put $\mathfrak n=\ker\chi$. The localization $(A_K)_{\mathfrak n}$ is
nonzero, since otherwise one element of $\mathcal E_K$ outside
$\mathfrak n$ would kill a finite set of generators, hence $A_K$,
contrary to faithfulness. By Nakayama's lemma $A_K/\mathfrak nA_K\ne0$,
and this quotient is finite dimensional, being a quotient of the
specialization of $A_K$ at $\chi|_{R_o}$. Choose $a\in A_K$ and a
linear functional $\ell_0$ on $A_K/\mathfrak nA_K$ with
$\ell_0(\bar a)=1$. Then
\[
             \chi(S)=\ell_0(\overline{Sa})\qquad(S\in\mathcal E_K).
\]
The construction of the Langlands parameter above uses only the
relations among the excursion operators, which hold on $A_K$, so it
gives a semisimple homomorphism with character $\chi$, unique up to
conjugation. For continuity use $a$ for creation in the finitely many
trace tests, and follow contraction by the quotient map and $\ell_0$.
Contraction commutes with the spherical operators at the auxiliary good
places of \cite[Lemma~6.0.9]{iiaXue}, and these act on
$A_K/\mathfrak nA_K$ by their $\chi$-values, since they belong to
$\mathcal E_K$ by the return identity. Hence the tests again factor
through finite-dimensional specializations of the Weil-stable modules.
Adjoining to the field of definition the spherical values on algebra
generators and the entries of the specialized output maps is a finite
extension, and the preceding argument gives continuity of the Gram
coordinates. Finally, since $P_s$ maps $A_K$ onto $Z_s$ and commutes
with the excursion operators, every character of the algebra they
generate on $Z_s$ is a character of $\mathcal E_K$.

\emph{Good places, levels and pairing.} The values at good places
follow from the return identity. On cusp forms the construction agrees
with \cite[Theorem 12.3, (12.5)]{VL} by density of Weil tuples; on
residues it is defined by \eqref{iia:pass}. Pullback preserves
distinct classes, and the compatibilities with level give the
assertion on smooth vectors. Equation \eqref{iia:transpose} gives the
pairing, since inversion of the arguments cancels inversion of the
matrices.

\emph{Local compatibility.} For \eqref{iia:local} first separate the
degree components, before dividing by $\Xi$. By \cite[\S5.1,
Corollary~5.12 and Remark~5.13(1)]{iiaLH}, the compactly supported
excursion operator of a tuple from $W_v$ on this sum is the local
Bernstein central operator of \cite[Theorem~VIII.4.1 and
\S IX.0]{iiaFS}. Only the comparison on cohomology enters this
calculation on the unit. A prescribed tuple of components of $L$ is
open and closed in $L^n$. Extend a regular invariant function on it by
zero on the other tuples of components, and use the induced
representations and projections above; this gives every local invariant
function of tuples, also when the image of $W_v$ in $\Delta$ is a
proper subgroup.

Both operators commute with the central translations. Summation over
an orbit of $\Xi$ is onto on point functions, since a representative
of each point lifts its characteristic function. Equivalently, on the
separated degree components the compactly supported sums are induced
from the free action of $\Xi$, and a remaining finite quotient is
handled by averaging. The compactly supported excursion operator
therefore descends with the same central operator, also on the part
with a given finite central character. At level $K_v$ a Bernstein
central element acts by a finite Hecke convolution, as one sees by
applying it to the universal vector of compact induction. It therefore
passes through the projection $P_s$: first remove $v$ from the good
set, and use that the local operator and its adjoint preserve the
resulting eigenspace; at a good place $v$ its action on the
hyperspecial vectors also commutes with the spherical projection
there. Thus \eqref{iia:pass} gives the same identity on the actual
space.
On an irreducible representation this is the local scalar, and on the
generalized eigenspace its eigenvalue is the global tuple value. The
closed-orbit criterion gives \eqref{iia:local}.
\end{proof}

\paragraph{Restoring the multiplier.}
Extend the degree character further to $\Hom(X^*(G)_F,\Z)$. In a basis
$\alpha_j$ of $X^*(G)_F$ write the twisting function as
$\prod_j u_j^{H_G(g)(\alpha_j)}$ with $|u_j|=1$. The corresponding
central Weil multiplier is
\[
             c(w)=\prod_j\widehat\alpha_j(u_j^{-\deg w})
                              \in Z(H)^\Delta ,
\]
where $\widehat\alpha_j$ is the dual cocharacter. The sign is found by
evaluating at a uniformizer, which corresponds to geometric Frobenius.
Transporting an excursion operator through multiplication by the
twisting function replaces $f((g_i))$ on the $\Xi$-invariant side by
$f((c(w_i)g_i))$. Thus the Langlands parameter becomes $c\sigma$. Locally this is
the twist compatibility of \cite[Theorem IX.6.1, Propositions IX.6.2
and IX.6.5 and the paragraph following]{iiaFS}, applied to the graph of
the map to the split torus defined by the $\alpha_j$.

For a change of extension trivial on $\Xi$ one can also see the
covariance directly. Decompose each Satake coefficient into weights for the
central cocharacters $\widehat\alpha_j$. Applying $\alpha_j$ to a
modification of weight $a$ gives the line modification of degree $a$
in the uniformizer convention. Thus the degree of the initial bundle,
constant under geometric transport, changes under one partial return
by the same increment as in the calculation for a torus with one leg,
where the multiplier on functions is $u_j^{-a}$ by the normalized
Hecke action. Iterating, including inverse returns, gives the
displayed factor on each coefficient. The degrees modulo the image of $\Xi$
suffice for this calculation, and creation and contraction preserve
the initial bundle. This proves independence of the intermediate
extension.

\begin{example}\label{iia:collision}
Over $\F_3(t)$ the Artin--Schreier classes of $t$ and $t^{-1}$ are
independent, by their simple poles. They define a quotient $\F_3^2$ of
the Galois group which is cyclic on each decomposition group: at zero
the first equation splits and at infinity the second does. Send the
two generators to a cyclic permutation matrix and to
$\diag(1,\zeta^a,\zeta^{2a})$ in $\PGL_3$, where $\zeta$ is a primitive
cube root of unity and $a\in\{1,2\}$. Every nonidentity element of the
image has simple spectrum up to scalars, so the two Langlands parameters are
conjugate on each cyclic subgroup, hence at every place. The trace of
the commutator of linear lifts is independent of both scalar choices
and distinguishes $a=1$ from $a=2$. Thus two Langlands parameters can be conjugate
at every place without being conjugate.
\end{example}
\space
\section{Weights of Weil representations and the adjoint defect}\label{iia:weights}

This section collects the facts about Weil representations used later:
density of Frobenius elements (Lemma~\ref{iia:density}), split places
with connected centralizers (Corollary~\ref{iia:generic}), weights and
the weight filtration (Lemma~\ref{iia:weil}), and the adjoint
defect. For a semisimple Langlands parameter with finite abelian
projection on the identity component, vanishing of the defect
characterizes the existence of a pure elliptic Arthur lift
(Proposition~\ref{iia:criterion}). Nothing here needs boundedness of
the arithmetic image or integrality of residual eigenvalues. All Weil
representations below are finite dimensional over finite extensions of
$\Q_\ell$ in $k$ and continuous on the geometric group. Write
$\Pi=\pi_1(Y)$ and $\Pi^0=\pi_1(Y_{\overline\F_q})$.

This coefficient convention also covers Langlands parameters given in
advance in the sense of \S\ref{iia:space}. Indeed, in a faithful
representation the image of $\Pi^0$, which is compact, is the union of
its intersections with the matrix groups over the finite extensions of
$\Q_\ell$ in $k$. These intersections are closed subgroups, and there
are only countably many such extensions, since there are finitely many
in each degree. By the Baire category theorem one of the intersections
is open, hence of finite index. Adjoining to its field the entries of
finitely many coset representatives and of a lift of degree one gives a
finite extension of $\Q_\ell$ over which the whole parameter is
defined.

\subsection{Density and weights}

\begin{lemma}[Density for matrix coefficients]\label{iia:density}
In any finite collection of such representations, the conjugates of
Frobenius elements at good places outside any given finite set have
the same Zariski closure as the image of $W(Y)$. If one requires
complete splitting in a fixed finite Galois cover, the image of $W(Y)$
is to be replaced by the image of the kernel of the map to the Galois
group of that cover. In particular, representations with equal traces
at almost all good places have isomorphic semisimplifications.
\end{lemma}

\begin{proof}
Include the finite quotient among the representations. It suffices to
treat a matrix coefficient $a$ vanishing on the indicated conjugates,
since products and inverses of matrix entries are handled by tensor
products and duals. Fix a lift $F_1$ of degree one. For $g$ in the
required subgroup choose conjugates $B_i$ of good Frobenius elements
converging to $g$ in $\Pi$, with $n_i=\deg B_i-\deg g\to+\infty$ and
$n_i\to0$ in $\widehat\Z$: impose the specified class in successively
finer finite quotients, including the degree modulo $i!$, and apply
the Chebotarev theorem with the constant fields of each cover.
Conjugation by Weil elements suffices. Then $g_i=B_iF_1^{-n_i}$ tends
to $g$ in a fixed degree. After a finite extension of coefficients
expand
\[
  0=a(g_iF_1^{n_i})=
   \sum_{\lambda,j}\lambda^{n_i}\binom{n_i}{j}a_{\lambda,j}(g_i)
\]
by the projectors of $F_1$ onto its generalized eigenspaces. Divide by $\lambda_0^{n_i}$ for an
eigenvalue $\lambda_0$ of largest $\ell$-adic absolute value. The
smaller absolute values disappear in the limit, ratios of units tend
to one and the binomial coefficients of positive order tend to zero.
Hence the contribution of the largest absolute value to $a(g)$, the
sum of the $a_{\lambda,0}(g)$ over that absolute value, vanishes for
every such $g$, in particular at all the $B_i$. Subtract it, which
amounts to projecting away the whole block of $F_1$ of largest
absolute value on the right, and repeat. This proves density. The
last assertion follows by the character criterion.
\end{proof}

\begin{corollary}\label{iia:generic}
For a semisimple Langlands parameter there are infinitely many completely split
good places at which the value is semisimple and its centralizers in
$H$ and in $H_{\rm ad}$ are connected. One may impose in addition any
finite set of splitting conditions.
\end{corollary}

\begin{proof}
Let $R_\sigma$ be the Zariski closure of the image of the Langlands parameter.
Pass to the kernel of the maps to $\pi_0R_\sigma$, to the diagram
group and to the given finite quotients. The first map is continuous
on the geometric group and has finite image, hence extends to $\Pi$ by
procyclic powers. The image of the kernel is dense in the connected
reductive group $R_\sigma^\circ$. On a maximal torus of $R_\sigma^\circ$
avoid every proper fixed locus of an element of the ambient Weyl
group, both in $H$ and in the adjoint group, and require regularity in
$R_\sigma^\circ$. On the remaining open set the Weyl stabilizer of a
point is the pointwise stabilizer of the subtorus, which is generated
by the reflections in the roots trivial on it; to see this take a
generic real vector in its cocharacter space and use the faces of the
Weyl chambers. By the usual description of the component group of a
centralizer through the Weyl stabilizer, the centralizers are
connected. Conjugating gives a dense constructible subset of
$R_\sigma^\circ$ containing an open set. Apply
Lemma~\ref{iia:density}.
\end{proof}

\begin{lemma}[Weights on Weil modules]\label{iia:weil}
Every simple Weil module over $k$ is pure of some real weight in the
chosen realization. For an extension of such modules the increasing
filtration by the absolute weights of the generalized Frobenius
eigenspaces at one good point is stable under the Weil group. On each
graded piece the action is its semisimplification times
$\exp((\deg w)N)$ for a commuting nilpotent $N$. No boundedness of the
arithmetic image is needed.
\end{lemma}

\begin{proof}
\emph{Simple modules.} A character of rank one has finite geometric
image. Indeed the logarithm on the unit part of the compact geometric
image gives a Frobenius-invariant class in $H^1(Y_{\overline\F_q},k)$,
which has weights at least one by \cite[Theorem 3.3.1 and
duality]{iiaWII}; the kernel of the logarithm on the units of a finite
extension of $\Q_\ell$ is finite. Twist a simple module by a character
of the degree to make its determinant of finite order. For any
geometric element $u$ the matrices $F_1^n u F_1^{-n}$ remain bounded
for both signs of $n$. In the decomposition by the $\ell$-adic absolute
values of the eigenvalues of $F_1$, conjugation multiplies the block of
$u$ between two different absolute values by the $n$-th power of their
ratio, so only the diagonal blocks of $u$ survive. Thus the geometric
group preserves the decomposition by absolute values, and simplicity
and the determinant give absolute value one throughout. Then the
powers of $F_1$ are relatively compact by the Jordan binomial formula,
so they extend to $\widehat\Z$, and the conjugation identity extends
by continuity. This gives a lisse sheaf on $Y$, and \cite[Th\'eor\`eme
VII.6(i)--(ii)]{Laff} gives weight zero in every embedding. Restore the
twist.

\emph{The filtration.} Consider an extension with simple subobject of
weight $j$ and simple quotient of weight $i\le j$. The restriction of
its class to $\Pi^0$ lies in the Frobenius-fixed part of
$H^1(Y_{\overline\F_q},\Hom(V_i,V_j))$, which has weights at least
$1+j-i$, and so vanishes. Here and below a pure Weil coefficient may
be used in the weight and local monodromy theorems by applying them to
each simple after the preceding constant twist and then restoring that
twist. For $i<j$ the remaining extension over the degree group also
vanishes, since Frobenius has weight $j-i>0$ on the geometric
invariants of $\Hom(V_i,V_j)$. Thus adjacent inversions in a
composition series can be exchanged, and the resulting filtration is
the filtration by absolute weights. For equal weights the same
geometric vanishing holds, by successive extensions of the coefficient
in $H^1$. Every simple Weil module restricts semisimply to the
geometric group, since the unipotent radical of its geometric closure
is normal in the full closure and has nonzero fixed vectors. Splitting
off one simple quotient at a time with the vanishing just proved gives
geometric semisimplicity on each graded piece.

\emph{The nilpotent.} The geometric simple types in a graded piece
form finite cycles under $F_1$. On a type in a cycle of length $a$,
$F_1^a$ is a fixed intertwiner times an invertible matrix on the
multiplicity space. Take $1/a$ times the logarithm of its unipotent
part on the multiplicity space and transport it around the cycle.
Removing the resulting exponential from $F_1$ leaves a semisimple
representation, as one sees by transporting eigenlines of the return
matrix.
\end{proof}

\subsection{The defect criterion}

Write $A=H_{\rm ad}$ and $\mathfrak a=\Lie A=\Lie H_{\rm der}$. For a
semisimple Langlands parameter $\sigma$ put
\begin{equation}\label{iia:defect}
 V_j=\{x\in\mathfrak a:\Ad\sigma(w)x=Q(w)^j x\ \text{for all }w\},
 \qquad d(\sigma)=\dim V_0-\dim V_1 .
\end{equation}
We call $d(\sigma)$ the \emph{defect}. By Lemma~\ref{iia:density} it is
determined by the adjoint traces at almost all good places on
\emph{all} components of $L$. The split places alone would not suffice: they
cannot detect, for instance, a twist by a constant quadratic
character.

\begin{proposition}[Defect criterion]\label{iia:criterion}
The defect is nonnegative. For any global Arthur parameter
$\psi=(\tau,\phi)$ with $\sigma_\psi=\sigma$ and $\tau$ pure in one
realization, $d(\sigma)=\dim S_\psi$, and such a $\psi$ is unique up to
$Z_H(\sigma)^\circ$. If the projection of $\sigma$ to $H_{\rm ab}$ on
the identity component has finite image, then $d(\sigma)=0$ implies that
$\sigma=\sigma_\psi$ for a pure elliptic Arthur parameter
$\psi=(\tau,\phi)$, pure in all embeddings, and that $\sigma$ and $\tau$
extend continuously to $\Pi$.
\end{proposition}

\begin{proof}
\emph{Nonnegativity.} The Zariski closure of $(\sigma,Q)$ is
reductive, since its unipotent radical projects trivially to both
factors. Each $e\in V_1$ is nilpotent, by scaling. At $e$ the
intersection of its nilpotent orbit with $V_1$ has tangent space
\[
              [\mathfrak a,e]\cap V_1=[V_0,e],
\]
since bracket with $e$ intertwines after a shift of the character and
taking the indicated isotypic part is exact. The orbit of $Z_H(\sigma)^\circ$ is smooth of this dimension, hence open in the
intersection. Since there are finitely many nilpotent orbits,
$Z_H(\sigma)^\circ$ has finitely many orbits in $V_1$ and a unique open one. At
$e$ in the open orbit, $x\mapsto[x,e]$ maps $V_0$ onto $V_1$, so
$d(\sigma)\ge0$.

\emph{Defect zero.} If $d(\sigma)=0$, this map and its transpose
$y\mapsto[e,y]$ from $V_{-1}$ to $V_0$ are isomorphisms, by the
Killing pairing. Solve $[h,e]=2e$ with $h\in V_0$ and $[e,f]=h$ with
$f\in V_{-1}$. The Jacobi identity gives $[e,[h,f]+2f]=0$, hence
$[h,f]=-2f$. Integrate the triple to $\phi:\SL_2\to H_{\rm der}$,
using that $\SL_2$ is simply connected. Conjugation by $\sigma(w)$
acts on the triple as its diagonal at $Q(w)^{1/2}$. Removing that
factor gives $\tau$, whose Zariski closure is reductive, being the
image of the closure of $(\sigma,Q^{1/2})$ under the commuting
diagonal correction. By uniqueness of $h$ and $f$, the centralizer of
$e$ in $Z_H(\sigma)$ is $D_\psi$, with Lie algebra $\Lie Z(H)^\Delta$.

\emph{Purity.} Let $R_\tau$ be the Zariski closure of $\tau(W(Y))$
and $T=Z(R_\tau^\circ)^\circ$. Since $R_\tau$ commutes with $\phi$,
the group $T^{\pi_0R_\tau}$, which centralizes $R_\tau$, lies in
$D_\psi$, so $(T^{\pi_0R_\tau})^\circ\subset
D_\psi^\circ=(Z(H)^\Delta)^\circ$. Its
projection to $H_{\rm ab}$ is finite by the hypothesis, since
$R_\tau^\circ$ lies in the identity component and the correcting diagonal
lies in $H_{\rm der}$. The projection has finite kernel on $Z(H)$, so
$(T^{\pi_0R_\tau})^\circ=1$. Any algebraic character of $R_\tau$
restricts on $T$ to an element of $X^*(T)^{\pi_0R_\tau}$, which is
zero because averaging makes the pairing between invariant rational
characters and cocharacters perfect. The character is therefore
trivial on $R_\tau^\circ=T\cdot(R_\tau^\circ)_{\rm der}$. In
particular the determinant of every simple constituent has finite
image, even when $T$ itself has positive dimension. The argument of
Lemma~\ref{iia:weil}, now without a twist, proves the extension and
purity assertions for $\tau$. The half power of $Q$ is an $\ell$-adic
unit, which gives the extension for $\sigma$ as well.

\emph{Pure Arthur parameters.} Conversely, for a pure $\psi$ with
$\sigma_\psi=\sigma$ the
$m$-weight spaces in a faithful representation are exactly the generalized
Frobenius eigenspaces at one good point, grouped by absolute value.
This determines $m$ and $\tau$, and gives $Z_H(\sigma)=Z_H(\tau,m)$. On
$\mathfrak a$ we have $V_j=(\mathfrak a^\tau)_{2j}$. The difference of
the dimensions of the weight-zero and weight-two spaces of the
$\SL_2$-module $\mathfrak a^\tau$ is the number of trivial strings,
that is, $\dim S_\psi$. Raising maps weight zero onto weight two, so
$e$ lies in the unique open $Z_H(\sigma)^\circ$-orbit of $V_1$. For fixed $e$
and $h$ the lowering element is unique, by injectivity of raising in
weight $-2$. Hence two pure Arthur parameters with Langlands parameter $\sigma$
are conjugate under $Z_H(\sigma)^\circ$.
\end{proof}

For the space \eqref{iia:mass} the finiteness hypothesis on the
abelian projection holds. At a split good place the characters of
$H_{\rm ab}$ are central cocharacters of $G$ and act by central
translations. The degree-zero central class group is compact, so the
central lattice and the central compact level give a finite quotient
independent of the place. Apply Lemma~\ref{iia:density}, on the kernel
of the splitting quotient, to the resulting identities of bounded
order, and then use finite index.

For a torus the quotient at a fixed level is already finite, and the
excursion operators act by scalars on each generalized eigenspace.
Indeed the group of rational objects with level of the Picard stack,
up to isomorphism and modulo the central lattice, acts simply transitively on the
set of points. Tensoring with such an object commutes with the
modifications, with their Satake coefficients (by translation on the
split cover) and with Frobenius (by rationality). The resulting
unitary action is the regular representation of a finite abelian
group, whose commutant is diagonal in the basis of characters. General
levels follow by averaging. The defect and the adjoint character are
trivial for a torus. Until the end of the proof of
Theorem~\ref{iia:forward} we assume that $G$ has positive semisimple
rank.
\space
\section{Arthur type at split places}\label{iia:split}

This section proves that at split places the Satake parameters of the
discrete spectrum have Arthur type (Theorem~\ref{iia:splitvalue}). For
cusp forms of split groups at full level this is the local part of
\cite{iiaRA}. We need it for residual forms, for nonsplit groups at
their split places and at arbitrary level, so we give the argument in
full, using the local geometric calculations of \cite[\S\S2--3]{iiaRA}
and explaining how they apply to the paths of the given rational
group. The proof is by induction on the absolute semisimple rank,
through the ordered Hecke weights of proper Levi subgroups at the
split place.

\begin{theorem}[Arthur type at split places]\label{iia:splitvalue}
Fix the group $G$, a splitting field of $G$, the level and the central
lattice $\Xi$. There is a finite set of good places, independent of
the discrete Hecke eigensystem considered, with the following
property. Let $x$ be a good place
outside this set that splits in the chosen splitting field, and let
$t$ be the Satake parameter at $x$ of a Hecke eigensystem occurring in
the discrete spectrum. Then
$t$ is conjugate to
\begin{equation}\label{iia:splitfactor}
                 u_x\, m_x(q_x^{1/2}),
\end{equation}
where $m_x(c)=\phi_x(\diag(c,c^{-1}))$ for an algebraic
$\phi_x:\SL_2\to H$, and $u_x$ is a semisimple element commuting with
$\phi_x$ whose eigenvalues in every representation have absolute value
one in the chosen realization.
\end{theorem}

The exceptional set contains the places at which the models of the
forms $G^\xi$ and of their rational Levi subgroups, and the comparisons
with the splitting covers, fail to spread out; there are only finitely
many forms and rational Levi types. The auxiliary places used in a
particular calculation below impose only disjointness conditions, and
these are met by choosing the auxiliary places afresh.

The idea is to compare two bounds for the degree of a cohomology group
of a space of shtukas. Let $\lambda$ be the dominant real exponent of
$t$, fix an auxiliary split place $y$ with Iwahori level, and let $\kappa$
be a large integer. Sums of diagonal entries of the normalized
Iwahori--Hecke operators of translation by $\kappa\lambda$ at $x$ (and by a
fixed regular element at $y$) are Lefschetz traces of Frobenius on the
compactly supported cohomology of a space of paths
(Lemma~\ref{iia:rotationtrace}). The continuous spectrum enters the
operator norms only through inductions from proper Levi subgroups
\eqref{iia:essential}. Hence either $t$ has the required form by
induction on the rank, or the eigenvalue of $t$ occurs in a cohomology
group of degree $i\ge 2d\kappa\norm\lambda^2+O(1)$, where $d=\deg x$, by
Deligne's weight bound \eqref{iia:lower}. In the other direction the
local spherical calculation bounds the top degree by
$d\kappa\max_e(\lambda,h_e)+O(1)$, the maximum over the nilpotents $e$
with $\Ad(t)e=q_xe$ and $h_e$ the diagonal of a compatible triple
(\S\ref{iia:upper}). Since $\lambda-h_e/2$ centralizes that triple, it
is orthogonal to $h_e$, so
$2\norm\lambda^2-(\lambda,h_e)=2\norm{\lambda-h_e/2}^2$, and letting
$\kappa\to\infty$ forces $\lambda=h_e/2$ for some $e$, which is the
assertion.

\subsection{Finiteness of the cohomology of paths}\label{iia:height}

A \emph{path} is a finite sequence of bounded modifications of
$G$-bundles at given points, closed up by the Frobenius of a point on
the last bundle, with all intermediate bundles retained. The
\emph{integral} of a coefficient over a space of paths is its
compactly supported cohomology, taken as the colimit over increasing
open substacks of finite type. We divide by the same central lattice $\Xi$ as
for functions. The Lefschetz argument of \S\ref{iia:forcing} needs two
finiteness properties of these integrals, which we prove together.
Both come from a height function on bundles, measured by canonical
slopes on a split cover: Hecke operators at a split place raise the
height by a bounded amount, and the operators of maximal gain are onto
on the top layer.

\begin{lemma}\label{iia:heightfinite}
Consider bounded paths with relative Satake coefficients, at compact
open levels, and a split place $o$ disjoint from the legs.
\begin{enumerate}[(i)]
\item Each cohomology group of the integral is finite over the
spherical Hecke algebra of the coroot lattice at $o$. This holds for
geometric tuples of positions of the legs, also after collision.
\item There is a constant $C$ such that, on the stack $\mathcal B$ of
bundles with these fixed levels, the stratum of stabilizer dimension
$r$ has dimension at most $C-r$, uniformly on open substacks of finite
type.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Step 1: reduction to a split group.} Normalize the curve in a
Galois splitting field $F'$ and keep all geometric components $Y_c$ of
the normalization. After deepening the level at finitely many places,
the identification with the split group extends to a map from the
pulled-back model of the level group to the constant split group.
Indeed, in affine coordinates subtract the values at the identity and
clear denominators by the dilatations of the identity, which make the
augmentation ideal divisible by arbitrarily prescribed powers of the
uniformizer; the equations extend by flatness. This works also at
wildly ramified points. Descent to the original level uses finite
averaging.

\emph{Step 2: the central lattice.} We compute heights before dividing by the
central lattice. A change of central lattice modifies the split bundle by central
lattices, so it leaves the semisimple heights below unchanged. The
rational central degrees can be bounded on representatives, and for
the dimension estimates we may work on the corresponding open and
closed pieces of fixed degree.

\emph{Step 3: the height.} For the resulting split bundle on $Y_c$ let
$\mathrm{sl}_c$ be its canonical slope vector, with the positive degrees first.
Put
\[
 \mathrm{ht}_{ci}=\langle\omega_i,\mathrm{sl}_c\rangle,\qquad
 d_{ci}=\langle\alpha_i,\mathrm{sl}_c\rangle,\qquad
 \mathrm{ht}=a\sum_{c,i}\mathrm{ht}_{ci},
\]
where $\alpha_i$ are the simple roots, $\omega_i$ the fundamental
weights, chosen to vanish on the connected center, and $a$ a positive
integer clearing denominators. An index $i$ with $d_{ci}>0$ is a
\emph{break} of the bundle on $Y_c$, and $d_{ci}$ is its size. We use
the canonical reduction, the boundedness and the comparison of slopes
of \cite[\S2.3.1, Theorems 2.3.3 and 4.5.1]{iiaSch}. The
$\mathrm{ht}_{ci}$ are nonnegative and upper semicontinuous. Indeed,
specialization adds projected sums of positive coroots to a parabolic
degree, and averaging over the Weyl group of its Levi subgroup followed
by the canonical comparison can only increase the dominant bounds.
Hence a fixed layer of the height splits into finitely many open and
closed pieces of fixed slope in these coordinates.

\emph{Step 4: the gain of a modification.} A change of lattice by
$g_z\varpi_z^{-\lambda_z}$ at points $z$, with $g_z$ integral, $\varpi_z$ a uniformizer at $z$, and $\lambda_z$
dominant, satisfies
\begin{equation}\label{iia:gain}
            \mathrm{ht}'_i\le \mathrm{ht}_i+\sum_z\langle\omega_i,\lambda_z\rangle .
\end{equation}
At a break $i$ of the target, use the canonical highest line for a
large integral multiple of $\omega_i$, which embeds the partial flag
variety in projective space. Pull its generic reduction back and
extend it by properness; the highest weight bounds the possible gain.
At the other indices apply the Cartan matrix to the difference of the
two sides, and use that its off-diagonal entries are nonpositive and
that the inverse of each principal submatrix is nonnegative.

\emph{Step 5: large breaks are rigid.} If a break is large compared
with the pole bounds, the corresponding generic flags of the source
and the target agree. To see this, note that in the module of the
highest line the quotient by that line has maximal vector slope at
most its degree minus $d_i$ plus a constant; indeed all other weights
differ from the highest one by a positive root sum involving
$\alpha_i$, by the opposite cell. To bound these slopes, filter by the
canonical parabolic, split the Levi modules by central weights, and
twist the semistable Levi bundles centrally into bounded degrees. The
resulting family is bounded, so both extreme vector slopes differ from
the central slopes by bounded amounts. This avoids any assertion about
semistability under change of representation in small characteristic.
By \eqref{iia:gain} in both directions, the transported line, with its
poles allowed, must map to zero in the quotient. The required
threshold is linear in the pole bounds.

\emph{Step 6: bounded height is of finite type.} For (i) we work on
the space of returning paths with the given bounds. The comparisons
between the components $Y_c$ given by the deck transformations have
bounded poles in these frames and act on the indices through the
pinning. Composing the modifications of a path with its closing
isomorphism compares the initial bundle with its base Frobenius
transform in bounded position. On the cover this gives comparisons of
bounded position for the permutation of the components by base
Frobenius. Hence corresponding breaks on different components
differ by bounded amounts. The same holds for the central degrees,
whose remaining invariant part is bounded modulo the central lattice by the
rational split center. Thus the split initial bundles of returning
paths of bounded height form a bounded family. On the original curve use a faithful representation of
bundles with fixed determinant and the finite-type reduction map of
\cite[Proposition 2.2(b) and Theorem 2.6]{iiaARH}, under their
condition (2.1). On the cover this representation embeds with fixed
poles into a sum of split representations, by embedding its generic
comodule into copies of the regular comodule and clearing
denominators. Pulling back a subbundle of maximal slope bounds that
slope on the original curve, and the fixed determinant bounds the
polygon. Bounded modifications, flags and closing isomorphisms add
data of finite type. On this space of paths modulo $\Xi$ the cuts
$\mathrm{ht}\le b$ are therefore a cofinal family of open substacks of
finite type. The stabilizers of
returning paths are finite, since Frobenius kills infinitesimal
automorphisms and the diagonal is of finite type on bounded pieces.

\emph{Step 7: operators of maximal gain.} For each orbit $\Upsilon$ of the
diagram action on the simple roots choose a common positive multiple
$\lambda_\Upsilon$ of $\sum_{i\in\Upsilon}\omega_i^\vee$ in the coroot lattice.
Put $K_o=G(\mathcal O_o)$, and use the spherical operator at $o$ whose
forward change of lattice, from the bundle of the input to that of
the output, lies in $K_o\varpi_o^{-\lambda_\Upsilon}K_o$. On functions,
in the convention $R(h)a(g)=a(gh)$, it is convolution with
$\one_{K_o\varpi_o^{\lambda_\Upsilon}K_o}/\vol K_o$, since the value at
$gx$ contributes to the output at $g=(gx)x^{-1}$. By \eqref{iia:gain}
this operator raises the height by at most
$l_\Upsilon=a[F':F]\deg(o)\sum_i\langle\omega_i,\lambda_\Upsilon\rangle$. Every
sufficiently high target has, on every component, a whole orbit of
breaks that remain large after subtracting this shift. At maximal gain
equality holds in every coordinate of \eqref{iia:gain}. The partial
flag of that orbit then agrees through the deck and return comparisons
at $o$. In a horizontal frame to the required jet order, which exists
by Lang's theorem for the connected jet group, this flag is rational
and admits an adapted frame.

\emph{Step 8: the forward choice of maximal gain is unique.} From the
corresponding source with large breaks there is only one forward
modification attaining the gain, namely $\varpi_o^{-\lambda_\Upsilon}$ in this frame.
Indeed, write the modification as the coset
$g\varpi_o^{-\lambda_\Upsilon}G(\mathcal O_o)$ with $g\in G(\mathcal O_o)$;
the coset is intrinsic, the integral left factor $g$ is not. Equality makes
$\varpi_o^{\lambda_\Upsilon}g^{-1}\varpi_o^{-\lambda_\Upsilon}v_i$ integral for the highest generators
$v_i$, $i\in\Upsilon$. In each of the highest-weight modules only the highest
line has maximal $\lambda_\Upsilon$-weight, so $g^{-1}$ reduces to the parabolic
$P$ of the flag. Factor it in the opposite cell as $u^-p$. The
conjugate of $p$ is integral. The conjugate of $u^-$ maps the lines
with highest coordinate one to integral lines; inverting the closed
flag embedding on that cell proves integrality in the opposite
radical, whose root groups are unchanged by adjoint projection.
Conversely, the indicated modification twists the canonical Levi
bundle centrally and stays on its open slope face. The inverse choices
at the target form $P(\mathcal O_o)\varpi_o^{\lambda_\Upsilon}
G(\mathcal O_o)/G(\mathcal O_o)$, by the same flag agreement and the
reverse central twist. The positive radical lies in the full canonical
parabolic, and counting its root coordinates gives
$q_o^{\langle2\rho,\lambda_\Upsilon\rangle}$ choices, counted once at the
original disc. The locus of maximal gain is closed over the source and
open over the target, by semicontinuity; in the finite \'etale Hecke
cover these constant fiber counts make it open and closed on the
respective pieces. The two pullbacks of the coefficient agree. Hence
the leading correspondence is onto on compact cohomology, by the trace
after pullback, and each source piece has only this leading
destination.

\emph{Step 9: proof of (i).} Fix a degree $j$ and write
$\mathcal A_{\le b}=H^j_c(\mathrm{ht}\le b)$ and $\mathcal A_{=b}=H^j_c(\mathrm{ht}=b)$.
The leading operators, of degrees $l_\Upsilon$, commute on the layers, since
maximal total gain forces both intermediate equalities. By Step~8,
$\bigoplus_b \mathcal A_{=b}$ is finite over the polynomial ring in these
operators. On $\bigoplus_b \mathcal A_{\le b}$ add the extension operator $\hbar$
of degree one, from $\mathcal A_{\le b}$ to $\mathcal A_{\le b+1}$. The same convolution
computation works with cuts, since no intermediate position exceeds
its assigned bound. The open-closed exact sequence embeds
$(\bigoplus_b \mathcal A_{\le b})/\hbar(\bigoplus_b \mathcal A_{\le b})$ equivariantly into
$\bigoplus_b \mathcal A_{=b}$. By Noetherianity and lifting of homogeneous
generators, $\bigoplus_b \mathcal A_{\le b}$ is finite over the polynomial ring
with $\hbar$ adjoined. Setting $\hbar=1$ proves (i).

\emph{Step 10: proof of (ii).} Work first on one split component.
Write $\mathcal L_0$ for the adjoint bundle and $\mathcal P_0\subset
\mathcal L_0$ for its canonical parabolic Lie subbundle. By parabolic
deformation theory and canonical reduction, the canonical stratum has
dimension at most $-\chi(\mathcal P_0)$. The central-weight bound of
Step~5, a fixed divisor and Serre duality give
$h^1(\mathcal P_0)+h^0(\mathcal L_0/\mathcal P_0)\le C$. Thus the
dimension of the stratum plus $h^0(\mathcal L_0)$ is bounded. The map
from the original stack of bundles to this split stack is
representable, by generic faithfulness in families. For the original
Lie algebra bundle $\mathcal L$ and the map $f$ from the component
there are maps $\mathcal L\to f_*\mathcal L_0\to\mathcal L(\Sigma)$
whose composite is the inclusion, for a fixed divisor $\Sigma$: use
the inverse differential with bounded poles and a rational linear
functional on the field extension that takes $1$ to $1$, clearing
denominators. No division by the degree of the cover is needed. The
kernel on $H^1$ has dimension at most $\rank(\mathcal L)\deg\Sigma$.
Hence the tangent dimension of the fiber, with the identification on
the cover, is at most
$h^0(\mathcal L_0)-h^0(\mathcal L)+\rank(\mathcal L)\deg\Sigma$.
Stratifying by these dimensions gives the bound, since
$r\le h^0(\mathcal L)$. Fixed changes of flags or vertices cost a
bounded dimension.
\end{proof}

\subsection{The essential norm}\label{iia:norm}

Let $h$ be an $n\times n$ matrix of compactly supported functions in
the Hecke algebra of the fixed level $K$. It acts by right
convolution $R(h)$ on $(A_K)^n$. For a proper parabolic subgroup
$P=MN$ let $R_P(h)$ be the same action on $(L^2(X_P)^K)^n$, where
$X_P=N(\A)M(F)\Xi\backslash G(\A)$. The \emph{essential norm}
$\norm{\cdot}_{\rm ess}$ is the norm modulo compact operators. Then
\begin{equation}\label{iia:essential}
 \norm{R(h)|_{\cD_K^\perp}}=\norm{R(h)}_{\rm ess}
              =\max_{P\ {\rm maximal\ proper}}\norm{R_P(h)} .
\end{equation}
Here the maximum runs also over the forms $G^\xi$, and it is zero if
there is no proper parabolic subgroup.

\emph{The inequality $\le$ for the essential norm.} By
Lemma~\ref{iia:reduction}, points outside a finite set have
representatives $\prod_j a_j^{n_j}c$ with nonnegative exponents and $c$
in a fixed compact set. For the maximal parabolic subgroup omitting the
simple root $\alpha_i$, the isometry of that lemma is uniform for $n_i$
large, whatever the other exponents. All roots in its radical contain
$\alpha_i$. In the span of the orbit of the exterior line, all lower
weights differ from the highest one by a sum involving $\alpha_i$, as
one sees by expanding on the opposite radical. Thus the contraction
and the two matching inequalities are uniform. Enlarge the compact set
by the inverse supports of $h$, and assign each point outside a finite
set to one sufficiently deep index. On each assigned subspace lift the
unit vectors isometrically to $X_P$, apply $R_P(h)$, and sum back
isometrically. The triangle inequality costs at most the square root
of the number of parabolic subgroups. Apply this bound modulo compact
operators to $(h^*h)^a$ and take $2a$-th roots to remove the constant.

\emph{The inequality $\ge$.} Translate any unit input of finite support
on $X_P$, and its image, far out along the central ray. The sums are
isometric and the inputs tend weakly to zero, which proves the reverse
bound.

\emph{The discrete part.} The discrete space $\cD_K$ is finite
dimensional. A larger norm on its orthogonal complement would give
there a nonzero finite-dimensional spectral projection of
$R(h)^*R(h)$ for a part of the spectrum above the essential norm,
invariant under the spherical Hecke algebra at an untouched split
place, contrary to Proposition~\ref{iia:point}.

Consequently the norm on the continuous complement is bounded by the
supremum over finitely many compact families of normalized inductions
of proper \emph{discrete} data with unitary degree twists. Indeed, send
$b$ to $g\mapsto(l\mapsto\delta_P(l)^{-1/2}b(lg))$; integration over
the quotient gives the normalized induced model. Extend $\Xi$ to a central lattice of $M$ of full rank
by independent degree translations. Fourier series in
the added lattice give unitary multipliers, which lift to degree twists
on a finite cover. The finitely many compact flag charts express the
action as a matrix of compactly supported Hecke functions of the Levi
subgroup at a common refinement of the levels, by subdividing the
supports into cosets of the level. Apply \eqref{iia:essential} again on
the complement of the discrete space of the Levi subgroup. The moduli
multiply in stages and the twists restrict. The induction terminates
with compact models of bounded dimension, whose levels depend only on
the original level and the flags.

\subsection{A trace formula for iterated paths}\label{iia:rotation}

We now express sums of diagonal entries of Iwahori--Hecke operators as
Lefschetz traces of Frobenius on the cohomology of a space of paths
(Lemma~\ref{iia:rotationtrace}). This is the rotation argument of
\cite[\S4]{iiaRA}; we give the details of the descent, which are
needed for nonsplit groups and arbitrary level.

\emph{Notation.} At split places $x_j$ of degrees $d_j$ use the
Iwahori level $I$ that reduces to the positive Borel subgroup. Write
$W_0$ for the absolute Weyl group and $\Lambda$ for the coroot
lattice. The positive translations $\varpi^a=a(\varpi)$ contract the
positive radical. Put $T_a=q^{-L_a/2}1_{I\varpi^a I}$, with Iwahori volume
one, where $L_a=\sum_j d_j\ell(\varpi^{a_j})$. Let
$u_j\in 2|W_0||\Delta|\Lambda$ be dominant, possibly singular. For each
orbit $\Upsilon$ of the diagram action let $\omega_\Upsilon$ be the sum of the
corresponding fundamental weights, multiplied by a common integer so
that it lies in the root lattice. We require
\begin{equation}\label{iia:avoid}
          \sum_j d_j\langle\omega_\Upsilon,w_j u_j\rangle\ne0
                  \qquad\text{for all $\Upsilon$ and all $w_j\in W_0$.}
\end{equation}
Let $\mathrm{Path}_u$ be the space of paths of exact position $u$, repeated on
every geometric point over each $x_j$, and put
$\mathcal M(u)=R\Gamma_c(\mathrm{Path}_u,k)[L_u](L_u/2)$.

\begin{lemma}\label{iia:rotationtrace}
The complex $\mathcal M(u)$ has finite total cohomology and an action of the
commuting Bernstein translations, with $T_u$ acting as normalized
Frobenius. In degree $i$ its Frobenius weights are integers at most
$i$. For fixed regular positive $v$ and all sufficiently large $n$,
\begin{equation}\label{iia:trace}
 \sum_b(T_{nu+v})_{bb}
        =\tr_{\rm alt}(\Fr^n T_v\mid \mathcal M(u)).
\end{equation}
The left side is the sum of the diagonal entries in the full basis of
unit vectors at the rational points, and the number of nonzero terms
grows at most polynomially in $n$.
\end{lemma}

\begin{proof}
\emph{Step 1: regular elements of an Iwahori double coset.} Lengths add
in a closed chamber. A modification in the open cell has a unique
subdivision into a length-additive word, by the root coordinates of
the cells. Thus $g\in I\varpi^a I$ has powers $g^n$ of position $na$ and
eigenvalue valuation vector $a$ up to Weyl conjugacy, as one sees by
comparing the growth of the norms of powers in highest-weight modules
with their Jordan forms. For regular $a$ one even has
$g\sim_I z\,\varpi^a$ with $z\in T(\mathcal O)$. Indeed conjugate first to
$h\varpi^a$ with $h\in I$, and factor
$I=I_+T(\mathcal O)I_-$. The map $\gamma\mapsto{\rm pr}_+(h\Ad(\varpi^a)\gamma)$
improves congruences on $I_+$, so conjugation by its fixed point gives
$zg_-\varpi^a$ with $g_-\in I_-$. Then solve $g'=g_-^{-1}\Ad(z^{-1})\Ad(\varpi^{-a})g'$
in $I_-$ by the same contraction and conjugate by $\Ad(\varpi^{-a})g'$.

\emph{Step 2: $\mathrm{Path}_u$ is of finite type.} All positions used here lie in
the coroot lattice and have rational degree zero, so the element of $\Xi$ that closes a loop
must have degree zero and is trivial by injectivity on $\Xi$. At height
large compared with the total pole bounds, some diagram orbit consists
of large breaks on every component. Its partial flag is preserved by
the deck comparisons and carried to the Frobenius flag by the path, by
\eqref{iia:gain} and Step~5 of the proof of
Lemma~\ref{iia:heightfinite}. At a closed point, iterate the return $l$
times over a field of definition, with $l$ divisible by the lengths of
all cycles. The resulting meromorphic automorphism preserves the flag.
Its character $\omega_\Upsilon$ has valuation zero away from the legs and
$l\langle\omega_\Upsilon,w_ju_j\rangle$ above $x_j$. Deck invariance and
intertwining by the path make these values equal across each fiber and
each cycle, so the product formula contradicts \eqref{iia:avoid}. Thus
$\mathrm{Path}_u$ is of finite type. The same reasoning for rational loops at
$nu+v$ bounds their height by $O(1+n)$. On a cone of
Lemma~\ref{iia:reduction} the saturated exterior radical line has
degree at least $\log_q\delta_P(a(n))-C$, while the ambient exterior
Lie bundle has maximal slope $O(1+\mathrm{ht})$ by the central-weight
bound of Step~5 there. Hence the sum of the cone indices is
$O(1+\mathrm{ht})$, which proves the polynomial count.

\emph{Step 3: a separated scheme with a finite group action.} First,
the space of paths is separated. A generic isomorphism over a trait
extends at the vertical generic point, since in a faithful model the
least vertical valuation $\upsilon$ of the matrix satisfies
$\upsilon=q\upsilon$ by the return, and likewise for the inverse.
Normality and affineness extend it over codimension two, and the level
conditions extend by flatness of their divisors.

We next present the space of paths, and the commuting squares of
Step~4, by schemes after rigidification. Choose representatives of the
finitely many initial degrees modulo the central lattice, as in
Steps~2 and~6 of the proof of Lemma~\ref{iia:heightfinite}. The coroot
modifications, including a full horizontal translation, preserve the
degrees, so we may work on these representatives before dividing
by~$\Xi$.

Write $K^{\rm out}$ for the given compact open level away from the
legs, and let $S_0$ be a finite set of places away from the legs such
that $K^{\rm out}$ contains the hyperspecial factors outside $S_0$.
At each $v\in S_0$ choose a point of the reduced building of $G$
over $F_v$ fixed by the projection of $K^{\rm out}$ to $G(F_v)$, and
take the connected parahoric model at that point. Such a point
exists. On the building over the maximal unramified extension the
Galois-fixed set is nonempty, closed and convex, and the compact
projection has bounded orbits on it, hence fixes a point. The
projection acts by conjugation on the integral model. Indeed, a
compact subgroup acts on the vector part of the extended building by
the zero translation, so the projection fixes the chosen point of the
extended building and lies in its fixer. Conjugation by it therefore
preserves the ring of integral functions of this fixer over the strict
henselization, the
neutral component of that model and the descent of the neutral
component to $\mathcal O_v$
\cite[Proposition~1.13 and \S1.14]{iiaPrasad}.
Consequently the projection normalizes every principal congruence
kernel of the connected parahoric model. Taking these kernels
sufficiently deep at the places of $S_0$, with the original
hyperspecial factors elsewhere, gives a product $J\subset K^{\rm out}$
that is normal in $K^{\rm out}$.

We work first at level $J$. The finite group $B=K^{\rm out}/J$ acts on
the paths. A level frame at $v\in S_0$ is a frame of the principal jet
of the bundle on the disc at $v$; lifts of level frames exist
\'etale locally at each jet order, by Lang's theorem. In a lift of the
level frame,
multiply the gluing on the punctured disc on the right by a
representative $h$ of an element of $B$. A change of lift by $j\in J$
changes the new frame by $h^{-1}jh$, which preserves the level, since
conjugation by $h$ is an integral automorphism of the model; this
holds also over test schemes. Hence the construction descends, and it
composes by multiplication. All arrows of the paths are isomorphisms
at these discs, so we use the transported frames throughout. The
action respects Frobenius, the horizontal correspondences, the degree
and the auxiliary frames away from these discs. The original level is
recovered by taking $B$-invariants. No unramifiedness of the compact
projection is used.

Use the faithful representation of determinant
one of \cite[Proposition 2.2(b)]{iiaARH}. The associated
vector bundles $\mathcal E$ form a bounded family. Choose a twist $j$
for which they are generated by global sections after twisting and
have vanishing first cohomology, and a sufficiently large rational
effective divisor $D'$, away from the legs and the old level, such
that $H^0(\mathcal E(j)(-D'))=0$ throughout the family.

We give the scheme argument for the large-level assertion recalled at
the end of \cite[\S2, p.~10]{iiaARH}. A frame on $D'$ identifies
$H^0(\mathcal E(j))$ with a subspace of the
fixed vector space of sections on $D'$; in families it is a subbundle,
by base change and fiberwise injectivity. Over the Grassmannian of
these subspaces take the relative Quot scheme of the tautological
subbundle tensored with $\mathcal O(-j)$. Require the quotient to be a
vector bundle in the bounded open set and the map on twisted sections
to be an isomorphism, and supply its frame on $D'$ so that restriction
of sections is the tautological inclusion. These are open conditions
and equations on a scheme of frames, and the evaluation quotient
recovers the original data functorially. This gives a scheme of framed
vector bundles. The reductions to the level group are schematic by
\cite[Theorem 2.6]{iiaARH}, since this representation satisfies
condition (2.1) there. Compatibility with the frame says that the restriction of the
reduction to $D'$ is the specified reduction there, an equality in the
separated scheme of reductions on $D'$. The bounded modifications at
our split legs are represented by the bounded flag spaces, the exact
positions by their locally closed strata, and the closing isomorphism
by a relative isomorphism scheme. Thus the paths with a compatible
frame form a separated scheme $\widetilde{\mathrm{Path}}_u$ of finite type. Equivalently, one
may use the bounded Hecke presentation of
\cite[Proposition 3.9]{iiaARH}.

On $D'$ each modification is an isomorphism, so a compatible frame is
a solution of a Lang equation for the connected smooth jet group.
Hence $\widetilde{\mathrm{Path}}_u$ is a finite \'etale torsor over the stack of paths under the
finite group of rational frames on $D'$. A horizontal arrow transports
the frame uniquely and compatibly with the return, so both squares of
the framed correspondence over the unframed one, at either endpoint,
are Cartesian. We may therefore compute on $\widetilde{\mathrm{Path}}_u$ and take invariants,
also for the operators. The bound on the weights of compact cohomology
follows from \cite[Theorem 3.3.1]{iiaWII} on this scheme and finite
averaging, with the displayed shift and twist. All lengths here are
even.

\emph{Step 4: the Bernstein translations.} Use commuting squares with
vertical paths of position $u$, horizontal position $v$, and lower
arrow the Frobenius translate of the upper one. With ${\rm ev}_0,{\rm ev}_1$ the maps to the initial
and final vertical paths, take $q^{-L_v/2}{\rm ev}_{0!}{\rm ev}_1^*$. After a prefix $\tilde w$
of a reduced word for $\varpi^v$, the vertical position is
$\alpha=\tilde w^{-1}\varpi^u\tilde w$, and the next panel $s$ has
$\ell(\alpha s)=\ell(\alpha)+1$. For a wall not parallel to the
translation write $\alpha=sw$ and rotate the first step to $ws$; this
is an isomorphism after perfection. For a parallel wall the two panel
flags are identified by the translation, since the roots of rank one
have valuation zero on it. The fixed refinements over a cycle form a
finite \'etale family of $q_j+1$ flags, by Lang's theorem, and the step
chooses any other one. Both projections are finite after
rigidification (quasi-finiteness and universal closedness can be
checked after perfection), and their summation is the usual sum on
geometric stalks. For a parallel wall $s$ the resulting unnormalized
panel operator $\widetilde T_s$ is an endomorphism of the fixed path
space, and it satisfies $(\widetilde T_s-q_j)(\widetilde T_s+1)=0$. A
step across a wall that is not parallel changes the vertical position,
so it is not by itself an endomorphism of that space. Invertibility and
unique subdivision give the action of the translations. For $v=u$ the
two initial subdivisions coincide, which gives the graph of the
Frobenius of the point.

\emph{Step 5: the fixed-point formula.} The scheme $\widetilde{\mathrm{Path}}_u$ of Step~3 is
separated of finite type, hence compactifiable
\cite[Theorem 1.2.1]{iiaCLO}. On $\widetilde{\mathrm{Path}}_u$ the correspondence of Step~4 is a
scheme, since its projections are finite, and the same holds after
composing one projection with a rational change of frame. Apply the
trace formula of
\cite[Theorem 2.3.2(a),(b) and Remark 2.3.3(c)]{iiaVar} with first map
$c_1={\rm ev}_1$, second map $c_2={\rm ev}_0$ and fixed-point
condition ${\rm ev}_0=\Fr^n{\rm ev}_1$, and likewise with the changes
of frame. The first map is proper and the second quasi-finite. We take
the whole scheme as the open subset of that theorem, so its complement
is trivially locally invariant. Part~(a) gives the finiteness of the
fixed points, and part~(b) the trace identity for $n$ above a bound
depending on the correspondence; we take $n$ above the maximum of the
bounds for the finitely many correspondences. The stalk summation of
Step~4 gives one for each solution before the common normalization.
Averaging the twisted traces divides the number of framed solutions,
with their closing changes of frame, by the order of the finite group
of rational frames on $D'$. The resulting sum counts the fixed
groupoid with reciprocal stabilizer weights.

Include also the twists by the elements $h\in B$ of Step~3, averaging
with the factor $|B|^{-1}$. Each twist is an automorphism of the framed
scheme, so the same finiteness and trace statements hold, with one
common lower bound on $n$. For a fixed $h$ keep the level $J$. The
extra arrow is disjoint from the legs and occurs once, on closing.
Thus the subdivision below carries the additional exterior Hecke
condition that the closing change at the discs of $S_0$ lies in
$JhJ=hJ$; with the opposite convention for graphs, replace $h$ by
$h^{-1}$ throughout the average. In a horizontal disc frame the local
loop at such a disc is conjugate to an element of this coset. Indeed,
the vertical arrows are regular at the disc and give the Frobenius
identification of the frame, which leaves only the closing change
modulo $J$. Such frames exist over the geometric point by Lang's
theorem, applied to the successive connected jet groups, whose
congruence kernels are smooth. Every power of the resulting element
stays in the compact projection of $K^{\rm out}$, so its eigenvalue
valuations are zero in every representation, also after passage to the
splitting cover. Hence the product formula in Step~6 is unchanged, and
the height estimate of Step~2 acquires only finitely many extra bounded
positions. In Step~7 include the discs of $S_0$ in $\Sigma'$ and take
congruence units that preserve the $J$-frames at both ends. The norm
action then preserves the extra condition, since it centralizes the
loop and its changes at these discs are trivial on the level. It
intertwines the descents for this fixed $h$ just as for the identity.

Concatenate the $n$ successive returns with the closing $v$-arrow. By
unique subdivision, the fixed groupoid is the groupoid of geometric loops at
$a=nu+v$ in which the rotation of the initial $u$-segment is
identified with Frobenius. It remains to compare its mass with the
standard descent.

\emph{Step 6: the torus of a loop.} Fix a rational invariant of the
loop. The regular local computation of Step~1 gives a regular
semisimple Weyl orbit with trivial Weyl stabilizer. The unique
correcting Weyl elements for the pinned Galois action define a torus
$T_c$ by descent, together with a rational element of it. Every
realization identifies the generic centralizer canonically with this
torus, since it is commutative. At the legs the torus splits, with the
unique Weyl ordering of the valuations $a_j$, and the rotation is the
modification by the cocharacters $b_j$ of $T_c$ obtained from $u_j$ in
this ordering. Every invariant cocharacter of $T_c$ is central.
Otherwise make it dominant: its pinned transforms, being dominant and
Weyl conjugate, agree, so the correcting Weyl elements belong to a
proper Levi subgroup and fix some $\omega_\Upsilon$ on the omitted roots. The
product formula applied to this character then contradicts
\eqref{iia:avoid} for $a$, which holds for large $n$.

\emph{Step 7: the rotation is a translation.} On the cover for the
correcting action, including the diagram action, of degree $n_c$
dividing $|W_0||\Delta|$, put the transported $b_j/n_c$ at \emph{each}
point over $x_j$. This integral vector divisor has norm the rotation
and is rational and deck equivariant. Its degrees agree on the
geometric components by Frobenius transitivity; their common value is
invariant, hence central, and lies in the rational coroot space, hence
is zero. Choose a rational modulus $\Sigma'$ off the legs that contains
the exceptional discs and the level away from the legs, and meets
every component of the cover $C'$. The connected group
$\mathrm{Pic}^{\underline0}(C',\Sigma')\otimes_{\Z}X_*(T_c)$, with the
lattice in the split frame, acts by norms of divisor modifications.
Indeed, use representatives off $\Sigma'$ by approximation. Away from
the exceptions integral torus units preserve the lattices, and at the
legs this follows from the regular conjugacy of Step~1. At $\Sigma'$
work on the subgroupoid where norms of congruence units preserve the
lattices and levels; increasing the multiplicities exhausts the
objects. A change of representative gives the isomorphism by the norm
of the rational function equal to one on $\Sigma'$, which is unique
with this normalization. These actions preserve the subgroupoid and
commute with descent.

\emph{Step 8: comparison of the descents.} The rotation is therefore
translation by a rational point $a_{\Sigma'}$. Solve
$\Fr(c_{\Sigma'})-c_{\Sigma'}=a_{\Sigma'}$ by Lang's theorem; translation by $c_{\Sigma'}$
identifies the two descents. The standard descent is effective, since
after iterating over a finite field the remaining automorphism has
finite order. Both fixed groupoids have finitely many classes, by the
bounds above and the fixed-point theorem, so one modulus suffices. This
argument may change the form $G^\xi$. Finally, the closing isomorphisms
cancel the extra automorphisms in each diagonal entry.

For the original level the resulting average is the sum of the
diagonal entries of $T_{nu+v}e_{K^{\rm out}}$ at level $J$. On each
finite $B$-orbit of the point basis the averaging matrix projects onto
the normalized constant vector, which corresponds isometrically to the
unit vector at the image point at the original level. Hence the trace
of the diagonal block after this projection is exactly the diagonal
entry at the original level. Summing over the blocks is legitimate by
the polynomial bound for the finitely many twists. On cohomology the
same average takes $B$-invariants, since the finite action commutes
with Frobenius and with the translations. The common
normalization is $q^{-(nL_u+L_v)/2}$, which proves \eqref{iia:trace}.
\end{proof}

\subsection{The lower bound for the degree}\label{iia:forcing}

We work first with the ordered Iwahori weights on $\Lambda$, that is,
the characters of the commutative Bernstein subalgebra of the
Iwahori--Hecke algebra, ordered by the positive Borel subgroup, and
with the adjoint group $A$ of \S\ref{iia:weights}, which is dual to
the simply connected cover of the derived group. Let $t$ be such a
weight at $x$ occurring on the discrete space, with dominant real
exponent $\lambda=\log_{q_x}|t|$. Use a rational invariant metric to
identify characters with directions. We prove \eqref{iia:splitfactor}
for these weights by induction on the absolute semisimple rank. Rank
zero and $\lambda=0$ are immediate.

The induction is simultaneous in all levels away from $x$, all central
lattices and their unitary degree twists. Exclude once and for all the
places of bad reduction of the finitely many inner twists $G^\xi$ and
their standard rational Levi subgroups, including recursively the
inner twists of each Levi subgroup by its locally trivial torsors. By
induction on the rank and \cite[Theorem 1.3.3(i)]{Conrad} this is a
finite tree of groups. A discrete vector on one summand is included by
zero in the full rational sum for its group. At $x$ we need only local
splitting and a good unramified model of each splitting cover. Indeed
the split local diagrams are defined over the given residue field, and
on the normalization the height comparison and the product formula
count all geometric points above $x$, whether or not Frobenius permutes
them. At a locally split place every rational Levi subgroup is locally
split, and the inner twists by locally trivial torsors preserve this
property. All refinements of the level elsewhere, including the choice
of the auxiliary place $y$ below, are made after $x$ has been fixed.

At each stage we lift the assertion on the coroot lattice back to the
full ordered weight. On the central cocharacters of the local Levi
subgroup the Bernstein operators are central translations, which are
unitary, so the real central exponent vanishes, also after a unitary
degree twist. The central cocharacters and the coroots span a
sublattice of finite index. Lift the triple from the adjoint dual group
$A$ through the derived central isogeny. Removing its diagonal from the
full weight leaves a compact semisimple element, whose commutators with
the lifted triple are central and hence trivial, because $\SL_2$ has no
nontrivial characters. This proves the full ordered assertion at each
rank once the assertion on the coroot lattice has been obtained there.

\emph{Two facts on the split affine Hecke algebra.} We use the
conventions of \cite[\S\S1.7, 1.15, 2 and 4.6]{iiaHKP}.

First, projection from Iwahori invariants to the invariants of the
torus units in the normalized positive Jacquet module identifies $T_a$
with the action of the torus. Indeed the radical cosets give identical
images, and the normalization leaves $\delta_B(\varpi^a)^{-1/2}$. A vector
mapping to zero is killed by a sufficiently large positive translation
by radical averaging, which is impossible by invertibility.
Conversely, translate an invariant lift under the torus far enough to
make it invariant under the opposite Iwahori radical, then average and
translate back. Thus on a normalized induction the ordered weights are
\[
           w(t_M z),\qquad w\Phi_M^+\subset\Phi_G^+ ,
\]
where $z$ is the twist and $t_M$ an ordered inducing weight. Indeed,
filter by the Bruhat cells $P w^{-1}B$. Taking radical coinvariants is
exact by compact averaging. On each cell integrate over the free
radical quotient and take the inducing coinvariants for its
stabilizer; the roots of $wN$ made negative give the Jacobian that
cancels the two half moduli down to the half modulus of the Levi
subgroup.

Second, at the central character $W_0t$ an irreducible module for the
algebra of the coroot lattice contains $t$ if and only if it meets the
idempotent of a hyperspecial vertex of the alcove. Enlarge first to
the full coweight lattice. At a dominant lift the spherical vector
generates the principal series, by \cite[Proposition 2.11(b)]{iiaRam},
since the excluded value $q_x^{-1}$ of a positive root is impossible
here. An irreducible module containing the weight is a quotient, hence
spherical. Conversely there is a unique spherical irreducible module,
since the spherical part has dimension one after central reduction,
and that quotient contains the inducing weight. For the smaller
lattice, the extension is strongly graded by the finite quotient of
lattices. Embed a given irreducible module into an irreducible
quotient of its induction by adjunction. Its translates by the
Bernstein units of the cosets span that quotient, with the same
restricted weight support. Using instead the units of length zero of
the alcove shows that sphericity is equivalent to meeting some
hyperspecial vertex, since they act transitively on these vertices.
This proves the assertion and supplies a dominant ordered weight for
the original spherical value. For the full lattice of the group the
same argument, adjoining the projected central lattice, shows that the
spherical irreducible module contains the dominant ordered value.

\emph{Reduction to strict inequality.} Refine the level at a further
split place $y$ with Iwahori level, and take a joint weight $(t,t_y)$
on the finite-dimensional discrete space at that level. Consider the
compact families following \eqref{iia:essential}. Their $x$-weights
vary in finitely many translates of subtori after complexifying the
degree twists. A Laurent polynomial $f_0$ nonzero at $t$ annihilates
the generalized eigenspaces of all cosets missing $t$, using powers at
least the common matrix dimension. On a remaining coset let $\lambda_{\rm u}$ be
the real exponent on the unitary contour and $\mathfrak c$ the space of real
twisting directions after the shuffle. Unitarity on the center of the
Levi subgroup and membership in the coset give
\[
       \lambda_{\rm u}\perp\mathfrak c,\qquad \lambda-\lambda_{\rm u}\in\mathfrak c,\qquad
       (\lambda,\lambda_{\rm u})=\norm\lambda^2-\norm{{\rm pr}_{\mathfrak c}\lambda}^2 .
\]
If $(\lambda,\lambda_{\rm u})=\norm\lambda^2$, the monomial map of tori lifts the
required twist to a unitary one, by diagonalizing its lattice map, and
the shuffle condition gives dominance on the Levi subgroup. The
induction hypothesis for that proper rational Levi subgroup gives the
required triple, which the twist centralizes. We may thus assume the
strict inequality $(\lambda,\lambda_{\rm u})<\norm\lambda^2$ on every remaining
coset.

\emph{The test operator.} Take $\zeta$ regular positive in the
divisible lattice at $y$, avoiding all hyperplanes
$\langle\omega_\Upsilon,w\zeta\rangle=0$. For $u=(\mu,\zeta)$ as in
\eqref{iia:avoid}, with $\mu$ sufficiently large in a narrow cone about
$\lambda$, put $c_u=t(\mu)t_y(\zeta)$. For fixed $u$ the powers of $T_u$
on the images of $f_0$ in the inducing families are $O(r^n)$ for some
$r<|c_u|$. Indeed the strict linear gap dominates the fixed cost at $y$,
and the resolvent on an intermediate circle is uniformly bounded, by
the adjugate formula in bounded dimension.

\emph{The contradiction.} Suppose that $(t,t_y)$ does not occur on
$H^\bullet \mathcal M(u)$. Choose a joint polynomial $f$, divisible by $f_0$,
that kills this cohomology and every other discrete generalized
eigenspace and is nonzero at the pair $(t,t_y)$. Multiply it by a
monomial so that its support is strictly positive and regular. Let
$l$ be larger than the dimension of the discrete space. On the chosen
generalized eigenspace $f-f(t,t_y)$ is nilpotent, so the Taylor
polynomial
\[
   \tilde f=\sum_{j=0}^{l-1}(-1)^j f(t,t_y)^{-j-1}\bigl(f-f(t,t_y)\bigr)^j
\]
inverts $f$ there. It is a polynomial in $f$ itself, so it introduces
no negative translations. Put
\[
       f_n=f\tilde f\sum_{j=0}^{l-1}\binom{-n}{j}(c_u^{-1}T_u-1)^j .
\]
The support stays in a fixed finite set of regular translations, with
coefficients bounded polynomially in $n$. On the discrete part
$T_u^nf_n=c_u^n\mathcal E$, where $\mathcal E$ is the projector onto the
joint generalized eigenspace of $(t,t_y)$. On the complement the norm
of $T_u^nf_n$ is $O((1+n)^l r^n)$, by \eqref{iia:essential}. The sum of
its diagonal entries is zero by \eqref{iia:trace}. Cut off on the
diagonal supports and on the first $n$ points of an enumeration; these
projections $\Pi_n$ have polynomial rank and tend strongly to the
identity. The continuous contribution is $o(|c_u|^n)$, whereas
$\tr(\Pi_n\mathcal E\Pi_n)\to\rank\mathcal E>0$ by finite rank, a
contradiction. This argument uses the discrete projector even if its
vectors have infinite support.

\emph{Conclusion.} Thus $2\log_q|c_u|$ is an integer and there is a
nonzero cohomology group of $\mathcal M(u)$ containing the pair in some degree
$i\ge 2\log_q|c_u|$. Taking differences for $\mu$ and $\mu+\mu'$ deep in
the cone and off the forbidden hyperplanes, for $\mu'$ in a basis of
the divisible lattice, proves that $\lambda$ is rational. We may then
take $\mu=\kappa\lambda$ for all large divisible $\kappa$, also on a wall by the
choice of $\zeta$. With $d=\deg x$ this gives
\begin{equation}\label{iia:lower}
              i\ge 2d\kappa\norm\lambda^2+2\log_q|t_y(\zeta)|.
\end{equation}

\subsection{Passage to the spherical calculation}\label{iia:transfer}

To bound the degree $i$ from above we pass from the Iwahori calculation
of $\mathcal M(u)$ to the spherical calculation of \cite{iiaRA}. This needs the
local results recalled below and their compatibility with the trace of
\S\ref{iia:rotation}.

\emph{Change of group.} Use the split simply connected cover of the
derived group at $x$, whose dual group is $A$. Its Hecke sheaves act
on our positions, which lie in the coroot lattice (Step~2 of the proof
of Lemma~\ref{iia:rotationtrace}). On based partial flag varieties,
bounded Schubert unions in the neutral component, for this cover and
for the original group, map
to the corresponding adjoint ones by universal homeomorphisms on
reductions. Indeed these maps are proper and the cells have identical
root coordinates over every algebraically closed field. This applies
also, step by step, to convolution spaces. Equivariant pullback from
the adjoint group to the simply connected one is an equivalence on
these Hecke sheaves. Indeed, on each orbit the stabilizer is an
intersection of facet groups, and the kernel of its map to a connected
parabolic subgroup of the reduction is pro-unipotent; a central
isogeny identifies the cohomology of the classifying spaces of the
reductive factors in characteristic zero, by restriction to the
torus. Thus pullback is fully faithful on the constant generators of
each stratum, and the assertion follows by localization. Pull back
further to the given group, without requiring full faithfulness there.
Proper convolution maps and open cell maps are preserved, by the same
argument on based paths.

\emph{The local results.} We use the following split local results.
\begin{enumerate}[(i)]
\item The central sheaves $Z(V)$, the Wakimoto filtration and the
interchanges of \cite[Theorem 2.3]{iiaRA} are used only on the finite
diagrams of \cite[Theorems 4.38, 4.41, 4.43, 4.49 and 5.24]{iiaCHS}.
Here one takes split spherical intersection complexes with rational
coefficients, and their direct sums, before scalar extension. The
mixed Tate condition on external products in \cite[Theorem 4.49]{iiaCHS}
holds over a field by \cite[Remark 4.51]{iiaCHS}. The half twists are
applied after realization. We use the opposite Borel subgroup for the
Wakimoto filtration, so that the Wakimoto sheaf $\mathcal W_a$ is
standard on our positive chamber and costandard on its opposite, with
the twist by half the length. The graded piece of index $a$ of $Z(V)$
is $\mathcal W_a\otimes V[a]$, where $V[a]$ is the weight space, with
Frobenius eigenvalues one. With $\ell_-(a)=\langle2\rho_{\rm opp},a\rangle$
the extra twist is $-\ell_-(a)/2$, since for length $l$ the calculation
of the constant term gives $-(l-\ell_-(a))/2-\ell_-(a)+l/2$. Only the
homotopy tensor identities and the naturality on these realized cofiber
diagrams are needed.
\item We use the monoidal spherical calculation and the spherical
Springer test objects of \cite[Theorem 2.2 and Proposition 2.4]{iiaRA}
for this split root datum. The test objects are the free $\mathrm{Sym}(\mathfrak a^*[-2])$-modules with coefficients in
representations and, for nef $\eta$, the complexes
$R\pi_*\mathcal O_{\widetilde{\mathcal N}}(\eta)$ of the Springer map
$\pi$, with polynomial degrees doubled. The latter are right averages
of costandard translations with a fixed change of level. These local
identifications, including the polynomial action, precede any global
assertion about split groups.
\end{enumerate}

\emph{Rotation as a cyclic functor.} We explain the transfer, since
the orientation of a slide and the use of several geometric points
over $x$ affect \eqref{iia:lower}. For consecutive Hecke sheaves
$\mathcal U,\mathcal V$, rotation changes a path with intermediate
bundle $\mathcal E_2$ from $(\mathcal E_1,\mathcal E_2)$ to $(\Fr^{-1}\mathcal E_2,\mathcal E_1)$ in the reverse description,
on perfections, and its coefficient becomes $(\Fr^*\mathcal V)\mathcal
U$. Keep all intermediate bundles for iterated products. Forgetting a
bundle, repeating one and rotating an end give the face, unit and end
maps of the balanced bar construction. Base change and the projection
formula on these diagrams give the coherent cyclic functor of
\cite[Proposition 2.5]{iiaRA}. This works on our stack of bundles,
since every finite diagram has bounded positions and is computed on
successively enlarged cuts. In particular Hecke sheaves at fixed
disjoint positions can be left in place.

\emph{Characters.} A character inserts $\mathcal U^\vee\mathcal U$,
rotates $\mathcal U$, uses its Weil identification and the interchange
with the old Hecke sheaf, and then evaluates $\mathcal U\mathcal
U^\vee$. The two triangle identities give multiplicativity. For a
cofiber diagram use the two-step filtration and the dual opposite
filtration. Evaluation pairs only matching grades in the trace, which
gives additivity with the sign of the shift. When this is repeated on
a closed cycle, all nonconstant strings of grades have zero diagonal
under cyclic permutation. The Koszul sign on a cycle of $d$ equal
shifts of parity $b$ is $(-1)^{(d-1)b}$ in addition to $(-1)^{db}$,
which gives one shift sign. These diagrams exist before realization, by
the two natural maps of \cite[(4.7)]{iiaCHS}.

\emph{The affine Hecke operators.} For $w$ in the affine Weyl group
let $\mathcal T_w$ be the character of the unshifted extension by zero
of the constant sheaf on the open Iwahori orbit of $w$. These are
unnormalized affine Hecke operators on the central calculation. They
multiply in length-additive products, by unique subdivision, and for a
panel $s$ the Hecke sheaf of the closed panel has character
$1+\mathcal T_s$ with
$(1+\mathcal T_s)^2=(1+q_x)(1+\mathcal T_s)$, by the projective line
fiber. These are the relations of the affine Hecke algebra, which
suffice on the coroot lattice. The operators $\mathcal T_w$ are
abstract operators on the central calculation, to be distinguished
from their geometric realizations on spaces of paths: for a panel
parallel to the translation, $\mathcal T_s$ is realized by the panel
operator $\widetilde T_s$ of Step~4 of the proof of
Lemma~\ref{iia:rotationtrace}, whose quadratic relation is the one
just stated, whereas a step across a panel that is not parallel
changes the vertical position and is not an endomorphism of a fixed
space of paths.

\emph{Parahoric transfers.} Let $\mathfrak P\supset I$ be a parahoric
subgroup at $x$, with finite Weyl group $W_{\mathfrak P}$, let
$\mathcal G$ be the Hecke sheaf from level $I$ to level $\mathfrak P$
given by the graph of forgetting the refinement, unshifted, and
$\mathcal G^\top$ its transpose. With concatenation read from left to
right,
\begin{equation}\label{iia:graphs}
  \mathcal G\,\mathcal G^\top=k_{\mathfrak P},\qquad
  \mathcal G^\top\mathcal G=\one_{\mathfrak P}\otimes
                          R\Gamma(\mathfrak P/I,k),
\end{equation}
where $k_{\mathfrak P}$ is the unshifted constant sheaf on the closed
flag correspondence of $\mathfrak P$, a Hecke sheaf at level $I$, and
$\one_{\mathfrak P}$ is the unit at level $\mathfrak P$. The second
identity is an equivariant Leray--Hirsch splitting: on the finite flag
variety $\mathfrak P/I$ of the reductive quotient, rational
polynomials in the Chern classes of the torus characters lift a
homogeneous basis of its cohomology, and the induced map is an
isomorphism on every fiber, with the appropriate Weil twists.

For a central sheaf $Z(V)$ we use the comparison
\[
 Z_I(V)\,\mathcal G\simeq\mathcal G\,Z_{\mathfrak P}(V).
\]
With the source framed, the left side is the proper pushforward of
$Z_I(V)$ along the map forgetting the final refinement, and the right
side is $Z_{\mathfrak P}(V)$ with its source equivariance restricted
to $I$. The comparison is the exchange of proper pushforward with
nearby cycles in the proof of \cite[Theorem 4.43(1)]{iiaCHS}. On the
family with one moving point the projection is proper on the bounds in
use, and it is the identity off the special point. That theorem gives
the comparison of the underlying objects, and we need the descent of
this particular map to the mixed Hecke sheaves. For the descent, use
the relative positive loop group of the finer model along the moving
graph, with its map to that of the coarser model. On a bounded diagram
one may truncate at a common smooth jet level, since changes of frame
congruent to the identity to sufficiently high order act trivially on
the bounded lattices. On the framing nerve the projection and the
action pull the forgetting diagram back to isomorphic proper diagrams,
by the change of frame. The generic identification is equivariant, and
smooth base change pulls the exchange back to the exchange for these
diagrams. These comparisons compose on every iterated product, by
functoriality of base change and multiplication of frames. This gives
the exchange on the nerve, that is, the map together with its descent
data, and it is invertible because it is so on the framed chart.

In the family with moving point $x$, keep also the flag correspondence
at the fixed point $0$. Off $x=0$ a flag at $0$ is transported
unchanged through the moving modification. In either order of
convolution take the nearby cycles of this generic diagram, and then
forget the intermediate object by the proper multiplication map, as in
\cite[Theorem 4.38, (4.7)]{iiaCHS}. When a flag is forgotten, this is
the exchange just described. When a flag is added, take the right
adjoints of the two composites in the comparison for $V^\vee$. The
central sheaves of $V$ and $V^\vee$ are dual, by evaluation and
coevaluation under the tensor functors of \cite[Theorem 4.41]{iiaCHS},
and the right adjoint of the proper projection is smooth pullback with
the same shift and twist on both sides. Cancelling these gives the
comparison for $\mathcal G^\top$, and it is precisely the exchange for
choosing a flag by smooth pullback. Indeed, the mate is formed by the
unit and counit of the flag projection and the two coefficient
pairings. In the disjoint diagram these are, respectively, the diagonal
and the integration along the flag, and the unchanged pairings at $x$.
Proper exchange and smooth base change carry this diagram to the
special fiber, where the triangle identities of the adjunction cancel
the extra projection and its adjoint.

For two successive graphs keep the intermediate flags first. By proper
base change and smooth pullback, the two successive exchanges are the
exchange of the pasted diagram. For $\mathcal G\mathcal G^\top$ the
fixed correspondence consists of two refinements of the same partial
object. Forgetting the intermediate partial object identifies it with
the closed flag correspondence at level $I$, and the two orders of
convolution just constructed are precisely the two maps of
\cite[(4.7)]{iiaCHS} for $k_{\mathfrak P}$. For $\mathcal G^\top\mathcal
G$ one integrates over a single refinement. The line bundles of the
torus characters of this flag on the fixed graph are transported
identically on the disjoint locus, and by the projection formula their
Chern class maps on the family commute with proper exchange. Thus the
comparison respects the Leray--Hirsch splitting in \eqref{iia:graphs}.
For two moving central sheaves, project the twisted product before
multiplication, as in \cite[Theorem 4.43(2),(3)]{iiaCHS}; the same
framed exchange gives its compatibility with \cite[(4.7)]{iiaCHS} in
the homotopy category. The condition on mixed Tate external products
holds over a field by \cite[Remark 4.51]{iiaCHS}.
Consequently the two transfers, $i$ from level $\mathfrak P$ to level
$I$ and $r$ from $I$ to $\mathfrak P$, given by the characters of
$\mathcal G$ and $\mathcal G^\top$, commute with the characters of the
central sheaves and satisfy
\[
   ri=c_{\mathfrak P}\cdot1,\qquad
   ir=\sum_{w\in W_{\mathfrak P}}\mathcal T_w,\qquad
   c_{\mathfrak P}=\sum_{w\in W_{\mathfrak P}}q_x^{\ell(w)} .
\]
Indeed the first composite is the character of $\mathcal
G^\top\mathcal G$, in which the flag cohomology contributes its point
count by the Schubert cells, and the second is that of
$k_{\mathfrak P}$, filtered by the open cells before the repetition
over the geometric points of the closed cycle. Since
$c_{\mathfrak P}\ne0$, the cohomology at level $\mathfrak P$ is
identified with the image of the normalized parahoric idempotent
$c_{\mathfrak P}^{-1}ir$ on the cohomology at Iwahori level. Only the
finite motivic diagrams and the resulting identities in the homotopy
category are used. This proves the compatibility with idempotents and
with the center of \cite[Proposition 2.6]{iiaRA} in our setting.
Relabeling by an adjoint loop of length zero gives each hyperspecial
vertex, acting on the torus by its Weyl part. The selected slide
commutes with these maps, since the full slide does and the other
disjoint slides are invertible.

\emph{The interchange on graded pieces.} The interchange of a graded
piece with $\mathcal W_b$ has no residual multiplicity matrix. Suppose
it is $u_b(V,a)$ on $V[a]$. The central interchange of $Z(V),Z(W)$ at
fixed total weight is triangular for the filtration of $W$. Indeed, by
\cite[Proposition 5.19]{iiaCHS} the total graded piece is the direct
sum of the $V[a]\otimes W[b]$ with $a+b$ fixed, the translation being
understood. Naturality for cuts of the second filtration permits only
$b'\preceq b$. By \cite[Proposition 4.47 and Theorem 4.49]{iiaCHS} the
inverse is the interchange with $W$ central, which permits only
$a'\preceq a$, hence $b'\succeq b$. Since inversion preserves each
triangular condition, both matrices are block diagonal and
$u_b(V,a)\otimes u_a(W,b)=1$. These are scalars, independent of the
representations and multiplicative in both indices. On dominant pairs
compute on the unique top convolution cell after hyperspecial
projection. Only the indicated grade reaches that cell. Indeed, a
shortest gallery for $\varpi^c$ writes $\mathcal W_c$ as a product of
standard and inverse standard objects. Append a sufficiently positive
$\varpi^{c_+}$ and work backwards: if a suffix followed by $\varpi^{c_+}$ has the
standard sheaf of $w\varpi^{c_+}$, prepend the standard simple object when
the length increases and the inverse standard one when it decreases.
This gives the standard object for $\varpi^{c+c_+}$, and one can cancel
$\mathcal W_{c_+}$. Hence proper multiplication puts the support in the
Schubert bound for $\varpi^c$. Other weights have smaller length or a
different extremal cell. The open cell of a dominant translation has a
minimal representative of full length in its right coset of the finite
Weyl group, so those other bounds miss the cell after projection. The
projection is an isomorphism there, by the root coordinates. On the
convolution of the two top cells the comparison is the product of the
individual identifications, by the proper projection before
multiplication in \cite[proof of Theorem 4.43]{iiaCHS}. Spherical
symmetry has scalar one there, by unique subdivision and even length.
Dominant pairs generate the lattice by differences.

\emph{The slide on $\mathcal M(u)$.} Consequently, on the graded term
$(a_1,\ldots,a_d)$ of $Z(V_\mu)^{\boxtimes d}$, with $d=\deg x$, the
$d$-fold slide acts by the Bernstein translation of $\sum_i a_i$ at $x$
times a commuting unipotent operator. Indeed successive rotations of
the invertible translations multiply all their cyclic translates. At
the repeated highest weight the graded term is $\mathcal M(u)$,
including the unchanged auxiliary translation at $y$. On this term the
$d$-fold selected slide acts by $T_{(\mu,0)}^{\,d}=T_{(d\mu,0)}$, the
normalized translation by $d\mu$ at $x$ alone, whereas the product of
the single selected returns at $x$ and at $y$ acts by
$T_u=T_{(\mu,0)}T_{(0,\zeta)}$, the normalized Frobenius of
Lemma~\ref{iia:rotationtrace}. These are different operators. The
localization below uses the first, with eigenvalue $t(d\mu)$ on the
weight $t$, and the lower bound \eqref{iia:lower} uses the joint weight
$c_u=t(\mu)t_y(\zeta)$ of the second. The Bernstein translations act
on $\mathcal M(u)$ by the square operators of Step~4 of the proof of
that lemma. Indeed, for a panel not parallel to the translation,
insertion of the inverse cancels the last step of $ws$ and leaves the
pullback by rotation to $sw$. For a parallel panel the closed panel
gives ${\rm pr}^*{\rm pr}_!$ on fixed refinements, for the projection ${\rm pr}$ forgetting the panel flag. The diagonal class pulls back
with multiplicity one, since the derivative of Frobenius is zero, also
on a cyclic tuple of flags. Subtracting the identity chooses a
different flag. Composition and the half twist give exactly
$q^{-L_v/2}{\rm ev}_{0!}{\rm ev}_1^*$ for a positive translation $v$.

\emph{Localization at the weight.} Let $\mathcal C$ be the resulting
integral of central sheaves, $\mathcal Z=k[\Lambda]^{W_0}$, and $\Theta$ a fixed
positive even power $n$ of the $d$-fold slide. Localize the
finite filtration over $k[\Lambda][\Theta]$ at $(t,\beta)$ with
$\beta=t(d\mu)^n$. Every other tuple disappears, because the
weight polytope pairs maximally with $\mu$ only at $\mu$, even on a
wall. Hence
\[
             (H^\bullet\mathcal C)_{(t,\beta)}=H^\bullet \mathcal M(u)[t]
\]
is finite and nonzero in degree $i$. To pass to the spherical level
put $\mathfrak n=(\mathfrak m_{W_0t},\Theta-\beta)$ in $\mathcal Z[\Theta]$. For
any module $\mathcal Q$ of finite length over the Iwahori--Hecke
algebra with the commuting $\Theta$ and supported at $\mathfrak n$, the
second fact above gives
$\dim e_v\mathcal Q\le C_0\dim\mathcal Q_{(t,\beta)}$ for each
hyperspecial idempotent $e_v$, and some $e_v\mathcal Q\ne0$ if the right
side is positive; here $C_0$ bounds the dimensions of irreducible
modules, which are bounded by the central fiber of the Hecke algebra.
Apply this to the reductions modulo $\mathfrak n^j$ of a finitely
generated homogeneous submodule of $(H^\bullet\mathcal C)_{\mathfrak n}$
over the joint algebra. This submodule is finite over the local
center, and the bounds are independent of it and of $j$, by ordered
localization. Nakayama's lemma at stabilization and the directed union
give finite total dimension on each spherical image. Choosing the
submodule in degree $i$ and using Nakayama's lemma at $(t,\beta)$ gives
a nonzero image in that degree for some vertex. Take successive cones
for generators of $\mathfrak m_{W_0t}$, in degrees $-1$ and $0$, on
this spherical calculation. The localized top degree $i_{\rm top}\ge i$ survives
by Nakayama's lemma at each step. This argument never completes an
unbounded Iwahori complex.

\subsection{The upper bound and the end of the proof}\label{iia:upper}

\emph{The spherical calculation as a Koszul module.} For spherical
coefficients the cyclic calculation of
\cite[Proposition 2.7, (2.5)--(2.7)]{iiaRA} is an equivariant module
over
\[
  k[A]\otimes\mathrm{Sym}(\mathfrak a^*[-2]\oplus\mathfrak a^*[-1]),
       \qquad \partial\eta=\Ad(g)e-q_x e
\]
in vector notation, where $g\in A(k[A])$ is the universal element,
the holonomy, and $e$ and $\eta$ are the universal linear coordinates
of degrees $2$ and $1$. Indeed
the two frame maps in the relative tensor product identify adjacent
polynomial entries by transport, and at the last one Frobenius
multiplies the linear generators by $q_x$. Eliminating the intermediate
frames leaves the holonomy $g$ and the displayed Koszul equation. The
same $g$ gives the character functions and the $d$-fold slide on
$V_\mu^{\otimes d}$, by inserting one free matrix before contracting
the frames. This computation uses only the coherent rotation above.

\emph{The global estimate.} We check the uniform boundedness hypothesis
of the extreme estimate of
\cite[Propositions 3.3, 3.5 and 3.8, Lemma 3.4 and Theorem 3.9]{iiaRA}.
By
Lemma~\ref{iia:heightfinite}(ii) the locus of isomorphic pairs with
stabilizer dimension $r$ in $\mathcal B^2$ has dimension at most
$C-2r$, since the fibers of the diagonal have dimension $r$. The stalks
of ${\rm diag}_!k$ there, for the diagonal ${\rm diag}$, have upper degree $2r$, which gives a uniform
upper perverse bound. A costandard translation of length $l$ acts by
$R{\rm pr}_{2*}{\rm pr}_1^*[l]$ on its open cell, with ${\rm pr}_1$ smooth of relative dimension $l$
and ${\rm pr}_2$ affine; this follows by trivializing the source on jets and
using the proper Schubert closure. Smooth pullback and affine vanishing
preserve the upper bound. Changes of the level of the flag cost a fixed
dimension, including the fixed torus torsor in pro-unipotent averaging.
An upper perverse bound $b$ on the product gives the stalk bound $b+2r$
on the returning graph, since a stratum there has dimension at least
$-2r$. Integration costs at most $2(C-r)$ on this locus, by smooth
descent and the compact dimension bound \cite[Theorem 1.4]{iiaSun}.
Thus, with fixed free factors and at most two varying nef Springer test
objects, the upper bound is independent of the twists. This verifies
the only global estimate in that argument, also for the fixed Hecke
sheaf at $y$.

\emph{The local estimate.} On the finite central Koszul test object
write $g=tg_u$ with $g_u$ in the centralizer of $t$. This is the \'etale
conjugation slice near the unipotent fiber, since $1-\Ad(tg_u)$ is
invertible transversally. Eliminate the nonresonant polynomial entries
against the odd equations. The remaining module over the doubled
coordinate algebra of $E=\mathfrak a^{\Ad t=q_x}$ keeps all the other
variables in its coefficients. The two-flag argument of
\cite[Proposition 3.5]{iiaRA} applies with $K_t=Z_A(t)^\circ$, using a
fixed representation of the component group to take connected
invariants. For a cocharacter $\gamma$ of $K_t$ and $M'=Z_A(\gamma)$,
the derived restriction to $E\cap\Lie M'$ has uniformly bounded
invariants against a fixed type of $Z_{K_t}(\gamma)$ times arbitrary
characters of $M'$. Indeed, take the two flag orders $\gamma,-\gamma$,
then $\lambda$ on the Levi subgroup, and localize by the opposition
section, a colimit of simultaneous nef twists. The resonant subspaces
are $E_{\gamma\ge0}$ and $E_{\gamma\le0}$, which span $E$, so their
intersection has no excess. The summand of exterior degree zero
removes the nonresonant equations that vanish.

In this form the algebraic estimate of
\cite[Lemmas 3.6--3.7 and Proposition 3.8]{iiaRA} gives, on each orbit,
a fixed upper cost plus the largest test weight of the diagonal $h_e$
of a compatible triple. We recall the sign in that estimate. After
adding $2\lambda$-weights to degrees, the normal directions have
$(h_e-2\lambda)$-weights at most $-2$, since every position of a string
with a predecessor is tangent to the orbit. Local cohomology uses
symmetric powers of the normal bundle, which cannot increase the bound.
Corrected fibers are bounded by descent to a smaller centralizer Levi
subgroup whenever the stabilizer of the triple has a noncentral torus.
Otherwise $2\lambda-h_e$ is central in the Levi subgroup, the orbit is
open, and its stabilizer is finite modulo the center of the Levi
subgroup. The preceding character bounds then detect the whole fiber,
since finitely many fixed types suffice modulo characters of the Levi
subgroup. This is an argument on finitely many orbits and imposes no
coherence condition on the initial module.

\emph{End of the proof.} The extreme test object is the line of weight
$d\mu$, and the same line is selected for $\Theta$ by strict separation
in modulus. Thus
\[
                    i_{\rm top}\le C+d\kappa\max_{e\in E}(\lambda,h_e),
\]
where the finite list of compatible diagonals is independent of $\kappa$.
Since $\lambda-h_e/2$ centralizes the triple, it is orthogonal to
$h_e=[e,f]$ in Lie notation. Consequently
$2\norm\lambda^2-(\lambda,h_e)=2\norm{\lambda-h_e/2}^2$. Comparison with
\eqref{iia:lower}, for arbitrarily large divisible $\kappa$, forces equality
for some triple. This proves the assertion on the coroot lattice, and
its lift to the full ordered weight, explained at the beginning of
\S\ref{iia:forcing}, proves Theorem~\ref{iia:splitvalue}.
\space
\section{A common raising vector}\label{iia:open}

This section takes one generalized eigenspace of the excursion
operators and finds a common raising vector for it: a nilpotent $e$ in
the adjoint representation with $\Ad\sigma(w)e=Q(w)e$, lying in the
open orbit prescribed by the split places. On the open set where $e$
lies in this orbit we compute all matrices of the Langlands parameter
(Proposition~\ref{iia:matrix}): they are $\sigma(w)\exp((\deg w)X_0)$,
with $X_0$ in the Lie algebra of the centralizer of the Arthur
parameter $\psi$ with $\sigma=\sigma_\psi$. We then define the scalar
module $B_s$, built from compactly supported functions with legs and
restricted to this open set \eqref{iia:B}. Using the local comparisons
of Parts~I and~II at auxiliary split places we show that restriction
to the open set is onto, with kernel spanned by explicit flag maps through
bad flag components \eqref{iia:rows}. Section~\ref{iia:atom} deduces
that the projection $P_s$ factors through $B_s$.

Fix a Hecke eigensystem $s$ and one simultaneous parameter $\nu$ on
$Z_s$. Write $\sigma=\sigma_\nu$ and denote the generalized eigenspace of
$\nu$ in $Z_s$ by $Z_{s,\nu}$. By Corollary~\ref{iia:generic} choose
infinitely many good split places at which the centralizers in $H$ and
in $H_{\rm ad}$ are connected, avoiding the exceptions of
Theorem~\ref{iia:splitvalue}. Reserve one of them, $o$, for the full
spherical Hecke algebra. Write $s_o$ for the character of $s$ at $o$,
$S_o$ for the completion of the spherical Hecke algebra at $s_o$ and
$\mathfrak m_o$ for its maximal ideal. The other places serve as an
anchor and as arbitrarily many additional test places.

\subsection{Matrix entries and the determinant class}\label{iia:entries}

\emph{Matrix entries.} A \emph{slot} is a leg together with its
coefficient. For stationary legs, lifted to the cover given by
the diagram action, we use the regular coefficient
\[
             \mathcal M_b=\bigoplus_{\lambda\in{\rm Irr}(H)}
                           H^b_{V_\lambda}\otimes V_\lambda^\vee .
\]
Here $H^b_V$ is the cohomology in degree $b$ of the compactly supported
integral with one leg at a geometric generic point, obtained by
inducing $V$ across the components of $L$ and taking the specified
component. Inserting a finite list of representations $V_i$ gives
$(\mathcal M_b\otimes\bigotimes_i V_i)^H$, by fusion. Moving one
further leg in the presence of all these stationary coefficients
defines matrix entries $b(w)$ on $\mathcal M_\bullet$. They commute, and
they satisfy the equations of a homomorphism to $L$, by the tensor
calculation of \S\ref{iia:exc}. In particular invariant multiplication
by these entries is the excursion operator, also with stationary
coefficients.

\emph{The determinant class.} Let the adjoint group act on its own Lie
algebra on the \emph{group} side. For the two lattices of a
modification take the relative determinant line in the ample
convention, that is, the ratio of the determinants modulo a common
sublattice. It is independent of the sublattice, trivialized on a
unit, multiplicative on chains and compatible with diagram descent.
On the Satake sheaf of $\mathfrak a$ take the cup product with its first
Chern class. Then use coevaluation with the dual and the
trace-orthogonal retraction $\End(\mathfrak a)\to\mathfrak a$ of the
adjoint inclusion; this last operation needs coefficients of
characteristic zero. The result is a map and an element
\begin{equation}\label{iia:cup}
 \epsilon_{\det}:\one\longrightarrow{\rm Sat}(\mathfrak a)[2](1),
 \qquad e\in\mathfrak a\otimes\End^2(\mathcal M_\bullet),\qquad
                   \Ad b(w)e=Q(w)e .
\end{equation}
The entries of $e$ commute with each other and with the matrices.
Indeed, make each insertion on its own step before convolution. On
disjoint legs the assertions follow from exterior products and the
twisted Weil identity. They extend to cohomology sheaves by
ind-smoothness and generic faithfulness on finite lisse stages, and
then by coalescence. This argument needs no symmetric enhancement of
derived Satake.

\emph{Finiteness over $S_o$.} Extend each fixed coefficient and degree
scalarly to $S_o$, and keep the prescribed spherical characters at the
other split places by projection onto generalized eigenspaces; this is
exact. By Lemma~\ref{iia:heightfinite} the image of the commuting
scalars on each such module is a finite $S_o$-algebra, hence a product
of local algebras. Functoriality is seen by using the common image on
a finite direct sum. The same procedure selects the full Hecke
eigensystem or a simultaneous parameter when required. For finitely
many homogeneous finite $H$-spans of starting elements, let
$\mathcal R_0$ be the algebra of matrix entries on them modulo its
annihilator, and $\mathcal R_1$ the algebra obtained by adjoining the
entries of $e$, again on these elements. The submodule generated by
the starting elements is taken before projecting onto a graded
summand. Each fixed covariant in each degree embeds, by evaluation,
into finitely many coefficient slots, so it is finite over $S_o$. In
particular the matrix values in a faithful representation and its dual
span a finite $S_o$-module, and $\mathcal R_0,\mathcal R_1$ are of
finite type over $S_o$. Larger sets of starting elements recover all
entries and their relations. Modulo each power of $\mathfrak m_o$ the
span of the matrices is continuous on the geometric group: use finite
lisse spans of generators in the slots, and then the Artin--Rees lemma
for the embedding of the finite covariants.

\emph{The special fiber.} On the factor of a simultaneous parameter
the invariant matrix values on the \emph{special fiber} are those of
the character. Indeed every such invariant comes from functions of
finite tuples, by exactness, and the image of the scalars acts
faithfully on the chosen starting elements; its finite algebra has the
specified residue character by the choice of generalized eigenspace.
The closed points considered here lie over $\mathfrak m_o$.

\subsection{The matrix identity on the open orbit}\label{iia:frame}

\emph{The Arthur cocharacter and the open orbit.} Let
$\widetilde R_\sigma$ be the Zariski closure of the image of
$(\sigma,Q^{1/2})$, a reductive group. By Lemma~\ref{iia:weil}, the
absolute weights in a faithful representation are constant on each
irreducible constituent, and they are integers by
\eqref{iia:splitfactor} at $o$. Scaling the weight-$i$ space by $t^i$
defines a central cocharacter of $\widetilde R_\sigma$, since all
multiplicative relations on the semisimple part of $\Fr_o$ respect
these weights. Its second projection is the identity. Its first
projection $m$ is conjugate to the cocharacter $m_o$ of
\eqref{iia:splitfactor} at $o$, and in the chosen split frame it is
$m_o$. Thus at every other chosen place the corresponding cocharacter is
conjugate to $m$. The corresponding nilpotent orbit $O_m$ is the
same at all chosen places, since a raising vector for the cocharacter
$m$ has open orbit in weight two under $Z_A(m)$. Put
\begin{equation}\label{iia:disc}
   \mathrm{disc}_m(y)=\prod_{j>0}
     \det\big(({\rm ad}\,y)^j:\mathfrak a_{-j}\to\mathfrak a_j\big)^j
                          \quad(y\in\mathfrak a_2)
\end{equation}
in the weight decomposition for $m$, the product being interpreted as
$1$ for $m=0$. This is a semi-invariant. At a split value $t$ it
detects precisely $O_m$ in $E_t=\mathfrak a^{\Ad t=q_x}$. Indeed
the Lefschetz isomorphisms are equivalent to having the cocharacter
$m$, by the unique decomposition into strings and its functoriality for
brackets, and the raising map onto weight two remains onto after taking
invariants of the compact factor. Conversely the ranks of all powers of
${\rm ad}\,y$ for $y\in O_m$ are those of the open orbit; on $E_t$
each graded rank separately attains its maximum on the dense open
subset, so equality of the total ranks gives every required
isomorphism. Finally, the eigenvector equation for a matrix also implies
the equation for its semisimple part.

\begin{proposition}[Matrices on the open orbit]\label{iia:matrix}
Consider the factor of a simultaneous parameter with the prescribed
full value at $o$, and suppose the locus $e\in O_m$ is nonempty
on it. Then its semisimple Langlands parameter $\sigma$ is
$\sigma_\psi$ for a pure Arthur parameter $\psi$ in the chosen
realization. After fixing $\sigma$ and then a raising vector $e_*$,
the conjugations fixing both form the group $D=D_\psi$, and the full matrices are
\begin{equation}\label{iia:matrixformula}
       b(w)=\sigma(w)\exp((\deg w)X_0),\qquad
       X_0\in\mathfrak d=\Lie D\cap\mathfrak a .
\end{equation}
The equality holds with all nilpotent coefficients.
\end{proposition}

\begin{proof}
\emph{Step 1: semisimple blocks.} Let $\sigma$ be the Langlands
parameter of this factor, obtained from the finite slots by the Gram
argument of Proposition~\ref{iia:primary}. Only its given full value at
$o$ is needed for the weight cocharacter. Work first modulo
$\mathfrak m_o^a$, before restricting to the open set. The span of the
matrices $b(w)$ in a faithful representation is a finite-dimensional
algebra. Every simple block of its semisimple quotient occurs among
the irreducible constituents of $\sigma$. Otherwise lift the identity
of a missed block to an idempotent. At every closed point its action is
zero on the composition factors, by equality of traces, hence zero.
Its entries then lie in the nilradical, which is impossible for a
nonzero idempotent.

\emph{Step 2: the weight cocharacter.} The finite algebra acts
faithfully on its left regular module, and its Weil action is
continuous in fixed degrees by the finite covariant calculation. In
this representation let $p_i$ be the polynomial spectral projectors of
$b(\Fr_o)$, grouped by absolute weight. The cocharacter
$m_b(t)=\sum_i t^i p_i$ belongs to $H$ over the coefficient ring, since
it belongs to the algebraic closure of the powers of that split matrix,
by the argument on multiplicative relations. More explicitly, use the
units of the finite matrix span inside the general linear group of its
regular module: the equations for $H$ on these units are polynomial
coefficient by coefficient, so they hold on the closure even for a
nonreduced ring of entries. By Lemma~\ref{iia:weil},
$p_j b(w)p_i=0$ for $j>i$, and the block diagonal part $b^0$ factors
algebraically through
\[
          W(Y)\to \widetilde R_\sigma\times\mathbb G_a,\qquad
              w\mapsto(\sigma(w),Q(w)^{1/2},\deg w).
\]
Indeed each irreducible constituent of the associated graded comes
from $\sigma$, with the commuting degree logarithm of that lemma. The
map is dense, since a reductive group has no additive quotient. The
left regular subalgebra and the group equations therefore hold on the
whole product. The vector $e$ has weight two, by its equation at $o$.
Taking the weight-two part of the equation gives $\Ad b^0(w)e=Q(w)e$.
In particular the additive derivative $X_0$ commutes with $e$ and with
the reductive restriction.

\emph{Step 3: the frame.} At closed points the reductive restriction is
conjugate to $\sigma$. Degeneration to the block diagonal preserves
invariants, and so does the subsequent contraction of the nilpotent
derivative inside the reductive centralizer. Apply the closed-orbit
criterion to a tuple spanning the joint reductive matrix algebra, and
append each further entry. In fact the conjugating frame modulo
$Z_H(\sigma)$ gives a morphism to $H/Z_H(\sigma)$ over the whole ring. For a
square-zero extension of a local Artin point, lift the previous
conjugator by smoothness. The discrepancy is a rational $1$-cocycle of
$\widetilde R_\sigma$ on the Lie algebra, with coefficients in the
kernel of the square-zero extension, and it is a coboundary by
reductivity. Thus the equations of the closed orbit of the tuple, also
with any further entry, hold on all infinitesimal neighborhoods, and
hence in the ring by Krull's intersection theorem. This proves the
assertion on the frame.

\emph{Step 4: passage to the limit.} The projectors, this map to the
affine orbit $H/Z_H(\sigma)$ and the derivative are compatible for all $a$. They
lift before restriction to the open set, in fixed finite covariants,
by completeness. Taking each such covariant commutes with the
quotients, by exactness of invariants. All polynomial identities lift
by separatedness, including those involving $e$ in a fixed degree. The
exponential is defined by the Cayley--Hamilton theorem, since the
nonleading characteristic coefficients of $X_0$ are nilpotent modulo
the maximal ideal of the base in the finite invariant algebra. This
order of completion matters when the open set misses part of the
special fiber.

\emph{Step 5: the raising vector.} Fixing the first frame gives
$m_b=m$, $b^0(w)=\sigma(w)\exp((\deg w)X_0)$, and $e\in V_1$ of
\eqref{iia:defect} scheme-theoretically. Nonemptiness gives a
$k$-point $e_*$ of the open subset of this linear space. Its lowering
element with the prescribed diagonal cocharacter is unique, so
transport by $\sigma(w)$ scales it inversely. Removing the factor
$m(Q^{1/2})$ gives a pure Arthur parameter, by Lemma~\ref{iia:weil}.
The whole open subset of $V_1$ is one $Z_H(\sigma)^\circ$-orbit, by the proof of
Proposition~\ref{iia:criterion}, with stabilizer $D$ in $Z_H(\sigma)$. Fix
$e=e_*$. The quotient of $b(w)$ by $b^0(w)$ commutes with $e_*$ and
differs from the identity only in strictly negative weights. The
raising operator on endomorphisms is injective there, also after
arbitrary base change. Thus $b=b^0$.

\emph{Step 6: $X_0$ lies in $\mathfrak d$.} Central translations at a
disjoint split place have finite order at every fixed level. Indeed a
rational central point changes all bundle frames together, the central
elements of the level fix the data, and $\Xi$ acts trivially; this
holds at every step of a modification. Applying abelian characters to
the block diagonal part leaves their values unchanged. The central
exponential therefore has finite order modulo every power of the base
ideal, hence zero logarithm in characteristic zero. This places $X_0$
in $\mathfrak d$.
\end{proof}

\emph{The scalar module.} Denote by $\mathscr P_\nu$ the module
obtained after the two choices of frame in
Proposition~\ref{iia:matrix} (first $\sigma$, then $e_*$). Correct the
grading by the cocharacter $m$, so that the raising coordinates are
fixed: on an invariant paired with a representation of $m$-weight $w$,
in original cohomological degree $b$, the corrected degree is $b-w$.
The invariants without coefficients in corrected degree zero form
\begin{equation}\label{iia:B}
                     B_\nu=(\mathscr P_\nu^0)^D .
\end{equation}
Write $B_s$ for the same scalar calculation on the open set with only
the Hecke eigensystem $s$ selected. We show next that $B_s$ is a
quotient of the compactly supported functions after completion and
that the projection $P_s$ factors through it. In particular this will
prove that the locus $e\in O_m$ is nonempty for the chosen $\nu$.

\subsection{Local comparisons at auxiliary split places}\label{iia:source}

At auxiliary split places we use maps out of basic projectives, and at
each bad place an endomorphism algebra. The order of the arguments
matters, since the rank at a bad place is that of $G$. The results of
Parts~I and~II that we use are collected in the following remark.

\begin{remark}[Local comparisons from Parts~I and~II]\label{iia:localinput}
At a semisimple parameter $\theta$ on a basic form, use the completed
invariant scalar ring at $\theta$. Let $K_\theta$ be its full
centralizer, $\mathfrak k=\Lie K_\theta$, and
$V_\theta=\mathfrak a^{\eta,\theta(\Fr)=q_v^{-1}}$, where $\eta$ is the finite
inertia part and $\theta(\Fr)$ the semisimple Frobenius element of
$\theta$. Let $z\in\mathfrak k$ be the remaining Frobenius coordinate,
so that the matrix of Frobenius is $\theta(\Fr)\exp z$. At the
auxiliary split places take the hyperspecial and Iwahori projectives
extended by zero, with completed summands and finite-dimensional
coefficients. Theorem~\ref{pi:compact} compares the derived maps among
these test objects, by internal Hom from the generic projective of
\S\ref{pi:chamber-tests}.
It gives bounded coherent $K_\theta$-equivariant models over
\begin{equation}\label{iia:negative}
   \mathcal B_{V_\theta}=\mathcal S[V_\theta]\otimes\Lambda(\zeta),\quad
      d\zeta=Zn,\qquad
   \mathcal S=k[\mathfrak k]\otimes_{k[\mathfrak k]^{K_\theta}}
                    \widehat{k[\mathfrak k]^{K_\theta}}_0 .
\end{equation}
Here $Z$ is the action of $z$ on $V_\theta$, and $n,\zeta$ are $V_\theta$-valued
coordinates of degrees $0$ and $-1$. The assertion includes
composition, polynomial actions, finite coefficients and the actual
frame matrices. For the torus inductions we use Theorem~\ref{pi:chamber}
in the form \eqref{pi:chamber-comparison-1}, and for the augmentation
Theorem~\ref{pi:positive-coordinate-result1}. At a bad place we use
Corollary~\ref{pi:contraction} before evaluation, with its descent in
\S\ref{pi:rigid-matrices-s3}.
\end{remark}

\emph{How these results are used.} The ring in \eqref{iia:negative} is the
presentation of \eqref{pi:incidence-tests-1} in the frame of
\eqref{pi:diagonal-frame-1}. Duality moves a finite coefficient from
the source to the target of \eqref{pi:compact-comparison-1}.
Projecting on both sides therefore compares all ordered summands used
below, and the same assertion holds on their finite cones by the two
long exact sequences. The full faithfulness in Lemma~\ref{iia:koszul} below concerns
a different functor, between the two incidence models.

\emph{Dependence on the cuspidal decomposition.} These comparisons are
applied after the local generation argument of \S\ref{pi:exhaustion},
and the compact comparison is used at the rank of $G$ itself. In
\S\ref{pi:discrete-detection-s6} the added split
Coxeter place already has elliptic semisimplification; its orbit has
maximal dimension, so it cannot occur as the boundary of a larger
orbit. The argument there uses the cuspidal decomposition of
\cite[Theorem~12.3]{VL}, and a nonzero projection of a copy of an
irreducible cuspidal representation to a generalized eigenspace of the
excursion operators is an isomorphic copy. In
\S\ref{pi:split-descent-s1} the separating polynomial kills all degree
twists of the proper cuspidal supports on inducing sections before
summation; boundedness then kills their closure, residual
contributions included, without attaching a simultaneous parameter to
that closure. The divisor calculation at a parabolic subgroup in
\S\ref{pi:plancherel-s1} uses a globalization of a cuspidal
representation of the Levi subgroup and the same nonzero projection
argument on that cuspidal copy.

\emph{The realization.} For both local applications we use the same
relative realization
\[
   D_{\rm mot}(-)\otimes_{D_{\rm mot}(*)}D(k_0)
\]
over geometric residue constants, for a finite extension $k_0/\Q_\ell$ inside $k$,
and then extend scalars. Here the functor on constants is the colimit
extension of \'etale realization. We use
\cite[\S5.1 and Appendix B]{iiaLH} and
\cite[Proposition 3.2, Theorems 5.7 and 6.1--6.2]{iiaMS}. In particular
the functors attached to coefficients are the actual bounded Hecke
correspondences, with their ordered composition, adjunction and Weil
matrices. The comparison with global cohomology is used in one
direction only.

\emph{The spherical and Iwahori sources.} At a chosen split place
write $K_t=Z_H(t)$ and $V_\theta=E_t^\vee$, using the invariant form. The
logarithm on the torus identifies the completed spherical ring with the
invariant base in \eqref{iia:negative}, since $K_t$ is connected. Let
$P$ be the hyperspecial compact induction and $P_{\rm Iw}$ the Iwahori
one, both extended by zero from the basic stratum. By second adjunction
and the Jacquet calculation of \S\ref{iia:forcing},
\[
          P_{\rm Iw}=i_{\bar B}^{G}\bigl({\rm c\!-\!Ind}_{T(\mathcal O)}^T
                                      \one\bigr).
\]
Precomposition by a monomial of the torus is the normalized Bernstein
action. After completion, split the torus ring at the ordered points
$w^{-1}t$, indexed by $W_{K_t}\backslash W_H$, and transport to $t$ by
$w$. On the component of $w$ use \eqref{pi:chamber-comparison-1} with
the dual flag ${}^w\widehat B$ and trivial coefficient $\rho$, and
write $\bar z$ for the Cartan projection of $z$ in this flag frame. By
the ordered Cartan action following \eqref{pi:incidence-tests-2}, the
monomial of $\lambda$ acts on this component by multiplication by
\[
       (w\lambda)(t)\exp\langle w\lambda,\bar z\rangle ,
\]
since the ordered point before transport is $w^{-1}t$ and transport by
$w$ takes the character $\lambda$ to $w\lambda$. Concretely, over the flag variety of $K_t$ impose that $z$
preserves this flag, and replace $V_\theta$ in \eqref{iia:negative} by its
intersection $W$ with the nilradical. The model is the derived
pushforward of this incidence algebra, including its exterior
variables, with no shift. For the dominant component $W=0$, and its
model is the augmentation $\mathcal S$ tensored over the invariants
with the completed ordered torus ring, by the calculation with the
Grothendieck resolution in \S\ref{pi:chamber-tests}. This ring is
finite free by the reflection theorem. The spherical projective is a
summand here, since the ordered component detects the unique spherical
irreducible representation (\S\ref{iia:forcing}): lift the detecting
map through its projective cover and apply Nakayama's lemma in the
finite completed Hecke algebra. The degree-zero equivariant
endomorphism ring of $\mathcal S$ is the local invariant ring. Thus
the summand $P$ has model $\mathcal S$.

\begin{lemma}[From the negative incidence to the positive one]\label{iia:koszul}
On these sources, internal derived Hom from $\mathcal S$, followed by
adding the $m$-weight to the degree, is fully faithful in the sector
of even weight. It sends $P$ to the structure sheaf of
\[
           \mathcal Y_t=\{(z,y)\in\mathfrak k\times V_\theta^\vee:Z^t y=0\}
\]
over the completed invariant base. Each flag source goes to the
derived incidence pushforward for the same flag, with $V_\theta^\vee$ in
place of $V_\theta$.
\end{lemma}

\begin{proof}
\emph{The dual algebra.} Before the degrees are changed, the
endomorphism algebra is represented by
\[
 \mathcal A_{V_\theta}=\mathcal S[V_\theta^\vee]\otimes\Lambda(\omega),\qquad
                 d\omega=-Z^t y,\quad |y|=2,\quad|\omega|=1 .
\]
Indeed, resolve the augmentation by adjoining $p,l$ with $dp=n$ and
$dl=\zeta-Zp$. Differentiation in $l$ and $p$, with compatible signs,
gives the indicated algebra of operators. After augmentation the
monomials are the coefficients dual to the basis of the resolution.
Thus on a bounded representative $M'$ the functor is given by
\begin{equation}\label{iia:dual}
 (M'\otimes_{\mathcal S}\mathcal A_{V_\theta},\
     d_{M'}+d_{\mathcal A}+\langle n,\omega\rangle+
                                      \langle\zeta,y\rangle).
\end{equation}
The two extra differentials cancel under commutation with $d$, and
their sum squares to zero. Each degree uses finitely many terms. Both
vector spaces have finitely many $K_t$-orbits, by the tangent
calculation of Proposition~\ref{iia:criterion} for the cyclic scaling
group. Over each orbit the stabilizer equation has total dimension
$\dim K_t$. Hence both lists of Koszul equations are regular, and after
adding weights the second algebra resolves $\mathcal O_{\mathcal Y_t}$. The
function weights of $y$ and $\omega$ are $-2$.

\emph{Full faithfulness.} Use first the contravariant functor
$U(M')=\underline{\rm RHom}(M',\mathcal S)$. The comparison for maps
from $M'$ to $N'$ holds for $N'=\mathcal S$ by the identity on free
modules, hence for its thick closure with coefficients. Cut a bounded
finite representative of $N'$ off at function weights $\ge a$. The
quotient is filtered by single weights that are perfect over
$\mathcal S$, which is regular by regular base change from the
excellent invariant ring; thus the quotient belongs to that closure.
The homotopy limit of the quotients is $N'$, weight by weight. Their
images under $U$ have colimit $U(N')$, since the discarded part has a
free resolution generated in weights at least $a$, and its internal
maps to $\mathcal S$ have weights at most $-a$. This proves the
comparison in all weights and degrees. Duality into $\mathcal B_{V_\theta}$ is
an anti-equivalence, by the exterior top pairing and the usual duality
over the regular ring $\mathcal S[V_\theta]$. It sends $\mathcal S$ to
$\mathcal S$, since the exterior top line and degree cancel the
determinant and the shift of the zero section. Composing with $U$
proves the covariant assertion. The change of grading preserves signs
on the even sector.

\emph{Flag sources.} Over the flag base the twisting term of
\eqref{iia:dual} involves only $\mathcal A_W$. Thus the result on
$\mathcal B_W$ is $\mathcal A_{V_\theta}\otimes^{\mathbf L}_{\mathcal A_W}
\mathcal O_{\rm base}$. Indeed the same two relative pairings give the
base in degree and weight zero, with the augmentation action. The
extension is homotopically flat, as one sees by adjoining complementary
polynomial variables and then filtering by exterior degree. It gives
the equations on $W^\perp$ together with their Koszul generators,
without any regularity assumption on the restricted equations. Opposite
roots pair, so $W^\perp$ is the intersection of $V_\theta^\vee$ with the same
nilradical. A finite affine \v Cech calculation on the flag variety
commutes with \eqref{iia:dual} and gives the asserted proper
pushforward.
\end{proof}

\begin{lemma}[The geometric coordinate]\label{iia:positive}
On the spherical source the entry of $e$ in \eqref{iia:cup} is
$\xi=T_z y$ in the preceding coordinates, where $T_z$ is invertible and
preserves the open subset $\mathrm{disc}_m\ne0$ of $\mathcal Y_t$.
\end{lemma}

\begin{proof}
\emph{Invertibility.} The identification of $P$ with the augmentation
$\mathcal S$ above identifies $P$ with $Z_-$ of
\eqref{pi:chamber-tests-5}; here the initial isomorphism is between
the two \emph{models}. Both sources are projectives on basic forms:
the latter is a parabolic induction by
\eqref{pi:filtered-induction-4}, and it is projective by opposite
Jacquet adjunction. Lift the two degree-zero maps between the models
by Theorem~\ref{pi:compact}. The comparison respects composition, so
these lifts are inverse to each other. The cup product with
coefficients commutes with them by \S\ref{pi:positive-coordinate}, and
\eqref{pi:positive-coordinate-2}, \eqref{pi:positive-coordinate-3} use
the derivatives of the same resolution of the augmentation. Thus
Theorem~\ref{pi:positive-coordinate-result1} gives an invertible
$T_z$. It commutes with the action of $z$, by differentiating
equivariance.

\emph{The open subset.} For semisimple $z$ and an open $y$ fixed by $z$,
taking $z$-invariants of $\mathfrak k y=V_\theta^\vee$ gives the open orbit in
$(V_\theta^\vee)^z$, and an invertible equivariant map preserves it. For
general $z$, contract its nilpotent part by a triple in the
centralizer of its semisimple part. The limit of $y$ exists, since $y$
is killed by that nilpotent, and its discriminant is unchanged and
nonzero, since characters kill the triple. Equivariance and the same
argument for $T_z^{-1}$ prove the assertion at every field point of
the invariant extension.
\end{proof}

\subsection{The global functional on local test objects}\label{iia:functional}

\emph{The functional.} Let $\mathcal I$ be a finite list of split
places, containing the anchor and not containing $o$. On compact local
sources $Q_i$, $i\in\mathcal I$, use the contravariant exact functor
\begin{equation}\label{iia:function}
       \mathcal L(\boxtimes Q_i)=
       {\rm RHom}_{\prod_i{\rm Bun}_{G,F_i}}
           (\boxtimes Q_i,{\rm loc}_{\mathcal I,!} k)
\end{equation}
with the fixed level outside $\mathcal I$.

\emph{The central lattice on the values.} Write $Z_G=Z(G)$. On the value
of \eqref{iia:function}, after the test object is inserted, we take derived
coinvariants for the effective lattice $\Xi/(\Xi\cap Z_G(F))$ of
\S\ref{iia:space}, on both sides of every comparison. We first describe
the action and then compute these coinvariants, keeping all initial
degrees for now.

Away from the tested discs a central element acts by the central
modification of the bundle, with its level; this includes a stationary
modification at a closed graph. In a gluing description, multiply the
gluing on the punctured completion by the same central element at
every stage, using its conjugate on each geometric component. The
modification matrices in the disc frames are unchanged, since the
element is central, and the closing map is preserved, since the
element is rational over the local field. This operation respects the
forgetting steps, the rotations and the changes of frame. In particular
it leaves the ordered adjoint lattices and their relative determinant
unchanged. Integral central elements preserving the level act by the
identity, up to the change of trivialization on the disc.

At a tested place $i$, an element $c\in Z_G(F_i)$ gives an automorphism
of every local bundle, natural in the bundle, and hence a central
automorphism $c_Q$ of every local object $Q$. We use the direction in
which it gives $R(c)$ on smooth representations. On maps out of a
principal compact induction $P$ it acts by $f\mapsto fc_P$, since on the
image it acts by the same central translation. Equivalently, on the
full tower it is right translation of the rational level followed by
pullback of functions; for a nonintegral translation one reglues using
the rational frame. On the Hecke correspondence, multiplication by $c$
on its two bundles commutes with the modification. Its action on the
coefficient in the modification chart is trivial, since the
simultaneous central change acts trivially on the space of relative
positions and on the constant system of each open Satake stratum,
hence on its intermediate extension; here the Satake summands may be
checked with rational coefficients. On the framed tower the equality of
relative modifications already holds before reduction, and it extends
to the ordered products by proper composition. Thus
$c_{T_VQ}=T_V(c_Q)$, compatibly with all coefficient maps, and with the
ordered determinant by the adjoint calculation. These identities
intertwine the two descriptions under adjunction. A diagonal rational
central element acting on all the discs is absorbed by the change of
trivialization on the complement. The isomorphisms just used compose by
multiplication, and they apply to finite diagrams of test objects and to their
summands.

\emph{Finiteness at a fixed level.} For a finite diagram choose a common
product level $K$ refining the levels of its principal test objects and its
exterior levels, with integral levels at the closed graphs that carry
no level. We show that the degree map $H_G$ has finite kernel on
\[
             C_K=Z_G(\A)/\bigl(Z_G(F)(Z_G(\A)\cap K)\bigr).
\]
Killing the $p$-primary torsion in the geometric character group of $Z_G$
gives a smooth subgroup through which all points over fields factor.
Let $T$ be its identity component, a torus. Restriction identifies the
rational character spaces of $G$ and of $T$ over $\Q$, since
$T\to G/G_{\rm der}$ is an isogeny. Over a finite Galois splitting
field $E$ of $T$, take the vector of divisors of an adelic point of
$T$ in split coordinates. Its degree vector is Galois invariant, and
pairing it with the invariant characters computes the original degrees
up to a common nonzero factor. This pairing on invariants is perfect
over $\Q$, by averaging. Hence degree zero means degree zero in every
split coordinate.

By finiteness of the class group of divisors of degree zero over $E$,
there are only finitely many such vectors modulo principal divisors.
Fix one realized vector in each class. Write each principal difference
as $\operatorname{div}(t)$ with $t\in T(E)$. For every Galois element
$\gamma$ the coordinates of $\gamma(t)t^{-1}$ are constants, by
invariance of the difference, so there are only finitely many systems of
these constants, and two choices with the same system differ by an
element of $T(F)$. The kernel of the vector divisor map is compact,
being the subgroup of Galois invariants in the product of the split
local unit groups. This proves compactness modulo $T(F)$ in degree zero,
and hence in every nonempty degree.

The remaining component group is finite \'etale. Outside finitely many
places use smooth models whose identity component is a torus and whose
quotient by it is finite \'etale. A component represented over the
field extends over the valuation ring and has an integral
representative, by Lang's theorem on the special torus and smooth
lifting. At the exceptional places choose representatives for the
finitely many local components that occur. This gives a compact set of
representatives modulo $T(\A)$, of only finitely many degrees. Dividing
by the open central level proves the assertion for $C_K$.

\emph{Computation of the coinvariants.} Choose a lattice $\Xi_0$
generated by a basis of rational split central cocharacters evaluated
at a uniformizer at a place away from all the specified discs and the
support of the level. By the same rational pairing its degree has full
rank. Both $\Xi_0$ and the effective lattice $\Xi$ inject into $C_K$ by
the degree, with images of finite index. Hence a power of $\Xi_0$
represents a subgroup of finite index of $\Xi$ in $C_K$. Lift the
equalities on free generators to equalities of ideles up to rational
central factors and level units, and extend them multiplicatively; the
identifications of gluings and of frames above implement them on the
diagram. For uniqueness one may first deepen an auxiliary level so that
$Z_G(F)\cap K=1$, which is possible since this intersection is finite, by
discreteness and compactness, and then forget the extra level by finite
averaging. Equivalently, the possible ambiguity is itself a
simultaneous automorphism of the framed object.

This power of $\Xi_0$ permutes the initial degree components freely. On
each orbit the compactly supported direct sum is induced from one
component, so the derived coinvariants keep one copy and have no higher
group homology. The remaining finite quotient is taken by averaging,
the coefficients being of characteristic zero. By transitivity these
two operations compute the original coinvariants. For a refinement,
first pass to a common deeper level $K'$ and use $C_{K'}$. There,
intersect the images of the finitely many previous lattices and of the
effective lattice $\Xi$. A power of a fresh lattice supported off the
union of the discs lands in this intersection, and the identifications
descend to every old level. At the old levels they implement the
restriction of the original action to subgroups of finite index, so
transitivity gives the same comparison, also on every further
refinement. No intersection inside $Z_G(\A)$ itself of lattices with
disjoint supports is needed.

\emph{Adjunction and cohomology.} Adjunction for
$Q_i=T_{U_i}P_i$ puts $T_{U_i^\vee}$ on the global variable. Use
\cite[Proposition 4.5, \S\S5.8--5.11 and Remark 5.7]{iiaLH} on ordinary
cohomology. The result is the compactly supported global cohomology at
those levels, with independent moving legs on the open set omitting the
discs. For general finite coefficients induce across the diagram group
and take the required components of $L$. The comparison for the Weil
actions on individual legs, also with a stationary spectator and the determinant class, is
proved in \S\ref{iia:geometric} (Remark~\ref{iia:inputs}(d)). No nearby
cycles at Iwahori level enter here.

\emph{Completion.} For the local unramified scalar algebras $R_i$ use
the \emph{single} flat completion
\[
  C_*=\big(R_o\otimes_k\bigotimes_{i\in\mathcal I}R_i\big)^{\wedge}
                     _{(\mathfrak m_o,(\mathfrak m_i)_{i\in\mathcal I})}.
\]
The disjoint algebra $R_o$ acts on the global variable, and the other
rings by precomposition. Extend the category and its functor on
mapping complexes and values, and then take the closure under finite
stable operations and summands. In a fixed degree the value is finite
over $R_o$, by Lemma~\ref{iia:heightfinite}. Thus this extension just
selects the indicated factor over $S_o$, since the scalar image is
finite and the topologies on the matching factor are cofinal. Keep the
other good split characters by exact localization. The comparison of
sources on products follows from Remark~\ref{iia:localinput}. Indeed, on
the projectives and finite coefficients above, external Hom is the
tensor product of the individual Hom complexes, by \cite[\S5.9]{iiaLH}.
On the negative models, resolve before completion over the polynomial
bases by bounded-above free resolutions that are finite in each
degree, and use bounded targets. Fixed mapping degrees commute with
flat extension and external tensor product, using exact invariants.
Each individual completion maps flatly to $C_*$ by adjoining the other
formal variables. Thus both comparisons extend from the polynomial
product to the same ring, including composition. No flatness
assertion for the tensor product of already completed rings is needed.

\emph{A degree bound.} For a source summand with homogeneous
$K_{t_i}$-coefficients $U_i$ of weights $w_i$ on which $Z(H)$ acts
trivially we claim
\begin{equation}\label{iia:lowerfunctor}
 H^b\mathcal L(\boxtimes T_{U_i}P_i)=0
                   \quad\text{if } b+\sum_i w_i<0 .
\end{equation}
Here $P_i$ may be any ordered Iwahori summand or the spherical one.
Every such coefficient occurs inside the restriction of a
representation of the adjoint group $A$, by lifting matrix
coefficients and taking finite spans of translates,
since $K_{t_i}/Z(H)$ is the connected centralizer in the adjoint group.

\emph{Proof of \eqref{iia:lowerfunctor}: the simple constituents are
unramified.} Reduce first at $o$, keeping the split characters away
from $o$. In degree $b$ this gives a finite Weil module. At any other
split good place $v$ the eigenvalues on the $i$-th moving factor are
among the roots of the characteristic polynomial of its full induced
representation on $\sigma(\Fr_v)$. Indeed, apply the exterior-power
relation and the extension of its coefficients in
\cite[Lemmas 6.0.6--6.0.7]{iiaXue}, and then specialize; the errors in
the coefficients lie in a commuting nilpotent ideal. Inclusion of roots
is a Zariski closed condition, by divisibility of characteristic
polynomials after taking a fixed power. Apply
Lemma~\ref{iia:density} to the partial action together with $\sigma$
and the splitting quotient. The kernel of the latter two acts
unipotently, hence trivially on every irreducible constituent, by
normality. In particular the irreducible constituents are unramified at
the active discs, although we imposed Iwahori level there. Unipotence
at a single inertia group would not suffice.

\emph{Proof of \eqref{iia:lowerfunctor}: weights.} An irreducible
constituent of the product is an external tensor product of
irreducible ones, by the finite image algebras. Evaluate them first at
disjoint good points with a common Frobenius power of degree $n_0$.
Their weights sum to at most $b$, by the normalization of relative
Satake and the weights of compact cohomology on finite cuts, since the
total rotation is the cohomological Frobenius. The cuts can be taken
stable under Frobenius, and finitely many lifts suffice for the finite
quotient. By Lemma~\ref{iia:weil} and the extension of each irreducible
constituent across the active points, the bound $q^{n_0b/2}$ holds on
the tuple of local lifts for every sufficiently divisible common
degree, and at finite powers by the successive layers. On the other
hand, adjunction in \eqref{iia:function} makes the action on the
chosen summand the precomposition by $(t_i\exp z_i)^{-n_0/\deg x_i}$ on
$U_i$. Its modulus on the closed fiber is $q^{-n_0w_i/2}$, since
$\exp z_i$ is unipotent there; this uses the matrix identity in the
local frame, or the Cayley--Hamilton theorem with its invariant
coefficients. Nakayama's lemma proves \eqref{iia:lowerfunctor}, before
restriction to even weights. The inverse in this argument comes from
the dual coefficient; inserting a matrix by coevaluation instead
evaluates the original matrix.

\begin{lemma}\label{iia:represent}
On the product of the quotients
$[\mathcal Y_{t_i}/(K_{t_i}/Z(H))]$, and in the sectors of even weight
on which $Z(H)$ acts trivially, the functor on the transformed sources
of Lemma~\ref{iia:koszul} is represented by a quasi-coherent complex
$\mathcal F_{\mathcal I}$ in degrees $\ge0$. Maps into it from every
product of flag or spherical sources without coefficients are
concentrated in degree zero, and they are the compact evaluations with
their precomposition maps.
\end{lemma}

Here the full frame at $t_i$ is taken first; the centralizers
$K_{t_i}$ are the groups of the local frames. The adjoint action on the
coordinates $(z,y)$ of $\mathcal Y_{t_i}$ and on their incidence flags
factors through
$K_{t_i}/Z(H)$, and on the generators of these sectors the central
subgroup also acts trivially on the coefficients. Taking its invariants is
exact, and the category of weight zero is the category on the
displayed quotient. This is why the later changes of adjoint frame are
allowed: an adjoint frame does not in general lift canonically through
the full central group, but two lifts differ by central elements that
act trivially (\S\ref{iia:flagrelations}, Step~3). No such quotient is
taken on coefficients with a nontrivial central character.

\begin{proof}
A coefficient of total weight $w$ shifts the transformed source by
$[-w]$. First represent the functor on perfect complexes by its exact
presheaf on the free generators with coefficients. These detect every
isotypic part, so \eqref{iia:lowerfunctor} gives the lower bound. On a
transformed flag source $P'$ there is a natural map from the functor
to derived Hom into this object, by restriction of the Yoneda
embedding to perfect complexes. Its cones over all twists of $P'$ are
uniformly bounded below, by the same estimate and the finite upper
degree of $P'$. Suppose the least nonzero degree were $j$. Pull the
test object back after pushforward into the regular ambient polynomial
space; this test object is perfect. The fiber of its multiplication
onto the original test object is filtered by $P'\otimes\Lambda^l F[l]$,
$l>0$, with the same twist, where $F$ is the representation on the
equations. Indeed the Koszul Tor groups of the regular
self-intersection give this filtration as bimodules. Contravariance
makes the corresponding cones start in degrees $\ge j+l$. Thus degree
$j$ injects into the cone for a perfect test object, a contradiction.
Products without coefficients evaluate on the level retracts of the
empty integral, which proves concentration.
\end{proof}

\subsection{Restriction to the open orbit}\label{iia:flagrelations}

\emph{Rows.} Call a flag component \emph{bad} if its nilradical in the
positive space misses the open subset $\mathrm{disc}_m\ne0$. Each flag
component comes from its ordered summand of $P_{\rm Iw}$. The unit into
the corresponding incidence therefore lifts to a map from $P$, by
Lemma~\ref{iia:koszul} and Theorem~\ref{pi:compact} in degree zero;
both endpoints are extensions by zero from the same basic stratum.
Call its precomposition on compactly supported inputs a \emph{flag map}, and
include all maps through the bad summands. We show that on the
selected spherical module
\begin{equation}\label{iia:rows}
  \text{restriction to the raising open is onto, with kernel
  the sum of the bad flag maps.}
\end{equation}

\emph{Step 1: support.} At a boundary pair $(z,y)$ choose an
$\SL_2$-triple for $y$ whose diagonal $h$ is compatible with $t$. Such
a triple exists, because the triples with specified raising element
form a unipotent torsor, and the diagonalizable closure of the scaling
action has vanishing first cohomology on successive vector quotients.
The difference $\delta=m-h$ centralizes the triple and is nonzero.
The centralizer of $y$ preserves its weight filtration, so $z$ lies in
the nonnegative $h$-parabolic of $\mathfrak k$, equivalently the
$-\delta$-parabolic. Choose a Borel subgroup of the Levi subgroup of
weight zero containing the projection of $z$. Order the roots by
$-\delta$, then by $m$, breaking ties with this Borel subgroup. This
gives a flag containing $z$, with $y$ in its nilradical. Only
nonpositive $\delta$-weights occur there in $E_t$, whereas the
evaluation weight of \eqref{iia:disc} is
$\tr({\rm ad}\,\delta\,{\rm ad}\,m)=\tr(({\rm ad}\,\delta)^2)>0$. Thus
this component is bad. Evaluation at the flag splits the incidence
unit on the derived fiber at a field point.

\emph{Step 2: the cube.} Write $\mathcal O_i=\mathcal O_{\mathcal Y_{t_i}}$ and
$q_i:Q_i\to\mathcal O_i$ for the fiber of the sum of the bad units. At
a geometric field point of the boundary, evaluation at the flag of
Step~1 splits the pullback of the sum of the units, so the pullback of
the \emph{arrow} $q_i$ is zero; its source $Q_i$ may have a nonzero
derived fiber there. Over any residue field the same vanishing follows
by scalar extension, since maps of complexes of vector spaces are
detected on cohomology. The complexes $Q_i$ are bounded above and
pseudo-coherent, by proper pushforward of the bounded incidence
complexes and passage to the fiber, and this property persists under
derived pullback. When we tensor with the cone of a power of the anchor
discriminant, every prime of its support pulls all the fresh test
objects back to boundary points, by Step~3. These are all the primes
needed by the support induction in Step~4. Keep the anchor spherical. Applying Hom into $\mathcal F_{\mathcal I}$
to the external cube for the additional $Q_i$ shows that the map from
the spherical value to degree-zero Hom out of
$\mathcal O_{\rm anchor}\boxtimes\mathop{\boxtimes}_i Q_i$ is onto, with
kernel the sum of the individual flag maps. Indeed the vertices have
cohomology only in degree zero, and a replacement by $l$ flags occurs
in degree $-l$.

\emph{Step 3: one ring for all lists.} We justify using different
lists in this argument. On the free test objects, before the choice of
frame, the regular coefficient is
\[
                  (k[A^{\mathcal I}]\otimes\mathcal M_\bullet^{Z(H)})^A ,
\]
as one sees by testing external coefficients and fusion. The full
spherical scalars at the listed places are the class functions of the
return matrices, by the calculation of disjoint returns with
spectators. Thus the same split selection is made on every list. In
local frames the matrices are conjugates of $b(\Fr_{x_i})$, and $\xi_i$
is the corresponding conjugate of the single $e$, by the ordered
determinant comparison. Fix the full semisimple frame first, then
divide out the ineffective central frame. The completed local frame of
\eqref{pi:diagonal-frame-1} is $t_i\exp z_i$ over the invariant
extension, and its nonresonant determinant is a unit there. By
Lemma~\ref{iia:positive} the local $y_i=T_{z_i}^{-1}\xi_i$ give the same
open set at every field point of every finite entry ring of
\S\ref{iia:entries}, since they all test $e\in O_m$.

Here is why one ring suffices as the list grows. For a finite set of
starting elements as in \S\ref{iia:entries}, work on
$\mathcal R=\mathcal R_1^{Z(H)}$ with the corresponding central
invariants of the module. All split returns and the raising coordinates
survive this operation, which is exact, preserves finite generation and
commutes with localization in these coordinates. For every additional
split return the map on invariant scalars takes values in the same
finite $S_o$-algebra $\mathcal R_0^H$. On each local factor the ordered
choice of the semisimple slice over the invariant base lifts uniquely
from its residual choice, by Hensel's lemma. Indeed the logarithmic
slice at $t_i$ has invertible transverse determinant, and its invariant
base is the completion of the Weyl quotient by its stabilizer. The
resulting section of the separated \'etale base change is open and
closed, and all other components disappear at the specified maximal
ideal, by finiteness of the scalar image over the original base. Thus
each pair gives a map from the \emph{same}
$[\operatorname{Spec}\mathcal R/A]$ to the corresponding local
quotient, which on coefficients with trivial $Z(H)$-action is the effective
quotient $[\mathcal Y_{t_i}/(K_{t_i}/Z(H))]$ of
Lemma~\ref{iia:represent}, with $y_i$ recovered by the invertible
change of coordinates. The maps for lists are affine for a nonempty list, since
the first adjoint frame trivializes the diagonal action and the
remaining choices are affine pullbacks of frames. Equivalently one can
work on the frame torsors before descent. All structural maps here are
on actual cohomology. In particular
$N_{\mathcal I}=H^0\mathcal F_{\mathcal I}$ is obtained from this
calculation by the projections to the even sector and to the corrected
degree, and it is linear over the sheared coordinate ring. Adding
trivial types recovers the old entries, also after localization. Any
finite list of entries and relations thus lives in the pushforward of
a module on a single noetherian entry ring, followed by these
projections.

\emph{Step 4: clearing denominators.} Here is the finite argument for
clearing denominators, in the form of \cite[Lemma 8.4]{iiaGAE}. Pull
the arrows back to this fixed noetherian ring. Tensor a perfect anchor
complex supported on the boundary with the arrows $q_i$ from
successively more fresh places. A finite product makes the resulting
map zero. Indeed, at the finitely many generic points of the support
the cohomology has finite length, and vanishing at fields together with
successive triangles kills the map there. In detail, the assertion for
a residue field uses just one arrow. For a triangle, apply a block of
arrows killing the map on the third term, factor the map on the middle
term through the first, and then use a fresh block killing the map on
the first term. Apply this to a composition series and then to
cohomological truncations. Maps from a bounded-above pseudo-coherent
source to a bounded coherent target localize, by a finite resolution
in the tested degrees. Prime avoidance gives a scalar outside the
generic points of the support that kills the map. Factor through its
fiber on the target, which has smaller support, and use noetherian
induction and naturality. Equivariant nullhomotopies follow by
averaging on finite generating representations of the resolutions.
The lemma of \cite{iiaGAE} is stated with vanishing at all primes, but
its proof uses only the primes in the support of the bounded coherent
target and in the successive smaller supports, and by Step~2 these
are boundary points for all the fresh test objects. This is why we
test maps \emph{into} a bounded coherent target: the cone of the
denominator is perfect, whereas the objects in the fresh variables may
be unbounded below after derived pullback.

\emph{Step 5: proof of \eqref{iia:rows}.} Write an invariant section on
the anchor open set as a numerator $g:L'\to N_{\rm anchor}$ divided by
$d:L'\to\mathcal O_{\rm anchor}$, a power of the discriminant with its
character twist; this is possible by affine localization and exact
invariants. Insert its entries on a larger list. The obstruction to
division is its composite from $\operatorname{cone}(d)[-1]$. After
precomposition in the fresh variables by $\boxtimes_i q_i$ it vanishes,
by Step~4 on the finite entries, by adjunction and then by projection
into $N_{\mathcal I}$. Thus the map extends across $d$. Compose with the
canonical truncation arrow $N_{\mathcal I}\to\mathcal F_{\mathcal I}$
and use the cube to lift to a spherical input. On the fresh open sets
its restriction gives the required numerator after multiplication by
$d$. The equality holds on the anchor open set alone, since on the
finite entries all fresh equations there are invertible and insertion
of trivial types is injective. Conversely, an input that vanishes on
the anchor open set is killed by some $d$ and factors on its actual
entries through the cone of $d$; a finite product of the fresh arrows
kills it, and the cube puts it in the sum of the flag maps. Every map through
a bad summand vanishes on restriction, by Step~1. This proves
\eqref{iia:rows}.

In particular the kernel is stable under every excursion operator, by
invariant multiplication. We can therefore select $s$ and then $\nu$
without commuting these operations through a chosen flag decomposition
at the same disc.
\space
\section{An indivisible class}\label{iia:atom}

This section turns a nonzero vector $u$ of the generalized eigenspace
$Z_{s,\nu}$ into a class $f$ in the invariants of the scalar module on
the open orbit that is annihilated by the quadratic form
$q_0=(X_0,X_0)$ but not divisible by it \eqref{iia:indivisible}. Two
facts are needed. The projection $P_s$ factors through $B_s$ and is
onto (Proposition~\ref{iia:surject}), and linear functionals on the
finite quotients of $B_s$ grow at most polynomially along outward
translates, so that the expansion of $u$ in unit vectors converges
there (\S\ref{iia:nondiv}). When the Hecke eigensystem comes from a
parameter of defect zero given in advance, the surjection alone
already gives the lifting and the scalar action of the excursion
operators (Corollary~\ref{iia:supplied}). Section~\ref{iia:tests} then
states the variation proposition and shows how it makes such a class
divisible.

\begin{proposition}\label{iia:surject}
\begin{enumerate}[(i)]
\item The scalar module $B_s$ of \eqref{iia:B} is finite over $S_o$.
\item The projection $P_s$ induces a surjection
\begin{equation}\label{iia:surjection}
                 B_s/\mathfrak m_oB_s\longrightarrow Z_s ,
\end{equation}
which maps the generalized eigenspace of each simultaneous parameter
$\nu$ onto $Z_{s,\nu}$.
\item For every $b\ge1$ and every linear functional $\beta$ on
$B_s/\mathfrak m_o^b B_s$, the values of $\beta$ on the normalized
outward translates $I_PL_{a(n)}c$ of a compactly supported section $c$
grow at most
polynomially in $n$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Finiteness} follows from \eqref{iia:rows}.

\emph{Surjectivity.} Every composite from the spherical summand to a
bad summand and back to the spherical summand at a fresh place has
value zero at its spherical character. Indeed evaluate at $(0,e_*)$
for an open \emph{local} raising vector: the flag object has zero
fiber, the spherical one is the unit, and the scalar is the central
value there. Decompose the finite-dimensional Iwahori-fixed discrete
space under the star-closed image of the Iwahori--Hecke algebra into
simple modules. In a simple module meeting the spherical subspace at
this character, a nonzero bad summand could be reached from a
spherical vector and returned nontrivially, by simplicity, contrary to
the calculation of the composite. To apply this to a compactly
supported input, first project it at Iwahori level to the discrete
space; this commutes with the local algebra, which preserves both the
discrete space and its orthogonal complement. On its finite image the
center acts through a product of fields. The completion at the chosen
character therefore keeps exactly the matching factors, and the
preceding calculation kills every bad flag map on their spherical outputs.
Now \eqref{iia:pass}, the stability in \eqref{iia:rows} and
$P_s A_K=Z_s$ give \eqref{iia:surjection}, including its restriction to
the chosen generalized eigenspace. Proposition~\ref{iia:matrix} gives a
pure lift of $\sigma_\nu$ on this factor.

\emph{Growth.} Let $\lambda$ be dominant in the coroot lattice at a
fresh place. On any flag component meeting the open set, $w\lambda$ is
dominant for its flag. A positive integral multiple of its trace dual
is a cocharacter along which an open vector in that nilradical has a
limit at zero. The evaluation weight of \eqref{iia:disc} is the same
positive multiple of $\langle w\lambda,m\rangle$, by summing the
differences of traces on the paired weight spaces, and it must be
nonnegative. Thus $|(w^{-1}t)(\lambda)|\ge1$. On the good source
summands the polynomial
\[
               d_0(T)=\prod_{\rm good}(T-(w^{-1}t)(\lambda))
\]
in the normalized translation lies in the radical of the finite
ordered torus algebra after central reduction, so some power of it
lies in any prescribed power of the central ideal. Moving these
coefficients through the spherical flag map, they vanish to sufficiently
high order on the selected finite quotient, while the other summands
give bad flag maps. Hence $e_{\rm sph}d_0(T_\lambda)^N=0$ on this output for
some $N$. For the opposite double coset $U_{-\lambda}$, the normalized
indicator of $I\varpi^{-\lambda}I$, start with the dominant $-w_0\lambda$.
With the positive Iwahori subgroup,
\[
               T_{-w_0\lambda} T_{w_0}=T_{w_0}U_{-\lambda},
\]
since both products add lengths, the long element exchanging all
positive and negative root groups. Conjugation by the invertible
operator of the long element gives the same bound on the roots, since
it acts by a scalar on the spherical flag map.

Represent a multiple of an outward rational ray by
the central element $c_\lambda=\lambda(\varpi^{-1})$ of its Levi subgroup. Such a
multiple lies in the absolute coroot lattice, because the invariant
cocharacter has ambient degree zero. Use an adapted positive Iwahori
subgroup. For a spherical vector $a$ let $a^+$ be its restriction to
$P(F_x)I$, extended by zero in this chart. Then
\begin{equation}\label{iia:direction}
        e_{\rm sph}a^+=c_P a,\quad c_P>0,\qquad
                  T_{c_\lambda} a^+=(L_{c_\lambda}^{-1}a)^+ ,
\end{equation}
where $T_{c_\lambda}=U_{-\lambda}$ in the notation above and
$L_{c_\lambda}$ is the central translation of \S\ref{iia:ordinary}. Indeed
$I c_\lambda^{-1}\subset P(F_x)I$ by contraction, and representatives of
$I/(I\cap c_\lambda Ic_\lambda^{-1})$ may be taken in the opposite radical. At a
parabolic representative a contribution requires
$c_\lambda^{-1}vc_\lambda\in P(F_x)I$ for such a representative $v$, hence
$c_\lambda^{-1}vc_\lambda\in I$ by the big cell. Only the identity coset
remains, with contribution $\delta_P(c_\lambda)^{-1/2}a(c_\lambda\,\cdot)$,
which is exactly $L_{c_\lambda}^{-1}a$. Apply these two annihilation identities to
$I_P a^+$. Summation intertwines convolution, so the recurrence for
$L_{c_\lambda}$, whose roots are the reciprocals of those for
$T_{c_\lambda}$, has roots of absolute value at most one. Apply each
recurrence also to the
translates by the other rays. Binomial expansion, separating the
finitely many offsets for multiples, gives polynomial growth. The
place realizing a ray may be changed: after taking powers to match
degrees, the ratio lies in the degree-zero split central class group
of the Levi subgroup, which is compact since the degree-zero divisor
class group is finite. Its translates of a fixed smooth section form a
finite set, and the half modulus of the ratio is one.
\end{proof}

The surjection already settles the case in which a parameter of defect
zero is given in advance. This case is used in Part~IV, and its proof
needs neither the variation argument of
\S\S\ref{iia:tests}--\ref{iia:marks} nor the lifting theorem.

\begin{corollary}[A Hecke eigensystem of defect zero]\label{iia:supplied}
Work in the $\Xi$-invariant normalization. Let $\sigma'$ be a
semisimple Langlands parameter with $d(\sigma')=0$ whose projection to
$H_{\rm ab}$ on the identity component has finite image, and let $s$
be its Hecke eigensystem. By Proposition~\ref{iia:criterion} this
applies to $\sigma'=\sigma_{\psi'}$ for a pure elliptic global Arthur
parameter $\psi'$ with this finiteness property. Then for every
simultaneous parameter $\nu$ occurring over $s$, with Langlands
parameter $\sigma$:
\begin{enumerate}[(i)]
\item $\sigma=\sigma_\psi$ for a pure elliptic global Arthur parameter
$\psi$, unique up to $Z_H(\sigma)^\circ$ for a fixed representative
$\sigma$ and a fixed square root of $q$;
\item every excursion operator $S_{f,\mathbf w}$ acts on the whole
generalized eigenspace $Z_{s,\nu}$ by the scalar $f((\sigma(w_i))_i)$.
\end{enumerate}
There may be no such $\nu$, or several.
\end{corollary}

\begin{proof}
\emph{The lift.} For $\sigma'=\sigma_{\psi'}$ with $\psi'$ pure and
elliptic, $d(\sigma')=\dim S_{\psi'}=0$ by
Proposition~\ref{iia:criterion}. Let $\sigma$ occur over $s$. Its
adjoint traces agree with those of $\sigma'$ at almost all good places
and on all components of $L$, so $d(\sigma)=d(\sigma')=0$ by
Lemma~\ref{iia:density} and \eqref{iia:defect}. The projection of
$\sigma$ to $H_{\rm ab}$ on the identity component has finite image,
by the argument on the central lattice that follows
Proposition~\ref{iia:criterion}. That proposition, applied to $\sigma$
itself, gives (i). This part uses only the generalized eigenspaces of
Proposition~\ref{iia:primary} and the weight calculation of
\S\ref{iia:weights}; equality of Hecke eigensystems is used only
through the defect, never to identify $\sigma$ with $\sigma'$.

\emph{Scalar action.} Suppose $Z_{s,\nu}\ne0$. By
\eqref{iia:surjection} the factor of $B_s/\mathfrak m_oB_s$ for $\nu$
is nonzero, so the locus $e\in O_m$ is nonempty on it, and
Proposition~\ref{iia:matrix} applies. By the uniqueness in
Proposition~\ref{iia:criterion}, the pure Arthur parameter it produces
is the elliptic $\psi$ of (i), up to $Z_H(\sigma)^\circ$. Hence in
\eqref{iia:matrixformula} the variable $X_0$ lies in
$\mathfrak d=\Lie D_\psi\cap\mathfrak a$, which is zero since
$\Lie D_\psi=\Lie Z(H)^\Delta$ meets $\mathfrak a=\Lie H_{\rm der}$
trivially. Thus $b(w)=\sigma(w)$, even with nilpotent coefficients,
and every invariant function of tuples acts on the open factor by its
value. The surjection \eqref{iia:surjection}, which intertwines the
excursion operators by \eqref{iia:pass}, carries this to the whole of
$Z_{s,\nu}$, which proves (ii).

\emph{Special cases.} If $\sigma'=\sigma_{\psi'}$ with
$\psi'=(\tau',1)$, all weights at the chosen split place $o$ are zero,
so $m=0$ and $\mathrm{disc}_m=1$, and the open set is the whole space.
For a torus use the finite quotient at the end of
\S\ref{iia:weights}.
\end{proof}

The proof uses the comparisons on cohomology made in
\S\S\ref{iia:open}--\ref{iia:atom}. When no parameter of defect zero is
given in advance, the defect is shown to vanish by the variation
argument (\S\ref{iia:proof}).

\subsection{Convergence and the indivisible class}\label{iia:nondiv}

For $u\in Z_{s,\nu}$ write $u=\sum_x u_x e_x$ in the unit vectors of
\eqref{iia:mass}. For every linear functional $\beta$ on
$B_b=B_s/\mathfrak m_o^bB_s$ and each generator $T$ of the spherical
Hecke algebra at $o$,
\begin{equation}\label{iia:absolute}
       \sum_x |u_x|\,|\beta(e_x)|<\infty,\qquad
       \sum_{x,y}|u_x|\,|T_{yx}|\,|\beta(e_y)|<\infty .
\end{equation}
The first bound follows from \eqref{iia:decay},
Proposition~\ref{iia:surject}(iii) and the finite cover of
Lemma~\ref{iia:reduction}. For the second, dominate the absolute matrix
of $T$ by a nonnegative finite combination of double cosets. Acting on
$I_P L_a c$ it changes $c$ into a fixed nonnegative finite sum of unit
vectors, since it commutes with both operations, and deep enough these
again sum to unit vectors. For bounded coordinates sum first into the
larger Levi subgroup and repeat on the remaining rays.

Define $i_b(u)\in B_b$ by $\beta(i_b(u))=\sum_x u_x\beta(e_x)$. These
are compatible limits in finite-dimensional complex spaces. The second
absolute sum allows interchange with $T$, so
$T i_b(u)=s_o(T)i_b(u)$ for the generators at $o$. By completeness the
$i_b(u)$ define $i(u)\in B_s$. The projections of the truncations of
the sum converge in the Hilbert space to $P_su=u$. Let $f$ be the
$\nu$-component of $i(u)$; the intertwining property is used only on
the first reduction. Thus
\begin{equation}\label{iia:atomclass}
         \mathfrak m_o f=0,\qquad P_s f=u,\qquad
              f\notin\mathfrak m_o B_\nu\quad(u\ne0).
\end{equation}
If $u$ is residual, the argument uses truncations of an actual
residual vector.

Use the adjoint trace pairing $(\ ,\ )$ on $\mathfrak a$ and its
restriction to $\mathfrak d$, which is nondegenerate since the weights
on a maximal torus are faithful. Put
\[
                   q_0=(X_0,X_0).
\]
On the frame \eqref{iia:matrixformula} the completed class functions at
$o$ act by $h(t_o\exp((\deg o)X_0))$, where $t_o$ is the semisimple
part. Indeed the commuting unipotent part makes no difference when
tested on a torus of $D^\circ$. Its effective image lies in a common
torus with $t_o$. Translation there, the power of the degree and the
Weyl quotient give a finite map onto the image. Completion at the
orbit and the choice of the identity branch remain finite. Restriction
to the torus embeds the completed invariant ring of $\mathfrak d$ in
this finite module, also for disconnected $D$. Hence the controlling
ideal and the ideal of invariants of positive degree have cofinal
powers. In particular $q_0$ comes from $\mathfrak m_o$, since the
squared trace norm of $\log(t_o^{-1}t)/\deg o$ is invariant under the
Weyl stabilizer and so descends to the completion. These arguments
apply at any of the chosen split places. Power torsion commutes with
restriction, descent and filtered unions, by clearing denominators for
finitely many generators.

Take the $\mathfrak m_o$-power torsion of $\mathscr P_\nu^0$ and in it
the $D$-types occurring in tensor powers of $\mathfrak d$, including
the trivial type. This is a $k[\mathfrak d]$-module, since $\mathfrak d$
is self-dual. By the invariant calculation just made, every cyclic
submodule is supported in the nilpotent cone with zero central
coordinate. We shall also take local projective summands at
the bad places, as justified in \S\ref{iia:marks}. Denote the
resulting module by $M$ and put $U=M^D$. More precisely, choose the
detecting summands first and take $u\ne0$ in their image, at a
sufficiently deep product level and allowing finite sums of copies.
Apply their projectors to \eqref{iia:atomclass} and keep the name $f$
for the result. We obtain
\begin{equation}\label{iia:indivisible}
              f\in U,\qquad q_0 f=0,\qquad f\notin q_0 U .
\end{equation}
Indeed $P_s$ is unchanged on the chosen image and kills
$\mathfrak m_o B_s$.

\section{Simultaneous variations and the Euler calculation}\label{iia:tests}

We vary a finite column of scalar and vector relations along one
moving leg. The scalar variations define an endomorphism of
$U[q_0]$. The traces of the vector variations prescribe an eigenvalue
if \eqref{iia:indivisible} holds. We exclude that eigenvalue by
computing a divergence at one point of the support of an eigenvector.

A \emph{polynomial row} is an $A$-equivariant polynomial matrix on
$\mathfrak a$ between two representations, evaluated on $\mathfrak d$.
We induce across the diagram group when necessary. The gradient
$\nabla$ differentiates along $\mathfrak d$ using the restricted form.
Put $U_*=U[q_0]$ and $U_1=(M\otimes\mathfrak d)^D$. For a list
$f=(f_i)$ write $f(\lambda)=\sum_i\lambda_i f_i$, and likewise for $b$.

\begin{proposition}[Simultaneous variations]\label{iia:var}
Let $f_1,\ldots,f_h\in U_*$ and take finitely many polynomial rows
$T$ from the trivial representation $k^h$ with $T(X_0)f=0$, including
$q_0\id$. One may also prescribe finitely many $v_j\in U_1$ and
$\lambda_j\in k^h$ with $q_0 v_j+2X_0 f(\lambda_j)=0$.
\begin{enumerate}[(i)]
\item There are $b_i\in U_1$ satisfying all the rows
\begin{equation}\label{iia:first}
         T(X_0)b=-(\nabla T)(X_0)f,\qquad
                        ({\rm ad}\,X_0)^2 b_i=0 .
\end{equation}
\item The same $b_i$ occur in the variations of
\begin{equation}\label{iia:second}
             q_0 f_i=0,\qquad q_0 v_j+2X_0 f(\lambda_j)=0 .
\end{equation}
More precisely, there are $B_j\in(M\otimes\mathfrak d^{\otimes2})^D$
such that
\[
  q_0 B_j+2v_j\otimes X_0+2X_0\otimes b(\lambda_j)
                +2f(\lambda_j)\,\one_{\mathfrak d}=0 .
\]
The new factor is last and $\one_{\mathfrak d}$ is the inverse form.
\item In particular $\lambda_j=0$ gives the variation
$q_0 B_j+2v_j\otimes X_0=0$ of any prescribed $q_0v_j=0$.
\end{enumerate}
\end{proposition}

The next two sections prove the proposition, using the comparisons
(c) and (d) of Remark~\ref{iia:inputs} at the bad places.

\begin{lemma}[Euler calculation]\label{iia:euler}
Let $n=\dim\mathfrak d>0$. Then every $f\in U$ with $q_0f=0$ lies in
$q_0 U$.
\end{lemma}

\begin{proof}
\emph{The finite column.} Fix the detecting level and the finite
sums realizing the projectors of \S\ref{iia:choice}. By
\eqref{iia:B}, $U$ is contained in the $\mathfrak m_o$-power torsion
of a finite sum of copies of $B_s$. This torsion has finite length
by Proposition~\ref{iia:surject}(i) and noetherianity. We may thus
choose a finite basis $f_1,\ldots,f_h$ of $U_*$.

For the scalar rows put $R=k[\mathfrak a]$ and take the sum of all
$A$-stable $R$-submodules in the kernel of
\[
             R^h\longrightarrow M,\qquad
            (p_i)\longmapsto\sum_i p_i(X_0)f_i .
\]
By noetherianity and local finiteness this sum has a finite-dimensional
$A$-stable generating space $L$. Use the row $k^h\to L^\vee$ obtained
by transposing the inclusion of $L$, together with $q_0\id$.
For the vector rows take a basis of the subspace
\[
   \cR=\{(u,g)\in U_*^2\mid
        q_0v=-2X_0u,\ (X_0,v)=g\ \text{for some }v\in U_1\}.
\]
For each basis pair $(f(\lambda_j),g_j)$ choose one such $v_j$.
This fixes all inputs before variation, even if $U_1$ is infinite
dimensional.

Apply Proposition~\ref{iia:var} once. For $u=f(\lambda)$ put
$b_u=b(\lambda)$ and $Eu=(X_0,b_u)$. Since $q_0 b_u=-2X_0u$,
we have $q_0 Eu=-2q_0u=0$ and $(u,Eu)\in\cR$. Thus $E$ is an
endomorphism of $U_*$. Write $\pi:U_*\to U/q_0U$ for reduction.
Tracing (ii) gives
\[
   q_0\tr B_j+2g_j+2E f(\lambda_j)+2n f(\lambda_j)=0.
\]
Hence $\pi(g+Eu+nu)=0$ on a basis of $\cR$, and so on all of
$\cR$. Substituting $g=Eu$ gives
\begin{equation}\label{iia:eulervalue}
                      q_0 Eu=0,\qquad \pi Eu=-\tfrac n2\pi u .
\end{equation}
If $\pi\ne0$, the image of $E+n/2$ lies in the proper subspace
$\ker\pi$ of $U_*$. Since $U_*$ is finite dimensional, there is
a nonzero $u=f(\lambda)$ with $Eu=-nu/2$. We use only $u\ne0$
in $M$, allowing $\pi u=0$.

\emph{The support of $u$.} Let $\mathcal I_j$ be the reduced ideal of
the union $\mathcal N_j$ of nilpotent $A$-orbits in $\mathfrak a$ of
dimension at most $j$, with $\mathcal N_{-1}=\varnothing$. Take the
largest dimension $\kappa$ of an orbit meeting the support of
$k[\mathfrak d]u$. Off $\mathcal N_{\kappa-1}$ the restriction $I$
of $\mathcal I_\kappa$ cuts out smooth $D^\circ$-orbits. Indeed the
tangent space at $x$ is $[\mathfrak a,x]\cap\mathfrak d=[\mathfrak d,x]$
by an invariant complement, and the orbit already has this dimension.

On this open set take the least $r\ge0$ with $I^{r+1}u=0$ and a closed
point $x$ with $(I^ru)_x\ne0$. Such an $r$ exists by noetherianity,
and $\mathcal I_\kappa^{r+1}u$ is supported in $\mathcal N_{\kappa-1}$.
Hence $\mathcal I_{\kappa-1}^a\mathcal I_\kappa^{r+1}$ kills $u$
for some $a$. Multiplying this ideal by the tuple $(\lambda_i)_i$
gives an $A$-stable submodule of the kernel, hence a submodule
of $RL$. Equation~\eqref{iia:first} extends from
$L$ to $RL$ by the product rule, since each original row kills $f$.
Localizing at $x$ gives
\[
                p\,b_u=-(\nabla p)u \qquad(p\in I^{r+1}).
\]

\emph{The normal differential.} Take a triple $(x,h_x,x_-)$ in
$\mathfrak d$, including the zero triple. Choose a regular $c$ near
$x$ with $c(x)=-x_-/2$ such that
$Y=X_0-({\rm ad}\,X_0)^2c$ vanishes along the orbit. Indeed the
square has constant rank there, so one can solve on the orbit with
the prescribed value and lift locally. By invariance of the form
and \eqref{iia:first}, $(Y,b_u)=Eu$. In orthonormal coordinates
apply the preceding formula to $pY_i\in I^{r+1}$ and sum the
$i$-th components. This gives
\[
           \big(\operatorname{div}(pY)-\tfrac n2 p\big)u=0
                                      \qquad(p\in I^r).
\]
Since $Y$ vanishes on the orbit, $p\mapsto\operatorname{div}(pY)$ is
linear over the orbit on $I^r/I^{r+1}$. On the normal space
$\mathrm{Nor}_x=\mathfrak d/[\mathfrak d,x]$ the differential of $Y$
is $1-{\rm ad}(h_x)/2$, since only the outer argument of the double
bracket contributes. The lowest lines of the adjoint strings of
lengths $l_i+1$ give eigenvalues $1+l_i/2$. Their sum is
$\operatorname{div}Y(x)=(n+\dim\mathrm{Nor}_x)/2>n/2$.
On $I/I^2$ the derivation induced by $Y$ acts at $x$ by the
transpose of the normal differential. Thus on the fiber of
$I^r/I^{r+1}$ the eigenvalues of
$\mathcal V(p)=\operatorname{div}(pY)-np/2$ are
\[
        \tfrac12\dim\mathrm{Nor}_x+
                    \sum_{a=1}^r(1+l_{i_a}/2)>0 ,
\]
including the empty sum for $r=0$. Hence $\mathcal V$ is invertible on
the stalk at $x$ of this locally free module. Since $I^{r+1}u=0$,
the map $[p]\mapsto pu$ is defined there and kills the image
of $\mathcal V$. This contradicts $(I^ru)_x\ne0$.
\end{proof}
\space
\section{Residues along a moving leg}\label{iia:variation}

This section proves Proposition~\ref{iia:var}, using a local
statement at the bad places (Lemma~\ref{iia:correction}) that is proved
in \S\ref{iia:marks}. The argument is a residue theorem on the
punctured curve. We add a moving leg carrying the adjoint
representation and use the determinant class \eqref{iia:cup} of this
leg. For a stationary class $f$ the leading pair $(-h_*f/2,f)$ lifts to
a global class $w$ with a moving leg (\S\ref{iia:residue}), and also to
local classes $w_v$ at the punctures $v$. Each difference $w_v-w|_v$ has
a residue $\lambda_v(w_v-w|_v)$, and the residues of a global class sum
to zero \eqref{iia:residues}. The variation of the column is obtained from
\[
                     b'=\sum_v\lambda_v(w_v-w|_v)
\]
by means of the trace forms (\S\ref{iia:reductionlocal}). When a
polynomial row is applied, the global term drops out; at a good place
where the row is realized, the residue is its derivative, computed from
the collision of two legs (\S\ref{iia:crossing}); and at a bad place
the residue vanishes for the corrected local lift of
Lemma~\ref{iia:correction}. The same argument with the second
difference $(F_d-1)^2$ of the moving return gives
$({\rm ad}\,X_0)^2b=0$. We need one corrected class at each puncture,
with the same correction for all equations; this is why compact
objects are used at the bad places.

Throughout, $X$ denotes the curve and $X_0$ the Lie coordinate of
\eqref{iia:matrixformula}. Recall that a slot is a leg together with
its coefficient (\S\ref{iia:entries}) and that the return at a place is
the partial Frobenius that moves the legs placed there once around
their orbit (\S\ref{iia:exc}). The fiber complex
\eqref{iia:fib} of \S\ref{iia:fibre} is the fiber of an arrow between
cohomology complexes of shtukas: the stationary complex $A_W$ and
complexes $K_U$ with a moving adjoint leg. By the \emph{pre-fiber
groups} we mean the finite cohomology groups of these complexes, with
all the coefficients added below, together with the geometric stalks
of the moving cohomology sheaves that compute them; these stalks may
contain the moving adjoint coefficient. Each carries its usual scalar
action of the Hecke and excursion operators, as opposed to the actions
on the fiber, which are built from comparison homotopies.

\subsection{A degree bound on the open orbit}\label{iia:leading}

\emph{The extreme line.} Write $(e_*,h_*,f_*)$ for the
$\SL_2$-triple of the frame. Let $r=\dim\mathfrak a_{>0}$ and
$l=\sum_{i>0}i\dim\mathfrak a_i$, put $\Pi=\End(\bigwedge^r\mathfrak a)$,
and set
\[
           p(x)=[u^l]\bigwedge^r\exp(u\,{\rm ad}\,x),\qquad
           \chi=(\det\mathfrak a_{>0})^2 ,
\]
where $[u^l]$ denotes the coefficient of $u^l$. For $x$ of weight two,
$p(x)$ lies in the extreme line $\Pi_{2l}$, of character $\chi$ under
$M_m=Z_A(m)$. The extreme weight spaces of the exterior power have
weights $\pm l$ and dimension one, so $p(e_*)\ne0$, by the string
through the bottom. On $V_1$ this polynomial is proportional to the
product in \eqref{iia:disc} with the outer exponents omitted: both have
character $\chi$ and are nonzero on the dense $Z_H(\sigma)^\circ$-orbit. Use
$p(e_*)$ as a basis of this $D$-fixed line. For the zero triple use the
identity.

\emph{The selected limit.} Reserve a split place $o'$ distinct from
$o$. At length $t$ add the coefficient $\Pi^{\otimes t}$ at $o'$ and
$2lt$ to the original degree; pass to the next length by a last
insertion of $p(e)$. On the pre-fiber groups, including the geometric
stalks used for the moving system, project onto the generalized
eigenspace on which the complete return at $o'$ of the whole added
coefficient $\Pi^{\otimes t}$ has absolute weight $2lt$. This projector
exists on the finite completed modules, by factorization into coprime
residual parts. The new factor has return $q_{o'}^l$, by \eqref{iia:cup}.

\begin{lemma}\label{iia:lowerdegree}
On every factor of a simultaneous parameter with the full value $s_o$
at $o$, the selected limit computes restriction to the open orbit with
the indicated correction of degrees. For every representation $V$ of
the adjoint group it satisfies
\[
              (\mathscr P_\nu^{c-a}\otimes V_a)^D=0
                                      \qquad(c<a).
\]
Here the frame and $D$ are those of the factor in question.
\end{lemma}

\begin{proof}
\emph{Restriction to the open orbit.} Proposition~\ref{iia:matrix}
applies to any such factor. Indeed the residual character on any
finite set of coefficients is realized on their reduction at $o$, by
Nakayama's lemma. The matrix coefficients of the finitely many words in
the Gram argument are continuous in fixed degrees by finite lisse spans,
also with a variable last argument, so Lemma~\ref{iia:weil} applies.
The absolute grading is conjugate to the one at $o$ even if the
Langlands parameter is different. On the first frame the transition
multiplies by the value on the extreme line. Any class on the open set
in the required degree lifts after clearing a power of that line, by
homogeneity and exactness of $Z_H(\sigma)$-invariants, and vanishing there means
eventual vanishing. On the open set the weight selection at $o'$ is
exactly the extreme line, by \eqref{iia:matrixformula}, so the
projection does not change the required numerator there.

\emph{The vanishing.} Put the whole representation $V$ at a third split
place $x$ and project also to weight $a$ of its own complete return.
On the reduction at $o$, the product rotating both positions through a
common degree $d$ is the total Frobenius of that degree, and its
eigenvalues have modulus $q^{d(a+2lt)/2}$. The compact bound on finite
cuts in degree $c+2lt$ gives at most $q^{d(c+2lt)/2}$, as in
\S\ref{iia:forcing}. The images of the cuts exhaust the reduction, and
the two commuting selections preserve this bound. For $c<a$ Nakayama's
lemma gives zero already at this length. Fusing tensor products of
representations before this calculation gives the assertion for their
summands.
\end{proof}

Power torsion commutes with this limit, by finite generation of the
ideals. It consists of actual classes at finite length, since
completion is flat and is the identity on the power torsion of the
original finite modules. Thus finitely many equalities between selected
leading values in the power torsion can always be imposed on actual
representatives by increasing the length.

\subsection{Realizing polynomial rows at one place}\label{iia:oneplace}

\emph{Faces.} By Corollary~\ref{iia:generic} choose a split place $y$
away from $o$ and $o'$ with $g=\sigma(\Fr_y)$ semisimple in $A$. Put
$d_y=\deg y$ and $K_g=Z_A(g)$, and write $D_{\rm im}$ for the image of
$D$ in $A$. Then $D_{\rm im}\subset K_g\subset M_m$, by the absolute
grading at $y$. For a finite system of polynomial rows use the faces
$E$ of weight zero of its ambient representations. This keeps all
stationary $\mathfrak d$-inputs, the outputs on those inputs and the
derivatives along $\mathfrak d$. For a single sufficiently large integer $n$
we realize all
\begin{equation}\label{iia:faces}
          E\otimes\chi^{-n}=W_i,\qquad i=-2ln,
\end{equation}
as \emph{lowest} faces of representations $W$ at $y$. Indeed make $m$
dominant. The weight of $\det\mathfrak a_{>0}$ is $2\rho_A-2\rho_{M_m}$,
which is strictly positive on the omitted simple coroots. The shifted
lowest weights of the Levi subgroup become antidominant, and in the
corresponding irreducible representations the root operators of weight
zero give precisely the faces of the Levi subgroup. For $m=0$ no shift
is needed. In particular the unit source uses one fixed line.

\emph{Rows as Taylor expansions.} Each required row $T$ on $\Lie K_g$
gives a $K_g$-equivariant matrix between these faces, since the two
shifts cancel; extend it by zero on the other weights. To any
prescribed order, it is the Taylor expansion at $g\exp(d_yX_1)$,
$X_1\in\Lie K_g$, of an $A$-equivariant regular matrix on $A$. Indeed the
closed smooth orbit of $g$ has translated tangent space
$(1-\Ad g)\mathfrak a$, complementary to $\Lie K_g$. Extend each
homogeneous normal correction by translation to the orbit, then lift it
in the corresponding power of its ideal, by the formula for conormal
powers, affineness and reductive exactness. Matrix coefficients and
intertwiners realize this regular matrix by creation, one complete
return at $y$ and contraction, merging all copies of its argument into
a tensor product. We take the chosen component of $L$ at every split
place.

\emph{Fixing the precision.} Include first the scalar rows at $y$ given
by the $(c+1)$-st powers of generators of the ideal of its character,
if the $c$-th power kills the input. Their differentials kill that
input. Thus any solution of the differentiated system is killed by a
fixed power of $\mathfrak m_o$, by the finiteness on the torus of
\S\ref{iia:nondiv}. On $\mathfrak d$ the remainders and their
derivatives are covariants in fixed finite-dimensional representations.
Such covariants are finite graded modules over $k[\mathfrak d]^D$, by
finite generation applied to a square-zero extension by the
representation. All sufficiently high terms therefore vanish on this
power torsion. This fixes a sufficient precision \emph{before}
solving. The power rows themselves are realized exactly by excursion
operators.

\subsection{The fiber complex}\label{iia:fibre}

\emph{Definition.} Remove the bad places and the orbits of all fixed
positions, including two spare positions for projections, and write
$U_0$ for the resulting affine geometric curve. Fix a positive degree
$d$ fixing all punctures and all components of $L$. At a fixed length
shift degrees by $i+2lt$. Let $A_W$ be the stationary complex and
$\widetilde A_W$ its version with a moving adjoint leg, and put
$K_U=R\Gamma(U,\widetilde A_W)$, where $U$ is $U_0$ or a punctured
strict trait. Let
\begin{equation}\label{iia:fib}
 \mathcal G_U={\rm fib}\big(K_U\oplus A_W\xrightarrow{{\rm br}-{\rm cup}}K_U[2](1)\big),
                     \qquad R_U=H^0\mathcal G_U .
\end{equation}
Here the arrow ${\rm cup}$ uses the constant section and \eqref{iia:cup} as the
first moving step, and the arrow ${\rm br}$ the same first step followed by the
bracket with the old moving adjoint. The stationary input in this
formula is taken only once. Denote by $F_d$ the moving partial return
of degree $d$, acting as the identity on $A_W$.

\emph{Cyclic restriction at the bad places.} At a bad place we use a
cyclic restriction of inertia, which detects the obstruction in first
cohomology and computes the required residues on the projected
constant coefficient; it does not replace the inertia complex itself.
In a complement to wild inertia choose $u$ generating the pro-$\ell$
factor and a geometric Frobenius element $\Fr_v$ normalizing it, with
$\Fr_v^{-1}u\Fr_v=u^{q_v}$; the theorem of Schur and Zassenhaus in
finite quotients and compactness give the complement and a wild
conjugation correcting Frobenius. Use
\begin{equation}\label{iia:cyclic}
        [V\xrightarrow{u-1}V],\qquad
        \left(\Fr_v,\ \Fr_v
                           \sum_{a=0}^{q_v-1}u^a\right)
\end{equation}
and the actual relation homotopy, including the Tate twist on the
target of \eqref{iia:fib}; this is the evaluation of a cocycle at
$u^{q_v}$. The pair in \eqref{iia:cyclic} is a map of complexes, since
\[
  (u-1)\Fr_v=\Fr_v(u^{q_v}-1)
      =\Fr_v\Bigl(\sum_{a=0}^{q_v-1}u^a\Bigr)(u-1).
\]
Iterate for $d$, and use a deeper generator if needed.

Restriction to the cyclic group generated by $u$ detects $H^1$ on the
finite lisse coefficients in question. Indeed, let $I'$ be the kernel
of the map from inertia to its pro-$\ell$ tame quotient; it has
pro-order prime to $\ell$, so taking $I'$-invariants is exact on these
coefficients, first modulo powers of the lattice. With the chosen
complement, $H^1(I,V)=H^1(\Z_\ell,V^{I'})$. The averaging projection
onto $V^{I'}$ is equivariant for the complement, so the restriction
map $H^1(I,V)\to H^1(\Z_\ell,V)$ is injective, and evaluation on $u$
identifies $H^1(\Z_\ell,V)$ with the cokernel of $u-1$. A further
restriction of finite index, to a deeper generator, remains injective
in characteristic zero, by transfer. The full inertia complex and the
cyclic complex are not equivalent: a nontrivial tame character of
finite order prime to $\ell$ is trivial on the pro-$\ell$ factor, so
it is invariant under $u$ but has no inertia invariants. Only the
detection of the obstruction and the residues on the projected
constant coefficient are used below.

\emph{The two kinds of maps.} A stationary operation and $F_d$ each act
on \eqref{iia:fib}, using the disjoint identification of the ordered
diagrams of lines. Specifically, the first Chern map may be taken from
Kummer triangles. An isomorphism of lines gives its comparison
homotopy, compatibly with composition and with addition under tensor
product. Rotating a stationary first step leaves the moving lattices
unchanged off its orbit. Rotating the moving step gives the Frobenius
pullback of its line, with the displayed twist. Restoring the order by
fusion gives the squares on ${\rm br}$ and ${\rm cup}$. These
constructions restrict to the traits and to \eqref{iia:cyclic}.

Explicitly, write the arrow in \eqref{iia:fib} as
$\delta={\rm br}-{\rm cup}:C'\to C''$, with $C'=K_U\oplus A_W$ and
$C''=K_U[2](1)$, and model its fiber by pairs $(c',c'')$ with
$c'\in C'$ and $c''\in C''[-1]$, with differential
$d(c',c'')=(dc',\delta c'-dc'')$. Maps $T'$, $T''$ of the two terms and
a homotopy $\kappa$ with $d\kappa+\kappa d=\delta T'-T''\delta$ induce
the map
\[
        (c',c'')\longmapsto(T'c',\ T''c''+\kappa c')
\]
of fibers, and its $r$-th power has off-diagonal entry
$\sum_{j=0}^{r-1}T''^{\,r-1-j}\kappa\,T'^{\,j}$. Even for $\delta=0$ the
two diagonal maps $T'$, $T''$ do not determine this entry. In
particular the second
difference always means $(F_d-1)^2$ on the \emph{fiber}, and its first
comparison homotopy contributes to this square. This is why the actual
isomorphisms of determinant lines are used, and not only their effect
on cohomology. On an active disc at a bad place,
Proposition~\ref{iia:enhanceddisc} identifies this whole diagram,
after restriction to the cyclic cochains of \eqref{iia:cyclic}, with
its local counterpart, including the comparison homotopies.

\emph{Finiteness over $R_o$.} For scalar extension use the level
correspondences at $o$. On a common finite refinement of the levels the
changes of trivialization, pullbacks and traces preserve both arrows
and their identifications of lines, since the moving leg avoids $o$.
Thus they act on the diagram and satisfy the Hecke relations there. The
complexes use the same compact cuts and central lattices as before. Their
cohomology in each required degree is finite over the spherical Hecke
algebra $R_o$. Indeed, resolve a moving cohomology sheaf by $R_o$
tensored with finite geometric lisse spans of generators; the
successive kernels are still finite over $R_o$ by Noetherianity.
Descending in cohomological degree gives finiteness, by cohomological
dimension one and finiteness in finite rank. Apply the exact sequences
of \eqref{iia:fib}. We may now complete at $o$.

\emph{Selection of the simultaneous parameter.} At a fixed length
write the exact sequence of \eqref{iia:fib} as
\begin{equation}\label{iia:ends}
 0\longrightarrow Q_U\longrightarrow R_U\longrightarrow P_U
        \longrightarrow0,\quad
 \begin{aligned}
 P_U&=\ker(H^0K_U\oplus H^0A_W\to H^2K_U(1)),\\
 Q_U&=\operatorname{coker}(H^{-1}K_U\oplus H^{-1}A_W\to H^1K_U(1)).
 \end{aligned}
\end{equation}
We call $P_U$ the right end and $Q_U$ the left end. Use excursion
operators at a spare position on the terms $A_W$, $K_U$ and
$K_U[2](1)$ of the arrow in \eqref{iia:fib}. Geometric paths in
the spectator variables still act after the moving integration. To see
this, note that on the full product the cohomology sheaves are
ind-lisse and the finite spans factor through the product of the
geometric groups, by the independent actions of \S\ref{iia:exc}. An
irreducible finite representation of a product is an external tensor
product, by the commuting matrix algebra theorem. Induction on length
and truncation put the complexes in the stable category generated by
such products and filtered unions. External product is fully faithful
on the generating mapping complexes, by the K\"unneth formula applied
to the internal Homs. Moving cohomology, inertia cochains, cyclic
restriction and the maps between them act, on a product, on its moving
factor alone. Extending by exactness and filtered unions gives the
asserted geometric transport, also on the relative arrows. Only the
finite range meeting the two columns of the curve filtration and the
adjacent degrees of the fiber is needed here.

A fixed rotation uses the relative partial Frobenius over the other
variables, including their diagonals by convolution. It therefore
intertwines geometric transport on these terms of the arrow. For the last
insertion at $o'$ the paths can avoid its finite orbit. Rotations at
disjoint fixed positions commute, by the ordered correspondences. Thus
the selectors built from excursion operators commute there with the
rows, with $F_d$, with restriction, with ${\rm cup}$, ${\rm br}$ and
with the passage to the next length, using the indicated scaling of the
whole return at $o'$. On any finite list of groups choose one linear
combination of words that separates the desired simultaneous parameter
on their columns. Its residual projector exists, since the product of
the annihilators on the columns annihilates their extension. It is
independent of the choice: repeat at the second spare position, and
note that commuting idempotents which agree on the graded pieces are
equal, since their products with the opposite complements are nilpotent
idempotents. The same argument on adjacent lengths gives compatible
projectors.

For the resulting projector $\pi_t$ on the ends, including the selection
of the length, we use only
\begin{equation}\label{iia:extension}
             R_U^\natural=(R_U\times_{P_U}\pi_t P_U)/(1-\pi_t)Q_U ,
\end{equation}
the pullback of the exact sequence \eqref{iia:ends} along
$\pi_tP_U\subset P_U$ followed by its pushout along
$Q_U\to Q_U/(1-\pi_t)Q_U$. Each individual map of exact sequences
descends. This construction uses $\pi_t$ only on $P_U$ and $Q_U$. We take limits on the
ends; global computations in the middle will be made at a common finite
length.

\subsection{Global lifts and residues}\label{iia:residue}

\emph{The columns.} In the selected limit the moving sheaf in degree
$j$ has fiber
\begin{equation}\label{iia:columns}
 \mathcal F_W^j=\bigoplus_{a\ge i,\ a'}
       \big(\mathscr P_\nu^{j+i-a-a'}\otimes W_a\otimes\mathfrak a_{a'}\big)^D,
                       \qquad j+i-a-a'\ge0 ,
\end{equation}
by Lemma~\ref{iia:lowerdegree} and \eqref{iia:matrixformula}. The
geometric Weil action on the last factor is $\Ad\tau$, and an element $w'$
of the Weil group acts on it by $\Ad\sigma$ times
$\exp((\deg w'){\rm ad}\,X_0)$. These descriptions compute both columns of the curve filtration
\[
 0\longrightarrow H^1(U,\mathcal F_W^{j-1})\longrightarrow H^jK_U
                   \longrightarrow H^0(U,\mathcal F_W^j)\longrightarrow0 .
\]
Indeed filtered unions and the exact scalar changes commute with
cohomology on finite geometric spans, by the resolution above. On the
limit the geometric types are those of the single finite adjoint
coefficient. Thus one may take their cohomology, then tensor with the
multiplicity modules and take invariants.

\emph{The bracket and the projection to $V_W$.} The bracket
${\rm br}:\mathcal F_W^{-1}\to \mathcal F_W^1(1)$ is split injective on these columns.
Every contributing source weight is negative: in degree $-1$ the
inequality $-1+i-a-a'\ge0$ of \eqref{iia:columns}, with $a\ge i$,
forces $a'<0$, and raising is injective on the corresponding
$\SL_2$-strings. The image contains everything of moving weight one in
degree $1$, since there $a=i$ and the coefficient degree is zero, and
this position is reached from weight $-1$. Use the inverse on the corresponding string positions and
zero elsewhere. The complementary system has moving weights at most
zero before twisting. The projection in degree zero to
\[
                   V_W=(\mathscr P_\nu^0\otimes W_i
                                         \otimes\mathfrak d)^D
\]
kills the image from degree $-2$ and has constant geometric
coefficient. We use the orthogonal projection for the form computed in
\S\ref{iia:crossing}. It intertwines the Weil actions, since $\mathfrak d$
centralizes $\sigma$ and the triple.

\emph{Leading values determine the right end.} In particular the map
from $P_U^\infty=\varinjlim \pi_tP_U$ to the two leading values in
$H^0(U,\mathcal F_W^0)\oplus H^0A_W$ is injective; its kernel is the kernel of
${\rm br}$ on the first cohomology column. This holds even
\emph{before} $\nu$ is selected, with only $s_o$ and, as denominator,
the complete return at $o'$ of the whole added coefficient
$\Pi^{\otimes t}$. Indeed every character on the curve columns already
occurs on a finite pre-fiber group, since those columns are
subquotients of the cohomology of the corresponding lisse systems with
their usual scalar actions; and each element at finite length has
only finitely many components. Apply the same computation to each,
using Lemma~\ref{iia:lowerdegree}, and advance to a common length. This
will allow us to apply \eqref{iia:extension} to a local lift once its
leading values are known.

\emph{The global lift.} For a stationary input $f$ (possibly a column)
put
\[
                      (a_0,f)=(-h_* f/2,f).
\]
These values are geometrically constant, fixed by $F_d$, and satisfy
${\rm br}\,a_0=e_*f$. Suppose there are local lifts at every puncture.
Lift $a_0$ arbitrarily to a class $\tilde a_0\in H^0 K_{U_0}$. The obstruction to a global
lift of ${\rm cup}\,f-{\rm br}\,\tilde a_0$ in the right end of \eqref{iia:ends}
is
\begin{equation}\label{iia:obstruction}
 [{\rm cup}\,f-{\rm br}\,\tilde a_0]\in\operatorname{coker}\big(H^1(U_0,\mathcal F_W^{-1})\xrightarrow{{\rm br}}
                                      H^1(U_0,\mathcal F_W^1)(1)\big).
\end{equation}
It is independent of the choice and fixed by $F_d$. It restricts to
zero locally, also if cyclic lifts are used, by the splitting and the
detection in \eqref{iia:cyclic}. On the complementary system the kernel
of restriction is the image of compactly supported $H^1$, by
localization. Its weights are at most one before the twist, by
\cite[Theorem 3.3.1]{iiaWII}, hence at most $-1$ after the twist.
For this and the later separations, the commuting exponential does not
change the residual roots. More explicitly, on the cohomology with
finite coefficients take the characteristic polynomial with
$\exp(d\,{\rm ad}\,X_0)$ included. Its coefficients are invariant
series over the completed base of $\mathfrak d$, finite over $S_o$ by
the calculation on the torus, with the indicated roots modulo the
positive ideal. Multiplication on a finite module of coefficients
gives a monic annihilator over $S_o$ with only these residual roots
(lift generators adapted to the residual generalized eigenspaces and
apply the determinant trick). Products work on extensions, and the same
annihilators work on subquotients. So the fixed obstruction vanishes.
This gives a unique point of $P_{U_0}^\infty$ with our leading pair.

\emph{Residues.} On $Q_U^\infty=\varinjlim \pi_t Q_U$ one has
$H^1K_U(1)/{\rm br}\,H^{-1}K_U$, since $H^{-1}A_W$ disappears by the
lowest face. Project to the residual eigenvalue one of the return.
Neither $H^0(U,\mathcal F_W^1)(1)$ nor $H^0(U,\mathcal F_W^{-1})$ has this eigenvalue.
For geometric invariants evaluate at a good point. Locally use
\cite[Theorem 1.8.4]{iiaWII} on the pure pieces of the coefficient, as
in Lemma~\ref{iia:weil}. Even $u$-fixed vectors are killed by the
monodromy logarithm after passing to a power, so their weights are at
most the original ones. Henselian separation as above leaves the first
column $H^1(U,\mathcal F_W^0)(1)$ modulo the image from $H^1(U,\mathcal F_W^{-2})$.
Project to $V_W$, and at a puncture take the oriented residue; in the
cyclic version the residue of a cocycle is its value at $u$ divided by
$t_\ell(u)$. This gives maps
\begin{equation}\label{iia:residues}
 \lambda_v:Q_v^\infty\to V_W,\qquad
       \sum_v\lambda_v(\gamma|_v)=0\quad(\gamma\in Q_{U_0}^\infty).
\end{equation}
The sum runs over the geometric punctures; the relation is the
localization sequence with trace for the constant system $k(1)$
tensored with $V_W$. The projected system is geometrically constant,
so the norm sum $\sum_{a}u^a$ in the second component of
\eqref{iia:cyclic} acts on its coinvariants by $q_v$, which cancels the
twist. Thus $F_d$ acts on the target by
$\exp(d\,{\rm ad}\,X_0)$, and stationary rows act by their matrices.
Only differences with zero leading pair have received a residue.

\subsection{Residues at the good points}\label{iia:crossing}

\emph{The collision operator.} Consider a moving leg with coefficient
$V$ and a fixed one with coefficient $W'$. Compare the determinant cup
of the moving step before and after the other one, by the specified
identification off their diagonal. On the common fused complex $K$
the difference, supported on the divisor $j$, lies in
\[
 \Hom(j^*K,j^!K[2](1))=\End(j^*K)=\End_H(V\otimes W').
\]
This calculation is made on the equivariant local model in a geometric
split frame. The first equality is base Gysin, by universal local
acyclicity, and the fused sheaf corresponds to $V\otimes W'$ by
\cite[Theorems 1.17 and 12.16]{VL}. For the second equality we use the
full geometric Satake equivalence on this fiber
\cite[Theorems 5.2.9 and 5.3.2]{piZh1}. On a splitting chart the
sheaf of endomorphisms of degree zero in question is constant in the chosen
coordinates, since the one-point model and its coefficients are
constant there, and by perversity no negative sheaf of morphisms
contributes in degree zero. Changes of frame give the usual
equivariance and the pinned transport. The class therefore takes values
in the displayed space with its descent action, and a global
endomorphism is determined by these values. The resulting operator is
natural and primitive in each coefficient. For a tensor product in the
moving coefficient, resolve the moving modification into two ordered
modifications. On the space of three positions the two crossings with
the fixed modification are supported on the two corresponding pairwise
diagonals. There is no further supported class on the locus where all
three positions coincide: by base Gysin in codimension two it would be
a map of degree $-2$ between Satake sheaves in the heart, hence zero.
Restrict to the diagonal on which the first two positions fuse; both
divisors restrict with multiplicity one to the collision divisor.
Multiplicativity of the determinant and transitivity of its
disjoint trivializations identify the supported difference with the
sum of the two supported differences, that is, with the sum of the
operators on the two slots. Universal local acyclicity permits the
restriction and the proper convolution. The same calculation in the
other coefficient gives primitivity there. Interchanges compose by middle extension on
the space of multiple positions, and the specified comparisons of lines
compose there. Applying the description of the Lie algebra by tensor
derivations successively to matrix coefficients in the two slots gives
a single invariant tensor ${\rm Cas}$ acting by ${\rm d}V\otimes{\rm d}W'$.

\emph{Computation of ${\rm Cas}$.} On the highest lines of dominant
coweights $\mu_1,\mu_2$ use the aligned torus family. At collision it
lies over the open orbit of $\mu_1+\mu_2$, with unique factorization up
to universal homeomorphism. Indeed the stabilizer of the aligned chain
is that of its end, by the inequalities on root valuations, and the
dimension is that of the irreducible convolution bound, by additivity
of lengths; any remaining closed subset over the top orbit would already
have that dimension. For a weight $\xi$ of the lattice put
$a_\xi=\langle\xi,\mu_1\rangle$ and $b_\xi=\langle\xi,\mu_2\rangle$.
Changing the initial lattice by $b_\xi[x_2]$ changes the relative
determinant at $x_1$ by $\mathcal O(b_\xi[x_2])_{x_1}^{\otimes a_\xi}$,
up to the common dual convention, where $x_1,x_2$ are the positions of
the two legs. Filtering by unit quotients shows this also for negative
steps. Thus the highest coefficient is $\pm\sum_\xi a_\xi b_\xi$. The
weights of the adjoint lattice kill the center and span all semisimple
directions. By invariance, ${\rm Cas}$ is the inverse of a form on
$\mathfrak a$ that is definite, up to a common sign, on real
cocharacters. It restricts to a nondegenerate form on $\mathfrak d$.
Indeed, put a maximal torus of the reductive centralizer into a maximal
torus of $H$; the restriction of the form to the rational cocharacters
of the first torus is nondegenerate, by definiteness. The radical of
the restricted form is an ideal of the reductive Lie algebra
$\mathfrak d$, and every nonzero ideal of a reductive Lie algebra meets
its Cartan subalgebra. The same argument applies to the adjoint trace
form. This collision form need not be the adjoint trace form:
its normalization may differ on the simple factors of $\mathfrak a$,
and we keep the two forms apart (\S\ref{iia:reductionlocal}). Coevaluation
and the Lie retraction in \eqref{iia:cup} now give the supported
difference for ${\rm cup}$,
\begin{equation}\label{iia:collisionmap}
                  x\longmapsto\sum_j e_j\otimes{\rm d}W'(e^j)x,
                       \qquad {\rm Cas}=\sum_j e_j\otimes e^j ,
\end{equation}
where $(e_j)$ is a basis of $\mathfrak a$ and $(e^j)$ the dual basis for
that form.
For ${\rm br}$ take the bracket of this with the old moving factor.
The class of the base divisor with this coefficient passes through
proper convolution and compactly supported direct image, by base change
and the projection formula, and hence through the cuts.

\emph{The residue of a local lift.} At every added good position take
the pair on a full strict trait. The two leading entries and all their
equations hold there at a large common length, by lissity and the power
torsion argument. Choose one lift through \eqref{iia:fib} there and
restrict it. The rotations on the terms of the arrow in
\eqref{iia:fib}, before its fiber is taken, extend over the full
trait by relative fusion, even at the denominator. At $o$ one uses the
spherical identity with spectators \cite[(12.15)--(12.16)]{VL} on the
entries only. These observations give selected right ends after
restriction. For any stationary equation $Tf=0$, the residue of the
image of this lift is, up to a common orientation, the projection of
\begin{equation}\label{iia:gooderror}
               {\rm def}_T({\rm cup})f-{\rm def}_T({\rm br})a_0 ,
\end{equation}
where ${\rm def}_T$ denotes the defect of commutation of $T$ with the
arrow. Indeed, take a primitive over the trait for the difference of
the two arrows. On the punctured trait apply $T$ to that primitive, and
add the two disjoint comparison homotopies with opposite signs.
Subtract the images under the arrows of primitives for the two zero
entries. The terms extending over the trait have zero boundary. Taking
their differentials leaves the supported differences in
\eqref{iia:gooderror}, with the same Gysin orientation as in
\eqref{iia:residues}. The bracket term projects to zero: writing
$\langle\ ,\ \rangle_{\rm Cas}$ for the invariant form on $\mathfrak a$
inverse to ${\rm Cas}$, for $d'\in\mathfrak d$ invariance gives
$\langle[e_j,h_*],d'\rangle_{\rm Cas}=\langle e_j,[h_*,d']\rangle_{\rm Cas}=0$,
since $h_*$ centralizes $\mathfrak d$; this is the projection used for
the residues.

\emph{Summation over the crossings.} To rotate the returning leg, move
it across the moving first step, rotate, and then restore the order
across the remaining legs only. Thus there is one crossing per
geometric position, of multiplicity one, with all other matrix entries
in their specified order. Transporting \eqref{iia:collisionmap} to the
output by \eqref{iia:matrixformula} gives, for a direction
$X_1\in\mathfrak d$, the left perturbation
\[
          \sum_{j=0}^{d_y-1}\exp(j\,{\rm ad}\,X_0)X_1 .
\]
To compare with the coordinate derivative put $\beta(t)=(e^t-1)/t$.
Then
\[
  \sum_{j=0}^{d_y-1}\exp(j\,{\rm ad}\,X_0)
       =d_y \beta(d_y\,{\rm ad}\,X_0)\beta({\rm ad}\,X_0)^{-1}.
\]
The first factor $d_y\beta(d_y\,{\rm ad}\,X_0)$ is the left logarithmic
perturbation
\[
  (\partial\exp(d_y X_0))\exp(-d_y X_0)
\]
under variation of $X_0$; here $g$ fixes the varying directions. Thus the covector
obtained by summing the crossings is the usual derivative precomposed
with $\beta({\rm ad}\,X_0)^{-1}$, the same change for every row. In
particular the power rows have zero derivative on the prescribed
inputs.

\emph{The second difference.} For the equation of the second difference apply $F_d-1$ on
the unit input. In the moving rotation each crossing now acts on the
whole stationary coefficient at that position, with the scaling of the
moving determinant. The bracket term still vanishes on projection. At
$y$ and $o'$ the coefficients on the open set are the fixed lines of
\eqref{iia:faces} and $p(e_*)^{\otimes t}$. Every transported direction
stays in $\mathfrak d$, so the infinitesimal action on either line is
zero. The first difference therefore has zero projected residue here,
and applying $F_d-1$ again preserves this zero, by
\eqref{iia:residues}.

\subsection{Reduction to the bad places}\label{iia:reductionlocal}

\begin{lemma}[Correction at the bad places]\label{iia:correction}
On the projective test objects specified in \S\ref{iia:marks}, at each
bad place there is a cyclic lift $w_v$ of $(-h_*f/2,f)$ in
\eqref{iia:extension}, at sufficiently large common lengths, with
\begin{equation}\label{iia:vanish}
       \lambda_v(Tw_v)=0,\qquad \lambda_v((F_d-1)^2w_v)=0 .
\end{equation}
The second assertion is required only on the unit input. The residues
are taken after passage to the limit on the left end.
\end{lemma}

We deduce Proposition~\ref{iia:var} from this lemma, which is proved
in \S\ref{iia:balance}. Take as stationary input the single column
$a=((f_i)_i,(v_j)_j)$, with the old vector slots in $\mathfrak a$.
Include the rows of \eqref{iia:second} with the prescribed scalar
rows. Use one shift in \eqref{iia:faces} and take the direct sum of
the corresponding representations at $y$. At each bad place the
construction of \S\ref{iia:balance} contracts the same local class
with the entire column, so projection onto a summand gives the lift
for that summand. All the rows annihilate $a$ before variation.

\emph{The variation $b'$.} By \eqref{iia:obstruction} the global right
end exists. Every row kills it, and $F_d$ fixes it, by injectivity on
leading pairs. Choose its representative at a common length at which
these finitely many equalities, and agreement with all local right
ends, hold. At the good punctures the right ends from the full traits
are compatible with the last insertion, so their primitives can be
chosen anew at that length; at the bad places compatibility is
verified in \S\ref{iia:marks}. Lift the global right end arbitrarily to
$w$ in \eqref{iia:extension} and form
\[
                     b'=\sum_v\lambda_v(w_v-w|_v).
\]
Each difference lies in the selected left end. For each row the
contribution of the global lift sums to zero, by \eqref{iia:residues}.
Thus the stationary images of $b'$ are the calculated derivatives.
Projection onto each scalar summand is a constant direct sum
projection on the whole diagram. On this summand the input at $y$
is the fixed line of \eqref{iia:faces}, so the second difference
vanishes by \S\ref{iia:crossing} and \eqref{iia:vanish}. No such
vanishing is required on a vector summand.

\emph{The variation of the column.} The power rows bound $b'$ in advance, as in
\S\ref{iia:oneplace}. Let $\langle\ ,\ \rangle_{\rm Cas}$ be the form on
$\mathfrak d$ inverse to the projection of the tensor ${\rm Cas}$ of
\eqref{iia:collisionmap}, and $(\ ,\ )$ the adjoint trace form. Convert
the extra slot to a covector by $\langle\ ,\ \rangle_{\rm Cas}$,
precompose it with $\beta({\rm ad}\,X_0)$, and convert back by
$(\ ,\ )$. Let $\varepsilon=\pm1$ be the common orientation of the
residues in \eqref{iia:gooderror} and \eqref{iia:residues}, and define
$\dot a$ as $-\varepsilon$ times the result of these conversions applied
to $b'$. Then $T(X_0)\dot a=-(\nabla T)(X_0)a$ for every row, with the
same sign for the entire column. By the invariance of both
forms, these conversions intertwine ${\rm ad}\,X_0$ with its
contragredient. On the bounded power torsion ${\rm ad}\,X_0$ is
nilpotent, by the Cayley--Hamilton theorem, and
\[
      \bigl(\exp(d\,{\rm ad}\,X_0)-1\bigr)^2
        =d^2({\rm ad}\,X_0)^2\,\beta(d\,{\rm ad}\,X_0)^2
\]
with $\beta(d\,{\rm ad}\,X_0)$ invertible. Thus the scalar components
$b_i$ of the variation satisfy both equations in \eqref{iia:first}.
Project the old vector slots of $\dot a$ to $\mathfrak d$, giving
$B_j$. In \eqref{iia:second} the old vector enters only through
$q_0 v_j$, and the derivative of $2X_0$ projects to twice the
inverse form. This gives (ii) with the same $b_i$, including (iii)
when $\lambda_j=0$. The resulting invariant tensors involve only
the types defining $M$, and we may reapply the projectors to its
chosen summands as in \S\ref{iia:balance}.
\space
\section{The correction at the bad places}\label{iia:marks}

This section proves Lemma~\ref{iia:correction}: at each bad place there
is a local lift of the leading pair $(-h_*f/2,f)$ whose residues vanish.
Two features of the local parameter make this harder than at a good
place. The inertia logarithm at $v$ may be nonzero, and Frobenius may
keep a unipotent part after the monodromy grading has been split off.
We therefore work with the endomorphism algebra of a projective cover
at $v$ and apply the contraction identity of Part~II
(Corollary~\ref{pi:contraction}) while both variables are still free
(\S\ref{iia:actualpair}). The return calculation is then done on the
geometric fiber itself (\S\ref{iia:difference}), and the result is
paired with the global input (\S\ref{iia:balance}). The comparisons
between local and global operations that this requires are proved in
\S\ref{iia:geometric} from the cited results on local and global
shtukas and their realization. On one active disc the comparison
respects the whole diagram defining the moving fiber, including its
homotopies and the tame relation (Proposition~\ref{iia:enhanceddisc}).

\subsection{Projective covers at the bad places}\label{iia:choice}

\emph{An irreducible local constituent.} Allow the level to vary at the
bad places, adding one good place if necessary. In the chosen
generalized eigenspace, in its cuspidal or its residual part, whichever
is nonzero, take an irreducible smooth subrepresentation of the product
of the groups $G(F_v)$ over the bad places $v$. It exists: compact
averages on the Hilbert closure still have the same finite images, by
Proposition~\ref{iia:point}. Among the closed invariant subspaces
meeting one such image, choose one that minimizes the positive
dimension of the intersection, and take the subspace it generates.
Orthogonal splitting proves irreducibility, and averaging a dense
smooth submodule recovers every finite space of fixed vectors. The
irreducible representation is a tensor product over the bad places.
Indeed, at a detecting product level its space of fixed vectors is
irreducible under the product of the local Hecke algebras, so by
Burnside's theorem their images $A_v$, which commute with each other,
generate a full matrix algebra. If $J_v$ is the radical of $A_v$, then
$J_v\prod_{w\ne v}A_w$ is a nilpotent two-sided ideal of this matrix
algebra, hence zero, so $J_v=0$; and the center of $A_v$ commutes with
the whole matrix algebra, hence is scalar. Thus each $A_v$ is simple,
the tensor product of the $A_v$ is simple, and its surjection onto the
full matrix algebra is an isomorphism. This gives the tensor
decomposition.

\emph{The projective cover.} At each bad place take the projective
cover $P$ of the resulting irreducible local representation at its
semisimple parameter \eqref{iia:local}. It is a direct summand, cut out
by an idempotent, of a finite sum of completed compact inductions from
deep levels. Indeed take a level detecting the irreducible
representation and lift its quotient to the cover. Nakayama's lemma
makes the lift surjective, and projectivity splits it, using the finite
block algebra of \S\ref{pi:connected-support-s2}. This works on either
part of the discrete space.

\subsection{The local pair of nilpotents}\label{iia:pair}

\emph{The monodromy.} In this section $\theta(\Fr)$ is the semisimple part
of local Frobenius, as in Remark~\ref{iia:localinput}. Factor inertia as its finite part $\eta$
times $\exp(t_\ell N)$ in the chosen coordinate. We recall why this is
possible for any continuous representation of the Weil group. In a
faithful representation reduce the compact image of inertia modulo a
sufficiently deep congruence subgroup, using an invariant lattice. On
an open normal subgroup of inertia with image in that congruence
subgroup the action factors through the pro-$\ell$ tame coordinate:
the kernel of that coordinate has pro-order prime to $\ell$, and the
congruence subgroup is pro-$\ell$. On a deeper subgroup take
logarithms, obtaining $t_\ell N$. Conjugation of this identity by any
element of inertia fixes $N$, and conjugation by geometric Frobenius
scales it by $q_v^{-1}$; in taking conjugates one can intersect the two
open subgroups. The scaling forces nilpotence. The unipotent
one-parameter group lies in $H$, by density of the integral powers,
and subtracting its logarithm leaves a homomorphism on inertia with
finite image, normalized by Frobenius. Use $K_\theta$, $\mathfrak k$ and $V_\theta$
as in Remark~\ref{iia:localinput}, and put
\[
 V_-=V_\theta,\qquad V_+=V_\theta^\vee=\mathfrak a^{\eta,\theta(\Fr)=q_v},\qquad
              N\in V_-,\quad e=e_*\in V_+,\quad [N,e]=0 .
\]
The superscripts include the pinned actions. We use the full
stabilizer, keeping its central coordinates also in $\mathfrak k$.

\emph{The two triples.} Apply \cite[Theorem 1.8.4]{iiaWII} to the
adjoint representation of the pure Langlands parameter $\tau$. The
absolute local weights of the semisimple Frobenius split the monodromy
filtration. The operator $N$ lowers the weight by two and satisfies the
string isomorphisms. The grading is a derivation, by the bracket law,
and so is the unique opposite operator: a map of centered strings
that preserves the grading and the lowering operator preserves the
raising operator, by the annihilation lengths of highest vectors, also
on a tensor product; apply this to the bracket and use that
derivations are inner. We obtain the local Deligne triple, graded for
the moment with $N$ lowering. Finite inertia commutes with the grading,
as one sees by taking a power of Frobenius; it commutes with $N$, and
therefore with the triple. The same holds for the unipotent part of
Frobenius, by the Jordan decomposition, and for $D$ and the Arthur
triple, by commutation with $\tau$. Write $\theta_0$ for the part of weight
zero of $\theta(\Fr)$ that remains after both diagonal cocharacters have been
removed. In particular
\begin{equation}\label{iia:strings}
 \mathfrak a^{\eta,\theta_0=1}=
    \bigoplus_{a,c\ge0}\operatorname{Sym}^a(k^2)_{\rm A}\otimes
        \operatorname{Sym}^c(k^2)_{\rm Del}\otimes U_{ac},
\end{equation}
where the subscripts indicate the Arthur and the Deligne $\SL_2$. The
total weights $0,-2,2$ give the effective part
$\mathfrak k_{\rm eff}=\mathfrak k\cap\mathfrak a$ of $\mathfrak k$ and
$V_-,V_+$ respectively. Let $H_0$ be the centralizer of both triples in
$K_\theta$ (the group of Corollary~\ref{pi:contraction}). It is reductive,
since after centralizing the triples we take invariants of the finite
inertia and of the semisimple normalizer $\theta_0$. With
$\mathfrak h_0=\Lie H_0$ and $z_0$ the additional nilpotent logarithm,
the stationary evaluation is
\begin{equation}\label{iia:matrixlocal}
         z=z_0+(\deg v)X_0,\qquad z_0\in\mathfrak h_0,\quad
          [z_0,\mathfrak d]=0,\quad D_\psi\subset H_0 .
\end{equation}

\emph{The orbit.} The orbit $O=K_\theta(N,e)$ is smooth and open in the scheme
$[n,x]=0$ on $V_-\times V_+$. Indeed its stabilizer Lie algebra
$\mathfrak s$ consists, besides $\mathfrak h_0$, of the Arthur highest
and Deligne lowest lines of the $U_{aa}$ for $a>0$. Thus
$\dim\mathfrak s=\dim\mathfrak k-\dim V_-$, by counting trivial strings
for the diagonal triple. The transpose of the differential of the
bracket is the differential of the orbit map, up to signs, so the
tangent dimension is $\dim V_-$, which is already the dimension of the
orbit. This gives smoothness, but it leaves stabilizer directions in the
Koszul calculation.

We shall use Corollary~\ref{pi:contraction} before imposing
\eqref{iia:matrixlocal}. Its two triples are those of
\eqref{iia:strings}, with the Deligne convention reversed. We first
identify the actual geometric operation.

\subsection{Local and global operations compared}\label{iia:geometric}

We need two comparisons of different strengths. After contraction only
one variable is active, and we need the actual comparison on the
diagram defining \eqref{iia:fib}, with its prescribed homotopies and
the tame relation of \eqref{iia:cyclic}. Before contraction we need
the comparison of the independent Weil actions on the retained legs on
cohomology, even at a single disc. Equality of the characters of the excursion operators
implies neither assertion. The first comparison has to match the
comparison homotopies as well, since the off-diagonal entry of the
induced map of fibers in \S\ref{iia:fibre} depends on them. We
therefore make the first comparison with the ordered correspondences
and their paths before the fiber is taken
(Proposition~\ref{iia:enhanceddisc}).
For the second we only realize maps from finite test objects to the
moving integral.

The subsection is organized as follows. We set up the global side with
fixed legs, realize maps from compact test
objects (Lemma~\ref{iim:compactsource}), give finite presentations on
the charts (\S\ref{iia:finitecharts}), compare the arithmetic
structures on one disc (Lemma~\ref{iia:arithmeticpoint} and
Proposition~\ref{iia:enhanceddisc}), and finally compare the
independent Weil actions on the legs and the interchange on cohomology.

\subsubsection{The global side with fixed legs}
Use the coefficient
category of \S\ref{iia:source}. Let $\Sigma$ be the set of old split
positions, $X'=X-(\Sigma\cup\{v\})$, and $K'$ the remaining level. For
$c\in\Sigma$ let $\mathscr T_c$ be the integral local shtuka stack of
\cite[\S3.7]{iiaLH} at the section given by $c$, with its bounded
modification. Over geometric constants form
\[
 \mathscr B(\Sigma)=
   {\rm Bun}_{G,X'}\mathop{\times}_{*/G(\mathcal O_{X'})
                           \times\prod_c{\rm Bun}_{G,F_c}}
                (*/K'\times\prod_c\mathscr T_c),
 \qquad {\rm loc}_v:\mathscr B(\Sigma)\to{\rm Bun}_{G,F_v}.
\]
The level factor can be taken on its finite support. Pullback to any
bounded full-level active chart of local shtukas gives the corresponding
full-level global shtuka with the old positions fixed. This is
\cite[Theorem 3.10]{iiaLH} before the reduction to punctured positions,
followed by the inverse limit over the level at $v$. Its integral base
allows the fixed sections away from the level. Ordered refinements are
the bounded proper convolution maps, since the intermediate lattices
lie between fixed powers of the uniformizer on the completed graphs.

\emph{Compact direct image.} The map ${\rm loc}_v$ admits compactly
supported direct image. To see this, let $C_v$ be a completed
algebraic closure of the completion $\breve F_v$ of the maximal
unramified extension of $F_v$, and consider the disjoint union of the
bounded one-point affine Grassmannians over $\operatorname{Spa}C_v$,
mapping to ${\rm Bun}_{G,F_v}$. This map is surjective as a map of
pro-\'etale sheaves, by \cite[\S4.4 and proof of Proposition
4.5]{iiaLH}. The pullback of ${\rm loc}_v$ to each of these charts is
the global tower described above: in \cite[Theorem 3.10]{iiaLH} keep
the old sections integral and disjoint from the level, and increase
the level only at $v$, with degrees tending to infinity. By
\cite[Proposition 3.5(2) and \S4.4]{iiaLH} both ends on a chart are
separated, locally spatial diamonds, locally of finite dimension over
the position, and the relative graph gives separatedness and the
dimension bound for the map between them. Ordered refinements are
representable and proper on the bounds in use.

For a test space $(R,R^+)$ over this position, the global objects on a
chart are the algebraic shtuka data over $R$ with the specified
positions at each level, with compatible restrictions. A lift over
$(R,R^\circ)$ is therefore a lift over $(R,R^+)$, given by the same
data, and its image on the local chart is the prescribed one by
separatedness, since the two agree over $(R,R^\circ)$. This proves
partial properness on the charts in the sense of
\cite[Definition 18.4]{iiaDiam}, with uniqueness as in
\cite[Proposition 10.10]{iiaDiam}. Separatedness descends by
\cite[Proposition 10.11(ii)]{iiaDiam}, which gives in particular
quasi-separatedness. Now \cite[Propositions 13.4(ii),(iv) and
22.3(iii)]{iiaDiam} give representability in locally spatial diamonds
and compactifiability, and the local dimension bound descends as in
\cite[proof of Proposition 4.5]{iiaLH}. This constructs
${\rm loc}_{v,!}$ with no separate direct image from a special fiber
at an old graph.

\emph{Hecke sheaves and the determinant.} At the closed split graphs
the completed ring in a frame is $R[[t]]$, and at a lifted graph it uses
$t-\alpha$. On finite quotients the bounded split Hecke sheaves in these
coordinates descend by change of frame. They are universally locally
acyclic, by the criterion of \cite[VI.6.5--7]{iiaFS}. For the motivic
comparison use \cite[5.1--5.5 and Theorem 5.7]{iiaMS} on the integral,
special and generic sections. The two geometric comparisons agree after
tensoring over the respective dualizable base coefficients with perfect
coefficient complexes, by associativity and \cite[B.11]{iiaLH}. For the
coefficients used here, on which $Z(H)$ acts trivially, the
cyclotomic inner grading is integral on
the adjoint dual group, so the representations and their intertwiners
are obtained on rational Tate lines followed by scalar extension. The
generic identification on the framed charts
\cite[proof of Lemma 6.4]{iiaLHold} therefore specializes to the
preceding algebraic Hecke sheaves, with ordered tensor maps by proper
base change. The symmetry is the fusion interchange, by its restriction
to disjoint positions; this is justified in the proof of
Proposition~\ref{iia:enhanceddisc}. The determinant is taken on each
actual ordered pair, and its Kummer class, with the comparisons of
isomorphisms of lines, is constructed in the same proof.

\emph{The point functor.} Let $\mathcal A_0$ be the image under ${\rm loc}_{v,!}$ of these old
coefficients. For a basic extension $P$ of a principal compact
induction, the two squares of \cite[\S5.11]{iiaLH} identify
\begin{equation}\label{iia:pointfunctor}
                         {\rm RHom}(P,T_V \mathcal A_0)
\end{equation}
at one active geometric lift with the global compactly supported
integral with these stationary data. Indeed the trivial tested end
gives the affine Grassmannian with the level action, and the other
square is the pullback just proved. Apply compact base change, the
projection formula and exactness of compact invariants. At each bound
the old ordered diagrams are algebraic before analytification. The
finite presentations of \S\ref{iia:finitecharts} and the change of
coefficients of Lemma~\ref{iim:compactsource} justify the use of the
finite comparisons of \cite[B.5--B.11]{iiaLH}; they apply cut by cut,
and then by filtered union. The same proof with
separate factors gives the geometric evaluations in
\eqref{iia:function}. When the global expression is taken modulo
$\Xi$, the central coinvariants are taken on the value of the local test
object, with the common central lattice at the finite levels of
\S\ref{iia:functional}.

\emph{Rotation at an old point.} A complete rotation at an old point,
with the returning step $\beta$ first and the dual kept stationary, is
\[
 (\mathcal E_0\xrightarrow{\beta}\mathcal E_1\to\cdots\to\mathcal E_n\simeq{\rm Frob}^{d_c,*}\mathcal E_0)
 \longmapsto
 (\mathcal E_1\to\cdots\to\mathcal E_n\xrightarrow{{\rm Frob}^{d_c,*}\beta}
                                      {\rm Frob}^{d_c,*}\mathcal E_1).
\]
Here ${\rm Frob}^{d_c}$ acts on the local chain unfolded around the
orbit of geometric points over $c$; globally each single rotation still
closes by one absolute $q$-Frobenius. The intervening steps at the
other geometric points over $c$ are not modified. Gluing by $\beta$ on the complement leaves the active pair
unchanged, and the restoration of the order uses the same proper
convolution. Thus these are maps of $\mathcal A_0$, as are the last insertion,
the simultaneous rotation of all the legs at $o'$ and the level maps at $o$. Returning a
determinant contributes $q_c$, with the twist suppressed.

\subsubsection{Maps from compact test objects}
We record the realization argument used on an annulus below and, in
Appendix~\ref{iim:main}, for the ordered insertion. A \emph{finite
relative algebraic piece} is a piece in the sense of
\cite[B.5--B.8]{iiaLH}, obtained from an algebraic presentation over
the base by pullback to the analytic chart; compactly supported direct
images from separated schemes of finite type over the algebraic base
are examples. We distinguish a formal filtered presentation from its
colimit in the category of all motives.

\begin{lemma}[Compact sources in relative presentations]
\label{iim:compactsource}
Let $k_0$ be the field of \S\ref{iia:source}, and let $D$ be a smooth
affinoid curve domain over a complete algebraically closed
nonarchimedean field of characteristic $p$. Write
$\mathcal B=D_{\rm mot}(*)$ over the geometric constants, and let
$b:\mathcal B\to D(k_0)$ be the colimit realization of
\S\ref{iia:source}. Let $\mathcal C_D$ be a small full stable
idempotent-complete subcategory of $D_{\rm mot}(D)$ which contains the
finite relative algebraic pieces and the compact dualizable test
objects in use, and which is closed under the tensor products required
and under the action of compact absolute motives. Put
\[
 \mathcal I_D=(\operatorname{Ind}\mathcal C_D)
                        \otimes_{\mathcal B}D(k_0),
 \qquad
 \mathcal M_D=D_{\rm mot}(D)\otimes_{\mathcal B}D(k_0),
\]
and let $\Upsilon_D:\mathcal I_D\to\mathcal M_D$ be the natural
functor. For the free extension $P'_{k_0}$ of a compact dualizable
test object $P'$ and for every $E\in\mathcal I_D$ there is an
equivalence
\[
 \operatorname{Map}_{\mathcal I_D}(P'_{k_0},E)
 \ \simeq\
 \operatorname{Map}_{\mathcal M_D}
            (\Upsilon_D P'_{k_0},\Upsilon_D E).
\]
The objects $P'_{k_0}$ are compact in both categories, and these
assertions extend to the finite stable idempotent-complete hull of such
objects.
\end{lemma}

\begin{proof}
\emph{The change of coefficients as modules.} The compact dualizable
generators of $\mathcal B$ of \cite[Theorem 11.1]{iiaBerk} have perfect
images, by \cite[B.3]{iiaLH}. Testing on them shows that the right
adjoint $b^R$ preserves sums, hence all colimits, and $b^R$ is
conservative since $b(\one)=k_0$ generates $D(k_0)$. Duality gives the
projection formula on dualizable objects, and colimits extend it to all
objects. By the monadicity theorem, $D(k_0)$ is therefore the category
of modules over the algebra $A=b^Rk_0$ in $\mathcal B$. For a
presentable $\mathcal B$-module category, the relative tensor product
with $D(k_0)$ is likewise its category of $A$-modules, by the simplicial
resolution by free modules, which splits after the action is forgotten.

\emph{The comparison.} Before the change of coefficients the comparison
of mapping spaces holds by full faithfulness on finite objects and
compactness of $P'$ in the large category. The underlying object of an
$A$-module in $\operatorname{Ind}\mathcal C_D$ is again an
ind-presentation. Apply the preceding comparison to it and use the
free adjunction on both sides; restriction of modules preserves
colimits and commutes with $\Upsilon_D$. This also proves compactness,
and the remaining assertions follow by finite cones and retracts.
\end{proof}

\emph{The realization of presentations.} On the small integral
category take compatible finite realizations on the mapping complexes,
then the small stable hull of their $\ell$-adic images; rationalize on
these finite objects and extend by $\operatorname{Ind}$. This
construction is balanced over the absolute realization, which is
monoidal on the compact absolute factors, and it gives the realization
of presentations in $\mathcal I_D$. In particular no $\ell$-adic
completion of a rational infinite tower occurs in the comparison of
mapping spaces. For example, the underlying target of a free extension
of $N$ is $A\otimes N$; tensoring its integral Hom group with $k_0$
would lose this action. On finite objects the construction commutes
with geometric pullback, since it does so on each reduction.
Restrictions are taken on the small categories, which are enlarged to
contain the pullbacks and finite diagrams in question.

\emph{Finite lisse cohomology.} The affinoids and closed neighborhoods
used below have finite motivic cohomological dimension: one may use a
finite affinoid normalization over a disc and the bounds of
\cite[Corollary 4.18 and Lemma 5.3]{iiaBerk}. Their units are compact,
so dualizable objects are compact. Finite dualizable test objects have
finite lisse cohomology. Indeed the reductions of an integral
dualizable object are dualizable and overconvergent, hence locally
perfect with locally constant cohomology, by \cite[B.3]{iiaLH} and
\cite[IV.2.6 and the paragraph preceding IV.7.3]{iiaFS}. On a
connected normal affinoid trivialize these finite systems together on a
pro-\'etale tower. The perfect complex modulo $\ell$ bounds the
amplitudes uniformly, as one sees from minimal finite free
representatives at a stalk. Derived completeness and the
Mittag-Leffler property of the finite systems of stalks give lisse
$\ell$-adic cohomology. Rationalize, and for the finite hull use that
finite local systems are stable under kernels, cokernels and
extensions.

\subsubsection{Finite presentations on the charts}\label{iia:finitecharts}
We give the finite presentations used for the comparison on one disc
and, in Appendix~\ref{iim:main}, for coefficients on which $Z(H)$ need
not act trivially.

\emph{Coordinates.} Choose a separating rational function $\varrho$
with prescribed first jets at the finitely many punctures required,
and shrink the good open set so that $\varrho$ is an \'etale coordinate
there. Spread a splitting of $G$ and a chosen identification of the
group to a finite \'etale cover of this open set; at a puncture use
this splitting on the lifted graph in the punctured disc. The cover may
be arbitrarily ramified at the removed points. At a moving point $x$
the coordinate $\varrho-\varrho(x)$ identifies the completed
neighborhood of the graph with the power series disc. In frames, the
two torsors and their identification on the punctured neighborhood
give the fixed split Hecke model. At a fixed bound a deep congruence
subgroup fixes the positions of the lattices, by the root exponents,
so finite jets suffice for the calculation of positions. We use this
description on each pair of an ordered chain, also where graphs
coincide.

\emph{Integral coefficients.} On a highest-weight lattice grade the
weights relative to the highest line by root heights. These
differences are integral and give the cyclotomically pinned action,
with the simple root spaces in degree one. The common normalization of
the highest line is kept separate, and the chosen half Tate
normalization is used after extension of coefficients. Under tensor
products the changes of the relative highest gradings on the
constituents are integral Tate shifts, since the differences of the
highest weights concerned lie in the root lattice; we use these shifts
with the common normalization. The construction does not need the half
sum of the positive coroots to be an integral cocharacter of the given
group. Induce across the finite action on the pinning where necessary.
Finite sums, tensor products, duals and rational summands of the
resulting lattices suffice for the finite diagrams in use, after the
denominators of the coefficient maps have been cleared.

\emph{The framed split model.} Use \cite[Propositions 5.4--5.5 and
Theorem 5.7]{iiaMS} on the framed split model, where a highest-weight
lattice can be taken to be the split Weyl module. The maps of weight
spaces that define a root subgroup are homogeneous of the
corresponding root heights, which gives the required twist. On the
punctured splitting cover these are the fixed geometric coefficients in
the chosen coordinates, and at a closed split section we use the same
coordinates on its completed graph. The restriction of these geometric
coefficients to a standard position lies in the finite stable hull of
the Tate objects, with the indicated base coefficient on the lifted
moving position; such a finite dualizable base coefficient may also be
included in the small category and pulled out by the projection
formula. The framed comparison is the one of \cite[proof of
Lemma~6.4]{iiaLHold}. The highest line, the relative weight functors
and the classes of the pinning in rank one fix the identification on
representations, and changes of frame give its descent. An inner
change acts on both lattices together, and changes of diagram
transport the coefficient and its multiplicity space with the pinned
action. We use ordered exterior coefficients before proper
convolution. The same description applies on every fixed finite
subdiagram of the ordered Hecke sheaves. For a finite quotient acting
on the pinning, the induction just used contains the required
representations as summands in characteristic zero, by restriction and
averaging.

\emph{Standard positions.} At a fixed global bound add enough
auxiliary level away from the graphs to kill automorphisms: in a
faithful realization by bundles the upper slopes of the endomorphism
bundles are bounded on this family, so an endomorphism vanishing to
sufficiently high order is zero. Auxiliary frames compatible with
Frobenius give finite \'etale covers, by the Lang equation on the
connected smooth groups of jets, and we use the scheme strata of the
resulting algebraic spaces. Stratify by the individual relative
positions. On successive strata, finite \'etale multisections put all
pairs into standard position modulo the required jets. The frame
torsors and the orbit maps are smooth. Indeed, the stabilizer of a
standard lattice is the intersection of the two positive loop groups
modulo a deep congruence subgroup; near the identity the jets of the
torus and the root jets with their prescribed lower exponents give
smooth coordinates, and translates cover. A smooth surjection has a
point over a finite separable extension of the function field at a
generic point; spread it out and repeat on the complement. On affine
refinements, further congruence lifts use the successive kernels, which
are vector groups.

\emph{Multisections of arbitrary degree.} The degrees of these
multisections need not be prime to $\ell$. First enlarge the small full
integral categories by the indicated coefficients, restrictions,
compactly supported direct images and finite diagrams. The inclusion of
the old formal $\operatorname{Ind}$-category is fully faithful, by full
faithfulness on finite terms, and it remains so after the relative
change of coefficients, by the free adjunction of
Lemma~\ref{iim:compactsource} applied to the two formal
$\operatorname{Ind}$-categories and generation by free objects. For a
finite \'etale multisection $\iota$ the composite
\[
               M\longrightarrow \iota_*\iota^*M\longrightarrow M
\]
of the unit and the trace is multiplication by the degree on the pieces
of constant degree. The middle term lies in the original finite hull,
by the calculation in standard position and finite pushforward. Invert
the degree only after the change of coefficients; the rational object
then belongs to the original category as a retract. Perform this
argument on the strata and use extension by zero. Excision and
induction on the strata give the assertion for the whole space and for
its compactly supported direct image.

\emph{Compactly supported pushforward.} The natural comparison with
compactly supported pushforward follows on the algebraic generators by
compactification, extension by zero from the partially proper
algebraic open subset, and the proper comparison at finite precision
\cite[B.6--B.8]{iiaLH}. It passes to the rational retract diagrams and
their localization triangles. The analytic windows with strict margins
are used by pullback; no arbitrary rational subdomain is used as a
partially proper open subset here. We obtain the actual large direct
images under $\Upsilon_D$ and, on the realized side, the pullbacks of
the finite algebraic presentations. After passage to the filtered
colimit in question the global cohomologies are ind-lisse, by
\S\ref{iia:exc}. At a geometric point of the original Laurent series
field, \cite[B.9--B.11]{iiaLH} identifies realization with the point
functor on the finite terms, and hence on the presentations. The
analogous compactness argument for larger analytic residue fields is
given in the proof of Proposition~\ref{iim:spread}.
\space

\subsubsection{One arithmetic disc}
We now identify, on one active disc at $v$, the whole diagram defining
the moving fiber \eqref{iia:fib} with its local counterpart. Write
$\varpi$ for a uniformizer of $F_v$, $\breve F_v$ for the completion of
its maximal unramified extension and $C_v$ for the completion of an
algebraic closure of $\breve F_v$. Fix compatible prime-to-$p$ roots of
$\varpi$ and a Tate frame, with the same choices on the geometric and on
the local side. Lemma~\ref{iia:arithmeticpoint} identifies the actions
of inertia and Frobenius at the geometric point, and
Proposition~\ref{iia:enhanceddisc} compares the two diagrams.

\begin{lemma}[The arithmetic point of one disc]
\label{iia:arithmeticpoint}
Let ${\rm Frob}$ be the geometric Frobenius of
$\operatorname{Spd}\breve F_v$ in the convention of \cite[B.10]{iiaLH},
and $\operatorname{Spa}C_v\to\operatorname{Spd}\breve F_v$ the chosen
geometric point. Use the relative coefficient category of
\S\ref{iia:source}, first over $k_0$. The following two
$D(k_0)$-linear fiber functors on $\operatorname{Spd}\breve F_v$
agree, together with their translations by inertia and their
comparisons with Frobenius pullback:
\begin{enumerate}[(i)]
\item pullback to $\operatorname{Spa}C_v$, followed by the chosen
motivic nearby evaluation and the change of coefficients;
\item pullback to $\operatorname{Spa}C_v$, followed by the colimit
extension of finite \'etale realization at that point.
\end{enumerate}
On the first functor the translations are those of the
inertia--Deligne description \cite[\S4]{iiaMS}, with the usual
$\ell$-adic tame coordinate; on the second they are induced by
geometric transport and the chosen Frobenius lift. The comparison holds
for the coherent system of translations, in particular on the group
generated by the chosen $u$ and $\Fr_v$, regarded as a discrete group
with the relation $\Fr_v^{-1}u\Fr_v=u^{q_v}$.
\end{lemma}

\begin{proof}
\emph{Step 1: the underlying identification.} Work first over the
finite extension $k_0$ of $\Q_\ell$ of \S\ref{iia:source}. At the
geometric point take the compatible realizations modulo $\ell^a$ on
compact integral motives, then the $\ell$-adic realization of these
finite objects and its colimit extension. By \cite[B.3,
B.9--B.11]{iiaLH} this gives the underlying symmetric monoidal
identification of the two functors. In the proof of \cite[B.11]{iiaLH}
the augmentation of the point algebra becomes an equivalence after
reduction modulo every $\ell^a$, so the construction is compatible with
tensor products and with the action of absolute coefficients. On the
realization side the comparisons under changes of geometric lift are
the pullback comparisons at every finite precision; they compose before
the extension by colimits.

\emph{Step 2: translations are points of the inertia--Deligne group.}
Write ${\rm ID}={\rm ID}_{F_v,k_0}$ for the inertia--Deligne group
scheme of \cite[\S4]{iiaMS} and $\omega:D_{\rm qc}(B\,{\rm ID})\to
D(k_0)$ for the forgetful functor; by \cite[\S5.10 and B.10]{iiaLH},
$\omega$ is the fiber functor of Step~1. Its right adjoint $\omega^R$
is coinduction, and
\[
             \omega\omega^R(N)=k_0[{\rm ID}]\otimes_{k_0}N ,
\]
since the atlas of $B\,{\rm ID}$ is affine with self-intersection
${\rm ID}$. Taking mates and evaluating on the free generator of
$D(k_0)$ give equivalences of spaces
\[
 \operatorname{Nat}_{D(k_0)}(\omega,\omega)
 \simeq
 \operatorname{Nat}_{D(k_0)}(\omega\omega^R,\operatorname{id})
 \simeq
 \operatorname{Map}_{D(k_0)}(k_0[{\rm ID}],k_0).
\]
Here the mate of a transformation $\chi:\omega\to\omega$ is the counit
composed with $\chi\omega^R$;
conversely, one applies $\omega$ to the unit and then the given map
$\omega\omega^R\to\operatorname{id}$ on the output of $\omega$, and the
triangle identities show that the two constructions are inverse. The
last space is discrete, since $k_0[{\rm ID}]$ is a vector space in
degree zero. For several tensor factors the same calculation replaces
$k_0[{\rm ID}]$ by its tensor power. Hence tensor translations of the
fiber functor are determined by their underlying tensor components, and
these are exactly the points of ${\rm ID}$, by the coaction formula, or
by tensor compatibility on the finite subcomodules of the regular
coalgebra. In particular no choice of higher tensor comparisons enters
the identification of the translations. A fixed reference Frobenius
lift identifies the space of comparisons with
$\omega\circ{\rm Frob}^{h,*}$ with a space of the same kind, for every
integer $h$.

\emph{Step 3: the two coordinates.} In characteristic zero ${\rm ID}$
is the product of the profinite inertia group scheme and the additive
group, in the coordinates of \cite[\S4, proof of
Proposition~4.4]{iiaMS}. Finite Artin objects detect the first
coordinate, on which the comparison is the transport of finite covers.
For the second coordinate use the extension of the unit by the first
Tate line defined by the reduced unit $\varpi$. In the gerbe of
\cite[Definition~4.1]{iiaMS}, pull the universal extension back along
the homomorphism sending $1$ to $\varpi$ in the reduced multiplicative
group. The chosen roots split the valuation coordinate, and the
translation described after \cite[Definition~4.3]{iiaMS} adds the
valuation times the additive coordinate to a lift. Since
$v(\varpi)=1$, this extension detects the additive coordinate with no
multiplicative constant; this is also the normalization by the value
group in the proof of \cite[Theorem~11.9]{iiaBerk}.

\emph{Step 4: a pointed Kummer extension.} Fix $a\ge1$. For a unit $b$
put
\[
  E_{\ell^a}(b)=\{(i,y)\mid i\in\Z,\ y^{\ell^a}=b^i\}\big/
                \bigl((i+\ell^a,by)\sim(i,y)\bigr)
\]
and use the extension
\[
  0\longrightarrow\mu_{\ell^a}\longrightarrow E_{\ell^a}(b)
   \longrightarrow\Z/\ell^a\longrightarrow0 ,
\]
in which the group law adds the indices and multiplies the roots, the
projection takes $i$ modulo $\ell^a$, and $\zeta$ maps to $(0,\zeta)$.
It is an extension of $\Z/\ell^a$-modules, and its torsor above $1$ is
the torsor of $\ell^a$-th roots of $b$, with $\mu_{\ell^a}$ acting by
multiplication. This is the Kummer boundary, with the convention that
a lift $s$ has the cocycle $w(s)-s$. The quotient by the principal
$1$-units gives the same extension, since raising to the $\ell^a$-th
power is an isomorphism on these units. The transition maps from
precision $\ell^{a+1}$ to precision $\ell^a$ send $(i,y)$ to
$(i,y^\ell)$.

We now determine the \emph{pointing} of this torsor. Let
$\widetilde{\mathbb G}_m$ be the prime-to-$p$ power tower of the
multiplicative group over the geometric constants, $x$ its coordinate
at level one, and $(\varpi^{1/j})_j$ and $(1)_j$ its points given by
the chosen roots of $\varpi$ and by the roots all equal to $1$. Let
${\rm pr}$ and $\widetilde{\rm pr}$ be the projections of the geometric
point and of the power tower to the geometric constants. On the tower
the Kummer map for $x$ comes with the nullhomotopy
$s_a=(1,x^{1/\ell^a})$. The augmentation of
\cite[Definition~11.3 and the preceding construction]{iiaBerk} is
determined by the diagram
\[
 {\rm pr}_*\one \ \xleftarrow[\ \sim\ ]{\ (\varpi^{1/j})_j^*\ }\
 \widetilde{\rm pr}_*\one
                       \ \xrightarrow{\ (1)_j^*\ }\ \one .
\]
For dualizable absolute objects $A$, $B$ the projection formula
identifies the mapping space from $\widetilde{\rm pr}^*A$ to
$\widetilde{\rm pr}^*B$ with the mapping space from $A$ to
$B\otimes\widetilde{\rm pr}_*\one$, naturally, also for the two
evaluations, and likewise for ${\rm pr}$. This formula applies to
modules modulo $\ell^a$, by scalar extension of the displayed diagram
along the finite cofiber defining reduction. Thus the comparison is
given, on the Kummer map \emph{and on its nullhomotopy}, by the two
evaluations of the same pointed torsor. The nullhomotopy at $(1)_j$ is
$(1,1)$, the identity trivialization, and at $(\varpi^{1/j})_j$ it is
$(1,\varpi^{1/\ell^a})$. After reduction the unit and the augmentation
are inverse equivalences, by the proof of \cite[B.11]{iiaLH}, so this
calculation by $(1)_j^*\circ\bigl((\varpi^{1/j})_j^*\bigr)^{-1}$ is the
comparison with finite realization. Changing $s_a$ by $(0,\zeta)$
changes both evaluations by that element, and the normalization at
$(1)_j$ cancels this common change.

It follows that, in the basis consisting of the Tate kernel and the
normalized lift of $1$, the upper-right entry of the matrix of
$w\in I_v$ is
\[
 \left(\frac{w(\varpi^{1/\ell^a})}{\varpi^{1/\ell^a}}\right)_{a\ge1}
       =t_\ell(w)\in\Z_\ell(1).
\]
Here the inverse limit is taken on these finite free extensions before
$\ell$ is inverted. The identification of the valuation summand in the
proof of \cite[Theorem~11.9]{iiaBerk}, together with Step~3, identifies
this entry with the additive coordinate of the local translation,
including its sign.

\emph{Step 5: which Frobenius.} On the maximal tame extension choose
the lift $F$ of geometric Frobenius that fixes the chosen roots of
$\varpi$ and acts on the constants by the inverse of the $q_v$-th
power. These prescriptions are compatible on the cofinal tower obtained
by adjoining prime-to-$p$ roots of the uniformizer to the unramified
constants, since each root extension is totally ramified. Extend $F$ to
the separable closure and then to $C_v$; the wild correction that
normalizes the chosen complement fixes the tame field. Write ${\rm ab}_q$ for
the absolute $q_v$-th power map on $C_v$. The composite ${\rm ab}_qF$ fixes
the geometric constants and takes $\varpi$ to $\varpi^{q_v}$, so it
covers the map of the geometric disc. On our extension it carries the
chosen lift to $(1,(\varpi^{1/\ell^a})^{q_v})$ and fixes
$\mu_{\ell^a}$. The absolute comparison
\[
 E_{\ell^a}(\varpi)\longrightarrow E_{\ell^a}(\varpi^{q_v}),\qquad
                   (i,y)\longmapsto(i,y^{q_v}),
\]
carries the lift to that same section and acts on $\mu_{\ell^a}$ by
$q_v$, a unit modulo $\ell^a$; it is the pushout on the kernel by
$q_v$, the scaling in \cite[Definition~4.1]{iiaMS}. Composing the first
transport with the inverse of this identification gives the matrix
$\diag(q_v^{-1},1)$, with zero translation. This proves the agreement
for the root-fixing lift, and for $wF$ we compose with the matrix of
$w$ of Step~4. In particular, conjugating the matrix of $u$ by $F^{-1}$
on the left and $F$ on the right multiplies its upper-right entry by
$q_v$, as the relation $\Fr_v^{-1}u\Fr_v=u^{q_v}$ requires. This
calculation concerns the image $(u,t_\ell(u))$ of $u$ in
${\rm ID}(k_0)$; the pro-$\ell$ factor is not embedded in a discrete
tame subgroup.

\emph{Step 6: conclusion.} The two systems of translations agree on
the Artin and on the valuation coordinates, hence agree as natural
transformations. Their spaces of comparisons are discrete, by Step~2,
so equality on words identifies their composition data and the
relation between the two words $\Fr_v^{-1}u\Fr_v$ and $u^{q_v}$, with
all coherences. The system may be restricted to any deeper generator.
Finally extend the coefficients to $k$.
\end{proof}

\begin{proposition}[Comparison of the moving diagram]
\label{iia:enhanceddisc}
Let $P$ be the extension by zero of a principal compact induction at
$v$, and use the stationary coefficients, shifts and ordered steps of
\S\S\ref{iia:variation}--\ref{iia:marks}. For a stationary input $Q$
put
\[
 \begin{aligned}
    K_v(Q)&=(T_{\mathfrak a}Q)^{h\langle u\rangle},\\
    \mathcal U(Q)&=\operatorname{fib}\big(
       K_v(Q)\oplus Q\xrightarrow{\ {\rm br}-{\rm cup}\ }K_v(Q)[2](1)\big).
 \end{aligned}
\]
Here the active Hecke functor carries its arithmetic structure, the
superscript denotes the cochains of the abstract infinite cyclic group
generated by $u$, and ${\rm cup}$, ${\rm br}$ are formed as in
\eqref{iia:fib}, with the local ordered determinant pair. Let
$\mathcal G_v^{\rm cyc}$ be the restriction of the global fiber complex
$\mathcal G_U$ of \eqref{iia:fib} to these cyclic cochains, with the same
stationary data, length and degree shift. Keep the degree components
separate on both sides, or take the same central coinvariants on both
values, as in \S\ref{iia:functional}. Then
\begin{equation}\label{iia:cyclecompare}
           {\rm RHom}(P,\mathcal U(\mathcal A_0))\simeq
                        \mathcal G_v^{\rm cyc}.
\end{equation}
The equivalence is induced by an equivalence of the diagrams defining
the two fibers. It carries the comparison homotopies of the two
insertions and the relation comparison of \eqref{iia:cyclic} to their
global counterparts, compatibly with the old rotations, the insertions,
the level maps and the increases of bound.
\end{proposition}

The idea is to compare the two diagrams before any fiber, cochain or
point evaluation is taken. The correspondences are identified as
diagrams over $\operatorname{Spd}\breve F_v$ with Frobenius descent, the
determinant lines as functors to the Picard groupoid, and the
comparison homotopies are then produced on both sides by the same
construction. Lemma~\ref{iia:arithmeticpoint} identifies the arithmetic
structure at the geometric point, the levels and the central lattice
are treated at a finite level, and the two finite limits are taken
last.

\begin{proof}
\emph{Step 1: the two ends of the correspondence.} First keep the
degree components separate. Over $\operatorname{Spd}\breve F_v$ we
form, with a single active graph, the two squares that the proof of
\cite[Theorem~5.11]{iiaLH} displays over geometric points. Pulling the
tested end of the one-graph Hecke stack back to the trivial bundle and
choosing its frame gives the functor of modifications of this framed
bundle, that is, the affine Grassmannian, with change of rational frame
by $G(F_v)$. By \cite[\S4.4]{iiaLH} its bounded chart is the limit of
the one-graph local shtukas with increasing level at $v$. In
\cite[Theorem~3.10]{iiaLH} specialize the old positions to their
integral sections away from the level, keep the active section
punctured and take that limit; limits commute with the fiber product.
Grouping the old factors with the exterior factor gives exactly
$\mathscr B(\Sigma)$, so pulling the other end back along
${\rm loc}_v$ gives the global chart at full level. The same
calculation with bound zero gives the identity modification. For any
test space this identification retains the actual bundle away from the
graphs and the actual pairs
on their completions. A factorization of a bounded modification is a
chain of intermediate lattices with the same ends. Restriction retains
this chain and gluing reconstructs it, also when several steps lie on
the same graph, and forgetting intermediate terms is proper and
commutes with both identifications. This proves the assertions on the
ordered charts, together with their restrictions to smaller bounds.

The return of an old first step $\beta$ identifies the exterior by
$\beta$ on the complement of the old graph. This is an isomorphism of
punctured Frobenius bundles, and it identifies the two active lattices
together with their frames. For an active return, write the old steps
on the complement of the active graph. Their restrictions to the active
completion are isomorphisms, and transport across them identifies the
returned pair with the Frobenius pullback of the initial pair. More
explicitly, on the successive geometric components over $v$ all
transitions except the one at the graph are regular there, and composing
them carries the modification on the selected component to its pullback
by the $q_v$-th power map, with its transported pinning. This is a
single descent along ${\rm Frob}$ on $\operatorname{Spd}\breve F_v$.
The same description at a closed old point $c$ gives its complete
return; the power ${\rm Frob}^{d_c}$ in the rotation at an old point of
\S\ref{iia:geometric} acts on the local chain unfolded at $c$, while the
global shtuka keeps its original closing arrow by one $q$-Frobenius.
The comparisons compose by restriction of the same exterior
isomorphisms. No simultaneous lift of the independent Weil actions on two
legs over one valued field is needed.

\emph{Step 2: determinant torsors.} For a pair $(\Lambda_0,\Lambda_1)$
of adjoint lattices let $\det(\Lambda_0|\Lambda_1)$ be the ratio of the
determinants of their quotients by a common deep sublattice, in the
order of \eqref{iia:cup}. On changing the sublattice the two extra
determinants cancel. For two successive changes the cancellation is
that of the filtration by the three sublattices, by the determinant
identity for a filtered finite locally free module. The same
cancellation on a chain gives transitivity, and on a unit its
trivialization. This defines a functor from pairs and their
isomorphisms to the Picard groupoid of lines, equivariant under changes
of frames. Common sublattices may be chosen locally and arbitrarily
deep, and the compatibility just proved identifies the resulting
functors on overlaps.

\emph{Step 3: Chern maps and their comparison homotopies.} Compose the
nerve of this functor with the Chern map induced by
$\mathbb G_m\to\overline{\mathbb G}_m$ and the identification
$\overline{\mathbb G}_m[-1]\simeq\Z(1)$ in motives
\cite[\S\S5.15--5.18]{iiaBerk}, where $\overline{\mathbb G}_m$ is the
reduction by principal $1$-units. In particular the map on classifying
objects has as its target the space represented by $\Z(1)[2]$. Modulo
$\ell^a$ this is the Kummer boundary, since taking $\ell^a$-th powers is
invertible on principal $1$-units. An edge of the nerve gives the
homotopy comparing two Chern maps, and a composable pair gives a
$2$-simplex whose third edge is the path for the composite. Thus for an
old return we obtain exactly the path from the identification of the
active pair, and for an active return the path from its Frobenius
pullback, with the Tate action. These are the comparison homotopies
used in \S\ref{iia:fibre}. The construction identifies all their
pastings, even where a Chern map itself vanishes. The identification
takes place in motives.

\emph{Step 4: insertions and fusion.} Work on the framed charts of
\S\ref{iia:finitecharts}. Tensor the Chern map with the Satake sheaf on
the specified step of the ordered chain before taking the proper
composite, and apply the coevaluation and the trace-orthogonal
retraction of \eqref{iia:cup}: for ${\rm cup}$ starting with the unit
section, and for ${\rm br}$ doing this insertion first and then applying
the bracket with the retained moving adjoint. The intertwiners between
tensor products of coefficients are the same pinned coefficient maps on
the two charts. To compare reorderings, first spread their proper
composites over independent positions. At finite precision the Satake
objects for the free lattices are relatively flat perverse, and the two
symmetry maps agree off the diagonals, by factorization. By
\cite[Definition/Proposition~VI.7.10]{iiaFS} total cohomology is
faithful on these objects and takes values in local systems. The
difference of the two symmetry maps is therefore zero, since
independent positions can be separated on each component of a window
with strict margins. Restrict back to the diagonals only after this
comparison. The mapping spaces between objects of the heart are
discrete, so this also compares the composites of these intertwiners.
The path for the map of degree two is the one obtained in Step~3 from
the pair itself; no faithfulness on maps of degree two is needed, and
no arrow of degree two is moved through an arbitrary homotopy at a
collision.

\emph{Step 5: the correspondence functors.} The charts used for the
compactly supported direct image are those of \eqref{iia:pointfunctor}.
The compactifiability established in \S\ref{iia:geometric} and the
properness of the refinements give compactly supported base change for
the two Cartesian squares. At each finite bound take a deep auxiliary
level to remove automorphisms, and use the separated algebraic
presentations and their finite strata of \S\ref{iia:finitecharts}.
Apply pullback, tensor product and compactly supported direct image to
the diagrams just constructed. At each finite precision the
transformation of functor formalisms of \cite[\S2, including
footnote~3]{iiaMS} preserves these operations on the analytic
correspondences, and on the separated algebraic pieces of finite type we
use the morphisms of three-functor formalisms of \cite[B.6--B.8]{iiaLH};
only pullback, tensor product and compactly supported direct image
occur. In particular a pair of Cartesian squares and its pasted square
give the same base change comparison, and the functors act on the
simplices of the coefficient diagrams, so the comparison homotopies of
Step~3 are carried along. For finite \'etale changes of level the unit
and the trace are the diagonal and the sum on a local trivialization,
so they are carried along as well, and the same holds after the strata
are glued by excision. Thus the disjoint square with either insertion
goes to the square constructed from the unchanged active pair, and the
return square to the square constructed from the Frobenius pullback of
that pair. This specifies the induced paths even when the resulting
Chern map vanishes.

\emph{Step 6: realization.} Take compatible reductions on the finite
lattices first, and then the adic realization of each finite
presentation; the denominators of a finite list of intertwiners can be
cleared before reduction. Extend by colimits and make the relative
change of coefficients of \S\ref{iia:source}, taking the rational
summands there. At $\operatorname{Spa}C_v$ the finite algebraic pieces
have compact motivic fibers, by \cite[B.9]{iiaLH}, and the comparison
with the point functor is natural on them, by \cite[B.11]{iiaLH}. For
the algebraic stalk, a change of geometric lift acts by pullback on the
same finite pieces, by \cite[B.6--B.8]{iiaLH}, and these pullbacks
compose on the separable tower. By Lemma~\ref{iia:arithmeticpoint}
their inertia translations and Frobenius comparison are exactly those of
the active local factor, including the relation path. This equivalence
of coefficient functors can be tensored with the stationary bundle
factor \cite[Proposition~3.2]{iiaMS}. We have thus compared the two
diagrams, with their transport, before cochains are taken. Only one
variable carries arithmetic descent in this argument.

\emph{Step 7: levels, bounds and the central lattice.} For the compact
test object first take invariants under a sufficiently deep principal
pro-$p$ congruence subgroup; these invariants are exact. The other level
maps follow by permutation adjunctions and rational averaging. The
changes of bound need not fix a common truncation: for a finite string
of correspondences, enlarge each successive target by the preceding
modification bounds. Any two such choices admit a common enlargement,
which gives an identification on the filtered union compatible with
composition. Central translations act on the two values as in
\S\ref{iia:functional}. At an old graph the same change of gluing at
every step leaves the modification matrix unchanged. At the active
place they act through the rational frame, hence by precomposition on
the principal test object. Both operations preserve the ordered adjoint pair
and its isomorphisms, and therefore the paths of Step~3. For any finite
diagram, first use the common power, supported off the discs, in the
central quotient at a common level. The direct sums over degrees are
induced modules for this power, so its coinvariants have no higher
homology; after them take the remaining finite average over the
rational coefficients. For a change of level, refine the images in the
quotient at the deeper level, as in \S\ref{iia:functional}.

\emph{Step 8: cyclic cochains.} The free resolution of length one of
the infinite cyclic group generated by $u$ computes the complex
$[V\xrightarrow{u-1}V]$ of \eqref{iia:cyclic}. Restriction along
$u\mapsto u^{q_v}$ is the identity in degree zero and multiplication by
\[
                      \sum_{a=0}^{q_v-1}u^a
\]
in degree one, by evaluating a cocycle on $u^{q_v}$. Following it by
$\Fr_v$ gives \eqref{iia:cyclic}, with its relation path and the twist
on the target of \eqref{iia:fib}. For the stationary input use the
constant section from a single copy of $A_W$. The exact functor
${\rm RHom}(P,-)$ preserves finite limits, so taking the cyclic cochains
and then the fiber gives \eqref{iia:cyclecompare}, with the return on
the fiber model of \S\ref{iia:fibre}, including its off-diagonal entry.
Both finite limits commute with the filtered unions above. As in
\S\ref{iia:fibre}, the cyclic cochains are not identified with the full
inertia cochains. The discreteness in Lemma~\ref{iia:arithmeticpoint}
was used only for the translations of the coefficient fiber functor;
the comparison homotopies of the two arrows come from their actual
isomorphisms of lines.
\end{proof}
\space

For several variables we use the comparison of global and local
Hecke actions on cohomology of \cite[Theorem~5.11 and Remarks~5.7,
5.13(1)]{iiaLH}. On one active disc
Proposition~\ref{iia:enhanceddisc} gives the comparison of the
diagrams defining the cyclic fibers.

\subsubsection{Independent Weil actions on the legs on cohomology}
For a retained tensor at
$v$, isolate one factor and fuse the others into a second one. Write
$t=-\log|\varpi|$ on the punctured disc, for the uniformizer $\varpi$. On the domain where
both heights lie in $[t_1,t_2]$ with $0<t_1\le t_2<q_vt_1$, the
full-level local shtuka is the ordered modification of the trivial
bundle on the Hartl--Pink curve \cite{iiaHP} whose other end is the exterior
continuation.

\emph{The gluing.} The full level gives a horizontal trivialization
near zero. In a local analytic matrix frame its series $U$ satisfies
$U^{(q_v)}=\Theta U$ for the descent matrix $\Theta$, and
\[
             \|U_j\|^{q_v}\le\max_{i\le j}\|\Theta_i\|\,\|U_{j-i}\|.
\]
Such frames exist locally by smoothness at the section. The term $i=0$
gives a uniform bound when it dominates, and induction gives
$\|U_j\|\le C^{j+1}$ after shrinking the disc, also for the inverse.
Continue this frame to $t>t_2/q_v$ by inverse Frobenius, and the exterior
from $t<t_1$ to the target on $t<q_vt_1$. The arrow on $t_2/q_v<t<q_vt_1$ is
the modification. Its overlaps below $t_1$ and above $t_2$ are the
comparison of the frames and its Frobenius translate. Conversely, glue
the exterior to the trivial interior by that comparison, extending at
zero. This keeps all intermediate graph lattices, also on the diagonal.

\emph{Descent of an individual graph.} Fix a point $x_2$ and choose $x_1$ with
$t(x_1)<t(x_2)<q_vt(x_1)$. Rotation takes $(\delta_1,\beta_2)$ to
$(\beta_2,{\rm Frob}^*\delta_1)$ at $x_2$ and $x_1^{q_v}$, where $\delta_1$ and
$\beta_2$ are the modifications at $x_1$ and $x_2$. The pair at $x_2$ is
unchanged, and the second step, regular at $x_1$, identifies the new
exterior there with the old one. Pulling it back gives the asserted pair
at $x_1^{q_v}$. Thus this is descent of an individual graph. Take a connected
closed annulus inside $t(x_2)/q_v<t(x)<q_vt(x_2)$ containing $x_1$, $x_2$ and $x_1^{q_v}$
in its interior. Each pair $x,x_2$ satisfies the gluing condition locally.
Pullback by $\varpi\mapsto x$ of every finite separable extension of
$\breve F_v$ is connected there. Indeed the residue constants are
algebraically closed, so $\varpi=\varpi'^{\,n'}\epsilon(\varpi')$ for a
uniformizer $\varpi'$ of the extension, its ramification index $n'$ and
a unit $\epsilon(\varpi')$; the inverse annulus has heights divided by
$n'$, and the
finite map is \'etale away from zero, by the discriminant. Thus paths
detect all of inertia, including wild inertia.

\emph{Realization on the annulus.} The two ordered squares give a
comparison from local to global, by the same compact base change before
fusing. After testing on the principal test object the local side has two divisor
factors, by \cite[Proposition 3.2 and construction of Theorem 6.2]{iiaMS}.
Over $\breve F_v$ these are generated by finite representations of the
inertia--Deligne group \cite[\S4]{iiaMS}, \cite[B.10]{iiaLH}. In
characteristic zero the finite inertia types split by averaging, and
the additive factor is computed by the two-term derivative on
coinduced polynomials, which is surjective with constant kernel. Thus
finite test objects are compact generators, also for two factors.
Their realizations are built from finite covers and the Kummer extension
of $\varpi$ by tensor products, symmetric powers and summands. The Kummer
extension has increment $t_\ell(u)$ on $u$, by
Lemma~\ref{iia:arithmeticpoint}; this is a unit in the chosen Tate frame
for the original generator, and a nonzero scalar over $k_0$ for every
deeper generator. On the annulus this is the Kummer increment of $x$,
while the second factor is constant, using chosen roots of $x_2$. These
identifications are exact on finite representations, by their stalks.

\emph{Realization of the comparison map.} Pull the finite generators
back from the two exterior factors. They, their finite cones and their
summands lie in the category of test objects of
Lemma~\ref{iim:compactsource}: finite covers give Artin test objects,
and the Kummer extension is the cone construction from the unit and the
Tate line. Their relative realizations are compatible with the
specified point evaluations. The global target is the filtered
presentation by the finite charts of \S\ref{iia:finitecharts}. For a
local source written as a filtered colimit of finite test objects, the
mapping space out of it is the limit of the mapping spaces out of those
test objects, so the lemma, applied to each of them, lifts the
comparison, with its transition maps, to the category of presentations.
Realization there gives a map of ind-lisse cohomology systems. At
$x=x_2$ it is an isomorphism, by proper convolution and
\eqref{iia:pointfunctor}, hence everywhere on the connected annulus.

\emph{Conclusion.} Transport from $x_1$ and $x_1^{q_v}$ to $x_2$ gives the
same individual Frobenius lift on both sides, by the common map
$\varpi\mapsto x$ on the separable tower and the same Frobenius descent.
Changes of path insert the inertia already compared. All components of
$L$ for the pinning can be carried along. This proves the comparison of
the independent Weil actions on the legs on cohomology, with a spectator
on the very same disc.
Repeating on cohomology evaluates all stationary words.

\subsubsection{Interchange on geometric compact maps}
We also need the
identity
\begin{equation}\label{iia:swap}
                   E_{T_V P}={\rm swap}\,T_V(E_P)
\end{equation}
for the insertion at geometric evaluation, where $E_P$ denotes
evaluation on $P$ and $T_V$ the Hecke operator with coefficient $V$.
Now let $x_0$ be the point given by the chosen uniformizer in the completed algebraic
closure, with its compatible roots, and take a second lift $x_0^{p'}$ for an
integer $p'>1$ prime to $p$. Their heights have ratio outside $q_v^\Z$,
so the divisors are disjoint. The substitution $x_0^{1/j}\mapsto x_0^{p'/j}$
on the prime-to-$p$ tower extends to an automorphism of the completed
algebraic closure, scaling the norm by the $p'$-th power, since the
original substitution has finite separable index. Its pullback preserves
the chosen monoidal nearby evaluation. Indeed, in
\cite[Definition 11.3 and preceding construction]{iiaBerk} the tower of
roots identifies the point algebra with that of the prime-to-$p$
universal cover of the multiplicative group, and the resulting power
automorphism fixes the identity augmentation. Thus on the two external
divisor factors, evaluation at this pair computes the original two
evaluations, including on maps. Indeed the coefficient functors take
values in the exterior category before restriction to these lifts, and
the comparison on exterior tensor products extends to this category by
the balanced universal property and colimits, as in
\cite[Proposition 3.2 and \S6]{iiaMS}. At disjoint lifts the first determinant pair is
unchanged by the second step. Apply this to the ordered extensions of
each single-factor operation. Fusion symmetry restricts to that
interchange, with trivial sign on the adjoint coefficient, which is a
representation of the adjoint group. This proves
\eqref{iia:swap} on geometric maps.

\subsection{Contraction on the endomorphism algebra}\label{iia:actualpair}

\emph{The algebra $A_c$.} Keep all finite coefficient slots in
$H^\bullet{\rm RHom}(P,T_V P)$, tensoring with $V^\vee$ and summing over
the irreducible representations $V$ to form the regular object. On the
chart at the semisimple parameter of \S\ref{pi:diagonal-frame}, denote
the descended graded algebra by $A_c$. Descent is exact, by the
description $H\times^{K_\theta}(-)$ of the torsor, and it recovers the internal
groups before invariants by varying the coefficient. For the actual
positive coordinate $\xi$ of \eqref{iia:cup} we have commuting
operations on this algebra with the relations
\begin{equation}\label{iia:ring}
       n\in V_-,\quad \xi\in V_+,\quad z\in\mathfrak k,\qquad
       [n,\xi]=[z,n]=[z,\xi]=0 .
\end{equation}
Indeed naturality and \eqref{iia:swap}, together with transposition of
a coefficient by coevaluation and evaluation, identify multiplication on
either side of any geometric arrow. Matrices of degree zero use the
spectral tensor identity. The twisted Weil law for the determinant gives
$[n,\xi]=0$, by the logarithm on deep inertia, hence invariance under
finite inertia. On the other Frobenius eigenspaces the eigenvalue
equation is invertible, by the completed Cayley--Hamilton theorem; on
$V_+$ it reduces to $[z,\xi]=0$. The negative equation is the equation
of the chart in \eqref{pi:incidence-tests-1}.

\begin{proposition}\label{iia:infinitesimal}
Write $z=\sum_i z_ix_i$ in a basis $(x_i)$ of $\mathfrak k$. There is
an $H_0$-invariant polynomial in $n,\xi$, nonzero at $(N,e)$, such that
the localization of $A_c$ at it is even and, for every $a$ in this
localization,
\begin{equation}\label{iia:contraction}
          \sum_i z_i\,\mathcal L_{x_i}a=\sum_i(\mathcal L_{x_i}a)z_i=0 .
\end{equation}
Here the Lie derivative $\mathcal L_{x_i}$ includes the transport of
coefficients, and the identity holds while $z$ is still a variable,
before the evaluation \eqref{iia:matrixlocal} at the stationary pair.
\end{proposition}

\begin{proof}
By \eqref{iia:swap} the stationary cup product, also on an arrow with a
coefficient already present, acts by the insertion of
\S\ref{pi:positive-coordinate}. The regular coefficient and the descent
to the chart defining $A_c$ keep all finite coefficients and products.
Thus $A_c$ is the algebra of Corollary~\ref{pi:contraction} at the cover
$P$ chosen above. In particular the polynomial of that corollary can be
inverted on an open neighborhood of the specified pair. All coefficient
slots and products are still present, and the Lie derivative is taken
with $z$ free, before the substitution \eqref{iia:matrixlocal}. For a
rigid inner twist use its descent by \eqref{pi:rigid-matrices-4} and the
descended chart of
\S\S\ref{pi:rigid-matrices-s2}--\ref{pi:rigid-matrices-s3}. The extra
central directions have zero field on endomorphisms, so the resulting
contraction is exactly \eqref{iia:contraction}. By the spectral tensor
identity the $z_i$ are central functions of degree zero on $A_c$, also
after localization, so the two forms of \eqref{iia:contraction} agree.
\end{proof}

Thus \eqref{iia:contraction} is the identity of
Corollary~\ref{pi:contraction} in the present notation, with the
variable $w$ there equal to $n$, with $e_A=e$, and with the basis
$(Y_i)$ there written $(x_i)$; its first form is the
left-multiplication identity of that corollary. We use the
right-multiplication form when we apply it to the cyclic fiber module
$\mathcal H_c$ of \S\ref{iia:difference}, whose right action is
essential; the corresponding scalars need not be central on
$\mathcal H_c$. The localizing polynomial, the polynomial $p(w,\xi)$
of that corollary taken at $w=n$, is not the denominator $g$ of
Lemma~\ref{iia:rightrelation}, which clears the finitely many
denominators of a constructed class and its relations.

\subsection{The second difference on the cyclic fiber}\label{iia:difference}

\emph{The right action.} Use the functor $\mathcal U$ of the moving
cyclic fiber \eqref{iia:fib} on the active category of bundles,
including the unit and both comparison homotopies. Keep the same
regular stationary coefficients in the maps $P\to\mathcal U(T_V P)$, and
write $\mathcal H_c$ for the even cohomology on the chart. For an even
stationary arrow $a:P\to T_{V'} P[j]$ the right action on such a map $c$ is
\begin{equation}\label{iia:right}
                        c\,a=\mathcal U(T_V a)c .
\end{equation}
This action commutes with the return on the fiber, by functoriality in
its whole argument. Thus the polynomial relations on $P$ and the right
localization operate on the exact sequences. There is no need to move
$T_{V'}$ through an enhanced cyclic diagram.

\emph{The return.} Use the ideal
\[
             I_*=(n-N,\ \xi-e,\ z\bmod\mathfrak h_0)
\]
in the algebra \eqref{iia:ring}. Take a deep power of $u$ killing the
finite inertia, including the diagram action. The cyclic differential
on geometric cohomology with the whole moving $\mathfrak a$ is
$\exp(t_\ell(u){\rm ad}\,n)-1$, which is equivalent to ${\rm ad}\,n$ by
nilpotence. On geometric source values, and on representatives of the
last, twisted edge in first cohomology, the return acts by
\[
                       \Ad(\theta(\Fr)\exp z)=\Ad(\theta(\Fr))\exp({\rm ad}\,z).
\]
Indeed on coinvariants the transfer sum is $q_v$ and cancels the twist.
Denote the actual local return on $\mathcal H_c$ by $F_{\rm loc}$.

\begin{lemma}\label{iia:rightrelation}
There exist an $H_0$-fixed class $\gamma$ before right localization and
an invariant denominator $g$, nonzero at $(N,e,0)$, such that
\begin{equation}\label{iia:rightsquare}
 \operatorname{lead}(\gamma)\equiv(-h_*g/2,g)\pmod {I_*},\qquad
          (F_{\rm loc}^{\,r}-1)^2 \gamma\in \mathcal H_c I_*\qquad(r\ge1).
\end{equation}
\end{lemma}

\begin{proof}
\emph{Step 1: the leading pair.} The leading entry and the
stabilizer sections lifted below have to lie in
$\mathfrak k_{\rm eff}=\mathfrak k\cap\mathfrak a$, since the cyclic
edge has the coefficient $\mathfrak a$. We have
\[
 \mathfrak k=\mathfrak k_{\rm eff}\oplus(\Lie Z(H))^{\eta,\theta(\Fr)},
\]
and the second summand acts trivially on $\mathfrak a$. Hence the
projection to $\mathfrak k_{\rm eff}$ is $H_0$-equivariant, does not
change the brackets with $n$ and $\xi$, and fixes $-h_*/2$. In
particular $\mathfrak k_{\rm eff}$ still maps onto the tangent spaces
of $O$, and the kernel of this map, which we call the
\emph{stabilizer bundle} in this proof, is a vector bundle: the
stabilizer bundle of the full $\mathfrak k$ is its direct sum with the
constant bundle $(\Lie Z(H))^{\eta,\theta(\Fr)}$. The full
$\mathfrak k$ is kept for $z$ and in \eqref{iia:contraction}. On the
principal open subset of Proposition~\ref{iia:infinitesimal} inside
$O$ choose an $H_0$-equivariant solution
\[
            [n,\alpha]=0,\qquad [\xi,\alpha]=\xi,\qquad \alpha(N,e)=-h_*/2
                          \qquad(\alpha\in\mathfrak k_{\rm eff}).
\]
The bundle of solutions with right side $w\xi$ surjects onto the line
of $w$, by transitivity. Split on the affine open subset, adjust the
prescribed value by a section of the stabilizer bundle, and average.
On geometric columns the operations are $\xi$ and $[\xi,-]$ on
polynomial entries, by \eqref{iia:swap}. Evenness gives a unique lift
of $\alpha$ through the even cyclic edge, and the obstruction to the
bracket equation with unit one lies in a zero group, since it is in the
first column with odd coefficient. Lift to an invariant class
$\gamma_0$ in the localized fiber, by reductive exactness. The same
argument lifts sections of the stabilizer bundle with zero unit.

\emph{Step 2: the first difference.} The first component of the leading
value of $(F_{\rm loc}-1)\gamma_0$ is $(\exp({\rm ad}\,z)-1)\alpha$, since $\theta(\Fr)$
fixes $\mathfrak k$. It is a section of the stabilizer bundle, by
\eqref{iia:ring}, since ${\rm ad}\,z$ preserves $\mathfrak a$, and it
is zero modulo $I_*$ by the prescribed value.
The bundle is locally free, so we may subtract lifts of sections
multiplied on the right by generators of that ideal. The exact
sequences and evenness on the whole moving space now give
\[
        (F_{\rm loc}-1)\gamma_0=w+\operatorname{edge}(y),\quad w\in \mathcal H_c I_*,
                     \quad y\in(\mathfrak a\otimes A_c)^{H_0}.
\]
All groups in this calculation are localized. On the sum of the
eigenspaces of $\Ad\theta(\Fr)$ for eigenvalues other than one, the operator
$\Ad(\theta(\Fr)\exp z)-1$ is invertible, by invariant completion. Subtract
$\operatorname{edge}((\Ad(\theta(\Fr)\exp z)-1)^{-1}y_{\ne1})$ from $\gamma_0$. This changes
no leading value and removes precisely that term. The operation is
performed on representatives, since $n$ can change the Frobenius
eigenspaces.

\emph{Step 3: the eigenvalue one.} For the remaining component $y_1$,
decompose $z=z_r+z'$ equivariantly, with $z_r\in\mathfrak h_0$ and the
entries of $z'$ in $I_*$. Infinitesimal invariance under the constant
generators of $\mathfrak h_0$, and then \eqref{iia:contraction}, give
\[
  ({\rm ad}\,z_r\otimes1)y_1
    =-\sum_i(1\otimes\mathcal L_{x_i})y_1(z_r)_i
    = \sum_i(1\otimes\mathcal L_{x_i})y_1 z'_i .
\]
Thus $(\Ad(\theta(\Fr)\exp z)-1)y_1\in(\mathfrak a\otimes A_c)I_*$; the exponential is a
polynomial with completed invariant coefficients, by the
Cayley--Hamilton theorem. A second application of $F_{\rm loc}-1$ proves the
relation on the right for $r=1$, with $\gamma$ the corrected class.
Clear the finitely many denominators, also in the equalities, by
averaging coefficient tensors. Since $F_{\rm loc}$ commutes with right
multiplication, factoring $F_{\rm loc}^{\,r}-1$ proves the assertion for all powers
with the same choice.
\end{proof}

\subsection{Pairing with the global input}\label{iia:balance}

\emph{The contraction pairing.} Start before completion, on finite sums
of principal test objects. For $c:P\to\mathcal U(T_V P)$ and
$f:P\to T_{V^\vee}\mathcal A_0$, use the mate $f^\#:T_V P\to \mathcal A_0$ of $f$ and
contract: $\langle f,c\rangle=\mathcal U(f^\#)c$, in the order
$f\otimes c$ with graded signs. This is enriched composition, so it factors through cohomology.
The moving return acts on $c$ with $f$ unchanged, while all old
operations act through $f$, by Proposition~\ref{iia:enhanceddisc}. For
the extra coefficient $V'$ in \eqref{iia:right} let
$f^\#:T_VT_{V'}P\to\mathcal A_0$ be the enlarged mate, with shifts
understood. Functoriality in the whole stationary input gives
\[
        \langle f,c\,a\rangle=\mathcal U(f^\#\circ T_Va)\,c .
\]
Before the mate is taken in the remaining $V$, the new input is
\[
 P\xrightarrow a T_{V'} P[j]\xrightarrow{T_{V'} f}
 T_{V'} T_{V'^\vee}T_{V^\vee}\mathcal A_0[j]\xrightarrow{\rm ev}
                                      T_{V^\vee}\mathcal A_0[j].
\]
Thus a polynomial acting on the right acts on the input first.
Naturality, \eqref{iia:swap} and the comparison of the independent Weil
actions on the legs give the original matrix on the indicated slot, since the evaluation
pairs its coevaluation tensor with that dual. There is no inverse Weil
argument. The same calculation with a free output gives the leading
geometric values.

\emph{The completed Hecke algebras act.} We check that the completed
Hecke algebras really act here. The two scalar actions on compact maps,
from the inner and the outer copy of $P$, agree on geometric
cohomology, by the spectral tensor identity. They agree on the graded
pieces for the two cyclic columns, and hence, by the exact sequence of
the fiber, a fixed power of the diagonal ideal of $R\otimes R$ kills
the cohomology of the fiber, where $R$ is the invariant scalar ring of
finite type of the local component. The quotient is finite over either
copy, by monomials of bounded degree in the differences of algebra
generators. Extending scalars on the inner end therefore extends the
other action canonically, by cofinality of the two adic filtrations on
that finite algebra. We may apply both projectors, including a
Bernstein factor over the finite scalar map of \S\ref{pi:finite}. This
does not complete an infinite cohomology module by inverse limits.

\emph{Finite reduction on the global input.} On the global input the
scalar germ acts by the restriction in \eqref{iia:matrixformula}, also
with extra coefficients. The maximal ideal pulls back to invariant
series with zero constant term, so a power of it kills each finite list
of our inputs, by \S\ref{iia:nondiv}. The right scalar extension in the
contraction is therefore a finite reduction on the input first. In
detail, take actual representatives as in \S\ref{iia:leading}. Every
relation on this power torsion holds after finitely many last
insertions. Pair before completion, and take the limit with only $s_o$
and the selection by the return at $o'$. The last insertion, the
simultaneous rotation of the legs at $o'$, the level maps, the old test objects and the
moving return commute in the required squares on this local middle
group, since the first four are morphisms of $\mathcal A_0$ over the unchanged
active pair; this simultaneous rotation scales the transition as
already calculated. This proves independence of the representatives.

\emph{The central quotient.} Let $\zeta\in Z(G)(F_v)$ be a central
translation at the active place, acting by $\zeta_Q$ on each local
object $Q$ in the convention of \S\ref{iia:functional}. Its natural
automorphism of local bundles commutes with the Hecke functors, with
both insertions and with their comparison paths, and hence with
$\mathcal U$, by passage to the two finite limits. Naturality at $c$
and the mate identity give
\[
 \mathcal U\bigl((f \zeta_P)^\#\bigr)c
 =\mathcal U(f^\#)\,\mathcal U(T_V \zeta_P)\,c
 =\mathcal U(f^\#)\,c\,\zeta_P .
\]
The other components act through the stationary input, where the same
assertion follows by composition. This proves equivariance before
completion, also for the finite reductions just used. We take
coinvariants on the values: at each finite list of levels, first for a
common power supported off the graphs and then by the remaining finite
average, as in \S\ref{iia:functional}. Refinements are made in the
central quotient at a common deeper level. The induced sums on the
orbits of degrees compute the derived coinvariants.

\emph{The evaluation.} On the chart the evaluation is exactly
\[
                (\eta,n,\theta(\Fr),\xi,z)=(\eta,N,\theta(\Fr),e,z_0+(\deg v)X_0).
\]
Indeed the global exponential is one on inertia and commutes with both
Jordan factors of Frobenius. The chart and the logarithm of
\S\ref{pi:diagonal-frame} are functorial under this substitution, which
is polynomial on each power torsion module. Every finite-dimensional
representation of $K_\theta$ is a summand of the restriction of a
representation of $H$, by lifting matrix coefficients and taking finite
spans of translates. Transport the projection to the closed semisimple
orbit $H/K_\theta$ of the tuple and lift it to equivariant polynomial
matrices, by exactness. On the germ their pullbacks by the chart are
spectral entries with completed scalar coefficients, by finite
generation of covariants. Hence they also act in the preceding
contraction, independently of the chosen summands. Induce across the
components of $L$ for the Weil actions on the legs.

\begin{proof}[Proof of Lemma~\ref{iia:correction}]
\emph{Step 1: the auxiliary input.} Choose a finite $K_\theta$-space $U'$ of
framed classes containing the class $\gamma$ of \eqref{iia:rightsquare}.
Its inclusion gives a compact arrow with coefficient $(U')^\vee$. On the
global input use the extra $U'$ and the $D_\psi$-invariant tensor
\[
                  \gamma\otimes g_*^{-1}f,\qquad
                  g_*=g(N,e,z_0+(\deg v)X_0).
\]
The inverse of $g_*$ exists on the power torsion, since contracting the
nilpotent $z_0$ in $H_0$ gives the same constant value as at zero.

\emph{Step 2: the relations.} Use the full regular object first. For
each relation in products take finite coefficient spaces
simultaneously, and lift the invariant relation to an invariant tensor
by $H_0$-exactness. Transposing multiplication gives the successive
contractions just proved. Thus a right multiple of $I_*$ evaluates to
zero, by \eqref{iia:matrixlocal}, with no evaluation formula for its
left factor. Sum the original shifts before keeping degree zero. Indeed
the global diagonal cocharacter belongs to $K_\theta$. A polynomial entry of
degree $j$ evaluates only in function weight $-j$, since the matrices
commute with that cocharacter and the raising output has weight two. An
arbitrary compact arrow of degree $j$ with auxiliary input of weight
$u$ on $\mathscr P_\nu^0$ contributes relative degree $j+u$. This also
accounts for inhomogeneous relations after the pair is fixed.

\emph{Step 3: the lift.} The resulting lift has leading values
$(-h_*f/2,f)$ and zero second difference, by \eqref{iia:rightsquare}.
Every old row killing $f$ kills the auxiliary input, since its entries
act on the old coefficients and commute with $g_*$; thus its image is
zero on the contracted fiber. Injectivity on leading values before the
selection of the simultaneous parameter (\S\ref{iia:residue}) puts its
right end in the chosen generalized eigenspace. Apply
\eqref{iia:extension} and advance finitely many times to obtain the
required equalities on the right ends. Compatibility of the local
middle maps with the transition gives \eqref{iia:vanish} there.

\emph{Step 4: several bad places.} Finally, the product of the local
projectors at all bad places acts on the power torsion module of
\S\ref{iia:nondiv} by the finite scalar reductions just proved. It
commutes with the matrix entries, with $D_\psi$, with $X_0$ and with the
operations on coefficients, by functoriality in the level. The
projection in \eqref{iia:surjection} intertwines it, by convolution and
scalar reduction. This justifies \eqref{iia:indivisible} on the
selected summands. The projectors can be applied again to the solutions
\emph{after} the residue sum, so a corrected fiber at one bad place
never requires the completed projector at another. This proves the
lemma and completes the proof of Proposition~\ref{iia:var}.
\end{proof}
\space
\section{Ellipticity and the scalar isomorphism}\label{iia:zero}

This section completes the proof of the lifting theorem
(\S\ref{iia:proof}). It then shows that the scalar module $B_s$ computes
the discrete space exactly: the projection $P_s$ identifies $B_s$ with
$Z_s$, and the invariants of the simultaneous module with each
generalized eigenspace $Z_{s,\nu}$ (Theorem~\ref{iia:scalariso}). The
point of the proof is that a generalized eigenfunction whose adjoint
traces are those of a Langlands parameter of defect zero, and whose pairings grow
at most polynomially along every ray, is square integrable
(Proposition~\ref{iia:weak}); on proper Levi subgroups this needs only
a pure lift, not ellipticity. The identification holds both for the
Hecke eigensystems that occur and for those of parameters of defect
zero given in advance, and Part~IV uses it in both forms.

\subsection{Proof of the lifting theorem}\label{iia:proof}

\begin{proof}[Proof of Theorem~\ref{iia:forward}]
For each nonzero generalized eigenspace $Z_{s,\nu}$ take the projective
covers of \S\ref{iia:choice}. If $\dim\mathfrak d>0$, Proposition~\ref{iia:var}
and Lemma~\ref{iia:euler} imply $U[q_0]\subset q_0U$, contrary to
\eqref{iia:indivisible}. Thus $\mathfrak d=0$. The kernel of the
projection of $\Lie D$ to the effective Lie algebra is
$\Lie Z(H)^\Delta$. Hence \eqref{iia:elliptic} holds and the defect in
\eqref{iia:defect} is zero. Proposition~\ref{iia:criterion} and the
calculation on the central lattice give the stated uniqueness, purity
and continuity.

In \eqref{iia:matrixformula} the variable $X_0$ now takes values in
the zero space, so it vanishes even with nonreduced coefficients.
Consequently every invariant function of tuples acts by its value on
the whole open factor. Surjectivity in \eqref{iia:surjection}
transfers this assertion to the whole generalized eigenspace
$Z_{s,\nu}$, of arbitrary multiplicity. Apply
Proposition~\ref{iia:primary} and compatibility with the level. For
tori use the argument at the end of \S\ref{iia:weights}. Finite
central projections and the restoration of the degree twist give the
remaining normalizations.
\end{proof}

\subsection{Strict exponents under weak growth}\label{iia:strict}

The argument below on a proper rational Levi subgroup needs only a
pure Arthur parameter there, before ellipticity. It uses
Propositions~\ref{iia:primary}, \ref{iia:matrix} and~\ref{iia:surject}
for that Levi subgroup, with its own good places and central
normalization, and not the lifting theorem. This is why the
identification of \S\ref{iia:powers} holds also for a parameter given in
advance. The application to Levi subgroups is separate from the
induction on the semisimple rank in \S\ref{iia:forcing}, which applies
Theorem~\ref{iia:splitvalue} to proper Levi subgroups.

\begin{proposition}\label{iia:weak}
Suppose that the adjoint traces of the Hecke eigensystem $s$ at almost
all good places and on all components of $L$ are those of a semisimple
Langlands parameter of
defect zero. On one form $G^\xi$ let $u$ be a smooth generalized
eigenfunction for $s$ at a fixed level and with unitary central data;
here generalized means annihilated by a power of the ideal of the
character at each good place, the power being allowed to depend on the
place. Suppose that the pairings of $u$ with compact sums grow at most
polynomially along each outward ray, on every translate of every
compact section. Then every exponent of $u$ along a proper parabolic
subgroup is strict, and $u$ is a discrete eigenfunction.
\end{proposition}

\begin{proof}
\emph{Reduction to the constant terms.} Use all compact flags. In a
Levi coordinate $l\in M(\A)$ the normalized constant term paired by these tests is
\[
 c_Pu(lk)=\delta_P(l)^{-1/2}
                  \int_{N(F)\backslash N(\A)}u(nlk)\,dn
\]
by unfolding with the mass convention of \eqref{iia:mass}. The joint
spherical span is finite, by taking a power quotient for the transpose
character at a split place in Lemma~\ref{iia:reduction}. The same
lemma on compact sections before division by $\Xi$, using all refinements
in the Levi subgroup, gives finite joint spans of the commuting
invertible central shifts of these terms. Polynomial projections in one
shift exclude each root of modulus greater than one, by testing a
nonzero coefficient. If all the inequalities are strict, the finite
cover and the binomial argument of Proposition~\ref{iia:point} give
square summability, and normality gives actual eigenvalues.

\emph{A maximal unitary component.} Otherwise an exponent has modulus
one on an omitted ray. The corresponding maximal parabolic term has a
nonzero such component by transitivity, since further constant terms
commute with this shift. Choose a proper $R=MU$ having a nonzero
component unitary on \emph{all} its omitted rays, with as many such
rays as possible. Project to a joint eigenvector for the central shifts
in its span by polynomials and take a nonzero compact flag slice. The
chosen rays and the original central lattice span a lattice of finite index in
the central degrees of $M$. Extend the unitary degree character by
extracting roots and divide by it, then use the finite degree-zero
central quotient to take a nonzero character component.

All further constant terms of this Levi function are strict. Indeed a
positive multiple of a further Levi ray differs from a positive
multiple of the corresponding ambient ray by old central directions,
by pairing with Levi simple roots. These directions have modulus one.
Transitivity supplies weakness on the ambient ray. Equality would give
a nonzero component unitary on the old rays and this additional one,
already on the intermediate parabolic subgroup omitting just these
roots. Taking further terms, shift polynomials and flag slices cannot
create an exponent on those directions. This contradicts maximality.
For different levels take a common refinement on the flag chart. The
two modulus characters multiply, so no additional normalization
enters.

\emph{The Levi function is discrete.} We check finiteness before using
the strict criterion on this Levi subgroup. The normalized constant
term intertwines by Satake restriction, by the Iwasawa decomposition
and integration over the radical. At a split place outside the flag
support the Levi spherical algebra is finite over that image by the
finite Weyl quotient. Untwisting translates the spectrum
isomorphically. Thus our function has finite Levi spherical span. The
strict estimates put it in the Levi Hilbert space, by the binomial
argument on a finite quotient as in Proposition~\ref{iia:point}. There
its spherical span is a sum of Hecke eigenspaces by normality, giving
Levi discreteness by the same proposition. Split into Hecke
eigensystems and restore the unitary twist. Away from the finite
supports the flag representative is the identity, so every nonzero
such summand induces $s$ at almost all places, including the other
pinned components.

\emph{Contradiction.} Include the Levi vector by zero in its full
rational sum and take any nonzero generalized eigenspace of the
excursion operators at those Hecke eigenvalues. Apply
\eqref{iia:surjection} to it for the Levi subgroup, using
Theorem~\ref{iia:splitvalue} for that group. The raising locus on its
factor is nonempty, so Proposition~\ref{iia:matrix} shows that its
Langlands parameter is that of a pure Arthur parameter of the Levi
subgroup in the chosen realization; for a torus this follows from the
finite quotient by the degrees. This parameter need not be elliptic
for the Levi subgroup. Its image under the dual Levi
inclusion, with the unitary twist, remains pure, with reductive
arithmetic closure, by adjoining the commuting torus. For the
Langlands parameter $\eta$ of the image, the invariant connected center
of the dual Levi subgroup centralizes the whole image parameter, giving
\[
        d(\eta)\ge\dim A_M-\dim A_G>0 ,
\]
where $A_M,A_G$ are the maximal rational split central tori. This
follows by duality of rational character spaces for the stable Levi
type. Lemma~\ref{iia:density} and \eqref{iia:defect} give defect zero
by equality of the adjoint traces, also for a twist that is continuous
only on fixed degrees. This contradiction excludes equality.
\end{proof}

\subsection{The scalar isomorphism}\label{iia:powers}

\begin{theorem}[Scalar isomorphism]\label{iia:scalariso}
Let $s$ be either a Hecke eigensystem occurring in the discrete
spectrum, or the Hecke eigensystem given by the classes at the good
places of a semisimple Langlands parameter, given in advance in the
$\Xi$-invariant normalization, which has defect zero and whose
projection to $H_{\rm ab}$ on the identity component has finite image.
At fixed level, for every $b\ge1$ there are
canonical isomorphisms
\begin{equation}\label{iia:iso}
       B_s\ \xrightarrow{\sim}\ B_s/\mathfrak m_o^b B_s
                          \ \xrightarrow[\ P_s\ ]{\sim}\ Z_s .
\end{equation}
They intertwine all excursion operators. In particular for each
occurring simultaneous parameter $\nu$,
\begin{equation}\label{iia:empty}
             (\mathscr P_\nu^0)^{D_\psi}\simeq Z_{s,\nu}.
\end{equation}
The right side includes both cuspidal and residual contributions. For
a Langlands parameter given in advance the theorem includes the case
$Z_s=0$. The spaces $Z_{s,\nu}$ in \eqref{iia:empty} are indexed by
the simultaneous parameters $\nu$ that occur over $s$.
\end{theorem}

\begin{proof}
\emph{The setup applies.} A reference parameter of defect zero is
needed for the auxiliary choices. For a Hecke eigensystem that occurs,
Theorem~\ref{iia:forward} provides it; for the Hecke eigensystem of a
given parameter, Proposition~\ref{iia:criterion} provides it directly.
The split triples of \eqref{iia:splitfactor} then follow by taking the
semisimple parts of the commuting factors. We use this reference for
the choice of the split places and for the weight bound of
\S\ref{iia:functional}, also when $Z_s=0$. The flag argument of
\eqref{iia:rows} uses only these classes and the completed finite
coefficient spans; in particular compactly supported inputs surject
onto the middle term by finite reduction. The proof of the growth
bound in Proposition~\ref{iia:surject} uses only the good components on
the open set and works with the same reference. If $Z_s\ne0$,
\eqref{iia:surjection} gives the surjection onto $Z_s$, and
Corollary~\ref{iia:supplied} gives the scalar action on each
generalized eigenspace; if $Z_s=0$ we use the zero projection. Thus for
a given parameter neither the variation argument nor the lifting
theorem is used.

\emph{Injectivity.} Pull back a functional on the middle term and write
it as $[a,u]$ on compact inputs in the basis of unit vectors. Its
Hecke eigensystem is, in the generalized sense, $s^\vee$, by inversion
of tests. To check the adjoint traces, at a good place with Borel
subgroup $B=TN$ the normalized transform satisfies
\[
  \delta_B(t)^{1/2}\int h(n^{-1}t^{-1})\,dn
       =\delta_B(t)^{-1/2}\int h(t^{-1}n')\,dn',
        \qquad n'=tn^{-1}t^{-1}.
\]
Thus the torus variable is inverted on the given Frobenius component. The
adjoint trace on that component is unchanged: the Cartan term is constant,
root spaces permuted in cycles of length greater than one contribute
zero, and the fixed roots come in opposite pairs with equal pinned
signs by invariance of the pairing. Consequently
Proposition~\ref{iia:weak}, with the growth bound just recalled,
applies on every form $G^\xi$ and shows that $u$ is a discrete
eigenfunction. Then $\overline{u}\in Z_s$
by the star identity for Hecke eigenvalues in the real basis of unit
vectors. Consequently $[a,u]=[P_s a,u]$. Every functional factors
through $Z_s$, which proves injectivity for every $b$.

\emph{Conclusion.} The transition maps are compatible, and $B_s$ is
finite over the complete base. Taking the inverse limit gives
\eqref{iia:iso}; in particular $\mathfrak m_o B_s=0$. The intertwining
follows on compactly supported functions by \eqref{iia:pass}, and taking the summand of
the simultaneous parameter gives \eqref{iia:empty}. For a torus the
raising condition is empty, so $B_s$ is just the module of compactly
supported functions with the Hecke eigensystem $s$ selected; use diagonalization on
the finite quotient modulo $\Xi$.
\end{proof}

These isomorphisms identify the scalar computations for different
admissible auxiliary choices, since they induce the same maps on
compactly supported functions. They commute with the finite projections for central lattices and with
retractions between levels. On shrinking the open set use pullback of
a simultaneous parameter. Dropping a Hecke generator alone could
enlarge an eigenspace.
\space
\section{Separating the Langlands parameters over one Hecke eigensystem}\label{iia:separation}

Example~\ref{iia:collision} shows that individual Frobenius classes can
leave several semisimple Langlands parameters over one Hecke
eigensystem. This section shows that
a single excursion operator, built from one tuple of Frobenius
elements, separates all the simultaneous parameters over that
eigensystem (Proposition~\ref{iia:onetuple}).

A Langlands parameter $\sigma$ has a \emph{semisimplification}
$\sigma^{\rm ss}$: degenerate $\sigma$ by conjugation along cocharacters
of $H$ until the $H$-orbit of a tuple of values spanning its linear
image is closed. Step~1 of the following proof shows that
$\sigma^{\rm ss}$ is a semisimple Langlands parameter with the same
simultaneous invariant functions as $\sigma$, unique up to conjugacy.
The semisimplification need not be conjugate to $\sigma$, and the
invariant functions see only $\sigma^{\rm ss}$.

\begin{proposition}[One tuple suffices]\label{iia:onetuple}
Fix a closed faithful representation $L\hookrightarrow\GL_N$ and a
Hecke eigensystem. There is a tuple of $N^2$ Frobenius elements at good
places, in a common frame, with the following property: two Langlands
parameters with this eigensystem at almost all good places have the
same values of all simultaneous invariant functions on the tuple if and
only if their semisimplifications are conjugate. In particular the
tuple separates all the semisimple Langlands parameters with this
eigensystem, even if further places are declared bad. In a fixed tower
of levels modulo $\Xi$ a single invariant function of such a tuple can
be used for all occurring Hecke eigensystems, with the tuple chosen
separately for each eigensystem.
\end{proposition}
\begin{proof}
\emph{Step 1: semisimplification.} Let $\sigma$ be a Langlands
parameter, and take a finite tuple of its values spanning the linear
span of its image in $\End(k^N)$. If conjugation by a cocharacter of
$H$ has a limit on this tuple, it has a limit on every matrix of the
image, by linearity, and on their inverses, since these also lie in the
image and the determinants are fixed. The limit is therefore a
homomorphism, still continuous in each degree, with the same components
of $L$ and the same simultaneous invariant functions. By the affine
Hilbert--Mumford criterion we may take such limits until the orbit of
the tuple is closed; each proper degeneration decreases the orbit
dimension. By \cite[Lemma 11.9]{VL} the new tuple generates a group
with reductive closure. Its generated matrix algebra is semisimple and
equals the span of the new image, so the new image acts completely
reducibly and its own Zariski closure is reductive. Thus the limit
$\sigma^{\rm ss}$ is a semisimple Langlands parameter. Two such
reductions of the same $\sigma$ are conjugate, by the uniqueness of the
closed orbit in the closure of the orbit of a common spanning tuple and
the linear expressions of the other matrices in that tuple. Indeed,
the further values adjoined to a spanning tuple are fixed linear
expressions in its entries, so the longer tuple lies on the graph of a
linear map that is equivariant for conjugation. This remains true
under specialization. A closed orbit therefore stays closed on
adjoining these entries, and the union of any two initial spanning
tuples serves for both reductions.

\emph{Step 2: one basis for the whole family.} If no Langlands
parameter has the given eigensystem, there is nothing to prove.
Otherwise choose a semisimple reference $\rho$ among them, for instance
the semisimplification of any one of them; it has the same eigensystem,
since the spherical classes are invariant functions of single
elements. After pullback to a common open set every semisimple
alternative is linearly conjugate to $\rho$, by
Lemma~\ref{iia:density} applied in the faithful representation; in
particular it factors through the same Weil quotient as $\rho$. By the
same lemma take a basis of the linear span of the image of $\rho$ among
conjugates of good Frobenius elements, avoiding any prescribed finite
set of places and using a fresh place for each successive element. Pad
the tuple to length $N^2$ and lift it once to the global Weil group.
Every expansion of an image matrix of $\rho$ in this basis holds with
the same coefficients for every semisimple alternative, so simultaneous
$H$-conjugacy on the tuple implies $H$-conjugacy of the parameters. The
generated matrix algebra is the full semisimple image algebra, so the
subgroup generated by the tuple acts completely reducibly and has
reductive closure, and the tuple has a closed orbit. Invariant
functions separate closed orbits. Hence two semisimple alternatives
with the same invariants on the tuple are conjugate. For arbitrary
Langlands parameters with the given eigensystem the invariants on the
tuple are those of their semisimplifications, by Step~1, and these
again have the given eigensystem; this proves the equivalence. The
chosen lifts are kept when further places are removed.

\emph{Step 3: a uniform bound.} Embed $\GL_N$ by the matrix and its
inverse in affine $2N^2$-space. Let $n_0\ge1$ bound the degrees of
equations for the finitely many components of $L$. Impose $gg'=1$ and
require for every $w$ that $(g\rho(w)g',g\rho(w)^{-1}g')$ lie in the
prescribed component. These equations have degrees at most $2n_0$, and
by Step~2 every semisimple alternative gives a point of this variety.
Each orbit of $H$ acting on the left and of the linear centralizer of
$\rho$ acting on the right is open in this variety. Indeed, in left
multiplication coordinates the tangent condition is that the class of
$X$ modulo $\mathfrak h$ be fixed by $g\rho g^{-1}$. An $L$-invariant
complement exists by reductivity, so $X$ is the sum of an element of
$\mathfrak h$ and a commuting matrix, and the smooth orbit already has
the full tangent dimension. Thus there are at most
\[
                            M_0=(2n_0)^{2N^2}
\]
semisimple Langlands parameters with the given eigensystem, up to
conjugacy. Indeed, the orbits are open and disjoint, so their number
is at most the number of irreducible components of the variety. To
bound the latter put $D=2n_0$ and $m=2N^2$, and for a reduced affine
algebraic set $Z$ put
\[
    B(Z)=\sum_{C}\deg(C)\,D^{\dim C},
\]
the sum over the irreducible components $C$ of $Z$. Initially
$B(\mathbb A^m)=D^m$. By Noetherianity finitely many of the equations
define the variety; impose them one at a time. Let the next equation
have degree $e\le D$. A component $C$ on which it vanishes identically
is kept, with its contribution. A component on which its zero set is
empty is discarded; its new contribution is zero. This covers in
particular a point at which the equation does not vanish and a nonzero
constant equation. In every remaining case $\dim C\ge1$ and $e\ge1$.
Homogenize the equation and intersect it with the projective closure
of $C$. Multiplication by the homogenized equation is injective on the
homogeneous coordinate ring of this integral projective variety, and
the difference of the Hilbert polynomials in degrees $s$ and $s-e$ has
leading term $e\deg(C)\,s^{\dim C-1}/(\dim C-1)!$. The resulting
effective Cartier divisor therefore has pure codimension one and
degree $e\deg C$, counted with multiplicities. Passing to the affine
open and discarding multiplicities, its affine components have
dimension $\dim C-1$ and degrees summing to at most $e\deg C$, so the
new contribution is at most
$e\deg(C)D^{\dim C-1}\le\deg(C)D^{\dim C}$. Discarding repeated
components and components contained in others only decreases the sum.
Thus $B$ never increases, and since every component contributes at
least one, the final variety has at most $D^m=M_0$ components.

\emph{Step 4: one function.} Take generators $f_1,\ldots,f_r$ of the
invariant ring on $L^{N^2}$. There are countably many occurring Hecke
eigensystems, by a countable cofinal sequence of levels and the finite
dimension at each level. For the tuple chosen for each eigensystem,
each pair of distinct semisimple classes excludes only finitely many
$t$ for which $\sum t^{i-1}f_i$ fails to distinguish them. Choose
$t\in\Q_\ell$ outside these countably many finite sets. The excursion
operators act by scalars on the generalized eigenspaces
(Theorem~\ref{iia:forward}), so polynomial interpolation in this single
operator, of degree $<M_0$, gives the projector onto any subset of the
simultaneous parameters over a given eigensystem.
\end{proof}
\space
\section{Arthur's character and the local components}\label{iia:restriction}

This section attaches to a pure elliptic global Arthur parameter
$\psi$ the two pieces of data that enter the Main Theorem in
Part~IV. The first is Arthur's character $\epsilon_\psi$ of $S_\psi$,
which we express through the middle cohomology of the adjoint
representation (Proposition~\ref{iia:character}). The second is, at each place
$v$, the local Arthur parameter $\psi_v$, its semisimple parameter,
and the maps \eqref{iia:groupmap} from $D_\psi$ to the local
centralizers, which are what the construction of the local arithmetic
kernels in Part~II needs (\S\ref{iia:localpoint}).

\subsection{Arthur's character}\label{iia:sign}

Take any pure elliptic global Arthur parameter $\psi=(\tau,\phi)$,
occurring or not. Put $j:Y\hookrightarrow X$, and let $\Fr_q$ be the Frobenius of
the original constants. Define
\begin{equation}\label{iia:line}
 \mathscr E_\psi=\det E,\quad
 E=H^1(X_{\overline{\F}_q},j_*\Ad\sigma_\psi)^{\mathrm{gen}\ \Fr_q=1}.
\end{equation}
Here $j_*$ is the underived direct image, with full inertia invariants
at the punctures. Shrinking within the lisse locus makes no change.
Arthur's character is defined through the adjoint representation
\cite[\S1.5]{introArthur}, \cite[\S4.6]{iiaGan}; over a function field
we use the root numbers of the complete curve. More precisely decompose
\[
           \Ad\psi=\bigoplus_{\rho,a} M_{\rho,a}\otimes \rho\otimes S_a,
                  \qquad S_a=\operatorname{Sym}^{a-1}k^2 ,
\]
where $\rho$ is irreducible arithmetic of weight zero. Use the
product of determinants of the orthogonal irreducible constituents
of $M_{\rho,a}$ with multiplicities for $a$ even, $\rho$ symplectic
and $\epsilon(1/2,\rho)=-1$.

\begin{proposition}\label{iia:character}
On restriction to $D_\psi$, and hence on $S_\psi$, one has, for $s\in D_\psi$,
\[
        \epsilon_\psi(s)=\det(s\mid E)
          =\det\bigl(s\mid\ker(\Fr_q-1\mid
                         H^1(X_{\overline{\F}_q},j_*\Ad\sigma_\psi))\bigr).
\]
No Frobenius semisimplicity is required.
\end{proposition}
\begin{proof}
Middle $H^1$ is the image of compact in ordinary $H^1$, by
localization for $j_!\to j_*$ and the edge injection for $Rj_*$.
For $\rho$ this image has weight one by \cite[Theorem 3.3.1]{iiaWII}
and duality. It pairs perfectly with the corresponding dual
group into $k(-1)$. Weight $i$ of the Arthur diagonal contributes
$\rho Q^{i/2}$ and hence cohomological weight $1+i$. Thus only
$i=-1$ contributes, once for each even $a$, giving on $D_\psi$
\[
       E=\bigoplus_{\rho,\ a\ {\rm even}} M_{\rho,a}\otimes
              H^1(X_{\overline{\F}_q},j_*\rho)^{\mathrm{gen}\ \Fr_q=q^{1/2}} .
\]
The invariant symmetric form on the adjoint pairs dual constituents.
The central Lie algebra contributes only $a=1$. Non-self-dual
pairs cancel by middle duality. For orthogonal $\rho$ the space
$M_{\rho,a}$ is symplectic and has determinant one. For symplectic
$\rho$ it is orthogonal, and its determinant is the product in
the definition since symplectic constituents and dual pairs
contribute one.

An irreducible symplectic $\rho$ has no geometric fixed vectors,
since otherwise it factors through the constant group and is
one-dimensional. Thus by trace formula and duality its complete
$L$-function is $\det(1-q^{-s}\Fr_q\mid H^1(X_{\overline{\F}_q},
j_*\rho))$. Middle duality pairs reciprocal normalized eigenvalues,
giving the functional equation with central sign $(-1)$ to the
order at $1/2$ by comparing first nonzero terms. This order is
the generalized multiplicity displayed above. This proves the
first identity. The invariant center acts trivially throughout.

On the weight $-1$ part the form $(x,[e_*,y])$ is alternating
and perfect by raising and invariance. After the arithmetic
twist it takes values in $k(1)$, so middle duality gives a
symmetric Frobenius-invariant form $\langle\ ,\ \rangle$ on cohomology. It is
nondegenerate on $E$ by reciprocal pairing. The nilpotent
$\log\Fr_q$ there is skew-adjoint. Hence $\langle x,(\log\Fr_q)y\rangle$
induces a nondegenerate alternating form modulo its kernel
$\ker(\Fr_q-1)$. This quotient has determinant one on $D_\psi$,
as required. This argument uses the raising vector, so the
restriction to the centralizer $D_\psi$ of $\psi$ is essential.
\end{proof}

\subsection{The local components}\label{iia:localpoint}

We record explicitly the input to the construction of the local
arithmetic kernel in \S\ref{pi:pair}. Fix the tame coordinate and the local lift at each
place. The argument of \S\ref{iia:pair} applies to any pure
Arthur parameter. Use the Deligne Weyl element to write $N_v$ as the
\emph{upper} nilpotent of $\gamma_D$, and put $\gamma_A=\phi$.
Both triples integrate in $H_{\rm der}$ and commute, since the
Lie algebras commute and the sources are connected. Write
$h_D,h_A$ for their diagonal cocharacters. Put $r_v$ equal to
the finite inertia part on inertia and $\theta_0$ on geometric
Frobenius. The semisimple parameter at $v$ is then
\begin{equation}\label{iia:diagonal}
 \theta_v=r_v\,h_D(|\cdot|^{1/2})h_A(|\cdot|^{-1/2}),
                 \qquad |\Fr_v|=q_v^{-1},\qquad
             (n,x)=(N_v,e_A).
\end{equation}
Indeed both gradings centralize the finite inertia, so removing
the diagonals preserves the Weil relation. The unipotent
Frobenius logarithm $z_v=z_0$ commutes with the finite inertia
and both triples, and with $\theta_0$. Explicitly for $i$ in inertia,
\[
 \sigma(i)=r_v(i)\exp(t_\ell(i)N_v),\qquad
 \sigma(\Fr_v)=\theta_v(\Fr_v)\exp z_v .
\]
The two exponentials generate a subgroup of a common unipotent
group normalized by the diagonal. Indeed $[z_v,N_v]=0$ and their
lines are preserved by the finite inertia and the semisimple
Frobenius. Both one-parameter subgroups lie in the local Zariski
closure, by density of the open tame coordinate for $N_v$ and
Jordan decomposition for $z_v$. Their product is therefore normal
in that closure and acts trivially on all simple constituents.
The semisimple parameter $\theta_v$ has reductive closure since its
inertia is finite
and a power of its semisimple Frobenius centralizes that inertia.
This proves the semisimplification assertion. The norm on $N_v$ is
$|\cdot|$ and that on $e_A$ its inverse. Thus the lowering
terminology of \eqref{iia:strings} uses the grading by $Q$.

The homomorphism $r_v$ commutes with both triples and is bounded in
the chosen complex realization. In the adjoint this follows from
the weight-zero construction and semisimplicity of $\theta_0$.
On a faithful representation the same monodromy filtration calculation
applies after restriction of the pure $\tau$ and decomposition
into Arthur types. Equivalently the adjoint bound together with
the bounded abelian projection gives the bound by the central
isogeny. Finite inertia and a power of the semisimple Frobenius
in a compact torus suffice. Central unitary twists preserve it.
At a good point $N_v=0$ and the Deligne triple is trivial.

With compatible local frames we obtain maps
\begin{equation}\label{iia:groupmap}
    D_\psi\longrightarrow Z_H(r_v,\gamma_D,\gamma_A,z_v)
                 \longrightarrow Z_H(\theta_v)_{N_v,e_A}.
\end{equation}
They are restriction and inclusion since every global joint
automorphism preserves the local construction. Changing the
coordinate rescales the inertia logarithm with the corresponding
diagonal conjugation. Keep $D_\psi$ before passing to the local
rigid groups and before any quotient by invariant central
elements. The pair $(n,x)=(N_v,e_A)$ of \eqref{iia:diagonal} is the point at which
the joint fiber $E_{\pi_v,\psi_v}$ of Part~II is taken, with the action restricted also for $z_v$.
Equation \eqref{iia:local} supplies the semisimple parameter. Comparing the resulting global arithmetic kernel with automorphic
multiplicities is the subject of Part~IV.

\space
\space
\space
\clearpage
\section{Square-integrable functions at a fixed level}\label{sec:mass}

\ifdefined\FullArticle
We now pass from the discrete spectrum to Fourier inversion on the
whole space at a fixed level. We first recall the point spectrum and
decay estimates of \S\ref{iia:ordinary}. Sections~\ref{sec:waves} and
\ref{sec:inversion} construct the Eisenstein transform from the actual
discrete spectra of the rational Levi subgroups, including their
residual parts. Section~\ref{sec:operators} compares the excursion
operators with constant terms and identifies their action on this
transform. These constructions use no classification of the discrete
representations by Arthur parameters.

We use the quotient, measures and central conventions of
\S\ref{iia:space}. For Fourier inversion alone one may work on a single
rational quotient. For the excursion operators we use the full sum
\eqref{iia:mass} over all origins, unless a smaller space is known to
be stable under them. At level $K$ we use repeatedly the evaluation
vectors, the orthonormal point basis and the inner product defined by
the masses,
\begin{equation}\label{eq:mass}
 \ip{k_x}{f}=f(x),\qquad k_x=\one_x/\mu_x,\qquad
 e_x=\sqrt{\mu_x}\,k_x,\qquad
 \ip{f}{h}=\sum_{x\in X_K}\mu_x\overline{f(x)}h(x).
\end{equation}
Compactly supported functions of level $K$ are the finite linear
combinations of the $k_x$, and $[f,h]=\sum_x\mu_xf(x)h(x)$ denotes the
bilinear pairing when one argument is compactly supported. The
pseudo-Eisenstein sums $I_P$, the constant terms $C_P$, the
normalized constant terms $\CT_P$ and the isometric central
translations $L_a$ of sections are those of \S\ref{iia:ordinary}.

For sums, duals and degree slices we use, as in \S\ref{iia:space}, the
effective lattice $\Xi/(\Xi\cap Z(G)(F))$ and write it again as $\Xi$.
A multiplier nontrivial on $\Xi\cap Z(G)(F)$ gives the zero space, by
rational invariance. Otherwise it factors through the effective
lattice, which $H_G$ embeds with finite index in $\Lambda_G$. One may
lift a basis of the effective lattice to the original central subgroup
and use the subgroup generated by the lifts throughout. Two lifts
differ by rational central points, which belong to every $\Gamma_\xi$
and to the rational points of every rational Levi subgroup. Thus the
quotients, the stabilizers, the masses and the translates on the
rational quotients are unchanged. The same convention applies to the
central lattices of the Levi subgroups.
\else
Let $F=\F_q(X)$ for a smooth projective geometrically connected curve over
$\F_q$, of arbitrary genus and characteristic $p>0$. Write $\A=\A_F$,
$G$ for a connected reductive $F$-group. We can begin with
any inner form. For a rational Levi $M$ put
\[
 H_M(m)(\alpha)=\log_q|\alpha(m)|_{\A},\qquad
 \Lambda_M=H_M(M(\A)),\qquad \alpha\in X^*(M)_F .
\]
Choose a central lattice $\Xi$ modulo rational central points on which
$H_G$ is injective with image of finite index. Use the trivial multiplier
first. We describe other central conventions in \S\ref{sec:changes}.

One may work on one rational quotient. For the arithmetic action the
default is the whole sum indexed by the finite set
$\Omega=\ker^1(F,G)$ of locally trivial torsors \cite[Theorem 1.3.3]{Conrad}.
Fix local frames integral almost everywhere, so the rational group of
the corresponding inner twist gives a subgroup $\Gamma_\xi\subset G(\A)$.
A point remembers its origin $\xi$. With fixed Haar measure and compact
open $K$ set
\begin{equation}\label{eq:mass}
 X_K=\coprod_\xi\Gamma_\xi\Xi\backslash G(\A)/K,\qquad
 \mu_x=\frac{\vol K}{|\Gamma_\xi\Xi\cap gKg^{-1}|}
 \quad(x=[\xi,g]),\qquad
 \cU_K=\ell^2(X_K,\mu).
\end{equation}
All inner products are linear in the second variable. Write $k_x=\one_x/\mu_x$,
$e_x=\sqrt{\mu_x}k_x$. Thus $\ip{k_x}{f}=f(x)$. Compact functions at
level $K$ are finite sums of point functions. Write $\cD$ for the
closed span of all irreducible closed subrepresentations upstairs
and $\cD_K=\cD^K$. We use right translation,
$R(g)f(x)=f(xg)$, and Haar probability for compact averaging.
A product level followed by averaging suffices for arbitrary $K$.

Use $A_K=C_c(X_K)$ and write $[\, ,\,]$ for the bilinear pairing
with the same masses. Take volume one on rational unipotent
quotients and let the other measures be compatible.
\subsection{Pseudo-Eisenstein sums and reduction theory}\label{iia:ordinary}

This subsection collects the reduction theory used for the discrete
spectrum and for Fourier inversion: pseudo-Eisenstein sums and
constant terms, the escape of deep translates into the ends
(Lemma~\ref{iia:reduction}), and the description of the discrete
space at a fixed level by one spherical Hecke algebra
(Proposition~\ref{iia:point}). Work on each summand $\xi\in\Omega$,
with the standard rational parabolic subgroups of the corresponding
inner twist. For $P=MN$ set
$X_P=N(\A)M(F)\Xi\backslash G(\A)$ and use
\[
 I_P b(g)=\sum_{\gamma\in P(F)\backslash G(F)}b(\gamma g),\qquad
 C_P f(g)=\int_{N(F)\backslash N(\A)} f(ng)\,dn .
\]
A compactly supported section on $X_P/K$ has compact lifts modulo the
rational radical, so the sum is locally finite and compactly supported on
the quotient. Unfolding gives
\begin{equation}\label{iia:unfold}
 [I_P b,f]=[b,C_P f]_{X_P},\qquad
 \ip{I_P b}{f}=\ip{b}{C_P f}_{X_P}.
\end{equation}
In the finitely many flag charts the quotient measure contains
$\delta_P(m)^{-1}dm$ and the induced flag measure. Write
$\CT_P f(m,k)=\delta_P(m)^{-1/2}C_P f(mk)$. Use central translations
of sections
\[
                  L_a b(g)=\delta_P(a)^{1/2}b(a^{-1}g).
\]
They are isometries. These conventions make normalized constant terms
and translations transitive under refinement. They also apply before
dividing by $\Xi$, in which case $I_P$ includes summation over $\Xi$.

Fix a good completely split place $o$ and let $R_o$ be its spherical
Hecke algebra. The \emph{normalized point function} of a point is its
indicator function divided by its norm. For each omitted simple root choose an integral multiple of its
relative fundamental ray of ambient degree zero. Evaluate all
these rays at an inverse uniformizer at one split place $u$, the
place used for translations; it may be chosen independently of $o$. Write
$a(n)=\prod_j a_j^{n_j}$ for
the resulting outward translations in the split center $A_M$ of $M$.

\begin{lemma}[Reduction and finite generation]\label{iia:reduction}
\begin{enumerate}[(i)]
\item For any finite list of normalized point functions of $X_P/K$,
the distinct sufficiently deep translates in the open face of $P$ sum
under $I_P$ to distinct normalized point functions of $X_K$. For
proper $P$ these escape every finite set.
\item Such families, for finitely many sections and finitely many
single points, cover $X_K$.
\item Along just one omitted ray the sums of any fixed compactly
supported section have bounded norm and escape.
\item Both $A_K$ and the spaces of compactly supported sections, even
before dividing by $\Xi$ in the latter case, are finite
$R_o$-modules.
\end{enumerate}
\end{lemma}

\begin{proof}
A deep translate has frames $n'ac$ with $c$ in a fixed compact set.
By approximation for the split radical choose representatives $n'$
in a compact set arbitrarily small away from $u$ relative to the
level. At that place $a^{-1}n'a$ tends uniformly
to one. The whole radical fiber thus gives one point at level $K$.

To check coincidences, take a rational generator $v$ of
$\bigwedge^{\dim N}\Lie N$ in the corresponding power of $\Lie G$.
This line is the full highest weight space along the open face, since
precisely the positive weight spaces enter. Its stabilizer in $G(F)$
is $P(F)$ by the Bruhat decomposition. In a coincidence
$n''a'c'=\gamma n'ac$, ambient degrees allow us to absorb finitely
many possible differences in $\Xi$ into the compact sets. If $\gamma\notin P(F)$, a minimal
nonzero lower weight component of $\gamma^{-1}v$ survives $(n')^{-1}$.
Its loss from the top weight is at least a positive multiple of
$d(a)=\min_j n_j$. A nonzero rational coordinate has product norm
one. Comparing the product norms after applying $c^{-1}a^{-1}(n')^{-1}$
and $(c')^{-1}(a')^{-1}$ to $\gamma^{-1}v$ and $v$, respectively, gives
\[
             \delta_P(a)^{-1}q^{c_0 d(a)}
                      \le C\delta_P(a')^{-1},\qquad c_0>0 .
\]
The reverse coincidence is incompatible with this at large depths. A
compact target is also impossible, since the norm of $(n'ac)^{-1}v$
tends to zero whereas a compact change of a nonzero rational vector
has a uniform lower bound. Thus coincidences are parabolic. The sum has
one contributing coset on its image and unfolding its square proves
the norm assertion.

Apply the Siegel covering \cite[\S3.4]{LL}. From any sequence of
distinct points extract a subsequence on which each simple coordinate
is bounded or tends to infinity. The latter coordinates specify $P$.
Ambient degrees are bounded modulo $\Xi$, and the ray lattice
has finite index in the relative degree lattice. Put the bounded
offsets and degree-zero torus representatives into compact sets.
Modulo the radical the left compact factor in the minimal parabolic
projects into $M$ and commutes with the divergent translations.
Removing them leaves only finitely many section points. This proves
finite coverage, since otherwise enumerating all deep families and
singletons would give a sequence missed by arbitrarily long initial
lists. For one ray sum first inside the corresponding maximal
parabolic, where the compactly supported section obtained is a finite
sum of normalized point functions. We may equally use the full lattice of cocharacters of
$A_M$ of ambient degree zero at $u$. Indeed it is a finite union of
cosets of the ray lattice. Absorb representatives into the original
finite list of sections and increase the depth by the largest
shift of a face coordinate. Identify coincident translates before
applying assertion (i).

On any Levi subgroup, cusp forms at a fixed level have common finite
support modulo the central lattice, by (i) for proper parabolic
subgroups. Before passing to the quotient by the central lattice this
holds in each degree. Compactly supported sections cuspidal in their
Levi subgroup, summed over all parabolic subgroups including $G$, span
the compactly supported functions. Indeed a linear functional on the
point basis is a function, by the bilinear pairing. If it kills these sums it kills all proper
sums by induction inside each Levi, transitivity and the finitely
many flag charts. It is then cuspidal, so pairing degree slices
with their conjugates gives zero. The same proof works with
degrees unrolled.

It remains to check finiteness on a space of cuspidal sections.
Unroll a basis of cusp forms on the quotient by the central lattice
over a free full lattice of central translations in $M$. After the
finite free enlargement to the degree lattice this is a finite sum of
Laurent families of degree twists of cuspidal eigenvectors. Indeed record a lift in degree $a$ by
its monomial, so translation by degree $d$ introduces exponent
$-d$ even across the chosen domain. The normalized action at $o$
is Satake restriction by radical integration. On each family the
map into the spherical spectrum has the form
\begin{equation}\label{iia:goodmap}
                   z\longmapsto [b\,j(z)]\in T/W_o ,
\end{equation}
where $b$ represents the fixed Levi value in a dual torus $T$ at
$o$ and $W_o$ is the absolute Weyl group. The homomorphism $j$
from the twisting torus has finite kernel, since pairing
rational characters with the split center has full rank and the
local degree multiplies it by $\deg o$. Translation by a fixed
Satake value followed by the finite Weyl quotient is finite onto
its image. This proves finiteness, also before the enlargement by
Noetherianity. Taking the compact quotients gives the claim.
\end{proof}

\begin{proposition}[Point spectrum]\label{iia:point}
The joint point spaces of $R_o$ give exactly $\cD_K$, which is finite
dimensional. At a fixed spherical character an eigenfunction is
square summable if and only if all exponents of its proper
normalized constant terms are strictly contracting on the
respective omitted rays. Write $Z_s$ for the joint eigenspace of the
spherical Hecke operators at the good places for a Hecke eigensystem
$s$, and $P_s$ for its orthogonal projection.
Then $P_s A_K=Z_s$, and the pseudo-Eisenstein sums from proper
parabolic subgroups project onto the residual part of $Z_s$. For
$z\in Z_s$ and a fixed compactly supported section $b$ on a proper
parabolic subgroup,
\begin{equation}\label{iia:decay}
   |[I_P L_{a(n)}b,z]|\le C_b(1+\textstyle\sum n_j)^N r^{\sum n_j},
                            \qquad r<1 .
\end{equation}
A compactly supported eigenfunction of $R_o$ is cuspidal.
\end{proposition}

\begin{proof}
Specialize $A_K$ and each full space of compactly supported sections
at
$x^\vee(h)=x(h^\vee)$, where $h^\vee(g)=h(g^{-1})$. Call the
resulting finite spaces $A(x)$ and $A_P(x)$. The bilinear pairing
identifies $A(x)^*$ with \emph{all} eigenfunctions of character
$x$. Summation descends to $I_P:A_P(x)\to A(x)$ and the shifts
act on its source. For each omitted ray let $E_{P,j}$ be the sum
of the generalized blocks of $L_{a_j}$ of modulus at least one.
The Hilbert point space is the dual of the finite quotient
\[
                   A(x)\Big/\sum_{P,j} I_P E_{P,j}.
\]
Indeed the pairings of a square-summable function with the
escaping families of bounded norm of Lemma~\ref{iia:reduction} tend
to zero.
On one generalized block these values are a polynomial times an
exponential, so the indicated blocks pair to zero. Conversely, binomial expansion
on the remaining joint blocks gives \eqref{iia:decay}. For a deep
normalized point function the absolute pairing is the absolute point
value times the square root of its mass. Summing the squared bounds over the
finitely many integer orthants of the cover proves square
summability. Unfolding identifies the roots appearing here with
the exponents of $\CT_P$ on the outward rays. A compactly supported
eigenfunction pairs eventually to zero on every such ray, hence
everywhere by the invertible recurrence. This proves cuspidality.

For finiteness of the set of $x$ observe that nonvanishing of this
quotient is semialgebraic. In finite presentations use nonzero
minors to select bases for the specialized spaces. The maps of
summation and the shifts have matrices on these charts by lifting
on generators. Quantify Jordan bases for the finitely many shifts
separately, impose the modulus and final rank conditions
and apply real quantifier elimination. The commuting normal operators
of $R_o$ give mutually orthogonal spaces in a separable Hilbert space, so
the set is countable. Projecting on real coordinates shows it is
finite.

The algebra $R_o$ is central in the Hecke algebra of level $K$. A
simple summand for the latter in the finite point space generates a
closed irreducible subrepresentation of $\cU$. Averaging its translates back to $K$ recovers
the summand, so an invariant orthogonal splitting either splits it
or misses its generators. Conversely, let $V$ be a closed
(topologically) irreducible summand with $V^K\ne0$. A nonzero closed
Hecke-invariant subspace of $V^K$ generates $V$ after translation and
closure, and averaging back to $K$ shows that it is all of $V^K$. The
spectral projections of the real and imaginary parts of every element
of the central star algebra $R_o$ preserve $V^K$ and commute with its
Hecke action, so each of them is zero or the identity there. Hence
$R_o$ acts on $V^K$ by scalars, and the finite calculation of the point
spaces already made gives $\dim V^K<\infty$.
This proves the assertion about $\cD_K$. The spherical Hecke algebras
at the other good places act by commuting normal operators. Density
gives surjectivity of $P_s$ on compactly supported inputs, and
unfolding identifies the annihilator of the proper pseudo-Eisenstein
sums inside $Z_s$ with its cusp forms.
\end{proof}
\space
\fi

\subsection{Strict decay at one split place}\label{sec:strict}

The discrete spectrum at a fixed level is detected by a single
commutative algebra. Fix a good completely split place $o$ and write
$B=R_o$ for its spherical Hecke algebra, a finitely generated
commutative $*$-algebra, central in the Hecke algebra of level $K$.
Let $u$ be the split place used for translations and
$a(n)=\prod_ja_j^{n_j}$ the outward translations of
\S\ref{iia:ordinary}. We restate the results
of that subsection in the form used for the transform.

\begin{proposition}\label{prop:strict}
The compactly supported functions on $X_K$, and the compactly
supported sections on $X_P/K$ for each standard parabolic $P$, are
finite $B$-modules, generated by the sums of sections cuspidal in
their Levi subgroups and their degree translates. At each level the
joint point spectrum of $B$ on $\cU_K$ spans the finite-dimensional
discrete space $\cD_K$. The joint point space at a given character is
the annihilator of the sums of all generalized shift eigenspaces of
modulus at least one on the ends. For every $f\in\cD_K$ and every
compactly supported section $b$ on a proper parabolic $P$,
\begin{equation}\label{eq:decay}
   |\ip{I_P L_{a(n)}b}{f}|
     \le C_{b,f}(1+|n|)^d r^{|n|},
   \qquad |n|=\sum_j n_j,\quad 0<r<1.
\end{equation}
The compactly supported vectors in a joint eigenspace of $B$ are
exactly its cusp forms.
\end{proposition}

\begin{proof}
Finite generation is Lemma~\ref{iia:reduction}, and the description of
the point spaces is Proposition~\ref{iia:point}. For \eqref{eq:decay}
apply \eqref{iia:decay} to the conjugate section, sum over the finitely
many Hecke eigensystems whose eigenspaces meet $\cD_K$, and take the largest
of the finitely many contraction ratios. A cusp form has compact
support modulo the center, by the finite covering of the ends in
Lemma~\ref{iia:reduction}. Conversely a compactly supported spherical
eigenfunction is cuspidal by Proposition~\ref{iia:point}.
\end{proof}

Let $P_{\disc}$ be the orthogonal projection of $\cU_K$ onto
$\cD_K$. Write $\cD_K=\cC_K\oplus^\perp\cR_K$, where $\cC_K$ is the
space of cusp forms and $\cR_K$ its orthogonal complement in the
discrete space. By \eqref{iia:unfold},
$\cR_K$ is spanned by the orthogonal discrete projections of all proper
pseudo-Eisenstein sums. In particular a residual vector is obtained
from compactly supported functions even though no compactly supported
eigenfunction represents it.
\space
\section{Eisenstein series and scattering}\label{sec:waves}

This section and the next prove Fourier inversion for $\cU_K$. We now
work on $X_K$ without excursion operators.
The spectral decomposition of $L^2$ by Eisenstein series is due to
Langlands \cite{Lan76}; M\oe glin and Waldspurger
\cite{MW} treat all global fields, including function fields, and
\cite[Definition 7.2.1 and Theorem 7.2.4]{LL} gives the inner product
formula over function fields in the usual orbit coordinates. For the
rational continuation we use Bernstein and Lapid \cite{BL}, whose
Theorem 2.3 includes the function field case. We give a proof on
the quotients $X_K$ that is adapted to evaluation at points.

Here is the idea. A \emph{wave packet} is the integral of Eisenstein
series against a square-integrable family of coefficients on the
unitary characters. The map from coefficients to wave packets is
bounded, and it intertwines the bounded Borel calculus of the
spherical algebra $B$. We construct one bounded function $U$ on the
spectrum of $B$ which acts on each piece of a wave packet as
multiplication by a character value $\chi\mapsto c\,\chi(l)^{-1}$,
that is, as a translation by an element $l$ of the central lattice
$L_M^0$ defined below. Its powers leave the norm of the wave packet
unchanged and push it into an end of the quotient, where the
quotient looks like the section space of the outgoing parabolic
subgroup and the norm is computed by Fourier series on the lattice.
Such a function must take the same value wherever two inducing data
have the same spherical character, and this is why $U$ is a function on
the quotient of the dual torus by the Weyl group. The present section
sets up the coefficients, the scattering operators, the exponents of
Eisenstein series on the ends and the function $U$; \S\ref{sec:inversion} carries
out the argument.

\subsection{The coefficient spaces and the measure}\label{sec:lattices}

Use the same place $u$ for translations as in
Lemma~\ref{iia:reduction}, and put
\[
\begin{aligned}
 L_M^0&=\{\lambda(\varpi_u^{-1}):\lambda\in X_*(A_M),\
                   H_G(\lambda(\varpi_u^{-1}))=0\},\\
 L_M&=\Xi\times L_M^0,\qquad \T_M=\widehat{L_M^0}.
\end{aligned}
\]
The product is direct, and the image of $L_M$ has finite index in
$\Lambda_M$, by the rational pairing with $A_M$. This choice respects
rational Weyl transport. Use the Haar probability measure $d\chi$ on
$\T_M$, regarding $\chi$ as trivial on $\Xi$. The coefficient
$V_P(\chi)$ is the space of $K$-fixed vectors in the normalized
induction from the \emph{entire} discrete spectrum of $M$, with
multiplier $\chi$ on $L_M$. It includes the residual spectrum and all
multiplicities. In flag coordinates a section has the form
$\delta_P(m)^{1/2}v(k)(m)$, with $v(k)(lm)=\chi(l)v(k)(m)$. Its norm
is the sum of the norms on the Levi quotients, weighted by the flag
densities of \S\ref{iia:ordinary}. This is exactly the norm of the section on a
fundamental domain for $L_M^0$ in $X_P$, since the two modulus factors
cancel. More explicitly, on the full section space the unitary lattice
transform is
\begin{equation}\label{eq:lattice}
 b\longmapsto b_\chi(g)=\sum_{l\in L_M^0}\chi(l)^{-1}
                  \delta_P(l)^{-1/2} b(l g),
\end{equation}
so that $b_\chi(lg)=\chi(l)\delta_P(l)^{1/2}b_\chi(g)$. This is Fourier
series on the orbits of the normalized point functions of $X_P/K$
under the isometric translations $L_l$. The discrete coefficient is a subspace of each
fiber, finite dimensional by Proposition~\ref{prop:strict}.

For flat coordinates pass to the finite cover
\[
 \widetilde{\T}_M=\widehat{\Lambda_M/H_M(\Xi)}
       \longrightarrow\T_M,\qquad
 \Delta_M=\widehat{\Lambda_M/H_M(L_M)} .
\]
A lift $z$ identifies the base coefficient with the new one by
$m\mapsto z^{H_M(m)}$. Include every component. Changing $z$ to
$z\eta$ for $\eta\in\Delta_M$ requires multiplying the base vector
by $\eta^{-H_M(m)}$. This is an isometry and may permute summands.
Probability pushes forward to probability. All uses of rational
functions on this cover refer to its complexification component by
component. In particular for $P=G$ the base is one point.

\begin{lemma}[Fourier series in stages]\label{lem:stages}
Let $M\subset L$ be standard Levi subgroups and $Q$ the parabolic
subgroup with Levi subgroup $L$. First take Fourier series on $L_L^0$
in the section space of $Q$, then the inner coefficient of $M$ in $L$,
retaining the outer flags. The result uses the same $M$-coefficients as
direct induction. Its measure on the multiplier torus, before Weyl
factors, is
\begin{equation}\label{eq:stages}
    \int_{\T_L}\int_{\chi|_{L_L^0}=\omega}
            F(\chi)\,d\chi_\omega\,d\omega
          =\int_{\T_M} F(\chi)\,d\chi ,
\end{equation}
where $d\chi_\omega$ is translated Haar probability on the fiber.
In particular there is no index factor in the squared norm.
\end{lemma}

\begin{proof}
The half moduli multiply, and the densities on the flags agree by
quotient integration in stages. The lattice generated by $L_L$
and the cocharacters of $A_M$ at $u$ with $H_L=0$ is a sublattice
$\Lambda'\subset L_M$ of finite index. Indeed over $\Q$ the
$L$-central directions split off by the pairing with rational
characters of $L$. The group $L_M/L_L$ is free since $A_L$ is a
subtorus of $A_M$.

For any inclusion of lattices $\Lambda'\subset\Lambda$ of index $d$, a
fixed multiplier on $\Lambda'$ has $d$ extensions. The space with that
multiplier splits orthogonally into the extension spaces by finite
Fourier series, also on the discrete part by centrality. A vector in
an extension space has squared norm $d$ times its $\Lambda$-norm when
measured modulo $\Lambda'$. For a compactly supported section write
$b_{\chi'}$ and $b_\chi$ for its two lattice transforms, with $\chi$
extending $\chi'$. Projecting $b_{\chi'}$ by the average of the
characters of $\Lambda/\Lambda'$ gives $d^{-1}b_\chi$, since its coset
sums in \eqref{eq:lattice} then run once over $\Lambda$. Hence
\[
   \norm{b_{\chi'}}_{\Lambda'}^2
    =\sum_{\chi|_{\Lambda'}=\chi'} d\,\norm{d^{-1}b_\chi}_{\Lambda}^2
    =\frac1d\sum_{\chi|_{\Lambda'}=\chi'}\norm{b_\chi}_{\Lambda}^2 ,
\]
the average over the $d$ extensions. This is exactly the conditional
probability in passing to the larger lattice.
Applying this with $\Lambda=L_M$ gives \eqref{eq:stages} by uniqueness
of Haar probability. The argument concerns only section norms and
applies before any spectral theorem for the ambient group.
\end{proof}

\subsection{The scattering operator}

Write $E_P(y,\chi)$ for the row of values at $y$ on $V_P(\chi)$
obtained by continuing the sum over $P(F)\backslash G(F)$ of the
section. We use the full global intertwining integral $S_{P'P}(w,z)$
for a rational Weyl identification $w\colon M\to M'$, including
rational pullback and the half moduli. In the convergence chamber it
integrates the section at $\dot w^{-1}ng$ over
$(N'\cap{}^w N)(\A)\backslash N'(\A)$, with the quotient of the
unipotent measures. We abbreviate it to $S(w,z)$. No scalar is removed
from the global integral.

We use \cite[\S2.2, the theorem of \S2.3, \S6.10 and \S\S9.5--9.6]{BL}. For
automorphic data these results give convergence far in the positive
chamber, rational continuation with a common denominator for all point
evaluations of a fixed flat section, functional equations, multiplication of
intertwining operators, and possible polar divisors on root
hyperplanes. Their constant term formula \cite[(6.17)]{BL} is first
used in the region of convergence. Their hypotheses hold here. The
inducing vectors are smooth and lie in a finite sum of admissible
discrete representations, since their spaces of fixed vectors are
finite dimensional at every level by Proposition~\ref{prop:strict}, with only finitely many
constituents at the input level. They have moderate growth. Indeed
their values are bounded by the norm times $\mu_x^{-1/2}$. In an affine
matrix embedding the entries of a rational stabilizer have poles
bounded by the divisors of the frame and its inverse plus a fixed
divisor, so Riemann--Roch bounds their number polynomially in the
multiplicative height, and a stabilizing central element has degree
zero. The
same argument applies to the finitely many flag levels. The intertwined
data remain in the transported discrete coefficient. In the region of
convergence the compact picture uses translations of the Levi functions
and rational conjugation; replacing their values by their Hilbert norms
gives a majorant by the convergent integral with constant Levi datum
deep in the chamber. Integrate in the closed Hilbert summand and then
take the $K$-fixed vectors of the output, a finite-dimensional space.
The inclusion continues by rationality, as one sees by checking finite
relations among the values at points.

\begin{lemma}\label{lem:scattering}
With $z^\#=\bar z^{-1}$ in unitary base coordinates we have
\begin{align}
 E_{P'}(y,wz)S(w,z)&=E_P(y,z),&
 S(w',wz)S(w,z)&=S(w'w,z),\label{eq:funceq}\\
 S(w,z)^*&=S(w^{-1},wz^\#).\label{eq:star}
\end{align}
The operators are regular and unitary on the whole unitary torus.
\end{lemma}

\begin{proof}
The first line is the cited functional equation. For \eqref{eq:star},
pair the integral with a target section of parameter $wz^\#$. Put
$N_w=N'\cap{}^w N$. The common integral of the product of the source
section at $\dot w^{-1}g$ and the conjugate target at $g$ is taken
modulo $N_w(\A)$, $M'(F)$ and the central lattice of the target. Its
multiplier under an element $l$ of that lattice is $\delta_{N_w}(l)$,
the modulus of $l$ on $\Lie N_w$, since
\[
            \delta_{N_w}(l)^2=\delta_{P'}(l)\delta_P(\dot w^{-1}l\dot w),
\]
the complementary root spaces occurring in opposite pairs. This factor
cancels the quotient density. Integrating first along
$N_w(\A)\backslash N'(\A)$ gives the forward pairing, and conjugating by
$\dot w$ and integrating first along the other radical gives the
reverse pairing. Rational transport preserves the normalized unipotent
measures. The Hilbert norm majorant and the Cauchy--Schwarz inequality
justify these integrations in the paired chambers, and
\eqref{eq:star} follows by continuation.

At a regular unitary point $z^\#=z$, so \eqref{eq:star} and
\eqref{eq:funceq} give $S(w,z)^*S(w,z)=S(1,z)=1$: the operator is
unitary there. On the cover each possible polar divisor has an
equation $z^\beta=c$. If it meets the unitary torus, the unitary points
are Zariski dense in each of its components, and a genuine pole at a
generic one contradicts boundedness on transverse unitary arcs. Cancel
these factors in the Laurent ring.
\end{proof}

\subsection{Exponents of Eisenstein series on the ends}\label{sec:exponents}

To see where an Eisenstein series lives on the ends of the quotient we
pair it with the escaping families of Lemma~\ref{iia:reduction}.
Write $W$ for the rational relative Weyl group and $W_L,W_M$ for
internal Weyl groups. For $Q=LV$ and a compactly supported section $b$
on $X_Q$ consider, for a flat section $v$,
\begin{equation}\label{eq:wavecoeff}
              \ip{I_Q L_{a(n)}b}{E_P(\chi)v}.
\end{equation}
The pairing is meaningful pointwise off the poles. Use minimal
representatives $w\in W_L\backslash W/W_M$ and let $J_Q$ be the set of
simple roots omitted by $Q$. Put
$J_w=\{j\in J_Q:w^{-1}a_j w\in A_M(\A)\}$.

\begin{lemma}\label{lem:exponents}
On a regular open set of full measure in the unitary chart,
\eqref{eq:wavecoeff} is a sum of finitely many expressions
\begin{equation}\label{eq:exps}
  c(\chi,v)
  \prod_{j\in J_w}\chi(w^{-1}a_j w)^{n_j}
  \prod_{j\notin J_w} n_j^{k_j}\lambda_j(\chi)^{n_j},
                       \qquad |\lambda_j(\chi)|<1 .
\end{equation}
The coefficients are linear in $v$ and bounded on compact subpatches
for each $b$, and the strict moduli $|\lambda_j|$ are uniformly below
one there. For $J_w=J_Q$ the term is the full transport by $w$ followed
by Eisenstein summation in $L$, with the outer flags retained. After
subtracting these full terms, the recurrence on any strictly interior
ray has only strict roots, also at unitary specializations where the
difference is regular.
\end{lemma}

\begin{proof}
Unfold \eqref{eq:wavecoeff}. In the double coset formula
\cite[(6.17)]{BL} the first operation on the source is the constant
term along $M\cap{}^{w^{-1}}Q$. The direction $w^{-1}H(a_j)$ is weakly
dominant in $M$ by minimality on the right, and central in the
intersection Levi subgroup. Unless it is central in $M$, it has a
positive coordinate on an omitted ray there: by the rational
decomposition into fundamental rays at the common place $u$, a power of
it is a product of nonnegative powers of such rays, at least one of
them positive, and an $M$-central translation. The normalized source
constant term satisfies a finite recurrence for these translations, by
the finite section modules of Proposition~\ref{prop:strict} evaluated at
the finitely many Levi spherical characters, and its contributing roots
are strict in each omitted direction by that proposition. Central
directions have unitary roots, and a direction in $J_w$ acts by the
character $\chi$ itself. The twists multiply the roots by
monomials. Normalized constant terms matter here: the two half moduli
of the refined parabolic multiply, and on the target central direction
the resulting modulus is $\delta_Q^{1/2}$, which is cancelled in
\eqref{eq:wavecoeff}. The translations are central for the last, inner
summation in $L$. These facts give the recurrences term by term in the
region of convergence. When $J_w=J_Q$ we have $wMw^{-1}\subset L$, and
the source constant term is the identity.

The passage to the unitary set needs care, because individual
intermediate expressions may be singular there. Subtract the separately
continued full terms. For each remaining $w$ let $D_{wj}(T_j)$
annihilate its term in the $j$th forward shift, using the source
recurrence just found. In each variable the least common multiple over
the rational function field annihilates the sum. So does
$\prod_w D_{w,j(w)}(T_{j(w)})$ for every choice $j(w)$, by continuation
from the region of convergence. Off the finitely many denominators and
nonidentical root collisions, split the commuting shifts into
generalized eigenspaces. A tuple of roots which belongs to no common
$w$ would make one of the displayed products invertible there, by
choosing a missing coordinate for each $w$. Thus each tuple has the
asserted form. The unitary roots are simple in the least common
multiple, since no strict root can agree with one on the unitary torus.
Solving on a finite recurrence grid gives the claimed coefficient
bounds. The fixed source recurrences and the common point denominators
allow the open set to be chosen independently of $b$. On an
interior ray use instead the product of the individual monic ray
polynomials, whose roots for each partial term have modulus strictly
less than one. This identity specializes without dividing by root
differences.
\end{proof}

\subsection{A common translation of all wave packets}\label{sec:shift}

Choose one $P$ per associate class and put $W_M^G=N_W(M)/W_M$. On
$\T_M$ this group acts freely off a null set, since its action on the
relative split center is faithful. A coefficient family satisfying
$a(w\chi)=S(w,\chi)a(\chi)$ can be integrated over a measurable
fundamental domain, dropping the factor $1/|W_M^G|$ in both the
integral and the squared norm. Decompose it on this domain according
to the spherical characters \eqref{iia:goodmap}, grouping equal maps. There are
finitely many after passage to local lifts, and distinct maps on a
connected chart agree only on a null set. At unitary twists they define
$*$-characters of $B$ by unitary induction.

Let $T$ be the dual torus at $o$ and $W_o$ the absolute Weyl group, as
in \eqref{iia:goodmap}, so that the spherical characters of $B$ are
points of $T/W_o$. Choose a Borel representative $s(t)$ of each orbit in $T/W_o$, for
example by lexicographic order in fixed coordinates. There is a
character $\alpha\in X^*(T)$ such that the bounded Borel function
\begin{equation}\label{eq:phase}
    U(t)=\frac{|\alpha(s(t))|}{\alpha(s(t))}\qquad\text{satisfies}\qquad
    U([t_0\,j(z)])=c\,\chi(l)^{-1},\quad |c|=1,
\end{equation}
piecewise on every proper chart, with $l\in L_M^0$ regular outside
$M$. Here $z\mapsto[t_0\,j(z)]$ is the map \eqref{iia:goodmap} of the
chart, $t_0\in T$ being its fixed Levi value. Indeed, on the part where
$s(t)=w_o(t_0\,j(z))$ the exponent is
$j^*w_o^*\alpha$, where $j$ is the homomorphism of
\eqref{iia:goodmap} from the twisting torus, here the identity
component $\widetilde{\T}_M^\circ$, into $T$; it has finite kernel.
Hence the
rational pullback
$j^*:X^*(T)\otimes\Q\to X^*(\widetilde{\T}_M^\circ)\otimes\Q$ is
surjective; on the lattices themselves it need not be. Thus the
forbidden root walls give a finite union of proper linear subspaces.
Choose an integral point outside them and multiply by a common positive
integer to descend all exponents through the finite
covers. Component offsets enter $c$. Resolve ties in a fixed order.

Conjugate $H(l)$ into the dominant chamber. The roots vanishing there
define a standard Levi subgroup conjugate to $M$, and the transport is
unique modulo its internal Weyl group. Apply \eqref{eq:funceq} to move
each piece to this standard parabolic subgroup, called its
\emph{outgoing} parabolic subgroup. The spherical character is
unchanged, and the transported $l$ is now strictly positive in its
face. We first use finite sums of measurable pieces contained in
compact regular subpatches, which are dense after discarding the null
sets. The same phase \eqref{eq:phase} applies even to pieces with
coincident spherical spectra.
\space
\section{Fourier inversion}\label{sec:inversion}

This section proves Fourier inversion on $\cU_K$: the discrete part
together with the Eisenstein transforms of one standard parabolic
subgroup from each associate class gives a unitary isomorphism onto
the scattering-invariant families, with synthesis given by integrating
the rows of Eisenstein values. Fix one standard parabolic $P=MN$ in
each associate class. Let $\cA_K$ be the Hilbert sum of the spaces
$L^2(\T_M,V_P(\chi))$ with the measures $d\chi/|W_M^G|$, and let
$\cS_K$ be its closed subspace of families satisfying
\[
             a_P(w\chi)=S_{PP}(w,\chi)a_P(\chi)
                         \quad(w\in W_M^G)
\]
almost everywhere. The finite descent of \S\ref{sec:lattices} is
understood. On the full rational sum take these families on each
origin. The term $P=G$ is $\cD_K$ with its norm.

\begin{theorem}[Fourier inversion]\label{thm:ordinary}
All the rows $E_P(y,\chi)$ of Eisenstein values are regular on the
unitary torus. For compactly supported $f$ define the analysis $\cF$
as the adjoint of the rows, and the synthesis $\cR$ by
integrating the same rows:
\begin{align}
  (\cF f)_P(\chi)&=\sum_{x\in X_K}\mu_x E_P(x,\chi)^*f(x),
                                                       \label{eq:F}\\
  (\cR a)(y)&=\sum_{[M]}\frac1{|W_M^G|}
              \int_{\T_M} E_P(y,\chi)a_P(\chi)\,d\chi .
                                                       \label{eq:R}
\end{align}
On a single origin the sum over $x$ runs over that origin; equivalently
one extends the rows by zero. Analysis extends to a unitary
isomorphism from $\cU_K$ onto $\cS_K$, with inverse $\cR$. On $\cA_K$
the operator $\cF\cR$ is the orthogonal projection
\begin{equation}\label{eq:average}
    a_P(\chi)\longmapsto
     \frac1{|W_M^G|}\sum_{w\in W_M^G} S(w,\chi)^*a_P(w\chi).
\end{equation}
In particular $\cR\cF=1$ on $\cU_K$, and
\begin{align}
  \norm f^2&=\sum_{[M]}\frac1{|W_M^G|}
                   \int_{\T_M}\norm{(\cF f)_P(\chi)}^2\,d\chi ,
                                                      \label{eq:planch}\\
 \frac{\one_{x=y}}{\mu_x}
   &=\sum_{[M]}\frac1{|W_M^G|}\int_{\T_M}
                     E_P(y,\chi) E_P(x,\chi)^*\,d\chi .
                                                      \label{eq:identity}
\end{align}
The integrals in \eqref{eq:R} converge absolutely at each point of
$X_K$ for every square-integrable family $a$. In \eqref{eq:F} the adjoint uses the entire
coefficient metric, including flags and multiplicities.
\end{theorem}

The proof occupies the rest of this section, except
\S\ref{sec:changes}. It has three steps. First (\S\ref{sec:isometry}),
the wave packets of proper parabolic subgroups are bounded; the common
phase $U$ of \eqref{eq:phase} preserves their norms and pushes them
into the ends, where a comparison with Fourier series on the section
space shows that the map to wave packets is isometric and that the
wave packets of different outgoing parabolic subgroups are orthogonal.
Square integrability of the rows then gives their regularity. Second
(\S\ref{sec:exhaustion}), the orthogonal complement of all the wave
packets is the discrete space $\cD_K$;
this is proved by induction on the semisimple rank, testing with
pseudo-Eisenstein sums that escape along one ray. Third, the two
compositions and the point identity follow formally.

\subsection{Isometry on wave packets}\label{sec:isometry}

Write $\mathcal W b(y)=\int E_P(y,\chi)b(\chi)\,d\chi$ for the
\emph{wave packet} of an input $b$ supported on one outgoing piece of
\S\ref{sec:shift}, extended by zero. We first show that $\mathcal W$
is bounded into $\cU_K$ on that piece. Test against
the families of Lemma~\ref{iia:reduction}. For a term of \eqref{eq:exps}
fix the strict indices $n'=(n_j)_{j\notin J_w}$. The other frequencies
$\prod_{j\in J_w}(w^{-1}a_j w)^{n_j}$ are distinct lattice elements
by linear independence. Bessel's inequality on $\T_M$ bounds the
squared sum of the integrals over those indices by
\begin{equation}\label{eq:bessel}
              C(1+|n'|)^d r^{2|n'|}\norm b^2,\qquad 0<r<1 .
\end{equation}
A local lift is used only in the amplitude, extended by zero to the
actual multiplier torus. Sum the strict indices and use Cauchy--Schwarz
on the finitely many singletons. This proves boundedness without a
bound near the excluded divisors.

The map $\mathcal W$ intertwines the generators of $B$, by the
eigenvalue equations of the Eisenstein series, which involve only
finitely many values at points. It therefore intertwines their bounded Borel
calculus, by the spectral theorem (or continuous approximation followed
by bounded monotone limits). Use the joint calculus on the union of
the compact joint spectra. In particular for every finite sum of
pieces the norm of the sum of their wave packets is unchanged when each
input is replaced, for the same integer $k$, by
\[
                       b_k(\chi)=c^k\chi(l)^{-k}b(\chi).
\]
In each term the Fourier indices are now translated by $-kH(l)$.
Unless
\begin{equation}\label{eq:cone}
       H(l)\in\sum_{j\in J_w}\R_{\ge0}\,w^{-1}H(a_j),
\end{equation}
the squared sum tends to zero as $k\to\infty$. For fixed $n'$ this
is the tail of one square summable Fourier series at distance at least
$k$ times the distance to the cone. Equation~\eqref{eq:bessel}
permits summation in $n'$. Each singleton tends to zero by Fourier
decay. If \eqref{eq:cone} holds, $H(l)$ and $wH(l)$ are both
dominant, hence equal. The stabilizer is $W_M$, so minimality forces
$w=1$. Then $J_P\subset J_Q$, equivalently $Q\subset P$, and
$J_1=J_P$. Bounding even one of the indices $n_j$ with $j\in J_P$
again forces a vanishing tail, since $H(l)$ has all its face coordinates
positive. The total with any strict index $n_j$ above $n_0$ is uniformly
small as $n_0\to\infty$ by \eqref{eq:bessel}.

We check that the part of the norm that remains has coefficient one. Combine
the pieces going to the same $P$. At a fixed multiplier distinct
spherical values give orthogonal vectors. Equal values arriving at
the same multiplier had the same initial multiplier, by the choice
of one point per free orbit, and the same transport, by freeness;
and equal spherical characters were grouped together. Thus the squared norm
of the combined input is the sum of the original squared norms
and is unchanged by the phases.

Here is a precise comparison with Fourier series on the section
space. Write $b_k$ for the combined input and $r_k$ for its inverse
under \eqref{eq:lattice} on the full section space. Thus
$\norm{r_k}=\norm{b_k}=\norm b$. Take a finite set $F_0$ of
representatives modulo $L_M^0$ of normalized point functions of
$X_P/K$. Let $p$ be the projection onto their translates in a
sufficiently deep cone, and let $\Sigma_p$ carry these functions to
their sums under $I_P$ and the other normalized point functions to
zero. By Lemma~\ref{iia:reduction}, $\Sigma_p^*\Sigma_p=p$.
We claim that
\begin{equation}\label{eq:incident}
             \norm{\Sigma_p^*\mathcal W b_k-p r_k}\longrightarrow0 .
\end{equation}
In fact the identity term for $Q=P$ is the original section and
gives exactly the indicated inverse Fourier coefficients. Every
other term tends to zero in squared sum by \eqref{eq:cone}.
The full lattice adds only finitely many offsets to the ray lattice.

Given $\epsilon>0$, one can choose $F_0$ sufficiently large and
then any sufficiently deep fixed cone so that
\begin{equation}\label{eq:tails}
 \limsup_k\norm{(1-p)r_k}<\epsilon,\qquad
 \limsup_k\norm{(1-\Sigma_p\Sigma_p^*)\mathcal W b_k}<\epsilon .
\end{equation}
The order of the choices matters, and we make them as follows.
\begin{enumerate}[(1)]
\item By Parseval, separately for the finitely many initial pieces,
retain finitely many orbits of point functions for each piece, so that
the sum over the pieces of the $\ell^2$-norms of the discarded tails of
the inverse Fourier input $r_k$ is less than $\epsilon/2$. The common
phases preserve the norm on each orbit, so this choice does not depend
on $k$.
\item In the finite cover of Lemma~\ref{iia:reduction}, by
\eqref{eq:bessel} and \eqref{eq:cone}, up to arbitrarily small limiting
norm only families with $Q\subset P$ remain, and all their indices
outside $J_P$, the strict ones, may be bounded independently of $k$,
by the uniform estimate \eqref{eq:bessel}.
\item By transitivity the remaining families are
$I_P L_{a(n_{J_P})} b'$ for finitely many compact $b'$, since the
remaining translations are central in $M$ and the moduli agree there.
Thus these compact sections have only finitely many supports modulo the
central lattice of $P$; add the orbits of the point functions in these
supports to the list of (1). This enlarged list is $F_0$.
\item Only now choose the deep cone, for this enlarged finite list.
Lemma~\ref{iia:reduction} gives the simultaneous isometry
$\Sigma_p^*\Sigma_p=p$ there, and the functions of (3) lie in the range
of $\Sigma_p$ as soon as the indices in $J_P$ are large enough to absorb
the finitely many offsets. The part omitted because one of these
indices is bounded has vanishing limiting norm, by the Fourier tail
estimate used for \eqref{eq:cone}.
\end{enumerate}
The first bound in \eqref{eq:tails} follows from (1), since within an
orbit each piece is a translate of a fixed square-summable sequence
toward the interior, so its norm outside the cone tends to zero. The
second follows from (2)--(4). Both hold with the same finite list
$F_0$; overlaps in the covering only enlarge the sum used to bound
the omitted squared norm. This proves \eqref{eq:tails}.

Equations \eqref{eq:incident} and \eqref{eq:tails} imply
$\norm{\mathcal W b}=\norm b$ by invariance under the common
phase. For two distinct outgoing parabolics take one not contained
in the other and use its $\Sigma_p$. The second wave packet tends to
zero on
this range by \eqref{eq:cone}, while the first has arbitrarily
small limiting norm outside it. Their inner product is unchanged
by the common phase, hence zero.

This proves isometry on finite sums and by density on the full
proper scattering subspace. Its closed image $\cU_K^{\rm cont}$ reduces
$B$ and has no point spectrum by finiteness of \eqref{iia:goodmap}
and the positive dimensions of the proper charts. It is orthogonal
to $\cD_K$. Testing the adjoint against $k_y$ on regular pieces
identifies it there with $E_P(y,\chi)^*$ by \eqref{eq:funceq}.
Consequently each row is locally square integrable on the whole
unitary torus. As in Lemma~\ref{lem:scattering}, a genuine monomial
pole meeting it would have a pole of integral order at least one
in a transverse real variable at a generic unitary point, contradicting
square integrability. This proves regularity including intersections
of divisors, by cancellation of the irreducible factors.

\subsection{Exhaustion}\label{sec:exhaustion}

We prove $(\cU_K^{\rm cont})^\perp=\cD_K$ by induction on the relative
semisimple rank, for every central lattice and level, including
unitary multipliers by the elementary twist of \S\ref{sec:changes}.
In rank zero the quotient $X_K$ is finite by reduction theory. It will
suffice to test each maximal proper $Q=LV$. Let $a_Q$ be its
chosen ray generator and $b$ a compactly supported section on $X_Q$. Put
$f_n=I_Q L_{a_Q^n}b$. By Lemma~\ref{iia:reduction},
$\norm{f_n}\to\norm b$. For almost every $\chi$ the proper analysis
of $f_n$ at $P$ is, up to a term tending to zero,
\begin{equation}\label{eq:leviphase}
 \sum_{w:\, M'=wMw^{-1}\subset L}
   \overline{\chi(w^{-1}a_Qw)}^{\,n}\,
          S(w,\chi)^*(\cF^{L}_{M'} b)(w\chi).
\end{equation}
Here the sum uses the minimal double coset representatives of
Lemma~\ref{lem:exponents}. The inner transform $\cF^L_{M'}$ first
takes \eqref{eq:lattice} on the outer center at the restricted
multiplier and then analysis in $L$ with the outer flags still
present. Use the full lattice $L_{M'}$ by Lemma~\ref{lem:stages}.
Formula~\eqref{eq:leviphase} follows by
taking the adjoint of the full terms in that lemma. The other
terms decay strictly on this ray. The phases are distinct almost
everywhere since the stabilizer of $H(a_Q)$ is $W_L$. Thus the
Ces\`aro mean of the squared norm tends to the sum of the individual
squared norms.

For each $L$-associate class of $M'$ there are
$|W_M^G|/|W_{M'}^L|$ such transports. Fix one identification,
allow the relative normalizer of $M$ and divide by the relative
normalizer in $L$. Unitarity removes $S$ from the norm.
Transport preserves probability. Thus the integral of the pointwise
limit, with the original Weyl denominators, is
\[
 \sum_{[M']_L}\frac{1}{|W_{M'}^L|}
       \int_{\T_{M'}}\norm{(\cF^L_{M'}b)(\chi')}^2\,d\chi'
       =\norm b^2
\]
by \eqref{eq:stages}, the induction hypothesis inside $L$ and
Parseval on its outer center. This equality includes $M'=L$.
No integrable majorant for the separate terms at their possible
collisions is needed. Let $P_{\rm cont}$ be the orthogonal projection onto the closed
image $\cU_K^{\rm cont}$ of the wave packets, and write $a_{P,n}=(\cF f_n)_P$
for the proper coefficients of $f_n$. By the isometry of
\S\ref{sec:isometry},
\[
 \frac1N\sum_{n<N}\norm{P_{\rm cont} f_n}^2
 =\sum_{[M]\ne[G]}\frac1{|W_M^G|}
     \int_{\T_M}\frac1N\sum_{n<N}\norm{a_{P,n}(\chi)}^2\,d\chi .
\]
Fatou's lemma, applied to these nonnegative Ces\`aro averages of the
squared norm of the \emph{whole} coefficient, whose pointwise limit we
have just computed, gives the first of the relations
\[
  \liminf_{N\to\infty}\frac1N\sum_{n<N}
         \norm{P_{\rm cont} f_n}^2\ge\norm b^2,\qquad
  \lim_{N\to\infty}\frac1N\sum_{n<N}
         \norm{(1-P_{\rm cont}) f_n}^2=0 .
\]
Since
$\norm{P_{\rm cont}f_n}^2+\norm{(1-P_{\rm cont})f_n}^2=\norm{f_n}^2$
and $\norm{f_n}\to\norm b$, subtracting the Ces\`aro means gives the
second relation.

Disintegrate $(\cU_K^{\rm cont})^\perp$ for the commuting self-adjoint
generators of $B$. The projections of the countably many normalized
point functions $e_x$ give, in measurable fiber coordinates,
functionals on compactly supported functions satisfying the joint spherical equations almost everywhere. Take
each maximal proper $Q$, its one ray and each of the countably many
normalized point functions $b$ of $X_Q/K$. Apply Fatou's lemma a
second time, now to the squares of these coordinates of
$(1-P_{\rm cont})f_n$. By the second relation above, the integral of
the lower Ces\`aro mean of each of them is zero, so each lower mean
vanishes almost everywhere, and by countability all of them vanish on a
common conull set. Each
sequence is exponential-polynomial by Proposition~\ref{prop:strict}
applied to the section module. A polynomial $p$ in the forward shift
$T$ isolates any one root, and for every sequence $c=(c_n)$
\[
   \sum_{n<N-\deg p}|(p(T)c)_n|^2\le C_p\sum_{n<N}|c_n|^2 .
\]
Along a sequence of $N$ realizing the zero lower mean, the isolated
sequence therefore has mean square tending to zero. A nonzero polynomial times an exponential of modulus
at least one cannot have zero lower mean square. Thus only strict
roots occur. Every single omitted axis in a smaller parabolic reduces
to this maximal case by transitivity. The strict criterion makes
each coordinate functional an actual square-integrable spherical
eigenfunction. The possible characters form a finite set, and the
projections of compactly supported functions span a dense subspace. Hence the complement is
supported on this finite set and is entirely discrete.

\subsection{End of the proof, and Weyl stabilizers}

Adding the inclusion of $\cD_K$ proves that synthesis on $\cS_K$ is
unitary onto $\cU_K$. Its adjoint on compact inputs is \eqref{eq:F}
by the calculation on regular pieces. Equation~\eqref{eq:funceq}
and the unitary cocycle identify synthesis on the unrestricted
array with synthesis after \eqref{eq:average}. This proves both
compositions and \eqref{eq:planch}. Testing the identity on $k_x$
gives \eqref{eq:identity}. Its diagonal and Cauchy--Schwarz justify
pointwise synthesis, completing the proof of Theorem~\ref{thm:ordinary}.
For general square-integrable inputs analysis is defined by extension
by continuity. A value at one continuous parameter is an adjoint
density on compactly supported inputs; it is in general undefined on
an element of $\cU_K$.

\begin{corollary}\label{cor:stabilizer}
At a unitary multiplier the value map to functions factors through
the averaging projection of its Weyl stabilizer. On the invariant
part it is injective. For a finite list of unitary data the only
relations are those from Weyl identification and this projection.
\end{corollary}
\begin{proof}
The first assertion follows from \eqref{eq:funceq}. Combine the
list by orbits and take a nonzero source with maximal $\dim A_M$.
Test its parabolic constant term on an interior lattice ray.
Containment of another contributing Levi in $M$ forces equality
up to conjugacy by maximality. All partial terms tend to zero by
the specialized interior recurrence of Lemma~\ref{lem:exponents}.
The discrete $G$ term also decays when this parabolic is proper.
Separate the unitary characters by Ces\`aro averaging, using all
fixed lattice translates as well to separate characters agreeing
on the ray (distinct characters on a lattice are independent).
The selected coefficient is the stabilizer order times the invariant
vector, paired with arbitrary normalized point functions of the
section space. Hence it vanishes. If only the term for $P=G$ remains,
the value map is evaluation of discrete vectors and there is nothing
to prove.
\end{proof}

\subsection{Change of central lattice, twists and levels}\label{sec:changes}

A unitary multiplier on the effective lattice $\Xi$ of
\S\ref{sec:mass} extends to the full degree lattice since the circle
group is divisible. Twist by an extension and undo the twist
after the calculation. For a further finite quotient by a central
subgroup $D$, with projection $p$, the new mass at $p(x)$ is $\mu_x/|D_x|$.
Thus $|D|^{-1/2}p^*$ is the isometric inclusion, by summing over
the orbit. On any central degree lattice containing $\Xi$ with
finite index the same finite Fourier calculation applies. In
particular two commensurable choices can be compared on their
intersection. For a compact central subgroup $Z_0$ and a unitary
character $\omega$ of $Z_0$, the orthogonal projection onto the functions
on which $Z_0$ acts by $\omega$ is
\[
             P_\omega f=\int_{Z_0}\overline{\omega(c)}\,R(c)f\,dc ,
\]
with Haar probability on $Z_0$. On $K$-fixed vectors it vanishes unless
$\omega$ is trivial on $Z_0\cap K$, and it is then the finite character
average over $Z_0/(Z_0\cap K)$; if $Z_0$ is taken in a central
quotient, $Z_0\cap K$ means its intersection with the image of the
level in that quotient. Its transpose for the bilinear pairing is
$P_{\omega^{-1}}$. On an induced fiber apply the same central
projection to the actual right action. For the whole space take the
orthogonal sum over the characters that occur. In
\eqref{eq:identity} use the projected identity after such a retract.
Unrolling $\Xi$ uses Fourier series on $\Xi$,
$\sum_{\zeta\in\Xi}\theta(\zeta)^{-1}f(\zeta g)$, with one term for each
effective central class; the term is well defined since $f$ is
invariant under the rational center. With Haar probability on the dual
this is exactly the Plancherel formula of the lattice, first on
compactly supported inputs, and no factor for the kernel
$\Xi\cap Z(G)(F)$ enters a mass. A normalized point
function on the quotient by $\Xi$ need not remain one after unrolling. Right translations and level
inclusions commute with summation in convergence and then rationally.
The adjoint operations are probability averages. Take the algebraic
union on smooth vectors and strong limits of cofinal level averages
on Hilbert vectors. No point evaluations upstairs on arbitrary
Hilbert classes are needed.

For comparison, \cite[Definition 7.2.1 and Theorem 7.2.4]{LL}
uses representatives modulo degree twists. At a fixed central value
the finite group of lifts permutes the twists of a representation,
and its stabilizer consists of self-twists. Thus its index counts
exactly the different isotypic components in that orbit included here
in $V_P(\chi)$.
The identity of measures under finite changes is
Lemma~\ref{lem:stages}. In the present formula residues occur once in
the discrete coefficient of the group to which they belong.
\space
\section{Hecke and excursion operators on the transform}\label{sec:operators}

We describe how the operators acting on automorphic functions act on
the coefficients of Theorem~\ref{thm:ordinary}. Hecke operators act
fiberwise by normalized induction. Excursion operators act on induced
coefficients through the excursion operators of the Levi subgroups, by
the comparison with constant terms proved in
Proposition~\ref{in:levi}. For
$h\in C_c(G(\A))$ the fiber action in Theorem~\ref{thm:ordinary} is its
integral in normalized right induction. Use the probability
idempotents on either side for a change of level. Indeed summation
intertwines right translations in convergence, then rationally.
Applying this also to the adjoint gives the analysis identity on
compactly supported inputs and hence by density. This includes ramified Hecke
operators.

At a fixed flag and Levi argument $\CT_Q$ is a finite linear
combination of point evaluations at level $K$, by compactness of the
unipotent quotient. Consequently
\begin{equation}\label{eq:ct}
 \CT_Q\cR a=\sum_{[M]}\frac1{|W_M^G|}
       \int_{\T_M}(\CT_Q E_P)(\chi)a_P(\chi)\,d\chi
\end{equation}
converges absolutely there by \eqref{eq:identity}. For the term $P=G$
take the constant terms of the discrete basis functions. For the other
terms use all minimal double cosets in \cite[(6.17)]{BL}. Take
the normalized constant term in $M$ along $M\cap{}^{w^{-1}}Q$,
intertwine between the intersection Levis, and sum inside the target
Levi. The proper source terms can survive for residual coefficients.
Continue the complete expression at singular restrictions. Equation
\eqref{eq:ct} is a pointwise assertion and does not require boundedness
into an unrolled Levi $L^2$. The common kernel of the actual proper
constant terms is the cusp space.

\subsection{Excursion operators and generalized eigenspaces}\label{sec:tests}

To separate the discrete spectrum further, let $D_e$ be commuting
bounded operators on the spaces $\cU_K$, compatible with translation,
inclusion and averaging. Suppose that the $D_e$ and their adjoints
preserve compactly supported functions.
The $D_e$ and their adjoints commute with $B$ and therefore preserve
each joint eigenspace and its compactly supported vectors. By
Proposition~\ref{prop:strict} they preserve $\cD_K$ and its cusp
space $\cC_K$. Applying the same argument to the adjoints gives
stability of the orthogonal complement $\cR_K$ in $\cD_K$.
For prescribed
scalars $c_e$ write $\cD_{\sigma,K}$ for the common generalized
eigenspace in the finite-dimensional space $\cD_K$, possibly zero, and
call it the \emph{generalized eigenspace} of $\sigma=(c_e)$; we write
$\cD^{\sm}_\sigma$ for the union over levels. Statements involving the $D_e$
concern the space on which they are defined; for the excursion
operators this is the full sum over all origins.

\begin{definition}[Arithmetic excursion operators]\label{in:arithmetic}
For the arithmetic meaning of $\sigma$ we take the excursion operators
on the compactly supported functions and the decomposition into
generalized eigenspaces that they define.
\ifdefined\FullArticle
These are the operators \eqref{iia:closed} with their transposes
\eqref{iia:transpose}. Lemma~\ref{iia:projection} carries them to the
Hecke eigenspaces of the discrete spectrum, and
Proposition~\ref{iia:primary} identifies their characters.
\else
We use the construction on compactly supported functions and the
decomposition into generalized eigenspaces of Part~III, with the
following conventions.
\fi
We use a connected parahoric model, a good affine open
$Y\subset X$ with a reductive model and hyperspecial levels, a finite
\'etale splitting of the pinned action over $Y$, and deep principal
levels at the places outside $Y$, followed by averaging. We take
$\ell\ge3$, $\ell\ne p$,
a realization $\overline{\Q}_\ell\simeq\C$, compatible positive square
roots, geometric Frobenius and the normalized relative Satake
convention. On the full sum over the origins the compactly supported
functions carry the excursion operators $D_e=S_{f,\boldsymbol w}$ of
V.~Lafforgue \cite{VL}, built from creation, independent Weil group actions on
the legs and annihilation, together with their transposes on
compactly supported functions.
Here $f$ ranges over regular invariants of tuples under simultaneous
conjugation, with their prescribed diagram components, and
$\boldsymbol w$ over tuples in the Weil group $W(Y)$. The characters
of these operators on the discrete space are indexed by semisimple
Langlands parameters $\sigma$ up to $\widehat G$-conjugacy,
with $c_e(\sigma)=f\bigl((\sigma(w_i))_i\bigr)$. Under refinement one
uses the pullbacks of the Langlands parameters.
\end{definition}

\ifdefined\FullArticle
Section~\ref{iia:exc} gives the specialization and the transpose on
all compactly supported functions.
\else
The cohomology of shtukas gives the specialization and the transpose
on all compactly supported functions.
\fi
For the cuspidal decomposition see \cite[Theorem~12.3]{VL}. The
transpose on compactly supported functions is bilinear, and in the
complex realization one conjugates its entries to obtain the Hilbert
adjoint.
\ifdefined\FullArticle
For any such operator $D$, boundedness follows already from its
action and that of its formal adjoint on compactly supported
functions and their commutation with $B$, by the argument of
Lemma~\ref{iia:projection}. Since both operators preserve $\cD_K$,
we have $DP_{\disc}a=P_{\disc}Da$ for compactly supported $a$.
\else
Boundedness can also be seen directly. Let $D$ and its formal adjoint
$D^*$ act on compactly supported functions and commute with $B$. Then $T=D^*D$ satisfies a monic polynomial over
$B$, by Proposition~\ref{prop:strict} and the determinant trick. If
$b_j$ are its lower coefficients, induction gives
$\norm{T^n v}\le C_v(1+\sum\norm{b_j})^n$, and iterating the
Cauchy--Schwarz inequality on $\norm{Tv}^2=\ip{v}{T^2v}$ gives
$\norm{Tv}\le(1+\sum\norm{b_j})\norm v$. Hence $D$ extends to a
bounded operator, and in particular $DP_{\disc}a=P_{\disc}Da$ for
compactly supported $a$.
\fi
The generalized eigenspaces may be cut out on a single origin only
when the operators preserve that origin.

\subsection{Excursion operators and constant terms}

\begin{lemma}\label{lem:ordinary-z-extension}
There are exact sequences
\[
  1\to Z\to G'\to G\to1,\qquad
  1\to G'_{\rm der}\to G'\to T'\to1
\]
with $Z$ an induced central torus, $G'_{\rm der}$ simply connected
and $T'$ a torus.
\end{lemma}
\begin{proof}
Start with the central isogeny
$G_{\rm sc}\times\mathrm{Rad}(G)\to G$, where $G_{\rm sc}$ is the
simply connected cover of the derived group and $\mathrm{Rad}(G)$
is the maximal central torus. This choice allows the scheme-theoretic
connected center to be nonsmooth. The kernel is finite of
multiplicative type. Its character module is a quotient of a finite
permutation lattice, obtained from the Galois translates of a finite
generating set. Dualizing embeds the kernel into an induced torus
$Z$. Push out the isogeny along this embedding in the category of
group schemes. The product $G_{\rm sc}\times\mathrm{Rad}(G)$ embeds
in the pushout, and the added torus is central. Thus the derived
group is $G_{\rm sc}$, and the quotient by it is a torus.
\end{proof}

We compare the excursion operators of $G$ with those of a Levi
subgroup through the constant term and pseudo-Eisenstein summation.
We carry out the comparison on all compactly supported functions
so that it also controls residual vectors after projection.
Use the construction of
Definition~\ref{in:arithmetic} on $G$ and on the rational Levi
subgroup $M$ of $P=MU$, with a common good open set and a common
splitting group. Restrict every leg and both invariant tensors of $e$
along the pinned inclusion $j_M\colon{}^LM\to{}^LG$, and write $e_M$
for the result. In \eqref{eq:compactlevi}, $I_P$ denotes the
pseudo-Eisenstein sum with both source and target unrolled, that is,
without the quotient by the central lattice. Write $I_P^0$ for this
sum and $I_P^\Xi$ for the sum on the two quotients by the central
lattices. If $\operatorname{Per}_P$ and $\operatorname{Per}_G$ denote
summation over the effective central translates, then on compactly
supported sections
\[
 \operatorname{Per}_G I_P^0=I_P^\Xi\operatorname{Per}_P .
\]
Indeed central translation commutes with each summand, and a compact
support meets only finitely many central degrees at each argument,
with finitely many rational cosets in the compact summation. This
composite is the convention following \eqref{iia:unfold} when only the
source is unrolled and the target is periodic; with both sides unrolled
the transpose uses $I_P^0$ alone.

Let $\nu_\xi\in\Hom(X^*(M)_F,\Z)$ be the degree of the first Levi
bundle at $m=1$ on the origin of $M$ matching $\xi$ (Step~1 of the
proof below), in the chosen frames. Thus $\nu_\xi(\alpha)$ is the
degree of its line for the rational character $\alpha$, with the unit
lattice in the level frames at the omitted discs. For general $m$ the
local lattices of that line change by $\alpha(m_v)$, so the degree is
$\nu=\nu_\xi+H_M(m)$, by the product formula. We use these absolute
bundle degrees throughout the comparison.

\begin{proposition}[Comparison with Levi subgroups]\label{in:levi}
On the full sums over the origins, in the compatible frames and with
the absolute half moduli specified in the proof, one has
\begin{equation}\label{eq:compactlevi}
     \CT_P D_e=D^M_{e_M}\CT_P,\qquad
     D_e I_P= I_P\,\Ind D^M_{e_M},
\end{equation}
and the same identities for the adjoints. The first identity holds on
smooth functions at each flag argument, the second on compactly
supported normalized sections. The excursion operators have finite
rows and columns. A homogeneous term with weights $\mu_i$ on the torus
dual to the lattice of rational characters moves the bundle degree by
$d=\sum_i\deg(w_i)\mu_i$, in the convention that the output at $\nu$
reads the input at $\nu-d$.
\end{proposition}

The proof realizes the constant term geometrically, by the parabolic
correspondence between the stacks of shtukas of $G$, $P$ and $M$, and
matches the three ingredients of an excursion operator separately:
creation and annihilation through the restriction of Satake sheaves
along $j_M$, the Weil group actions on the legs through a comparison of
partial Frobenius, and the unit through a volume computation. The
normalizing factor $q^{\langle a_P,\nu\rangle/2}$ found in the last two
comparisons is the same, and it is absorbed by the half moduli.

\begin{proof}
\emph{Step 1: origins and measures.}
The map $\ker^1(F,M)\to\ker^1(F,G)$ is bijective. To see this, take
the z-extension $G'$ of Lemma~\ref{lem:ordinary-z-extension}.
The inverse image $M'$ of $M$ is a Levi
subgroup of $G'$ and also has simply connected derived group, since its
simple coroots are part of a basis of the coroot lattice. Because $Z$ is
induced, $H^1(F,Z)=0$ by Hilbert 90, and $H^2(F,Z)$ injects into the
product of the local groups by the reciprocity law for the Brauer
groups of the fields defining $Z$. Hence passing to $G'$ and $M'$ does
not change $\ker^1$: the obstruction to lifting a locally trivial
torsor lies in the locally trivial part of $H^2(F,Z)$, which is zero,
and the lift is unique and locally trivial because $H^1$ of $Z$
vanishes globally and locally. For a group with simply connected derived group,
abelianization identifies $H^1$ with that of the quotient torus,
globally and locally, by
\cite[Proposition~2.1]{DHfun}. The map from the quotient torus of
$M'$ to that of $G'$ is surjective, and its kernel has as a basis of
characters the fundamental weights of the simply connected derived
group at the simple roots not in $M$. The Weyl group of $M$ fixes these
weights, so the Galois group permutes them through its action on the
based root datum, and the kernel is an induced torus. The same two
vanishing statements for this kernel prove the claim. The unipotent
radical $U$ has a filtration with vector group quotients, also after
twisting, so one may twist $P$, $M$ and $G$ together by a torsor of $M$
at each origin. Applied to the inverse twist, the same argument shows
that every rational parabolic subgroup of this type at that origin
arises in this way.

Put $a_P=\det(\Ad_M\mid\Lie U)$, so that $\delta_P=|a_P|$. Let $r_v$
be the determinant of the local frame from $\Lie U_\xi$ to $\Lie U$ in
rational bases. In a common adelic chart define the \emph{absolute
modulus} $\delta_{P,\xi}$ on the origin $\xi$ by
\[
 q^{d_\xi}=\prod_v |r_v|_v^{-1},\qquad
 \delta_{P,\xi}(m)=q^{d_\xi}\delta_P(m)=q^{\langle a_P,\nu\rangle}.
\]
Indeed the lattice of the determinant line has the factor
$r_v^{-1}a_P(m_v)$ in the twisted basis, and rational changes of basis
cancel by the product formula. With rational covolumes one,
$du_\xi=q^{d_\xi}du$ in the common coordinates, since the unnormalized
covolumes in rational bases agree by integration along the vector group
quotients. Hence the density on a flag is $\delta_{P,\xi}(m)^{-1}du_\xi\,dm$.
Multiply the inducing coefficient by $\delta_{P,\xi}(m)^{1/2}$ in the
pseudo-Eisenstein sum and the integral over the unipotent radical by
$\delta_{P,\xi}(m)^{-1/2}$ in $\CT_P$; these are the absolute half moduli of the
statement. After the change of flag coordinates they give the same
unfolding and norm as \eqref{iia:unfold} and \eqref{eq:lattice}. In
particular a matrix connecting different origins cannot be replaced by
its diagonal entries.

\emph{Step 2: degrees.}
The degree of the first bundle decomposes the compactly supported
cohomology on the unrolled quotient into a direct sum of slices. Each
slice is identified with its image modulo a full central lattice,
since a nonidentity central translation changes the degree. On a
homogeneous leg, applying each rational character to the modification
gives the modification $L\mapsto L(-\mu_ix_i)$ of the corresponding
line bundle. Hence the partial Frobenius at that leg reads degree
$\nu-\mu_i$ at $\nu$ after pullback, while the geometric transport
along the legs preserves the degree. Consequently the specialization
maps and the independent Weil group actions on the legs of
\ifdefined\FullArticle
\S\ref{iia:exc},
\else
\cite[\S6]{iiaXue},
\fi
which are constructed modulo the central lattice, lift slice by slice
with the stated shift: a relation with zero shift can be checked on the
summand modulo the central lattice, and finitely many degrees can be
separated by refining the lattice. Testing on two compactly supported
vectors then proves the transpose formula
\ifdefined\FullArticle
\eqref{iia:transpose}
\else
of Part~III
\fi
on the unrolled quotient. Both the excursion operator and its
transpose preserve compactly supported functions, which proves the
finiteness of rows and columns.

\emph{Step 3: the parabolic correspondence.}
We construct the correspondence before dividing by central
translations. Work over a good open set $Y$ for the triple $(G,P,M)$,
and fix a bound on the input shtuka, including an open substack of
finite type for its first bundle. Consider first a single
modification, whose legs may coincide. A point of the correspondence
over a given shtuka is a reduction to $P$ of its first bundle over $Y$
which the modification carries, away from the legs, to the Frobenius
transform of the reduction, subject to a condition at every omitted
disc described below. Fix the degree $\nu$ of the resulting first
$M$-bundle. We prove properness over a neighborhood of the generic
points needed for specialization; this neighborhood may depend on the
bound and on $\nu$.

\emph{The flag line.} Let $P_{\rm ad}$ be the image of $P$ in
$G_{\rm ad}$, and consider the Pl\"ucker line
$\mathrm{Pl}_P=\det\Lie P_{\rm ad}$ in the exterior power
$\bigwedge^{\dim P_{\rm ad}}\Lie G_{\rm ad}$. Its character is $a_P$,
since the determinant of the adjoint action of the Levi subgroup on its
own Lie algebra is trivial, and its scheme-theoretic stabilizer in $G$
is $P$. To see the last assertion, work first in the split adjoint
group. A tangent vector stabilizing the Pl\"ucker line preserves
$\Lie P_{\rm ad}$ under the bracket. Bracketing with the torus detects
each root component outside this Lie algebra, since every root is
primitive in the root lattice and therefore has nonzero differential,
even in bad characteristic. So the tangent space of the stabilizer at
the identity is $\Lie P_{\rm ad}$. The stabilizer contains the smooth
parabolic subgroup of this tangent dimension, hence it is smooth with
that identity component, and it has no further components, since a
parabolic subgroup is its own normalizer. Pulling back this equality of
subgroup schemes to $G$ proves the assertion. Thus the flag variety is
the closed orbit of $\mathrm{Pl}_P$ in the projective space of this
exterior power.

\emph{Levels at the omitted discs.} At each omitted place $v$ choose a
lattice in this exterior power with a primitive generator on
$\mathrm{Pl}_P$. Take the principal
level $K_v$ sufficiently deep and put
\[
 K_{P,v}=K_v\cap P(F_v),\qquad K_{M,v}=\operatorname{pr}_M K_{P,v}.
\]
The representation on the lattice extends over the corresponding
congruence model. Indeed, after subtraction of their values at the
identity, the matrix entries of the representation and of its inverse
lie in the augmentation ideal once a fixed power of a uniformizer is
cleared, and on the dilatation of the identity of depth $a$ this ideal
pulls back into the $a$th power of the ideal of the uniformizer; so a
large $a$ suffices. This gives a vector bundle on the complete curve
for each first bundle with level structure. Take $K_{M,v}$ inside a
connected parahoric subgroup, using the finite quotient of a deeper
principal level when necessary.

\emph{The condition at an omitted disc.} On the complete curve take a
line subbundle of this vector bundle, with the flag condition on $Y$
and the compatibility away from the legs specified above. At $v$, in
Frobenius frames, require its flag over the punctured disc to lie in
$K_vP/P$; here and below a level frame is fixed modulo $K_v$. To
justify this condition in families, pass to the tower of
Frobenius-compatible frames on the disc. At each finite order it is a
finite \'etale cover, by Lang's theorem for the smooth connected groups
of jets, with the given level frame retained. After a circuit of length
$\deg v$, in a projective chart with one primitive coordinate
normalized to one, each coefficient $c$ of the line satisfies
$c^{q_v}=c$: this holds on the punctured disc by compatibility with
Frobenius, hence on the disc by the subbundle condition. Thus every
finite list of coefficients is locally constant with values in the
residue field. The orbit $K_vP/P$ is compact and open in
$(G/P)(F_v)$, by the local sections of the quotient map over the
translates of the opposite big cell, and since $(G/P)(F_v)$ is compact,
membership in this orbit is detected by finitely many coefficients.
The condition is therefore open and closed, and it descends.

\emph{The Levi shtuka.} On a finite partition of this orbit into open
and closed subsets choose continuous lifts to $K_v$, again by these
local sections. On the inverse limit of the frame tower each jet of a
lift is locally constant, and the jets are compatible. They identify
the flag with the standard one and allow us to glue the Levi quotient
on $Y$ to the trivial Levi torsor on each disc, by the description of
modifications on discs \cite[Construction~1.8 and Remark~1.11]{VL}. Two
such adapted frames differ by an element of $K_{P,v}$, so their
projections give the same extension with level $K_{M,v}$, up to the
canonical gluing isomorphism, and these isomorphisms satisfy the
cocycle identity, by multiplication. Descent of torsors with level
structure along the faithfully flat inverse limit of the finite
\'etale covers gives the required $M$-shtuka. Conversely, the flag in
these frames extends uniquely as a primitive line. In particular its
degree is $\langle a_P,\nu\rangle$ when the local generator is the one
induced by the character line; for other lattices one adds the fixed
degree of the change of generators. None of these constructions uses
transitivity of $K_v$ on all rational flags.

\emph{Finite type.} The correspondence is separated and of finite type
over the bounded input. Indeed, use the subbundle locus of the relative
Quot scheme of this fixed numerical type. The flag equations and the
equality of the two flags away from the legs are closed conditions
there, given by the vanishing of the defining homogeneous equations and
of the exterior product of the two lines after clearing poles;
vanishing can be tested on a finite locally free pushforward after
twisting by a sufficiently large fixed divisor. The remaining degree
conditions are locally constant. The local Levi modifications are
bounded: in a faithful representation filtered by a cocharacter
defining $P$, the induced matrices and their inverses on the graded
pieces have the same pole bounds in adapted frames, and the graded
representation is faithful on $M$. Equivalently, on split charts one
may use \cite[Proposition~3.1.1]{XueCusp} on reduced supports.

\emph{Properness.} Take a trait and a reduction over its generic point.
The unique limit in the Quot scheme has a line as kernel, by flatness
and fiberwise local freeness of the kernel on the curve. The special
line may have a defect divisor, its difference from its saturation.
The length of the defect is bounded by an integer $b$ independent of
the trait, because sublines in a bounded family have degrees bounded
above, as one sees by embedding the family locally in a fixed sum of
sufficiently positive line bundles. Away from the legs the transported
subsheaf and the Frobenius pullback agree: both quotients are flat over
the trait and the subsheaves agree after inverting its uniformizer, so
both are the same saturation in the direction of the trait. In
particular, on the geometric special curve the defect multiplicity is
constant along every Frobenius edge except those cut at legs.

Remove the graphs $x_i=\Fr^a x_j$ for $1\le a\le b+1$, including
$i=j$. Every generic partial diagonal remains. A positive chain of
multiplicities with two ends would have length at most $b$ and would
give one of the removed relations between its two bounding cuts; this
includes a chain going around a finite orbit back to a single cut.
Thus any remaining defect contains a whole finite Frobenius orbit free
of legs. Complete the strict henselization of the trait, with ring $R$
and uniformizer $t$, and use a parameter $z$ on the disc of that
orbit. The Frobenius frames exist to every order over $R$, by
successive \'etale lifting. In the generic completed disc the primitive
vector of the flag has, after normalization, coefficients fixed by the
Frobenius of the residue field, as above; write it as $\phi(z)$, with one
entry equal to one. The generator of the limiting line in $R[[z]]$ is
$f\phi(z)$ with $f\in R[[z]]$, as one sees by reading that entry and using
the injection into $\operatorname{Frac}(R)[[z]]$. The generic subbundle
property holds already over $R[[z]][1/t]$, by base change, so $f$
divides a power of $t$ in $R[[z]]$. Since $(t)$ is prime and the
quotient is $t$-torsion free, $f$ is a unit. This rules out the defect. The conditions at the omitted discs
and the degrees persist, so the Quot limit lies in the correspondence,
which proves properness. For separate successive legs one recovers the
intermediate flags from the unchanged side at each leg; for fusion on a
diagonal use the one-step modification there.

\emph{Step 4: a trace followed by local restriction.}
Use target jets of an order $s$ large enough for all the local bounds,
along the sum of the leg divisors. For $B=G,P,M$ write
$\mathscr L_B=[B_{I,s}\backslash\mathrm{Gr}_B]$ for the bounded local
model modulo these jets, and $\epsilon_B$ for the localization map from
the stack of shtukas. On $P$ take the inverse image of the bound of
$G$, and on $M$ a bound containing its projection; for the sheaves we
may work on reduced supports. Write $\iota\colon\mathscr L_P\to\mathscr
L_G$ and $\rho\colon\mathscr L_P\to\mathscr L_M$ for the local maps.
The projection to $M$ factors as
\[
 \mathrm{Cht}_P\xrightarrow{\ r\ }
 \mathcal Z=\mathrm{Cht}_M\times_{\mathscr L_M}\mathscr L_P
 \xrightarrow{\ \widetilde\rho\ }\mathrm{Cht}_M ,
\]
where $\mathrm{Cht}_P$ denotes the correspondence of Step~3, with the
open bound on the first $G$-bundle understood on its source.

The map $r$ is smooth of relative dimension $k=\dim U_{I,s}$. Consider
a square-zero lifting problem. The last parabolic bundle is fixed,
because it is the Frobenius pullback of the first bundle and Frobenius
factors through the reduction of the thickening modulo its square-zero
ideal. The lift to $\mathcal Z$ gives a local parabolic modification
together with an identification of its Levi target jets with the target
jets of the given Levi shtuka. To lift to the correspondence one must
identify the parabolic target jets with those of the fixed last bundle,
compatibly with this identification. The scheme of such choices is a
torsor under a smooth form of $U_{I,s}$: it is the fiber of the map
between the two schemes of isomorphisms of target jet torsors induced
by $P_{I,s}\to M_{I,s}$. The inverse modification, glued to the
unchanged bundle away from the legs, then determines the first bundle
and its reduction uniquely. At the omitted discs the frame and orbit
conditions lift uniquely once their reductions are fixed, by the
\'etale description of Step~3. This also shows that every lift arises
in this way. Formal smoothness and the computation of the relative
tangent dimension prove the assertion, also on the open cut. This is
the lifting argument of \cite[Lemma~3.1.8]{XueCusp} in our frames.

Let $\cS_G$ and $\cS_M$ be the Satake sheaves, normalized in the same
way, and start with the proper pullback from $G$ on the open set of
Step~3. The next map, on coefficients, is
\[
 (\widetilde\rho r)_!\epsilon_P^*\iota^*\cS_G
 \longrightarrow
 \widetilde\rho_!\operatorname{pr}_{\mathscr L_P}^*
                    \iota^*\cS_G[-2k](-k)
 \simeq \epsilon_M^*\rho_!\iota^*\cS_G[-2k](-k).
\]
The arrow is the counit of the adjunction $r_!\dashv r^!$, with smooth
purity $r^!=r^*[2k](k)$, and the isomorphism is base change for compact
supports. Both commute with extension by zero when the open cuts are
enlarged.

On a split chart, at a separate leg, put $n_i=\langle a_P,\mu_i\rangle$
and $k_i=\dim U_{i,s}$. For the original representation $W$, the
uncorrected $\mu_i$-summand of $\rho_!\iota^*\cS_G$ is
\[
              \cS_{M,j_M^*W,\mu_i}[n_i+2k_i](n_i/2+k_i).
\]
There are two contributions. In target frames the lattice of the source
has exponent $-\mu_i$ in torus coordinates, so the shift correcting the usual
integration over the radical is $[-n_i](-n_i/2)$, since
$2\rho_G-2\rho_M=a_P$; this is the convention of \cite[Lemma~7.3]{Hu1}
for \cite[Theorem~3.2.6]{XueCusp}. Passing to the quotient by the
unipotent jets adds $[2k_i](k_i)$ to the uncorrected integral, by the
torsor computation of \cite[(3.18)--(3.23)]{XueCusp}. For a fused leg
use the sums of the weights and of the jet divisors; the usual
restriction commutes with fusion by \cite[Lemma~4.1.5]{XueFin}, and the
shifts are additive. Increasing the jet order adds a smooth frame
torsor and the inverse classifying-stack factor, which cancel by
transitivity of the trace.

These identifications glue. Locally in the \'etale topology split the
triple with a based root datum. A change of splitting is an inner
change by the image of $M$ in $G_{\rm ad}$ followed by a based
automorphism preserving the Levi subgroup. The former acts on all three
local models and on the Satake sheaves, the latter by the pinned
convention of \cite[Theorem~12.16]{VL}.

For an inner change, the two comparison maps on the product with the
group of jets agree on the identity section, hence everywhere. Indeed,
after the indicated shifts both objects are perverse on a split chart,
up to the same shift, and for the projection from a product with a
smooth connected jet group, pullback on degree-zero morphisms between
such objects is fully faithful: in the adjunction, the degree-zero
cohomology of the group is the constants, and all higher terms
contribute negative Ext groups. Make this calculation on the locus of
disjoint legs, where local parameters trivialize the separate jet
groups. The equality extends over collisions, since the shifted Levi
Satake object is the intermediate extension from this locus, by
universal local acyclicity, and the same holds after the smooth
pullbacks for the change of frames. On a partial diagonal one can also
apply the calculation to the fused representation. This uses the
adjoint action itself and requires no lift through a central isogeny.

For based changes we choose the comparison so that it is equivariant.
Work first at one geometric leg, with the shifts and twists
normalized, and remove the jet factors by the torsor calculation
above. Let $C$ denote geometric restriction from $G$ to $M$ in the
split Satake categories. Use the common maximal torus and compatible
Borel subgroups, and write $\omega_G$ and $\omega_M$ for the fiber
functors given by the sums of the torus weight functors. Transitivity
gives a weight-preserving tensor isomorphism
\[
                  \varphi\colon\omega_M C\xrightarrow{\ \sim\ }\omega_G .
\]
Indeed the inverse image in $P$ of the Borel subgroup of $M$ is the
Borel subgroup of $G$, so on the corresponding affine Grassmannians the
two successive reductions compose to this one reduction. Base change
and composition of compact direct images give the identification on
each weight, with the sum of the two shifts and twists; this is the
transitivity of \cite[Proposition~5.3.14 and Remark~5.3.16]{piZh1}.
For the tensor structure, on disjoint discs $\varphi$ is the external
product of these identifications, by the same base change and
composition maps taken in the given order of the legs, and the fusion
isomorphisms give the tensor diagram on the diagonal, by
\cite[Lemma~4.1.5]{XueFin} applied also to the Borel subgroups. The
same Satake symmetry is used throughout. The construction is
equivariant for based changes, which carry the reductions to the
corresponding reductions and relabel the weights. On the two fiber
functors we use the pinned actions, with the Tate normalization of
\cite[Theorem~12.16]{VL} (see also \cite[Theorem~5.3.23 and
Lemma~5.5.5]{piZh1}).

In the split Satake equivalences choose a tensor comparison
$J\colon C\xrightarrow{\sim}j_M^*$, using split restriction and fusion
as above \cite[Theorem~3.2.6, Remark~3.2.7 and
Corollary~3.2.8]{XueCusp}; here $j_M^*$ denotes, to begin with,
restriction along the inclusion $\widehat M\subset\widehat G$ of the
connected dual groups. We need a comparison that is equivariant for
the based changes of the pair. They are given by the finite diagram
group $\Delta$ of the splitting cover of
Definition~\ref{in:arithmetic}, which preserves the type of every
rational standard Levi subgroup and acts on $\widehat G$ and
$\widehat M$ by pinned automorphisms. Identify
$\omega_Mj_M^*$ with $\omega_G$. By Tannakian duality the tensor
automorphism $\omega_M(J)\varphi^{-1}$ of $\omega_G$ is given by an
element $t\in\widehat G$. It preserves each weight space in every
representation, hence centralizes the common dual maximal torus
$\widehat T$, and so $t\in\widehat T$. For $\delta\in\Delta$ the
transported comparison $J^\delta$ has element $\delta(t)$, by the
equivariance of $\varphi$. Now $J^\delta J^{-1}$ is $\widehat M$-linear
on every restriction, and a faithful representation of $\widehat G$
gives
\[
                \delta(t)t^{-1}\in Z_{\widehat G}(\widehat M)
                                  =Z(\widehat M);
\]
the equality holds because the centralizer of $\widehat M$ lies in that
of $\widehat T$, which is $\widehat T\subset\widehat M$.

Consequently the values $\alpha(t)$ at the simple roots $\alpha$ of
$\widehat M$ are constant on each $\Delta$-orbit. For each orbit choose
a $|\Delta|$th root of this common value and prescribe it at every
simple root of the orbit, and prescribe $1$ at the remaining simple
roots of $\widehat G$. Since the simple roots are coordinates on the
adjoint torus and the coefficient field is algebraically closed, these
are the simple-root values of some $u\in\widehat T$. Put
$t_0=\prod_{\delta\in\Delta}\delta(u)$. Then $t_0$ is fixed by
$\Delta$, and $\alpha(t_0)=\alpha(t)$ at every simple root $\alpha$ of
$\widehat M$, so $t_0t^{-1}\in Z(\widehat M)$. Postcompose $J$ with the
action of $t_0t^{-1}$ on restrictions. This is again a tensor
comparison, and its fiber map is now $t_0\varphi$. Since $t_0$ is
fixed, the new comparison is equivariant, by faithfulness of
$\omega_M$. The argument allows the two split pinnings to have
different initial normalizations, and it uses faithfulness only after
the equivariant comparison has been constructed.

We make these choices compatibly for all rational standard Levi
subgroups. Split them simultaneously, with the common maximal torus
and compatible Borel subgroups. Since $\Delta$ preserves their types,
the construction above applies to every pair $M\subset L$ of rational
standard Levi subgroups; write $C_M^L$, $j_M^{L,*}$ and
$\varphi_M^L\colon\omega_MC_M^L\simeq\omega_L$ for the objects above
with ambient group $L$, so that $C=C_M^G$ and $\varphi=\varphi_M^G$.
The geometric restrictions compose: $C_M^G\simeq C_M^LC_L^G$. Indeed
the inverse image in the parabolic subgroup with Levi subgroup $L$ of
the parabolic subgroup of $L$ with Levi subgroup $M$ is the parabolic
subgroup with Levi subgroup $M$, so the two successive reductions
compose to the one reduction, also for modifications with the target
frame fixed; base change and composition of compact direct images give
the isomorphism, with the sums of the shifts and twists. Refining once
more to the Borel subgroups, the associativity of the same operations
gives
\[
 \varphi_M^G=\varphi_L^G\circ(\varphi_M^LC_L^G).
\]
For each $L$ let $J_L^G$ be the equivariant comparison just
constructed, with fiber map $t_L\varphi_L^G$, where
$t_L\in\widehat T^\Delta$ and $t_G=1$. Let $M\subset L$, and let
$J'\colon C_M^L\simeq j_M^{L,*}$ be an equivariant comparison with
fiber map $s\varphi_M^L$; by equivariance $s\in\widehat T^\Delta$.
The composite
\[
 j_M^{L,*}(J_L^G)\circ(J'C_L^G)\colon
 C_M^G\simeq C_M^LC_L^G\longrightarrow j_M^{L,*}C_L^G
      \longrightarrow j_M^{L,*}j_L^{G,*}=j_M^{G,*}
\]
has fiber map $t_Ls\varphi_M^G$, since all these identifications of
weight spaces are $\widehat T$-linear. Its ratio with $J_M^G$, whose
fiber map is $t_M\varphi_M^G$, is $\widehat M$-linear on every
restriction and is given by $c=t_M(t_Ls)^{-1}\in\widehat T^\Delta$. A
faithful representation of $\widehat G$ gives, as above,
$c\in Z_{\widehat G}(\widehat M)^\Delta=Z(\widehat M)^\Delta$. Let
$J_M^L$ be $J'$ postcomposed with the action of $c$ on restrictions.
It is an equivariant tensor comparison with fiber map
$t_Mt_L^{-1}\varphi_M^L$, and by faithfulness of $\omega_M$ it is the
only comparison with this fiber map. We use it as the comparison for
the pair $(L,M)$; for $L=G$ it is $J_M^G$. For rational standard Levi
subgroups $M\subset L\subset L'$ the same calculation shows that
$J_M^{L'}$ and $j_M^{L,*}(J_L^{L'})\circ(J_M^LC_L^{L'})$ both have
the fiber map $t_Mt_{L'}^{-1}\varphi_M^{L'}$. Hence, again by
faithfulness of $\omega_M$,
\[
 J_M^{L'}=j_M^{L,*}(J_L^{L'})\circ(J_M^LC_L^{L'})
 \qquad\text{on }C_M^{L'}\simeq C_M^LC_L^{L'}.
\]
Thus, with these comparisons, the restriction of Satake sheaves is
transitive along every chain of rational standard Levi subgroups. The
identity holds on each split chart, and the comparisons glue under the
changes of splitting treated above, so it holds after gluing.

Use the external products of these comparisons and their fusions. The
central correction acts by the tensor product on separate factors and
by the same element on their tensor product after fusion; in
particular the comparison respects the maps from and to the tensor
unit, and hence creation and annihilation. The equality over disjoint
legs extends over collisions as above. The finite diagram local
systems are pulled back from the base and pass through the calculation
by the projection formula. Group the weights by their restrictions to
the rational characters.

On a shtuka $\sum_in_i=0$, since the two end bundles have the same
character degrees, and $\sum_ik_i=k$. Thus the displayed trace removes
exactly the total shift and twist, and it defines a map
$C_\nu^{\rm geom}$ on compactly supported cohomology in output degree
$\nu$. For a fixed bound and $\nu$ the image of the correspondence lies
in a quasi-compact open substack for $M$, by finite type. Take the
colimit over the input bounds, with values in the product over $\nu$.
For each bound and degree the map is defined on a neighborhood of both
generic points of every specialization used here, so it commutes with
specialization; the inverses of the specialization maps on the colimit
exist by Step~2 and the construction of the excursion operators recalled
there. By fusion and functoriality, $C^{\rm geom}$ carries the creation
and annihilation operators of $e$ to those of $e_M$.

\emph{Step 5: partial Frobenius.}
Work at independent generic legs, placing the leg $i$ first; we can use
disjoint discs, also after rotation. Write $\tau$ for pullback by the
Frobenius of the base of a family. The change of order and the rotation
are those of \cite[Proposition~3.4]{VL}; in terms of modifications the
rotation is
\[
  (\mathcal E_0\xrightarrow{c_1}\mathcal E_1
                 \xrightarrow{c_2}{}^\tau\mathcal E_0)
  \longmapsto
  (\mathcal E_1\xrightarrow{c_2}{}^\tau\mathcal E_0
                 \xrightarrow{{}^\tau c_1}{}^\tau\mathcal E_1),
\]
where $c_1$ is the modification at the leg $i$ and $c_2$ that at the
other legs. On the first Levi bundle it changes $\nu$ to $\nu-\mu_i$.
Use the subscripts $1$ and $2$ for the two orders, pulling the rotated
diagram back along the corresponding Frobenius of the space of legs.
With the notation of Step~4 put
\[
 \mathcal T=\mathcal Z_1\times_{\mathcal Z_2}\mathrm{Cht}_{P,2},
 \qquad
 \mathrm{Cht}_{P,1}\xrightarrow{\ \beta\ }\mathcal T
        \xrightarrow{\ r'_2\ }\mathcal Z_1.
\]
Here $\mathcal Z_1\to\mathcal Z_2$ rotates the Levi shtuka and applies
Frobenius to the $i$th local parabolic model; the composite $r'_2\beta$ is
$r_1$, and $r'_2$ is the base change of $r_2$. Make this comparison
before imposing open cuts, or pull the cut back from the rotated side.
Such cuts are cofinal for this calculation, since a quasi-compact cut
has quasi-compact image under each rotation and the rotations are
universal homeomorphisms; on a full cycle they compose to Frobenius.
For the proper pullback from $G$ the comparison is just functoriality
of pullback. Equivalently, the square of reductions and rotations is
cartesian on perfect bases, where one undoes the last Frobenius
modification, and this suffices for \'etale sheaves.

We verify the comparison of \cite[Lemma~A.1]{Hu1} in this diagram.
Over a test scheme of $\mathcal T$ the rotated parabolic bundle
$\mathcal E_1$, its next modification $c_2$ and the rotated last
modification are given. The unrotated first local datum has a target
torsor on the $i$th jet divisor, and to insert it one has to identify
this torsor with the jets of $\mathcal E_1$ there. The image of this
identification in the Levi jets is prescribed by the unrotated Levi
shtuka, and its Frobenius image by the identification of the rotated
last local datum in the fiber product; the compatibility of these two
prescriptions is precisely the equality on Levi jets in that product.
An identification satisfying both prescriptions recovers $\mathcal E_0$
by the inverse of the first modification, and the Frobenius transform
of $\mathcal E_0$ is identified with the target of $c_2$ by the
prescribed rotated identification. All data away from this disc come
from the unchanged modifications and the given frames. Conversely a
preimage supplies this identification, with the isomorphisms in the
fiber product retained.

Locally for the flat topology the scheme of identifications with
prescribed Levi image is a torsor under $U_{i,s}$, by
$P_{i,s}=U_{i,s}\rtimes M_{i,s}$, and prescribing the other image takes
a fiber of its \emph{relative} $q$-Frobenius. In smooth coordinates
this map is finite, flat and radicial of degree $q^{k_i}$, since the
coordinate monomials with exponents less than $q$ form a basis. The
assertion descends independently of frames, so $\beta$ is finite, flat and
radicial of degree $q^{k_i}$, also on a nonsplit disc. No Frobenius
root of a leg coordinate is chosen.

Identify the relative dualizing complexes of $r_1$ and $r'_2$ by smooth
purity. In comparing their traces, the composite of pullback by $\beta$
with the trace of $\beta$ on these complexes is multiplication by
$q^{k_i}$. Indeed, transitivity of the counit factors the first smooth
trace through the second, and on each geometric smooth fiber, flat
pullback of the fundamental cycle followed by proper pushforward has
degree $q^{k_i}$. This computes the map on the shifted constant sheaf,
hence on coefficients pulled back from $\mathcal Z_1$, by the
projection formula; it is the fundamental-class calculation of
\cite[Lemma~A.2]{Hu1}. The remaining compact direct image is the local
restriction, with partial Frobenius on the moved factor, and its twist
in Step~4 contributes $q^{-n_i/2-k_i}$. Over the disjoint locus we
identify both ordered modification charts with the product of the local
models in one fixed order of the legs. The rotation then acts by
Frobenius on the factor labelled $i$ and by the identity on the other
local factors, and the external product comparison is taken in the
same order. Any reordering used to pass to these coordinates, and its
inverse, is made with the Satake symmetry. The trace has even shift,
and the factor on this leg is $q^{k_i}q^{-n_i/2-k_i}=q^{-n_i/2}$. We
obtain, on the weight $\mu_i$,
\begin{equation}\label{eq:levirotation}
 C_\nu^{\rm geom} F_i^G
   =q^{-n_i/2} F_i^M C_{\nu-\mu_i}^{\rm geom},
\end{equation}
in agreement with \cite[Proposition~7.4]{Hu1}. This is a comparison of
maps on cohomology, made before functions are taken, so no further sign
from a trace function enters. Since $n_i=\langle a_P,\mu_i\rangle$,
multiplying the comparison in degree $\nu$ by
$q^{\langle a_P,\nu\rangle/2}$ absorbs this factor: the map
$q^{\langle a_P,\nu\rangle/2}C_\nu^{\rm geom}$ commutes with partial
Frobenius in both directions and, by Step~4, with the geometric
transport. It therefore intertwines the independent Weil group actions
on the legs.

\emph{Step 6: the unit.}
Put $R_U=K\cap U(\A)$ and $c_U=\vol_{du}R_U$. Over a fixed object for
the Levi subgroup the fiber has the classes and stabilizers
\[
 U_\xi(F)\backslash U_\xi(\A)/mR_Um^{-1},\qquad
 \Gamma_u=U_\xi(F)\cap u mR_Um^{-1}u^{-1},
\]
since the rational torsors under the unipotent radical are trivial and
the remaining ambiguity after lifting the Levi level is $R_U$. The
groupoid trace weights a class by $1/|\Gamma_u|$, and its adelic
volume is $c_U \delta_{P,\xi}(m)/|\Gamma_u|$; the fiber is a relative groupoid,
so there is no further division by the automorphisms of the Levi
object. Dividing by the absolute half modulus $\delta_{P,\xi}(m)^{1/2}$ of the
constant term leaves $c_U\delta_{P,\xi}(m)^{1/2}=c_Uq^{\langle a_P,\nu\rangle/2}$.
Hence the normalized constant term equals
$c_U q^{\langle a_P,\nu\rangle/2} C_\nu^{\rm geom}$, with the same
constant at every origin. Applying this at the two ends of the
excursion operator, together with Steps~4 and~5, proves the first
identity of \eqref{eq:compactlevi} on compactly supported functions.
Translating the input and refining the level gives every flag, and the
finiteness of the rows and the compactness of the quotients of the
unipotent radical extend the identity to smooth functions.

\emph{Step 7: transpose, adjoints and summation.}
The bilinear transpose commutes with restriction to $M$. Use the
simultaneous opposition that inverts the torus and takes each simple
positive generator to minus the corresponding negative generator; it
restricts to the same operation on the Levi subgroup. Composed with the
respective longest Tits lifts it gives the pinned opposition, by the
rank-one formula and the braid relations; these lifts are fixed by the
diagram automorphisms, and conjugation by them leaves the invariant
tensors unchanged. Transposing the first identity of
\eqref{eq:compactlevi} for the transposed $e$ by \eqref{iia:unfold}, in
the common frames, gives the second. Here both sides are unfolded on the
unrolled quotients, by the rational points of $M$ and of $G$ at each
origin, before any summation over the central lattice; the change of
variables is that of \eqref{iia:unfold}, with the sum over
$P(F)\backslash G(F)$ alone. In a pairing with a test function
invariant under the central lattice one may instead first sum the
compactly supported input over the lattice, since on each compact
intersection only finitely many central degrees occur. The pairings
with the smooth constant term are legitimate by the finiteness of rows
and columns.
Conjugating the transpose gives the two adjoint identities. Finally all
the maps commute with the common central translations, so summing the
identity for compactly supported functions over the central lattice
gives the corresponding identity after summation over the central
lattice, with finite sums at each point.
\end{proof}

\subsection{The action on induced coefficients}

In the common frames include $z^{\nu_\xi}$ in the degree twist. If
needed, pass to the further finite cover on which the characters of
$\Lambda_M$ extend to $\Hom(X^*(M)_F,\Z)$. Two extensions differ by a
character of finite order, and their ratio at each origin is the
corresponding change of frame. An operator connecting different origins
uses its whole matrix in these frames.

The rows $E_P$ and the scattering operators $S$ of \S\ref{sec:waves}
are written in relative flag coordinates, with the half modulus
$\delta_P^{1/2}$. The absolute frames of Proposition~\ref{in:levi}
differ from them by a constant even at $z=1$, and on a matrix between
distinct origins no such scalar may be dropped. Explicitly, fix $dg$ and
$dm$ in a common flag chart, with flag density $\vartheta$. The
expression of $dg$ by $\delta_P^{-1}du_\xi\,dm$ has flag density
$q^{-d_\xi}\vartheta$, since $du_\xi=q^{d_\xi}du$, whereas the
expression by $\delta_{P,\xi}^{-1}du_\xi\,dm$ has flag density $\vartheta$.
Thus the same untwisted section has coefficients
$v_{\rm abs}=q^{-d_\xi/2}v_{\rm rel}$ in the two frames, the normalized
constant term changes by the same factor, and both identifications are
isometric. If the relative flat coordinates use
$\delta_P^{1/2}z^{H_M(m)}$ and the absolute ones
$\delta_{P,\xi}^{1/2}z^{\nu_\xi+H_M(m)}$, the map from the absolute to the
relative coordinates is
\[
 \Omega_P(z)=\operatorname{diag}_\xi\bigl(q^{d_\xi/2}z^{\nu_\xi}\bigr),
\]
and
\[
 E_P^{\rm abs}=E_P^{\rm rel}\Omega_P,\qquad
 S^{\rm abs}(w,z)=\Omega_{P'}(wz)^{-1}S^{\rm rel}(w,z)\Omega_P(z).
\]
The following identities use absolute frames throughout. The common
Haar measures are those of Step~1 of the proof of
Proposition~\ref{in:levi}, so a chart already expressed with the
absolute flag density needs no second conversion.

\begin{lemma}\label{lem:ordinary-degree}
Fix an argument $g$ of an Eisenstein series for $P=MU$ and an
origin. Only finitely many cosets in the defining sum have a given
Levi degree. More precisely, for a deep integral direction $\eta$
in the convergence chamber, the integers
$\langle\eta,\nu(\gamma g)\rangle$ are bounded above and each occurs
only finitely often. Here $\gamma$ runs over the rational parabolic
cosets of that origin, and $\nu$ is the degree in the parabolic
decomposition.
\end{lemma}
\begin{proof}
The assertion is immediate for $P=G$. Otherwise use the constant
Levi function, with value one in every flag, in the convergence
statement of \S\ref{sec:waves}. Take the real twist with exponent
$N\eta-a_P/2$ in base $q$. For $N$ sufficiently large this exponent
lies in the region of absolute convergence. The normalizing half
modulus restores $a_P/2$, so the sum, up to a fixed positive
factor for the origin, is
\[
          \sum_\gamma q^{N\langle\eta,\nu(\gamma g)\rangle}.
\]
It converges and has positive terms. Only finitely many exponents
can therefore lie above any given lower bound, counted with
multiplicity. This gives both assertions.
\end{proof}

\begin{proposition}\label{prop:induced}
In the frames of Proposition~\ref{in:levi} put
\[
 \Theta^M_e(z)=\sum_d z^{-d}D^{M,\mathrm{per}}_{e_M,d},
                    \qquad \Theta_{P,e}(z)=\Ind\Theta^M_e(z)
\]
in the degree cover coordinates, where the coefficients are the
homogeneous terms summed over the central lattice. Then
\begin{align}
  D_e E_P(z)&= E_P(z)\Theta_{P,e}(z),\label{eq:excE}\\
  S(w,z)\Theta_{P,e}(z)&=\Theta_{P',e}(wz)S(w,z),\label{eq:excS}\\
  (\cF D_e f)_P(\chi)&=\Theta_{P,e}(\chi)(\cF f)_P(\chi).
                                                   \label{eq:excF}
\end{align}
The first two identities are rational. The last is a Hilbert identity
with regular unitary values on compactly supported inputs.
\end{proposition}

\begin{proof}
The exponent follows by dividing $z^{\nu-d}$ by $z^\nu$. The adjoint
has the reversed shifts with the mass adjoints of the coefficients.
The twisted operators preserve $\cD_K$ by commutation with $B$, and
preserve the cusp forms and the residual spectrum by compactness
and the adjoint calculation of \S\ref{sec:tests}.

To extend \eqref{eq:compactlevi} to a section in one degree, fix
an output point. Each degree sees finitely many summation cosets by
Lemma~\ref{lem:ordinary-degree}. The shifts and the required rows on
compactly supported functions are finite. A compactly supported
replacement agreeing at these finitely many arguments proves the
identity there. Sum in the common region of absolute convergence
and continue to get \eqref{eq:excE}. Apply \eqref{eq:funceq} and
generic injectivity from Corollary~\ref{cor:stabilizer} to get
\eqref{eq:excS}, then continue. Apply \eqref{eq:excE} to the mass
adjoint and pair with a compactly supported input to obtain
\eqref{eq:excF}.
Boundedness finishes the proof.
\end{proof}

In relative frames the matrix on the source is
$\Omega_P(z)\Theta_{P,e}(z)\Omega_P(z)^{-1}$. At a new lift $z\eta$ put
$(\Upsilon_\eta v)(\nu)=\eta^{-\nu}v(\nu)$ in absolute frames, with
$\nu=\nu_\xi+H_M(m)$. This is well defined modulo the central lattice,
since $\eta$ is trivial there, and the actual function is unchanged.
For the summand $D_d$ of shift $d$ in the induced periodized action,
\[
 (z\eta)^{-d}(D_d\Upsilon_\eta v)(\nu)
   =(z\eta)^{-d}\eta^{-(\nu-d)}(D_dv)(\nu)
   =\eta^{-\nu}z^{-d}(D_dv)(\nu).
\]
Thus $\Theta_{P,e}(z\eta)\Upsilon_\eta=\Upsilon_\eta\Theta_{P,e}(z)$, even for an entry
between different origins.

Thus a degree twist of an inducing character uses the substitution
$w\mapsto j_M(z^{-\deg w}\sigma_M(w))$, with the torus character
interpreted by the degree pairing and $j_M$ the Levi embedding.
This describes eigenvalues. On generalized spaces retain the whole
matrix.
\space
\space

\part[Global Langlands and the Discrete Spectrum]%
  {Global Langlands and the Discrete Spectrum}\label{part:discrete}

In this part we fix a pure elliptic Arthur parameter $\psi$ in advance,
without knowing whether its Langlands parameter occurs, and determine
the $\psi$-part $\cD_{\sigma_\psi}^{\sm}$ of the discrete spectrum: it
is isomorphic to $\Hom_{S_\psi}(\mathscr E_\psi,\cK_\psi)$, where
$\cK_\psi$ is the global arithmetic kernel, the restricted tensor
product of the local arithmetic kernels of Part~II, made into a
representation of $S_\psi$ by a global calibration character. This is
the Main Theorem (Theorem~\ref{iib:main}); it detects zeros as well as
multiplicities. We first express the multiplicity of every $\pi$ as
$\dim\Hom_{S_\psi}(E_{\psi,\pi},W_\psi)$, where $E_{\psi,\pi}$ is
the global joint fiber of $\pi$ and $W_\psi$ is one finite-dimensional
$S_\psi$-module, independent of $\pi$. We then show that replacing
$W_\psi$ by the dual of the determinant line $\mathscr E_\psi$ gives
the same pairing with every global joint fiber, including when the
pairing is zero. The passage to a common center uses the action on the
full multiplicity spaces.

Section~\ref{iib:product} states the Main Theorem
(Theorem~\ref{iib:main}) and reduces it to an equality of
multiplicities for each irreducible representation
(Theorem~\ref{iib:assembly}). Section~\ref{iib:tests} gives two
criteria for the comparison: a trace identity after the finite
projection, and a common coefficient before it together with lower
bounds and one upper estimate. Section~\ref{iib:linear} treats tori and
linear groups by restriction, \S\ref{iib:transfer} derives
multiplicities for classical groups and $G_2$ from trace formula
identities, and \S\ref{iib:centres} descends along central graphs from
a z-extension of the adjoint group to every group with the same
adjoint group; it also reduces all the multiplicities on a diagram to
one finite test (Theorem~\ref{iib:visible}).
Section~\ref{iib:startcomp} makes the comparison on the simple factors
of inner type A and collects the starting traces for the other
classical factors and $G_2$.
Sections~\ref{iib:ordinary}--\ref{iib:components} give the criteria
by which Appendix~\ref{iis:main} computes the multiplicities on one
z-extension for the exceptional families: positivity at trivial Arthur
homomorphism, and a rank on a proper Levi subgroup at nonzero Arthur
grading. Section~\ref{iib:conclusion} completes the proof
(Theorem~\ref{iib:conditional}).

The four appendices follow this part.
Appendix~\ref{iid:main} proves the central comparisons
from the results of Parts~I--III, and Appendix~\ref{iim:main} proves
the comparison of measurements. Appendix~\ref{iit:main} gives the
calculations on the classical factors and $G_2$, and
Appendix~\ref{iis:main} those on the groups of types ${}^3D_4$,
${}^6D_4$, $F_4$, $E_6$, ${}^2E_6$, $E_7$ and $E_8$, used in
Theorem~\ref{iib:conditional}.

\section{The Main Theorem}\label{iib:product}

This section states the Main Theorem (Theorem~\ref{iib:main}) and
reduces it to an equality of numbers. Fix a pure
elliptic Arthur parameter $\psi$. On one side stands the part of the
discrete spectrum on which the excursion operators of \S\ref{iia:exc}
act through the Langlands parameter $\sigma_\psi$. On the other side
stands a space built from three ingredients: the local arithmetic
kernels of Part~II, Arthur's character of Part~III and a global
calibration character. Sections~\ref{iib:setting}--\ref{iib:prediction}
define these objects, \S\ref{iib:statement} states the theorem, and
Theorem~\ref{iib:assembly} in \S\ref{iib:modules} shows that the
isomorphism is equivalent to an equality of multiplicities for each
irreducible representation. All later sections compare multiplicities,
and \S\ref{iib:conclusion} completes the proof.

\subsection{The automorphic multiplicities}\label{iib:setting}

We keep the conventions of \S\ref{iia:space}. Thus $F=\F_q(X)$ is the
function field of a smooth projective geometrically connected curve
$X$ over $\F_q$, and $G$ is a connected reductive group over $F$. We fix
the central lattice $\Xi$ of \S\ref{iia:space} and a smooth unitary
character $\omega$ of $Z(G)(F)\backslash Z(G)(\A)$ trivial on $\Xi$, the
\emph{central character}. Each specified inner form is treated
separately: we work on the $\omega$-isotypic part, for the action of
$Z(G)(\A)$, of the spaces \eqref{iia:mass} on the sum over the forms
$G^\xi$, $\xi\in\ker^1(F,G)$. Corollary~\ref{iib:oneorigin} recovers the discrete spectrum on
each individual quotient, in particular on $G(F)\Xi\backslash G(\A)$.
Coefficients are $k=\overline{\Q}_\ell\simeq\C$ with $\ell\geq 3$ and $\ell\ne p$,
and we work in the $\Xi$-invariant normalization before restoring a
unitary degree twist. No restriction on the genus, on $p$, on inertia
or on the pinned action is implicit in the constructions below.

For a Langlands parameter $\sigma$ let $\cD_\sigma^{\sm}$ be the
joint generalized eigenspace of the excursion operators for $\sigma$
in the smooth discrete spectrum, residual part included. It is zero if
$\sigma$ does not occur. For an irreducible smooth restricted tensor
product $\pi=\bigotimes'_v\pi_v$ the \emph{automorphic multiplicity} is
\begin{equation}\label{iib:actual}
 m_{\sigma,\pi}=\dim L_{\pi,\sigma},\qquad
 L_{\pi,\sigma}=\Hom_{G(\A)}(\pi,\cD_\sigma^{\sm}).
\end{equation}
The global Langlands parameter matters, not only its local
restrictions, since two Langlands parameters can be conjugate at every
place without being conjugate (Example~\ref{iia:collision}).

Let $\psi=(\tau,\phi)$ be a pure elliptic global Arthur parameter as in
\eqref{iia:shadow}--\eqref{iia:elliptic}, write $\sigma=\sigma_\psi$
for its Langlands parameter, and put
\[
 H=\widehat G,\qquad Z_g=Z(H)^\Delta,\qquad
 D=D_\psi,\qquad S=S_\psi=D/Z_g .
\]
We say that $\psi$ has \emph{central character $\omega$} if at every
place $v$ the character of $Z(G)(F_v)$ attached to the restriction of
$\sigma$ to the Weil group of $F_v$ (Theorem~\ref{pi:ordinary}(iii)) is
the component $\omega_v$ of $\omega$. Theorem~\ref{iia:forward}
attaches such an Arthur parameter to each occurring Langlands
parameter, unique up to $Z_H(\sigma)^\circ$ for the fixed square root
of $q$. We may also start from an Arthur parameter before knowing
whether any vector occurs; the Main Theorem decides in particular
whether its Langlands parameter occurs. In either case, in the
$\Xi$-invariant normalization, $\sigma$ is continuous on $W(Y)$ for a
good open $Y$ and extends to $\pi_1(Y)$ over a finite extension of the
coefficient field, and its projection to the abelianization $H_{\rm
ab}$ of $H$ has finite image on the preimage of the identity component
$H$ of ${}^LG$. We prove these properties at the end of this
subsection, using only the central character.

Corollary~\ref{iia:supplied} applies to all the Langlands parameters
with the Hecke eigensystem of $\psi$ at the good places. Indeed, the
adjoint traces on all components of ${}^LG$ give the same defect zero,
by Lemma~\ref{iia:density} and \eqref{iia:defect}. Thus the lifting
criterion applies to each occurring Langlands parameter with this
Hecke eigensystem separately, and the excursion operators act by
scalars on each of the corresponding generalized eigenspaces. No
identification of Langlands parameters by their Hecke eigensystems is
needed.

\paragraph{The abelian projection before occurrence.}
We prove the properties of $\sigma$ stated above for every pure
elliptic Arthur parameter $\psi$ with central character $\omega$. The
idea is that $\omega$ has finite order and prescribes the Frobenius
values of the abelian projection at the completely split good places,
whose Frobenius elements are Zariski dense by Lemma~\ref{iia:density}.

First, $\omega$ has finite order. It is smooth and trivial on $\Xi$,
and the quotient of $Z(G)(F)\backslash Z(G)(\A)$ by $\Xi$ is compact,
since its degree-zero part is compact and the degrees of $\Xi$ have
finite index in $\Lambda_G$ (\S\ref{iia:space}). Being totally
disconnected, this quotient is profinite, so $\omega$ factors through
a finite quotient; let $n$ be its order. By the coefficient convention
of \S\ref{iia:weights}, all the Weil representations below are defined
over a finite extension of $\Q_\ell$.

Let $T$ be the maximal central torus of $G$, so that $\widehat
T=H_{\rm ab}$. Since the cocharacter $m$ of \eqref{iia:shadow} takes
values in the derived group of $H$, the
parameters $\tau$ and $\sigma$ have the same projection to $H_{\rm
ab}\rtimes\Delta$, given by a cocycle $a$ of $W(Y)$ with values in
$\widehat T$. The local characters of $T$ defined by $a$ are the
restrictions of the components of $\omega$, by the central character
convention of \cite[Theorem IX.0.5(i),(iii)]{iiaFS} and
Theorem~\ref{pi:ordinary}(iii); the monodromy and the unipotent part
of Frobenius project trivially to the torus. This description of $a$
uses no global occurrence. Shrinking $Y$ if necessary, let
$W(Y)^\circ=\ker(W(Y)\to\Delta)$ be the preimage of $H$. It acts
trivially on $\widehat T$, so $a$ is a homomorphism on $W(Y)^\circ$. Let $v$ be a
good place split completely in the cover defined by $\Delta$. A
character $\nu$ of $H_{\rm ab}$ is a cocharacter of $T$, and since
uniformizers correspond to geometric Frobenius elements,
\[
  \nu\bigl(a(\Fr_v)\bigr)=\omega_v\bigl(\nu(\varpi_v)\bigr)
\]
for a uniformizer $\varpi_v$ of $F_v$. Hence $a(\Fr_v)$ and its
conjugates lie in the finite group $\widehat T[n]$. By
Lemma~\ref{iia:density}, applied to the good places split completely
in this cover, the images of these conjugates have the same Zariski
closure as $a(W(Y)^\circ)$. Thus the projection of $\sigma$ to
$H_{\rm ab}$ has finite image on $W(Y)^\circ$.

Proposition~\ref{iia:criterion} now gives the remaining properties.
Since $\tau$ is pure and $\psi$ is elliptic, its first assertion gives
$d(\sigma)=\dim S_\psi=0$. With the finiteness just proved, its second
assertion gives a pure elliptic Arthur parameter with Langlands
parameter $\sigma$, pure in every embedding, whose Weil part extends
continuously to $\pi_1(Y)$, as $\sigma$ does. Pure Arthur parameters
with Langlands parameter $\sigma$ are unique up to
$Z_H(\sigma)^\circ$, by the same proposition, so this Arthur parameter
is conjugate to $\psi$. Hence $\tau$ extends to $\pi_1(Y)$ and is pure
in every embedding.

\paragraph{The central character before occurrence.}
The condition that $\psi$ have a central character can be tested on
$\Xi$ alone. Let $\psi$ be a pure elliptic Arthur parameter, and
suppose only that the product $\Omega_\psi=\prod_v\Omega_{\psi,v}$ of its
local central characters is trivial on $\Xi$; here $\Omega_{\psi,v}$ is
the character of $Z(G)(F_v)$ attached by Theorem~\ref{pi:ordinary}(iii)
to the restriction of $\sigma$ to the Weil group of $F_v$. The product
is smooth, since the local characters are unramified at the good
places. We show that $\Omega_\psi$ is trivial on $Z(G)(F)$. Then it is
a smooth character of $Z(G)(F)\backslash Z(G)(\A)$ trivial on $\Xi$,
hence of finite order as above, in particular unitary, and $\psi$ has
central character $\Omega_\psi$. The argument uses no occurrence.

With $T$ and $a$ as above, $a$ is a homomorphism on $W(Y)^\circ$. It is
finite on the geometric subgroup of $W(Y)^\circ$, by the rank-one
argument of Lemma~\ref{iia:weil} on the splitting cover, over its own
field of constants. Let $g\in W(Y)^\circ$ have least positive degree
$d$. For $w\in W(Y)$ the element $wgw^{-1}$ has the same degree, so
$a(wgw^{-1})=w(a(g))$ differs from $a(g)$ by torsion. Thus a positive
power of $a(g)$ lies in $(\widehat T^\Delta)^\circ$, and by divisibility
we may choose $t$ in that torus with $a(g)t^{-d}$ torsion. Then
$a_0=a\,t^{-\deg}$ is finite on $W(Y)^\circ$. A power of $a_0$ descends
to $\Delta$, and $|\Delta|$ kills its cohomology class. By local torus
reciprocity the local characters of $a_0$ therefore have uniformly
bounded order.

Let $\alpha_1,\ldots,\alpha_r$ be a basis of the rational characters of
$G$. Their restrictions to $T$ span the rational character space of $T$
over $\Q$, since $T\to G/G_{\rm der}$ is an isogeny. Using the resulting
isogeny onto $(\widehat T^\Delta)^\circ$, write
$t=\prod_i\widehat\alpha_i(t_i)$. On $x\in T(\A)$ the contribution of
$t^{\deg}$ to the local characters is $\prod_it_i^{-\log_q|\alpha_i(x)|}$.
Since $Z(G)/T$ is finite, a common positive power of $\Xi$ lies in
$T(\A)$, and its degrees still have full rank. On that lattice these
products have bounded order, by the hypothesis on $\Xi$. Testing
multiples of the individual coordinate vectors makes all the $t_i$
torsion. Thus $a$ is finite on $W(Y)^\circ$. The Zariski closure of the
image of $(\tau,Q^{1/2})$ is reductive, since its unipotent radical maps
trivially to both factors. Its image under multiplication by the
commuting factor $m(Q^{1/2})$ of \eqref{iia:shadow} is the closure of
the image of
$\sigma$, so the latter is reductive too. Proposition~\ref{iia:criterion}
now extends $\sigma$ to $\Pi=\pi_1(Y)$, with the coefficient convention
of \S\ref{iia:weights}.

To account also for the finite part of the center, embed $Z(G)$ in an
induced torus $B^+$ by a permutation presentation of its character
module, and put
\[
  Q^+=B^+/Z(G),\qquad
  G^+=(G\times B^+)/\{(z,z^{-1}):z\in Z(G)\}.
\]
The center of $G^+$ is $B^+$, and $\widehat{G^+}\to H$ has central torus
kernel $\widehat{Q^+}$. Enlarge $\Delta$ and shrink $Y$ as needed.
Modulo torsion, $a$ comes from the finite group $\Delta$, and it is a
coboundary by averaging; conjugate $\sigma$ by a lift of the correcting
element in $H$. Now $a$ takes torsion values, and only finitely many,
since it is finite on $W(Y)^\circ$ and there are finitely many cosets.

Lift the group coordinates of $\sigma$ continuously, as a set map, into
$\widehat{G^+}$, with finite torsion projection to
$\widehat{G^+}_{\rm ab}$. Indeed, lift each value of $a$ first to a
torsion point of $Z(\widehat{G^+})^\circ$, which maps onto $H_{\rm ab}$.
The residual coordinate lies in $H_{\rm der}$; lift it through the
central isogeny on derived groups by local sections on a finite clopen
partition, as in the proof of Lemma~\ref{iib:lift}. The defect is a
continuous two-cocycle with values in $\widehat{Q^+}$ and with finite
torsion image, since the map of this kernel into
$\widehat{G^+}_{\rm ab}$ has finite kernel. Lemma~\ref{iib:toruslift}
cancels it by a continuous torsion cochain with finite image. The
resulting lift has finite abelian projection, and the associated
character of $B^+(\A)$ is trivial on $B^+(F)$, by reciprocity for the
induced torus, as in the proof of Proposition~\ref{iib:torus}. Locally
its restriction to $Z(G)$ is exactly the central character of the
projected parameter, by the central character convention of
\cite[Theorem IX.0.5(i),(iii)]{iiaFS} applied to this enlargement;
semisimplification commutes with the projection and does not change the
torus parameter. Restricting to $Z(G)(F)$ shows that $\Omega_\psi$ is
trivial there.

\subsection{Arthur's character}\label{iib:factors}

Let $\mathscr E_\psi$ be the determinant line \eqref{iia:line} over
the original constants, and put
\begin{equation}\label{iib:sign}
 \epsilon_\psi(s)=\tr(s\mid\mathscr E_\psi),\qquad
 \lambda_\psi=\mathscr E_\psi^\vee .
\end{equation}
By Proposition~\ref{iia:character} this is Arthur's character. The
determinant on the Frobenius-fixed subspace, rather than on the
generalized eigenspace, gives the same character of $D$; it factors
through $S$ and has square one. Since middle cohomology raises the
weight by one, only Arthur weight $-1$ contributes, once in each even
Jordan block. In particular $\epsilon_\psi=1$ for trivial $\phi$. A
generator of $\mathscr E_\psi$ identifies $\Hom_S(\mathscr E_\psi,V)$
with the $\epsilon_\psi$-isotypic part $\Hom_S(\epsilon_\psi,V)$ of an
$S$-module $V$. We keep the line because it requires no choice: a
change of frame transports it together with the local factors. The
character is determined before any automorphic multiplicity is
measured.

Arthur's character is a character of the global group $S$. The local
operator $\delta_{\psi_v}$ of \eqref{pi:marked} records instead the
relative sign $\delta_\pi$ of each summand of the local arithmetic
kernel, and we do not multiply these local operators to define
$\epsilon_\psi$.

\subsection{Joint fibers and local arithmetic kernels}\label{iib:local}

We recall the local objects of Part~II at a place $v$ and fix the
conventions in which they are multiplied. Fix the quasi-split pinning,
the Whittaker data, the identified inner form, the rigidifications and
the spherical vectors. We use the localization \eqref{iia:diagonal}
and the maps \eqref{iia:groupmap} from $D$ to the local centralizers,
including the finite inertia and the two commuting triples. In the
notation of this part, with $|\Fr_v|=q_v^{-1}$, the semisimple
parameter at $v$ and the pair of Deligne and Arthur nilpotents at
which the joint fiber is taken are
\begin{equation}\label{iib:pair}
 \theta_v=r_v h_{D,v}(|\cdot|^{1/2})h_{A,v}(|\cdot|^{-1/2}),
 \qquad (N_v,e_v)=(e_{D,v},e_{A,v}).
\end{equation}
Both entries are upper nilpotents, and the first lowers the grading
by powers of $Q$. The extra commuting Frobenius logarithm $z_v$
restricts the stabilizer but introduces no further enhancement. The
homomorphisms from $D$ to the local stabilizers use common
representatives, since Jordan decomposition, logarithms and the
$\mathfrak{sl}_2$-triples commute with all the symmetries in $D$.
Independent choices of conjugacy classes at the places would lose
these homomorphisms.

We apply Theorems~\ref{pi:ordinary}, \ref{pi:rigid},
\ref{pi:joint-result} and~\ref{pi:rigid-joint}, with the spherical
line of \S\ref{pi:spherical}. Let $C_v=Z_H(\theta_v)$ and let $a$ run
through \emph{all} the irreducible representations with semisimple
parameter $\theta_v$ on the given form. Let $O_a$ be the nilpotent
orbit of $a$ and $\eta_a$ its enhancement. We work in rigid
coordinates: the form at $v$ is given by a rigid inner twist whose
band is a finite central subgroup scheme, and the enhancement
$\eta_a$ is a rigid enhancement. As in \S\ref{pi:rigid-weights}, let
$C_v^+$ and $S_v^+$ be the inverse images of $C_v$ and of
$Z_H(\psi_v)$ in the dual group of the quotient of $G$ by the band;
$C_v^+$ is the rigid cover of $C_v$. The
\emph{joint fiber} of $a$ at $\psi_v$, whose dual is
\eqref{pi:rigid-weights-2}, and the \emph{local arithmetic kernel}
(Definition~\ref{pi:arithmetic-kernel-def}) are
\begin{align}
 E_{a,\psi_v}
  &= \Bigl((\det T^*_{N_v}(C_v N_v))^{-1}\otimes
     M(O_a,\eta_a^\vee)_{(N_v,e_v)}\Bigr)\Big|_{S_v^+},\label{iib:raw}\\
 \cK_{\psi_v}&=\bigoplus_a a\otimes E_{a,\psi_v}^\vee .
                                                    \label{iib:kernel}
\end{align}
Here $\eta_a^\vee$ is regarded, through the triple retraction, as a
$C_v^+$-equivariant local system with finite monodromy on $O_a$, $M$
is the symbol of its right filtered intermediate extension of leading
type zero (\S\ref{pi:arthur-fibre-s3}), the fiber is taken at
$(N_v,e_v)$, and the parity is $\dim O_a\bmod 2$. For a basic class
with nonzero central differential the joint fiber is
\eqref{pi:arthur-fibre-3} of Definition~\ref{pi:joint-fiber-def}.
There the dual enhancement without correction need not be a finite
local system, and one uses instead an auxiliary finite central cover
of $C_v$, defined by a character $\mu$ and an integer $l$, with its
tautological character $\epsilon$: one tensors the dual enhancement
with $\epsilon$ before the intermediate extension and cancels
$\epsilon$ on the symbol before descent, so that the auxiliary central
character cancels and the result descends. For the rigid twist
attached to a basic class the two constructions agree
(\S\ref{pi:rigid-weights-s2}). In basic
coordinates the spectral degree is $-\kappa_v$. In rigid coordinates
the central weight of the joint fiber is the inverse of that of its
dual. On the orbit of $N_v$
the cotangent determinant cancels the leading line, so on the
summands in the L-packet of $\psi_v$ the factor $E_{a,\psi_v}^\vee$ is
the enhancement restricted to the joint centralizer
(Theorem~\ref{pi:joint-result}(ii)). If $N_v$ lies in a smaller orbit
than $O_a$, one must evaluate \eqref{iib:raw}; the joint fiber may then
vanish or have several constituents. For irreducible representations
with another semisimple parameter the joint fiber is zero.

By Theorems~\ref{pi:matrices} and~\ref{pi:rigidmatrices} a compact
arrow $b:E_i\to E_j$ acts on a right measurement by $f\mapsto fb$.
This is the transpose, whereas a group action on the dual uses the
inverse transpose. A change from the equation coordinate to
\eqref{iib:pair} transports the arrows by the same intertwiners as the
objects. Before parity is forgotten, $\bigotimes_v b_v$ is applied to
$\bigotimes_v u_v$ with the sign
\begin{equation}\label{iib:order}
                 (-1)^{\sum_{v<w}|b_w||u_v|}.
\end{equation}
For a compact projective test object $P_v$ the joint fiber is
$\bigoplus_a E_{a,\psi_v}\otimes\Hom(P_v,a)^\vee$, the last factor
being even. Thus compact induction from a level $U$ gives $(a^U)^\vee$
in this factor and $a^U$ on the right measurement. These conventions
apply also to idempotent summands.

\subsection{The calibration character}\label{iib:calibration}

The joint fibers are representations of the rigid covers of the local
component groups, whereas $S$ maps only to the component groups
themselves. The tensor product of the joint fibers at a finite set of
places is therefore a representation of a central extension
$\widetilde S_P$ of $S$. To obtain a representation of $S$ we twist it
by a character $\Lambda_P$ of $\widetilde S_P$ that extends the common
central character. Proposition~\ref{iib:descent} shows that such
extensions exist. They form a torsor under the characters of $S$, and
the choice affects the multiplicities. We then fix $\Lambda_P$ by a
norm enlargement of the center (Lemma~\ref{iib:norm} and
\eqref{iib:calib}) and show that the result does not depend on the
enlargement.

A place $v$ is \emph{nonexceptional} if the form is quasi-split and
unramified at $v$, with the chosen quasi-split identification, trivial
rigid data and compatible Whittaker and hyperspecial data, and $\psi_v$
is unramified with trivial Deligne triple. The other places, finitely
many, are \emph{exceptional}. For a finite set $P$ of places containing
the exceptional places, write $A_v^r\to A_v$ for the rigid cover of the local component group
and the local component group itself, using the pullback at $z_v$.
Put
\[
 \widetilde S_P=\pi_0\left(D\times_{\prod_{v\in P}A_v}
                           \prod_{v\in P} A_v^r\right),\qquad
 L_P=\ker(\widetilde S_P\longrightarrow S).
\]
A tuple of changes of the inner twist by local pure classes is called
\emph{balanced} if the product over the places of their characters on
$Z_g$ is one (\S\ref{pi:balance}). The localization of a global pure
class is balanced.

At a nonexceptional place $v$ let $a_v^0$ be the irreducible
representation with semisimple parameter $\theta_v$ and nonzero
vectors fixed by the chosen hyperspecial subgroup. It is unique, and
its joint fiber is the trivial line, by
Proposition~\ref{pi:spherical-prop}. For an irreducible representation
$\pi=\bigotimes'_v\pi_v$ of $G(\A)$, a finite set $P$ of places is
\emph{adapted to $(\psi,\pi)$} if it contains the exceptional places
and every other place $v$ with $\pi_v\not\simeq a_v^0$. If no finite
set is adapted to $(\psi,\pi)$, we put $E_{\psi,\pi}=0$. This is forced
by the global arithmetic kernel of \S\ref{iib:prediction}: each of its
vectors lies in a finite tensor product of local arithmetic kernels,
tensored with the spherical lines at all other places, and these lines
generate the representations $a_v^0$, so such a $\pi$ has no summand
in it. Sphericity of $\pi_v$ outside $P$ would not suffice: a spherical
representation with another Satake parameter has joint fiber zero
at $v$, and omitting $v$ from $P$ would replace this zero by a trivial
line.

\begin{proposition}[The global joint fiber]\label{iib:descent}
Fix a global inner twist of the adjoint group and a balanced tuple of
changes. Then $L_P$ is central in $\widetilde S_P$ and acts on every
tensor product $\bigotimes_{v\in P}E_{\pi_v,\psi_v}$ of joint fibers by
one character $c_P$ of $L_P$, the \emph{$L_P$-character}, which extends to $\widetilde S_P$. Given an
extension $\Lambda_P$, the \emph{global joint fiber}
\begin{equation}\label{iib:E}
 E_{\psi,\pi}=
 \left(\bigotimes_{v\in P}E_{\pi_v,\psi_v}\right)
                 \otimes\Lambda_P^{-1}
\end{equation}
is an $S$-module for every $\pi$ with $\pi_v\simeq a_v^0$ at the places
outside $P$. The extensions
can be chosen compatibly as $P$ increases. A change of the rigid
coordinates of the joint fibers by characters $\beta_v$ preserves this
module if $\Lambda_P$ is transported by $\prod_v\beta_v$ on the common
cover.
\end{proposition}

\begin{proof}
Recall \S\ref{pi:balance}. Since $D^\circ=Z_g^\circ$, the kernel $L_P$
is represented by lifts of central elements. Indeed the identity
components of the preimages under the central isogenies surject onto
the identity components below. The lifts of central elements are
central, and by the rule for rigid central weights they act by scalars,
also on the entire intermediate extension. For the changes under
consideration the ratios of these scalars cancel by balance.

Write $H_*=(H_{\rm der})_{\rm sc}$ and $Z_*=Z(H_*)$. On
$Z_*^{\Gamma_v}$ the joint fibers have the central character inverse
to the Kottwitz character of the local adjoint inner class, by
functoriality of \cite[Corollary 7.11]{iibDil} for the map to the
adjoint group. The product of these characters on $Z_*^\Delta$ is
one. In fact, for a reductive group with fundamental group $B$ and a
finite Galois splitting field $E/F$, localization on $H^1$ is given on
torsion coinvariants by the inclusion $B[V_E]_0\to B[V_E]$, where $V_E$
is the set of places of $E$ and the subscript denotes the kernel of
summation. The local classes therefore sum to zero in the global
coinvariants \cite[Proposition 4.6.2, Theorem 5.5.2 and Corollary
5.5.7]{iibBK}. This also gives the balance assertion.

To extend $c_P$, write an element of $L_P\cap[\widetilde
S_P,\widetilde S_P]$ as a product of commutators in $\widetilde S_P$
and lift the adjoint images of the entries to $H_*$. The product of
the lifted commutators lies in $Z_*$, since $S$ embeds in $H_{\rm ad}$.
It is globally fixed, because the Weil part changes each lift only by
a central factor. In every local cover the element is represented by
this same central element, again because central factors cancel in
commutators. Hence $c_P$ is trivial on $L_P\cap[\widetilde
S_P,\widetilde S_P]$, and it extends through the finite
abelianization. With any extension, \eqref{iib:E} is an $S$-module,
and the extensions form a torsor under the characters of $S$. On a
common cover the transported character has the required scalar on the
full kernel over $S$, so it is trivial on the kernel of the projection
to the new cover.

For compatibility in $P$, let $v$ be a place outside $P$ at which the
form is quasi-split and unramified, with the chosen quasi-split
identification, trivial rigid data, compatible Whittaker and
hyperspecial data and the spherical normalization. The spherical
projection is zero unless $r_v$ is
unramified and the Deligne triple is trivial. In that case it is one
trivial even line on the zero orbit, also for a nontrivial Arthur
triple. Pair this line with its dual by dual generators. Forgetting the
added component is surjective and the $L_P$-character pulls back, so
the extension pulls back too.
\end{proof}

\paragraph{A common choice of central lifts.}
Put $U=G_{\rm sc}$ and $C=Z(U)$. For $s\in S$ lift its adjoint image
to $a\in H_*$. Its discrepancy under the Galois action through the
Weil part, $\partial a(\gamma)=a^{-1}\,{}^\gamma a$, takes values in
$Z_*$ and defines a class in $H^1(F,Z_*)$ independent of the lift. The
Arthur homomorphism introduces no discrepancy, since $\SL_2$ has no
characters.

\begin{lemma}[Norm enlargement]\label{iib:norm}
There are a finite group $K$ of multiplicative type mapping onto $C$
and a closed embedding $K\hookrightarrow T$ into a torus with the
following property. For the group
\[
           \cP=U\times^K T,\qquad Q=\cP/U=T/K ,
\]
whose derived group is $U$, the given inner twist of the adjoint group
lifts to a pure inner twist of $\cP$, and every prescribed class
$\partial a$ dies in $H^1(F,\widehat Q)$. One may prescribe any finite
list of such classes.
\end{lemma}

\begin{proof}
\emph{Step 1: the group $K$.} Choose $K$ a product of groups
$\operatorname{Res}_{k_i/F}\mu_{d_i}$ for finite separable extensions
$k_i/F$, mapping onto $C$ by generators over a splitting field and
their conjugates. The obstruction in $H^2(F,C)$ to lifting the adjoint
inner twist lifts to $H^2(F,K)$. Indeed, spread the data over a
nonempty affine open. For the finite flat kernel of $K\to C$ the third
flat cohomology is dual to compactly supported degree zero cohomology
of its finite \'etale Cartier dual \cite[Theorem 1.1]{iibDH}, which
vanishes. Restrict to the field and use the flat Kummer sequence. The
obstruction is thus represented by classes in
$\operatorname{Br}(k_i)[d_i]$, also when $p\mid d_i$.

\emph{Step 2: the support.} Duplicate each coordinate as necessary,
mapping the copies by multiplication. Split its vector of local
invariants as a sum of pairs of opposite invariants at a place $w$ of
the support and an auxiliary place $b$ off the support. Let $d_i'$ be
the prime-to-$p$ part of $d_i$, and choose $b$ split in the constant
field extension of $k_i$ generated by the roots of unity of order
$d_i'$. Then the residue field of $b$ has size congruent to one modulo
$d_i'$, and the ground field $k_i$ is not changed. Reciprocity gives
the classes and their sum. Keep a zero class if the support is empty.

\emph{Step 3: local characters.} On one resulting coordinate write
$k_0=k_i$ and $d=d_i>1$. Under the injection of $Z_*$ into the dual
of the finite group $K$, the prescribed classes give characters of
exponent dividing $d$ over $k_0$, by Shapiro's lemma. We express each
as a product of cyclic characters of exact order $d$ at both places
$w$ and $b$. To prescribe characters of exponent dividing $d$ locally,
use the injection, for a finite set $R$ of places,
\[
    \prod_{v\in R} k_{0,v}^\times/k_{0,v}^{\times d}
          \hookrightarrow I(k_0)/I(k_0)^d,\qquad
    I(k_0)=k_0^\times\backslash\A_{k_0}^\times .
\]
It holds because a rational element which is a $d$-th power at every
place outside $R$ is a $d$-th power. For the prime-to-$p$ part adjoin
the roots of unity by a constant field extension; Kummer theory and
Chebotarev's theorem give a root there, and a generator of the cyclic
group of the constant extension fixes a root by the same local test,
giving one downstairs. For the $p$-part, a local $p$-th power has zero
differential. The map from the global differentials of $k_0$ to the
continuous local differentials is injective, since a rational
uniformizer maps to a local parameter with nonzero differential. Hence
the rational element has zero differential, and it is a $p$-th power,
since the kernel of the global derivation is $k_0^p$ by a separating
variable. Iterate, using the uniqueness of local $p$-th roots, and
combine the coprime powers. The displayed groups are compact by the
degree and unit descriptions, so characters extend by duality.

At $w$ write the prescribed character as a product of two or three
characters of exact order $d$. On every odd prime-power part any
value at a uniformizer is a sum, in additive notation, of two or three
units. At the prime two use two units for an even value and three for
an odd value. Put the character of the unit group in the first factor.
At $b$ either length works. For each prime power $r^j\Vert d$ the
character group has a quotient $\F_r^2$, by evaluation on a
uniformizer and on an independent unit of full order modulo $r^j$-th
powers. Use residue units for $r\ne p$ and $1+\varpi_b$ for $r=p$, by
its first nonconstant term. Evaluation on this unit is onto, since a
character of the cyclic subgroup that the unit generates in the
compact quotient by $r^j$-th powers extends by duality. Every vector
of $\F_r^2$ is a sum of two
or three nonzero vectors. Lift the summands, taking the last by
subtraction. Globalize all but the last local prescriptions, and take
the last by division into the prescribed global character. Include the
trivial character for an empty list. For a zero class use just $b$.

\emph{Step 4: the torus.} For each resulting cyclic field $E/k_0$ use
its norm-one torus, and embed $\mu_d$ by scalars in all of them. The
product over the coordinates, with restriction of scalars, gives $T$.
The Brauer class dies in each field $E$, since $E$ has the full local
degree $d$ at the places of its support. It therefore dies in degree
two of each norm-one torus by Hilbert's Theorem 90. Its image in
$H^2(F,Z(\cP))$ is zero, which gives the pure lift.

\emph{Step 5: the classes $\partial a$.} The dual isogeny $\widehat
Q\to\widehat T$ has finite kernel dual to $K$, through which $Z_*$
maps. On each cyclic factor the fixed points of the dual norm-one
torus contain the class of $(1,\zeta,\ldots,\zeta^{d-1})$ modulo
scalars, for a primitive $d$-th root of unity $\zeta$. Lift it with
product one. Cyclic permutation changes the lift by a primitive
scalar, so the connecting class generates the character group of
$E/k_0$. The computation for a single factor applies to the diagonal
inclusion by projection onto that factor before dualizing. The
connecting images thus contain the prescribed classes, which proves
the vanishing.
\end{proof}

\paragraph{Independence of the enlargement.}
Choose local rigid inner twists $x_v$ of $U$ lifting the local adjoint
inner twists, as auxiliary data, such that the central characters
$c_v$ of their joint fibers on $Z_*$ have product one. Such characters
exist: extend the local characters on $Z_*^{\Gamma_v}$ and correct
their product using the annihilators of these subgroups. The
annihilators generate that of $Z_*^\Delta$ by finite duality and
Chebotarev's theorem. Indeed a subgroup meeting every conjugacy class
is the whole group, since the coset action of a proper subgroup has
mean fixed-point count one and therefore admits a derangement.
Lemma~\ref{iid:torsors} realizes these characters by rigid inner
twists with the specified adjoint identifications and computes the
two local pairings used below.

Let $\cP_j$ be enlargements as in Lemma~\ref{iib:norm}, with abelian
quotients $Q_j$, maps $\iota_j:Z_*\to\widehat Q_j$ and global pure
lifts $b_j$ of the given adjoint inner twist. Let $y_{j,v}$ be the
central torsor of lifts of the given identification from the pushed
auxiliary twist to $b_j|_v$. All the characters below are taken in
the convention of the joint fibers, not of their duals. Let
$\ell_{j,v}$ be the torus pairing character of $y_{j,v}$ on the
components of
\[
 \{t\in\widehat Q_j:t^{-1}\gamma(t)\in\iota_j(Z_*)
                                   \text{ for every }\gamma\in\Gamma_v\}.
\]
By the central rigid pairing, its restrictions to the fixed points of
the torus and to $\iota_j(Z_*)$ are the characters of the pure lift and
of the auxiliary twist, respectively. In particular $\ell_{j,v}$
evaluates a point even when the point itself is not fixed. For $s\in
S$ and $a$ as above one can now take a lift with central coordinate
$t_j$, and put
\[
 t_j^{-1}\gamma(t_j)=\iota_j(\partial a(\gamma))^{-1},\qquad
 \Theta_j(s)=\prod_v\ell_{j,v}(t_j).
\]
The two discrepancies cancel. Changing the central coordinate by a
global fixed point changes the product by one, by reciprocity for
$b_j$, and changing $a$ by $z\in Z_*$ changes it by one, by the
normalization of the auxiliary twists. Multiplication of lifts makes
$\Theta_j$ a character of $S$. By the central torsor pairing, the
evaluation on the local system, hence on its symbol, is the action
through the auxiliary twists times $\Theta_j$ on common lifts.

The auxiliary twists can be taken trivial at almost all places: the
local characters on $Z_*^{\Gamma_v}$ are trivial wherever the adjoint
inner class is, and the correction of their product uses finitely many
places. As in \S\ref{pi:balance}, the places at which an auxiliary
twist is nontrivial must be among those at which the joint fibers are
multiplied. We therefore carry out the following construction on a
finite set $P'\supset P$ containing these places and the places at
which the auxiliary and the given rigid coordinates differ, and we
write $P$ for $P'$ until $\Lambda_P$ has been transported to the given
rigid coordinates. Then $c_v$ is trivial outside $P$, and
$\prod_{v\in P}c_v(z)=1$ for every $z\in Z_*$.

It remains to define the character $\Lambda_P^0$ of $\widetilde S_P$
attached to the auxiliary twists. In the auxiliary coordinates let
$C_{\rm com}\subset\widetilde S_P$ be the subgroup of \emph{coherent
lifts}, formed as follows. Push the auxiliary twists forward to $G$,
with band the image of $C=Z(U)$. The quotient of $G$ by this band is
the product of its adjoint group and its abelianization. Lift a
representative in $D$ of $s\in S$ once to the dual group of this
product, and take its image in every local cover. Its derived
coordinate is the same lift $a\in H_*$ of the adjoint image of $s$ at
every place, and by functoriality the central weight of the pushed
twist reads only this coordinate, as in \eqref{iid:raw}. The coherent
lifts form a subgroup mapping onto $S$, and the $L_P$-character is
trivial on $C_{\rm com}\cap L_P$: a change of the common derived lift
by $z\in Z_*$ multiplies the action by $\prod_{v\in P}c_v(z)=1$, by
the normalization of the auxiliary twists, and a change by a global
central element contributes one by balance. Since $L_P$ is central and
$\widetilde S_P=L_PC_{\rm com}$, the formulas
\begin{equation}\label{iib:calib}
  \Lambda_P^0(lh)=c_P(l)\quad(l\in L_P,\ h\in C_{\rm com}),
  \qquad \Lambda_P=\Lambda_P^0\,\Theta_j^{-1}
\end{equation}
define the extension of $c_P$ trivial on the coherent lifts and the
calibration in these \emph{fixed auxiliary} coordinates. The first
formula does not depend on the decomposition $lh$, by the calculation
of $C_{\rm com}\cap L_P$ just made; in the second, the character
$\Theta_j$ of $S$ is pulled back along the quotient map. We transport
$\Lambda_P$ to the given rigid coordinates by
Proposition~\ref{iib:descent}.

The transported character descends uniquely from the enlarged set
$P'$ to the original set $P$. Indeed, forgetting the coordinates at the
added places is a surjection $\widetilde S_{P'}\to\widetilde S_P$,
since each map $A_v^r\to A_v$ is surjective, and its kernel lies in
$L_{P'}$. At an added place the given rigid data are trivial and the
joint fiber of $a_v^0$ is the trivial line
(Proposition~\ref{pi:spherical-prop}). Hence the $L_{P'}$-character in
the given coordinates is the pullback of the $L_P$-character $c_P$,
and the transported character, which extends it, is trivial on the
kernel. Two choices of $P'$ give the same
descent, as one sees on their union: the coordinates added there are
trivial in both systems, and they contribute one on the coherent lifts
and on the central kernel. From now on \eqref{iib:E} and
$E_{\psi,\pi}$ refer to this calibration.

It remains to show that \eqref{iib:calib} does not depend on $j$. For
two choices form $\cP_{12}=G_{\rm sc}\times^{K_1\times K_2}(T_1\times
T_2)$, using the product map to the center. Its center $T'_{12}$ is a
torus and its abelian quotient is $Q_1\times Q_2$. The pushes of the
two pure lifts to $\cP_{12}$ differ by a global $T'_{12}$-torsor
$Y_{12}$, which we take from the second pushed lift to the first.
Locally $Y_{12}$ is then $y_{1,v}y_{2,v}^{-1}$, the quotient of the two
pushed torsors, since the common auxiliary twist cancels. The pair $(t_1,t_2)$ maps to a fixed element
$t$ of $\widehat T'_{12}$, as its discrepancy lies in the image of
$(\iota_1,\iota_2)$. Consequently
\[
             \Theta_1(s)/\Theta_2(s)
                   =\prod_v\ip{Y_{12,v}}{t}=1 ,
\]
the pairing being taken in the same convention. Changing the
auxiliary twists multiplies the tensor product of their joint fibers
by the product of the change characters. In $y_{j,v}$ the same change
occurs in the source of the identification, so it contributes the
inverse product to $\Theta_j$. This proves independence within this
construction, also at a smaller orbit. The construction requires the
identifications of the adjoint inner twists.

\paragraph{The quasi-split Whittaker normalization.}
On a quasi-split group the calibration can be computed directly.

\begin{proposition}[Calibration in Whittaker coordinates]\label{iib:whittaker}
Let $G$ be quasi-split, with the identity adjoint inner
identification, and use at every place the trivial rigid inner twist,
with the local correspondences normalized by the local components of a
fixed global Whittaker datum (Theorem~\ref{pi:ordinary}(vi)). Then
$\Lambda_P=1$ for every finite set $P$ as above.
\end{proposition}

\begin{proof}
In the construction above take the auxiliary twists $x_v$ of $U$ to be
trivial. They lift the trivial local adjoint inner twists, and their
central characters are $c_v=1$, so their product is one. Take the
trivial pure lift $b_j$ of the trivial adjoint inner twist to
$\cP_j$, with the identity local identifications. Then every torsor
$y_{j,v}$ is trivial, hence $\ell_{j,v}=1$ and
\[
          \Theta_j(s)=\prod_v\ell_{j,v}(t_j)=1\qquad(s\in S).
\]
The group $L_P$ is represented by lifts of central elements, which act
on the joint fibers by the rigid central weights (proof of
Proposition~\ref{iib:descent}). For trivial rigid inner twists these
weights are trivial, so $c_P=1$, and its extension $\Lambda_P^0$
trivial on $C_{\rm com}$ is the trivial character. By \eqref{iib:calib},
$\Lambda_P=1$ in the auxiliary coordinates. These are the given rigid
coordinates, so no transport is needed. By the independence just
proved, the value is the same for every enlargement.
\end{proof}

The proposition concerns the literal character in these coordinates.
A change of the rigid coordinates by characters $\beta_v$ multiplies
$\Lambda_P$ by $\prod_v\beta_v$ on the common cover
(Proposition~\ref{iib:descent}). The module \eqref{iib:E} is unchanged,
but $\Lambda_P$ need not be trivial in the new coordinates.

\subsection{The arithmetic multiplicities}\label{iib:prediction}

The \emph{global arithmetic kernel} is the restricted tensor product
$\cK_\psi=\bigotimes'_v\cK_{\psi_v}$ with respect to the spherical
lines, with compatibly chosen generators paired with dual generators.
The group $S$ acts on it by the descent dual to \eqref{iib:E}:
through common lifts to $\widetilde S_P$, twisted by $\Lambda_P$, on
the factors at $P$, and trivially on the spherical lines outside $P$.
Averaging over $S$ commutes with the union over $P$. On a fixed
irreducible representation the tensor product of the duals of the
finite factors agrees with the dual of their product, by the paired
spherical lines. Thus
\begin{align}
 V_\psi&=\Hom_S\left(\mathscr E_\psi,
                    \bigotimes\nolimits'_v\cK_{\psi_v}\right)
       =\bigoplus_\pi M_{\psi,\pi}\otimes\pi ,\label{iib:source}\\
 M_{\psi,\pi}&=\Hom_S(E_{\psi,\pi},\lambda_\psi)
       \simeq\Hom_S(\mathscr E_\psi,E_{\psi,\pi}^\vee),\qquad
 h_{\psi,\pi}=\dim M_{\psi,\pi} .\label{iib:M}
\end{align}
The isomorphism transposes a map. All copies of the same irreducible
representation are collected, even when restriction has
multiplicities. At a fixed level only finitely many irreducible
representations contribute, by local finiteness on a specified form
and the spherical calculation. We call $h_{\psi,\pi}$ the
\emph{arithmetic multiplicity}.

Since $\epsilon_\psi$ takes the values $\pm1$, character theory gives
the arithmetic multiplicity explicitly. If no finite set is adapted
to $(\psi,\pi)$, then $h_{\psi,\pi}=0$. Otherwise take any such set
$P$, and for $s\in S$ let $\tilde s\in\widetilde S_P$ be any lift.
Then
\begin{equation}\label{iib:hformula}
 h_{\psi,\pi}=\frac1{|S|}\sum_{s\in S}\epsilon_\psi(s)\,
      \Lambda_P(\tilde s)\prod_{v\in P}
      \tr\bigl(\tilde s\mid E_{\pi_v,\psi_v}^\vee\bigr).
\end{equation}
The summand does not depend on the lift, since $L_P$ acts on
$\bigotimes_{v\in P}E_{\pi_v,\psi_v}$ by $c_P$ and $\Lambda_P$
restricts to $c_P$ on $L_P$. The calibration cannot be omitted from
this formula. For a nonzero tensor product of joint fibers, unless
$c_P$ is trivial, the product of the local traces is not a function on
$S$. Even when it is, replacing $\Lambda_P$ by
another extension $\Lambda_P\zeta$ multiplies the summand by
$\zeta(s)$, which in general changes the multiplicity. For the same
reason a trace calculation must use this calibration also on the
summands outside the L-packet of $\psi$, where $N_v$ lies in a smaller
orbit.

For a trivial Arthur homomorphism the calibration of
Proposition~\ref{iib:whittaker} makes the generic member count once.

\begin{corollary}[The generic member]\label{iib:generic}
Let $G$ be quasi-split, in the Whittaker coordinates of
Proposition~\ref{iib:whittaker}, and let $\phi=1$. Let
$\pi_{\rm gen}=\bigotimes'_v\pi_v$, where $\pi_v$ is the member of the
L-packet of $\psi_v$ that is generic for the local component of the
Whittaker datum; at almost all places it is the spherical member, since
there the Whittaker and hyperspecial data are compatible. Then $E_{\psi,\pi_{\rm gen}}$ is
the trivial character of $S$, and $h_{\psi,\pi_{\rm gen}}=1$.
\end{corollary}

\begin{proof}
For $\phi=1$ Arthur's character $\epsilon_\psi$ is trivial
(\S\ref{iib:factors}), so $\lambda_\psi$ is the trivial line. At each
place the Arthur triple of $\psi_v$ is trivial, so the L-parameter of
$\psi_v$ is its Weil part together with its Deligne triple; it is
bounded, since the Weil part of a local Arthur parameter is bounded
(\S\ref{pi:arthur-fibre-s1}). By Theorem~\ref{pi:ordinary}(vi), in its
rigid form Theorem~\ref{pi:rigid}(iii), the L-packet has exactly one
generic member, the one with trivial enhancement. By
Theorem~\ref{pi:joint-result}(ii) and~(iv), the dual joint fiber of a
member of the L-packet is its enhancement restricted to the joint
centralizer. Hence every $E_{\pi_v,\psi_v}$ with $v\in P$ is the
trivial line. By Proposition~\ref{iib:whittaker} and \eqref{iib:E},
$E_{\psi,\pi_{\rm gen}}$ is the trivial character, and
$h_{\psi,\pi_{\rm gen}}=\dim\Hom_S(\one,\one)=1$.
\end{proof}

By Theorem~\ref{iib:main}, $\pi_{\rm gen}$ therefore occurs in
$\cD_{\sigma_\psi}^{\sm}$ with multiplicity one. Here genericity
refers to the local Whittaker data at every place.

\subsection{Statement of the theorem}\label{iib:statement}

\begin{theorem}[Main Theorem]\label{iib:main}
Let $G$ be a connected reductive group over $F$, and let $\ell\ge3$,
$\ell\ne p$. Fix the inner form, and work on the sum over the forms
$G^\xi$, $\xi\in\ker^1(F,G)$, with the central lattice $\Xi$ of
\S\ref{iia:space}, in a fixed central character $\omega$ trivial on
$\Xi$, before any unitary degree twist is restored. For a pure
elliptic Arthur parameter $\psi$ with central character $\omega$, form
the global arithmetic kernel from the local arithmetic kernels \eqref{iib:kernel} and the
calibration \eqref{iib:calib} in the chosen rigid coordinates.
\begin{enumerate}[(i)]
\item For every such $\psi$ there is a finite-dimensional
$S_\psi$-module $W_\psi$ such that
\begin{align}
  m_{\sigma_\psi,\pi}
     &=\dim\Hom_{S_\psi}(E_{\psi,\pi},W_\psi)
        \quad\text{for every irreducible representation $\pi$ of
        $G(\A)$},\label{iib:alltypes}\\
  \cD_{\sigma_\psi}^{\sm}
     &\simeq\Hom_{S_\psi}\Bigl(W_\psi^\vee,
                       \bigotimes\nolimits'_v\cK_{\psi_v}\Bigr).
                                                        \label{iib:allgroups}
\end{align}
The sum of the spaces \eqref{iib:allgroups}, taken once for each
Langlands parameter, is the whole smooth discrete spectrum in the
central character $\omega$. In
particular $m_{\sigma_\psi,\pi}=0$ whenever the global joint fiber
$E_{\psi,\pi}$ is zero, and to compute all the multiplicities it
suffices to compute them for a set of irreducible representations
$\pi$ whose classes $[E_{\psi,\pi}]$ form a basis of the span of all
these classes in the rational representation ring of $S_\psi$.
\item For every such $\psi$ one can take $W_\psi=\mathscr E_\psi^\vee$.
Thus on the specified form, including an arbitrary common center of
the simple factors, there is an isomorphism of smooth
$G(\A)$-modules
\begin{equation}\label{iib:iso}
       \Hom_{S_\psi}\Bigl(\mathscr E_\psi,
                \bigotimes\nolimits'_v\cK_{\psi_v}\Bigr)
                 \ \simeq\ \cD_{\sigma_\psi}^{\sm}.
\end{equation}
Equivalently, for every irreducible representation $\pi$ of $G(\A)$
with central character $\omega$,
\begin{equation}\label{iib:comparison}
      m_{\sigma_\psi,\pi}=h_{\psi,\pi}
         =\dim\Hom_{S_\psi}(E_{\psi,\pi},\mathscr E_\psi^\vee).
\end{equation}
This includes zero spaces and repeated constituents. One choice of
either isomorphism works for all levels, their inclusions and
normalized averages. It intertwines the excursion operators when these
act on the source by their scalar values at $\sigma_\psi$.
\end{enumerate}
\end{theorem}

The proof is completed in \S\ref{iib:conclusion}. Part (i) uses none
of the calculations on individual simple factors: it follows from the
finite test of Theorem~\ref{iib:visible} on a single central diagram,
together with Corollary~\ref{iia:supplied} and
Theorem~\ref{iia:forward}. These multiplicities determine only the
pairing of $W_\psi$ with the span of the global joint fibers, and
part~(ii) computes this pairing. The passage to the determinant line requires
a calculation even when that line pairs to zero with every global
joint fiber.

The equivalence of \eqref{iib:iso} and \eqref{iib:comparison} is
Theorem~\ref{iib:assembly} below, which uses no comparison. By
\eqref{iia:local} and \eqref{iib:raw} a different semisimple parameter
gives zero on both sides, so the content of the theorem lies in the
irreducible representations over the prescribed semisimple parameters,
zeros included: the theorem detects the absence of a generalized
eigenspace as well as its multiplicities.

The proof of (ii) proceeds as follows.
\begin{itemize}
\item Appendix~\ref{iid:main} proves the central comparisons of
Proposition~\ref{iib:appD} from the local results of Parts~I and~II and
the compact, geometric and spectral comparisons of Part~III
(Corollary~\ref{iid:actual}, Propositions~\ref{iid:full}
and~\ref{iid:tails}). Appendix~\ref{iim:main} proves the comparison of
measurements (Theorem~\ref{iim:comparison}) from the geometric
comparison for ordered insertion of
Proposition~\ref{iim:geoinput}. Together they give the common
coefficient before its pairing with the determinant line is determined.
\item Tori are treated in Proposition~\ref{iib:torus}, and principal
Arthur homomorphisms on every form in
Proposition~\ref{iib:principalprop}. For inner type A the pairing is
Corollary~\ref{iib:innerlinear}, or Theorem~\ref{iit:linearall}. On a
quasi-split group with $\phi=1$ the generic member has arithmetic
multiplicity one (Corollary~\ref{iib:generic}).
\item For outer type A, types B and C, and type D with a fixed vector
node, Theorem~\ref{iit:classicalall} gives the isolated traces
\eqref{iib:cosettrace} with the multiplier actions. For $G_2$,
Theorem~\ref{iit:g2product} gives the projected trace
\eqref{iit:g2projected}.
\item For the groups of types ${}^3D_4$, ${}^6D_4$, $F_4$, $E_6$,
${}^2E_6$, $E_7$ and $E_8$, Proposition~\ref{iis:factor} gives the
equivariant comparison \eqref{iis:equiv} on one z-extension, from the
calculations at trivial Arthur homomorphism and the graded calculation
of Proposition~\ref{iis:grdalt}.
\end{itemize}
Theorem~\ref{iib:conditional} descends these comparisons to $G$ along
the central diagrams (Lemma~\ref{iib:jointdescent}), and
Theorem~\ref{iib:assembly} assembles the multiplicities into the
isomorphism.

The comparisons of multiplicities are made by restriction in
\S\ref{iib:linear}, by traces in \S\ref{iib:transfer} and, when the
center changes, by the actions of \S\ref{iib:centres}.
At $\phi=1$ the proof in Appendix~\ref{iis:main} determines
the individual reference dimensions and uses positivity
in Theorem~\ref{iib:refreturn}. For $\phi\ne1$ it uses
the ordered rank on a proper Levi subgroup and the component
action in each degree (Propositions~\ref{iis:gradedstabilizer}
and~\ref{iis:grdalt}).

\subsection{From multiplicities to modules}\label{iib:modules}

\begin{theorem}[Multiplicities determine the discrete spectrum]\label{iib:assembly}
Keep the central lattice, the central character and the forms of
\S\ref{iib:setting}, and the calibrated local factors of
Proposition~\ref{iib:descent}.
\begin{enumerate}[(i)]
\item For one pair $(\psi,\pi)$, \eqref{iib:comparison} is necessary
and sufficient for $M_{\psi,\pi}\otimes\pi$ to be isomorphic to the
entire $\pi$-isotypic part of $\cD_{\sigma_\psi}^{\sm}$. This includes
a zero on either side. A positive equality implies that $\pi$ is
unitarizable.
\item The equalities for all irreducible representations, including
the zeros, are necessary and sufficient for the smooth
$G(\A)$-isomorphism \eqref{iib:iso}. One choice for each irreducible
representation gives compatible comparisons for right translation,
inclusion of fixed vectors and normalized averaging. In this case, at
every compact open subgroup $K$,
\begin{equation}\label{iib:levels}
     \dim\cD_{\sigma_\psi}^K=\sum_\pi h_{\psi,\pi}\dim\pi^K .
\end{equation}
\item Let the excursion operators act on the source by their scalar
values at $\sigma_\psi$. Then the isomorphisms intertwine them. If
(ii) holds for a list of parameters covering all occurring Langlands
parameters, each once, the sum of these isomorphisms is the full
smooth discrete space.
\end{enumerate}
\end{theorem}

\begin{proof}
A smooth vector in the discrete Hilbert sum is fixed by some compact
open subgroup $K$, and by Proposition~\ref{iia:point} only finitely
many summands have a nonzero $K$-fixed vector. Thus the smooth sum is
algebraic, and every summand $\cD_\sigma^{\sm}$ is semisimple for
$G(\A)$. By Schur's lemma and evaluation, its $\pi$-isotypic part is
$L_{\pi,\sigma_\psi}\otimes\pi$. Whenever the two dimensions agree,
choose a linear isomorphism $u_{\psi,\pi}:M_{\psi,\pi}\to
L_{\pi,\sigma_\psi}$ and use
\[
                        b\otimes v\longmapsto u_{\psi,\pi}(b)(v)
\]
on that summand. This proves the assertions for one irreducible
representation, and the sum over all of them is \eqref{iib:iso} by
\eqref{iib:source}. Conversely, apply $\Hom_{G(\A)}(\pi,-)$ to
\eqref{iib:iso}. A positive multiplicity embeds $\pi$ in the unitary
discrete spectrum. Every map just constructed commutes with the action
of $G(\A)$, hence with every compact average. Restricting the same map
at each level proves \eqref{iib:levels} and the compatibilities. For
(iii), the excursion operators act by scalars on the entire
generalized eigenspace of each given Arthur parameter, by
Corollary~\ref{iia:supplied}. For the sum use
Proposition~\ref{iia:primary} and \eqref{iia:sum}; only finitely many
nonzero terms meet any one level. Theorem~\ref{iia:forward} supplies
the indexing of all occurring Langlands parameters, independently of
the comparison of multiplicities.
\end{proof}
\space
\section{Two criteria for the comparison}\label{iib:tests}

This section gives the two general criteria by which the automorphic
multiplicities \eqref{iib:actual} are compared with the arithmetic ones
\eqref{iib:M} in the rest of this part. The first computes an automorphic
trace \emph{after} the finite projection defined by Arthur's
character: a trace
identity on a separating family of tests is equivalent to the
comparison (Proposition~\ref{iib:trace}). The second works
\emph{before} the projection. If the measurements on a finite family
come from one genuine representation $W$ of $S_\psi$
(Proposition~\ref{iib:morita}), then a positivity condition on $W$
gives all the lower bounds at once \eqref{iib:signsupport}, and a
single upper estimate then forces equality
(Theorem~\ref{iib:cost}). The second method needs more structure on
the automorphic side, which Appendix~\ref{iim:main} supplies. Throughout we fix a
finite set $P$ of places, containing the exceptional places, and use
the spherical idempotents as test functions outside $P$. In this part
``a place of $P$'' always means a place of this set.

\subsection{Separating a finite list}\label{iib:separation}

A Hecke eigensystem prescribes the spherical eigenvalues outside $P$.
Its \emph{fiber} consists of all the Langlands parameters with this
Hecke eigensystem that are under consideration, including those that
occur automorphically. At a fixed level only finitely many of them
occur, by Proposition~\ref{iia:point}, and one generalized eigenspace
among them can be isolated by finitely many excursion operators.
Indeed, for each other Langlands parameter $\sigma'$ on the list
choose an excursion operator $S_{\sigma'}$ whose values at $\sigma'$
and at the chosen parameter differ, and raise
$S_{\sigma'}-\sigma'(S_{\sigma'})$ to a power killing the generalized
eigenspace of $\sigma'$. The product of these
operators kills the other generalized eigenspaces and is invertible on
the chosen one; multiplying by a polynomial inverse there gives the
projector. By Theorem~\ref{iia:forward} Lagrange interpolation
suffices, and by Proposition~\ref{iia:onetuple} even a single
excursion operator. This argument requires access to the excursion
operators in the trace under study.

\begin{lemma}[Tests on a finite list]\label{iib:square}
Distinct irreducible representations on a finite list can be
separated by compactly supported Hecke test functions at a common
level. Given nonnegative weights $w_a$ on the list, there is one
compactly supported test function $f$ such that the trace of
$R(f)^*R(f)$ on each copy of each \emph{occurring} irreducible
representation $a$ on the list is $w_a$.
\end{lemma}

\begin{proof}
Choose a compact open subgroup $K$ with $a^K\ne0$ for every $a$ on the
list. The spaces $a^K$ of $K$-fixed vectors are simple modules over the
Hecke algebra $\mathcal H(G(\A),K)$, and they are pairwise
inequivalent. Indeed any nonzero vector of $a^K$ generates $a$, and
averaging its translates recovers $a^K$. Conversely a simple module
$a^K$ determines the irreducible representation it generates, since
the sum of all subrepresentations with no nonzero $K$-fixed vector
still has none. By the density theorem the finite-dimensional
quotients of $\mathcal H(G(\A),K)$ through which the modules $a^K$
factor are full matrix algebras with distinct maximal two-sided
ideals, and by the Chinese remainder theorem one can prescribe
arbitrary matrices on them. Take the scalar $(w_a/\dim a^K)^{1/2}$ on
$a^K$ and zero on the other modules on the list. On each automorphic
unitary summand the involution is the Hilbert adjoint, so
$R(f)^*R(f)$ is $w_a/\dim a^K$ times the projection onto $a^K$, with
trace $w_a$. This holds even if some proposed irreducible
representation on the list has no unitary structure.
\end{proof}

A weight in this lemma is assigned to an irreducible representation,
hence it is the same for every Langlands parameter at which that
representation occurs; repeated measurements of one irreducible
representation may be added before $f$ is chosen. The operator
$R(f)^*R(f)$ is positive on the whole Hilbert space, but we shall take
its trace only on the indicated discrete summand. Isolating that
summand in a trace formula expansion is a separate step.

\begin{proposition}[Projected trace criterion]\label{iib:trace}
Let $\Theta_{\sigma,P}(f)=\tr(R(f)\mid\cD_\sigma^{\sm})$ for
$f=\bigotimes_vf_v$ with $f_v$ the spherical idempotent outside $P$.
Fix a compact open level at the places of $P$, and let the
\emph{automorphic} and the \emph{arithmetic list} consist of the
irreducible representations $\pi$, spherical at the places outside
$P$ and with nonzero fixed vectors at this level, that occur in
$\cD_\sigma^{\sm}$, respectively have $E_{\psi,\pi}\ne0$. Write $K_P$
for this level. We use tests bi-invariant under $K_P$ at $P$, allowing
finite linear combinations of products. For $\pi$ on the union of the
lists put $T_\pi(f)=\prod_{v\in P}\Theta_{\pi_v}(f_v)$ on products, and
extend linearly. A family of tests \emph{separates} a list if the
restrictions of the $T_\pi$, for $\pi$ on the list, to its linear span
are linearly independent. To \emph{separate sums} on a partition of the
list, the functions $\pi\mapsto T_\pi(f)$ must be constant on the parts
and span all the functions constant on the parts. For the
irreducible representations on the union of the two lists,
\eqref{iib:comparison} is equivalent to
\begin{equation}\label{iib:projector}
 \Theta_{\sigma,P}(f)=
 \sum_{[s]\subset S}\frac{\epsilon_\psi(s)^{-1}}{|Z_S(s)|}
       \sum_\pi\tr(s\mid E_{\psi,\pi}^\vee)
                         \prod_{v\in P}\Theta_{\pi_v}(f_v)
\end{equation}
on a family of test functions separating this union. For a part of the
union one may equivalently use test functions that separate it and
vanish on the rest of the union. For test functions separating only
sums, the conclusion holds for the corresponding sums.
\end{proposition}

\begin{proof}
Recall that $P$ contains the exceptional places. Outside $P$ a
spherical irreducible representation on either list has the
prescribed Satake classes, hence is the unique spherical irreducible
representation with these classes at each place, namely $a_v^0$. The
automorphic list is finite by Proposition~\ref{iia:point}, the
arithmetic one by the local decomposition and the single spherical
lines. Thus distinct members of the union have inequivalent simple
modules over the Hecke algebra of $K_P$ at $P$, since their components
outside $P$ are common. For each test in this algebra, convolution
factors on both sides through the projection to the given level.
Consequently the left side is $\sum_\pi m_{\sigma,\pi}T_\pi(f)$ on this
finite union, with zero coefficients on the missing terms.
On the right, the coefficient of $T_\pi$ is the trace
of the averaging idempotent on $\lambda_\psi\otimes E_{\psi,\pi}^\vee$,
which is $h_{\psi,\pi}$, since a conjugacy class $[s]$ has
$|S|/|Z_S(s)|$ elements. Apply Lemma~\ref{iib:square}, or the given
separation, to the union of the two lists; a missing term has
coefficient zero. For a separating family the map from coefficient
vectors $(c_\pi)_\pi$ to the functions $f\mapsto\sum_\pi c_\pi T_\pi(f)$
on the family is injective, by the linear independence. For a part of
the union use the same map with the other coefficients zero. In the
partition case the map factors through the vector of the sums over
the parts and is injective on that vector. This gives both
implications in all three versions of the criterion. To factor the inner trace, use common lifts to
$\widetilde S_P$ and multiply the product of the dual local traces by
$\Lambda_P$ on the lift, as in \eqref{iib:hformula}. Enlarging $P$ and
shrinking the level detects every irreducible representation on
either side. In particular a vanishing after projection is tested even
when the global joint fiber is nonzero.
\end{proof}

One may also work with a finite list containing the full support on
both sides for the prescribed exterior, before fixing the level at
$P$. In this case first choose a finite separating family on that list,
and then take a common smaller level that fixes the tests on both sides
and admits fixed vectors on the entire list. Each new term outside the
list has both coefficients zero. In the applications using
Corollary~\ref{iib:emptyrow} such a list is given by the finite local
arithmetic lists at $P$ and the prescribed exterior. For a sum of
orientations take their union. For a finite outer action one can
intersect the level with all its translates.

\subsection{The common coefficient before projection}\label{iib:before}

We now state exactly the additional comparison used in the second
method. Fix a finite family of test objects $a$ at the places of $P$
for the same parameter, with global joint fibers $E_a$ as in
\eqref{iib:E}, and let $E$ be their direct sum. If the family includes
pure changes of the inner form, the central data are chosen
compatibly.

\begin{proposition}[Measurements with coefficients]\label{iib:input}\label{iib:appM}
Consider a finite family of test objects $a$ at the places of $P$ on
one group, with global pure changes of the inner form. Let
$\mathscr P(a)$ be the graded $D_\psi$-space of \S\ref{iim:frame}
(where the test object is written $P$ and the set of places
$\Sigma$): the cohomology, in all degrees, of the compact integrals of
$a$ with coefficients, at the character of the excursion algebra given
by $\sigma=\sigma_\psi$ and in the frame of $\sigma$. Put
$T_a=\mathscr P(a)^{Z_g}$. Then the following hold.
\begin{enumerate}[(i)]
\item Every stationary word of the excursion operators acts on
$\mathscr P(a)$ by its value at $\sigma$, including the insertions
with coefficients already present and the raising coordinate; at the
places of $P$ the local coordinates are those of
Proposition~\ref{iim:strict}. This holds on cohomology, with no
remaining infinitesimal matrix action.
\item The ordered insertion of arrows between the test objects
(Proposition~\ref{iim:insert}), also between ends related by the pure
changes, gives a unital right action on $\bigoplus_aT_a$ of the
tensor products over the places of $P$ of the local matrix units of
Theorems~\ref{pi:matrices} and~\ref{pi:rigidmatrices}, compatibly with
completion, localization, Hecke idempotents and \eqref{iib:order}.
After the calibration of \S\ref{iib:calibration} the spaces $T_a$
carry a compatible action of $S$.
\item The invariants $T_a^S=\mathscr P(a)^{D_\psi}$ vanish outside
degree zero, and in degree zero they are the maps from $a$ to
$\cD_\sigma^{\sm}$ at the places of $P$, with the fixed spherical
level outside $P$, residual part included
(Lemma~\ref{iim:vanishing}). For a \emph{primitive} test object $a$,
the projective cover at a level of one irreducible representation
at the places of $P$, denoted again by $a$, this means
$T_a^S=L_{a,\sigma}$. The comparison commutes with the
spherical maps for varying $P$.
\end{enumerate}
\end{proposition}

\begin{proof}
This is Theorem~\ref{iim:comparison}.
\end{proof}

\begin{proposition}[Common coefficient]\label{iib:morita}
For a finite family as in Proposition~\ref{iib:input} there is an
$S$-module $W$ with
\begin{equation}\label{iib:column}
     T_a\simeq\Hom_k(E_a,W),\qquad
     m_{\sigma,a}=\dim\Hom_S(E_a,W)
\end{equation}
on primitive products, compatibly with the arrows between the test
objects.
\end{proposition}

\begin{proof}
We apply Morita equivalence to the action and the invariants of
Proposition~\ref{iib:input}(i)--(iii), which
Theorem~\ref{iim:comparison} establishes before numerical
restriction: a right module over a full matrix algebra $\End_k E$ is
determined by one column. The tensor products of
the local matrix units of Theorems~\ref{pi:matrices}
and~\ref{pi:rigidmatrices} give all matrix units of $\End_kE$, up to
the signs \eqref{iib:order}, and the common central character cancels
on them. Thus $T=\bigoplus_a T_a$ is a unital
equivariant right module for $A=\End_k E$. Put $W=T\otimes_A E$. For
$E\ne0$ the map $t\mapsto(u\mapsto t\otimes u)$ from $T$ to
$\Hom_k(E,W)$ is an isomorphism. Indeed, in a basis of $E$, $W$ is
identified with the first column $Te_{11}$, and the other columns are
obtained from it by the matrix units $e_{1j}$. The map is independent
of the basis and equivariant. Apply the summand idempotents and take
invariants, using Proposition~\ref{iib:input}(iii). A zero space has zero
idempotent and contributes nothing, also when $E=0$. A compact
induction gives the level maps by the convention following
\eqref{iib:order}.
\end{proof}

Throughout, $[U:V]$ denotes the multiplicity of an irreducible
representation $V$ in $U$. For multiplicities it suffices to establish
the second equality of \eqref{iib:column} with a genuine
representation $W$ of $S$. For this numerical calculation we replace
$W$ by the sum of its isotypic components detected by the family, that
is, of the isotypic components of the irreducible constituents of the
$E_a$. Each
retained multiplicity is finite by \eqref{iib:column}: if $\rho$ is a
constituent of $E_a$, then $[W:\rho]\le\dim\Hom_S(E_a,W)=m_{\sigma,a}$.
The same replacement is understood in \eqref{iib:signsupport}; if its
positivity is witnessed by a test object with a further irreducible
constituent, that object is first included in the family. If
$p_{\lambda_\psi}$ is the projection onto the $\lambda_\psi$-isotypic
part of $W$, then
\begin{equation}\label{iib:signsupport}
  \tr(p_{\lambda_\psi}\mid W)
   =\frac{1}{|S|}\sum_{s\in S}\epsilon_\psi(s)\tr(s\mid W)>0
    \quad\Longrightarrow\quad m_{\sigma,a}\ge h_{\psi,a}
              \quad\text{for all }a.
\end{equation}
Indeed, a copy of $\lambda_\psi$ in $W$ gives an injection
$\Hom_S(E_a,\lambda_\psi)\hookrightarrow\Hom_S(E_a,W)$. The sign in
the projector is the inverse of the character of the \emph{dual} line,
that is, $\epsilon_\psi$ itself. This implication uses no
identification of the rest of $W$.

\subsection{Lower bounds and one upper estimate}\label{iib:positive}

This subsection completes the second criterion: lower bounds for all
multiplicities, together with a single upper estimate for a weighted
sum, force equality.

\begin{theorem}[Positive comparison]\label{iib:cost}
Let $i$ range over finitely many parameters, with possibly different
groups $S_i$, and write $\lambda_i=\mathscr E_i^\vee$.
\begin{enumerate}[(i)]
\item If $m_{ia}\ge h_{ia}$ for every pair and a nonnegative weighted
sum of the automorphic multiplicities is at most the same weighted sum of
the arithmetic ones, then equality holds for every pair of positive
weight.
\item Suppose \eqref{iib:column} holds with $W_i$ on each family. Let
$V_i\subseteq W_i$ contain all the isotypic components seen by that
family, and assume $V_i\ne0$. Let a real linear combination of the
measurements $m_{\sigma,a}$ of the families assign a cost
$c_i(\rho)$ to each copy of an irreducible representation $\rho$
allowed in $V_i$. Suppose the combination uses only the
indicated isotypic components and
\[
  0<c_i(\lambda_i)<c_i(\rho)\qquad(\rho\ne\lambda_i),
\]
the positivity at $\lambda_i$ being required in all cases. If the
combined measurement over all $i$ is at most $\sum_i
c_i(\lambda_i)$, then $V_i\simeq\lambda_i$ for every $i$, and
\eqref{iib:comparison} holds on the families.
\end{enumerate}
\end{theorem}

\begin{proof}
For (i), sum the nonnegative differences $m_{ia}-h_{ia}$ with their
weights. For (ii), subtract the proposed bound from the combined
measurement. The contribution of $i$ is
\[
 c_i(\lambda_i)\left(\sum_\rho[V_i:\rho]-1\right)
 +\sum_{\rho\ne\lambda_i}
           (c_i(\rho)-c_i(\lambda_i))[V_i:\rho].
\]
Since $V_i\ne0$, both terms are nonnegative integers times positive
real weights. The total being at most zero, every term vanishes:
$V_i$ has exactly one constituent, isomorphic to $\lambda_i$. Apply
\eqref{iib:column}.
\end{proof}

For (ii) a useful measurement is $a_i\dim V_i-t_i[V_i:\lambda_i]$ with
$0<t_i<a_i$. Its excess over $a_i-t_i$ is
\begin{equation}\label{iib:excess}
 (a_i-t_i)(\dim V_i-1)+t_i(\dim V_i-[V_i:\lambda_i]).
\end{equation}
The first term needs only an unsigned occurrence for each $i$.
Theorem~\ref{iib:upper} uses this measurement.
\space
\section{Tori and linear groups}\label{iib:linear}

This section treats the cases in which the comparison follows by
restriction from a group whose discrete spectrum is known. For tori
(\S\ref{iib:tori}) the Main Theorem is class field theory for framed
torsors. Section~\ref{iib:fibre} compares a group with the kernel of a
quotient map onto an induced torus; the same argument is used again
in \S\ref{iib:centres}. For $\GL_n$ and $\SL_n$ (\S\ref{iib:string})
the answer comes from L.~Lafforgue's correspondence \cite{Laff} and
the M{\oe}glin--Waldspurger description of the residual spectrum over
a global field \cite{MWGL}.

\subsection{Tori}\label{iib:tori}

We first record a lifting lemma for finite torus parameters, used
repeatedly below, and then prove the Main Theorem for tori.

\begin{lemma}[Lifting finite torus parameters]\label{iib:toruslift}
On a sufficiently small smooth affine open subset of $X$ let $\Pi$ be
the arithmetic fundamental group. For any torus $Q$ split on a finite
\'etale cover one has
\[
                 H^2(\Pi,\widehat Q(k)_{\rm tors})=0,
\]
with the discrete topology on the coefficients. Consequently a finite
torus parameter lifts, through any surjection of dual tori with torus
kernel, to a finite parameter.
\end{lemma}
\begin{proof}
Write the coefficient group as $L\otimes\Q/\Z$ with
$L=X_*(\widehat Q)$, on which $\Pi$ acts through a finite quotient;
only the lattice carries the Galois action. For finite coefficients
the map in degree two from group cohomology to \'etale cohomology is
injective. Indeed, represent a class on the group of a finite Galois
cover. If it dies on the curve, Hochschild--Serre expresses it as the
transgression of a torsor on that cover, and a finer finite Galois
cover kills the torsor. We may pass to unions by compactness of the
cochain domains.

The $p$-part vanishes by d\'evissage and the Artin--Schreier sequence
tensored with $L/pL$, whose two vector bundles are acyclic since the
curve is affine. For a prime $r\ne p$ the geometric affine curve has
zero $H^2$ and finite $H^1$ with finite $r$-primary coefficients
\cite[Theorem 59.83.10, Tag 03SC]{piSt}. Thus reduction on $H^1$ is surjective, and geometric
$H^1(L\otimes\Q_r/\Z_r)$ is the quotient of $H^1(L\otimes\Q_r)$ by the
image of $H^1(L\otimes\Z_r)$; to see this, pass to the inverse limit
and then to the union under multiplication by $r$. On the rational
space restriction to a trivializing cover is injective by the trace
argument. The weights there are $\ge1$ \cite{iiaWII}, using a power of
Frobenius fixing the components. Thus Frobenius minus one is
invertible on the rational space and surjective on the quotient, and
Hochschild--Serre for the procyclic Galois group of the constants
proves the vanishing.

For the lifting, a finite cocycle can be made torsion-valued by a
coboundary, since modulo torsion the coefficient group is a rational
vector space, on which finite group cohomology in degree one
vanishes. The dual sequence is exact on torsion points, since it
splits over $k$. Lift the cocycle on a common good open using the
vanishing just proved. Continuous cochains with discrete values have
finite image.
\end{proof}

\begin{proposition}[Tori]\label{iib:torus}
For a torus $T$, in the $\Xi$-invariant normalization, the joint
generalized eigenspaces of the excursion operators on the sum over
all the forms are the character lines of the group $\mathscr T$ of
$T$-torsors over $F$ with adelic trivialization. Each compatible
parameter gives one such line, on which the excursion operators act by
their values. These lines exhaust the smooth discrete space. Distinct
lines can have the same restriction to $T(\A)$.
\end{proposition}
\begin{proof}
We give the details of the bijection of \cite[Remark 12.10]{VL}.
Contracted product gives the exact sequence
\[
  1\longrightarrow T(F)\backslash T(\A)\longrightarrow
           \mathscr T\longrightarrow\ker^1(F,T)\longrightarrow1 .
\]
At a fixed level, modulo the central lattice, this is a finite abelian
calculation. Translation by a framed torsor commutes with the
excursion operators, since tensoring preserves the modifications and
the creation and annihilation operators. Each character line therefore
has a parameter. By \cite[Theorem 12.3 and Proposition 12.5]{VL} these
assignments are functorial for maps of tori with compatible central
lattices. In particular they are multiplicative by the diagonal, so
finite characters give torsion classes. These have finite
representatives, obtained by taking roots of the element defining a
coboundary. For an induced torus this map is class field theory.
Indeed the spherical translation at a place of the inducing field
reads the product around its Frobenius cycle, which is the character
given by Shapiro's lemma there; apply Chebotarev's theorem.

Embed $T$ in an induced torus $T^+$ with quotient $Q$, by a permutation
presentation of its character lattice. The sequence $1\to\mathscr
T\to\mathscr T^+\to\mathscr Q$ is exact at the first two groups: a
trivialization of the image in $\mathscr Q$ respecting the frames
gives a unique reduction to $T$. The embedding is closed, by
compactness in degree zero and injectivity on the rational degree
spaces. Every finite smooth character of $\mathscr T$ extends to one of
$\mathscr T^+$: divide by a compact open subgroup of $\mathscr T^+$ meeting
$\mathscr T$ in the kernel of the character, and extend in the finitely
generated quotient, with values in the divisible group of roots of
unity.

Lift a proposed finite parameter to $T^+$ by Lemma~\ref{iib:toruslift},
realize it there and restrict. This proves surjectivity for all tori.
For injectivity, extend a character with trivial parameter to
$\mathscr T^+$. After lifting a coboundary element its parameter is a
finite cocycle in $\widehat Q$. Realize it on $\mathscr Q$ by
surjectivity. Injectivity for $T^+$ identifies its pullback with the
extension, which is therefore trivial on $\mathscr T$.

This argument needs compatible central lattices on $T$, $T^+$ and $Q$.
For common refinements of arbitrary central lattices we work at the
given finite levels modulo the rational central points and the
central level. In this quotient two lattices of full degree rank have
an intersection of finite index, since its subgroup of degree zero is
finite. We pass to such intersections at a level common to the maps
$T\to T^+\to Q$, and at the end project back to the given central
lattices by finite averages, with the specified characters.
\end{proof}

Here $S=1$, and the local factors give the restriction of the line to
$T(\A)$. A level, central lattice or central character excluding the
character gives zero on both sides.

\subsection{Restriction to the kernel of a torus quotient}\label{iib:fibre}

We compare the discrete spectrum of a group with that of the kernel of
a quotient map onto a torus. The same argument is used again in
\S\ref{iib:centres}, where the center changes. Let $d:M\to T$ be a
smooth quotient map onto an induced torus $T$ whose kernel $H_0$ is
connected and contains the derived group. Suppose that on the framed
automorphic quotients the fiber of $d$ over $1$ is exactly the quotient
for $H_0$, that $d$ is open and surjective on adelic points, and that
the same holds integrally at almost all places. Choose the central
lattices compatibly, with independent lattices of full degree rank in
the image and the central lattice of $H_0$ on the fiber. For given
central lattices this is done by common refinement, as at the end of
the proof of Proposition~\ref{iib:torus}, at a level common to the
maps involved. Write
$A_\chi f(m)=\chi(d(m))f(m)$ for a character $\chi$ of $T$. For a lift
$\alpha$ of a Langlands parameter $\alpha_0$ of $H_0$ let $Y$ be the
finite group of multiplier characters preserving the conjugacy class
of $\alpha$.

\begin{lemma}[Restriction of one lift]\label{iib:neutral}
Assume the compact comparisons of excursion operators for the
inclusion and for torus twists. More precisely, assume that for test
objects inflated from the dual of $H_0$, compact extension from the
fiber of $d$ over $1$ intertwines the transpose operations at
compatible levels, and that multiplication by a torus character twists
the Langlands parameter accordingly. Suppose the lifts in question
differ by such twists. Then restriction induces an isomorphism
\begin{equation}\label{iib:fibreformula}
       (\cD_{M,\alpha}^{\sm})^Y\big|_{H_0(\A)}
                              \simeq \cD_{H_0,\alpha_0}^{\sm}.
\end{equation}
The same holds for the cuspidal spectrum.
\end{lemma}
\begin{proof}
\emph{Step 1: extension and restriction preserve the discrete
spectrum.} A smooth function on the fiber extends by right translation
through a sufficiently small compact open subgroup and by zero on the
other cosets in the base. Choose the subgroup so that its intersection
with $H_0(\A)$ fixes the function and its projection misses the
nonidentity rational points modulo the central lattice. This is
possible by discreteness and by the independence of the degrees of the
central lattices. Haar disintegration gives a fixed positive volume
factor on this subgroup. Thus both extension and restriction preserve
square integrability. The unipotent radicals agree, so they also
preserve cuspidality.

For discreteness, take a completely split good place outside the
levels. A spherical double coset from $H_0$ acts on the extension by
the corresponding coset of $M$, with unit compact volumes. The right
cosets agree because the integral torus supplies the quotient and
commutes with the translating cocharacter. The same calculation
applies to restriction. The spherical algebra of $M$ is finite over
the algebra supplied by these cosets and the central translations,
since the two cocharacter lattices from $H_0$ and from the center
together have finite index. Satake restriction identifies the orbit
sums on that sublattice, since the unipotent radicals and the modular
characters agree, and the full Laurent algebra is integral and finite
over the smaller invariant algebra, by the lattice index and the
finiteness of the Weyl group. The central classes modulo the level and
the central lattice are finite. Thus an extension of a discrete vector
has finite spherical orbit, and so does a restriction. Apply
Proposition~\ref{iia:point}.

\emph{Step 2: surjectivity.} Transpose the compact comparison with the
masses \eqref{iia:mass}; the volume factor is the same at the two
ends. Restriction therefore takes the summand for a Langlands
parameter of $M$ into the summand for its projection. Extend a vector
of the desired summand and decompose it on $M$. Retain the components
at the lifts of its Langlands parameter and twist them all back to
$\alpha$; the twists are trivial on the fiber. This proves
surjectivity from a single lift, and averaging over $Y$ does not change
the restriction.

\emph{Step 3: injectivity.} Let a $Y$-invariant vector $v$ vanish on
the fiber. By smoothness it vanishes over an open subgroup of the
compact base, modulo the central lattice. For the finite character
group $B$ of the quotient by this open subgroup, Fourier inversion
gives $\sum_{\chi\in B}A_\chi v=0$. Projection to the original summand
gives $|B\cap Y|v=0$. In particular no orthogonality inside a Hecke
eigenspace is needed.
\end{proof}

For the determinant $\GL_n\to\mathbb G_m$ the description of the fiber
follows from the diagonal section and the determinant on rational
points. Here is the compact comparison used for this inclusion. Work
at principal levels small enough to kill the rational automorphisms of
the framed determinant line. A coefficient inflated from $\PGL_n$ has
every modification of determinant degree zero \emph{at each leg}. Thus
the determinant bundle with its Frobenius and level remains fixed,
also through intermediate modifications, and its class in the framed
quotient of $\mathbb G_m$ is locally constant. On the open and closed
inverse image of the identity class, with the degree of its
representative normalized by the central lattice, a framed
trivialization of the determinant exists, and it is unique at these
levels; degree zero alone would not give its existence. It identifies
the diagrams with the $\SL_n$ diagrams. Indeed a vector bundle with
this trivialization is an $\SL_n$-bundle, and each determinant
modification extends uniquely as the identity. The Schubert bounds and Satake sheaves agree on the
neutral component of the affine Grassmannian, with the same root
groups. The identification respects fusion and the Weil actions on the
legs. The bounds on instability are cofinal, since the degrees are
fixed. Extension from this open and closed component therefore
commutes with the creation, Weil action and annihilation operators,
also for the dual test objects. For multiplication by a determinant
character the net change of determinant is the product of the degree
modifications transported to the torus. Applying its character gives
the corresponding scalar at each weight, by the torus calculation;
equivalently, apply the product and determinant maps with the torus
character at the second factor. This proves the two compact
comparisons used here. At hyperspecial places, and after a finite
projection onto a central character, the same identities follow by
averaging.

\subsection{General and special linear groups}\label{iib:string}

This subsection computes both sides for $\GL_n$ and $\SL_n$. Write
$[d]=\operatorname{Sym}^{d-1}(k^2)$ and $\nu=|\det|$. A \emph{Jordan
block} (in M{\oe}glin's terminology) is a parameter $r[d]=r\boxtimes[d]$
with $r$ an irreducible representation of the Weil group. We use the
linear correspondence with its usual local normalization, the
Langlands quotient convention and the Whittaker normalization for
restriction to $\SL_n$. In particular, for a lift of defect $\chi$ the
local action on the local arithmetic kernel is the one for the
inverse multiplier in \eqref{iib:J} below. First we record the local
calculation used on both sides of the comparison.

\begin{lemma}[Local self-twists of a Speh representation]\label{iib:local-string}
Let $\delta_v$ be a tempered irreducible representation of
$\GL_a(F_v)$ with bounded L-parameter $\phi_v$. Let $\Pi_v$ be the
Speh representation of length $d$ built on $\delta_v$, so that $n=ad$.
The scalar self-twists of the semisimple parameter of
$\phi_v\boxtimes[d]$ are those of $\delta_v$, and they identify the two
component groups of the projective parameter, at the semisimple
parameter and at the pair of nilpotents. The restriction of $\Pi_v$ to
$\SL_n(F_v)$ is multiplicity-free, and every character of the group of
self-twists occurs as an eigencharacter of the operators \eqref{iib:J}.
\end{lemma}
\begin{proof}
The stabilizer of the local semisimple parameter under scalar twists is
$Y_v=\{\chi_v:\delta_v\chi_v\simeq\delta_v\}$. Indeed the determinant
makes each such twist of the semisimple parameter finite. In the
Grothendieck group the semisimple parameter of $\phi_v\boxtimes[d]$ is
$\phi_v$ multiplied by a nonzero Laurent polynomial in the unramified
twist $\nu$, and multiplication by it is injective on this free module;
so the Arthur $\SL_2$ can be canceled. In the remaining pure
semisimple parameter the Jordan blocks of the Deligne $\SL_2$ are
recovered by subtracting successively from the largest weight. The
kernel of the map from the projective stabilizer to the twists is the
image of a connected linear centralizer. This identifies the component
group both at the semisimple parameter and for the joint action.

Choose the Whittaker model of $\delta_v$, using one rational
differential when working over the curve, and put $T_{\chi_v}W(g)=
\chi_v(\det g)W(g)$. On the induction of the $d$ twists in
\emph{increasing} order use
\begin{equation}\label{iib:J}
          A_{\chi_v}F(g)=
          \chi_v(\det g)\, T_{\chi_v}^{\otimes d} F(g).
\end{equation}
Equivariance under the Levi subgroup follows by cancellation of the
multipliers on the blocks. The operators multiply strictly, preserve
the unique irreducible socle $\Pi_v$ by duality and fix the normalized
spherical vector at almost all places. They span the commutant of the
restriction to $\SL_n(F_v)$. Indeed, by \S\ref{pi:central-branching-s1}
applied to $\SL_n\to\GL_n$, the smooth restriction of $\Pi_v$ is
semisimple of finite length, so its endomorphism algebra $\mathcal
C_v$ is finite-dimensional. Conjugation by $\GL_n(F_v)$ on $\mathcal
C_v$ is smooth: evaluation on finitely many vectors is injective on
$\mathcal C_v$, and an open subgroup fixing these vectors and their
images under a basis of $\mathcal C_v$ acts trivially. The action is
trivial on $\SL_n(F_v)$ and on the center, so it factors through the
compact group $F_v^\times/(F_v^\times)^n$, also when $p\mid n$, and
hence through a finite abelian quotient. Thus $\mathcal C_v$ is the
direct sum of its eigenspaces under conjugation. A nonzero operator on
which $g$ acts by $\chi_v(\det g)$ is an isomorphism from $\Pi_v$ onto
$\Pi_v\otimes\chi_v^{-1}(\det)$, so $\chi_v\in Y_v$ by the calculation
of the stabilizer above, and by Schur's lemma each eigenspace has
dimension at most one. Conversely, for $\chi_v\in Y_v$ the operator
\eqref{iib:J} is invertible and satisfies
$\Pi_v(g)A_{\chi_v}\Pi_v(g)^{-1}=\chi_v(\det g)A_{\chi_v}$. Since the
operators multiply strictly, $\mathcal C_v$ is the group algebra of
$Y_v$. It is commutative, so the restriction is multiplicity-free,
and every character of $Y_v$ occurs as an eigencharacter, because the
corresponding primitive idempotent of $\mathcal C_v$ is nonzero. On
the spherical tail the fixed line is unique, by restriction of unramified
induction. We index the constituents by the eigencharacters of the
operators $A_{\chi_v^{-1}}$, in the convention of the local arithmetic
kernel. Translation by $g$ then multiplies the enhancement by
$\chi_v(\det g)$.
\end{proof}

\begin{theorem}[Linear groups]\label{iib:split}
Use the local conventions above. For $\GL_n$ the elliptic
Arthur parameters are the single Jordan blocks $r[d]$, with $r$
irreducible of rank $a$ and $ad=n$. The automorphic answer is one copy
of $\Pi=\operatorname{Speh}_d(\delta)$, $\delta=\pi(r)$, and zero for
every other irreducible representation. It equals \eqref{iib:source}
with the usual linear normalization.

For $\SL_n$ take one lift $r[d]$ of the given projective parameter. The
automorphic answer is the invariant subspace of $\Pi|_{\SL_n(\A)}$
under
\[
          Y=\{\chi:r\chi\simeq r\}
\]
acting by the product of the operators \eqref{iib:J}. To identify this
action with \eqref{iib:source} use \eqref{pi:joint-branch} and
Lemma~\ref{iit:speh} in the indicated Whittaker normalization. A
restricted tensor product of local constituents occurs once if the
product of their characters on $Y$ is trivial, and otherwise has
multiplicity zero. In either group the nonzero answer is cuspidal for
$d=1$ and residual for $d>1$. These calculations exhaust the smooth
discrete spectra of both groups, with the excursion operators acting
by scalars and one summand for each Langlands parameter.
\end{theorem}

\begin{proof}
The proof uses the compact comparisons of Remark~\ref{iia:inputs}(a)
on $\GL_n$ and $\SL_n$.

\emph{Step 1: the parameters.} For the projective case take the lift
with finite determinant in Lemma~\ref{iib:lift}, with $M=\GL_n$ and
$U=\SL_n$; see also \cite[Proposition 5.3]{iibCon} for the arithmetic
lifting through a central torus. Ellipticity forces a single Jordan
block with $r$ irreducible, in both cases, since otherwise the scalars
on the blocks give a torus in the centralizer. This gives $r[d]$. A
different normalized lift differs by a finite character. The
projective centralizer is identified with $Y$ by taking the scalar
defect of a lift and using Schur's lemma. For $\GL_n$ the group
$S_\psi$ is trivial. In both cases $\epsilon_\psi=1$, since
$[d]\otimes[d]^\vee$ has only odd-dimensional constituents.

\emph{Step 2: the automorphic side for $\GL_n$.} By \cite[VI.9--10,
VII.4--6]{Laff} and \cite[theorem of the Introduction, (i)--(ii), and
Part IV, pp.~664--666]{MWGL} (Part IV there treats function fields),
$\delta$ is
cuspidal with tempered local factors, and the indicated Jordan block
occurs once, as the quotient of the normalized induction in decreasing
order $(d-1)/2,\ldots,(1-d)/2$. For $a=1$ use class field theory.
Conversely, the classification exhausts the discrete spectrum by these
copies. Retain the distinct degree twists allowed by the central
lattice, and impose the central character on the resulting sum. Each
copy is preserved by the excursion operators, since they commute with
right translation and its multiplicity is one, and they act on it by
scalars, by Schur's lemma. Proposition~\ref{iia:primary} gives a
semisimple Langlands parameter with the indicated Hecke eigenvalues at
the good places, and linear Chebotarev, in the form of
Lemma~\ref{iia:density}, identifies it with the semisimple parameter
of $r[d]$. The largest absolute weight recovers $d$, and its summand
recovers $r$, so the generalized eigenspace of this Langlands
parameter consists of this copy alone. This also proves the assertion
about cuspidal and residual spectrum on $\GL_n$.

\emph{Step 3: the arithmetic side for $\GL_n$.} By
Theorem~\ref{pi:linear-result2} the only nonzero summand of the local
arithmetic kernel of $\GL_n$ is the one in the L-packet. Indeed in
split weight all $k_i$ are one, so \eqref{pi:linear-4} gives precisely
the exponents of $\Pi_v$. The proof there uses the two conormal
projections and \eqref{pi:marked-characters-1}. For the multisegment
criterion compare \cite[Lemma 1.3 and \S4]{iibLo} on the same chains.

\emph{Step 4: the local action for $\SL_n$.} Apply
Lemma~\ref{iib:local-string} at each place. The global analogue of the
cancellation, or uniqueness of the cuspidal Jordan block, gives the
same self-twists for $\Pi$ and $r$. By Lemma~\ref{iit:speh} the
eigenvalues of $A_{\chi_v^{-1}}$ give the action of the centralizer on
the local arithmetic kernel \eqref{iib:kernel}, including the
spherical line. This calculation uses only the local lemma above and
the Whittaker normalization on bounded parameters.

\emph{Step 5: the global operator.} Realize $\Pi$ in its unique
automorphic copy. We show that multiplication by $\chi(\det)$ on this
copy is the restricted tensor product of the local operators
\eqref{iib:J}. The idea is to embed the copy into a space on which
these operators can be read off: the global Whittaker model if $d=1$,
and if $d>1$ an induced representation of cusp forms on a Levi
subgroup, reached by a constant term made into an eigenvector of the
central translations.

\emph{(a) The cuspidal case.} For $d=1$ the Whittaker coefficient for
a rational differential is a nonzero embedding of $\Pi$ into the global
Whittaker model. Multiplication by $\chi(\det)$ commutes with the
integral defining it, since the determinant is one on the unipotent
radical, and on the coefficient at $g$ it contributes the factor
$\chi(\det g)$. By local uniqueness of Whittaker models this is
exactly the product of the operators \eqref{iib:J}.

\emph{(b) A cuspidal constant term.} For $d>1$ the copy is residual.
Among the standard parabolic subgroups along which the constant term
is nonzero on this copy, take one with minimal Levi subgroup
$L=\prod_j\GL_{a_j}$. The normalized constant term is a nonzero map on
$\Pi$, and it is cuspidal in every Levi variable, by transitivity of
constant terms and minimality. Keeping the flag variable $g$, the map
intertwines right translation with the normalized induction of the
space of these cuspidal functions on $L$, with all degrees present.
Multiplying the original function by $\chi(\det)$ multiplies its
constant term at $(l,g)$ by $\chi(\det l)\chi(\det g)$.

\emph{(c) A central eigenmap.} We now extract an eigenvector for the
center of $L$ without choosing a normalization of residues. At a good
place take a nonzero hyperspecial vector in the global copy. Its
constant term is an eigenvector of the Satake image of the spherical
algebra of $\GL_n$ in the spherical algebra of $L$, since the
constant-term identity for convolution follows by integration over the
unipotent radical, with the modular half factor in the normalized
constant term. We make this calculation at the identity of the local
flag variable, leaving the other variables arbitrary. The spherical
algebra of $L$ is finite over this image, since the Weyl group
quotient is finite. The relations so obtained among the central
translations at this place hold for every value of the flag variable,
by the Iwasawa decomposition, since the vector is right invariant
under the hyperspecial subgroup there and the translations commute
with the local Levi action. Thus the central translations at this
place span a finite-dimensional space on the constant term, and their
degrees span a sublattice of finite index in the degree lattice of
$L$. Acting on the Levi variable, these translations commute with
right translation on the induced representation. Since our vector is
cyclic, every polynomial relation among them on its constant term
holds on the entire map. The center of $L$ of degree zero modulo its
rational points is compact, so it has a finite orbit on this smooth
value, and adding representatives of finitely many degree cosets
still leaves a finite-dimensional span. Consequently the algebra of
central translations on the constant-term map has finite-dimensional
image.

Choose a nonzero component of the map for one common generalized
character of this algebra, and apply to it a monomial of maximal
nonvanishing total degree in generators of the corresponding maximal
ideal. The resulting map is nonzero and is a simultaneous eigenvector
for the center. By irreducibility it embeds $\Pi$ into the normalized
induction of the cuspidal functions with that central character.
Removing the degree twists gives $\Xi$-invariant cusp forms, whose
spaces are finite-dimensional at a fixed level by
Proposition~\ref{iia:point}. We can therefore project to a nonzero
cuspidal tensor summand, and we now show that only one is possible.

\emph{(d) The cuspidal support.} At all good places the direct sum of
the linear parameters of this summand has the same Frobenius classes
as the semisimple parameter of $r[d]$. Here one starts with the
$\Xi$-invariant cusp forms and twists their parameters by the same
degree characters. These twists are $\ell$-adic units: at one common
good place the eigenvalues before twisting and the eigenvalues of
$r[d]$ are units, and the twist on each block is a common scalar
raised to a nonzero degree. Linear
semisimplicity, Lemma~\ref{iia:density} and the cuspidal
correspondence now give exactly the $d$ twists of $\delta$, each once.
In particular every $a_j$ equals $a$.

The embedding forces their order. At a good place at which the Satake
entries of $\delta_v$ are unitary, the spherical representation $\Pi_v$
is a subquotient of the induction from the corresponding $a$
determinant characters on blocks of size $d$. By the geometric lemma
its normalized Borel Jacquet weights are shuffles of $a$ increasing
strings of length $d$. The embedding gives a Jacquet quotient with
constant real exponent on each successive layer of size $a$. The first
such layer must take one lowest entry from each string, and induction
gives the increasing order. Hence the cuspidal tensor is uniquely
determined and occurs once on the Levi subgroup. For the unprojected
central eigenmap the same argument applies to each of its nonzero
projections, so its image already lies in this one summand.

\emph{(e) The phase.} The determinant of $r\chi\simeq r$ gives
$\chi^a=1$. Since all the blocks have size $a$, every central
translation used to extract the eigenmap commutes with the multiplier
on the constant term. The eigenmap therefore still intertwines
multiplication by $\chi(\det)$ with multiplication by $\chi(\det g)$
in the flag variable combined with multiplication by $\chi(\det l)$ in
the Levi variables. By the case $d=1$, applied to each block, the
latter is the product of the $d$ Whittaker operators, also after the
fixed degree twists. In the increasing induction the embedding lands
in the restricted tensor product of the unique local socles, as one
sees by contracting against arbitrary functionals in the other
variables and applying the local socle property. By the same property
and the spherical generators outside finitely many places, the space
of such embeddings is a line, and changing the embedding by a scalar
does not change the operator. We have proved
\[
                  A_\chi=\bigotimes\nolimits'_v A_{\chi_v}
\]
on the automorphic copy, including the residual case.

\emph{Step 6: restriction to $\SL_n$.} Apply Lemma~\ref{iib:neutral}
to the determinant, first refining the central lattice of $\GL_n$ to
accommodate the lift. Two lifts of the same projective parameter
differ, after conjugation, by a character whose $n$-th power has finite
image, by the determinant condition. This character therefore has
finite image and is a determinant twist, by class field theory. The
cuspidal and the total versions give the residual assertion by
subtraction. In the notation of \eqref{iib:defect}, an element of
defect $\chi$ has $b(s)=\chi^{-1}$, hence uses $A_{\chi_v^{-1}}$ in the
convention of the local arithmetic kernel. This simultaneous inversion
permutes $Y$ and leaves its projector unchanged. On a restricted tensor
product of local constituents the chosen eigencharacters multiply,
since the operators fix the spherical generators outside finitely many
places. The average over $Y$ therefore has rank one on the
multiplicity line if the product of the characters is trivial, and
rank zero otherwise. Every irreducible representation not occurring in
the restriction has multiplicity zero.

\emph{Step 7: exhaustion on $\SL_n$.} Finally let a nonzero
generalized eigenspace on $\SL_n$ be given, without a proposed lift.
Extend a nonzero vector by the construction on the fiber over $1$ of
Lemma~\ref{iib:neutral}; its extension is discrete. Decompose it at
its level on $\GL_n$ and restrict the finitely many components. By the
compact comparison for the determinant, each nonzero restriction is an
eigenvector of the excursion operators for the projected Langlands
parameter, and their sum recovers the given vector. Projection to the
given generalized eigenspace thus yields at least one linear lift and
proves that the excursion operators act by scalars on the entire
generalized eigenspace. Each lift is a single Jordan block, by the
calculation on $\GL_n$, and its projective Arthur parameter is
elliptic, since its centralizer is the finite group $Y$. The argument
with determinant twists identifies all the choices, so each projected
Langlands parameter is counted once.
\end{proof}
\space
\section{Starting multiplicities from the trace formula}\label{iib:transfer}

This section derives starting multiplicities from trace formula
identities, for the classical groups in \S\ref{iib:classical} and for
the five Arthur homomorphisms of split $G_2$ in \S\ref{iib:g2}. The
useful output of a transfer calculation is a distribution on the
discrete spectrum with fixed spherical components outside $P$, and
Proposition~\ref{iib:trace} turns it into multiplicities. For the
classical groups, \S\ref{iib:classical} proves the trace identities of
a direct route by transfer (Lemma~\ref{iib:classicalsigns} and
Proposition~\ref{iib:classicalinput}) and deduces the individual
multiplicities from them (Proposition~\ref{iib:classicaltrace});
Theorem~\ref{iit:classicalall} of Appendix~\ref{iit:main} proves the
comparison with the multiplier actions, from the isometry comparisons
and the multiplier calculations there. For $G_2$,
Theorem~\ref{iit:g2product} proves the trace identities and the
projection (\S\ref{iib:g2}). In both calculations the trace identities
come before the identification of their local characters with the joint
fibers \eqref{iib:raw}. Both projections use the numerical conclusion of
Theorem~\ref{iim:comparison}: through Corollary~\ref{iib:emptyrow},
which gives the vanishing of the automorphic multiplicities at zero
joint fibers without any trace calculation, and, for the root
homomorphisms of $G_2$, through the common-coefficient argument of
\S\ref{iit:roots}.

We use the following convention throughout this part and its
appendices. For $s\in S_\psi$ and a place $v$, the \emph{character of
$\psi_v$ at $s$} is the virtual character
\[
 X_{v,s}=\sum_\pi\tr(s\mid E_{\pi,\psi_v}^\vee)\,\Theta_\pi ,
 \qquad X_s=\bigotimes_{v\in P}X_{v,s},
\]
the character at $s$ of Part~II; the trace is taken on a lift of $s$
to the rigid cover, with the calibration of \S\ref{iib:calibration}
in the global product.

\subsection{Classical groups}\label{iib:classical}

Let $G$ be the special orthogonal group of a nonsingular quadratic
space, a split symplectic group, or the unitary group of a hermitian
space over a separable quadratic extension. In characteristic two the
polar form in odd dimension has a radical line on which the quadratic
form is nonzero; we use the connected reductive special group, and
retain the discriminant action in even dimension. (Tori were treated
in \S\ref{iib:tori}.) Write the standard representation of $\psi$ as
a sum of distinct Jordan blocks $\tau_i[d_i]$, $1\le i\le k_0$, each
self-dual or conjugate-self-dual as required, and put
$n_i=d_i\dim\tau_i$ and $c=\phi(-1)$.

The multiplicities on these groups rest on two results: an identity
of local characters at $s$ on the isometry groups, proved first, and
the trace calculation of Proposition~\ref{iib:classicalinput}.

\begin{lemma}[Signs on the isometry groups]\label{iib:classicalsigns}
Let $K$ be a completion of the ground field and let $G_b$ be one of the
isometry groups of this subsection over $K$, on the pure inner form
given by $b$. Let $s$ be a standard endoscopic sign, with endoscopic
group $H$, let $\Phi_H$ be a bounded L-parameter of $H$ with composite
$\Phi$, and let $S_{\Phi_H}$ be its stable sum on the quasi-split group
$H$. Then, on the matching free regular charts of
Lemma~\ref{iit:formweights},
\[
  \mathcal T_{b,s}S_{\Phi_H}
       =e_b\sum_{\eta|_Z=\kappa_b}
               \tr(s\mid\eta)\,\Theta_{\pi_b(\Phi,\eta)} .
\]
Here $\mathcal T_{b,s}$ is the endoscopic transfer to $G_b$ at $s$, $Z$
is the fixed dual center, $e_b$ is the Kottwitz sign, $\kappa_b$ is the
character of $Z$ attached to the pure form, and $\pi_b(\Phi,\eta)$ is
the member of the packet of $\Phi$ on $G_b$ with enhancement $\eta$. We
take for $s$ the actual sign element of the dual group, before the
central quotient, and in even orthogonal dimension we use test
functions invariant under the outer automorphism.
\end{lemma}

\begin{proof}
For split symplectic groups and for the pure forms of split special
orthogonal groups the identity is the bounded line of
\eqref{pi:classical-transfer-2}, respectively of
\eqref{pi:pure-labels-3}. At a split place of a unitary group it follows
by induction on the linear group: the endoscopic group is a Levi
subgroup, the paired correcting characters are included in its
embedding, and the component group is trivial. On a torus, the
nonsplit binary torus included, it follows from reciprocity and the
pure pairing.

It remains to treat a quadratic field $E/K$, for the even special
orthogonal group of discriminant $E$ and for the unitary group of
$E/K$. Over local fields of characteristic zero the required bounded
character identities are known: for the orthogonal group this is the
pure tempered identity of \cite[\S\S2, 3.1 and 3.6]{piMR}, in the
connected convention explained in \S\ref{pi:pure-labels-s1}, and for
the unitary group it is
the theorem of Kaletha, M\'inguez, Shin and White
\cite[Theorem~1.6.1(4)--(6)]{iibKMSW}, which we use only for bounded parameters, with
the pure twist. We transport these identities to $K$ by the method of
close fields. Step~1 shows that the finite data of the comparison copy
to a sufficiently close field of characteristic zero. Step~2
identifies the transferred characters for discrete parameters, by two
translations by the minuscule defining weights, which act in the same
way on both sides. Step~3 passes to all bounded parameters by
induction and by the Jacquet extractions of \cite[\S3.6]{piMR}, and
Step~4 copies the transfer factors on the matching test functions.
Thus no Arthur classification on a nonsplit inner form is needed.

\emph{Step 1: the finite data copy.} Fix the quadratic extensions, an
element of $W_K$ outside $W_E$ with its action and its square, the
inertia types, the characters in the embeddings, the Whittaker data
and the finite lists used below, and take a common truncation above
all their breaks. On the quasi-split form the tempered packets then
agree as sets on a sufficiently close field. For the even orthogonal
group this is \S\ref{pi:stable-corners-s2}. For the unitary group it is
the linear-block test in Step~2 of Lemma~\ref{iit:whole}, which
compares the two Plancherel products, cancels the identical Asai
factors and recovers the centered strings over $E$; this part of that
lemma uses neither the comparison at $s$ nor the present lemma. The
packets have the same number of members, because the component
characters are the determinant characters on the good multiplicity
spaces, with the same restriction to the scalars. In even dimension
we retain the determinant equation and take one average for each outer
orbit.

The Whittaker normalization also copies. We follow the proof in
\S\ref{pi:classical-fields-s3}, with the relative simple roots. On the
unipotent radical modulo the kernel of the generic characters the
simple coordinates are additive coordinates over $K$ or over $E$; in
the multipliable case the second coordinate lies in that kernel. For a
fixed deep congruence subgroup the images contain fixed ideals in these
coordinates, by the open root charts. The conductor therefore bounds
the simple valuations from below, also for the trace character, using
the different of the copied extension. Subtracting integral relative
fundamental rays from the valuation vector leaves it above these
bounds, in a bounded box, and since the center is compact only finitely
many translates remain modulo the integral torus at the level. The
factorization into positive, toral and negative parts at a deep level
gives the same averaging identity as in \S\ref{pi:classical-fields-s3}.
On a nongeneric representation every vector of these finitely many
spaces of fixed vectors is a finite sum of twisted differences, by the
definition of the coinvariants, and a single compact average over the
radical kills all of them; this average copies at a sufficiently deep
common level. Hence no nongeneric member becomes generic, and on each
side the unique generic member has the trivial enhancement.

For the other pure class we record the data at a fixed level. For
nonsplit even discriminant, a hyperbolic sum whose last plane is
$\gamma N_{E/K}$, with $\gamma\in K^\times$, changes class when it is
scaled by a nonnorm, and its special
orthogonal group is unchanged; the two odd-dimensional hermitian
classes are likewise related by scaling. We keep the pure
identification in the transfer factor. For the even hermitian inner
form we use a special parahoric subgroup and its smooth congruence
subgroups \cite[Theorem~4.1 and \S4.1]{piGa2}. Its anisotropic part is
the binary hermitian space of nonsplit determinant, and the model
copies if we keep a nonnorm in the diagonal form, which is possible by
reciprocity. To use this comparison of Hecke algebras with geometric
test functions, write a double coset representative as
$k_1n_\tau k_2$ in the notation of that theorem, with $k_1,k_2$ in the
two parahoric factors and $n_\tau$ a lift from the minimal Levi
subgroup. This Levi subgroup is a product of factors $E^\times$ and the
compact binary group. On each hyperbolic pair we use powers of a
uniformizer, with the inverse conjugate on the dual line. On the
compact factor the component is read off from the determinant in the
norm-one torus, since the special unitary kernel is simply connected,
and a prescribed determinant is realized on one orthogonal line. Thus
the lifts can be kept on a finite list by copying torus elements, with
$z/\bar z$, $z\in E^\times$, on the compact factor; changing a lift multiplies it by an
integral element of the Levi subgroup, which is absorbed in $k_1$. The
congruence identifications of the integral factors and of the compact
Levi quotient are those of \cite[Theorem~1.4, Proposition~3.4 and the
construction before Lemma~4.6]{piGa2}, so the chosen representatives
give corresponding double cosets. A sufficiently close continuation of
a fixed representative differs from it by an element of the level, by
smooth coordinates and continuity of the finite products. For finitely
many levels the inclusions and averages agree, by the decomposition of
compact cosets, and inversion and the identity coefficient give
matching volumes. The fixed-vector argument of
\S\ref{pi:classical-fields-s1} therefore applies. In particular the
fixed vectors of parabolically induced representations copy: on the
compact flag quotient take the finitely many right orbits of the level,
and on each orbit the invariants of the projected intersection with
the parabolic subgroup. These compact open subgroups, and the matrices
of each fixed test function, copy by the open charts of the flag
variety. Before occurrence is tested, the level is enlarged to
accommodate the finitely many constituents.

\emph{Step 2: two minuscule translations.} First let $\Lambda$ be a
discrete bounded parameter, with distinct Jordan blocks of good parity
of sizes $m_i$ on the defining space. Write $X_{s,b}$ for the sum on
the right of the lemma without the factor $e_b$, and put
$t_s=\sum_is_im_i$, the trace of $s$ on the defining representation.
For two distinct pure classes $b\ne b'$, let $M_{b,b'}$ be the operator
that takes a function on the regular elliptic set of $G_{b'}$ to the
function on that of $G_b$ whose value at a class is the sum of the
values at its translates by the torus weights of the defining
representation. These translates lie in $G_{b'}$, because every
translation changes the pure class, as we now check. On an elliptic
torus all the cycles are negative. For the unitary group this follows by writing the
torus as the product of the norm-one tori of the quadratic algebras
over the fields of a regular hermitian decomposition, since a split
algebra would give a split direction; for the even orthogonal group use
the reciprocal pairs of \S\ref{pi:classical-fields-s4}. Each defining
weight changes exactly one norm sign: its image in the coinvariants on
its cycle is the generator of $\Z/2$, and the sum of these bits is the
image in the group of pure classes, by Lemma~\ref{iit:formweights}.
Thus every translation changes the class, and the reverse translation
gives the same bit. The equation to be verified, in both
characteristics, is
\[
       M_{b,b'} X_{s,b'}= e_b e_{b'}\, t_s X_{s,b}.
\]

Over $K$ we verify it by \eqref{pi:toral-euler-1}, applied to the
extension by zero of each discrete member on $G_{b'}$, with the
defining representation, or equally its dual, at a geometric leg. No choice invariant under the
outer involution is needed, since the weights give the same
translations and the same sign values. The center is compact and the
fixed dual center is finite; the resolution by the building gives
compactness, and the semisimple character fixes the scalar ideal. As
the centralizer of $\Lambda$ is finite, every component in that
equation is elliptic. On the spectral side the trace is tensor
multiplication of the discrete characters by the defining
representation, since the discarded standard modules are properly
induced and vanish on the elliptic set. On the defining representation
each weight for the finite sign group carries the nontrivial scalar
character, and removing it from a character at $b$ gives exactly one
character at $b'$; hence the signed sum acquires the factor $t_s$. On
the geometric side we use the minuscule computation of
\S\ref{pi:inner-stability-s2} before taking the stable sum. The
defining coweight is minuscule in both cases. The fixed modifications
are indexed by the weights just enumerated, each with one reduced
position in the smooth minuscule bound and with the same torus as
stabilizer. All the modified tori have basic Newton point by
anisotropy, and the degree calculation above puts them in $b'$. The
shift sign is $(-1)^{n-1}$ for $U_n$ and $(-1)^{2n-2}$ for
$\mathrm{SO}_{2n}$, which is exactly $e_be_{b'}$, and the calculation
applies starting at either basic point. For $U_n$ the center is
anisotropic, so the elliptic torus is anisotropic also before the
central quotient and no free degree has to be summed. These are the
spectral and the geometric sides of the displayed equation. On the
transferred side the pure transporter on each matching torus evaluates
its translated weight on the actual lift of $s$, and the sum over the
weights is $t_s$, by the same calculation as \eqref{pi:pure-labels-2}.
The rational classes of tori and the translations copy, by the norm
signs and reciprocity on each factor, including wildly ramified
quadratic extensions.

Consequently $M_{0,b}M_{b,0}$, the composite of the two translations
between the quasi-split class $0$ and the other class $b$, acts by
$t_s^2$ on the sign sum of the quasi-split form. Suppose now that the
sizes $m_i$ are strictly superincreasing. Then the values $t_s^2$ are
distinct for the classes of $s$ modulo the common sign, and none is
zero, while the sign sums for the allowed classes modulo that sign
form a basis, by the finite character table. To compare the equation
on the two fields, choose finitely many regular elliptic boxes
separating the discrete characters of the quasi-split form and all
their translates, which is possible by elliptic orthogonality, and take
transverse charts over the same torus ball with constant absolute
Jacobians. We use the normalized averages
of \S\ref{pi:classical-fields-s5}, deleting the other Weyl translates
first. By Step~1 the unknown columns of the transfer, expressed in the
fixed packet, satisfy the same matrix equation on these boxes. The
eigenspaces are one-dimensional and the generic member has coefficient
one, so the columns on the quasi-split form are identified, also for
the outer averages. One translation, followed by division by $e_bt_s$,
then gives each column on the other form. For an arbitrary discrete
$\Lambda$ the same argument at $s=1$ needs no separation, since the
stable sum on the quasi-split form is already identified and
$t_1=\dim{\rm Std}$. It identifies the members on the other form for
every discrete list.

In the last assertion, and in the division on the other form, we first
obtain identities between averages on each fixed regular elliptic box.
Lemma~\ref{pi:pure-corners-result2} turns these into identities of
coefficients. Its proof applies here, since the compact center and the
comparison at fixed level of Step~1 preserve the matrix-coefficient
criterion for discreteness. On any finite disjoint union of elliptic
boxes the normalized integrals and the Weyl factors copy. For a fixed
copied discrete character one can exhaust its elliptic squared norm,
up to any error, by such boxes: on each box the squared norm of the
copy is bounded below by that of the copied mean, by the
Cauchy--Schwarz inequality, and the total squared norms are equal.
Hence the error in the pairing against a uniformly bounded family tends
to zero as the boxes exhaust the norm. The transferred sign sums have
bounded norm, because the packets are finite, and the pairings take
values in $\tfrac12\Z$, so they eventually agree. No common radius of
constancy on the transferred side is needed.

\emph{Step 3: the bounded parameters.} First the packets without
enhancements copy at every intermediate rank. Take a minimal Levi
subgroup of the parameter, with discrete data. The sum over the bounded
packet is the induction of the discrete sum, on both sides, by
\S\ref{pi:chambers-s3} and \cite[\S3.6, (1)]{piMR}; indeed the
dimension-weighted sum restricts by regular reciprocity. On an
irrelevant Levi subgroup both sums are zero. The condition on the pure
class is unchanged, because each hyperbolic plane leaves the normalized
determinant or discriminant class unchanged. We use the fixed vectors
in induced representations of Step~1. In nonsplit even dimension at
least the binary anisotropic part remains, so there is no pair of
terminal Siegel flags, and averaging over the outer automorphism
commutes with this induction.

Next we recover the enhancements. The paired Jordan blocks of bad
parity are deleted by the induction rule of
\S\ref{pi:classical-labels-s4}; their multiplicity factors are
connected, so this loses no sign. On the remaining lines of good parity
we choose the dominating list of \cite[\S3.6, (2)]{piMR} so that its
weighted sizes are superincreasing: order the original lengths
decreasingly, breaking ties once, and choose the increments $2T_i$
successively from the last to the first, each dominating the sum of
the later weighted lengths. We pass to this list by lengthening one
block by two at a time, beginning with the largest destination; at
each step the new length is absent on its line. The map of sign
groups multiplies the signs above each old block, and we pull back the
desired character along this map, keeping its scalar weight.

At each lengthening the occurrence is computed exactly as in
\eqref{pi:classical-labels-1}. For the nonsplit even group the
discriminant action preserves the form on the multiplicity space. For
the unitary group take an irreducible representation $R$ of $W_E$ and
remove its conjugate pairing. On the multiplicity spaces the element
outside $W_E$ induces a bilinear pairing, whose symmetry is the
quotient of the two signs, and in degree $-p$ the form
$B_p(y)(u,u')=\langle u,y^{2p}u'\rangle$ of the proof of
\eqref{pi:classical-labels-1} is symmetric by good parity.
The two added end spaces are dual to each other. Let $a$ be the old
length of the block being lengthened, and put $x=(a+1)/2$. As in the
proof of \eqref{pi:classical-labels-1},
the determinant torsors $D_p$ are defined through the detached point
except at $p=x$; the inflated old sign uses $D_{x-1}D_{x+1}$, and the
other old signs avoid $D_x$. Thus the local system extends over the
point on a smooth open subset with the old fiber, which gives
multiplicity one there and zero for the other characters, by
\eqref{pi:ordinary-stalks-2}.

For each adjacent pair of parameters choose a fresh common auxiliary
dominating list on the transferred side. Indeed the blocks already
moved are at their larger destinations, and those still to move have
their smaller or equal initial lengths, with the moving copy first in
a tie. Thus the same decreasing order works for the pair, and we can
choose the successive gaps in the auxiliary increments so large that
reducing the moving increment by one preserves all the required
inequalities. Their extraction words in \cite[\S3.6, (2) and
the following paragraph]{piMR} differ by the final extraction at $x$
on the moving line; for the unitary group the linear factor is over
$E$, with its prescribed conjugate opposite. Later extractions on
larger blocks of the same line have exponents at least $x+2$, and they
commute past $x$ after semisimplification, by transitivity and the
irreducibility of the product of two unlinked linear entries. The same
argument applies on the other lines, so their interleaving is
immaterial. Among equal old lengths we choose the moving occurrence
first. The repeated character factors through multiplication on either
list. The calculation on the transferred side therefore gives the old
constituent under the Jacquet functor at $x$, hence its occurrence in
the corresponding induced representation, by the argument of
\S\ref{pi:classical-labels-s3}.

For the nonsplit even group that argument has one further endpoint,
where the remaining quadratic space is binary. It is then
$\gamma N_{E/K}$ for some $\gamma\in K^\times$, and the conjugation of
$E/K$ on this plane is a rational isometry in the other component of
the orthogonal group. Extend it by the identity on the hyperbolic
pairs of the flag. The extension fixes the flag, centralizes its
general linear factors and normalizes its unipotent radical. Thus the
full orthogonal group is the product of the special orthogonal group
with the full flag stabilizer, and the two flag stabilizers have the
same unipotent radical. This also holds for the flag in which the two
successive linear factors are joined, so restriction gives a single
double coset for both flags. The two orders of extraction on the
joined linear factor have the same multiplicities, by the unlinked
calculation of \S\ref{pi:classical-labels-s3}. On the residual torus
the other component acts by inversion, and averaging over the two
representatives commutes with these operations, even for a character
fixed by inversion. A nonzero averaged Jacquet coefficient therefore
gives a nonzero coefficient for some compatible representatives. At
the last extraction write $\rho$ for the cuspidal representation of
the moving line. In the normalized Jacquet module, which has finite
length, take the generalized eigensummand for the Bernstein center of
the linear factor at the exact cuspidal support $\{\rho|\det|^x\}$. It
is a direct summand, by the primary decomposition at the finitely many
infinitesimal characters that occur, and it is nonzero by the
preceding calculation. On the linear factor its only irreducible
subquotient is $\rho|\det|^x$, the unique irreducible representation
with this cuspidal support, and the Jacquet identity on the orbit
leaves only the prescribed residual orbit there. Compose the
projection onto this summand with a simple quotient of it; normalized
adjunction then gives the required occurrence for compatible
representatives. This calculation with the
transferred packet takes place over the close field of characteristic
zero. On the original binary plane the same conjugation interchanges
the two isotropic lines after separable splitting, also in
characteristic two.

The two conventions on the order agree: the moving occurrence is
first among ties when the blocks are written in decreasing order,
hence last among ties to act. A larger remaining block on that line
has length at least $a+4$, by good parity and the absence of $a+2$, so
its last extraction has exponent at least $x+2$. The comparison of
inductions at fixed
level, together with the multiplicities one and zero just obtained,
forces the old enhancement, since the lengthened one is already known.
Descending along the lengthenings proves the identity on all the
required bounded lists.

\emph{Step 4: the matching test functions.} Finally take matching test
functions on free regular boxes. All the class representatives on each
side continue along the smooth orbit charts, with the norm signs of
Lemma~\ref{iit:formweights}, and the fixed sections in the embeddings
are copied together with the characters correcting them. The check of
the absolute transfer factor in \S\ref{pi:classical-transfer-s1} uses
the based root action, the reciprocal pairs, the pairings of tori and
the normalizing constant; for a quadratic action we use the outer
action in that based datum. In the unitary case the roots are the
differences of the defining weights, the outer action interchanging
and negating the indices. Hence the root fields, the quadratic
subfields for symmetric roots and the units evaluated in the root
factors are the copied ones. The fixed finite characters, including
the signs of the pure transporters, take the same values, by
reciprocity on the tori, and the normalizing $\epsilon$-factors agree,
being the same finite Gauss sums for the copied trace character. With
normalized orbital integrals the discriminant is counted once. We
shrink the boxes so that these corrections are constant on them; then
matching on the boxes is a finite sum of the resulting terms with the
same volumes. We apply the bounded identity on the close field there
and copy back the characters identified in Steps~2 and~3, also on the
quasi-split groups involved. This proves the lemma.
\end{proof}

The next proposition collects the three calculations of
Appendix~\ref{iit:main} that enter the projection, with the
normalizations of that appendix (\S\ref{iit:diagonal},
Remark~\ref{iit:local}). In even orthogonal dimension a \emph{weak
trace} is a trace on test functions invariant under the local outer
automorphisms, summed over the distinct global orientations with one
standard list. For the discrete expansion on the proper twisted Levi
subgroups we use \cite[Proposition~14.5.3]{LL}.

\begin{proposition}[The classical trace calculation]\label{iib:classicalinput}
Fix the rational Whittaker normalization, the central lattices and the
forms above. On a prescribed pure elliptic standard list the following
hold.
\begin{enumerate}[(a)]
\item The trace selected by the standard list is the sum, over the
ordered pairs of complementary sublists of Jordan blocks (the whole
list included), of the terms of the twisted linear groups with the
normalized intertwining operators reversing the linear blocks (the
\emph{reversals}). In the symplectic dual and unitary cases the whole
term has weight $2^{1-k_0}$ and each ordered proper term weight
$2^{-k_0}$. In the odd orthogonal dual case each assignment of
determinant one has weight $2^{1-k_0}$. In the even orthogonal dual case
the combined weight of a complementary pair is $2^{2-k_0}$ on the weak
trace.
\item At the assignment $s=(s_i)$ of signs to the Jordan blocks, the
scalar of the two reversals, relative to the pinned local extensions,
is
\begin{equation}\label{iib:sorting}
 \prod_{\substack{i<j,\ s_i=s_j\\d_i\not\equiv d_j\pmod{2}}}
                              w_{ij}^{\min(d_i,d_j)} .
\end{equation}
Here $w_{ij}$ is the complete central root number of
$\tau_i\otimes\tau_j$, or of $\tau_i\otimes\tau_j^\vee$ over the
quadratic field in the unitary case.
\item On the same separating regular test functions, the normalized
local characters in this expansion may be replaced by the characters
at $s$ of the standard modules, with the Arthur involution inserted.
The remaining corrections for the forms and for the virtual tori have
product one. For the weak trace the separation is by local outer
orbits.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(a) The terms and their weights.} We work on the regular charts,
with Lemmas~\ref{iit:density}, \ref{iit:good}
and~\ref{iit:formweights}. For each reciprocal field factor, a tuple of
local classes modulo norms comes from one rational class precisely
when the product of the local norm signs is one, by relative Brauer
reciprocity. Expanding this indicator and keeping both orderings gives
the geometric diagonals of Proposition~\ref{iit:inverse}, with the
error terms specified there. We apply Lemmas~\ref{iit:leading}
and~\ref{iit:filter} to these diagonals. The latter uses the discrete
data of Theorem~\ref{iia:forward} on the Levi subgroups, including
their residual terms, and its unitary incidence test eliminates the
errors and leaves the isolated twisted reversals. In particular the
terms of the proper twisted Levi subgroups are retained.

The weights come from the inversion. For $j$ distinct blocks the
inversion of the $j$ degree variables has inverse determinant $2^{-j}$;
on the projective odd factor one variable is removed, giving $2^{1-j}$.
A whole even or unitary factor has coefficient two in the diagonal
inversion, and a proper ordered pair has coefficient one with
$j_++j_-=k_0$, which gives $2^{1-k_0}$ and $2^{-k_0}$ respectively. In
the odd orthogonal dual case the positive list has odd dimension and
hence contributes the projective factor, giving $2^{1-k_0}$ also when
the negative list is empty. In even orthogonal dimension we restore the
factor two on the left of the inversion: a proper pair has two
orderings, and for the whole list the original coefficient was two, so
both give $2^{2-k_0}$. This extraction uses no projector distinguishing
two global orientations with the same standard list.

\emph{(b) The scalar.} Apply Lemma~\ref{iit:sorting} once on each
nonempty sublist. The two disjoint sets of pairs so obtained are
exactly the pairs with $s_i=s_j$.

\emph{(c) The local characters.} Apply
Lemma~\ref{iib:classicalsigns} on each connected fixed orbit of
\eqref{pi:marked-characters-3}. The two eigenspaces of $s$ give the two
isometry factors there, and we keep their embedding characters in the
standard modules. The identities in the compact picture extend from
unitary variation to the polar exponents, by
Proposition~\ref{pi:bounded-transfer}. Lemma~\ref{iit:whole} gives the
positive twisted linear character of each factor with its Arthur
involution, so the element inserted in the joint character is $cs$, by
Theorem~\ref{pi:arthur-sign-result1}. In type~D the virtual modules
are $1+\delta-\delta_+-\delta_-$ and $2-\delta_+-\delta_-$, so the
remaining factor is the one for $\delta-1$. In type~C the modules
agree, both being $1-\delta_-$, and the difference is zero also in
type~B and for the positive unitary row. The rational product and the
signs of the pure forms cancel by Lemma~\ref{iit:formweights}. Finally
Lemma~\ref{iit:cutoff}, applied to the union of the finite lists,
separates the characters; on invariant test functions the characters
so separated are the orbit sums.
\end{proof}

We explain what (a) involves. Expanding the norm indicator
$(1+\prod_v\chi_v)/2$ on the geometric side of the trace formula
produces the ordered sublists. For test functions supported on
regular elements one needs only finitely many local discriminants,
even in characteristic two. Near a separable regular polynomial the
action on the roots and reciprocal pairs is constant, by Hensel's
lemma, and each factor is a subset of this finite set. Covering the
compact image of the support of the test function by finitely many
such neighborhoods bounds the conductors used in the global ray class
group. Merely specifying a finite ramification set would give no such
bound.

The local identities with enhancements enter through the following
lemma, which removes the relative signs of \eqref{pi:marked}.

\begin{lemma}[Removing the relative sign]\label{iib:parity}
Let $A$ be a finite group of elements inserted on both sides, and let
$c\in A$ be the central element of order dividing two given by the
Arthur triple. On one form and one finite list, suppose that two
expansions with enhancements of the same normalized distributions give
\[
 \sum_a\tr(cs\mid W_a)\Theta_a
   =\sum_a\delta_a\tr(s\mid E_{a,\psi_v}^\vee)\Theta_a
                     \qquad(s\in A)
\]
on separating test functions. Here $W_a$ and $E_{a,\psi_v}^\vee$ are
genuine representations of $A$, and $\delta_a$ is the relative sign of
\eqref{pi:marked}. Then $W_a\simeq E_{a,\psi_v}^\vee$ for every $a$.
If only the orbits of a reflection are separated and $\delta_a$ is
constant on each orbit, the same conclusion holds for the direct sums
over these orbits, with the inserted elements transported along the
reflection.
\end{lemma}

\begin{proof}
Put zero for a summand that does not occur. Separate the characters
$\Theta_a$, and pair each coefficient, as a function of $s$, with the
character of an irreducible representation $\rho$ of $A$. Since $c$
acts on $\rho$ by a sign $\omega_\rho(c)$, this gives
\[
  \omega_\rho(c)[W_a:\rho]
          =\delta_a[E_{a,\psi_v}^\vee:\rho].
\]
Both multiplicities are nonnegative and both signs are $\pm1$, so
taking absolute values gives equality. The same proof applies to a sum
over an orbit with a common sign. Without a common sign, separation on
that orbit gives a signed sum on the right, which need not determine
the multiplicities.
\end{proof}

\begin{proposition}[Classical projection]\label{iib:classicaltrace}
For the standard list of Proposition~\ref{iib:classicalinput} the
selected trace is the sign projection \eqref{iib:projector}; in even
orthogonal dimension it is taken on the test functions of the weak
trace and summed over the distinct global orientations. On the groups
of \S\ref{iib:classical} this gives \eqref{iib:comparison} for each
irreducible representation individually.
\end{proposition}

\begin{proof}
\emph{Step 1: the parameter.} The standard representation recovers the
Jordan blocks by subtracting the longest Jordan blocks first, using
purity and the linear character comparison. A pairing of the specified
symmetry is unique up to the commutant, by equivalence of the forms on
the multiplicity spaces over $k$. For the unitary group apply this to
conjugate duality with the given component. In even orthogonal
dimension the full isometry class can split into two special
classes.

\emph{Step 2: the weights.} For the symplectic dual group and for the
unitary group the signs are taken modulo the common sign.
Complementary assignments give equal terms on the global test
functions, and the weight per class is $2^{1-k_0}=1/|S|$. For the odd
orthogonal dual group the condition $\prod s_i^{n_i}=1$ is
independent, giving the same weight. For the even orthogonal dual
group impose this condition and divide by the diagonal. The number $h$
of special orientations is read off from the determinant on the
commutant: it is two when every $n_i$ is even and one otherwise, since
a block of odd dimension supplies a reflection in the commutant. Thus
$2^{2-k_0}=h/|S|$ in both cases.

\emph{Step 3: the sign.} For a sign $u$, the negative part of the
adjoint representation consists of the crossing pairs of summands, in
the symmetric square for the symplectic dual group and in the exterior
square for the orthogonal dual group. For the unitary group it
consists of the paired Hom spaces induced from the quadratic field.
Complete local factors agree with induction in the global
$L$-function, by the Frobenius cycles on inertia invariants. Weight
$-1$ occurs in $[d_i]\otimes[d_j]$ exactly $\min(d_i,d_j)$ times for
opposite parities, also when one of the lengths is one, and not at all
for equal parities. Indeed, for fixed $i,j$ each weight of the shorter
string can be paired with a weight of the longer one to sum to $-1$
exactly when the parities are opposite. The determinant in
\eqref{iib:sign} therefore contributes $w_{ij}^{\min(d_i,d_j)}$ for
each crossing of opposite parity, by the functional equation on that
self-dual summand. Since $c_i=(-1)^{d_i-1}$, the crossings for $u=cs$
at opposite parities have $s_i=s_j$. This proves that
\eqref{iib:sorting} is $\epsilon_\psi(cs)$. The substitution $u=cs$
acts on the sign and on the local arguments together: translation by
$c$ permutes the sign group, whereas translating only the local
arguments would give the wrong projector.

\emph{Step 4: the local characters.} For the substitution in (c),
expand the twisted linear standard characters with positive leading
coefficient one, and restrict them to the two eigenspaces of $s$,
retaining their embedding corrections. The bounded character
identities at $s$ extend to these inductions, by equality on the
compact picture in the polar variables. To obtain the trace at
$u=cs$, apply \eqref{pi:marked} to the element $s=c^{-1}u$, with its
two eigenspaces. The trace at $s^{-1}$ on $\eta^\vee$ is the trace at
$s$ on $\eta$. The shift by the orbit dimension and the even stalk
degrees give the same standard coefficients, including those of
multiplicity zero. Here \eqref{pi:sign} permits the central
insertion on the classical factors. Thus the joint symbol identity
gives $\tr(u\mid E_{a,\psi_v}^\vee)$ on each tested irreducible
representation. When the transfer calculation provides genuine
representations with the insertion of $cs$, the same conclusion
follows from Lemma~\ref{iib:parity} and \eqref{pi:marked}, even
without \eqref{pi:sign}. This step requires the character identities
at $s$, even if the list without enhancements has already been
obtained as a limit of characteristic-zero tests.

\emph{Step 5: the multiplicities.} Apply Proposition~\ref{iib:trace}
on the separated lists. In even orthogonal dimension we first do this
on the local outer orbits, with the sum over the $h$ global
orientations. If $h=2$, reflection in a rational vector of nonzero norm
interchanges the two orientations and preserves each such tuple of
orbits. Transporting the two assignments by this reflection preserves
the corresponding multiplicities, by the naturality of the excursion
operators and of the arithmetic kernels, so the equality on the tuple
may be divided by two. For $h=1$ the equality already concerns one
orientation. Now fix an orientation. By Lemma~\ref{iit:lines} at most
one member of each local outer orbit has nonzero joint fiber, and all
the other members have automorphic multiplicity zero by
Corollary~\ref{iib:emptyrow}, which follows from the pure measurement
comparison, independently of this trace calculation. The spherical
lines outside $P$ are fixed. Hence on either side of the equality for
the tuple there is at most one possible product, and the equality
gives every multiplicity, including zero.
\end{proof}

Proposition~\ref{iib:classicaltrace} separates the two orientations by
Lemma~\ref{iit:lines}. The following Jacquet test is a separate
sufficient criterion for this separation.

\begin{proposition}[Separating the two orientations]\label{iib:orientation}
In the even quadratic case suppose that the weak trace gives $h$ times
a zero or a one on a tuple of local outer orbits. Then the sum on each global
orientation is that zero or one. To obtain an individual result it
suffices to have the following local tests on both the automorphic and
the arithmetic sides. First the oriented semisimple parameter $t$ is
required. For a remaining pair assume that there are a prescribed
dimension of isotropic planes and a list of linear Jacquet modules
with the following properties.
\begin{enumerate}[(i)]
\item The list is nonempty for each candidate, and reflection carries
the list for one candidate to that for the other. Conjugate the
cocharacter $\lambda$ of the plane, with values $1,-1,0$ on the plane,
its dual and the remainder, together with the semisimple parameter, so
that the latter becomes $t$. The resulting orbit of $\lambda$ under
the full orthogonal centralizer of $t$ consists of two orbits of the
special centralizer, interchanged by reflection.
\item All surviving Jacquet entries obey
$\max_k(-D_0,\Ad(k)\lambda)\ge0$ for this cocharacter $\lambda$. Here
$D_0$ is the negative of the Deligne diagonal of \eqref{iib:pair}, $k$
runs over a compact form of the special centralizer of $t$, and the
pairing is an invariant positive trace pairing on self-adjoint
directions. The maximum is strictly negative on the wrong orbit.
\end{enumerate}
\end{proposition}
\begin{proof}
When $h=2$, reflection in a rational vector of nonzero norm
interchanges the orientations and preserves the weak tuple. By
equivariance of the excursion operators and of the local enhancements
under this reflection, we may divide the total by two. A semisimple
class not fixed by the reflection is selected by \eqref{iia:local}.
For a pair that is still indistinguishable, the Jacquet tests of its
two members are exchanged by reflection. Nonemptiness and (ii) allow
at most one member. Since the same rule applies on the two sides, the
weak equality determines each entry, also for a zero total.
\end{proof}

On a quadratic space, Step~5 of the proof of
Proposition~\ref{iib:classicaltrace} uses instead Lemma~\ref{iit:lines}
with Theorem~\ref{iim:comparison}, keeping the weak trace comparison.
The reflection argument is specific to quadratic spaces: a rational
reflection on a quadratic space cannot be transferred by formal
substitution to a nonsplit algebra with orthogonal involution. Over
such an algebra, a calculation that gives only the sum over the two
orientations for Jordan blocks of even dimension separates them if a
semisimple localization differs. Without this test one needs another
comparison, for example the independent total and the lower bounds on
the two graphs in \S\ref{iib:bounds}.

\paragraph{The division factor.}
For quaternionic forms of type C and for orthogonal forms of type D
with an odd-dimensional global Jordan block, there is a useful version
of the trace comparison with projective local actions. Let $t$ be the
number of odd-dimensional Jordan blocks, and let $V$ be the group of
signs on them: the even-sum subspace of $\F_2^t$, divided by the
all-ones vector in type D. Its order is $d_t^2$, with
$d_t=2^{(t-1)/2}$ in type C and $d_t=2^{(t-2)/2}$ in type D; in the
second case choose a complement to the diagonal. The multiplier
$(-1)^{\sum_{i>j}x_i y_j}$ has commutator the dot product on the
even-sum space, which is nondegenerate after the indicated quotient.
Consequently its twisted group algebra has scalar center and one
simple module, of dimension $d_t$, whose trace vanishes off the
identity by conjugation. At $r>0$ division places, where $r$ is even
by reciprocity, the tensor product of these irreducible
representations is an honest representation and equals $d_t^{r-2}$
copies of the regular representation.

Thus, if the local transfer factors have these projective factors and
the automorphic trace calculation on the odd-dimensional blocks gives
the product of the local traces at the identity divided by $|V|$, the
remaining projection for the even-dimensional blocks is counted
$d_t^{r-2}$ times. This also follows directly by pairing the auxiliary
projective character tables at the division places and averaging. Any
common minus sign between two nonnegative answers forces both to
vanish. The substitution on the arithmetic side still requires a
comparison of the remaining calibrated signs. This calculation shows
precisely where multiplicities greater than one can enter a
restriction.

\subsection{The five Arthur homomorphisms of split \texorpdfstring{$G_2$}{G2}}\label{iib:g2}

Here the center is trivial and the simply connected and adjoint groups
coincide. Every inner class is trivial, by the vanishing of $H^1$ for
simply connected groups, and there is no diagram twist. We use the
seven-dimensional representation and the characters $X_{v,s}$ and
$X_s$ at $s$ defined at the beginning of this section.

The calculation uses the folded trace on the pinned triality component
of the split adjoint group of type $D_4$. The identities on regular
matched test functions use the spherical components outside $P$ and
the isolated spectral terms on the automorphic side. For the weights
and the common order on the smaller groups see
Lemma~\ref{iit:foldmatch} and Proposition~\ref{iit:orderedfold}. The
passage to separating test functions is Lemma~\ref{iit:cutoff}, on
the finite lists of Theorem~\ref{iit:g2product}. That theorem gives the
projected trace \eqref{iit:g2projected} for each of the five Arthur
homomorphisms, with arbitrary ramification, and hence the individual
multiplicities.
\space
\section{Changing the center}\label{iib:centres}

The comparisons on the simple factors are most easily made on a group
$M$ with the same adjoint group as $G$, simply connected derived group and induced
central torus, that is, on a $z$-extension of the adjoint group in the
sense of Kottwitz \cite[\S1]{iibKotRCC}. We need slightly more, namely
that the quotient of the central torus by the center of the derived
group is also induced; \S\ref{iib:graph} constructs such an $M$
directly. Later sections also use groups with
simply connected derived group whose central torus is not induced,
such as unitary groups. This section explains how to return from $M$
to $G$ and to the other groups $G_i$ with the same adjoint group.
Section~\ref{iib:graph} realizes each $G_i$ through a graph $H_i$ of
tori and lifts $\psi$ to $M$. On $M$ there are two actions of the
group of multiplier characters, one on the automorphic module by
multiplication and one on the arithmetic module through the
centralizer, and the graph formula \eqref{iib:graphformula} expresses
both modules on $G_i$ as invariants of these actions
(\S\ref{iib:graphact}). To identify the two invariant spaces we
compare the multiplier actions on the full multiplicity spaces before
projection. We give two methods: lower bounds together with one independent total
(Proposition~\ref{iib:lower}), and traces of finitely many cyclic
actions (Theorems~\ref{iib:sparsebound} and~\ref{iib:transport}).
Section~\ref{iib:principal} treats principal Arthur homomorphisms on
every form, where no trace formula is needed. The comparisons on the
simple factors are made in \S\S\ref{iib:startcomp}
and~\ref{iib:conclusion}.

\subsection{The z-extension and graphs of tori}\label{iib:graph}

We construct the z-extension $M$ and the graphs $H_i$, fix compatible
central lattices and frames on them, and lift the parameter to $M$.

Let $U$ be the simply connected cover of the derived group of $G$,
with the specified inner identifications on each form; it depends only
on the adjoint group. Embed the center $C=Z(U)$ in an induced torus
$B$ whose quotient $D_0=B/C$ is also induced, and write
\[
  M=(U\times B)/C,\qquad M/U=D_0,\qquad
  H_i=M\times_{D_0}A_i\xrightarrow{p_i}G_i,\qquad
  d_i:A_i\longrightarrow D_0 .
\]
Here $A_i$ is a torus, and $p_i$ is the inverse of a central graph: a
surjection with induced central kernel $Z_i$.

These diagrams exist. It suffices to find a permutation lattice mapping
onto $X^*(C)$ whose kernel is again a permutation lattice. Working on
one orbit of the diagram automorphisms and then inducing, one treats
the centers of the simple simply connected groups in turn. For a
trivial cyclic module use the reduction of $\Z$ modulo the order $n$.
For inversion use a pair exchanged by the action, mapping to $1,-1$:
if $n$ is odd, the permutations of $((n+1)/2,(1-n)/2)$ form a basis of
the kernel; if $n$ is even, add a fixed coordinate mapping to $n/2$
and use $(n/2,0,1)$, $(0,n/2,1)$, $(-1,-1,0)$. For the elementary
center of order four, send three coordinates to the nonzero elements
and take the columns of twice the identity minus the all-ones matrix.
In each case the index is the indicated order, and these cases exhaust
the simple centers. To construct $A_i$ and $p_i$, push out the kernel
of $U\times T_i\to G_i$, where $T_i$ is the maximal central torus of
$G_i$, along its embedding in $C\subset B$. The resulting extension has
derived group $U$ and maps to $M$ by its $U$- and $B$-coordinates. Its
quotient by $U$ is the torus $A_i$, and this gives the graph.

We use the same frames and central lattices throughout the diagram:
lift a sublattice of finite index of the prescribed central lattice,
add independent lattices for $Z_i$, and then lift independent degrees
of $D_0$ through $B$. Common refinements of arbitrary central lattices
are formed as at the end of the proof of Proposition~\ref{iib:torus},
at one level common to all the maps of the diagram. Hilbert's
Theorem 90 and Brauer reciprocity for an induced torus identify the
sets $\ker^1$ of locally trivial torsors through $p_i$. For a group with
simply connected derived group the set $\ker^1$ agrees with that of
its torus quotient, by abelianization \cite[Theorem 5.5.1 and
Corollary 5.5.7]{iibBK}. The same vanishing of $H^1$ for simply
connected groups gives surjectivity on rational points onto the torus
quotient on each form, and integrally at almost all places by smooth
lifting. Thus $H_i$ is the fiber over $1$ of the map $(m,a)\mapsto\bar
m\,d_i(a)^{-1}$ on $M\times A_i$, in the sense of \S\ref{iib:fibre}. No
surjectivity on points of a finite central isogeny is used.

Write $\tau_0$ for the Arthur parameter of $U$ obtained by projecting
$\psi$ to $\widehat U=H_{\rm ad}$, including its Arthur homomorphism.
We fix the adjoint frame throughout.

\begin{lemma}[Lifting to an induced center]\label{iib:lift}
There is a pure elliptic Arthur parameter $\alpha$ of $M$ lifting
$\tau_0$ whose projection to the abelianization has finite image on
the inverse image of $\widehat M\subset{}^LM$ in the source of the
parameter. For any prescribed parameters of
the $G_i$ above $\tau_0$ there are finite framed characters
$\lambda_i^0$ of the tori $A_i$ such that $(\alpha,\lambda_i^0)$
projects to their pullbacks on $H_i$, after refining the central
lattices.
\end{lemma}
\begin{proof}
The projected parameter has finite centralizer in $\widehat U$. Indeed
the map on derived Lie algebras is an isomorphism respecting the two
actions, and the original fixed Lie algebra is central. Lift the Weil
part setwise to the simply connected cover of $\widehat U$, using
continuous local sections of the finite central isogeny on a finite
clopen partition; these exist by \'etaleness over $k$, after a finite
enlargement of the coefficient field. The defect takes values in the
finite center. Push it into $\widehat D_0\subset\widehat M$ and use
Lemma~\ref{iib:toruslift} to cancel it by a continuous torsion cochain
of finite image. The Arthur homomorphism lifts uniquely to the derived
cover and commutes with the Weil part, since $\SL_2$ has no
characters. The abelian projection has finite image on the inverse
image of $\widehat M$ in the source. The projection to the adjoint group together with the
abelian projection is an isogeny, so purity and reductivity of the
closure follow from those of the projection. The centralizer is finite
modulo the invariant center.

The same calculation with $Q$ in place of $D_0$ lifts the projected
parameter to the norm enlargement of Lemma~\ref{iib:norm}. There the
extra fixed lifts of the symmetries are supplied by that lemma; they
need not be fixed on the z-extension $M$.

After projection to $\widehat H_i$ the two lifts differ by a cocycle
in $\widehat A_i$, central in $\widehat H_i$. It has finite image on the
preimage of the identity component, since $\widehat A_i$ maps
isogenously to the abelianization, and after a correction by a
coboundary it has finite image everywhere. Indeed this preimage is a
subgroup of finite index acting trivially on $\widehat A_i$, and
modulo torsion the restriction of the cocycle to it is zero. Modulo
torsion the cocycle is therefore inflated from a cocycle of the finite
quotient with values in a rational vector space, which is a coboundary
by averaging. Lift this coboundary to $\widehat A_i$ and divide the
cocycle by it. The corrected cocycle agrees with the original one on
the subgroup, so its image is finite there, hence also on each of the
finitely many cosets. Use framed reciprocity for the corrected cocycle
and pass to common refinements of the central lattices, as above. This
proves the alignment.
\end{proof}

A reverse lift through a specified finite kernel requires the
vanishing of its own obstruction class. Since the center of $\widehat
U$ is trivial, the group \eqref{iia:elliptic} of $\tau_0$ is its
centralizer. Set
\begin{equation}\label{iib:defect}
\begin{split}
 S_{\tau_0}&=Z_{\widehat U}(\tau_0),\quad b:S_{\tau_0}\to H^1(F,\widehat D_0),
 \quad Y=b(S_{\tau_0}),\\
 X_i&=Y\cap\ker d_i^*,\quad S_X=b^{-1}(X).
\end{split}
\end{equation}
The defect $b$ is indexed by multiplier characters, inverse to the
cocycle by which a lifted conjugator changes $\alpha$. In taking
$\ker d_i^*$ use the full group of framed torus characters: a locally
trivial class on $A_i$ need not be trivial there. Explicitly, if $\dot
s$ lifts $s$ to $\widehat M$, put
\[
  \dot s\alpha(w)\dot s^{-1}=\eta_s(w)\alpha(w),\qquad
  b(s)=[\eta_s]^{-1}.
\]
The discrepancy $\eta_s$ is central, and changing the lift changes it
by a coboundary. Thus $b$ is a homomorphism, independent of the
central twist of the aligned lift. The restriction of $b(s)$ to $B$ is
trivial, since $\eta_s$ projects to a coboundary in the abelianization
of $\widehat M$.

For the parameter of $G_i$ the group $S_\psi$ of \eqref{iia:elliptic}
is $S_{X_i}$. In fact a lift of a common adjoint symmetry can be
corrected on the graph exactly when its discrepancy becomes a
coboundary on $A_i$, and its ambiguity is the invariant center. Passing
through $p_i$ preserves this calculation, since $\widehat Z_i^\Delta$
is connected and its elements lift centrally and invariantly by
averaging rational cocharacters. In particular $S_1=\ker b$ is the
group $S_\psi$ of the lift $\alpha$ on $M$. The component group of the
L-parameter and the group $S_\psi$ give the same defects. Indeed
purity recovers the grading, and the connected centralizer of the
grading in the centralizer of the pure part has an open orbit on the
raising vectors of a triple of that grading; the tangent surjection
follows from $\mathfrak{sl}_2$-strings. Each component therefore meets
the stabilizer of the raising vector, which fixes the unique opposite
vector. The defect is constant on components, as its lifting
obstruction to the derived cover takes values in a finite center. The
adjoint characters restrict from $S_{\tau_0}$, since the added torus
directions have Arthur weight zero.

\subsection{The graph formula}\label{iib:graphact}

We state the central comparisons that the reduction uses, which
Appendix~\ref{iid:main} proves from the results of Parts~I--III, and
deduce the graph formula.

\begin{proposition}[Central comparisons]\label{iib:appD}
On the diagrams above, including the cyclic diagrams of
Lemma~\ref{iib:cyclictori}, the group $N$ of \S\ref{iib:bounds} and
the pure enlargements of Proposition~\ref{iid:enlarge}, the following
hold.
\begin{enumerate}[(i)]
\item On the full framed quotients, the compact comparisons of
Lemma~\ref{iib:neutral} hold for the graph and for torus twists. For
$p_i$, compact integration along the $Z_i$-fibers, modulo the central
lattice, intertwines the transpose operations for restricted dual test
objects, with the same disintegration on all forms.
\item The auxiliary local rigid central characters and the central
torsor pairings of \S\ref{iib:calibration} are realized by rigid
inner twists, with the identified adjoint inner twists of
Lemma~\ref{iib:norm}. Under pullback to $H_i$ the global arithmetic
kernel \emph{before selection} is the restriction of the one on $M$
tensored with $\lambda_i^0$, with the action of $S_{X_i}$ by common
lifts. There is a single action $R$ of $S_{\tau_0}$ on the arithmetic
kernel on $M$, restricted to $U(\A)$, which gives these actions by
restriction to $S_{X_i}$; its operator $R(s)$ has multiplier $b(s)$ in
the covariance of \eqref{iib:graphformula}. Branching retains the full
multiplicity spaces, including the spherical maps.
\item Restriction is semisimple with finite multiplicities on the
indicated automorphic and arithmetic modules, with the given spherical
lines, their fixed generators and dual generators, on the tensor tails.
The compact actions, the tensor products
over the places of $P$ and the calibration are compatible with
products and with Weil restriction, using Shapiro's lemma for the
excursion operators over each inducing field, including the
extension of its constants.
\end{enumerate}
\end{proposition}

\begin{proof}
The proof, given in Appendix~\ref{iid:main}, uses the local
correspondence and coefficient theorems of Parts~I and~II and the
compact, geometric and spectral comparisons of Part~III
(\S\ref{iia:exc}). For (i) use Proposition~\ref{iid:operators} and the
disintegration \eqref{iid:mass}; Corollary~\ref{iid:actual} proves the
assertion on the automorphic discrete summand directly from these maps
and Proposition~\ref{iia:primary}. For (ii) use
Lemmas~\ref{iid:torsors} and~\ref{iid:pure}, then
Proposition~\ref{iid:full}. For (iii) use Propositions~\ref{iid:induce}
and~\ref{iid:tails}. In this order the finiteness argument on the
automorphic side uses only the restriction of automorphic forms to
$U(\A)$.

These results apply to the groups in question. Each graph is an
extension of a torus by $U$, and the maps to and from the two ambient
groups induce the identity on the adjoint group. A central enlargement
by a finite inverse graph has the same derived group, since the finite
kernel embeds in the torus, and its quotient by $U$ is again a torus.
Thus all these groups are connected reductive, and the local results
cited in \S\ref{iid:rigid} apply over each inducing completion, also
when the order of the finite kernel is divisible by $p$. For the
compact comparison it is the quotient map $M\times A_i\to D_0$ that
must be smooth and surjective on the indicated points. This holds
already on the first factor, independently of the image of $A_i$.
\end{proof}

Write $\cK_\alpha$ for the global arithmetic kernel of $\alpha$ on $M$
before sign selection, and $R$ for the action of $S_{\tau_0}$ on it,
restricted to the common derived group $U(\A)$. Let $V_{\rm aut}$ be
the automorphic summand $\cD_{M,\alpha}^{\sm}$ on $M$, and let $V_{\rm
ar}$ be its arithmetic module, cut out of $\cK_\alpha$ by $S_1=\ker b$
with the restriction of Arthur's character. On $V_{\rm aut}$ use the multiplication
operators $A_y$. On $V_{\rm ar}$ use $\epsilon(s)^{-1}R(s)$ for a lift
$s\in S_{\tau_0}$ of $y$; the $S_1$-selection makes this operator
independent of the lift. Let $W_{\rm aut}$ and $W_{\rm ar}$ be the
corresponding automorphic and arithmetic modules on $G_i$.

\begin{proposition}[The graph formula]\label{iib:graphprop}
For either action,
\begin{equation}\label{iib:graphformula}
 V(m)A_y V(m)^{-1}=y(m) A_y,\qquad
 p_i^* W_r(G_i)\simeq
     (V_r^{X_i}\boxtimes\lambda_i^0)|_{H_i(\A)},\qquad r\in\{{\rm aut},{\rm ar}\} .
\end{equation}
\end{proposition}
\begin{proof}
On automorphic functions the first identity is right translation by
the multiplication character, and the second is
Corollary~\ref{iid:actual}. On the arithmetic kernel before selection
the first identity is \eqref{iid:commute}, rearranged. The factor
$\epsilon(s)^{-1}$ is a scalar, so the same covariance holds after the $S_1$-selection. For
the second identity use Proposition~\ref{iib:appD}(ii) and the exact
sequence
\[
  1\longrightarrow S_1\longrightarrow S_{X_i}
       \xrightarrow{\ b\ }X_i\longrightarrow1 .
\]
On the arithmetic kernel twisted by the dual determinant line, taking
$S_1$-invariants first leaves exactly the stated action of $X_i$, and
the aligning torus character is unchanged. This proves the formula,
also when either selection is zero.
\end{proof}

\subsection{Principal Arthur homomorphisms}\label{iib:principal}

For a principal Arthur homomorphism the comparison needs no trace
formula: strong approximation reduces the automorphic side to
characters of a torus, and the local arithmetic kernels are computed
directly.

\begin{proposition}[Principal Arthur homomorphisms]\label{iib:principalprop}
Let $\phi$ be principal on every simple factor. Then \eqref{iib:iso}
holds on every form. For each compatible central class the
generalized eigenspace is one character line on the sum over all the
forms, on which the excursion operators act by scalars, and every other
irreducible representation has multiplicity zero. The line is cuspidal
exactly in the absence of a proper rational parabolic subgroup.
\end{proposition}
\begin{proof}
\emph{Step 1: the automorphic side on $M$.} A principal triple has
centralizer the center, so the Weil part is $z\rtimes\Gamma_F$ for a
central cocycle $z$, $S_\psi=1$ and $\epsilon_\psi=1$. First take $M$
as above, with induced abelianization, and $z=1$, with the trivial
central character. The constant line belongs to the discrete spectrum,
since the volume modulo the central lattice is finite. At a completely
split good place the irreducible spherical representation with the
principal value is trivial. On every translate this forces invariance
under $U(\A)$, by strong approximation outside this place
\cite{iibPra}, since every simple factor there is isotropic. The
pullback to $U(\A)$ on each form is left invariant under the rational
points and right invariant at that place. Hence all such functions
come from the torus quotient. On $M$ this is the usual idele class
group of $D_0$.

Only the constant character has the specified Hecke eigenvalues at the
good places. To see this, evaluate on the component of ${}^LG$ of each
good Frobenius. Two central twists of the principal class which are
conjugate there differ by a torus coboundary. Indeed, raising to a
power killing the component gives the same regular element of the
adjoint torus, so the conjugator belongs to the maximal torus. Its
adjoint image is fixed by the component and lifts to a fixed torus
element, since the adjoint coordinates are permuted simple roots and
one can average rational cocharacters. Removing this lift makes the
conjugator central. Thus the product of the twist coordinates around
each cycle is trivial, and Shapiro's lemma and class field theory on
the inducing fields give the assertion.

\emph{Step 2: the Langlands parameter of the constant.} The excursion
operators preserve this unique line, hence act on it by scalars. Apply
Proposition~\ref{iia:primary} to it. Its Hecke eigenvalues at the good
places are those of the given principal parameter, so
Lemma~\ref{iia:density} and \eqref{iia:defect} give defect zero for its
Langlands parameter. The calculation with the central lattice after
Proposition~\ref{iia:criterion} gives a finite abelian projection, and
that proposition then gives a pure elliptic Arthur parameter lifting
it. At a split good place the absolute values recover the dominant
Arthur cocharacter. The principal cocharacter determines the principal
triple up to conjugacy, since the nonzero simple-root coordinates form
one torus orbit. The remaining cocycle lies in $\widehat D_0$, and its
Frobenius classes at the good places are trivial there by the same cyclic calculation.
Shapiro's lemma and Chebotarev's theorem on the inducing fields kill
this cocycle. This identifies the automorphic constant without an
inverse occurrence assertion.

\emph{Step 3: descent to $G$.} On the graph for $G$ use the trivial
lift on $M$ just calculated and the image of $z$ in $\widehat A$. The
character of the framed torus $A$ is trivial on the image of the
kernel $Z$ of $p$. Conversely these characters correspond exactly to
$z$, by the dual sequence of centers and surjectivity onto $\widehat
Z^\Delta$. The centralizer of the principal triple in the adjoint
dual group is trivial. Thus $S_{\tau_0}=1$, and both $S_1$ and $Y$ are
trivial. Corollary~\ref{iid:actual} gives one automorphic
line: the restriction of the product of the constant with the framed
torus character, descended through $p$. It is therefore nonzero on
every form. Its constant term along any rational unipotent radical
equals the same character times the volume of the radical. The adjoint
forms on these charts are rationally identified by their push to $M$,
which has one form.

\emph{Step 4: the local enhancement.} It remains to identify the local
arithmetic kernel, independently of the rank of this global line. We
do this on $M$ with $z=1$. By \eqref{iia:local} applied to the
constant, its local component, the trivial representation, has the
principal semisimple parameter at \emph{every} place. For a principal
semisimple parameter the lowering space has one coordinate for each
local diagram orbit $r$ of simple roots, and the dual point has every
coordinate nonzero. Indeed a power of Frobenius removing the diagram
action selects the negative simple root spaces by height, after which
one takes the diagram invariants. Use the fixed points of the maximal
torus in the simply connected derived cover of the dual group. This
torus of fixed points is connected, by the permutation basis of simple
coroots. The coordinate map to the torus of the simple roots, one per
orbit, is an isogeny by the rational Cartan matrix, and its kernel is
the locally fixed center of that cover. A positive loop for the
simple-root character of orbit $r$ lifts to an endpoint
$c_r=\exp(2\pi i\sum_{\alpha\in r}\omega_\alpha^\vee)$. Using the
negative roots inverts all endpoints, with the same nontriviality
tests. These endpoints generate the kernel of the coordinate isogeny,
by the exact sequence of fundamental groups.

For a character $\zeta$ of this kernel put $I=\{r:\zeta(c_r)\ne1\}$.
For an orbit with nonzero coordinates $J'$, the stabilizer in the
fixed covering torus is the inverse image of the complementary
coordinate torus, and its components are the above kernel modulo the
$c_r$ for $r\notin J'$, by lifting loops in that complementary torus.
In the full rigid cover, the kernel of the action on all coordinates is
the preimage of the fixed center. Together with the fixed covering
torus it generates the group, since the latter maps onto all
coordinates, and its character is prescribed by the rigid weight.
Thus there is exactly one enhancement on the orbit $J'$ if $I\subset
J'$, and none otherwise; its local monodromies are the $\zeta(c_r)$, up
to inversion.

The intermediate extension is an exterior product. At $(0,e_A)$ a delta
factor has rank one and a constant middle extension has zero fiber. A
nontrivial Kummer factor has rank one. Indeed for the exponent
$-1<\alpha<0$ the successive derivatives of the Deligne generator add
one pole at each step, and the symbol of $x\partial_x-\alpha$ gives
$x\xi=0$, a single copy at $x=0$, $\xi\ne0$. Passage to right modules
changes only a line. Thus exactly $J'=I$ survives, with a joint fiber
of dimension one.

We check which irreducible representation has this enhancement. Write
$h$ for the principal cocharacter and $h_{J'}$ for that of the standard
Levi subgroup on $J'$. The lowering element with support $J'$ completes
to the opposite principal triple in this Levi subgroup. Removing its
diagonal part $h_{J'}(Q^{1/2})$ from the principal semisimple parameter
leaves $(h-h_{J'})(Q^{1/2})$ with the pinned action. The difference is zero on the simple roots of the
Levi subgroup and strictly positive on all the others, by the Cartan
inequalities. Thus the Levi subgroup of the real part in
\eqref{pi:ordinary-kernel-3} has this type, up to opposition, and its
split center has rank equal to the split central rank of $M$ plus the
number of omitted orbits. In particular $J'=I$ gives a rational
parabolic subgroup of that rank on the given form, by the existence of
its enhancement and \eqref{pi:ordinary-kernel-4}.

On the other hand, the trivial representation is the positive quotient
induced from the trivial character of a minimal rational Levi subgroup
with the modular half twist. Indeed constant sections give the dual
inclusion with the inverse twist, and the Levi subgroup is anisotropic
modulo its center, so its trivial character is tempered. Uniqueness in
\eqref{pi:ordinary-kernel-4} makes the split central rank of this
inducing Levi subgroup maximal. Its support $J'$ contains $I$, and the
rank count just proved forces $J'=I$. This identifies the unique
irreducible representation that survives. Finally, on the arithmetic
side Proposition~\ref{iib:graphprop} tensors this constant with
exactly the same torus character and descends it. This proves
\eqref{iib:iso}, including all the vanishing multiplicities.
\end{proof}
\space
\subsection{Lower bounds and one total}\label{iib:bounds}

We first isolate one multiplier character by a torus quotient
(Lemma~\ref{iib:cyclictori}). Then an equality on one central form,
together with lower bounds on the target graph, gives the comparison
there (Proposition~\ref{iib:lower}). The common coefficient found in
the proof reduces the comparison on a diagram to finitely many
measurements (Theorem~\ref{iib:visible}).

\begin{lemma}[Isolating one character]\label{iib:cyclictori}
For a finite framed character $y$ of the torus $D_0$ there is a
surjection $q:T_y\to D_0$ whose kernel is a torus and whose dual map
has kernel exactly $\langle y\rangle$ on the cohomology of the dual
torus, and exactly $\langle y_v\rangle$ locally at each place $v$.
Moreover $q(T_y(F_v))=\ker y_v$.
\end{lemma}
\begin{proof}
Choose a finite Galois quotient $\Delta'$ carrying the cocycle and
splitting the torus. Put $L=X_*(\widehat D_0)$ and
$I=\ker(\Z[\Delta']\to\Z)$. By the exponential and augmentation
sequences the class corresponds under
\[
 H^1(\Delta',\widehat D_0)\simeq H^2(\Delta',L)
             \simeq\operatorname{Ext}^1_{\Z[\Delta']}(I,L)
\]
to an extension of lattices; we use it as the sequence of cocharacter
lattices of the dual exact sequence. For every subgroup
$K\subset\Delta'$ the component group of the fixed points on the dual
quotient is $H^1(K,I)=\Z/|K|\Z$, since the $K$-set $\Delta'$ is free,
and the boundary of its generator is the restriction of $y$ up to
sign, by the two successive connecting maps. Inflation gives the
claimed kernels, globally and locally. The image on points is open by
smoothness, hence closed. Its annihilator in the smooth dual is the
kernel $\langle y_v\rangle$ of the local dual map just computed, which
proves the last assertion by duality.

For several characters use the fiber product over $D_0$. Its kernel is
the product of the tori $\ker q$, and in the dual sequence the
quotient is the product of their duals. By naturality the connecting
map on fixed points is the sum of the individual connecting maps, so
its image is exactly the subgroup generated by the characters. For the
trivial subgroup use the identity of $D_0$.
\end{proof}

\begin{proposition}[An independent total and lower bounds]\label{iib:lower}
Fix $X\le Y$. An equality of multiplicities on any one compatible
central form of the target inner form gives
\begin{equation}\label{iib:total}
                         V_{\rm aut}|_{U(\A)}\simeq V_{\rm ar}|_{U(\A)} .
\end{equation}
Given this total, lower bounds for every irreducible representation
on the target graph with $X_i=X$ imply \eqref{iib:comparison} there.
For such bounds one may use a common coefficient on a finite family of
graphs with $X\subset X_i$, when a reference test object forces the
prescribed character.
\end{proposition}
\begin{proof}
We use Propositions~\ref{iib:appD} and~\ref{iib:graphprop}.

\emph{Step 1: the total.} Evaluation of $M(\A)$ on the subgroup $X_i$
is onto $X_i^\vee$, since $D_0$ is induced and the map on points is
onto. Choose $m_\gamma$ evaluating by $\gamma^{-1}$, with $m_1=1$, and
write ${}^mV(h)=V(m^{-1}hm)$. Covariance identifies the
$\gamma$-eigenspace with the translate of the invariant space. Pulling
back the known equality to $U$ and summing over $\gamma$ gives
\eqref{iib:total}. On the target, the same sum applies to the
differences of multiplicities. Explicitly, for an irreducible
representation $\pi_U$ of $U(\A)$ the difference of the two sides of
\eqref{iib:total} at $\pi_U$ is
\[
  \sum_{\pi}\bigl(m_{\sigma_{\psi_i},\pi}-h_{\psi_i,\pi}\bigr)
      \sum_{\gamma\in X_i^\vee}
        \bigl[({}^{m_\gamma}p_i^*\pi)|_{U(\A)}:\pi_U\bigr].
\]
All terms are nonnegative, and only finitely many contribute, by
Proposition~\ref{iid:tails}. Every $\pi$ contributing on either side
contains some $\pi_U$ in its restriction, already for $\gamma=1$. Thus each
difference vanishes, also when the arithmetic multiplicity is zero.
This is Theorem~\ref{iib:cost}(i). The argument also works with a
known sum over several orientations, given lower bounds separately on
the whole graph for each.

\emph{Step 2: a common numerical comparison.} For the lower bounds we
derive a common numerical comparison from the pure case of
Theorem~\ref{iim:comparison}. Take the fiber product of the tori of
Lemma~\ref{iib:cyclictori} for generators of $X$, giving $q:T_X\to
D_0$, and put
\[
 N=M\times_{D_0}\left(T_X\times\prod_i A_i\right),
 \qquad (t,(a_i))\longmapsto q(t)\prod_i d_i(a_i).
\]
Its center is a torus, being an extension of $B\times\prod_i A_i$ by
$\ker q$. Its group $S_\psi$ is $S_X$, since a class killed by the
indicated pullbacks belongs to $X\cap\bigcap_i X_i=X$. Its list is
projected from $(\alpha,1,\boxtimes_i\lambda_i^0)$; repeated tori with
different aligning characters get distinct coordinates. Each $H_i$
embeds in $N$ by setting the other variables equal to one, on its own
adjoint form of this one group $N$.

Choose one pure enlargement for this finite family, by
Proposition~\ref{iid:enlarge}, and apply Theorem~\ref{iim:comparison}
on its pure ends. In \eqref{iid:back} restrict the automorphic
measurements on the enlargement with their multiplicities; in
\eqref{iid:backg} the joint fibers are tensored with the dual
restriction spaces. Hence the same genuine coefficient $W_X$ computes
the multiplicities on $N$ for all ends of the family. This argument
requires no identification of the full cohomology on unrelated rigid
forms.

\emph{Step 3: the lower bounds.} Write $\cK_N$ for the arithmetic
kernel on $N$ before selection and $\cK_N(\Pi)$ for its multiplicity
space at an irreducible representation $\Pi$ of $N(\A)$. The identity
of $S_X$-modules before sign selection is
\begin{equation}\label{iib:commonbranch}
 E_{\psi_i,\pi}^\vee|_{S_X}\simeq
 \bigoplus_\Pi\Hom_{H_i(\A)}\bigl(p_i^*\pi,\Pi|_{H_i(\A)}\bigr)
                         \otimes\cK_N(\Pi).
\end{equation}
Indeed, restrict $\cK_N$ to $H_i$ by Proposition~\ref{iid:full}. Both
maps use the same operators of $M$, the same character $\lambda_i^0$
and the restriction of $R$ to $S_X$, so the action on the right is read
on the whole multiplicity space $\cK_N(\Pi)$. On the automorphic side,
by \eqref{iib:graphformula} restriction of the generalized eigenspace on
$N$ to $H_i$ uses $V_{\rm aut}^X$. Its eigenspaces for $X_i/X$ are the
translates of $V_{\rm aut}^{X_i}$ by the elements $m_\gamma$ evaluating
as $\gamma^{-1}$ on $X_i$. Conjugation preserves $H_i$ and its central
kernel, so it acts also on $G_i$. Only finitely many $\Pi$ occur over
each tested $\pi$ on either side, by Proposition~\ref{iid:tails}, and
likewise on the enlargement; take their union before applying the pure
comparison. Taking the multiplicity of $p_i^*\pi$ and using
\eqref{iib:commonbranch} therefore gives
\begin{equation}\label{iib:common}
 \sum_{\gamma\in(X_i/X)^\vee}[{}^{m_\gamma}W_{\rm aut}(G_i):\pi]
             =\dim\bigl(E_{\psi_i,\pi}^\vee|_{S_X}\otimes W_X\bigr)^{S_X}.
\end{equation}
The arithmetic calculation has $\mathscr E_\psi^\vee|_{S_X}$ in place
of $W_X$. A positive left side for a reference test object whose
restriction $E_{\psi_i,\pi}^\vee|_{S_X}$ is a nonempty sum of copies
of the determinant line $\mathscr E_\psi|_{S_X}$, or the one-sided test following
Theorem~\ref{iib:cost}, forces this dual line in $W_X$. The left side
is an individual multiplicity when $X_i=X$. This proves the claimed
lower bounds.
\end{proof}

The common coefficient of \eqref{iib:common} reduces the comparison on
a diagram to finitely many measurements.

\begin{theorem}[A finite test for all the multiplicities]\label{iib:visible}
Fix $\tau_0$, the aligned z-extension $M$ and a subgroup $X\le Y$. For
the diagrams with $X\subset X_i$ put
\[
  F_i(\pi)=E_{\psi_i,\pi}|_{S_X},\qquad
  n_i(\pi)=\sum_{\gamma\in(X_i/X)^\vee}
                      [{}^{m_\gamma}W_{\rm aut}(G_i):\pi].
\]
There is a finite-dimensional $S_X$-module $W$ such that
\begin{equation}\label{iib:functional}
              n_i(\pi)=\dim\Hom_{S_X}(F_i(\pi),W)
\end{equation}
for all these $i$ and $\pi$ at once. In particular, take $X=X_i$ on
one prescribed diagram. To establish \eqref{iib:comparison} there for
all irreducible representations, it suffices to compute the
automorphic multiplicities for a set of irreducible representations
whose classes $[E_{\psi_i,\pi}]$ span, over $\Q$, the span of all these
classes on this diagram. More generally, a spanning set may use the
translated sums $n_i(\pi)$, with the same $X$ and the restriction of
Arthur's character.
\end{theorem}

\begin{proof}
In the rational representation ring of the finite group $S_X$ choose,
among the classes $[F_i(\pi)]$, a basis of their span; it has at most
$|\operatorname{Irr} S_X|$ elements. Apply \eqref{iib:common} to the
corresponding test objects to obtain $W$, keeping only the isotypic
components that they detect. These have finite multiplicity, since each
measured number is finite. For any further test object apply
\eqref{iib:common} to the basis together with that object. The new
coefficient gives the same dimensions of Hom spaces as $W$ on the
basis, and additivity in the class forces the same dimension on the
new class. This proves \eqref{iib:functional}, also for an empty basis.
For the last assertion compare these values with the functional given
by $\mathscr E_\psi^\vee|_{S_X}$, using the common adjoint line over
$\tau_0$. No passage to an infinite family of pure changes, and no map
on cohomology, occurs.
\end{proof}

\begin{corollary}[Vanishing before sign selection]\label{iib:emptyrow}
On every form, $E_{\psi,\pi}=0$ implies $m_{\sigma_\psi,\pi}=0$.
\end{corollary}

\begin{proof}
For a different semisimple parameter use \eqref{iia:local}. Otherwise
take just the given graph, with $X=X_i$, in \eqref{iib:common}: the
left side is the individual multiplicity, and the right side is zero.
The same argument applies to a zero joint fiber on a finite mixed
family. A nonzero joint fiber on which only the projection defined by
Arthur's character vanishes is treated by the total or by the trace comparison.
\end{proof}

\begin{corollary}[Using all constituents of a reference]\label{iib:coverage}
Fix $X$ as in Theorem~\ref{iib:visible} and put
$\lambda=\mathscr E_\psi^\vee|_{S_X}$. Suppose that the translated
sums $n_i(\pi)$ on a collection of reference test objects have been
computed and equal the pairings with $\lambda$, and that for one
reference the restriction $F_i(\pi)$ is a nonempty sum of copies of
$\lambda$. Then the same formula holds for every target whose
restricted joint fiber has all its constituents among those of the
references, on any of the identified forms.
\end{corollary}

\begin{proof}
Use one $W$ as in \eqref{iib:functional} for all the tests. The
distinguished reference forces $[W:\lambda]=1$. Write
$W=\lambda\oplus W'$. Pairing with any reference now gives zero on
$W'$, and by nonnegativity this excludes from $W'$ each constituent
seen on the references. The asserted pairing on the target follows,
including when it is zero.
\end{proof}

\subsection{Traces of cyclic actions}\label{iib:sparse}

There are two convenient places to measure a trace. If we know a
decomposition into irreducible representations after projection, we
can test the remaining translations on its multiplicity spaces. If we
know it on the z-extension $M$ itself, we can test the multipliers
there.

\begin{lemma}[Cyclic traces after projection]\label{iib:neutralaction}
Put $M^0=\bigcap_{y\in Y}\ker y$ in $M(\A)$. Take a subgroup $M^1$ with
$U(\A)\subset M^1\subset M^0$ on which the two spaces $V_r^Y$ have
semisimple restriction with finite multiplicities and scalar
endomorphisms of the irreducible constituents. Suppose that the
central actions on the two $V_r$ agree and are scalar. For each such
irreducible representation $\Pi$ of $M^1$ choose the same implementing
maps for its stabilizer in $M^0$ on the two sides. Then the two $V_r$
are isomorphic compatibly with their $Y$-actions if and only if, for
every translation stabilizing some $\Pi$ (the identity included), the
traces on the two multiplicity spaces, after the implementing maps are
removed, agree.
\end{lemma}
\begin{proof}
Translation identifies $V_r$ with the sum of the translates of $V_r^Y$
indexed by $M(\A)/M^0=Y^\vee$, by covariance. Thus we need exactly an
$M^0$-equivalence there. The group $M^1$ is normal in $M^0$, since it
contains the derived group. On one $M^1$-isotypic component the
stabilizer acts as $I_t\otimes \varrho_r(t)$, with the same $I_t$ and
hence the same projective multiplier on the two $\varrho_r$. An
implementing map is chosen for each coset modulo $M^1$ and extended on
$M^1$ by $\Pi$; the residual maps therefore factor projectively through
an abelian quotient.

Some common power of every $t$ belongs to $Z(M)(\A)U(\A)$, since a
multiple of the identity on $D_0$ factors through $B\to D_0$. Thus
$\varrho_{\rm aut}(t)\oplus \varrho_{\rm ar}(t)$ has a scalar power,
with the same scalar on both blocks by Schur's lemma. Conjugation on
the endomorphisms of the direct sum is then a commuting family of
diagonalizable maps. Projection to its fixed space sends a retraction
onto any invariant subspace to an equivariant retraction, since the
maps into that subspace and the restriction to it are compatible with
conjugation. This proves semisimplicity. The span of the operators
$\varrho_r(t)$ is an algebra, and equality of traces on a vector space
basis of it implies equality on its central idempotents, hence
equivalence. Transport around the $M^0$-orbit and sum over the orbits.
\end{proof}

\paragraph{Before projection.}
For $y$ preserving the list write
\[
       \Theta_{\alpha,y}(f)=\tr\bigl(V_{\rm aut}(f)A_y\mid V_{\rm aut}\bigr).
\]
The corresponding arithmetic expression is
\begin{equation}\label{iib:cosettrace}
 \frac{1}{|S_1|}\sum_{b(s)=y}\epsilon(s)^{-1}
                       \tr\bigl(\cK_\alpha(f)R(s)\bigr),
\end{equation}
where $\cK_\alpha$ denotes the global arithmetic kernel of $\alpha$ on
$M$ before $S_1$-selection, and $s$ runs over $S_{\tau_0}$. Indeed
multiplying the $S_1$-projector by any one lift of $y$ gives this
coset sum. The two traces are taken with the same spherical components
outside $P$ and the same Haar measures.

At $y=1$ comparison on separating test functions gives equality of
multiplicities on $M$, by Proposition~\ref{iib:trace}. For an
irreducible representation $\Pi$ of $M(\A)$ let $F_0=Y_\Pi$ be its
stabilizer under twisting, and use the same smooth intertwiners $I_y$
for the two actions. On the $\Pi$-isotypic component they have the
form $I_y\otimes \varrho_{\rm aut}(y)$ and $I_y\otimes \varrho_{\rm
ar}(y)$, and the actions on the multiplicity spaces are projective
with the same inverse multiplier. For $y\in F_0$ choose a level inside
$\ker y$ at which $\Pi$ has fixed vectors, and a test function acting
by $I_y^{-1}$ on the fixed vectors of $\Pi$ and by zero on those of the
other representations on the list, by Lemma~\ref{iib:square}. The two
traces divided by the dimension of the fixed vectors read $\tr
\varrho_{\rm aut}(y)$ and $\tr \varrho_{\rm ar}(y)$. Thus one needs the
trace identities only on these test functions, or on a family spanning
their images. Let $F_1$ be the radical of the alternating commutator
form on $F_0$.

\begin{theorem}[Comparison by cyclic traces]\label{iib:sparsebound}
Let $z_1,\ldots,z_n$ generate $F_1$, and let $r$ be the number of
distinct central characters of the twisted group algebra of $F_0$
occurring in $\varrho_{\rm ar}$. Given equality of dimensions, at most
$nr$ further traces on $F_1$, chosen from $\varrho_{\rm ar}$ alone,
suffice to give $\varrho_{\rm aut}\simeq \varrho_{\rm ar}$.
Alternatively, for $r>0$ it suffices to compare all products of powers
of at most $1+\lfloor\log_2 r\rfloor$ of the generators.
\end{theorem}
\begin{proof}
\emph{Step 1: reduction to measures.} The twisted group algebra is
semisimple, by averaging conjugations on linear maps. Its center has
as basis the elements over $F_1$, by conjugation of the standard
basis, and all other traces vanish. There is one irreducible
representation per central character, of dimension
$d=\sqrt{[F_0:F_1]}$, since the algebra is free over its center on
coset representatives. Divide the traces on $F_1$ by $d$ and by one
fixed twisted central character. They become the Fourier transforms of
nonnegative multiplicity measures $p,q$ on $F_1^\vee$, with $q$ known.
For $r=0$ there is nothing to prove.

\emph{Step 2: induction on the coordinates.} Regard the characters as
tuples of values on the $z_j$. Assume inductively that the measures
agree on prefixes of length $j-1$, starting with the total mass. For a
prefix $u$ of positive mass let $m_u$ be the number of possible next
values in the support of $q$. We shall recover the next coordinate
using at most $\sum_u m_u\le r$ traces.

For $l=1,\ldots,\max m_u$ compare the $l$-th moments of the next
coordinate separately over every prefix with $m_u\ge l$. This costs
one trace per such prefix. Indeed the prefixes with $m_u<l$ will
already have been recovered, so subtract their known contributions. On
the remaining prefixes choose a basis of functions given by monomials
in the previous coordinates, which is possible by finite Fourier
inversion. For each basis monomial take the trace at the corresponding
product times $z_j^l$. Inverting this evaluation matrix gives the
asserted moments. As soon as $l=m_u$ the prefix is recovered: if
$a_1,\ldots,a_l$ are its values in the support of $q$, the nonnegative
function
\[
                           \prod_{b=1}^l |z-a_b|^2
             \qquad (|z|=1)
\]
has frequencies between $-l$ and $l$, and negative moments are complex
conjugates of positive ones. Its integral is zero against $q$, and
therefore against $p$ over that prefix. This confines $p$ to the same
values, and Vandermonde inversion recovers all the masses. This proves
the induction, with the test functions determined in advance even when
the coordinates satisfy relations.

\emph{Step 3: the alternative.} Fourier inversion gives equality of
all marginals on at most $k=1+\lfloor\log_2 r\rfloor$ coordinates. A
nonzero real array whose marginals on at most $k$ coordinates vanish
has at least $2^k$ negative entries. For $k=0$ this holds because the
total is zero. Otherwise slice at a coordinate that varies on the
support; each of the at least two nonzero slices has vanishing
marginals on at most $k-1$ coordinates, and induction applies. Applied
to $p-q$, whose negative entries lie in the support of $q$, this
contradicts $r<2^k$. If all coordinates are tested the conclusion is
immediate.
\end{proof}

\begin{theorem}[Central descent]\label{iib:transport}
Suppose that the multiplicities agree on $M$. For one
representative of each $Y$-orbit of irreducible representations it
suffices to compare the traces of Theorem~\ref{iib:sparsebound}. For
each element $y$ required there one may instead use equality of
multiplicities on the graph of $q:T_y\to D_0$. Then the automorphic and
arithmetic modules on $M$ are isomorphic compatibly with their
$Y$-actions, and the individual formula holds on every indicated
graph, including graphs common to several factors.
\end{theorem}
\begin{proof}
We use Propositions~\ref{iib:appD} and~\ref{iib:graphprop}.

\emph{Step 1: the graph of $q$ reads one trace.} Suppose $\Pi$ is fixed
by $y$, and normalize its cyclic intertwiner to have order dividing
$e=\operatorname{ord}(y)$. Restriction to the graph isolates $\Pi$.
Indeed a local irreducible representation of $M$ sharing a constituent
differs by a character of the cyclic quotient by $\ker y_v$, as one
sees by taking an eigenvector on the intertwining space of the
restrictions, and every such twist fixes $\Pi_v$. Consequently a
competing irreducible representation of $M(\A)$ agrees with $\Pi$ at
every place, without the local twists having to be assembled into one
global character. The local commutant is generated by the cyclic
intertwiner, since each twist space is one-dimensional. This gives
multiplicity-free restriction, also on the restricted tensor product
with the spherical normalizations. Indeed, at the places outside $P$,
smooth integral lifting for $q$ gives the full hyperspecial subgroup of
$M$ as image. Normalize the local intertwiners to fix the spherical
generators there; their product agrees with $I_y$ up to a single
scalar, by Schur's lemma. Each restricted irreducible representation
therefore has a definite eigenvalue, and distinct eigenspaces have
disjoint support. Translation supplies every $e$-th root of unity as
an eigenvalue of $I_y$, since $D_0$ is induced and evaluation on
$\langle y\rangle$ is onto its full dual. In the graph invariants a restricted irreducible representation
in the $z$-eigenspace reads the multiplicity of $z^{-1}$ in
$\varrho_{\rm aut}(y)$ or $\varrho_{\rm ar}(y)$. Thus the graph
comparison gives the required trace with its phase.

\emph{Step 2: descent.} Use Theorem~\ref{iib:sparsebound}, and
transport the resulting equivalence around each orbit by the two
actions; the equivalence on the stabilizer makes it independent of
the transporter. Sum over the orbits, apply \eqref{iib:graphformula},
and descend along $p_i$. For several factors take external products
before using the single subgroup $X_i$. Determinant lines tensor and
restrict, since the added central directions contribute no weight
$-1$. Defects can cancel on the graph even when they are nontrivial on
each factor.
\end{proof}

\paragraph{Required subgroups.}
Fix a simple factor over its inducing field, its aligned z-extension
$M$ (\S\ref{iib:graph}), the lift $\alpha$ of Lemma~\ref{iib:lift}, the
prescribed form, the central data and the full sum over the forms. For
$X=1$ put $(M_X,\alpha_X)=(M,\alpha)$. For a cyclic subgroup $X=\langle
y\rangle\ne1$ of $Y$ let $M_X=M\times_{D_0}T_y$ be the graph of the
torus $q:T_y\to D_0$ of Lemma~\ref{iib:cyclictori}, and let $\alpha_X$
be the projection of $(\alpha,1)$ by the dual map; by that lemma the
group $S_\psi$ of $\alpha_X$ is $S_X=b^{-1}(X)$. The \emph{required}
subgroups are $X=1$ and the cyclic subgroups of the detecting test
functions of Theorem~\ref{iib:sparsebound}, one set for each
stabilizer up to translation by $Y$. They are chosen on the arithmetic
side.
\space
\section{Comparisons on the simple factors}\label{iib:startcomp}

Central descent (\S\ref{iib:centres}) reduces the Main Theorem to
one z-extension over each inducing field, once the two multiplier
actions have been compared there. This section makes this comparison
for inner type A (\S\ref{iib:inner}), proves a lemma on an involution
that Appendix~\ref{iit:main} uses in the quaternionic case, and in
\S\ref{iib:starts} collects the starting traces for the classical
factors and $G_2$ that Appendix~\ref{iit:main} provides. They enter the
proof of Theorem~\ref{iib:conditional}.

\subsection{Inner forms and multipliers}\label{iib:inner}

A product computed by successive restrictions gives a single
calibrated projection only after the remaining actions have been
compared. For inner type A this is done as follows.

\begin{corollary}[Inner type A]\label{iib:innerlinear}
Suppose that the simply connected derived cover is a product of
separable restrictions of scalars of groups $\SL_1(\mathcal A_i)$,
where the $\mathcal A_i$ are central simple algebras of arbitrary index
over the inducing fields. Then \eqref{iib:iso} and
\eqref{iib:comparison} hold at every compatible central quotient,
including the zero multiplicities.
\end{corollary}
\begin{proof}
Use the z-extensions $\mathcal A_i^\times$. We give a direct argument,
which uses the entire restriction from the split linear group to the
split special linear group.

\emph{The reference.} Over one inducing field the projective
centralizer $S$ maps isomorphically to $Y$, by
Theorem~\ref{iib:split}. On the split simply connected reference,
where $X_i=Y$, the joint fibers of the constituents of the restriction
are lines, by Lemmas~\ref{iib:local-string} and~\ref{iit:speh}, and
they realize every character of $S$. Indeed, start with any one
constituent and translate it by an adele of the split linear group.
Its determinant evaluates on $Y$ by an arbitrary character, by
duality, and the enhancement changes by this character up to
inversion. The spherical vectors are unchanged outside finitely many
places.

\emph{All graphs.} Now fix any $X\le Y$. Since $S_X$ is a subgroup of
the finite abelian group $S$, the restrictions of these lines give
every irreducible representation of $S_X$. Theorem~\ref{iib:split}
computes all the translated sums on this reference, and by the
arithmetic form of \eqref{iib:common} they are the pairings with the
trivial line, since $\epsilon_\psi=1$. Corollary~\ref{iib:coverage}
therefore gives all the multiplicities on the inner forms, on every
graph with $X_i=X$. In particular use $X=1$ and the required cyclic
subgroups; Theorem~\ref{iib:transport} then gives the full multiplier
action. Take exterior products by Propositions~\ref{iid:induce}
and~\ref{iid:tails}, and then a single projection by
\eqref{iib:graphformula}. Theorem~\ref{iib:assembly} gives the
isomorphism of smooth representations. Theorem~\ref{iit:linearall}
gives another proof.
\end{proof}

The following lemma is used in the quaternionic case of
Appendix~\ref{iit:main} (\S\ref{iit:return} and
Proposition~\ref{iit:returned}).

\begin{lemma}[Return of an involution]\label{iib:oddreturn}
On an isotypic component let a stabilizing translation act by
$Z_0\otimes1$ on the arithmetic side and by $Z_0\otimes B$ on the
automorphic side, with equal squares on the identified spaces. Assume
the following.
\begin{enumerate}[(i)]
\item There are equivariant maps, in succession, to larger discrete
representations, nonzero on each tested eigenline of $B$ through some
final isotypic component, on which the translation acts by
$Z_f\otimes1$.
\item Over a cover of odd degree $l$ the corresponding initial and
terminal comparisons hold, and the same maps have a nonzero
repeated constituent there.
\item On this constituent, transport of the smooth maps is linear in
the initial operator and is the tensor product of the $l$ repetitions
at the split exceptional places, with scalar one elsewhere, both for
the initial and for the final operators.
\end{enumerate}
Then $B=1$.
\end{lemma}
\begin{proof}
The common square gives $B^2=1$. Take an eigenline of $B$ with
eigenvalue $\eta$. On this copy use the automorphic operator $\eta Z_0$
and follow a nonzero image to the endpoint. Equivariance identifies
its action there with $Z_f$. Thus transporting $Z_0$ alone gives the
ratio $\eta^{-1}$ relative to the final operator. Repetition makes the
ratio $\eta^{-l}$ on the cover, and the endpoint comparisons there give
$\eta^l=1$. Since $l$ is odd, $\eta=1$. This applies to every
eigenline.
\end{proof}

\subsection{The starting traces}\label{iib:starts}

Appendix~\ref{iit:main} supplies the starting traces for the classical
factors and $G_2$. We record what it proves and how the traces are
used.

\begin{proposition}[Classical and $G_2$ traces]\label{iib:appT}
Over each inducing field, at the central lattices and on the inner
forms of \S\ref{iib:product}, the following hold.
\begin{enumerate}[(i)]
\item In inner type A, Theorem~\ref{iit:linearall} gives the
comparison on the linear z-extension, with its multiplier actions. Its
proof starts from Theorem~\ref{iib:split}, and the regular trace of
Corollary~\ref{iit:regular} on matrix algebras is a consequence.
\item In outer type A, types B and C, and type D with a fixed vector
node, Theorem~\ref{iit:classicalall} gives \eqref{iib:cosettrace} on an
aligned z-extension for every list-preserving multiplier.
\item For $G_2$, Theorem~\ref{iit:g2product} gives the isolated
projected trace \eqref{iib:projector} on separating test functions.
\end{enumerate}
\end{proposition}

\begin{proof}
These are Theorems~\ref{iit:linearall}, \ref{iit:classicalall}
and~\ref{iit:g2product} of Appendix~\ref{iit:main}; the last two are
the main results of \S\S\ref{iit:scope} and~\ref{iit:foldscope}.
\end{proof}
\space
\section{Positivity at trivial Arthur homomorphism}\label{iib:ordinary}

This and the next three sections give the criteria by which
Appendix~\ref{iis:main} computes the multiplicities on one z-extension
for the groups of types ${}^3D_4$, ${}^6D_4$, $F_4$, $E_6$,
${}^2E_6$, $E_7$ and $E_8$ (Proposition~\ref{iis:factor}). In
this section
$\phi=1$, hence $\lambda_\psi=\one$, and we use no classification of
endoscopic packets. The automorphic side enters only through the
existence of vectors and one upper bound: Theorem~\ref{iib:upper}
shows that occurrence for every parameter in a finite family, together
with a single positive Hecke trace bounded above, forces the Main
Theorem, in the form \eqref{iib:comparison}, on this family. We work
first on a quasi-split simply connected absolutely
simple group over its inducing field. All tests refer to the
automorphic space \eqref{iib:actual}; in particular a witness at a
finer level must belong to the same generalized eigenspace.

\subsection{One upper test}\label{iib:regular}

Let $I$ be the finite set of parameters in a complete fiber of a Hecke
eigensystem. Group its members into \emph{local equivalence classes}
$Q\subset I$, consisting of parameters with identical local data at all
places of $P$. Here a local equivalence class is specified by the full
local L-parameters at the places of $P$, not only by their semisimple
Weil parts, together with the fixed spherical components outside $P$.
A choice of the commuting Frobenius logarithm, or of the maps $j_i$
below, gives no further index of the summands in (i). We spell out the local and
arithmetic requirements on the lists.
\begin{enumerate}[(i)]
\item The summands at each local equivalence class $Q$, which we call
\emph{rows}, run over $\eta\in\operatorname{Irr} D_Q$ for a finite group
$D_Q$, with joint fibers $j_i^*\eta$ for homomorphisms
$j_i:S_i\to D_Q$, $i\in Q$.
Here the prescribed central weight has been removed. In the matched
calculation for L-parameters one uses the product of the effective
local component groups and indexes the rows by the duals of the
enhancements. The lists are required to be supported on these rows,
including vanishing on the omitted rows, with disjoint supports (as
sets of irreducible representations) for distinct local equivalence
classes.
\item We also allow a finite family of \emph{character twists},
including the identity. On $i$ these tensor the joint fiber by
characters $\beta$ of an abelian quotient $B_i=S_i/C_i$. The family
gives the uniform distribution on each $B_i^\vee$; its joint
distribution need not be a product.
\item There is one genuine coefficient $W_i$ in \eqref{iib:column} on
the union of the tests, twists and witnesses. Only the numerical
equality there is needed. When Theorem~\ref{iim:comparison} is applied,
the entire finite union must use one common group and the compatible
changes of that theorem.
\end{enumerate}
On the complete lists at trivial Arthur homomorphism, matched with the
L-parameters, (i) follows from Theorems~\ref{pi:ordinary}
and~\ref{pi:joint-result}. Indeed, at trivial Arthur homomorphism the
local arithmetic kernel is the regular kernel of the L-parameter, with
the action restricted to the subgroup fixing the Frobenius logarithm,
and the L-parameter of an irreducible representation is unique. This
gives disjoint supports for distinct local equivalence classes, and
Corollary~\ref{iib:emptyrow} excludes the omitted rows. For changes
realized on a common diagram with the specified restrictions, (iii)
follows from Theorem~\ref{iib:visible}, using individual multiplicities
when $X_i=X$. The distribution of the characters in (ii) must be
checked for the chosen character twists.
Writing $b_i=|B_i|$, the measured multiplicities and their means are
\[
 m_{i\eta}(\beta)=\dim\Hom_{S_i}(j_i^*\eta\otimes\beta,W_i),
 \qquad
 \bar m_{i\eta}=b_i^{-1}\sum_\beta m_{i\eta}(\beta).
\]
A \emph{witness} for $i$ is a row with a nonzero automorphic
multiplicity at $i$. For a witness first enlarge $P$ so that it is one
of the rows in (i), then choose the twists; we shall not need its
multiplicity. Put
\[
 H_i=j_i(C_i),\quad h_i=|H_i|,\quad
 K_i=C_i\cap\ker j_i,\quad V_i=W_i^{K_i}.
\]
All the rows factor through $S_i/K_i$, and on $C_i$ the representation
$V_i$ factors through $H_i$. Summing over the twists amounts to
inducing the restriction to $C_i$, whence
\[
 b_i\bar m_{i\eta}=\dim\Hom_{H_i}(\eta|_{H_i},V_i).
\]
The regular representation of $D_Q$ restricts to $|D_Q|/h_i$ copies of
the regular representation of $H_i$. Consequently
\begin{equation}\label{iib:regularcost}
 \frac1{|D_Q|}\sum_\eta\dim(\eta)\bar m_{i\eta}
       =\frac{\dim V_i}{b_i h_i},\qquad
 m_{i\one}(1)=[V_i:\one]_{S_i}.
\end{equation}

\begin{theorem}[One upper test]\label{iib:upper}
Under (i)--(iii), assume that each $i$ has a witness. For a nonempty
list choose $0<t<\min_{Q,\,i\in Q}1/(b_i|D_Q|)$, and suppose
\begin{equation}\label{iib:oneupper}
 \sum_Q\sum_{i\in Q}
 \left(\frac1{|D_Q|}\sum_\eta\dim(\eta)\bar m_{i\eta}
                     -t m_{i\one}(1)\right)
             \ \le\ \sum_{i\in I}\left(\frac1{b_i h_i}-t\right).
\end{equation}
Then $V_i=\one$ for every $i$. In particular \eqref{iib:comparison}
holds individually on every row at every twist. For the untwisted rows
alone one may take $B_i=1$ throughout, using the corresponding bound
with $h_i=|j_i S_i|$.
\end{theorem}
\begin{proof}
A witness gives $V_i\ne0$, since every row is trivial on $K_i$. By
\eqref{iib:regularcost} the difference between the two sides of
\eqref{iib:oneupper} is the sum of the excesses \eqref{iib:excess} for
$a_i=1/(b_i h_i)$ and $t_i=t$; note that $t<a_i$ since $h_i\le|D_Q|$.
Theorem~\ref{iib:cost} applies, since every row sees only $V_i$.
Taking just the identity twist proves the last assertion with its own
upper test.
\end{proof}

\subsection{The proper terms}\label{iib:error}

We give another sufficient set of comparisons. It explains which part
of a stable calculation has to survive subtraction. Suppose the
proper terms on the full tests at the places of $P$ give
\begin{equation}\label{iib:difference}
 \sum_{i\in Q}\left(\bar m_{i\eta}
               -\frac{\dim\eta^{H_i}}{b_i}\right)=c_Q\dim\eta
\end{equation}
for a constant $c_Q$. For instance this follows if the difference of
the two class functions obtained by inducing $(V_i-\one)/b_i$ from
$H_i$ to $D_Q$ and summing is supported at the identity. Embed the
groups $B_i$ in a common finite abelian group of frequencies, written
additively. At the nonzero frequencies used assume
\begin{equation}\label{iib:frequency}
 \sum_{i:\,\zeta\in B_i}\frac1{b_i}
        \left(\sum_\beta\beta(\zeta)m_{i\one}(\beta)-1\right)=0 .
\end{equation}
In particular the constant subtracted in this comparison fixes the
normalization of the exterior actions. Set
\[
 N_i=\sum_\beta m_{i\one}(\beta)=\dim W_i^{C_i},\qquad
 e(I)=\sum_{i\in I}\frac{N_i-1}{b_i}.
\]
Evaluating \eqref{iib:difference} at $\eta=\one$ and on the regular
combination gives
\begin{equation}\label{iib:twoerrors}
 e(I)=\sum_Q c_Q,\qquad
 c_Q=\sum_{i\in Q}\frac{N_i-1}{b_i}
       =\sum_{i\in Q}\frac{\dim V_i-1}{b_i h_i}.
\end{equation}

\begin{corollary}[Generator tests]\label{iib:generators}
In the setting of Theorem~\ref{iib:upper} with witnesses, one may
replace \eqref{iib:oneupper} by \eqref{iib:twoerrors}, $e(I)\le0$ and
\eqref{iib:frequency} at a set of frequencies meeting each $B_i$ in a
generating set. With all nonzero frequencies, the excess in
\eqref{iib:oneupper} is exactly $(1-t)e(I)$.
\end{corollary}
\begin{proof}
Since $V_i\ne0$, the last expression in \eqref{iib:twoerrors} and
$e(I)\le0$ force $\dim V_i=1$ for all $i$ and $e(I)=0$. Now $N_i\le\dim
V_i=1$, so $N_i=1$ for all $i$, and each line $W_i^{C_i}$ carries a
character of $B_i$. In the real part of \eqref{iib:frequency} every
summand is then nonpositive, and equality makes each character trivial
on the generators tested. For the last assertion sum
\eqref{iib:frequency} over the frequencies, including the error
$e(I)$ at zero. Orthogonality gives $\sum_i(m_{i\one}(1)-1)=e(I)$,
which proves the formula.
\end{proof}
\space
\section{Descent of the upper estimate along field extensions}\label{iib:lists}

This section treats field extensions on complete fibers of Hecke
eigensystems at trivial Arthur homomorphism.
Section~\ref{iib:prime} compares a complete fiber over a cyclic
extension of prime degree with the fibers below it
(Proposition~\ref{iib:primetrace}); Appendix~\ref{iis:main} uses the
cyclic comparison of Proposition~\ref{iib:traceinput} directly.

\subsection{A cyclic step of prime degree}\label{iib:prime}

Write $l$ for a prime degree, independently of the coefficient prime.
Consider a cyclic extension of the ground field with generator $g$.
Take a complete fiber $I$ over the extension field (the \emph{upper}
fiber) and all the fibers $I'$ over the ground field whose restrictions
lie in $I$ (the \emph{lower} fibers). Fix a faithful linear
representation of ${}^LG$. The \emph{algebraic source} of a Langlands
parameter is the Zariski closure of its image there, as a quotient of
the Weil group with dense image. Two members of a complete fiber are
isomorphic as linear representations, by Chebotarev's theorem and
semisimplicity, so all the members factor through one algebraic
source, the \emph{joint algebraic source} of the fiber. Its
\emph{component field} is the finite extension cut out by the inverse
image of its identity component. We assume that the cyclic extension
is disjoint from the component fields of the joint algebraic sources
in question, and that the joint algebraic source is unchanged by
restriction. Thus each upper member has a chosen descent with
unchanged image and centralizer. All other descents are obtained by
multiplying it along the cyclic character by an element $a$ with
$a^l=1$ of the group $S$ of the parameter. Indeed the ratio is trivial
on the subgroup and must centralize its image. Conjugacy of two aligned
descents is then conjugacy by $S$.

Write $Z_*$ for the kernel of the simply connected cover of the
adjoint dual group. Over the current ground field put
$\mathcal Y=\im(\partial:S\to H^1(F,Z_*))$, where $\partial$ is the
obstruction to a fixed lift. Up to inversion $\mathcal Y$ identifies
with the multiplier group $Y$ of \eqref{iib:defect}. Indeed the dual
isogeny from $\widehat D_0$ to the dual of the induced center has kernel
$Z_*$, and its target has connected fixed torus with surjective fixed
lift, by averaging rational cocharacters; thus the map on $H^1$ from
$Z_*$ is injective. Restriction preserves this image, since the finite
cocycle and the action on the central kernel factor through the
unchanged components. Denote by $b_a$ the order of the image of the
discrepancy for the descent by $a$; it can change under twisting.

Throughout the field comparison the character twists of
\S\ref{iib:regular}(ii) are fixed as follows. For a member $i$ of the
fiber write $S_i$, $\partial_i$, $\mathcal Y_i$ and $Y_i$ for the
groups and the map just defined, at its parameter. Put
$C_i=\ker\partial_i$ and $B_i=S_i/C_i$, which $\partial_i$ identifies
with $\mathcal Y_i$, and $b_i=|B_i|$; these groups are taken at the
current parameter and recomputed after each descent. We take all the
characters of $B_i$. They are realized uniformly by translation on the
lift with induced center: by Step~2 of Proposition~\ref{iid:tails},
evaluation on the finite subgroup $Y_i$ maps the adelic points of the
z-extension $M$ of \S\ref{iib:graph} onto $Y_i^\vee$. The choice
$B_i=1$, which Theorem~\ref{iib:upper} allows for the untwisted rows,
cannot be used here: if $l$ is prime to $|\mathcal Y_i|\ne1$, the
right side of \eqref{iib:primeconstant} below is $1/|\mathcal Y_i|$,
whereas $B_i=1$ would give the value $1$ in
Proposition~\ref{iib:primetrace}.

We use the following global comparison for a prime step.
\begin{enumerate}[(i)]
\item The automorphic crossed trace, averaged over the character twists
from below, is the sum of the lower reference means $N_j/b_j$, less the
uncrossed proper terms, plus the crossed proper terms, with the same
normalization on both sides. The uncrossed proper mass at $[a]$ is
$1/b_a-1/|Z_S(a)|$. The crossed terms have inverse stabilizer weights
on pairs consisting of $d\in S$ and a fixed lift of $d^{-l}\ne1$,
modulo $S$, with the common division by the order of the fixed central
kernel of the cover.
\item On the extension the trace is on the reference isotypic
components indexed by $l B_i^\vee$, uniformly on each member. Their
dimensions are $m_{i\one}(\beta)$. Moreover \eqref{iib:frequency} holds
at all the nonzero frequencies of order $l$.
\end{enumerate}
A \emph{direction} of degree $l$ is a cyclic character with values in
$\F_l$. If the crossed calculation uses a lift of the direction of
degree $l$ to a cyclic character of order $l m_0$, with $m_0$ killing the groups
$S$, such a lift is required at this step. Both (i) and (ii) are
comparisons on the automorphic side, including the proper Levi terms,
the isolation of the full fiber, the local phases and the
normalization of the measures on all the forms; computing only the
finite set of placements gives no arithmetic trace. For example, fix
$[a]$ and put $C_a=\ker(\partial_a\colon Z_S(a)\to H^1(F,Z_*))$. The
uncrossed proper mass at $[a]$ is the sum, over the $Z_S(a)$-classes
of nonidentity elements $t$ of $C_a$, of the inverse order of the
stabilizer $Z_{Z_S(a)}(t)$ of the pair $(a,t)$ in $S$. Indeed
\[
 \sum_{[t]\subset C_a,\ t\ne1}\frac{1}{|Z_{Z_S(a)}(t)|}
 =\frac{|C_a|-1}{|Z_S(a)|}
 =\frac1{b_a}-\frac1{|Z_S(a)|}.
\]
The remaining identity mass is $1/|Z_S(a)|$.

For a crossed term the relation $t=d^{-l}$ comes from closing the cycle
of length $l$ with return $t$ and successive change $d$. A lift of $t$
commutes with any lift of $d$, being a power of it times a central
element. Thus changing the Weil part by powers of $d$ leaves the
fixed-lift condition unchanged. Such a lift exists exactly when
$\partial(d)^l=1$, and the number of choices then equals the common
divisor in (i). The sum of the inverse stabilizer orders on a finite
action is its cardinality divided by the group order. Consequently the
remaining constant per upper member is
\begin{equation}\label{iib:primeconstant}
 \sum_{[a]:\,a^l=1}\frac1{|Z_S(a)|}
 +\frac{\#\{d\in S:d^l\ne1,\ \partial(d)^l=1\}}{|S|}
       =\frac{|\mathcal Y[l]|}{|\mathcal Y|},
\end{equation}
since both sides count the elements $d\in S$ with $\partial(d)^l=1$,
those with $d^l=1$ included, divided by $|S|$. The count is unchanged
when a centralizer permutes the individual lifts.

\begin{proposition}[Trace and dimension]\label{iib:primetrace}
Under (i) and (ii), writing $d_l(I)=\sum_{i\in I}|B_i[l]|/b_i$, the
average trace and the average dimension on the extension are
\[
           d_l(I)+\sum_{I'} e(I'),\qquad d_l(I)+e(I),
\]
respectively, the sum running over the lower fibers. Hence
\begin{equation}\label{iib:step}
                       \sum_{I'} e(I')\le e(I),
\end{equation}
with equality if $g$ acts trivially on the spaces tested.
\end{proposition}
\begin{proof}
Subtract the uncrossed proper masses from $N_j/b_j$ and apply
\eqref{iib:primeconstant}. For the dimension, the annihilator of
$l B_i^\vee$ is $B_i[l]$, and averaging over the image of the power map
gives
\[
 \sum_i\frac1{b_i}\sum_{\zeta\in B_i[l]}
                \sum_\beta\beta(\zeta)m_{i\one}(\beta).
\]
Use \eqref{iib:frequency} at the nonzero terms and the definition of
$e(I)$ at zero. The traces are those of operators of finite order, so
their real parts are bounded by the dimensions.
\end{proof}
\space
\section{The generic rank at a nonzero Arthur grading}\label{iib:graded}

Write $m$ for the cocharacter of \eqref{iia:shadow}; in this and the
next section $m$ denotes only this cocharacter, never a
multiplicity. When $m\ne0$ there is a proper Levi subgroup on which one
can measure a generic rank. We first identify the Levi subgroup and the
branch of that calculation (\S\ref{iib:twolevi}), and compute the rank
(\S\ref{iib:branch}). Appendix~\ref{iis:main} passes from the rank to
the discrete spectrum at the shift: its geometric comparison in
\S\ref{iib:grdslice} uses \eqref{iib:orderedrank}, and
\S\ref{iib:components} identifies the group acting on a transverse
slice.

\subsection{The Levi subgroup and two centralizers}\label{iib:twolevi}

Start on a simply connected absolutely simple factor $U$ with adjoint
dual group $H$ and pinned group $\Delta$. Write
\[
 R=Z_H(\tau)^\circ,\quad C=Z_H(\tau,m)=Z_H(\sigma),
 \quad S=Z_H(\tau,\phi)=S_\psi,\quad \Gamma=\pi_0 C.
\]
The equality of centralizers follows from purity, as in the converse
of Proposition~\ref{iia:criterion}. The connected center of $R$
commutes with the triple and is trivial by ellipticity; hence $R$ is
semisimple. A maximal torus $T$ of $C^\circ=Z_R(m)$ contains $m$ and is
maximal in $R$. We distinguish the two Levi subgroups
\[
                  \widehat L=Z_H(T)\subset \widehat K=Z_H(m).
\]
The shift is central in the pure inducing Levi subgroup $\widehat L$,
whereas the larger Levi subgroup $\widehat K$ can forget part of the
inducing data. Make a generic cocharacter of $T$ dominant. Its pinned
translates are dominant conjugates, hence equal. Thus the Weil part is
based in $\widehat L$, and
\[
      Z_{\widehat L}(\tau)^\circ=T=(Z(\widehat L)^\Delta)^\circ,
\]
since the centralizer of $T$ in $R$ is $T$ and the fixed center
commutes with the Weil part. The pure Weil part in the Levi subgroup is
elliptic, and the semisimple rank drops since $m\ne0$.

The pure Weil part still has finite abelian projection in the Levi
subgroup, on the preimage of the identity component. To see this, let
$\overline{\operatorname{im}\tau}$ be the Zariski closure of its image
and pass to the finite extension cutting out its components. Let $\chi$
be a character of $(\overline{\operatorname{im}\tau})^\circ$. Its
restriction to the arithmetic subgroup has finite image in degree
zero. Indeed by class field theory the unramified class group of
degree zero is finite, and at the finitely many missing places the unit
groups are pro-$p$ up to finite groups, while the character takes
values in a finite $\ell$-adic extension. Thus the ratio of $\chi$ and
any of its conjugates under the components has finite image on the
whole subgroup, since conjugation preserves degree; by density and
connectedness it is trivial. On the other hand the connected center
fixed by the components commutes with $\phi$, so it lies in the
invariant center of $H$ by ellipticity. Its abelian projection is
finite, hence it is trivial. Averaging on character and cocharacter
lattices as in Proposition~\ref{iia:criterion} now gives $\chi=1$.
Apply this to restrictions of characters of the Levi subgroup.

The map $S\to\Gamma$ is onto. In $\Lie R$ the raising vector has an
open orbit in weight two under $C^\circ$, since the raising map from
weight zero onto weight two is surjective on each
$\mathfrak{sl}_2$-string. The opposite vector with the given grading
is unique, by injectivity from weight minus two. Each component
therefore has a representative preserving the triple.

On lifting to the z-extension of \S\ref{iib:graph}, the shifted
centralizer and the group $S$, modulo the \emph{full} fixed center,
become
\begin{equation}\label{iib:reduced}
                        C^\circ S_1,\qquad S_1=\ker b .
\end{equation}
On the graph for $X$ replace $S_1$ by $S_X$. Indeed on the connected
shifted group the map is onto, by the equivariant isomorphism on
derived Lie algebras. On $S$ the condition of a fixed lift is the
coboundary test in \eqref{iib:defect}, and the triple admits no extra
character. Surjectivity onto $\Gamma$ proves the formula. Equivalently,
$S_1$ consists of the elements with some fixed lift to $H_{\rm sc}$.
For the central kernel $Z$ of $H_{\rm sc}\to H$ the quotient of
$\widehat D_0$ by $Z$ is $\widehat B$, whose fixed torus is connected;
fixed elements lift by averaging on Lie algebras. Thus $H^1(F,Z)\to
H^1(F,\widehat D_0)$ is injective.

The same reduced pair occurs on adjoining irreducible linear systems of
Arthur weight zero and taking an induced central quotient, as in the
inner comparison. The added centralizers are scalar. In the product
dual group the quotient by the new dual group is the dual of an induced
torus. Its fixed torus is connected, and the invariant center of the
product maps onto it, by the same Lie algebra argument. Correcting
centrally into the subgroup gives \eqref{iib:reduced}. The added
factors have no effect on \eqref{iib:sign}.

\subsection{The rank on the Levi subgroup}\label{iib:branch}

Allow now the lifted group, and include the fixed connected center in
$T$. After a finite isogeny write $T$ as the product of those central
directions and the transverse torus $T^\perp$. One can take
$T^\perp=(T\cap H_{\rm der})^\circ$ in the new dual group $H$. Indeed
rational characters and split central cocharacters pair perfectly over
$\Q$ by averaging, and the fixed ambient central lattice removes
exactly the ambient central directions. Thus the map to the multipliers
of the remaining central lattice is an isogeny; we keep its finite deck
translations on the \emph{whole} $\Xi$-invariant coefficient. Use the
variable inverse to the analysis multiplier, so that the family,
including its shift at $t_*$, is
\[
                    \alpha_t=\tau\,t^{\deg},\qquad t\in T^\perp.
\]
Here $t_*\in T^\perp$ is the shift, so that $\alpha_{t_*}=\sigma$, and
we call $(\alpha_t)_{t\in T^\perp}$ the \emph{ordered family}. Here and
below we use the lift of the shift in the chosen cover. Let $F_\perp$
be the field of fractions of the \emph{ordered formal ring} at $t_*$,
the completed local ring of $T^\perp$ at $t_*$. We compute the
rank keeping the excursion operators
(Proposition~\ref{iib:actualcharts}).

We use the following terms, all taken from the Fourier inversion of
Theorem~\ref{thm:ordinary} at a fixed level $K_f$. The \emph{compact
source} is the space $A_{K_f}=C_c(X_{K_f})$ of \eqref{iia:mass}, in
the given central projection. It is a finite module over the spherical
Hecke algebra $R_o$ of a good completely split place $o$
(Lemma~\ref{iia:reduction}(iv)), which we call the \emph{controlling
split spherical algebra}. A \emph{chart} consists of a standard
rational parabolic subgroup, a $\Xi$-invariant discrete coefficient of
its Levi factor at the level projected from $K_f$, and the torus of
unramified twists of that coefficient; its \emph{scalar ring} is the
ring of regular functions on this torus. The \emph{compact picture} of
the coefficient at level $K_f$ is the space of $K_f$-fixed vectors of
its normalized parabolic induction, realized by restriction to the
maximal compact subgroup. The \emph{array} of a chart is the
corresponding component of the analysis map $\cF$ of
Theorem~\ref{thm:ordinary}, a function of the twist with values in
the compact picture; on the compact source it is rational in the
twist, and these are the \emph{rational constant-term
measurements}. The action
of an operator on arrays is its \emph{analysis row}, and the map from
arrays at one twist to functions, given by the Eisenstein rows there,
is the \emph{synthesis column}. The \emph{prescribed chart} is that of
the inducing Levi subgroup and the discrete coefficient of $\tau$, with
the ordered family, and the charts identified with it by the Weyl and
degree transports of Step~3 of the proof below are called
\emph{placed}. The word \emph{ungraded}
distinguishes these calculations from the graded calculation of
\S\ref{iib:grdslice}.

\begin{proposition}[The rank with excursion operators]%
\label{iib:actualcharts}\label{iib:charts}
At the given level and central projection, use the full sum over the
forms with its transports. The ungraded charts have the following
properties.
\begin{enumerate}[(i)]
\item Rational parabolic subgroups are taken on the quasi-split group
and its indicated central extensions. The compact source is finite
over a controlling split spherical algebra. Its rational
constant-term measurements into a finite collection of
$\Xi$-invariant discrete Levi arrays are jointly injective after
clearing denominators, with finite twist charts over this algebra. The
measurements intertwine the unramified Satake operators and obey the
rational transports under the Weyl group and the central lattices.
The dual of each whole array is injective at a generic unitary twist,
with the usual compact pairing.
\item The semisimple Langlands parameters of the Levi coefficients,
the good Frobenius comparison on all pinned components, and commuting
excursion operators on the compact source with finite algebra over the
good image are available. At a closed point the characters of the
excursion algebra are given by semisimple Langlands parameters with
those good values, evaluated on Weil words when the twist is an
arbitrary complex one. One completes using the original scalar functions
on the prescribed chart, without raising them to powers.
\end{enumerate}
Include the ordered family even if its inducing coefficient is
absent. Let $\cH_{\rm exc}$ be the algebra generated, in the product
of the scalar rings of all these charts, the prescribed chart
included, by the excursion functions, that is, by the evaluations of
all excursion data on the twisted Levi parameters of the charts. Its
image in the endomorphisms of the arrays that actually occur acts on
the compact source through the injection of (i), after clearing
denominators. Thus the compact source may vanish on the branch of the
prescribed chart while the homomorphism from $\cH_{\rm exc}$ to that
branch still exists. Complete $\cH_{\rm exc}$ at the character of
$\sigma=\alpha_{t_*}$, and write $\cA_{K_f,\sigma}$ for the
corresponding completion of the compact source. Let $V_L(K_f)$ be the
compact picture at level $K_f$ of the full discrete coefficient of
$\tau$ on the inducing Levi subgroup, at the specified central lattice
and central character. Then
\begin{equation}\label{iib:orderedrank}
 \cA_{K_f,\sigma}\otimes_{\widehat{\cH}_{\rm exc}}F_\perp
          \simeq V_L(K_f)\otimes_k F_\perp .
\end{equation}
This holds also on ungraded retracts, and it requires no separation of
Langlands parameters by individual Frobenius conjugacy classes on the
Levi subgroup.
\end{proposition}

\begin{proof}
\emph{Step 1: the arrays.} Use Lemma~\ref{iia:reduction} and the
Fourier inversion of Theorem~\ref{thm:ordinary}, with the discrete
coefficients of the automorphic spectrum. That theorem and
Corollary~\ref{cor:stabilizer} use the constant terms and the mass
pairing with the actual discrete coefficients. At a fixed level there are finitely
many flags, and the Levi coefficients are finite by
Proposition~\ref{iia:point}. Thus the compact inputs inject into
finitely many rational arrays. One common clearing of denominators
suffices, by finite generation over the controlling spherical algebra
and Satake equivariance. At a generic unitary point the Weyl
stabilizer of the twist in the relative Weyl group is trivial, so the
whole synthesis column is injective. This proves (i).

\emph{Step 2: the excursion operators.} Split each $\Xi$-invariant
discrete coefficient by Theorem~\ref{iia:forward}. By
Propositions~\ref{in:levi} and~\ref{prop:induced}, the analysis row of
an excursion operator acts on the corresponding array by evaluation on
its Levi Langlands parameter twisted by the degree, with the inverse
variable as above; this uses the degree offsets of every form. These
parameters are semisimple, since the twisting torus centralizes the
untwisted parameter. Each chart is finite over the controlling split
spherical algebra. Indeed, on a maximal torus its good class there is a
translate of a power map on the twisting torus, followed by a finite
Weyl quotient. Hence the joint image in the product of the rings of the
charts is finite over the good image, also after the prescribed chart is
adjoined. Every closed point lifts to a chart, by integrality. For the
compact image use its injection into the arrays, or take the
corresponding quotient of the joint image. This proves (ii).

The scalar action of the excursion operators used above can be
verified at torsion twists, without knowing that a homogeneous summand
of an excursion operator is itself an excursion operator. The matrix
of an excursion operator in Proposition~\ref{prop:induced} is a finite
sum of homogeneous operators weighted by powers of the degree
variable, and a scalar at the original degree character alone would
not show that this whole matrix acts by a scalar. First let the twist
have finite order, and refine the central lattices of the Levi
subgroup so that the twist becomes trivial on them. Multiplication by
the degree character then identifies the original discrete coefficient
with the twisted one on this refinement, including the offsets of the
forms, and Proposition~\ref{iid:operators}, applied to the torus
quotient of the Levi subgroup, together with
Theorem~\ref{iia:forward}, gives the scalar of each excursion operator
on this coefficient. Undoing the multiplication gives exactly the
finite sum of homogeneous operators with the powers of
Proposition~\ref{prop:induced}. This matrix and the evaluation on the
twisted Weil words are both Laurent polynomials in the twist, and they
agree at the torsion points, which are dense; hence they agree
identically. No continuity in a complex twist of infinite order is
needed.

At a closed point with an arbitrary complex twist, a Langlands
parameter means here only its evaluation on Weil words. Continuity for
the profinite topology is needed, and proved, only at the arithmetic
test points below. There the degree twists are $\ell$-adic units, and
this holds also for any competing chart at those good values. Indeed,
at the controlling split place both its untwisted parameter and the
prescribed parameter have unit eigenvalues in a faithful
representation. On each weight space of the commuting twist
torus the eigenvalues differ from the untwisted ones by the
corresponding weight of the twist raised to the degree of the place,
and these weights span the space of rational characters. Thus the
twist has compact cyclic closure and extends to the profinite degree
group.

\emph{Step 3: one orbit of arrays.} We first choose the central
lattices compatibly. Take the central lattices of the inducing Levi
subgroups on common refinements, transported under the rational Weyl
identifications. At a fixed level this can be done modulo the rational
central points and the level, as in \S\ref{iid:compact}; for instance,
one may take multiples of split central cocharacters at good places,
of full degree rank, together with their finitely many Weyl
translates. We keep the whole $\Xi$-invariant coefficient and the
finite deck translations of the degree cover. Recall that
$\cH_{\rm exc}$ includes the prescribed chart, whether or not its
coefficient occurs, and that the compact source is an
$\cH_{\rm exc}$-module through the injection of Step~1. Let
$\mathfrak p$ be the kernel of $\cH_{\rm exc}\to k[T^\perp]$ on the
prescribed chart, and localize the injection at $\mathfrak p$ before
taking any quotient.

A chart that survives this localization has closed image containing
that of the prescribed chart, by finiteness; in particular it has a
point over the original shift. Its Langlands parameter there is
conjugate to $\sigma$, by the argument with all tuples in
Proposition~\ref{iia:primary}. After conjugation its connected fixed
Levi center lies in $C^\circ$, and its dimension is at least $\dim T$,
by finiteness after the common ambient central directions are
restored. Hence it is a maximal torus of $C^\circ$, and the two
dimensions are equal. Conjugate it to $T$ in $C^\circ$. Centralizing
then identifies the two Levi subgroups, since on either side the fixed
connected center contains a cocharacter defining the Levi subgroup.
This identification is a rational Weyl transport up to conjugation in
the Levi subgroup. Indeed, after aligning based maximal tori, the coset
modulo the Weyl group of the target Levi subgroup is stable under the
pinned action, by the equality of the Langlands parameters on all
components of ${}^LG$, so its shortest representative is fixed. The
fixed Weyl elements are products of the longest elements on the orbits
of simple roots, by induction on the length using a stable descent
set, and these are rational relative reflections on the quasi-split
group.

On the transported Levi subgroup the ratio of the two degree twists is
trivial on the common central lattices. To see this, evaluate the
equality of the twisted central characters on the chosen generators,
where both untwisted characters are trivial. The kernel of evaluation
on these degrees is precisely the finite group of deck translations of
the degree cover. After this translation is undone on the whole
coefficient, the untwisted Levi coefficients of the two charts have
the same semisimple Langlands parameter. Thus the possible arrays form
one orbit, and if the prescribed coefficient is absent no array
survives.

\emph{Step 4: the rank.} All the surviving chart kernels coincide with
$\mathfrak p$, by inclusion and equality of dimensions, so $\mathfrak p$
kills the localized arrays and hence the localized compact source.
Write $\mathcal L=k(T^\perp)$ and
$\mathcal L_0=\operatorname{Frac}(\cH_{\rm exc}/\mathfrak p)$. Let
$\Omega$ be the stabilizer of the prescribed chart under the Weyl
transports and the degree transports, the finite deck translations
included. It acts faithfully on $T^\perp$: a Weyl element acting
trivially there centralizes $T$, hence is trivial modulo the Levi
subgroup, and a translation fixing a point is trivial.

Generically the connected centralizer is $T$. On a nonzero $T$-weight
of the adjoint representation the fixed-vector condition for one
element of degree one excludes an open dense set of twists, since the
weight is nontrivial on $T^\perp$; on weight zero we use
$Z_{\widehat L}(\tau)^\circ=T$. The conjugation and lattice argument of
Step~3 therefore identifies two generic placements over one excursion
point precisely up to $\Omega$. One can also check this on the dense
set of torsion twists avoiding the exceptional closed sets, where the
profinite comparison applies verbatim. Finiteness and separability then
give $\mathcal L_0=\mathcal L^\Omega$.

Under projection to one placed array the localized compact source
embeds in the semilinear invariants of $V_L(K_f)\otimes\mathcal L$, and
the other arrays are determined by the transports. Field descent
therefore bounds its $\mathcal L_0$-dimension by $\dim V_L(K_f)$.
Conversely, at a generic unitary point the synthesis column on this
whole finite space is injective, by Corollary~\ref{cor:stabilizer}. Pair
its basis against compact inputs: a square minor of full size is
nonzero there, hence rationally nonzero. After extension to
$\mathcal L$ the analysis map is therefore onto, and the bound just
proved makes it an isomorphism.

Finally, the homomorphism to the ordered completed ring factors through
the completion at the excursion character of the shift, and every
nonzero element of $\cH_{\rm exc}/\mathfrak p$ remains nonzero in
$F_\perp$. For a finite source the completed tensor product with the
completion of the base is the usual base change, so associativity gives
\eqref{iib:orderedrank} by extension from $\mathcal L$. The same
argument applies at another germ of the same ordered family, with its
own completion and the same rational calculation. For a common retract
apply its idempotent on both sides of the isomorphism over the ordered
field.
\end{proof}
\space
\section{The component character at the origin}\label{iib:components}

The invariant line of \eqref{iis:rankline} in Appendix~\ref{iis:main}
can carry an extra character of the component group.
Lemma~\ref{iib:det} identifies the group acting on a transverse slice
in the calculation of the component character.
Section~\ref{iib:partner} obtains the
independent total on an arbitrary inner form by adjoining linear
factors. In Appendix~\ref{iis:main} the component calculation
uses Lemma~\ref{iis:componentEuler} and the restriction in
Proposition~\ref{iis:gradedstabilizer}. The reflection test
of Lemma~\ref{iis:wallcharacter} uses torsion points of the
kind considered in \S\ref{iib:generator}.

\subsection{Localization on a transverse slice}\label{iib:transverse}

Let $\mathfrak t=\Lie T^\perp$, and let $W_0$ be the Weyl group of the
connected shifted centralizer. Choose a chamber. Representatives
preserving it act on $\mathfrak t$ through the component group $\Gamma$;
write $\Gamma_0$ for the kernel of this action and $\bar\Gamma=
\Gamma/\Gamma_0$ for its faithful image. Use an invariant rational
metric. Put
\[
 R_0=k[[\mathfrak t]]^{W_0},\qquad \mathfrak B=R_0^{\bar\Gamma}.
\]

\begin{lemma}[Localization on a transverse slice]\label{iib:det}
For $s\in\bar\Gamma$ let $V=\mathfrak t^s$, let $F_s$ be its
pointwise stabilizer in $W_0\rtimes\bar\Gamma$, and put
\[
 k_V=\operatorname{Frac}k[[V]],\qquad R'=k_V[[V^\perp]],
 \qquad \mathfrak B'=(R')^{F_s}.
\]
Then $F_s\subset\bar\Gamma$, and $\mathfrak B\to\mathfrak B'$ is flat.
For finite semilinear $R_0$-modules $A^i$ with $\bar\Gamma$-action put
$A'^i=A^i\otimes_{R_0}R'$. Then
\[
 (A'^i)^{F_s}=(A^i)^{\bar\Gamma}\otimes_{\mathfrak B}\mathfrak B'.
\]
\end{lemma}
\begin{proof}
Averaging an interior chamber point over $s$ gives a regular point in
$V$. Thus $F_s\subset\bar\Gamma$, and the $W_0$-cover is \'etale at the
generic point of $V$. Localization and completion there, followed by
an extension of the residue field, give a flat map $\mathfrak
B\to\mathfrak B'$ and the asserted identity of invariants. Indeed the
completed finite cover is the product over the orbit of the
prime, and invariants on one factor use the setwise stabilizer. The
quotient of this stabilizer by the pointwise one acts faithfully on
$k_V$, and extending from its fixed field to $k_V$ leaves exactly $F_s$,
by Galois descent. The invariant orthogonal complement gives the
displayed power series coordinates.
\end{proof}

\subsection{A torsion point on a fixed torus}\label{iib:generator}

Let $s\ne1$ be an element of $\bar\Gamma$, as in Lemma~\ref{iib:det}.
The torus $T^\perp_s=((T^\perp)^s)^\circ$ contains the shift and a
regular direction for $C^\circ$. Choose a torsion point $t_0\in T^\perp_s$ such
that
\[
                     Z_H(\tau\,t_0^{\deg})^\circ=T .
\]
This is possible. Indeed the connected centralizer of $T^\perp_s$ in
$Z_H(\tau)$ is $T$, by the presence of $m$ and of the regular
direction. In a faithful representation separate the eigenvalues on
distinct $T^\perp_s$-weights on a lift of degree one, by avoiding
finitely many proper translated subtori. A commuting element then
preserves these weights and centralizes $T^\perp_s$.
\space
\subsection{Inner forms by adjoining linear factors}\label{iib:partner}

On a pure change of form there is a useful way to obtain the
independent total on an arbitrary inner form of $M$. The center $B$ of $M$ is already induced.
For an adjoint class $x$ let $\partial x\in H^2(F,B)$ be its obstruction
to a pure lift. Choose a product $R$ of restrictions of scalars of
general linear groups with center $B$, and a product $R_z$ of inner
forms with Brauer classes $-\partial x$ on the inducing fields. Put
\[
            Q'=(M\times R)/\{(b,b^{-1}):b\in B\}.
\]
The boundary of $(x,z)$ is zero, since the map on the two centers is
multiplication. Thus this inner change of $Q'$ is pure. All kernels of
maps used here are smooth, including when a linear degree is divisible
by the characteristic of the field.

We include the existence argument for the auxiliary parameters. Over
an inducing field $K$, let $\omega$ be the required finite central
character in the $\Xi$-invariant normalization. For degree $n>1$
choose a separable extension $E/K$ of degree $n$ that is unramified and
of local degree $n$ at a nonempty finite set of places containing the
nonsplit places of the algebra; approximate a monic polynomial with
irreducible separable reductions there. Let $\delta$ be the determinant of the
permutation action on the embeddings. Induce a finite character of $E$
restricting on the ideles of $K$ to $\omega\delta^{-1}$. By the
determinant formula for induction (the product of the entries of the
permutation matrix with character coefficients is the transfer), its
determinant is $\omega$.

Here are the details of the choice of that character. Locally, extend
the given character by the common uniformizer and a finite quotient of
the units, and vary it by characters of $E_w^\times/K_v^\times$. For
every nonidentity local Galois element $g$, the image of $g-1$ on this
compact quotient is infinite: its action on the rational lattice is
the regular permutation action modulo constants, and the local points
are Zariski dense. In deeper invariant finite quotients the proportion
of extensions fixed by $g$ is zero or the reciprocal of the size of
that image. Hence one can avoid every nontrivial stabilizer. The
resulting local inductions are irreducible, by their distinct
characters on restriction.

The image of the idele class group of $K$ in that of $E$ is closed, by
compactness in degree zero and nonzero scaling of degrees. Its
intersection with the indicated local product is precisely the
product of the local groups of $K$. Indeed, an element of $E$ arising
in this intersection is scalar, at any place $v$ of $K$ outside the
indicated set, in the full algebra $E\otimes_KK_v=\prod_{w\mid v}E_w$.
In a $K$-basis of $E$ beginning with $1$, all its other coordinates
therefore vanish in $K_v$ for one such $v$, hence already in $K$, and
the element belongs to $K$. Thus the prescriptions give a continuous
finite character on a closed subgroup, with compact quotient by the
image of $K$ on this subgroup. Extend it by duality of characters. The
extension has finite image on the compact subgroup of degree zero, and
on the degrees too, since the prescribed subgroup has finite index in
the degree lattice. For $n=1$ just use $\omega$. Global irreducibility
follows at one of the specified places.

Use the bounded specialization following Theorem~\ref{iit:linearall},
which uses Proposition~\ref{iib:input}. Local irreducibility at
the nonsplit places ensures a nonzero transfer, and the determinant
prescription makes the common parameter descend to $Q'$ by torus
reciprocity. By the central comparisons of Proposition~\ref{iib:appD}
for the induced central kernel, on the automorphic and on the
arithmetic side, both pullbacks for the changed form of $Q'$ are
external products of the respective answers on $M_x$ with the \emph{same} nonzero
irreducible representation of the linear group, of multiplicity one.
The calculation with fixed center is \eqref{iib:reduced}. Taking the
multiplicity space of this irreducible representation of the linear
group proves equality on $M_x$ from equality on the pure change of
$Q'$. No product on $U$ is required for this step.
\space
\section{Proof of the Main Theorem}\label{iib:conclusion}

We now prove the Main Theorem, Theorem~\ref{iib:main}. The preceding
sections supply the tools: the two criteria of \S\ref{iib:tests}, the linear calculation of
\S\ref{iib:linear}, the classical and $G_2$ trace calculations of
\S\ref{iib:transfer}, central descent along the graphs of
\S\ref{iib:centres}, and the comparisons on the simple factors of
\S\ref{iib:startcomp}. Appendices~\ref{iid:main} and~\ref{iim:main}
prove the central comparisons and the comparison of measurements on
which these tools rest. Central descent is carried out over each
inducing field, on one z-extension for each simple factor; the final
central projection is common to all the factors
(Lemma~\ref{iib:jointdescent}). On one z-extension the comparison with
the multiplier actions follows from the calculations on the simple
factor by central descent (Theorem~\ref{iib:transport}).
Theorem~\ref{iib:conditional} records which calculation is used for
each type of simple factor, and
its proof completes the proof of Theorem~\ref{iib:main}. The section
ends with the discrete spectrum of a single rational quotient
(Corollary~\ref{iib:oneorigin}).

\subsection{The common central projection}\label{iib:reduction}

A central quotient of $G$ can involve several simple factors at once.
The following lemma separates the common central projection from the
calculations on the individual factors.

\begin{lemma}[The common central projection]\label{iib:jointdescent}
Keep the data of \S\ref{iib:product}. Suppose that over each inducing
field, on the aligned z-extension of each simple factor, the
automorphic and arithmetic modules are isomorphic compatibly with the
actions of the multiplier group $Y$ of \eqref{iib:defect}, as in the
conclusion of Theorem~\ref{iib:transport}. Then \eqref{iib:iso} holds
on the prescribed central diagram.
\end{lemma}

\begin{proof}
The idea is to take the external product of the isomorphisms on the
factors and to descend it in the three steps of \S\ref{iib:centres}:
from the inducing fields to $F$, from the z-extension to the graph
$H_i$, and from $H_i$ to $G_i$.

\emph{Step 1: products and restriction of scalars.} Take the product
of the choices of $B$ and $D_0$ in \S\ref{iib:graph}, inducing each
choice from its field $F_j$, and for the product z-extension use the
list formed from the chosen lifts $\alpha_j$ over $F_j$. By Shapiro's
lemma for the excursion operators (Proposition~\ref{iid:induce}), the
centralizer and the multiplier characters are products:
\[
  S_{\tau_0}=\prod_j S_{\tau_{0,j}},\qquad b=\prod_j b_j,\qquad
  S_1=\prod_j\ker b_j,\qquad Y=\prod_j Y_j .
\]
Indeed, the discrepancy of an aligned symmetry, evaluated on a word of
the returning power of Frobenius, is exactly the discrepancy of that
coordinate, and framed reciprocity identifies its character on the
common adelic group. Thus both the automorphic generalized eigenspace
and the arithmetic module selected by $S_1$ are the exterior products
of the corresponding modules of the factors. For the automorphic
assertion use Proposition~\ref{iid:induce} on the full sum over the
forms. For the arithmetic one use Proposition~\ref{iid:tails}, with the
same generators of the spherical lines and the same calibration on the
joint fibers. In particular the calculation with the returning power
of Frobenius in Proposition~\ref{iid:tails} identifies Arthur's
character over the original constants with the product of Arthur's
characters of the factors.

\emph{Step 2: the graph.} Choose the aligning characters of
Lemma~\ref{iib:lift} with the chosen lifts $\alpha_j$. The exterior
product of the equivariant isomorphisms then intertwines every element
of $Y$, in particular the projector
\[
            |X_i|^{-1}\sum_{y\in X_i} A_y,\qquad
              X_i=Y\cap\ker d_i^* .
\]
The graph subgroup $X_i$ is taken in the product and need not be a
product of subgroups of the factors, since the components of a
character can cancel on the common torus; only this single subgroup is
used after the product is formed. Tensoring the two images with
$\lambda_i^0$ and restricting to $H_i(\A)$,
Proposition~\ref{iib:graphprop} gives the isomorphism on $H_i$.

\emph{Step 3: descent to $G_i$.} Pullback by $p_i$ reflects
isomorphisms, since its kernel is induced and $p_i$ is onto on adelic
points. For tori alone use the framed reciprocity of
Proposition~\ref{iib:torus} instead. The passage from a common
refinement of the central lattices back to the prescribed one is the
projection onto the prescribed central character on both sides, and a
removed degree twist is restored on both sides.
Theorem~\ref{iib:assembly} gives the assertion at all levels.
\end{proof}

\subsection{The comparisons on the simple factors}\label{iib:descentthm}

\begin{theorem}[The Main Theorem and descent]\label{iib:conditional}
Keep the data of \S\ref{iib:product}, with $\ell\ge3$, $\ell\ne p$,
and a central character $\omega$ trivial on $\Xi$. Take the sum over
all the forms $G^\xi$, $\xi\in\ker^1(F,G)$, of the specified inner
form, in this central character. Over each inducing field, on the
specified inner forms, the automorphic and arithmetic modules on the
aligned z-extension of each simple factor are isomorphic, compatibly
with the actions of the multiplier group $Y$. The calculations on the
simple factors are the following.
\begin{enumerate}[(i)]
\item In inner type A they use the split linear references. For a
principal Arthur homomorphism in any type, each compatible central
class gives one character line on the sum over the forms, as in
Proposition~\ref{iib:principalprop}.
\item In outer type A, types B and C, and type D with a fixed vector
node, the isolated traces are \eqref{iib:cosettrace}, by
Theorem~\ref{iit:classicalall}. For $G_2$ the multiplier group is
trivial and the trace is \eqref{iit:g2projected}.
\item For ${}^3D_4$, ${}^6D_4$, $F_4$, $E_6$, ${}^2E_6$, $E_7$ and
$E_8$ the comparison is \eqref{iis:equiv} of
Proposition~\ref{iis:factor}, with the reference calculations at
trivial Arthur homomorphism and the graded calculation of
Proposition~\ref{iis:grdalt}.
\end{enumerate}
Consequently \eqref{iib:iso} and \eqref{iib:comparison} hold for every
pure elliptic Arthur parameter $\psi$ of $G$ with central character
$\omega$, and on the smooth discrete spectrum in this central character
\begin{equation}\label{iib:discretesum}
 \cD^{\sm}\simeq
   \bigoplus_{[\sigma_\psi]}
      \Hom_{S_\psi}\Bigl(\mathscr E_\psi,
                       \bigotimes\nolimits'_v\cK_{\psi_v}\Bigr),
\end{equation}
the sum running once over each Langlands parameter of such a $\psi$.
All these isomorphisms respect the level maps and the scalar action of
the excursion operators.
\end{theorem}

For the types of Appendix~\ref{iis:main}, we use Liu's
existence theorem \cite[Theorem 25.7]{iibLiu} on the quasi-split
simply connected group at trivial Arthur homomorphism. This gives
the witnesses of Corollary~\ref{iis:occurrence}, with no restriction
on ramification. The multiplicity, the character on the reference
line and the passage to the indicated inner form are determined
below.

\begin{proof}[Proof of Theorems~\ref{iib:main} and~\ref{iib:conditional}]
\emph{Theorem~\ref{iib:main}(i).} Use the given diagram, with
$X=X_i$, in Theorem~\ref{iib:visible}. Its group $S_{X_i}$ is $S_\psi$,
by the discussion after \eqref{iib:defect}, and its translated sum has
one term. This proves \eqref{iib:alltypes} and the assertion on bases.
The evaluation argument in the proof of Theorem~\ref{iib:assembly}
works with any finite-dimensional module in place of $\mathscr
E_\psi^\vee$: the multiplicity of $\pi$ on the right of
\eqref{iib:allgroups} is $\dim\Hom_{S_\psi}(W_\psi^\vee,E_{\psi,\pi}^\vee)$,
which by transposition is the dimension in \eqref{iib:alltypes}. Thus
\eqref{iib:allgroups}, and the assertion about the sum, follow by
Corollary~\ref{iia:supplied} and Theorem~\ref{iia:forward}, without
any of the calculations on simple factors. These multiplicities
determine only the pairing of $W_\psi$ with the span of the global
joint fibers. We now compute this pairing in the cases (i)--(iii),
which gives Theorem~\ref{iib:main}(ii).

\emph{Tori, linear groups and principal Arthur homomorphisms.} For tori
use Proposition~\ref{iib:torus}; the direct calculations for split
$\GL_n$ and $\SL_n$ are Theorem~\ref{iib:split}. For a principal factor
use Proposition~\ref{iib:principalprop} on its z-extension. The
centralizer of the principal triple in the adjoint dual group is
trivial. Thus $S_{\tau_0}=1$, and both $S_1$ and $Y$ are trivial.

The next three cases apply Proposition~\ref{iib:appT}(i)--(iii) over
each inducing field. For each of them we check the reference
comparisons and the normalization of the multiplier actions, and for
$G_2$ the passage from the projected trace to the multiplicities.

\emph{Inner type A.} For an inner linear factor take the multiplicative
group of the central simple algebra as z-extension. The split
calculation and Lemma~\ref{iit:speh} precede the application of
Theorem~\ref{iit:linearall}. Explicitly, on the linear z-extension
$S_1=1$. The Speh representation of the split group has multiplicity
one and a one-dimensional joint fiber, so as a test in
\eqref{iib:common} it forces $\dim W_1=1$ when it is adjoined to any
finite family of tests on the inner forms. For $X=\langle y\rangle$
the constituent of the restriction to the split special linear group
with trivial product character is an occurring line, by the same
calculation with increasing induction, and its identity translate in
\eqref{iib:common} forces the trivial character in $W_X$. These are
exactly the two applications of Theorem~\ref{iim:comparison} in
Theorem~\ref{iit:linearall}, which gives the comparison with the full
multiplier action on every matrix algebra, zero multiplicities
included. The regular trace of Corollary~\ref{iit:regular} follows
afterwards.

\emph{Case (ii).} Use Theorem~\ref{iit:classicalall}. Its comparisons of
multiplicities hold on the target form, by
Propositions~\ref{iit:puretrace}, \ref{iit:spinordinary},
\ref{iit:unitaryinner} and~\ref{iit:vectortotal}. In type B the
translation by $c$ in \eqref{iit:oriented} gives precisely
\eqref{iib:cosettrace}. In the unitary case
Proposition~\ref{iit:powers} fixes the determinant action on the chosen
hermitian reference. The split reference in type C and the two
Clifford orientations of Lemma~\ref{iit:two} in type D give the bounds
of Lemma~\ref{iit:onegraph} when the extension test holds; in
particular a total over two target orientations is used only with
separate nonnegative differences. When \eqref{iit:oddtest} fails, use
Corollary~\ref{iit:emptydivision} or Proposition~\ref{iit:returned}.
The latter compares the repeated operators over the odd cover, and its
endpoints use comparisons of multiplicities over both fields, without
the multiplier theorem in a larger rank. Thus the resulting trace is
taken for the same lifts and the same calibration as in
\eqref{iib:cosettrace}, including the action on repeated constituents.

\emph{$G_2$.} Take $M=U$ and $Y=1$. Theorem~\ref{iit:g2product} gives
\eqref{iit:g2projected}, and the calibration is trivial. In particular,
expanding the product at every finite set $P$ gives
\eqref{iib:projector} for this very Langlands parameter, residual terms
included, and Proposition~\ref{iib:trace} gives each multiplicity. The
eight-dimensional calculation of
Lemma~\ref{iit:actualcycle} uses the split even orthogonal
calculation, independently of the Main Theorem for either
transitive triality form.

\emph{Case (iii) at trivial Arthur grading.}
Use the two conclusions of \S\ref{iis:ranges} on the quasi-split
simply connected group. The first, Corollary~\ref{iis:restricted},
gives $N_i=1$ for every member of every complete list; it is proved
node by node in the order of \S\ref{iis:properlists}. There, under
the principal identities on the proper groups,
Corollary~\ref{iis:occurrence} gives $c_Q\ge0$ on each tuple, and
\eqref{iis:positiveexcess} on a singleton with $S_i=C_i$. Cyclic
descent gives the values at the special points.
Lemma~\ref{iis:scalarallocation} applies on the auxiliary lists of
Lemma~\ref{iis:scalarend}, which returns the equality of means to the
original coefficient prime and uses witnesses there. By
Lemma~\ref{iis:subtraction} equality holds in \eqref{iib:onescalar},
and Theorem~\ref{iib:refreturn} gives a character line for each
member. The second conclusion, Proposition~\ref{iis:ordinaryqs},
locates this character. For the two triality actions, both forms of
$E_6$ and split $E_7$, Proposition~\ref{iis:freq} gives
\eqref{iib:frequency} at the nonzero frequencies from the principal
identities on the proper groups. For $F_4$ and $E_8$ the simply
connected cover of the adjoint dual group has trivial kernel, so
$B_i=1$ and there are no nonzero frequencies. Thus in every case the
unit is at the identity twist, and it supplies the lower bound on
every required graph. Proposition~\ref{iis:rigid}
gives the comparison on the indicated form by the total on a
pure enlargement with compensating linear factors.

\emph{Case (iii) at nonzero grading.}
Use one pure enlargement for a family as in
Proposition~\ref{iid:enlarge}. Proposition~\ref{iis:orientation}
identifies the common coefficient with the oriented fiber in
\eqref{iis:Dstar}. Lemma~\ref{iis:componentEuler} compares its
Euler character with the one at the auxiliary pure ungraded parameter
$\beta$ of \S\ref{iis:componentproof}, retaining
the component action. The constant term at the generic point of the
ordered family on the proper
Levi subgroup gives \eqref{iis:rankline} in each degree.
For the remaining character on the invariant line and the
nontrivial irreducible representations $\rho$ of $K$ in
Proposition~\ref{iis:grdalt}, apply
Proposition~\ref{iib:toral} for the transitive actions on $D_4$,
Corollary~\ref{iis:splitmoving} for $F_4$,
Proposition~\ref{iis:sixgraded} for both forms of $E_6$,
Proposition~\ref{iis:sevengraded} for $E_7$ and
Corollary~\ref{iis:eightgraded} for $E_8$. In particular the
nonzero discrepancy in $E_7$ is tested on the full stabilizer,
and the exchange in $E_8$ uses the comparison degree by degree.
This gives the individual multiplicities on the z-extension by
\eqref{iib:betam} and the lower bounds on the cyclic graphs.
In both gradings Lemma~\ref{iis:pass} gives the multiplier actions
in \eqref{iis:equiv}, as required by Proposition~\ref{iis:factor}.

\emph{Assembly.} These cases exhaust the diagram actions on the
absolutely simple factors: in type $D_4$ a nontransitive action on the
three outer nodes fixes one of them, so it belongs to (ii). Apply
Lemma~\ref{iib:jointdescent} once to these comparisons on the factors,
and then Theorem~\ref{iib:assembly}. In particular an empty space of
invariants on a common central diagram gives zero on the automorphic
side. On every given generalized eigenspace use
Corollary~\ref{iia:supplied}. For the sum, Theorem~\ref{iia:forward}
gives a pure elliptic Arthur parameter for each occurring Langlands
parameter, unique up to $Z_H(\sigma)^\circ$ for the fixed square root
of $q$. Thus \eqref{iia:sum} and Theorem~\ref{iib:assembly}(iii) give
\eqref{iib:discretesum}, cuspidal and residual spectrum included.
Langlands parameters that do not occur contribute zero. For tori and
split linear groups the direct proofs already give exhaustion.
\end{proof}

The Main Theorem at two different coefficient primes compares the
Langlands parameters attached to one automorphic representation. We
do this for the generic representation of a parameter with trivial
Arthur homomorphism.

\begin{corollary}[Companions on the same automorphic representation]
\label{iib:companions}
Let $G$ be quasi-split, with the Whittaker data of
Proposition~\ref{iib:whittaker}, and work on the sum over the forms
$G^\xi$ of \S\ref{iia:space}, with functions invariant under $\Xi$.
Let $\ell$ and $\ell'$ be primes different from $p$, both at least
$3$, and identify $\overline\Q_\ell$ and $\overline\Q_{\ell'}$ with
$\C$ so that the chosen square roots of $q$ go to the positive one.
Let $\tau$ be a semisimple Langlands parameter with coefficients in
$\overline\Q_\ell$ such that $(\tau,1)$ is a pure elliptic Arthur
parameter with central character trivial on $\Xi$, and let
$\pi=\pi_{\rm gen}$ be the restricted tensor product of the generic
members of its local L-packets (Corollary~\ref{iib:generic}).
\begin{enumerate}[(i)]
\item There is a semisimple Langlands parameter $\tau'$ with
coefficients in $\overline\Q_{\ell'}$ such that $(\tau',1)$ is pure
elliptic with the same central character and
\[
  \dim\Hom_{G(\A)}\bigl(\pi,\cD_{\tau'}^{\sm}\bigr)=1,
\]
where $\cD_{\tau'}^{\sm}$ is the generalized eigenspace of $\tau'$ in
the smooth discrete spectrum with coefficients $\overline\Q_{\ell'}$.
\item For every such $\tau'$ and at every place, the full local
$L$-parameters of $(\tau,1)$ and $(\tau',1)$ agree up to
$\widehat G$-conjugacy over $\C$. In particular $\tau$ and $\tau'$
are unramified at the same places, and at each of these places their
semisimple Frobenius classes in the prescribed component agree, hence
so do their characteristic polynomials in every representation of the
$L$-group.
\item The number of global conjugacy classes of such $\tau'$ equals
the multiplicity of $\pi$ in the smooth discrete spectrum.
\end{enumerate}
\end{corollary}

\begin{proof}
The smooth discrete spectrum with complex coefficients is, through the
two identifications, the smooth discrete spectrum with coefficients
$\overline\Q_\ell$ and the one with coefficients $\overline\Q_{\ell'}$.
We find $\pi$ in it by the Main Theorem at $\ell$, and then read off
its Langlands parameters at $\ell'$ from the decomposition
\eqref{iia:sum} and the Main Theorem at $\ell'$.

\emph{Step 1: occurrence.} By Corollary~\ref{iib:generic} the
arithmetic multiplicity of $\pi$ for $(\tau,1)$ is one, and by
Theorem~\ref{iib:main}(ii) it is the automorphic multiplicity of $\pi$
in $\cD_\tau^{\sm}$. Hence $\pi$ occurs in the smooth discrete spectrum
with complex coefficients. Choose a compact open subgroup $K$ with
$\pi^K\ne0$, and apply \eqref{iia:sum} and
Theorem~\ref{iia:forward}(i)--(ii) at $\ell'$ to this same space. At
least one summand contains $\pi$, and only finitely many do, since only
finitely many summands are nonzero at the level $K$. Write the
Langlands parameter of such a summand as
$\sigma'=\sigma_{(\tau',\phi')}$, with $(\tau',\phi')$ pure elliptic.

\emph{Step 2: the Arthur homomorphism $\phi'$ is trivial.} At a place
$v$ good for both parameters, the Frobenius classes of $\tau$ and of
$\sigma'$ at $v$ are both the Satake parameter of the spherical
representation $\pi_v$, with the same square root of $q_v$. In the
adjoint representation all the eigenvalues of $\tau(\Fr_v)$ have
absolute value one, by purity. On the other hand $\tau'(\Fr_v)$
preserves the weight-$j$ space of the cocharacter $t\mapsto
\phi'(\diag(t,t^{-1}))$, and there the eigenvalues of $\sigma'(\Fr_v)$
have absolute value $q_v^{j/2}$. Hence only the weight zero occurs, and
the image of the cocharacter is central. Conjugation by it scales the
images of the two root vectors of $\Lie\SL_2$ by the weights $2$ and
$-2$, so these images vanish, and $\phi'=1$.

\emph{Step 3: the local parameters.} At every place,
Theorem~\ref{iia:forward}(i) and Theorem~\ref{pi:ordinary}(iii)
identify the central character of $(\tau',1)$ with that of $\pi_v$,
since the center reads only the semisimple parameter. Thus $(\tau',1)$
has the central character of $(\tau,1)$, and Theorem~\ref{iib:main}(ii)
applies at $\ell'$ in this central character. As the multiplicity of
$\pi$ in $\cD_{\tau'}^{\sm}$ is not zero, neither is the global joint
fiber of $\pi$ for $(\tau',1)$, nor any of its local joint fibers. By
Theorem~\ref{pi:joint-result}(ii)--(v) this puts $\pi_v$ in the
L-packet of $(\tau',1)_v$, since a further Frobenius logarithm only
restricts the action on the joint fiber. The inverse of the local
correspondence, in Theorems~\ref{pi:ordinary}(ii)
and~\ref{pi:coefficients-result1}, therefore gives the equality of
the local $L$-parameters asserted in (ii), including finite inertia
and the Deligne operator. Here the local $L$-parameters are Frobenius
semisimplified.

\emph{Step 4: multiplicity one and the count.} By Step 3, $\pi_v$ is
the generic member of the L-packet of $(\tau',1)_v$ for the same local
Whittaker datum at every place. Corollary~\ref{iib:generic} and
Theorem~\ref{iib:main}(ii) at $\ell'$ therefore give multiplicity one
of $\pi$ in $\cD_{\tau'}^{\sm}$. This proves (i) and (ii), and summing
over the summands of \eqref{iia:sum} that contain $\pi$ proves (iii).
\end{proof}

Distinct global conjugacy classes of Langlands parameters can have the
same local classes at every place (Example~\ref{iia:collision}).

\subsection{The discrete spectrum on one rational quotient}\label{iib:origins}

Keep the central data of \S\ref{iib:setting}, with the central
character $\omega$ trivial on $\Xi$ of Theorem~\ref{iib:conditional}.
All the discrete spaces in this subsection, including the left side of
\eqref{iib:originspace}, are taken in the fixed central character
$\omega$. For $\xi\in\Omega=\ker^1(F,G)$ put
\[
  \cD^{\sm}(\xi)=L^2_{\disc}(\Gamma_\xi\Xi\backslash G(\A))^{\sm},
  \qquad m_\xi(\pi)=\dim\Hom_{G(\A)}(\pi,\cD^{\sm}(\xi)).
\]
Take the identity frames at $0$, so $\Gamma_0=G(F)$. We deduce a formula
for this quotient from the comparison with multiplier actions in
Theorem~\ref{iib:conditional}.

\paragraph{The twists.}
Use the product diagram of Lemma~\ref{iib:jointdescent} with
$G_i=G$. For a torus take $M=1$ and $A_i=G$. By \S\ref{iib:graph}
this identifies $\Omega$ with the finite abelian group
$\ker^1(F,A_i)$. For the
group $\mathscr A_i$ of $A_i$-torsors with adelic trivialization,
Proposition~\ref{iib:torus} gives
\[
  1\longrightarrow [A_i]\longrightarrow\mathscr A_i
     \longrightarrow\Omega\longrightarrow1,\qquad
  [A_i]=A_i(F)\backslash A_i(\A).
\]
Thus $\mathscr X=\Omega^\vee$ consists of the framed characters
trivial on $[A_i]$. By framed reciprocity these give the locally
trivial classes in $H^1(F,\widehat A_i)$. Indeed, restriction to
$A_i(F_v)$ gives local reciprocity, by extension to an induced
torus as in the proof of that proposition. A locally trivial
class dies over a splitting field by class field theory, so has
a finite representative.

These are precisely the locally trivial central twists of $G$.
Since $H_i$ has simply connected derived group,
$Z(\widehat H_i)=\widehat A_i$, and we have
\[
  1\longrightarrow Z(\widehat G)\longrightarrow\widehat A_i
       \longrightarrow\widehat Z_i\longrightarrow1 .
\]
The last map is onto on fixed points globally and locally.
Indeed $Z_i$ is induced, so the fixed torus of $\widehat Z_i$
is connected, and one can average rational cocharacters.
Thus the map on first cohomology from $Z(\widehat G)$ is
injective globally and locally. A locally trivial class in
$\widehat A_i$ maps to zero for $\widehat Z_i$ by class field
theory. Lifting a coboundary correction therefore gives a unique
locally trivial class for $Z(\widehat G)$. The correction can be
chosen torsion as in Proposition~\ref{iib:torus} and lifted to
a torsion point.

A twist by $\chi\in\mathscr X$ replaces the lift
$(\alpha,\lambda_i^0)$ of Lemma~\ref{iib:lift} by
$(\alpha,\lambda_i^0\chi)$. It preserves purity, ellipticity,
the Arthur homomorphism and all local conjugacy classes, hence
the central data. Write $\mathscr X_\psi$ for the stabilizer
of $[\sigma_\psi]$.

\paragraph{The action on the arithmetic kernel.}
In the notation of \eqref{iib:defect} consider the groups
\[
 X_i=\{y\in Y:d_i^*y|_{\mathscr A_i}=1\},\qquad
 X_{i,0}=\{y\in Y:d_i^*y|_{[A_i]}=1\},\qquad
 S_\psi^*=b^{-1}(X_{i,0}).
\]
Then $d_i^*$ identifies $X_{i,0}/X_i$ with $\mathscr X_\psi$, and
\begin{equation}\label{iib:twiststab}
  1\longrightarrow S_\psi\longrightarrow S_\psi^*
     \xrightarrow{\ d_i^*b\ }\mathscr X_\psi\longrightarrow1 .
\end{equation}
Indeed, by Lemma~\ref{iid:saturation} one can test conjugacy
after pullback to $H_i$. Two lifts of the same parameter to
$M\times A_i$ differ up to conjugacy by a twist through
$(m,a)\mapsto\bar m\,d_i(a)^{-1}$, since the dual kernel is
$\widehat D_0$. Hence $\chi$ fixes the parameter exactly when
$\chi=d_i^*y$ for a twist $y$ preserving the first factor.
Indeed applying the quotient twist $y$ to
$(\alpha,\lambda_i^0\chi)$ gives $(y\alpha,\lambda_i^0)$
precisely when $\chi=d_i^*y$.
The preserving twists form $Y$, for both $\alpha$ and its
Langlands parameter by the discussion after \eqref{iib:defect}.
Since $S_\psi=b^{-1}(X_i)$ this proves \eqref{iib:twiststab},
including for parameters that do not occur.

Use the identification before sign selection of
Proposition~\ref{iid:full},
\[
 p_i^*\cK_\psi\simeq
       (\cK_\alpha\boxtimes\lambda_i^0)|_{H_i(\A)} .
\]
For $s\in S_\psi^*$ let $R_\psi(s)$ correspond to
$R(s)\otimes 1$. Here $R(s)$ is the product of the local
operators on the common derived group, with the inverse torus
correction of \eqref{iid:R}. By \eqref{iid:commute} it commutes
with $H_i(\A)$, since $b(s)(\bar m)=(d_i^*b(s))(a)=1$ on its
adelic points. Thus it commutes with $G(\A)$, since $p_i$ is onto
there. On $S_\psi$ this is the calibrated action. Arthur's character
$\epsilon_{\tau_0}$ of the projected parameter restricts to
$\epsilon_\psi$, since the added torus directions have Arthur
weight zero. Since $S_\psi$ is normal in $S_\psi^*$, the rule
\begin{equation}\label{iib:originaction}
  \chi f=\epsilon_{\tau_0}(s)^{-1}R_\psi(s)\circ f,
       \qquad d_i^*b(s)=\chi ,
\end{equation}
preserves $V_\psi$ of \eqref{iib:source}. Changing $s$ by an
element of $S_\psi$ leaves the result unchanged. This defines
the $\mathscr X_\psi$-action on $V_\psi$ and by postcomposition on
$M_{\psi,\pi}=\Hom_{G(\A)}(\pi,V_\psi)$ using only arithmetic kernels.

\begin{corollary}[One rational quotient]\label{iib:oneorigin}
Take one Langlands parameter $[\sigma_\psi]$ in each
$\mathscr X$-orbit in \eqref{iib:discretesum}. With this indexing,
\begin{align}
  L^2_{\disc}\bigl(G(F)\Xi\backslash G(\A)\bigr)^{\sm}
      &\simeq\bigoplus_{\psi\bmod\mathscr X}
                       V_\psi^{\mathscr X_\psi},\label{iib:originspace}\\
  m_0(\pi)&=\sum_{\psi\bmod\mathscr X}
                       \dim M_{\psi,\pi}^{\mathscr X_\psi}
                                                \label{iib:originmult}\\
     &=\sum_{\psi\bmod\mathscr X}\frac{1}{|S_\psi^*|}
         \sum_{s\in S_\psi^*}\epsilon_{\tau_0}(s)^{-1}
            \tr\bigl(R_\psi(s)\mid E_{\psi,\pi}^\vee\bigr).
                                                \notag
\end{align}
Here $E_{\psi,\pi}^\vee=\Hom_{G(\A)}(\pi,\cK_\psi)$. For $\cD^{\sm}(\xi)$
take the weight $\chi\mapsto\chi(\xi)$ in place of invariants
and multiply the trace summand by $(d_i^*b(s))(\xi)^{-1}$.
The isomorphisms respect inclusions of fixed spaces and normalized
averages. Only finitely many terms contribute at any level or
for any given $\pi$.
\end{corollary}

\begin{proof}
The idea is that the characters of $\Omega$ separate the forms: on the
sum over the forms, $\cD^{\sm}(\xi)$ is the eigenspace of weight
$\chi\mapsto\chi(\xi)$ for the multiplications by the characters in
$\mathscr X$. These multiplications permute the generalized
eigenspaces along the $\mathscr X$-orbits of Langlands parameters.
Each orbit therefore contributes an induced representation, whose
eigenspace of a given weight is the corresponding weight space of
the stabilizer on a single summand.

\emph{Step 1: the twists on the automorphic side.} For
$\chi\in\mathscr X$ define $T_\chi$ on the sum over the forms by
$(T_\chi f)(\xi,g)=\chi(\xi)f(\xi,g)$. It commutes with $G(\A)$, and
on pullback to $H_i$ it is multiplication through $A_i$ by the framed
character $\chi$. By \eqref{iid:twist}, \eqref{iid:push} and
Lemma~\ref{iid:saturation} it therefore carries
$\cD_{\sigma_\psi}^{\sm}$ into $\cD_{\sigma_{\chi\psi}}^{\sm}$, and
$T_{\chi^{-1}}$ gives the reverse inclusion. These compact comparisons
apply on the discrete spectrum by Lemma~\ref{iia:projection}.

\emph{Step 2: the stabilizer.} For $y\in X_{i,0}$ the automorphic
multiplication $A_y$ on $M$ acts after restriction to the graph by
$T_{d_i^*y}$, with no inversion. Indeed, on a framed point of the
graph one has $\bar m=d_i(a)$ in the framed quotient of $D_0$, so
$y(\bar m)=(d_i^*y)(a)$, evaluated on the full framed class of $a$.
This fixes the direction of the character in \eqref{iib:originaction}.
On the arithmetic side, after the $S_1$-selection, $A_y$ is
$\epsilon_{\tau_0}(s)^{-1}R(s)$ for any $s$ with $b(s)=y$. By
Theorem~\ref{iib:conditional} the product isomorphism in the proof of
Lemma~\ref{iib:jointdescent} intertwines $A_y$ for every $y\in Y$.
Taking $X_i$-invariants and using \eqref{iib:graphformula}, we obtain
an $\mathscr X_\psi$-equivariant $G(\A)$-isomorphism
\[
 J_\psi:V_\psi\xrightarrow{\ \sim\ }\cD_{\sigma_\psi}^{\sm}
\]
as in \eqref{iib:iso}. In particular the invariants in
\eqref{iib:originspace} amount to $X_{i,0}$-invariants on the
arithmetic module of $M$, taken before tensoring with $\lambda_i^0$
and restricting to $H_i(\A)$. For a torus the extensions of one
character of $[A_i]$ to framed classes form a single free orbit, by
Proposition~\ref{iib:torus}.

\emph{Step 3: one orbit.} We claim that the whole orbit of $\psi$
contributes the induced representation
\[
 k[\mathscr X]\otimes_{k[\mathscr X_\psi]}V_\psi
    \ \xrightarrow{\ \sim\ }\
 \bigoplus_{\chi\in\mathscr X/\mathscr X_\psi}
                      \cD_{\sigma_{\chi\psi}}^{\sm},
 \qquad [\chi]\otimes v\longmapsto T_\chi J_\psi(v).
\]
The map is well defined, since the balancing relation over
$k[\mathscr X_\psi]$ is exactly the equivariance of $J_\psi$. By
Step~1 each coset maps isomorphically onto its own summand, and
distinct cosets give distinct Langlands parameters, by the definition
of $\mathscr X_\psi$. The map intertwines the actions of $\mathscr X$,
by translation on the left and by the operators $T_\chi$ on the right,
and of $G(\A)$.

Now fix $\xi\in\Omega$ and put $\nu(\chi)=\chi(\xi)$. On the sum over
the forms the $\nu$-eigenspace of the operators $T_\chi$ is the summand
of the form $G^\xi$, since the characters of $\Omega$ separate its
points. Its projector
\[
 e_\xi=\frac1{|\mathscr X|}\sum_{\chi\in\mathscr X}
                       \chi(\xi)^{-1}T_\chi
\]
is the indicator of the summand for $\xi$ in \eqref{iia:mass}. Since
the discrete spectrum of a finite direct sum is the sum of the
discrete spectra, the $\nu$-eigenspace in the discrete spectrum is
$\cD^{\sm}(\xi)$. Write $V_\psi[\nu]$ for the subspace of $V_\psi$ on
which $\mathscr X_\psi$ acts through the restriction of $\nu$. On the
orbit sum above, the projection to the identity summand
$\cD_{\sigma_\psi}^{\sm}$, followed by $J_\psi^{-1}$, identifies the
$\nu$-eigenspace with $V_\psi[\nu]$. Indeed the inverse is
\[
 v\longmapsto\sum_{\chi\in\mathscr X/\mathscr X_\psi}
                    \nu(\chi)^{-1}T_\chi J_\psi(v)
   =\frac{|\mathscr X|}{|\mathscr X_\psi|}\,e_\xi J_\psi(v).
\]
The sum does not depend on the representatives: changing $\chi$ to
$\chi\eta$ with $\eta\in\mathscr X_\psi$ multiplies the two factors by
the opposite scalars $\nu(\eta)^{-1}$ and $\nu(\eta)$, since $v$ has
weight $\nu$. Translation by $\mathscr X$ multiplies this vector by
$\nu$, and its component in the identity summand is $J_\psi(v)$.
Conversely the eigenvector relation determines each translated
component of a $\nu$-eigenvector from its component in the identity
summand. Equivalently, for $v\in V_\psi[\nu]$ the component of
$e_\xi J_\psi(v)$ in $\cD_{\sigma_\psi}^{\sm}$ is
$|\mathscr X_\psi|\,|\mathscr X|^{-1}J_\psi(v)$, and all the translates
$T_\chi J_\psi(v)$ have the same image under $e_\xi$, up to the scalar
$\chi(\xi)$.
Distinct orbit sums are $\mathscr X$-stable and in direct sum, by
\eqref{iia:sum}. This gives \eqref{iib:originspace} at $\xi=0$, where
$V_\psi[\nu]=V_\psi^{\mathscr X_\psi}$, and its stated variant for
every $\xi$. No stability of a single form under the excursion
operators is needed.

\emph{Step 4: the multiplicities.} Apply $\Hom_{G(\A)}(\pi,-)$ and
identify the line $\mathscr E_\psi$ with $k$ by a generator, so that
$M_{\psi,\pi}$ is the subspace of $E_{\psi,\pi}^\vee$ on which every
$\epsilon_{\tau_0}(s)^{-1}R_\psi(s)$ with $s\in S_\psi$ acts trivially.
On $E_{\psi,\pi}^\vee$ the average of the operators
\[
   \nu(d_i^*b(s))^{-1}\epsilon_{\tau_0}(s)^{-1}R_\psi(s)
                    \qquad(s\in S_\psi^*)
\]
first averages over the normal subgroup $S_\psi$, on which
$\nu(d_i^*b(s))=1$, and so projects onto $M_{\psi,\pi}$. By
\eqref{iib:twiststab} and \eqref{iib:originaction} the remaining
average, over the quotient $\mathscr X_\psi$, projects onto the
subspace of weight $\nu$. Taking traces gives \eqref{iib:originmult}
and the asserted factor $(d_i^*b(s))(\xi)^{-1}$ for $\xi$; the
denominator is $|S_\psi^*|=|S_\psi|\,|\mathscr X_\psi|$. The
construction is $G(\A)$-equivariant, so it commutes with spaces of
fixed vectors and their normalized averages. Only finitely many terms
are nonzero at a given level, by Theorem~\ref{iia:forward}, and hence
for any $\pi$, at a level at which $\pi$ has a nonzero fixed vector.
Each number is the multiplicity on the corresponding automorphic orbit
sum at $\xi$, so it is independent of the lifts and of the choice of
the orbit representative.
\end{proof}

The discrete spectrum of $G(F)\Xi\backslash G(\A)$ without a fixed
central character is the sum of these identities over the central
characters $\omega$ trivial on $\Xi$.
\space
\space
\space

\appendix
\appendixheadings
\bookmarksetup{startatroot}
\part*{Appendices}
\setcounter{section}{3}
\section{The central comparisons}\label{iid:main}

This appendix proves Proposition~\ref{iib:appD} from the compact and
geometric comparisons of \S\ref{iia:exc} and the local results of
Part~II; the Main Theorem is not used. A compact
extension, a pullback and multiplication by a character play different
roles there. Section~\ref{iid:compact} compares the excursion operators
under these three operations on functions, before any projection to
the discrete spectrum, and deduces part~(i) of the proposition
(Lemma~\ref{iid:saturation} and Corollary~\ref{iid:actual}). In particular we need a comparison for a
central quotient even if a given test on the quotient has several
lifts of its Satake weights. Section~\ref{iid:shapiro} treats
restriction of scalars. The remaining sections concern the arithmetic
side: \S\ref{iid:rigid} realizes the calibration of
\S\ref{iib:calibration} on the local arithmetic kernels,
\S\ref{iid:covariance} computes the multiplier action on the whole
arithmetic kernel (part~(ii), Proposition~\ref{iid:full}),
\S\ref{iid:finite} proves part~(iii) (Proposition~\ref{iid:tails}),
and \S\ref{iid:family} constructs one pure enlargement for a whole
family (Proposition~\ref{iid:enlarge}), used for the mixed families
of \S\ref{iib:bounds} and Appendix~M. Throughout we use the same
coefficient field and square root as in \S\ref{iia:exc}.

\subsection{Extension, pullback and twisting}\label{iid:compact}

We fix notation for the two exact sequences relating the z-extension
$M$, a graph and a group $G_i$, and compare the excursion operators
under extension from the fiber over $1$, pullback along a central
quotient and multiplication by a torus character.

Fix $i$ and keep the notation of \S\ref{iib:graph}. In this appendix
write $M_A=M\times A_i$, $H=H_i$, $G=G_i$ and $Z=Z_i$ (so $H$ is the
graph, not a dual group), and $d(m,a)=\bar m\, d_i(a)^{-1}$. The two
sequences to consider are
\[
  1\longrightarrow H\xrightarrow{j} M_A\xrightarrow{d}D_0\longrightarrow1,
 \qquad
  1\longrightarrow Z\longrightarrow H\xrightarrow{p}G\longrightarrow1 .
\]
In the first sequence $D_0$ is induced, and $d$ is onto on rational and
adelic points on the charts in question. In the second $Z$ is central
and induced. We also use the second sequence alone, for instance in
\S\ref{iib:partner}. For a homomorphism $u$ of groups, $u^\vee$ denotes
the corresponding map of dual groups, with the components included.
For a group $G'$ write $S_{G'}(f)$ for the excursion operator
\eqref{iia:closed} on $G'$, suppressing the common tuple of Weil
elements $\mathbf w$.

\begin{proposition}[Compact comparison]\label{iid:operators}
We use compatible central lattices as in \S\ref{iib:graph}. At
sufficiently fine compatible levels let $e$ extend a compact function
from the fiber over $1$, constant on the level cosets there and zero
elsewhere. Let $p_!$ integrate over the central fibers with the
quotient measures. Then
\begin{align}
 S_{M_A}(f\circ j^\vee)e&=e S_H(f),\label{iid:inc}\\
 S_H(g)p^*&=p^* S_G(g\circ p^\vee),&
 p_! S_H(g)^t&=S_G(g\circ p^\vee)^t p_! .\label{iid:push}
\end{align}
Here the arguments of a coefficient are mapped separately. If $\chi$
is a $\Xi$-invariant character of the framed quotient torus with
cocycle $z$, let $A_\chi$ be multiplication by its pullback. Then
\begin{equation}\label{iid:twist}
 S_{M_A}(g) A_\chi=A_\chi S_{M_A}(g_z),\qquad
 g_z((l_i))=g((d^\vee(z(w_i))l_i)).
\end{equation}
In this formula $d^\vee$ on the central coordinate means its map on
identity components. The same assertion holds for a torus quotient
without the conditions that the kernel be induced and the map onto.
All identities use the whole rational sum over the forms.
\end{proposition}

\begin{proof}
We give the details on levels and supports, since both affect the
transpose.

\paragraph{Models and central lattices.}
Off finitely many places use exact smooth sequences, omitting also the
ramification of a common splitting cover. At an omitted place choose
integral Lie lattices giving an exact sequence; for example take a
sufficiently small multiple of the middle lattice, its intersection
with the kernel and its image in the quotient. The two quotient maps
are smooth even when $B\to D_0$ is inseparable. In a connected smooth
affine starting model let $I$ be the ideal of the identity, and take
parameters $x_j$ diagonalizing the new lattice, with elementary
divisors $\varpi^{a_j}$, $a_j\ge0$. We use the subalgebra of the generic
coordinate algebra generated by the original algebra and
\[
              \varpi^{-n} I,\qquad \varpi^{-n-a_j}x_j .
\]
For $n>\max a_j$ the special fiber is a vector group. Indeed the
first dilatation puts the special fiber in the identity chart, where
the base change of the \'etale coordinates by $x_j=\varpi^{n+a_j}y_j$
is smooth and flat, and nonlinear terms in the group laws disappear
modulo $\varpi$. For a map respecting the lattices, the pullbacks of
finitely many generators, after subtracting the linear parts, belong to
$\varpi^{-c}I^2$ for a fixed $c$. Thus $2n-c>n+\max a_j$ suffices for
the map to extend, with special fiber the map of lattices. The fiber
criterion gives smooth surjections, and the maps of the models of the
kernels are isomorphisms by the \'etale criterion and the two fibers.
Integral surjectivity follows by Lang's theorem and smooth lifting.

These are levels in the usual sense. In the jets of order
$n+\max a_j$ the extra conditions cut out a connected vector subgroup
of the kernel of reduction to order $n$. Giving the new bundle amounts
to reducing the jet frames to this subgroup, by lifting frames on the
disc and testing the indicated divisibilities on the transition
functions. In the Frobenius diagram the fixed reductions are the
corresponding finite level quotient, by Lang's theorem. Thus we may
equally use principal levels and the averaging retract. The
construction is cofinal, and the same argument with inclusions of
lattices gives common refinements for finitely many maps.

We use a free central lattice $\Xi_H$ whose image is $\Xi_G$ and whose
kernel $\Xi_Z$ spans the degrees of the kernel. This is possible since
the inverse image of the center is central, and the extension by $Z$
is onto on adelic points by Hilbert's Theorem~90. For $M_A$ adjoin
central lifts of independent multiples of the image degrees, using an
isogeny inverse up to multiplication on $B\to D_0$. Thus $\Xi_{M_A}$
meets the fiber over $1$ in $\Xi_H$. Common refinements of
arbitrary central lattices are formed as at the end of the proof of
Proposition~\ref{iib:torus}, at a level common to the maps of each
finite diagram. For a product this
allows separate central lattices. For a character or a finite list of
translations choose the levels and the multiples of the central
lattices first, so that the specified operations descend.

\paragraph{The fiber over $1$.}
A leg inflated along $j^\vee$ has zero $D_0$-modification on each
absolute summand. This holds on the entire reduced support, including
the lower strata, since all lower positions differ by coroots, and a
modification at the unit of the torus Grassmannian extends uniquely.
Thus the initial framed $D_0$-bundle with its Frobenius and frame is
transported unchanged through the chain, and its class in the framed
torus quotient is locally constant. We select the open and closed
inverse image of the \emph{identity} framed class modulo the central
lattice of the image, normalizing the degree of its representative by
independent generators of that lattice. Degree zero alone would not suffice: for $D_0=\mathbb G_m$ a
nontrivial element of $\operatorname{Pic}^0(X)(\F_q)$ has no
trivialization, and even a trivial bundle can carry inequivalent
frames. On the
selected part a framed trivialization exists by the choice of class.
Take a level fine enough to kill $D_0(F)\cap K_{D_0}$; two framed
trivializations differ by an element of this group, so the
trivialization is unique. Its inverse image at each step is an
$H$-bundle, and extension of the structure group gives the inverse
construction. This is an equivalence of diagrams, including their
automorphisms. At the empty modification it gives the fiber on
the entire sum in \eqref{iia:mass}. For example the $A_i$-torsor need
not be rationally trivial; its push to $D_0$ has the specified
trivialization in this construction.

On the corresponding components of the affine Grassmannians the root
subgroups and all differences of positions are identical. In
particular the Satake identifications on the open cells extend to the
intersection complexes. Equivalently, on each bound the map is proper
with singleton geometric fibers over the corresponding bound, by the
root coordinates on the Iwahori cells, hence a universal
homeomorphism. The weight functors use the same root coordinates, with
the same pinning and shifts. This identifies the tensor structures by
convolution and fusion, with the identity on the unit. The argument
works after numbering the components, and then descends by the pinned
action. The bounds on the two diagrams are cofinal on the selected
component, since quasi-compact substacks on either side correspond. The
identification respects rotation, specialization and the unit arrows.
Extension by zero from the open and closed component proves
\eqref{iid:inc}, also on the dual coefficients.

\paragraph{The central quotient.}
For a leg of $H$ of highest position $\mu$ use $p\mu$ for $G$. The
restriction of the absolutely irreducible dual coefficient is
irreducible, since the derived action is unchanged. The two Schubert
bounds correspond as above: a position below $p\mu$ lifts uniquely
below $\mu$ by the same sum of simple coroots, with dominance tested by
the same roots. Keep distinct summands over the same image separate. In
a convolution the starting components specify the total component on
$H$, and within it the lifting is unique. In particular, if a unit
arrow is used on $H$, its total component is zero and the only lift of
the unit there is zero. Extra trivial summands after restriction of a
representation require no choice of projection; we use the images of
the given two unit arrows. The comparison of roots and weights
therefore identifies the pullback of the relative Satake coefficient
with the coefficient on $H$, including its evaluation maps.

It suffices to pull back functions at the two unit ends. Write $u$ for
the map of bounded shtuka diagrams. Pair a compact class for $G$ with a
compact class for $H$ for the dual representation twisted by the
pinned Chevalley involution of \eqref{iia:transpose}, by
\[
      (a,b)_u=\operatorname{Tr}_{H}
                \bigl(\operatorname{ev}(u^*a\otimes b)\bigr).
\]
More precisely, use the exterior product over the base of the legs,
pull it back along the graph of $u$ into the product of the two
diagrams, and apply the relative evaluation and trace \emph{on $H$} of
\cite[(5.1)--(5.2)]{iiaLi}. The proper map in this pairing is the
graph, not the extension of the structure group $u$ itself, and the
construction never applies pullback to a compact direct image along
$u$. Indeed on open bounds of finite type the graph is the base change
of the shtuka diagonal for $G$, which is proper. For the valuative
check let $\varphi$ be an isomorphism of shtukas on the generic fiber
of a trait, written in local frames of a faithful matrix
representation, and let $\operatorname{ord}$ be the valuation at the
generic point of the vertical divisor. The Frobenius equation writes
$\varphi$ as its Frobenius pullback multiplied on the left by one
modification matrix and on the right by the inverse of the other, and
both matrices are units at that generic point.
Since the trait lies on the base of the legs, Frobenius pullback
multiplies $\operatorname{ord}$ by $q$. Hence the least valuation of
the entries of $\varphi$ equals $q$ times itself, so it is zero and
$\varphi$ has no pole there; the same holds for $\varphi^{-1}$. The
argument can be made on an \'etale
trivialization with the two induced Frobenius frames. Normality of the
relative curve over a discrete valuation ring and affineness of the
isomorphism scheme now extend the maps across codimension two, and all
relations hold by density. A translate by the central lattice is fixed
by the difference of degrees, so the check survives the quotient by
the central lattice. Enlarge the open bound for $G$ to contain the
image of the bound for $H$. Extension by zero and proper base change on
the graph give the same pairing in the limit.

This pairing is over the base, hence respects specialization and
geometric paths. To check a rotation, rotate both factors of the
exterior product. Extension of the structure group commutes with the
partial Frobenius. After passing to perfections the rotations are
isomorphisms on the successive diagrams, and the graph goes to the
rotated graph. Thus the restriction square on \'etale sheaves is the
same base change as for the diagonal. Evaluation and trace on $H$ are
invariant by \cite[Lemmas 5.2.1--5.2.2 and Proposition
5.2.3]{iiaLi}, with the same dimension normalization on each bound.
This proves invariance under simultaneous transport. We use the
specialization and the independent Weil actions on the legs of
\S\ref{iia:exc} on the compact colimits to move a word in these actions
to the other entry as its inverse. At collision, evaluation against a unit arrow is
evaluation against its transpose on the other side, by the comparison
of coefficients just proved. Consequently for compact unit tests $a,b$
we obtain
\[
 [p^* S_G(g\circ p^\vee)a,b]_H
    =[p^*a,S_H(g)^t b]_H
    =[S_H(g)p^*a,b]_H .
\]
This derivation uses the mass of the source of the graph throughout,
and it avoids a properness requirement on $u$.

Here $p^*$ at the unit has compact support modulo the central
lattices. On each form the fiber, before dividing by the level, is a
torsor under $Z(F)\backslash Z(\A)/\Xi_Z$, where $\Xi_Z$ is the kernel
lattice. Surjectivity on the inner forms follows from Hilbert's
Theorem~90, and the bijection on the locally trivial forms from
Hilbert's Theorem~90 and injectivity of localization on $H^2(F,Z)$.
Indeed lift a rational representative of the form, then its adelic
frames. If two adelic lifts agree modulo the rational group and the
central lattice of $G$, lift those two translations first. What
remains is central and unique modulo $Z(F)\Xi_Z$, by independence of
the degrees. At level use $p(K_H)=K_G$. The compact fiber then has a
finite quotient. With the masses of \eqref{iia:mass}, quotient Haar
measures give
\begin{equation}\label{iid:mass}
 p_!b(x)=\mu_x^{-1}\sum_{p(y)=x}\mu_y b(y),
 \qquad [p^*a,b]_H=[a,p_!b]_G .
\end{equation}
The second identity says that $p_!$ is the adjoint of $p^*$ for the
masses on the graph. It follows by integrating the indicator of each
level class, whose mass is the level volume divided by the order of its
stabilizer, and so it includes the rational automorphisms acting on the
fiber.
Transposition now gives \eqref{iid:push}. Replacing the tuple by its
inverse and the function by its dagger gives the complementary
identity without transposes, since the pinned operations commute with
$p^\vee$.

\paragraph{Twists.}
On $M_A\times D_0$ use the \emph{automorphism} $u(l,t)=(l,d(l)t)$. This
avoids restricting a nonzero torus modification to the component of
degree zero. On the framed sum the second coordinate is the contracted
product with the image of the first framed torsor. Thus its pullback
takes $a\boxtimes\chi$ to $A_\chi a\boxtimes\chi$, even for a character
nontrivial only on the forms. On compatible levels and central
lattices, transport of the entire diagram by this isomorphism gives
\[
 S_{M_A\times D_0}(g)u^*=u^* S_{M_A\times D_0}(g\circ u^\vee)
\]
for a test on the first factor. One may transport the levels and
central lattices along $u$ first and then take common refinements. On
a fixed component $u^\vee$ sends $(h,t)$ to $(h\,d^\vee(t),t)$ in
coordinates on the identity components. Excursion operators of a
product factor on separated coefficients, by the relative K\"unneth
formula on the common base of the legs, including the unit arrows and
the two partial rotations at a moving leg. Such tests span on the given
components, by independent invariance. Applying
Proposition~\ref{iib:torus} in the second factor evaluates its entries
at $z$. Canceling $\chi$ gives \eqref{iid:twist}. The calculation is
valid also when the restriction of $\chi$ to adelic points is trivial.
\end{proof}

\begin{lemma}[Descent of the excursion operators]\label{iid:saturation}
Let the central kernel $Z$ be induced. Every excursion operator of $G$
is the restriction along $p^\vee$ of an excursion operator of $H$,
whose function may have additional arguments. Two tuples in the
components of ${}^LG$ in use that are conjugate under $\widehat H$ are
conjugate under $\widehat G$.
\end{lemma}
\begin{proof}
The point is that the $\widehat H$-saturation of the product of the
components of ${}^LG$ is closed, so that an invariant function on it
extends.

\emph{Step 1: the saturation.} We adjoin arguments whose images
generate the finite diagram group $\Delta$; the original function does
not depend on them. Let $\gamma_i$, $i\in I$, be the components of
${}^LH$ in use, and let $Y_0$ be the product of the corresponding
components of ${}^LG$. Under the projection to $\widehat Z^I$ the
$\widehat H$-saturation of $Y_0$ is the full inverse image of the image
of
\[
        \widehat Z\longrightarrow\widehat Z^I,\qquad
        t\longmapsto(t\,\gamma_i(t)^{-1})_{i\in I},
\]
since conjugation by the inverse of a lift of $t$ returns such a tuple
to $Y_0$. This image is a subtorus, so the saturation is closed.

\emph{Step 2: conjugacy.} The argument applies to any tuple. For the
second assertion we apply it to the original tuple, without the
arguments adjoined in Step~1, so that $I$ and $Y_0$ now refer to its
entries, and we let $\Delta_I\subset\Delta$ be the subgroup generated
by their components $\gamma_i$. An element of $\widehat H$ conjugating
the tuple to another tuple in $Y_0$ maps to $\widehat Z^{\Delta_I}$, by
the formula of Step~1. This fixed torus is
connected, because a permutation basis for the induced torus remains a
permutation basis on restriction to every subgroup of $\Delta$. The
map from the connected center of $\widehat H$ onto $\widehat Z$ is
surjective, and averaging rational cocharacters over $\Delta_I$ shows
that it remains surjective from the identity component of the
$\Delta_I$-fixed points onto $\widehat Z^{\Delta_I}$. Removing a
$\Delta_I$-fixed central lift of the image of the conjugator therefore
leaves a conjugator in $\widehat G$. This proves the second assertion.

\emph{Step 3: extension.} By Step 2 the extension of an invariant
function on $Y_0$ by conjugation is well defined on the saturation. It
is regular by smooth descent: lift a point of the displayed subtorus to
$t$, and then $t$ to $\widehat H$. Since invariants of reductive groups
are exact on coordinate rings in characteristic zero, it extends to an
invariant function on the product of the components of ${}^LH$. With
the projections to the components of \S\ref{iia:exc} and the extra
arguments of Step 1, its excursion operator restricts to the given one.
\end{proof}

\begin{corollary}[Restriction on the automorphic side]\label{iid:actual}
Let $V_{\rm aut}=\cD_{M,\sigma_\alpha}^{\sm}$ be the aligned generalized
eigenspace on the prescribed form. On the full rational sum,
\[
      p_i^*\cD_{G_i,\sigma_{\psi_i}}^{\sm}
       \simeq (V_{\rm aut}^{X_i}\boxtimes\lambda_i^0)|_{H_i(\A)} .
\]
The same holds for the cuspidal spectra, and the assertion includes the
case in which the generalized eigenspaces are zero. In particular the
identity \eqref{iib:graphformula} on the automorphic side uses no
comparison of multiplicities.
\end{corollary}
\begin{proof}
\emph{Step 1: transposes and generalized eigenspaces.} Apply
\eqref{iid:inc} to the dagger and the inverse tuple. Then
$S_{M_A}(f\circ j^\vee)^t e=e S_H(f)^t$. The adjoint of $e$ for the
masses is restriction times $\operatorname{vol}(K_{D_0})$, since
$K_{M_A}$ maps onto $K_{D_0}$ and the base level has trivial rational
stabilizer; this volume cancels on transposing back. At compatible
levels extension and restriction are bounded operators, by
disintegration and the fixed nonzero volume of the base coset. By
Lemma~\ref{iia:projection} the excursion operators on both sides are
bounded at these levels as well. Hence the identities on compactly
supported functions extend by density, and by Step~1 of
Lemma~\ref{iib:neutral} the two operators preserve the discrete parts.
In particular restriction carries a generalized eigenspace to the
generalized eigenspace of the projected
Langlands parameter, since it intertwines each power of the
corresponding maximal ideals. Only the decomposition into generalized
eigenspaces of Proposition~\ref{iia:primary} is used here.

\emph{Step 2: the quotient $p$.} By \eqref{iid:push} and
\eqref{iid:mass}, pullback divided by the square root of the fiber
volume is a unitary map onto the $Z(\A)$-invariants, at compatible
central lattices. It identifies the discrete parts, since $p$ is onto
on adelic points. The radicals correspond, so it identifies the
cuspidal parts too. On the generalized eigenspace with Langlands
parameter $p^\vee\sigma_{\psi_i}$ the whole central kernel acts
trivially. Indeed, on each irreducible constituent the character of
$Z(\A)$ is trivial at almost every place by the unramified central
Satake comparison, since the projected $\widehat Z$-cocycle is trivial;
it is trivial on $Z(F)$; and weak approximation on the inducing fields
makes it trivial on the remaining finite product. Thus the whole
generalized eigenspace lies in the image. Intertwining gives one
inclusion of generalized eigenspaces, and Lemma~\ref{iid:saturation},
applied to all the excursion operators of $G$, gives the reverse
inclusion.

\emph{Step 3: the extension $j$.} The generalized eigenspace of $M_A$
at the chosen lift is $V_{\rm aut}\boxtimes\lambda_i^0$. The separated
compact operations factor as in the proof of \eqref{iid:twist}, and
the framed torus summand is a single character line by
Proposition~\ref{iib:torus}. At separate central lattices we decompose
the compact torus quotient by its characters; the discrete part of
each summand is precisely the discrete part for $M$. The prescribed
central lattices are recovered by a finite central projection.

\emph{Step 4: the other lifts.} Every other lift occurring on $M_A$
differs, after alignment, by a cocycle through the dual kernel
$\widehat D_0$. Its class is finite: its restriction through $B\to D_0$
is a ratio of finite central characters in the $\Xi$-invariant
normalization, and some multiple of the identity of $D_0$ factors
through that isogeny. As in the last paragraph of the proof of Lemma~\ref{iib:lift}, a coboundary
correction then gives a cocycle with finite image. By framed
reciprocity and \eqref{iid:twist} these changes are multiplications by
the corresponding characters. A twist preserving the chosen lift must
preserve $\alpha$ and act trivially on the framed $A_i$-character, hence
lie in $Y\cap\ker d_i^*=X_i$ by \eqref{iib:defect}. This uses the full
torus class, even if its restriction to adelic points is trivial.
Lemma~\ref{iib:neutral} therefore gives the asserted isomorphism. Its
extension and Fourier argument proves surjectivity without first
knowing that the chosen lift occurs. The argument applies to the full discrete
space, so no restriction on the cuspidal support is made. Normalized
averages return to any prescribed level.
\end{proof}

\subsection{Restriction of scalars}\label{iid:shapiro}

The reduction works one inducing field at a time. We show that Weil
restriction identifies the excursion operators and the discrete spectra
on the two sides, with Langlands parameters related by evaluation on
the distinguished factor.

\begin{proposition}[Shapiro's lemma for one tuple]\label{iid:induce}
Let $E/F$ be finite separable, $G'/E$ connected reductive, and
$L'=\Res_{E/F}G'$. On the common space of functions the two algebras of
compact excursion operators have equal images, with Langlands
parameters related by evaluation on the distinguished factor over $E$.
The same is true on the discrete space. Products give tensor products
of the selected discrete modules, with separate central lattices.
\end{proposition}
\begin{proof}
\emph{Step 1: parameters.} Rational bundles with adelic frames
correspond under Weil restriction, including their automorphisms. Use
the same Haar measures and elements of the central lattices. The degree
map changes by the degree of the constant field under the norm. Let
$\Delta_0\subset\Delta$ be the subgroup of a common finite splitting
group fixing $E$. We use representatives $s_a$ in the Weil group of the
components $a\in\Delta/\Delta_0$, with $s_0=1$. The arrow from $a$ to
$w a$ has, in the induced Langlands parameter, the coordinate
$r(s_{wa}^{-1}w s_a)$ for the Langlands parameter $r$ over $E$.
Conversely, use the arrows of $s_a$ to fix the frames. The cocycle law
gives this formula, including the diagram action, and the remaining
frame is the common frame at zero. This also identifies the
centralizers and the commuting Arthur groups. Reductivity can be tested
on a subgroup of finite index killing the components, since the
unipotent radical of the connected closure projects trivially into each
reductive image.

\emph{Step 2: the induced tests.} We verify the assertion on operators
before taking characters. Pull a representation for $G'$ indexed by
the legs $I$ to the subgroup over $\Delta_0^I$ by evaluation on factor
zero, and induce to the whole group. Put the two diagonal tensors on
the summand indexed by zero at every leg, and extend the covector by
zero. We use invariants under the identity component with projections to
components as in \S\ref{iia:exc}. For arguments $w_i\in W_E$ the
resulting operator is the one for $G'$. To see this, remove the branch
locus and pull back the base of the legs to the choices of one lift at
each leg. By \cite[\S\S1.6--1.7 and 5.1]{iidPlectic} the bundle with
level and each modification correspond to those over the inverse image
divisor. In the indicated summand, at each step only the chosen lift
can carry a nonunit modification, and at all other lifts the
modification extends uniquely. The summand is fixed by its index, so
this holds also at the points where the modification at the chosen
lift is the unit. This identifies the successive diagrams and their Satake
coefficients, first on distinct legs by the root coordinates and then
by proper convolution at fusion. The chosen copies remain distinct even
for equal weights, and the two unit arrows use the same lift at
collision. Principal levels pulled up from $F$ are cofinal at ramified
places. Thus the comparison passes to the compact limit on cofinal
bounds.

\emph{Step 3: the constant field.} For clarity, first perform this
calculation over the full field of constants of $E$. The remaining
constant extension, of degree $c$, has geometric components numbered
so that pullback $\Phi$ by the $q$-Frobenius of the base carries data
from $j$ to $j+1$. With all modifications on component zero, the
others give $B_j=\Phi^j B_0$ up to the specified isomorphisms,
$0<j<c$. The chain on zero therefore ends at $\Phi^c B_0$. This
equivalence respects frames and central lattices. For a moving leg with
modification $h$, rotate $c$ times. The intermediate modifications
$\Phi^j h$ pass the stationary legs by disjointness. Exactly
$h,\Phi h,\ldots,\Phi^{c-1}h$ change the initial bundles, and one reads
$\Phi^c h$ at the end on zero. The intermediate permutations cancel in
inverse pairs with identical parity, and $(q^{-a/2})^c=(q^c)^{-a/2}$
on a cell of dimension $a$. This gives the required single returning
rotation. Geometric paths and specialization respect the chosen lift,
by base change. This proves the assertion on operators for the induced
test.

\emph{Step 4: the converse.} For a tuple $g_j$ on prescribed
components $w_j$, adjoin variables $t_a$ on the components of $s_a$,
with $t_0=1$, and form
\[
        z_{j,a}=\operatorname{pr}_0(t_{w_j a}^{-1}g_j t_a).
\]
The coordinates of these entries on the identity component are those of
the original tuple after changing frames by the inverse of the arrows
of $t_a$ from zero. Indeed an arrow $v:a\to a'$ becomes
$u_{a'}^{-1}v\,\delta(u_a)$, with $u_a$ the part of that frame arrow in
the identity component and $\delta$ the diagram action of the return.
Every invariant on the original tuple is therefore an invariant on the
$z_{j,a}$, by simply reading those coordinates back on the specified
components. Simultaneous conjugation at zero gives a change of all the
frames. This is a regular identity, so substitution of words in
\eqref{iia:closed} realizes the original operation, by the preceding
calculation at the returning words in $W_E$.

\emph{Step 5: the discrete space and products.} Apply
Lemma~\ref{iia:projection} on the common Hilbert space. For a product,
in addition to the compact K\"unneth calculation, the discrete part is
the tensor product of the discrete parts. Indeed an irreducible
admissible summand is an exterior tensor product, by the calculation of
fixed vectors at product levels. Slicing its embedding against vectors
of the second Hilbert space puts every first slice in the first
discrete part, and conversely for the second factor. The reverse
inclusion follows by tensoring embeddings. The projections on the
separate factors now give the assertion.
\end{proof}
\space
\subsection{The calibration on local arithmetic kernels}\label{iid:rigid}

We use Proposition~\ref{pi:kernel-maps-result1} on the local
arithmetic kernels of basic inner forms,
Theorem~\ref{pi:simultaneous-result1} on the single space of actions,
and \S\S\ref{pi:branching}, \ref{pi:spherical} on restriction and
spherical lines. We spell out how the local comparison is used with
the global calibration. An equality of branching numbers alone would
leave a choice of operator on every repeated summand.

As in \S\ref{iib:calibration}, the characters below are taken in the
convention of the joint fibers, that is, before dualization; in the
positive convention of Part~II (the convention of the enhancements)
they are inverted. In particular a torus pairing in the convention of
the joint fibers is the inverse of the positive pairing.

Take the \emph{whole} group $S_{\tau_0}$ of \eqref{iib:defect} in
choosing the enlargement $\cP$ of Lemma~\ref{iib:norm}. Write
$T'=Z(\cP)$, $Q=\cP/U$, and $j_*:Z_*\hookrightarrow\widehat Q$ for the
central inclusion on dual groups. Thus $T'/C=Q$ and
$\widehat Q/j_*(Z_*)=\widehat{T'}$. Choose the pure lift $b_{\cP}$ of
the identified adjoint inner twist. Let $c_v$ be the auxiliary central
characters of $Z_*$, with product one, of \S\ref{iib:calibration}, and
let $a_v$ be the central character of the pure lift on $\widehat
Q^{\Gamma_v}$.

\begin{lemma}[Rigid representatives]\label{iid:torsors}
There are local rigid inner twists $x_v$ of $U$, with the specified
adjoint identifications, whose joint fibers have central characters
$c_v$. On the rigid gerbe one has
\[
           b_{\cP,v}=y_v\,(x_v)_{\cP},
\]
where the $T'$-torsor $y_v$ has band in $C$. Its character $\ell_v$ on
the components of
$B_v=(\widehat Q\to\widehat{T'})^{-1}(\widehat{T'}^{\Gamma_v})$
restricts to $a_v$ and $c_v$ on the two subgroups above.
\end{lemma}
\begin{proof}
The subgroups $\widehat Q^{\Gamma_v}$ and $j_*(Z_*)$ generate a
subgroup of $B_v$ on which the prescribed characters agree on the
intersection. This follows by pushing the pure object to the adjoint
group and using \cite[Corollary 7.11]{iibDil} on the map of pairs. In
passing to components there is no further obstruction. Indeed
$B_v^\circ=(\widehat Q^{\Gamma_v})^\circ$, since the discrepancies take
values in a finite group, so the product character extends in the
finite abelian component group. Apply the same perfect pairing to
$[C\to T']$ to obtain $y_v$. It projects to the prescribed $Q$-torsor,
by functoriality for $[C\to T']\to[1\to Q]$. Trivialize the quotient
of $y_v^{-1} b_{\cP,v}$ by $U$. The reduction is $x_v$, with the
induced adjoint identification. This uses only the reduction of
torsors for a smooth quotient.

To check the character on the band, use $\cP/C=U_{\rm ad}\times Q$. A
central pair $(z,t)$ on its dual projects to $j_*(z)t$. When this is
fixed, the central character of the joint fiber of the reduction,
pushed to $\cP$, is
\begin{equation}\label{iid:raw}
       a_v(j_*(z)t)\ell_v(t)^{-1}
                  =\ell_v(j_*(z))=c_v(z).
\end{equation}
In particular test $(z,j_*(z)^{-1})$. The torus correction sees the
second coordinate even when that coordinate is not fixed. At a place
outside $P$ at which the form is quasi-split and unramified and
$c_v=1$, take the torsor of lifts of the given adjoint identification
to the pure lift and to the quasi-split reduction. These choices are
integral and trivial at almost all places. The pairing here is for
finite subgroup schemes, including the part of order a power of the
characteristic of the field.
\end{proof}

For $s\in S_{\tau_0}$ use a lift $a\in H_*$ and $t\in\widehat Q$ as in
\S\ref{iib:calibration}. Denote by $R^0(s)$ the product of the
\emph{positive} operators at $a$ on the common $U$-objects. This
product is independent of the lift, since $\prod c_v=1$. Set
\begin{equation}\label{iid:R}
       R(s)=\left(\prod_v\ell_v(t)\right)^{-1} R^0(s).
\end{equation}
This is an action, by the calculation of $\Theta$ following
Lemma~\ref{iib:norm}. In particular the inverse in \eqref{iid:R} acts
on the global arithmetic kernel; on the tensor product of the joint
fibers the factor is $\Theta$.

\begin{lemma}[Evaluation on the pure lift]\label{iid:pure}
On restriction to $U(\A)$, $R$ is the action of the representatives
$i_*(a)t$, in the centralizer of the Langlands parameter, on the
arithmetic kernel of the pure lift to $\cP$, where $i_*$ is the map
from the simply connected cover of the dual group. It is compatible
with restriction to every $S_{X_i}$ before selection.
\end{lemma}
\begin{proof}
\emph{The group $\cP$.} We use first the pushes of $x_v$ along all the
maps from $U$. Theorem~\ref{pi:simultaneous-result1} identifies the
spaces before selection with the same $U(F_v)$-space, and the action at
a covered symmetry with the action at its projection to the cover for
$U$. For $\cP$ the covered pair is $(a,t)$. Changing its rigid inner
twist by $y_v$ multiplies the action on the joint fibers by $\ell_v(t)$,
by the rule for central torsors in \S\ref{pi:joint-rigid-section}.
This rule applies on the entire centralizer of the semisimple
parameter, hence also after
taking the filtered intermediate extension, its symbol and the
restriction at $z_v$. The tangent determinant is unchanged. Dualizing
gives \eqref{iid:R}.

\emph{The other groups.} For any other group in the diagram a
representative above $s$ in the centralizer projects to the same
adjoint element. On the push of $x_v$ its covered action is the action
at the same $a$, up to the scalar of the central choice of lift. More
explicitly, use the cover obtained by dividing the group itself (not
its dual) by the image of $C$. The map to that cover from the simply
connected cover of the derived dual group is accompanied by the
abelian coordinate. Projection to the dual of $U/C$ reads the derived
coordinate $a$, and the pushed central character is pulled back from
this coordinate; the extra central coordinate has no action on the
push. Consequently on common lifts we obtain $R^0$ restricted to the
indicated subgroup. The correction of \S\ref{iib:calibration}
restricts from the same $\cP$, since it was chosen for all $s$ at once.
If a band must be increased, pull the comparison back to that band.

\emph{Changes of lift.} A further change of the identified lifts
multiplies the tensor product of the joint fibers and its extending
character by the same character on the common cover, by \eqref{iib:E}.
For pure differences retain both coordinates of the representative on
the changed inner twist. A change of the global central representative
contributes the product of the pure characters there, which is one by
balance. This proves the claimed compatibility.
\end{proof}

\subsection{The multiplier action on the arithmetic kernel}\label{iid:covariance}

One can calculate the direction of the multiplier by using two
homomorphisms of groups with the same restriction. This avoids
inferring a scalar from conjugation on the set of irreducible
constituents.

\begin{proposition}[The multiplier action]\label{iid:full}
On the global arithmetic kernel $\cK_\alpha$ before selection,
restricted to $U(\A)$, the operators \eqref{iid:R} satisfy
\begin{equation}\label{iid:commute}
    R(s)\cK_\alpha(m)R(s)^{-1}
                         =b(s)(\bar m)^{-1}\cK_\alpha(m).
\end{equation}
On the graph, the pullback of the arithmetic kernel on $G_i$ is
$(\cK_\alpha\boxtimes\lambda_i^0)|_{H_i(\A)}$, with the action of
$S_{X_i}$ given by these same operators.
\end{proposition}
\begin{proof}
\emph{Step 1: a group containing $M$ and $\cP$.} Form
\[
 M'=(M\times T')/\{(z,z^{-1}):z\in C\},\qquad
 \widehat M'=\widehat M\times_{\widehat U}\widehat{\cP}.
\]
It contains $M$ and $\cP$, agreeing on $U$, and $M'/U=D_0\times Q$. The
identity for the dual group follows by projecting to $\widehat M$ and
identifying the kernel $\widehat Q$. We use the paired aligned parameter
and the pure push from $\cP$; the difference from the push of $x_v$ is
central. On the local space for $M'$, restriction to $M$ thus gives the
smooth action on the original identified inner form, by rigid
branching and central translation, and restriction to $\cP$ gives the
pure comparison of Lemma~\ref{iid:pure}. We detail the assertion
concerning these two actions.

\emph{Step 2: the conjugation at one place.} At one place write
$d:M'\to D_0$ for the first quotient coordinate. Choose $g$ on the dual
of $M'$ with coordinates a lift of $s$ in $\widehat M$ and the lift in
$\widehat{\cP}$, in the centralizer, just used. For the parameter
$\Psi$ on $M'$ one has
\[
              g\Psi g^{-1}=(d^\vee\eta)\Psi ,
 \qquad [\eta]=b(s)_v^{-1}.
\]
This sign is the definition in \eqref{iib:defect}. All triples and the
extra logarithm are transported in this equality. On the local
arithmetic kernel of the pure inner twist on its basic form, transport
of the parameter gives a smooth intertwiner to the arithmetic kernel of
the transported parameter. We use the graph $u:j\mapsto(j,d(j))$ and the
coefficient $(\Psi,\eta)$ to identify that arithmetic kernel with the
original space carrying the smooth action twisted by $\eta\circ d$. The
resulting endomorphism $T$ of the underlying space satisfies
\[
                 T\Pi(j)T^{-1}=\eta(d(j))\Pi(j).
\]
Its restriction in the comparison with $\cP$ is exactly the positive
action of the second coordinate of $g$. Indeed the composites of
$\cP\to M'$ with $u$ and with $j\mapsto(j,1)$ coincide. By composition
of the maps \eqref{pi:kernel-maps-1} between arithmetic kernels on
basic inner forms, with the same torus line in the two composites, the
identification of the twist becomes the identity there. Naturality in
the frame of the parameter leaves the loop on $\cP$, which acts by the
retained positive action. This is the use of
Proposition~\ref{pi:kernel-maps-result1} and
Theorem~\ref{pi:simultaneous-result1} for the local arithmetic kernel.
The pure inner twist on $M'$ really is a push from $\cP$, so both torus
components in this comparison are trivial.

\emph{Step 3: comparison with $M$.} To compare with $M$ in the same
coordinates, change the pushed $x_v$ on $M'$ by the central push of
$y_v$. We use \eqref{pi:simultaneous-5} and \eqref{pi:simultaneous-6} on
the same reference space. For the push of $x_v$ the two restrictions
give the smooth $M$-operators and the covered $\cP$-operators, by
\eqref{pi:simultaneous-1}. In passing to the basic push from $\cP$ the
first operators do not change, and the second are multiplied by the
character of the torus adjustment, by the torus change at the end of
\S\ref{pi:simultaneous-s4}. On this latter basic pair the
\hyperref[pi:simultaneous-beta]{graph comparison} in
\S\ref{pi:simultaneous-s2} identifies the restriction map with
\eqref{pi:kernel-maps-1} up to one scalar on the whole arithmetic
kernel, which cancels in conjugation. Thus the conjugation above uses
the very same $M$-operators. Its sign also agrees with
\eqref{pi:transport-3}, since the connecting cocycle $g^{-1}{}^{\Psi(w)}g$
represents the inverse of $\eta$. For the restriction to $\cP$ this is
precisely the scalar in \eqref{iid:R}. Thus the calculation on the
basic inner twist computes the conjugation on the required space.
Equivalently one can use the local arithmetic kernel of $M'$ on the
basic form as the reference for this single diagram, and transport the
rigid lifts by these central torsors. Restrict to $M$ and multiply over
the places to get \eqref{iid:commute}.

\emph{Step 4: the graph.} For the graph use the two maps from $H_i$ to
$M\times A_i$ and to $G_i$, with the aligned parameters of
Lemma~\ref{iib:lift}. Apply branching on the common space of
Theorem~\ref{pi:simultaneous-result1} to the pushes from $U$, and then
Lemma~\ref{iid:pure}. The torus acts by the character $\lambda_i^0$ and
has trivial auxiliary inner twist. For $s\in S_{X_i}$ the factor $b(s)$
pulls back trivially on $A_i$, so the operator commutes with the graph
action. In particular, at one place, for an irreducible representation
$\varrho$ of the graph the multiplicity in this restriction is the space
\begin{equation}\label{iid:branch}
 \bigoplus_{\pi}
 \Hom_{H_i(F_v)}\bigl(\varrho,(\pi\boxtimes\lambda_{i,v}^0)|_{H_i(F_v)}\bigr)
                       \otimes E_{\pi,\alpha_v}^{\vee}.
\end{equation}
We use the operator on the entire sum: a symmetry can move the index $\pi$
and can act on its space of intertwiners. Formula \eqref{iid:branch}
with the induced action is a consequence of evaluation on the whole
arithmetic kernel, so it involves no convention of multiplicity one.
\end{proof}

\subsection{Restricted products and finite multiplicities}\label{iid:finite}

We complete the proof of parts~(ii) and~(iii) of
Proposition~\ref{iib:appD}:
the spherical lines at almost all places, semisimple restriction with
finite multiplicities, and compatibility with products and restriction
of scalars.

\begin{proposition}[Branching and spherical lines]\label{iid:tails}
Parts (ii) and~(iii) of Proposition~\ref{iib:appD} hold, including for
the graphs in \S\ref{iib:bounds}.
\end{proposition}
\begin{proof}
\emph{Step 1: spherical lines and restricted products.} At almost all
places all the data are unramified, with quasi-split inner forms. The
spherical lines for $M$ and $U$ are both single lines in the
respective local arithmetic kernels, by \S\ref{pi:spherical}. The
former is contained in the latter under restriction, hence they
coincide. The same reasoning applies to $H_i$ and $G_i$, since all maps
preserve the integral subgroups. The $U$-line is fixed under the
covered operators and the torus correction is trivial, so we choose the
same generator there. A finite pure change or a different exceptional
rigid lift is included among the places of $P$. This proves the
assertions at almost all places used in taking the tensor product in
Proposition~\ref{iid:full}. Locally, smooth restriction is semisimple
of finite length, by the argument of \S\ref{pi:central-branching-s1}.
On a restricted product, decompose at a finite set of places containing
$P$ and enlarge it. Off that set the prescribed vector selects a single
spherical constituent with one copy. Thus one obtains an algebraic
direct sum of restricted irreducible representations by taking the
union, with the full finite tensor product of multiplicity spaces at
the exceptional places. For the entire arithmetic sum, finite
multiplicities follow at once from restriction to the global arithmetic
kernel of $U$, which is finite at every level.

\emph{Step 2: an independent argument on the automorphic side.} Take
the graph with $A_i=1$ and $H_i=G_i=U$, so that $X_i=Y$. By
Corollary~\ref{iid:actual} its automorphic space is $V_{\rm aut}^Y$ on
restriction. Evaluation on the finite subgroup $Y$ maps $M(\A)$ onto
$Y^\vee$, since $M(\A)\to D_0(\A)$ is onto and the induced torus $D_0$
has a single rational form. For each $\gamma\in Y^\vee$ choose
$m_\gamma\in M(\A)$ evaluating by $\gamma^{-1}$. Right translation by
$m_\gamma$ takes the invariants onto the $\gamma$-eigenspace, and
finite Fourier decomposition gives
\[
        V_{\rm aut}|_{U(\A)}
        \simeq\bigoplus_{\gamma\in Y^\vee}
                {}^{m_\gamma}\cD_{U,\sigma_{\tau_0}}^{\sm}.
\]
Every summand is semisimple and finite at every level, by
Proposition~\ref{iia:point}. For any other graph use the subspace
$V_{\rm aut}^{X_i}$ and tensor by its torus character. In particular
one has a bound for the \emph{sum} of all the multiplicities
restricting to a given irreducible representation of the smaller
group, without a uniform bound on the levels of its possible lifts.
For an individual restricted tensor product on $M$ one can see the
assertion on spherical lines directly. At a good place it is a
subquotient of an unramified principal series, whose restriction is
induction on the same flag with a one-dimensional hyperspecial space.
Exactness of compact invariants and the original spherical line give
precisely that line on $U$.

\emph{Step 3: intermediate subgroups.} For completeness, passage from
$U(\A)$ to an intermediate subgroup as in
Lemma~\ref{iib:neutralaction} preserves the required semisimplicity.
On an orbit of irreducible representations of $U(\A)$ take one
isotypic component and remove implementing operators for its
stabilizer. The remaining space is finite-dimensional. Conjugations on
its endomorphism space commute, and each has finite order, since a
common power is central times an element of $U(\A)$: indeed a
multiple of the identity of $D_0$ factors through the central isogeny
$B\to D_0$. Projecting a retraction onto the common fixed space gives an
equivariant retraction. Transport the splitting around the orbit and
sum. The same proof works on a graph with the extra scalar torus.
Multiplicities are finite, by testing one irreducible representation
of the smaller group, and Schur endomorphisms are scalar by the same
finite-dimensional calculation.

\emph{Step 4: restriction of scalars.} For restriction of scalars
decompose at $v$ by the orbits of the decomposition group on the
components. For $w\mid v$ the map on returning words of
Proposition~\ref{iid:induce} is the one in
Proposition~\ref{pi:shapiro}. By that proposition evaluation on the
distinguished component identifies the whole local arithmetic kernel on
corresponding basic inner twists, with both actions, the commuting
logarithm and the maps of the induced diagrams. We use the same Whittaker
character on the common unipotent group, and the lines of
Lemma~\ref{pi:based} on linear factors.

\emph{Step 5: rigid comparisons and products.} For a rigid comparison
one may first use the induced pure enlargement of
Lemma~\ref{iib:norm}, taking the product over the inducing fields. On
pure inner twists the central characters agree, by the identification
of coinvariants for induced lattices, which sums the coordinates after
transport back to the distinguished one. Evaluation on the fixed dual
center is therefore the product of the local evaluations. Restrict its
action by Lemma~\ref{iid:pure} and transport to the requested rigid
coordinates. For Arthur's
character $\epsilon_\psi$, the adjoint system is induced, and finite pushforward commutes with the
direct image from the open curve. If the constants increase by degree
$d$, Frobenius permutes $d$ geometric components cyclically.
Restriction to one component identifies the fixed kernel with the
kernel of $1-\Fr^d$ there, the inverse map filling in the successive
Frobenius translates, and this identification intertwines the action of
the centralizer. Proposition~\ref{iia:character} then gives the
required determinant over the original constants. The additional
central directions have Arthur weight zero. Products use the same
argument without permutations of components, with the order of
\eqref{iib:order} before parity is forgotten. Together with
Proposition~\ref{iid:induce} this proves the result.
\end{proof}

This completes the proof of Proposition~\ref{iib:appD}.
Proposition~\ref{iib:graphprop} uses the resulting restrictions
separately on $V_{\rm aut}$ and $V_{\rm ar}$.

\subsection{One pure enlargement for a family}\label{iid:family}

A finite family of tests may involve several inner forms. We construct
one central enlargement on which all the changes of form in the family
are pure, without changing the group $S_X$, so that the pure case of
Appendix~M applies to the whole family.

\begin{proposition}[Keeping the same centralizer]\label{iid:enlarge}
Let $N$ have simply connected derived group $U$ and torus center, with
a fixed list of aligned parameters over $\tau_0$ and reduced
centralizer group $S_X$. Take finitely many identified adjoint inner
forms. There are a single group $N^+$ containing $N$ with torus
quotient and a single lift of the list, on which the indicated changes
are pure. Restriction identifies the group $S_{N^+}$ of the lifted list
with $S_X$. On each form
\begin{align}
 \cD_{N^+,\sigma^+}^{\sm}|_{N(\A)}
        &\simeq\cD_{N,\sigma}^{\sm},\label{iid:back}\\
 \cK_{N^+}|_{N(\A)}
        &\simeq\cK_N
                         \qquad\text{with the $S_X$-action}.
                         \label{iid:backg}
\end{align}
Here $N^+$ carries the pure normalization and $N$ the calibration of
\S\ref{iib:calibration}. In particular these assertions apply to $M$,
$M_X$ and the group $N$ in the proof of Proposition~\ref{iib:lower}.
\end{proposition}
\begin{proof}
\emph{Step 1: one enlargement.} Choose $\cP$ simultaneously in
Lemma~\ref{iib:norm}. To do this take a product of the finite
presentations there, mapping to $C$ by multiplication. Lift each
obstruction on its own block with zero on the others, and impose the
finite list of discrepancies on every block. The map on the dual finite
center is the tuple of the block maps. Thus all discrepancies die, and
each adjoint inner twist has a pure lift to this same $\cP$.

\emph{Step 2: the group $N^+$ and its centralizer.} Take
$N^+=(N\times T')/C$ with the inverse graph as above. The inclusion of
$\cP$ supplies the pure inner twists. Pair the given list with an
aligned lift to $\cP$ in
\[
             \widehat{N^+}=\widehat N
                         \times_{\widehat U}\widehat{\cP}.
\]
This gives a pure list whose abelian projection is finite on the
preimage of the identity component. The centralizers are the
corresponding fiber products. Every representative on $N$ in the
centralizer has a mate on $\cP$ with the same image in $\widehat U$, by
the choice of discrepancies. The kernel after projection to the
adjoint image consists exactly of fixed central elements. This proves
the assertion on $S_X$ and ellipticity. The adjoint line is unchanged.
The pure action on $N^+$ is already calibrated: on a pair in the
centralizer it restricts to its second member on $\cP$, by
\eqref{pi:kernel-maps-1} for the pure push. Lemma~\ref{iid:pure} gives
precisely \eqref{iid:R} on the common $U$-space.

\emph{Step 3: the two restrictions.} To compare also the smooth
$N$-actions, and to restrict a \emph{single} automorphic generalized
eigenspace, use for $N'=N,N^+$ the graph $H_{N'}=N'\times_{U_{\rm
ad}}M$, with kernel $B$ over $N'$, and $A_{N'}=H_{N'}/U$, where $U$
embeds diagonally. This is the graph of \S\ref{iib:graph}: the second
projection and the quotient identify it with $M\times_{D_0}A_{N'}$ by
the identity on the kernel $U$ and the quotient $A_{N'}$. The two
graphs are related by inclusion, over the identity of $M$. We use the same
$\alpha$ in both and pull the aligning character for $A_{N^+}$ back to
$A_N$. The aligned lift restricts to the prescribed list, and the two
subgroups of $Y$ coincide by the calculation of the centralizers. By
Proposition~\ref{iid:full} both pullbacks of arithmetic kernels,
restricted to $H_N(\A)$, now have the same $M$-operators, the same
torus character and the very same $R|_{S_X}$. By
\eqref{iib:graphformula} both automorphic pullbacks there use $V_{\rm
aut}^X$ with that character. Descend each equality by the surjection
$H_N(\A)\to N(\A)$. This proves \eqref{iid:back} and \eqref{iid:backg},
including the action on the spaces of restriction.
\end{proof}
\space
\clearpage
\setcounter{section}{12}
\section{Measurements with coefficients}\label{iim:main}

This appendix proves the comparison of Proposition~\ref{iib:appM},
the measurement of the automorphic
multiplicities by compact tests at finitely many places, with
coefficients. We work on cohomology in all degrees. A coefficient is
used here in two ways: it can be left on a leg of a compact integral,
or it can occur in an arrow between the local tests. To let the second
kind act on the first one needs a comparison in the presence of a
modification at the input. After the comparison, the local matrix
theorem is applied to the \emph{cohomology} of morphisms; taking a
derived point fiber instead would change that theorem.
Section~\ref{iim:frame} evaluates the excursion operators on the
coefficient, \S\ref{iim:degrees} proves the vanishing in nonzero
degrees, \S\ref{iim:ordered} inserts the arrows on compact integrals,
and \S\ref{iim:action} assembles the comparison
(Theorem~\ref{iim:comparison}).

In this appendix $P$ denotes a projective test, so we write $\Sigma$
for the finite set $P$ of places fixed in \S\ref{iib:tests}.

For the local matrices we use Theorem~\ref{pi:matrices} and
Proposition~\ref{pi:joint-matrices-result1}, specifically
\eqref{pi:joint-matrices-1} with composition and
\eqref{pi:joint-matrices-6} for the degree-zero maps without
coefficients on one basic class. Theorem~\ref{pi:matrices} applies
directly to a finite family of basic ends, and
Theorem~\ref{pi:rigidmatrices} is its version in rigid coordinates;
tensor products over the places of $\Sigma$ are taken in the ordered
convention of \eqref{pi:local-product-4}. Theorem~\ref{pi:compact} is applied only to
the indicated basic projective objects and finite-dimensional
representations.

The geometric arguments use the compact operations of
\S\ref{iia:exc}, the stationary calculations of \S\ref{iia:open} and
the comparison on cohomology of \S\ref{iia:geometric}.
Propositions~\ref{iim:spread} and~\ref{iim:geoinput} realize the moving
correspondence on cohomology. Proposition~\ref{iim:insert} evaluates
the arrow on a compact integral with the old modifications retained, as
used in \S\ref{iim:action}. We compare the operations across
ends related by global pure changes of form, and
Proposition~\ref{iid:enlarge} transfers the numerical conclusion to the
other specified finite families.

\subsection{The coefficient and the two frames}\label{iim:frame}

Let $H=\widehat G$ and, as in \eqref{iia:elliptic},
$D_\psi=Z_H(\tau,\phi)$, $Z_g=Z(H)^\Delta$ and $S_\psi=D_\psi/Z_g$.
Start with a pure elliptic Arthur parameter $\psi$ in the $\Xi$-invariant
normalization of \S\ref{iib:product}, and a finite family of test
objects at the places of $\Sigma$. We use a common good open set, common
paths from the local points and the indicated stationary lifts of the
components. For now take a quasi-split group and finitely many pure
changes of it. At a place of $\Sigma$ write $u_a P$ for the extension
by zero of a projective test object at the basic inner twist of the
change $a$. A product of such objects will always be taken at one
global end. Initially use deep compact inductions, with the fixed
hyperspecial level outside $\Sigma$. Take compatible central lattices
and all forms on each end.

For a test object $P$ at that end form
\[
  \mathcal M(P)=\bigoplus_{j\in\Z}\ \bigoplus_{V\in{\rm Irr}(H)}
                      H^j_V(P)\otimes V^\vee
\]
as in \S\ref{iia:entries}. The retained copy of $V$ in the
integration is on a geometric component. Induction and projection
are understood for a pinned group. For example, tensoring this sum by
$W$ and taking $H$-invariants recovers the slot with coefficient $W$,
by evaluation. We use the Hecke eigensystem $s$ given by the proposed
Langlands parameter $\sigma$, completing at a disjoint split place $o$
as in \S\ref{iia:open}. Select the good characters and the character
$\nu=[\sigma]$ of the excursion algebra on the finite slots; we allow a
zero summand. Invert the raising condition on the anchor, fix the frame
of the Langlands parameter and fix the raising vector $e_*$. Denote the
resulting graded $D_\psi$-space by $\mathscr P(P)$. These operations
are the construction from finite sets of starts of \S\ref{iia:entries}
and Proposition~\ref{iia:matrix}, with unions over the starts. The
degree on the fiber is the original degree plus the weight of the
cocharacter $m$ on the coefficient, equivalently $j-w$ in the
convention of \eqref{iia:B}. The grading of the rectangular arrows will
use the \emph{original} signs of the complexes.

\begin{proposition}[Evaluation at the Langlands parameter]\label{iim:strict}
Every stationary word on this coefficient evaluates exactly at
$\sigma$. At a place of $\Sigma$ the local coordinates, in the order of
\S\ref{iia:pair}, are
\[
                (\eta,N,s_v,e_*,z_0),
\]
where $s_v$ is the semisimple Frobenius in the local frame. Both
assertions hold on every isotypic component, also in the presence of
finitely many previously given coefficient representations $V$.
\end{proposition}
\begin{proof}
\emph{Step 1: a finite ring of entries.} A finite set of entries in a
tensor product of previously given slots lies, after fusion,
in finitely many isotypic summands of the regular coefficient
tensored by fixed finite representations. Include their finite
$H$-spans in the starting set \emph{before} generating by the
commuting matrices and by \eqref{iia:cup}. The faithful matrix
span is finite over $S_o$ on these starts by the finite covariant
argument of \S\ref{iia:entries}; this is where boundedness on compact
inputs with coefficient representations is used. Multiplication of
excursion operators is the multiplication there.

\emph{Step 2: the two frames.} The argument of
Proposition~\ref{iia:matrix} with weight projectors and frames applies
to this very ring, modulo each power and then on its separated finite
covariants before opening. If the selected open set is empty there is
nothing to prove. Otherwise in the two frames it gives
\[
     b(w)=\sigma(w)\exp((\deg w)X_0),\qquad
     X_0\in\bigl(\Lie D_\psi\cap\Lie H_{\rm der}\bigr)\otimes R
\]
over the framed ring of entries $R$. By \eqref{iia:elliptic} this
vector space is zero. This argument kills the entries themselves on
nonreduced coefficients, including a nontrivial isotypic component for
$D_\psi$. Restriction along the fixed paths gives the first three
coordinates and the last one, by \eqref{iia:matrixlocal}; in
particular the extra nilpotent $z_0$ need not vanish. The raising
coordinate is the determinant insertion used in the definition of the
open set, and on a stationary step it is the same one, by the
comparison of the line of the two lattices in \S\ref{iia:geometric}.

\emph{Step 3: previously given entries.} The construction is natural
in the starts. More explicitly,
testing with a further representation $U$ retains
$\bigoplus_V H^j_{V\otimes U}(P)\otimes V^\vee$.
By evaluation this is $\mathcal M^j(P)\otimes U$ as an
$H$-module. A moving matrix on a separate slot acts on the first
factor by the tensor identity before contraction, and so does the even
line class, by \eqref{iia:cup}. This also works for a whole list $U$,
followed by any intertwiner. Thus the same two restrictions to frames
work on every previously given entry. Taking the union proves the
assertion.
\end{proof}

\subsection{Vanishing in other degrees}\label{iim:degrees}

The following strengthening of the scalar calculation is needed
because a matrix unit may have a nonzero shift; in particular one
cannot discard all but degree zero before composing the arrows. The
proof extends the argument of \S\ref{iia:flagrelations}: degree zero
is Theorem~\ref{iia:scalariso}, negative degrees vanish on the
raising open set, and positive degrees are removed by division on one
long list of places, using a uniform calculation on the boundary.

\begin{lemma}[Invariant degrees]\label{iim:vanishing}
For each of the above ends and each test object $P$ at a level,
\begin{equation}\label{iim:empty}
    \mathscr P(P)^{D_\psi,n}=
    \begin{cases}
       \Hom(P,\cD_\sigma^{\sm})& n=0,\\
       0& n\ne0 .
    \end{cases}
\end{equation}
Here $n$ is the degree, the Hom is taken at the places of $\Sigma$,
with the indicated level outside $\Sigma$, and the map in degree zero
is induced on compact functions by the orthogonal projection $P_s$
onto the joint eigenspace $Z_s$ of Proposition~\ref{iia:point}.
\end{lemma}
\begin{proof}
\emph{Step 1: degree zero, and negative degrees.} In degree zero we
apply Theorem~\ref{iia:scalariso} on each end, to the Hecke eigensystem
of the Langlands parameter given in advance. Its conditions (defect
zero, finite image of the abelian projection) follow from the given
pure elliptic Arthur parameter, by Proposition~\ref{iia:criterion} and
the $\Xi$-invariant normalization. We project to the specified character of
the excursion algebra on both sides. This gives zero for an absent
character, even if a different character has the same Frobenius
classes at the good places. At this stage we use finite-level
projective tests. Each is a summand of a finite sum of compact
inductions: choose finitely many generators fixed by open compact
subgroups, map the corresponding compact inductions onto the test, and
split by projectivity. Naturality for the level maps therefore gives
the assertion in degree zero on these tests, at the given Arthur
homomorphism. The passage to completed Hecke algebras is made on the
spaces of maps, in Step~4 of the proof of
Theorem~\ref{iim:comparison}. For the other degrees we extend the
argument of
\S\ref{iia:flagrelations}. For $m=0$ the open set is the whole space,
and the invariants of the empty modification already have just the
asserted degree, including for tori. Otherwise keep an anchor $0$ and
use fresh split places $i$ as in that section.

Write $B_i=\mathcal O_{Y_{t_i}}$, $q_i:Q_i\to B_i$ for the
fiber arrow of the sum of the bad flag units, and $\mathcal F_I$
for Lemma~\ref{iia:represent} on a list $I$ containing the anchor.
Work in the sectors of even weight on which $Z(H)$ acts trivially, as
in Lemma~\ref{iia:represent}. The invariant computation
on the raising open is the one for the spherical source on this
chart. Indeed the regular slots on these tests are
$(k[H_{\rm ad}^I]\otimes\mathcal M(P)^{Z(H)})^{H_{\rm ad}}$
before imposing the split frames. The raising coordinate descends
through $Z(H)$, so localization in it commutes with those invariants.
The discriminant and its character line have even weight.
Thus the invariant localization sees just the indicated sector.
On the full component of the excursion character the successive frame
torsors give exactly the $D_\psi$-invariants on the fiber, with the
corrected degree. This uses descent of equivariant modules on an orbit,
which is exact. In particular a negative degree vanishes by
Lemma~\ref{iia:represent}, affine localization and exact invariants.

\emph{Step 2: positive degrees; enlarging the list.} For positive
degrees we shall work with \emph{one} sufficiently long list. Only the following maps on cohomology are needed
between lists. We use $G_i=K_{t_i}/Z(H)$ for the effective frame
groups of Lemma~\ref{iia:represent} and put $J=I-\{0\}$. Then
\begin{equation}\label{iim:unit}
 H^a\mathcal F_{\{0\}}\ \longrightarrow\
       \big(H^a\mathcal F_I\big)^{\prod_{i\in J}G_i}
\end{equation}
is split injective over the anchor, also after anchor localization.
Here and below we use the affine modules, keeping the split
selections of \S\ref{iia:flagrelations} and leaving the full
projection to the excursion character to the end. On the regular coefficient
displayed above insert the constants in the new factors and
project back onto their trivial types. Equivalently on passing
to a slice, take invariants for the new centralizers and descend
the new frames. This recovers the original calculation because
the additional invariant bases act through the already selected
finite algebra over $S_o$ and the specified components lift uniquely
there, as in the proof of \eqref{iia:rows}. The trivial types
have weight zero. This proves \eqref{iim:unit} in every degree.

\paragraph{A common affine scheme.}
We use the polynomial charts
$Y_i=\{(z_i,y_i)\in\mathfrak k_i\times E_{t_i}:
[z_i,y_i]=0\}$ of Lemma~\ref{iia:koszul}. In this argument
we push $\mathcal F_I$ down to their product by restriction
of scalars. Compute maps from the polynomial spherical and flag
objects there by adjunction. Their extension is the given one,
by flat extension of the invariant base and the finite
\v Cech calculation on the flags. In particular
Lemma~\ref{iia:represent} still applies.

We must allow for a formal change of the raising coordinate.
Choose finitely many polynomial equivariant matrices
$U_{ij}(z_i)$ generating the matrix covariants of $E_{t_i}$
over $k[\mathfrak k_i]^{G_i}$, by reductive finite generation.
Put $U_i=\sum_j\lambda_{ij}U_{ij}$ with independent scalar
variables and invert its determinant. Each such matrix commutes
with $z_i$ by differentiated equivariance, and preserves the
raising open on $\ker z_i$. Indeed for semisimple $z_i$ it
preserves the dense centralizer orbit if the open is nonempty,
and contraction of the nilpotent part gives the general case,
as at the end of Lemma~\ref{iia:positive}. That lemma's
$T_{z_i}^{-1}$ occurs by substitution of completed invariant
scalars, since taking covariants commutes with the flat extension.

Let $p_I:X_I\to\prod Y_i$ be the affine scheme with one
$e\in\mathfrak a$, independent frames $g_i\in A=H_{\rm ad}$,
the preceding variables $(z_i,\lambda_{ij})$ and equations
\[
  \xi_i=\Ad(g_i)e\in E_{t_i},\qquad
  [z_i,\xi_i]=0,\qquad y_i=U_i\xi_i .
\]
Fixed nonzero factor scalings may be absorbed here since they
preserve nilpotent orbits. Set-theoretically $e\in\overline{\mathcal O}$
and every open tests $e\in\mathcal O$, by \eqref{iia:disc}.

As an underlying module over the product, $H^a\mathcal F_I$
is a retract of a pushforward from $X_I$. To see this keep
$k[A^I]\otimes\mathcal M(P)^{Z(H)}$ before the projection to
invariants of the diagonal $A$. In the local frames the split returns are the
conjugates of $b_{\rm ad}(\Fr_{x_i})$ and the determinant
insertions are exactly the $\xi_i$, as commuting operations
with the other representations present. Pull the returns to their
slices, changing the $g_i$ by the slice frames. The transverse
determinant is invertible, so \eqref{iia:cup} gives both
incidence equations, including $[z_i,\xi_i]=0$ by logarithm.
Substitute the coefficients of $T_{z_i}^{-1}$ above. These
operations are defined on each finite set of starts of
\S\ref{iia:entries} with its generated submodule. The scalar
summands, frame pullbacks and substitutions there are functorial
under enlargement, so their union is an $X_I$-module. The diagonal
Reynolds projection is linear for the local coordinates. So are the even-sector and degree-$a$ projections,
since $y_i$ has sheared degree zero. This gives the asserted
retract by testing free representations in Lemma~\ref{iia:represent}.

\paragraph{A uniform boundary calculation.}
For a boundary orbit $\Omega$, the stratum
$X_\Omega=X_I\times_{\mathfrak a}\Omega$ is smooth. Indeed
$E_{t_i}\cap\Omega$ is the fixed locus on $\Omega$ of the
diagonalizable closure of $q_{x_i}^{-1}\Ad(t_i)$, smooth
with tangent $[\mathfrak k_i,\xi_i]$ by exactness on the
orbit tangent sequence. The allowed $z_i$ thus form a vector
bundle locally on this locus. Adjoin the free frame and the
open matrix parameters. The resulting smooth scheme for one
index maps smoothly to $\Omega$ by $g_i^{-1}\cdot\xi_i$,
since the frame alone supplies all the tangent directions.
Take products over $\Omega$. This argument precedes all
invariant specializations.

On $X_\Omega$ the derived pullback of each $q_i$ is zero.
The disjoint union of the classical bad incidences surjects
properly onto $X_\Omega$ by \S\ref{iia:flagrelations}. Derived base
change followed by restriction to this classical union carries
the incidence units to its unit. The latter splits. On each
smooth component resolve the closure of a closed point of the
generic fiber in characteristic zero, obtaining a proper
generically finite $f:W\to X_\Omega$ with smooth source. Pullback
of top forms and duality trace give
\[
 Rf_*\mathcal O_W\longrightarrow
 Rf_*(\omega_W\otimes f^*\omega_{X_\Omega}^{-1})\longrightarrow\mathcal O_{X_\Omega} .
\]
On the unit this is the generic degree, as seen on the dense \'etale
open set; divide by it. This proves the splitting without an assumption
of Tor independence.

\paragraph{Killing the boundary by blocks of places.}
We now show that for every perfect complex supported over the boundary
there is a finite block of fresh places whose fiber arrow kills it. For a finite set $J$
of indices write $q_J=\boxtimes_{i\in J}q_i$, and take all tensor
products and pullbacks of complexes in the derived sense. For every
perfect complex $K$ on $X_I$ supported over the boundary there is a
finite set $J$ of fresh indices such that
\begin{equation}\label{iim:block}
             1_K\otimes q_J:K\otimes Q_J\longrightarrow K
                    \quad\text{is zero on }X_{I\cup J}.
\end{equation}
Once zero, this map remains zero after adjoining further indices. We
give the details, because the $Q_i$ need not be perfect and the list
of places must be chosen before the classes with coefficients are
analyzed.

We induct on the number of orbits in a closed union $\mathcal Z$ of
boundary orbits supporting $K$ under the map to $\mathfrak a$; for the
empty union there is nothing to prove. Let $\mathcal Z'$ be the union
obtained by deleting the maximal orbits of $\mathcal Z$. Some power of
the ideal of $\mathcal Z$, say the $l$-th, annihilates the identity of
$K$. Indeed each of finitely many generators of this ideal acts
nilpotently on the identity, by
localization of the endomorphisms of a perfect complex on the affine
scheme $X_I$, and if their exponents are $l_i$ one can take
$l=1+\sum_i(l_i-1)$. Hence the $l$-th power of the ideal kills the
cohomology of every pullback of $K$. Likewise the Tor amplitude of $K$ is an interval of a
fixed number $r$ of degrees, also after every pullback.

Take a set $J'$ of $lr$ fresh indices. On the complement of the
preimage of $\mathcal Z'$ in $X_{I\cup J'}$, the cohomological
truncations followed by the filtration of each cohomology sheaf by the
powers of this ideal give a filtration of $K$ with at most $lr$ successive
quotients. Each quotient comes from the scheme-theoretic inverse image
of the disjoint maximal orbits of $\mathcal Z$, so by the stratum
calculation and the projection formula its tensor product with any
single $q_i$ is the zero morphism. One index of $J'$ for each quotient
then kills $K$ there, by the following remark on triangles. If in a
triangle $K_1\to K_2\to K_3$ a block $J_3$ kills $K_3$ and a block
$J_1$ kills $K_1$, then $1\otimes q_{J_3}:K_2\otimes Q_{J_3}\to K_2$
factors through $K_1$, and precomposing with $q_{J_1}$ gives zero by
naturality. Thus $1_K\otimes q_{J'}$ vanishes on the complement of the
preimage of $\mathcal Z'$.

Consequently, on $X_{I\cup J'}$ the map $1_K\otimes q_{J'}$ factors
through the local cohomology of $K$ along the preimage of $\mathcal
Z'$. This local cohomology is the filtered colimit of the dual Koszul
complexes on the powers of finitely many generators of the ideal of
that preimage, tensored with $K$; these are perfect complexes
supported over $\mathcal Z'$, with a common lower bound. The source
$K\otimes Q_{J'}$ is bounded above and pseudo-coherent, since each flag
term is a proper coherent direct image and pullback preserves
pseudo-coherence. We resolve it on the affine scheme by a bounded-above
complex of finite free modules; only finitely many of its terms enter
the maps and homotopies into targets with that lower bound. The
factorization therefore passes through one finite stage $K'$, a perfect
complex supported over $\mathcal Z'$. The induction hypothesis, applied
to $K'$ on the current list, gives a block $J''$ disjoint from $J'$
that kills $K'$, and naturality moves the action of $q_{J''}$ onto
$K'$. This proves \eqref{iim:block} with $J=J'\cup J''$.

\paragraph{Division on one list.}
Let $n>0$. By exactness of invariants, an invariant class on the
anchor open is represented by a numerator $L\to H^n\mathcal F_{\{0\}}$
and a denominator $d:L\to B_0$, a power of the defining equation with
its character twist. Put $C=\operatorname{cone}(d)$. Its pullback to
$X_{\{0\}}$ is perfect and supported over the boundary. Applying
\eqref{iim:block} to this one complex $n+1$ times, always starting
from the anchor alone and avoiding the finitely many indices chosen
before, we obtain disjoint blocks $J_1,\dots,J_{n+1}$ each of which
kills it. We work on the single list $I$ formed by the anchor and the
union $J$ of these blocks; every block still kills the pullback of $C$
there.

By \eqref{iim:unit} and projectivity of the equivariant free line, the
inserted numerator lifts to a map
\[
 L[-n]\boxtimes B_J\longrightarrow \tau_{\le n}\mathcal F_I .
\]
Its obstruction to extension across $d$ is the composite from
$C[-n-1]\boxtimes B_J$, and we kill this obstruction one degree at a
time, using one block for each degree. The projection of the
obstruction to $H^n\mathcal F_I[-n]$ vanishes after precomposition by
$q_{J_1}$. Indeed this cohomology module is a retract of a
pushforward from $X_I$, and under adjunction the precomposition is the
zero morphism $1_{p_I^*C}\otimes q_{J_1}$. It suffices to check this
after forgetting the group action, by exactness of invariants on the
finite interval of a resolution by finite equivariant free modules that
computes the map. The new obstruction therefore lifts to
$\tau_{\le n-1}\mathcal F_I$. Repeating this down to degree zero with
the blocks $J_2,\dots,J_{n+1}$, and tensoring the zero maps with the
$Q_i$ already inserted, we reach an obstruction that factors through
$\tau_{\le-1}\mathcal F_I$, which is zero by Lemma~\ref{iia:represent}.

We have thus extended the inserted numerator, precomposed with $q_J$,
to a map $B_0\boxtimes Q_J\to\mathcal F_I$ of degree $n$. All such maps
are zero. Indeed, after applying derived Hom into the target, each
triangle $Q_i\to B_i\to\text{(bad flags)}$ becomes a cone with the flag
term in degree $-1$, so by Lemma~\ref{iia:represent} a vertex of the
resulting cube with $c$ flag terms contributes only in degree $-c$,
whereas $n>0$. It follows that the inserted numerator vanishes on the
fresh opens, where the $q_i$ are isomorphisms. On $X_I$ these opens
coincide with the anchor open. Applying the retract on cohomology
therefore gives zero after localization at the anchor, and the split
injection \eqref{iim:unit} gives zero on the original list. Projecting
to the prescribed excursion character proves \eqref{iim:empty}.
\end{proof}
\space
\subsection{Ordered insertion on compact integrals}\label{iim:ordered}

We construct the geometric operation by which an arrow between local
tests acts on a compact integral with a modified input. The relative
arrow is realized on cohomology in Proposition~\ref{iim:spread}, the
geometric comparison on separated positions is
Proposition~\ref{iim:geoinput}, and the operation itself, including
an ordered collision, is Proposition~\ref{iim:insert}. The comparison
of excursion operators at a place, used for \eqref{iia:local}, would
be insufficient here. We keep the category of coefficients of
\S\ref{iia:source} and the conventions for geometric points and
realizations of \S\ref{iia:geometric}.
For a representation $V$ of the dual group (at the places of $\Sigma$,
possibly an ordered product), write $T_V$ for the corresponding Hecke
functor. A second representation is written $R$. We write $u_i$ for
extension from a basic end and $i_i^*$ for restriction to it. All
local products have a fixed order. The slots present before an
insertion are called \emph{old}, those created by it \emph{new}.

Take the exterior localization integral $A(W)$ on the
\emph{whole} product of the active local bundle stacks. This
is the target in \eqref{iia:function} before testing the active
variables, with additional representations $W$ at disjoint auxiliary
positions, compact levels elsewhere. At one geometric divisor
per place of $\Sigma$ the value with incoming representations $V$ is
\begin{equation}\label{iim:value}
       \Hom^j(u_i P,T_V A(W)).
\end{equation}
This is the compact integral with $V,W$ retained, by
\eqref{iia:pointfunctor} and \cite[\S\S5.9--5.11]{iiaLH}.
Initially keep the copies indexed by the degree separate. For a global
pure change of form we fix the same twisting torsor throughout the
chain. After shrinking the good open set we use its Frobenius
representative there and at the punctures, as in \cite[\S2.9]{iiaLH}.
The torsor equivalence of that proposition applies term by term to
modified chains. In a right torsor convention take isomorphisms from
the fixed torsor to the varying one with the induced Frobenius. The
copies of the fixed Frobenius cancel on an intervening isomorphism.
Thus the equivalence respects restriction and gluing, and takes the
tested basic end to the trivial end of the changed group.
On a completed graph a change of trivialization of the fixed
torsor acts by the same inner change on the two lattices.
Thus the relative determinant descends, as does the Satake
coefficient with its frame action. This gives \eqref{iim:value}
at each end. Of the proof of \cite[Proposition 6.12]{iiaLH} we use
only the first chain of equalities, which computes the geometric Hom;
the comparison made in the next chain of that proof is not needed. All
ends use the same unrestricted $A(W)$. The construction uses a global
twisting object for each end, with the specified local
identifications.

\paragraph{Coefficient identifications.}
We specify the extension of \S\ref{iia:geometric} to the
representations $V$ in this formula. We use the integral lattices,
the relative grading and the rational summands of
\S\ref{iia:finitecharts}, clearing denominators on a finite diagram
before reduction. On a
punctured splitting chart the one-graph comparison there uses
the parameter $x-\alpha$ at all jet orders. It respects proper
convolution, the torus weight functors by the same bounded
attractor diagrams, and the simple pinning vectors by the
fundamental class of the adjoint rank-one projective line
\cite[VI.6 and VI.11]{iiaFS}. We use the same half Tate line on
both sides. Thus the comparison of representations is the one
respecting
the pinned fiber functor, including on maps. On an ordered
stack take the exterior Satake sheaves with a frame of each successive
lattice on the full thickening, then descend. This construction
survives equality of graphs.

For permutations compare arrows on the \emph{proper composites}
over independent positions, before any partial diagonal.
On the distinct locus they coincide by factorization with
the same parity. The composites are relative flat perverse
Satake objects. Their total cohomology is locally constant
and faithful on maps by \cite[VI.7.10]{iiaFS}. The distinct
locus is dense on windows with strict margins, since the
independent coordinates can be varied in small discs avoiding
finitely many graph equalities. This proves equality and allows
pullback to any partial diagonal. On equal blocks use one-graph
convolution. These comparisons descend across the
punctured cover by acting on each graph lift and its representation by
the pinned transport. They compare permutations after
proper composition only. An intermediate basic condition will
always be kept on its specified ordered stack.

\paragraph{A map with one moving position.}
We apply Lemma~\ref{iim:compactsource} to the two moving ends of the
insertion. In the next proposition $D$ denotes a connected smooth
affinoid of the moving position, and the categories of coefficients
$\mathcal I_D$, $\mathcal M_D$ and the functor $\Upsilon_D$ are those
of that lemma. Here we take for $\mathcal C_D$ the small stable
idempotent-complete subcategory generated by the finite relative
algebraic pieces and the compact dualizable test objects in use,
together with their required tensor products, compact absolute factors
and restrictions. When the category is enlarged for a finite diagram,
the same rule is applied, and infinite diagrams are evaluated in
$\mathcal I_D$. A \emph{finite test} after extension of scalars is an
object of the finite stable idempotent-complete hull of the free
extensions of compact dualizable test objects.

\begin{proposition}[Realization of the relative arrow]
\label{iim:spread}
Let $E,F'\in\mathcal I_D$ have ind-lisse realized cohomology in the
degrees in use, and let $L_0$ be an object with extended coefficients
at the analytic point over which $D$ is defined. A morphism
\[
             (L_0)_D\otimes\Upsilon_D E
                             \longrightarrow\Upsilon_D F'
\]
induces, through its maps on geometric fibers, a morphism of
ind-local systems
\[
        H^d(L_0)_{\rm const}\otimes H^j(E)
                         \longrightarrow H^{d+j}(F').
\]
Here the cohomology at the point is the colimit extension of finite
realization. The assertion is local on $D$ and compatible with
restriction.
\end{proposition}

\begin{proof}
The idea is to test the morphism on finite tests at a point, spread
the tests over a neighborhood, and glue the resulting maps on images.

\emph{Step 1: generation and compactness at a point.} The affinoids
and closed neighborhoods used below have finite motivic cohomological
dimension; one may use a finite affinoid normalization over a disc and
the bounds of \cite[Corollary 4.18 and Lemma 5.3]{iiaBerk}. Their
units are compact, so dualizable objects are compact. At a geometric
analytic point the compact dualizable objects generate, by
\cite[Proposition 10.1]{iiaBerk}, and after the change of coefficients
their free extensions generate, by the free adjunction. Thus every
object at the point is a filtered colimit of objects of the finite hull
of these extensions. The finite relative algebraic pieces have compact
geometric fibers: the compactness argument of \cite[B.9]{iiaLH} works
also at the algebraically closed analytic residue fields in use. For a
generator $f_!\one$ we use perfection and excision, and then a smooth
projective alteration, finite \'etale of some degree $e$ over a dense
smooth locus; induction on the dimension treats the complements. The
multiple $e$ of the identity factors through the compact altered term
by the trace. Indeed, remove the boundary upstairs from the smooth
projective alteration by excision and use induction on its dimension.
The cone of multiplication by $e$ is compact, by the comparison of
finite torsion coefficients and the finiteness of geometric torsion
cohomology, after spreading the data and geometric base change; the
$p$-part of the degree is already invertible. In the quotient by
compact objects this multiple is therefore both zero and invertible,
which proves the claim. On such fibers the realization at the point
and finite realization agree on maps, by the comparison at every
finite precision followed by the balanced change of coefficients. No
generation by varieties over the original field of constants at a
transcendental residue field is used.
This comparison extends to all presentations. On the generators of
$\mathcal C_D$, geometric pullback of the finite realization agrees
with the realization of the geometric pullback: for the finite
relative algebraic pieces this is the comparison just proved, and for
the compact dualizable test objects it follows on each reduction by
duality and pullback. The comparison is natural in maps, by reduction
at every precision. It respects tensor products, finite cones and
summands, and it is balanced over the compact absolute motives, so it
holds on the free extensions of the generators. Both functors on
$\mathcal I_D$ preserve colimits: the realization of presentations by
construction, and the composite of $\Upsilon_D$, geometric pullback
and the realization at the point because each of these does. The free
extensions generate $\mathcal I_D$, by the module description in the
proof of Lemma~\ref{iim:compactsource}. Hence
\[
        H^j(E)_{\bar x}\simeq H^j\bigl((\Upsilon_D E)_{\bar x}\bigr)
\]
naturally for every $E\in\mathcal I_D$ and every geometric point
$\bar x$ of $D$, and likewise after the finite tests of Step~3 have
been adjoined. This is the comparison at the point used in Steps~4
and~5.

\emph{Step 2: continuity for a large target.} We use the two systems
of the proof of \cite[Proposition 10.3]{iiaBerk}. For the geometric
point these are the finite separable stages over the completed residue
field, whose limit is its completed algebraic closure. For a rank-one
point they are closed neighborhoods in the rank-one space; locally
these are closed rational neighborhoods cut out by weak norm
inequalities, with the point in their interior. After base change to an algebraically
closed complete nonarchimedean field and uniform completion, the
algebra of such a neighborhood is that field if the inequalities hold
and zero otherwise. Hence these systems are quasi-pro-\'etale in the
sense of \cite[Definition 4.3]{iiaBerk}, and the inclusions of the
closed subspaces are proper in the arc description; we shrink to
affinoid interiors only after descent, in Step~3. Let $f_t$ be the
transition maps from the stages to a fixed base and $f$ their limit.
For a compact source $P'$ at that base and an arbitrary target $N$
there,
\[
 \operatorname{Map}(f^*P',f^*N)
      \simeq\varinjlim_t
             \operatorname{Map}(f_t^*P',f_t^*N).
\]
Indeed, keeping the target $N$ on the base, adjunction and the
projection formula identify the left side with
$\operatorname{Map}(P',N\otimes f_*\one)$, and we conclude by
$f_*\one=\varinjlim_t f_{t,*}\one$ and the compactness of $P'$, as in
\cite[Corollary 10.2 and Lemmas 10.4--10.5]{iiaBerk}; Lemma~10.4 there
applies to these systems. For free extensions we use the
underlying module in this argument; finite cones and summands give the
same result on the finite hull.

\emph{Step 3: spreading tests.} Compact objects descend up to a summand
by the same continuity results; the duality maps and both identities
descend by the displayed comparison of mapping spaces, and idempotents
descend and split in the homotopy category. Consequently a finite
geometric test and its map to the fiber of a large object descend
first to a finite separable extension of the completed residue field.
We push the test forward along that finite \'etale map, using the trace
adjunction for the map to the target; the chosen geometric lift occurs
among the conjugates. We then spread the result over a closed
neighborhood and restrict to an affinoid neighborhood with the original
point in its interior. The target is always the original large object.
The finite tests have lisse cohomology, as shown after
Lemma~\ref{iim:compactsource}. In particular this applies to the
pullback of a finite test at the point, since a dualizable object at
the point stays dualizable under pullback and the unit on $D$ is
compact.

\emph{Step 4: the map on images.} Take a finite test $L'\to L_0$ at the
point and a spread finite test $P'\to\Upsilon_D E$. The pullback of
$L'$ is a finite test on $D$. Enlarge the small category to contain
these finitely many tests and their tensor products. By
Lemma~\ref{iim:compactsource} the arrow from $P'$ and the composite
\[
                 L'_D\otimes P'\longrightarrow
                                      \Upsilon_D F'
\]
lift to the category of presentations, and we realize these maps
there. On the K\"unneth summand $H^d(L')\otimes H^j(P')$ the second map
kills the kernel of the map to $H^d(L_0)\otimes H^j(E)$; this can be
checked on every geometric fiber, by the original large morphism and
the comparison at the point. It therefore descends to the image as a
map of ind-local systems. The same calculation of kernels applies to a
finite direct sum of such tests, since the maps to the large source and
their composites are summed before passing to cohomology. Thus it also
kills all relations between the images.

\emph{Step 5: gluing.} At a geometric lift, a basis of any finite lisse
part of the source is covered by finitely many such images, by compact
generation at the point. We spread the tests and their maps as in
Step~3. Containment in the sum of the images persists on the connected
neighborhood, by exactness and faithfulness of the fiber functor on
ind-local systems. On intersections the maps agree on their common
images, by the same fiberwise check. The interiors of the affinoids
cover the rank-one space and give an admissible covering. Gluing and
passing to the filtered union prove the assertion.
\end{proof}

\begin{proposition}[Geometric comparison for ordered insertion]
\label{iim:geoinput}
Keep the exterior $A(W)$ and the specified global pure changes. In a
moving chart where the old graphs are separated from the new one by an
unmodified annulus, impose the input basic condition on the
continuation across that annulus. The compact integral with the old
modifications and the integral with the new modification added admit
finite algebraic presentations, by bounds. Write $\mathcal E$ and
$\mathcal F$ for these presentations and $L$ for the local integral
with the two tested ends. Evaluation of the intermediate frame gives,
by compact base change, a map from the constant local factor tensored
with the old integral to the new integral. Its geometric maps induce
maps of ind-local systems
\[
      H^d(L)_{\rm const}\otimes H^j(\mathcal E)
                           \longrightarrow H^{d+j}(\mathcal F)
\]
in each moving coordinate. They agree with the separate evaluations at
the points on the relative tensor product of the factors at the places
of $\Sigma$.
\end{proposition}

\begin{proof}
We work first with compact inductions from deep principal subgroups.
The operations are additive and respect the permutation maps, so finite
sums, summands and averaging give the compact projective tests. We
separate the two modifications and construct the relative arrow, realize
it on cohomology by Proposition~\ref{iim:spread}, and compare it with
the separate evaluations at the points.

\paragraph{Separating two modifications.}
Work over a common completed algebraic closure of a Laurent
series field over the geometric constants. We use the comparison
squares of \cite[Theorem 3.10, \S\S4.4 and 5.11]{iiaLH} with the old
legs fixed, and
the local continuation of \S\ref{iia:geometric}. In a punctured
disc with parameter $x$ put $t=-\log|x|$, on all residue components.
Place the new graph at $a$ and keep the old graphs at depths
less than $l$, with $0<ql<r<t(a)$. On the interval $(l,r)$
continue the unmodified transition on $(ql,r)$ by Frobenius.
The intervals $q^n(l,r)$ cover the positive depths. On consecutive
overlaps glue by that transition and on longer overlaps by its
successive translates. This is a cocycle since all intermediate
intervals occur on each such overlap. We use this continuation
even where a translate of a modified graph enters an interval.
The continued Frobenius bundle is the intermediate local bundle.

Impose the input basic condition there and frame it. In the
coordinates untwisted by the input object the frame is a
trivialization. On the inner part $t>l$ keep the output level
and the modified arrow on $t>ql$, using the continuation outside.
For the exterior part $t<r$ use the frame to fill the puncture by the
trivial integral Frobenius bundle in the input coordinates. The inverse
glues on $(l,r)$, with the two arrows
agreeing on $(ql,r)$. Twisting to the output coordinates on
the punctured part uses the fixed torsor above. These constructions
are inverse on morphisms by descent. They work simultaneously
in disjoint discs. Algebraize the completed exterior and output
separately by the proper-curve comparison of
\cite[Proposition 2.1, Theorem 3.10 and Appendix A.19]{iiaLH}: include
all remaining graphs in the pole divisor, apply the comparison to the
bounded maps on vector bundle tests and their inverses after
twisting, and retain the tensor identities and completed positions.
No partially filled global bundle on two forms is needed.

Write $L_\infty$ for the resulting local modification space
with full intermediate frame and specified output level,
$E_\infty$ for the exterior with full input level, $Q_i$ for
the product of the input groups of points and $K\subset Q_i$
for the compact open of $P$. The arrows for the intermediate
condition are
\[
  (L_\infty/K)\times(E_\infty/K)
     \longleftarrow (L_\infty\times E_\infty)/K
     \longrightarrow (L_\infty\times E_\infty)/Q_i
     \lhook\joinrel\longrightarrow {\rm Sht}_{\rm out}.
\]
Invert one frame action for diagonal quotients. The first map
aligns frames, with profinite fiber $(K\times K)/K$ in local
trivializations. We use proper pullback by the unit. The next
uses compact summation on the discrete fiber $Q_i/K$. These
are the permutation adjunctions of \cite[Appendix B.2--B.4]{iiaLH}.
The last map uses extension by zero on the intermediate basic
open, pulled back from the full local stack. The compact
pushforwards are those of the localization squares of
\S\ref{iia:geometric}, with separate factors at the places of $\Sigma$
and the exterior position restricted to domains with a strict margin.
The open is stable under passage from a valued geometric
point to its rank-one generization and back, since the
continued bundle over the algebraically closed field is the
same. Hence it is the partially proper open on which the basic counit
is used, and the restrictions to the charts are pullbacks. These
operations are compatible with restriction: alignment is the base
change of the diagonal reduction of the two $K$-frames, the summation
is induced by $*/K\to */Q_i$, and the open counit is pulled back along
the map classifying the continued bundle. Proper alignment, compact
summation and extension by zero therefore define, by compact base
change, a relative arrow
\begin{equation}\label{iim:relative}
                  L_{\rm const}\otimes\mathcal E
                                  \longrightarrow\mathcal F
\end{equation}
from the local integral at the point and the old integral to
the new one. On disjoint positions the coefficients agree by
factorization. In the permutation basis $[gK]$ the first two
maps evaluate $[gK]$ at $g f([K])$. This is precisely evaluation
of compact induction. In particular for a variable exterior
$B$ the composition
at the middle end is induced by
\[
 u_i P\otimes\operatorname{RHom}(u_i P,B)
      \longrightarrow u_i i_i^* B\longrightarrow B .
\]
This is natural in $B$ on the whole product. Inserting a
class into $T_Ru_i P$ therefore uses an arbitrary input class
on that end, including the result of an earlier insertion.

\paragraph{Realization along one old variable.}
On the moving splitting chart we use the construction of
\S\ref{iia:finitecharts} for each end, in its own pure form. The two
occurrences of the same cut modification use the same framed
coefficient on the full neighborhood of the graph. Their compact direct
images are the large objects $\Upsilon\mathcal E$ and
$\Upsilon\mathcal F$ of \eqref{iim:relative}, where the symbol
$\Upsilon$ is suppressed. On the realized side they are the pullbacks
of the algebraic presentations to the moving chart. Their cohomologies
are ind-lisse by \S\ref{iia:exc}, also after the other coordinates are
fixed. We apply Proposition~\ref{iim:spread} with $L_0=L$; in
particular the constant factor is tested as well as the old integral.
No uniform bound on the image of a prescribed truncation is needed.

\paragraph{Comparison of the arrow at several places of $\Sigma$.}
Choose a common completed algebraic closure $C$ of a Laurent series
field over the geometric constants. The chosen residue embeddings and
the maps sending the uniformizers to $t^{p^a}$, $a\in\Z$, extend to
identifications of the local completed algebraic closures with $C$,
allowing the corresponding rescaling of the valuation.

On the tensor product of the individual point categories over the
absolute category there are two functors to complexes. The first
applies the point functors of \cite[B.9--B.11]{iiaLH} separately and
tensors their values. The second externalizes, pulls back to the
common point and realizes there. On compact dualizable objects of each
factor their comparison is the simultaneous comparison at every finite
precision of B.11. It commutes with the identifications of fields and
with tensor products, and it is balanced over the absolute base. We
extend by colimits. The universal property of the relative tensor
product identifies the two functors on morphisms. Smooth group
variables can first be tested by pro-$p$ compact permutation objects.

We specify the lift of the morphism needed here. Start with the tensor
product of the local bundle categories. On the active factor apply the
two successive local Hecke sheaves, the second possibly the identity.
At equality of geometric divisors use the diagonal pullback in that
factor. At the intermediate bundle insert the evaluation of the compact
induction and the counit $u_i i_i^*\to\operatorname{id}$. Tensor this
transformation with the remaining local functors and evaluate on the
whole exterior object $A(W)$. This gives a morphism on the balanced
category before externalization, by the exterior-valued Hecke
construction of \cite[Proposition 3.2 and \S6]{iiaMS}.

On a pure exterior input, compact base change, the projection formula
and naturality of the open counit identify its externalization with
the ordered correspondence of \eqref{iim:relative} on the separated
positions, with identity second kernel. In the intermediate
permutation variables this is proper alignment of the two frames
followed by compact summation over $Q_i/K$. The equality extends to all
inputs by colimits, since the mapping functors of compact tests
preserve colimits and exterior inputs generate. This proves the
assertion on separated positions. The
transformation on the balanced category is also defined on the ordered
stack over a partial diagonal, and the next proposition identifies the
intermediate reduction there, before proper convolution.
\end{proof}

\begin{proposition}[Insertion with a modified input]\label{iim:insert}
For arbitrary integers $d,j$ and a class $c:u_h Q\to T_R u_i P[d]$,
the operation on \eqref{iim:value} is
\begin{equation}\label{iim:map}
                 f\longmapsto (T_R f)[d]\circ c
                \quad\text{in }\Hom^{d+j}(u_h Q,T_R T_V A(W)).
\end{equation}
It intertwines the independent global Weil actions on the legs and the
coefficient maps on the old slots, including $V$ before ordered fusion. It
commutes with insertion of the old determinant classes. On
the new stationary slots the local matrices and the determinant
operate by their global insertions. The statements concern cohomology
(not derived fibers) and maps of fixed degrees.
\end{proposition}

\begin{proof}
We verify the transport between the two descriptions of the operation.
The issue with an old slot is to identify the intermediate basic
condition, which cannot simply be specialized from an open condition at
disjoint points. For separated positions we use
Proposition~\ref{iim:geoinput}. We transport the resulting maps in the
old variables, and then compute the intermediate reduction at a
collision.

\paragraph{Global paths.}
Take one old leg on the integral affinoid of the good curve
over geometric constants. It detects the full geometric
fundamental group. A connected finite \'etale cover pulls
back to the integral affinoid of the cover with connected
smooth reduction. Any idempotent is power bounded, hence
integral by good reduction. Its reduction is zero or one and
an idempotent of norm less than one vanishes. This includes
wild covers. On a splitting cover the argument first gives the
action of the kernel of the degree map, that is, of the geometric
fundamental group of the cover. Descent of the relative arrow gives
the remaining geometric action, since changing a lift
carries both endpoint representations by the same pinned intertwiner.

For a degree lift put the moving block first and rotate it.
Its modification $B$ is an isomorphism on every gap. In the
convention $\varphi:E\to{\rm Frob}^*E$ the new transition on
the band is $({\rm Frob}^*B)\varphi B^{-1}$. Thus $B$ identifies
the continued bundles, the two frame evaluations and their
counit. The integral domain is preserved by relative Frobenius.
Transport back by a geometric path with the given descent on
the components gives a degree-one lift. This proves equivariance
for the whole Weil group. Repeat one variable at a time, by the
independent Weil actions on the legs on cohomology. The same proof includes
old coefficient maps and orders by the proper comparisons
above. Each determinant is the line of the unchanged pair
or its image under the same change of both lattices.

\paragraph{Ordered collision.}
From the integral domain move the incoming $V$-graph into
the outer collar of the disc at the place of $\Sigma$. On the smooth completion
of the splitting cover this shrinks deleted residue discs,
with radii changed by their ramification indices. The enlarged
connected domain meets the integral one and the relative arrow
agrees on the overlap. Choose $b$ in this collar with
$a=\Phi^m b$ for the residue-component cycle $\Phi$ and $m$
sufficiently large to leave the strict gap. Carry along the
chosen graph lift. Write $n$ for the number of elementary
rotations. From the tested end toward the exterior the chain,
suppressing identifications of the rings, is
\[
        E_n\xrightarrow{R}E_{n-1}\xrightarrow{\sim}\cdots
              \xrightarrow{\sim}E_0\xrightarrow{V}E_{-1}.
\]
The step marked $R$ is the inserted modification, with coefficient $R$,
and the step marked $V$ is the incoming one.

The continuation in the gap is the continuation of
$E_0,\ldots,E_{n-1}$ by the intervening identities, since an
orbit representative lies in the gap. Put the incoming step
first and rotate it. This transports it one graph inward by
the intervening isomorphism and carries its frame and reduction.
Until the last rotation disjointness allows it to be put first
again. After $n$ rotations retain the two steps in the order
$R,V$. The intervening lattice is the transported gap lattice.
On the complement use the unchanged identification, which
agrees by construction on the punctured graphs. Conversely
inverse Frobenius on the perfect base restores the intervening
isomorphisms. At a different active disc the rotating arrow
is an isomorphism identifying its frames. Hence this computation
works simultaneously on the different discs. The input and
output undergo the same sequence of
intertwiners on $V$, with the same shifts and twists.
The comparison uses \S\ref{iia:geometric} on cohomology,
including the path on the punctured splitting cover. No
power of Frobenius needs to trivialize that cover.
In the last rotation no permutation is made across the
intermediate open.

Thus the intermediate open is imposed on the ordered chain
\emph{before} proper convolution. The corresponding arrow is
\[
 i_h^*T_R(u_i i_i^* T_V A(W))\longrightarrow i_h^*T_R T_V A(W).
\]
It is the single counit on the modified exterior, constructed on the
balanced category in the proof of Proposition~\ref{iim:geoinput}. The
permutation evaluation at that end sends $f\otimes c$ to
$(T_R f)[d]\circ c$ for every $f$ in \eqref{iim:value}, which gives
\eqref{iim:map}. If the geometric integral is written with the local
factor first, interchange contributes $(-1)^{dj}$.
The new representation has the local Weil actions on the legs by the
point comparison
with spectators of \S\ref{iia:geometric}. Interchange of a
determinant with the input uses \eqref{iia:swap}, with the same
adjoint pair after the pure change. This proves the claimed
identities before the quotient by the central lattices.

Finally the center acts compatibly on all the frame maps. One may
first use independent central lattices of degrees off the active
discs, from split central cocharacters paired with rational characters
and ideles supported away from the discs. Compact sums over the
degrees are induced from the free action of the central lattice, hence
underived coinvariants compute the derived ones. Common refinements of
arbitrary central lattices are formed as at the end of the proof of
Proposition~\ref{iib:torus}, at a level common to the maps of each
finite diagram. This gives all
specified central lattices and the finite projections to characters.
\end{proof}

\subsection{The comparison of measurements}\label{iim:action}

We now assemble the preceding results into the comparison of
measurements of Proposition~\ref{iib:appM}.

\begin{theorem}[Comparison of measurements]\label{iim:comparison}
For every finite family on the specified group with global pure
changes, the comparison of Proposition~\ref{iib:appM} holds. For each
finite family in the lower bounds on the groups of \S\ref{iis:tests}
and in the mixed sums of \eqref{iib:common}, the numerical conclusion
of \eqref{iib:column} holds on the original forms, using the pure
enlargement of Proposition~\ref{iid:enlarge} for that family.
\end{theorem}
\begin{proof}
\emph{Step 1: the regular sums.} First on deep levels, tensor the
morphism groups of
Proposition~\ref{iim:insert} with the duals of their representations
and form the regular sums, in all degrees. We use the same
construction on \eqref{iim:value}. The sum over two sets of representations is the quotient by the two separate systems of coefficient
relations, equivalently the direct sum over pairs of irreducible
representations. Write $U$ for the new representation. Formula \eqref{iim:map} respects the
relations. Successive classes act by their convolution
product by associativity of composition and
$T_{U'}T_U=T_{U'\otimes U}$. In particular the unit with the trivial representation is the identity on the original measurement.
Across places the interchange of homogeneous factors gives
exactly \eqref{iib:order}. These assertions apply to the sum
of the end objects, including both rectangular directions.
For clarity let $\chi_a$ be the central character of the joint fiber
at the end $a$, before dualization; it is the negative of its basic
degree. A nonzero
$c:u_h Q\to T_U u_i P[d]$ requires
$\chi_h=\chi_i+\operatorname{wt}(U)$. The slot $U^\vee$
thus has weight $\chi_i-\chi_h$, exactly that of
$\Hom_k(E_h,E_i)$ in \eqref{pi:local-product-2}.
These differences sum to zero on $Z_g$ over all places of $\Sigma$ by reciprocity. Projecting to weight zero separately at
each place of $\Sigma$ could discard a required rectangle.

\emph{Step 2: the old operations.} An old matrix is a coevaluation,
the Weil action on one slot and
a coefficient contraction. Each of these commutes with the
insertion by Proposition~\ref{iim:insert}. The same holds for
the old raising entries, which are even. Thus the maps are
linear over the framed coordinate ring in the old slots and
equivariant with the new coefficient retained. At finite
sets of starts enlarge the list to include the images of their
generators.
This proves compatibility with the projections onto generalized eigenspaces, scalar
extension at $o$, localization and the two frame restrictions.
At the latter one can either take associated modules or tensor
a module map with the residue algebra. No exactness of arbitrary
point specialization is required.

\emph{Step 3: the new slots.} For the coordinate action of a new slot
use adjunction in
\eqref{iim:map}. A local stationary coevaluation followed by a
matrix is contracted against its retained dual. The resulting
matrix in the old calculation is the original matrix since
$\sum_i\ell(Ae_i)e_i^\vee(u)=\ell(Au)$. The analogous line class
is the determinant of the ordered pair in the preceding proof.
Thus multiplication by a local matrix or positive coordinate
operates by the corresponding global entry, also after a previous
arrow. By Proposition~\ref{iim:strict} every difference from its
point value annihilates the measurement. For logarithms this
is the functorial completed substitution of \eqref{iia:matrixlocal}.
To see that the full local frame is detected, recall that
any finite-dimensional representation of the local reductive
centralizer of the semisimple parameter is a summand of a restricted
ambient representation, by lifting its matrix coefficients.
Transport its projector over the closed orbit and lift it
equivariantly by exact invariants. On the completed slice these
are limits of word matrices in the finite covariants of \S\ref{pi:diagonal-frame},
as in \S\ref{iia:balance}. In particular all polynomial relations
in the point ideal act by zero.

\emph{Step 4: completion.} We explain the completion implicit here. At any fixed representation and mapping degree the two local scalar actions agree by the
spectral tensor comparison. The action on the framed measurement factors through the scalar
residue field, by the evaluation of invariant words at $\sigma$ of
Proposition~\ref{iim:strict}. Thus on the finite modules of compact arrows
extension of scalars to the completed scalar ring acts by reduction
there, independently of representatives. Equivalently a flat
completion followed by the residue quotient is the original
residue quotient. Do this before taking the union over representations and degrees. The finite algebra over the completed base acts by the same rule, so
its projectors, including those of primitive covers, operate by
passing to corners $eMe$. This does not require the
completed projective to be an uncompleted compact object.
For several places extend from the polynomial product as in
\S\ref{iia:functional}. All finite operations commute with the
exterior averages.

\emph{Step 5: the local matrix theorem.} Now take the
$Z_g$-invariants on each end and use the calibrated
coordinates. The $L_P$-character $c_P$ cancels on rectangles.
Apply Theorem~\ref{pi:matrices} to the union of the two finite
lists of covers. Multiplying by the source and target idempotents
cuts out the required off-diagonal rectangle while retaining
composition through every intermediate summand. With the
stabilizer at $z_0$,
the rectangle containing $c:u_h Q\to T_U u_i P[d]$ becomes
$\Hom_k(E_h,E_i)$ and acts from the $i$-measurement to the
$h$-measurement. In the passage between point quotients
after \eqref{pi:joint-matrices-5}, choose the identifications
once on objects and conjugate all the arrows by them.
The basic theorem suffices on pure ends, with the tensor
convention of \eqref{pi:local-product-4}.
Thus the spaces $T_a=\mathscr P(P_a)^{Z_g}$ carry a unital
$S_\psi$-equivariant right action. On a zero row the identity acts by
zero, so $T_a=0$. Forget the shifts only now. Since
$T_a^{S_\psi}=\mathscr P(P_a)^{D_\psi}$, Lemma~\ref{iim:vanishing} gives
the automorphic measurements in degree zero. The projectors
on the two sides agree since \eqref{iia:iso} intertwines compact
Hecke maps. By \eqref{pi:joint-matrices-6} the arrows operate on the
dual smooth test spaces by dual precomposition, hence on
invariants by precomposition. The level part of the
generalized eigenspace in the discrete spectrum is semisimple. Applying a primitive
projective cover to it therefore gives $L_{\pi,\sigma}$,
including the full residual part. Adding to $\Sigma$ a place with spherical test function uses the trivial unit on cohomology and compact averaging,
with the even line of \S\ref{pi:levels}.
For a finite comparison take all places of $\Sigma$ at once. The identities
restrict along the paired lines, and the invariant transitions
are the level maps. This proves (i)--(iii) on the pure
families.

\emph{Step 6: measurements and mixed families.} Apply
Proposition~\ref{iib:morita}. Even if the unprojected
sum is infinite, every irreducible of its coefficient seen by
one of the $E_i$ has finite multiplicity, by \eqref{iim:empty}.
Retain just these isotypic components for the numerical assertion. On
the original forms of $N$ use \eqref{iid:back} and \eqref{iid:backg}.
For an irreducible representation $\pi$ of $N(\A)$ and an irreducible
representation $\Pi$ of $N^+(\A)$ let $n_{\Pi,\pi}=[\Pi|_{N(\A)}:\pi]$.
Apply the pure result to all tests on $N^+$ contributing to the given
finite list on either side. There are finitely many by the two restriction
identities and finite multiplicities. Then
\[
  m_\pi=\sum_\Pi n_{\Pi,\pi}\dim\Hom_{S_X}(E_\Pi,W)
       =\dim\Hom_{S_X}(E_\pi,W).
\]
Indeed the joint fiber of $\pi$ on $N$ is the sum of the joint fibers
on $N^+$ tensored with the dual spaces of restriction, by
\eqref{iid:backg}. The same $W$ works on all the given
ends.

For \eqref{iib:common} we apply this to the group $N$ of
\S\ref{iib:bounds} and restrict from $N$ to $H_i$. On the automorphic
side the restriction is $V_{\rm aut}^X$ with the torus character
$\lambda_i^0$. We decompose it into the eigenspaces of $X_i/X$; by
\eqref{iib:graphformula} these are the translates of the invariant
part $V_{\rm aut}^{X_i}$, indexed by $(X_i/X)^\vee$. On the arithmetic
side Proposition~\ref{iid:full} identifies the whole restricted
arithmetic kernel before selection. Taking the multiplicity of
$p_i^*\pi$, for an irreducible representation $\pi$ of $G_i(\A)$, in
the two restrictions therefore gives precisely \eqref{iib:common}.
\end{proof}

In Appendix~\ref{iis:main} the theorem is applied through
Lemma~\ref{iis:pass}, which uses finite families detecting the
character $\lambda_\psi$ of $\mathscr E_\psi^\vee$. For a test with
$X_i=X$, occurrence of $\lambda_\psi|_{S_X}$ in the common coefficient
gives the individual lower bound, by \eqref{iib:common}. Together with
the independent total \eqref{iib:total}, these bounds give the
equality of multiplicities.
\space
\clearpage
\setcounter{section}{19}
\section{The starting traces}\label{iit:main}

This appendix proves the starting comparisons of
Theorem~\ref{iib:conditional} for the classical groups and for $G_2$:
Theorem~\ref{iit:linearall} in inner type A,
Theorem~\ref{iit:classicalall} in outer type A, in types B and C and
in type D with a fixed vector node, and Theorem~\ref{iit:g2product}
for $G_2$. We work over one inducing field, with the conventions on
coefficients, degrees and centers of \S\ref{iib:product}, and with all
forms. Where an argument uses measurements in place of a trace
comparison, it uses the \emph{numerical} conclusion of
Theorem~\ref{iim:comparison} of Appendix~\ref{iim:main}; the proofs in
Appendix~\ref{iim:main} do not use this appendix. The traces of the
discrete spectrum without multiplier computed below give independent
totals, and the reference test functions determine the multiplier
action. Throughout, as in
\eqref{iib:common}, multiplicities are computed from the dual joint
fibers $E^\vee_{\psi,\pi}$; the module $E_a$ tested in
\eqref{iib:column} is the joint fiber itself.

The logic of the three calculations is as follows. In inner type A
one split linear test determines the total, and one special
constituent supplies all the lower bounds; this gives the regular
trace on the other inner forms as a consequence, in
Corollary~\ref{iit:regular}. For the remaining classical types we
first separate the trace without multiplier, and then compute which
additional translations must be tested; the comparison on one
z-extension and its cyclic graphs is Theorem~\ref{iit:classicalall}
in \S\ref{iit:scope}. The last calculation uses only the split pinned
component in type $D_4$; it gives Theorem~\ref{iit:g2product}.
In particular the bounded comparison precedes the local interchange in
the cubic case.

\subsection{Recovery from multiplicity-free restriction}\label{iit:reference}

The following proposition transfers a comparison of
multiplicities along a homomorphism $G'\to G$ inducing an isomorphism
of adjoint groups, provided the arithmetic kernel on $G'$ is
multiplicity-free.

\begin{proposition}\label{iit:recover}
Let $G'\to G$ induce the given adjoint isomorphism on one inner form.
We use aligned parameters, the one on $G'$ obtained by the dual map.
Suppose the discrete comparison of multiplicities holds on $G'$ at
that Langlands parameter, and that the arithmetic kernel on $G'$
\emph{before selection} is multiplicity-free. Then, by Appendices~\ref{iid:main}
and~\ref{iim:main}, the comparison of multiplicities holds on $G$.
More generally, on the same form it holds on any graph with
$X_i\subset X_{G'}$.
\end{proposition}
\begin{proof}
\emph{Step 1: the common group.} Put $X=X_i$. At $X$ take the common
group $N$ of \S\ref{iib:bounds} for $G'$ and the desired graph, with
the two torus characters. On restriction to $H_{G'}$ the two selected
spaces on $N$ agree. Indeed both restrictions are the sum of the
translates of the corresponding space on $G'$ over $(X_{G'}/X)^\vee$,
by \eqref{iib:common} and its arithmetic counterpart. This uses all
forms and the same conjugations on both sides.

\emph{Step 2: multiplicity one on $N$.} By Proposition~\ref{iid:full}
the arithmetic kernel on $N$ restricts to the pullback of the
arithmetic kernel on $G'$. Thus every irreducible representation of
the smaller group in it comes from just one irreducible constituent on
$N$, and occurs there once. Every irreducible constituent of the
automorphic module on $N$ lies in that tensor product, by
Theorem~\ref{iim:comparison} applied on $N$ and the equality
\eqref{iia:local} of semisimple parameters. Hence the common restricted multiplicity of any one
such irreducible representation of the smaller group is the desired
multiplicity on $N$.

\emph{Step 3: the graph.} Restrict now to $H_i$. There is just the
identity translate, since $X_i=X$. This proves the assertion,
including zero rows. For the homomorphism in the statement one has
$X_G\subset X_{G'}$, by projection of representatives in the
centralizers.
\end{proof}

\begin{lemma}[Isometry factors]\label{iit:lines}
For a full graded isometry factor with its equivariance, the joint
fiber of an irreducible representation is a line or zero. The same
holds for the proper group on an orthogonal standard list, including a
discriminant action and either pure weight. For one orientation, at
most one member of a pair exchanged by reflection has nonzero
coefficient.
\end{lemma}
\begin{proof}
\emph{Step 1: the split symplectic group.} Theorem~\ref{pi:classical-arthur-result1}
and M{\oe}glin's multiplicity-one theorem \cite[Theorem 8.12]{piXu}
bound the \emph{sum}, over all enhancement characters, in the
Arthur--M{\oe}glin table under close Kazhdan maps by one at each
smooth irreducible representation. This is the dimension in question,
since the enhancements on the quasi-split form are determinant
characters.

\emph{Step 2: reduction to the split symplectic case.} We argue on
equivariant orbit systems and realize a full factor inside an odd
special orthogonal dual group, where Step~1 applies. A full factor
consists of one graded multiplicity space with its symmetric or
alternating form, or of a graded space paired with its dual. We
realize it by tensoring with a bounded type: in the symmetric case
with the trivial bounded line; in the alternating case with the
bounded symplectic representation of dimension two on which tame
inertia acts with inverse eigenvalues of order $q_v+1$ and Frobenius
interchanges the two lines, with square $-1$ (the eigenvalues are
distinct, and the tame relation holds because
$q_v\equiv-1\bmod(q_v+1)$); and for a dual pair with two distinct
mutually inverse unramified unitary characters. In all three cases the
total form is orthogonal, and the commuting grading group, the two
spaces of arrows and both triples on the multiplicities are the
original ones. A nonzero scalar in the trace pairing is absorbed by
scaling the dual arrow.

Next we make the dimension odd and the determinant trivial. Add one
isolated bounded quadratic line if the dimension is even, and two
distinct such lines if it is odd, avoiding all the bounded types
already used. There are enough quadratic characters: in odd residue
characteristic take the unramified and tame quadratic characters and
their products, the trivial one included; in characteristic two take
the Artin--Schreier classes of distinct negative odd powers of a
uniformizer, which are independent by the valuation of $x^2-x$. The
added lines have degree zero and trivial triples, and no arrows meet
them. Twisting the odd-dimensional total space by its determinant
gives determinant one, with the same commutant and arrows. Its proper
grading group maps onto the old full grading group by projection,
since the determinant is compensated on one added line, and this map
is onto on every orbit stabilizer as well. Hence inflation of a simple
equivariant local system stays simple, with the same intermediate
extension and the same local Morse group. The split weight is
available on the resulting odd special orthogonal dual group, so
Step~1 bounds the dimension for the original full factor.

\emph{Step 3: restriction of equivariance.} External products and the
product formula for the local Morse group multiply these bounds over
the bounded types. Let $C$ be the full grading group of the whole list
and $C^+$ its subgroup of determinant one. For a simple
$C^+$-equivariant intermediate extension $L$, induce equivariance
along $C^+\subset C$. After forgetting to $C^+$ the induced object is
the sum of the translates $a^*L$, for $a$ in a set of representatives
of the at most two cosets, and it is semisimple, since a splitting
after forgetting can be averaged over the cosets. Hence some simple
$C$-equivariant summand restricts to a system containing $L$, and its
restriction contains the reflected system as well when the two are
distinct. The joint fiber at the \emph{same} pair of arrows is
additive, and forgetting equivariance does not change its dimension.
The bound one for this $C$-equivariant summand therefore proves both
the dimension assertion and the exclusion of simultaneous reflected
mates. A discriminant action is already included in the bounded types,
and imposing a pure central weight or restricting the action at $z_v$
cannot increase the dimension.
\end{proof}

Thus a weak equality in the convention of
Proposition~\ref{iib:orientation} suffices on a quadratic space.
Reflection in a rational nonisotropic vector divides the weak sum
equally between the global orientations when there are two. For a
fixed orientation Lemma~\ref{iit:lines} leaves at most one member of
each tuple of outer orbits, and \eqref{iib:common} with $X=X_{G'}$
excludes all others on the automorphic side. Take the restricted
tensor product and apply Proposition~\ref{iit:recover}. In particular
for split symplectic $G'=U$ one has $X_{G'}=Y$, and this recovers all
cyclic graphs on that form. In type D it recovers the indicated
subgroups, in particular all of them when the aligned special list has
no projective self-twist.

The bound by a line applies also on a hermitian space. Indeed
decompose over the quadratic field into bounded types, pairing each
with its conjugate dual. The outer component gives, on each
self-paired multiplicity space, a symmetric or alternating form, by
Schur's lemma. The graded centralizer is its full isometry group, and
the arrows are skew-adjoint, by the negative transpose in the outer
action. The paired orbits give the linear calculation above. Use
equivariance at the pure weight, and at split places use
Theorem~\ref{pi:linear-result2}. Hence on this same form equality of
multiplicities suffices for $X_i\subset X_{G'}$. A nontrivial
determinant multiplier still requires an additional comparison.

\subsection{Inner type A}\label{iit:linear}

We use the normalization of Theorem~\ref{pi:ordinary}, the central
restriction \eqref{pi:central-branching-1}, the positive quotient
\eqref{pi:image} and the aligned fiber \eqref{pi:arthur-fibre-5}.
The following local calculation fixes the scalar and the direction
of the operator used later in Theorem~\ref{iib:split}. It uses only
the cancellation in Lemma~\ref{iib:local-string} from that argument.

\begin{lemma}\label{iit:speh}
Let $\phi_v$ be bounded of degree $a$, including its Deligne
representation. Set $\psi_v=\phi_v\boxtimes[d]$, and write $\delta_v$
for the tempered linear member. On the restriction of the split Speh
member to $\SL_{ad}$, the joint action of a projective symmetry with
lift $g\psi_v g^{-1}=\chi_v\psi_v$ is $A_{\chi_v^{-1}}$.
\end{lemma}
\begin{proof}
\emph{Step 1: one orbit.} Write $Y_v$ for the group of scalar
self-twists of $\phi_v$. By the cancellation of the norm line in
Lemma~\ref{iib:local-string}, the projective symmetries of the
semisimple parameter all have twists in $Y_v$. Each can be corrected
by a joint symmetry with this twist to lie in the image of the
connected linear centralizer. In particular the lowering orbit does
not grow on passage to the projective semisimple parameter.
Theorem~\ref{pi:linear-result2} in split weight has just this orbit,
with its leading line. At a smooth point the conormal determinant
cancels in the normalized symbol, so restriction of the leading system
gives the action at the lowering. All the other contributions are zero
already before restriction.

\emph{Step 2: the inducing space.} For the bounded parameter on the
special Levi subgroup $\ker(\GL_a^d\xrightarrow{\prod\det}\mathbb
G_m)$ the component group in the trivial weight is $Y_v$. Indeed the
kernel of the common twist is a product of connected linear
centralizers modulo common scalars, and the same description holds for
the L-parameter after translating the blocks. A finite twist respects
each real exponent of the bounded blocks, so the map from the Levi
subgroup is the identity on $Y_v$. On the bounded inducing space
Lemma~\ref{pi:based} for the product determinant gives exactly
$T_{\chi_v^{-1}}^{\otimes d}$, with the Whittaker normalization.

\emph{Step 3: induction.} On decreasing induction the additional
factor $\chi_v^{-1}(\det h)$ is one on sections restricted to the
special group, which determine the sections since the Levi subgroup
supplies all determinants. The eigenspaces are the corresponding
special standard inductions. Their heads, with their enhancements, have
the inducing enhancements, by the quotient rule. Restriction of the
linear quotient has these heads once each, by branching and the
isomorphism of component groups. This identifies the action on the
quotient. To compare with the increasing model, pass the operator
through the standard reversal integral in the convergence chamber with
variable exponents. The only extra factor is the character of the
permutation determinant, a power of $(-1)^{a^2}$, which is one since
$\chi_v^a=1$. Continuation and scalar normalization preserve the
equality. The standard map from decreasing to increasing order
realizes the quotient as the socle, so the two operators agree there.
This argument uses a generic functional only on the bounded inducing
representation. At good data, evaluation at one on the normalized
spherical vector gives precisely the based operator.
\end{proof}

\subsection{An inner calculation without transfer of residues}
\label{iit:inner}

\begin{theorem}\label{iit:linearall}
The conclusion of Corollary~\ref{iib:innerlinear} holds on the aligned
linear z-extension. In fact the automorphic and arithmetic modules on
the z-extension, with all their multiplier operators, are isomorphic,
and $\Theta_{\alpha,y}$ equals
\eqref{iib:cosettrace} for every $y$ on every detecting level.
\end{theorem}
\begin{proof}
First work on one absolute linear factor over its inducing field. For
$r[d]$ the defect identifies $S_{\tau_0}$ with $Y$, $S_1=1$, and the
sign is trivial. We need only two split tests, independent of the
inner form and of the cyclic subgroup.

\emph{Step 1: the total.} First take $X=1$ in \eqref{iib:common} on
the linear z-extensions. The split Speh representation has
multiplicity one by Theorem~\ref{iib:split}, and its joint fiber is one
line by Theorem~\ref{pi:linear-result2}. Hence $\dim W_1=1$ when we
adjoin any finite list of inner tests. This gives equality of
multiplicities on the entire z-extension of the inner form, including
zero rows, and therefore \eqref{iib:total}. The mixed comparison here
is obtained by Proposition~\ref{iid:enlarge}, without an auxiliary
automorphic inner linear factor.

\emph{Step 2: a special constituent.} Next choose one constituent of
the split special restriction on which the positive action of
$S_{\tau_0}$ is trivial. This is possible: the restriction is
multiplicity-free by the commutant calculation of
Theorem~\ref{iib:split}, with the spherical components at almost all
places, and any character on one line can be canceled by translation,
since evaluation on determinants maps onto $Y^\vee$. The translated
line occurs on the special group, by Lemma~\ref{iit:speh} and the
calculation in the increasing model in Theorem~\ref{iib:split}. The
inverse indexing has the same invariant subspace.

\emph{Step 3: the lower bounds.} For every $X=\langle y\rangle$ this
second test has $X_i=Y$ and contributes positively to
\eqref{iib:common} already at the identity translate. Its restricted
joint fiber is the trivial line. Thus $W_X$ contains that line whenever
we adjoin a target test. This gives every required lower bound on the
inner cyclic graph. Proposition~\ref{iib:lower} with the first
comparison gives equality there. Theorem~\ref{iib:transport} now gives
equivariance on the entire isotypic components on the z-extension.

\emph{Step 4: traces and products.} Taking traces gives the assertion,
with the inverse defect in Lemma~\ref{iit:speh}. Finally take
products, use Proposition~\ref{iid:induce}, and then
\eqref{iib:graphformula}. Only one projection is taken after the
products; this retains multipliers which cancel between different
factors.
\end{proof}

For the auxiliary use in \S\ref{iib:partner} only bounded linear
systems irreducible at the division places are required. At such a
place the centralizer of the parameter is the scalar torus. Its
prescribed basic character extends uniquely to that centralizer, and
the parameter belongs to no proper Levi subgroup.
Proposition~\ref{pi:linear-result1} therefore gives a single member
with a one-dimensional leading coefficient. At the other places use
the split calculation with $d=1$. Theorem~\ref{iit:linearall} gives
exactly the nonzero factor of multiplicity one needed for the
cancellation.

\begin{corollary}[Regular tests on a matrix algebra]\label{iit:regular}
Let $\psi$ be a single global Jordan block, as in
Theorem~\ref{iit:linearall}, let $G'$ be the inner form of the linear
group given by a matrix algebra over a central division algebra, and
let $\Pi_\psi$ be the realization of $\psi$ on the split group. For
matching regular test functions $f'$ on $G'$ and $f$ on the split
group, on the central quotients and with matching measures,
\[
  \tr\bigl(f'\mid L^2_{\rm disc}(G')_\psi\bigr)=\tr\Pi_\psi(f).
\]
The left side is the trace on the $\psi$-part of the discrete spectrum
of $G'$, and it is zero if some local member is excluded. The local
characters are normalized by the positive line of
Theorem~\ref{pi:linear-result2}.
\end{corollary}
\begin{proof}
\emph{Step 1: the local characters.} Write $n=m_v d_v$ locally, and use
the basic weight $h_v=m_v t_v$ of \S\ref{pi:linear}, taken to be zero
at split places. For the Arthur length $b$ common to the rectangles,
\eqref{pi:linear-1} gives $\alpha_{\psi_v,h_v}(c)=(-1)^{(b-1)h_v}$ on a
nonzero kernel. Theorem~\ref{pi:linear-result2} identifies that kernel
with one smooth member and this line, with the precise zero criterion
\eqref{pi:linear-3}. By \eqref{pi:linear-2} its character on matching
regular elements is consequently the split character times
$(-1)^{n-m_v+(b-1)h_v}$. A zero kernel forces the split character to
vanish on the matching locus as well. This gives the unsigned member
by removing the stated sign. The same relation on regular matching
test functions follows by Weyl integration, with corresponding
centralizer measures.

\emph{Step 2: the global sign.} By Brauer reciprocity $\sum_v h_v\equiv
0\bmod n$ (either common convention for reciprocity suffices). Thus
$(b-1)\sum_v h_v$ is even, since $b\mid n$. If $n$ is odd, every
difference of ranks is even. For even $n$ one has $n-m_v\equiv
h_v\bmod2$, since $t_v$ is odd whenever $m_v$ is odd. The product of
all the signs is therefore one. By Theorem~\ref{iit:linearall} the
inner row is this single tensor product once, or zero in the excluded
case. Tensor the regular comparisons, using the common hyperspecial
level outside the places of $P$. This proves the claimed trace
equality.
\end{proof}
\space
\subsection{Measures and orbital integrals}\label{iit:orbitals}

Here and in \S\ref{iit:fold} we use a local field $K$ with residue
field of order $r$. We separate three issues concerning the matching
of orbital integrals: the Jacobian on the regular open set, the
absolute weight on a rational orbit, and the identity of the
characters at $s$. Only the first two enter a geometric diagonal.

Work on free regular components. Write $T$ for the absolute torus in
the source, $\vartheta$ for the pinned automorphism (possibly the
identity), $T^\vartheta$ for its fixed torus, the stabilizing torus,
and $U_0=T/(1-\vartheta)T$ for the transverse torus; all these tori are
twisted by the ordering cocycle. We use this notation when the pinned lattice is a
permutation lattice, so that $T^\vartheta$ is connected and the
coinvariants are torsion-free. This includes the
even linear reversal, the odd \emph{projective} reversal
(use the middle coordinate as origin), the two exchanged
linear factors at a split unitary place and the split pinned
cycle on the simply connected and adjoint groups. In the
odd linear lift integrate out the line as below.

Write $R$ for the absolute product of $1$ minus the root
multipliers, taking one product of multipliers per
$\vartheta$-orbit of roots, including the pinning signs.
We use geometric logarithmic top forms in integral splitting
bases on the tori. For a nonsplit torus take the absolute
value of the ratio to a rational top form over a splitting
field. The answer is independent of basis by unimodularity.
These ratios have product one globally. We use quotient measures
in orbital integrals. At an unramified place one can normalize
compact torus masses compatibly, since isogenous unramified
tori have the same residual point counts.

\begin{lemma}[Transverse measure and translations]\label{iit:density}
With $I=R^{1/2}O$ for the orbital integral $O$, pushforward
of a compact test density to regular invariant coordinates
has density
\begin{equation}\label{iit:jac}
     \frac{R^{1/2}}{|\operatorname{Jac}(U_0\to U_0/W)|}
                 \sum_{\gamma} I_\gamma
\end{equation}
on an ordered chart, with the sum over its rational classes.
One can insert a locally constant class weight in the sum.
At a split place take a strictly dominant integral translation
$\lambda$ in a pinned chamber with regular projected valuation.
Its normalized Iwahori test gives normalized integral one
on the indicated split component and zero elsewhere.
\end{lemma}
\begin{proof}
\emph{Step 1: the Jacobian.} Over the splitting field use conjugation by $T/T^\vartheta$ and a
section of $T\to U_0$ in the toral variables. The first
map gives $(1-\vartheta)T$ isomorphically and the section
completes an integral basis. On the other variables the
differential is $1-\operatorname{Ad}(t)\vartheta$. Each
cyclic block gives the asserted factor. The determinant
comparison descends since changes of splitting bases have
absolute determinant one. Thus the orbit coordinates and
transverse coordinates together have Jacobian $R$. Quotient
by the stabilizer and change the transverse measure to get
\eqref{iit:jac}. The quotient by the Weyl action is \'etale
on the free locus in every characteristic. A small chart
at one representative therefore realizes any locally constant
density on a smaller ball, by using a compact fiber function
of integral one. For disjoint factors multiplication of the
invariant polynomials is \'etale by the resultant. Subdivide
into compact open rectangles before separating the factors.

\emph{Step 2: the Iwahori test.} For the last assertion put
$a=\lambda(\varpi)$, let $I_0$
be the Iwahori and give the compact split tori mass one.
We use the test
$r^{-\ell(\lambda)/2}{\bf1}_{I_0a I_0}/\operatorname{vol}(I_0)$.
Conjugate $a u\vartheta$ by $I_0$, with $u$ the chosen section
on $U_0(\mathcal O_K)$. The map from
\[
  T^\vartheta(\mathcal O_K)\backslash I_0\times U_0(\mathcal O_K)
\]
is injective since the valuation fixes the ordering and
the centralizer is $T^\vartheta$. The contracting roots contribute
absolute determinant one and the expanding roots contribute
$r^{\ell(\lambda)}$ together. Thus the compact image has
exactly the volume of the double coset, which it fills
since its complement there is open. The conjugators for
a specified representative are precisely $T^\vartheta(K)I_0$.
Hence $O=r^{-\ell(\lambda)/2}$ and $I=1$.
\end{proof}

Thus at a split comparison place with trivial unramified corrections of
the embeddings one sums over the assignments of the \emph{labeled}
positions to the ordered blocks. At a given
regular invariant only the assignment with its specified
valuations contributes. In even dimension include both last
signs for the outer test. This calculation uses the normalized
weight one on split components. It does not divide by the order
of the pinned operation in $K$.

\paragraph{The classical coordinates.}
Off the compulsory lines (\S\ref{pi:twisted-transfer-s1}) take distinct reciprocal pairs
away from $1,-1$. Write $E/E^+$ for their separable algebra
with involution and $y$ for its generator. The stabilizer is
the norm-one torus. In the bilinear convention
$\operatorname{Tr}(a\bar v w)$ its coefficient has
$a/\bar a=(-1)^{d+1}y$ in linear dimension $d$.
Hilbert 90 leaves one class modulo norms on each paired
field. For an orthogonal factor use the quadratic form
$\operatorname{Tr}_{E^+/K}(c v\bar v)$, for an alternating
one a skew trace coefficient. These descriptions follow by
pairing eigenlines and trace duality. In characteristic two
a difference $u-\bar u$ with $\operatorname{Tr}_{E/E^+}u=1$
can be used in the skew coefficient, so the form is alternating.
For odd orthogonal groups retain the prescribed nonisotropic
line. In passing from a symmetric bilinear matrix in
characteristic zero to this quadratic convention its trace
coefficient is $c/2$, so an orthogonal norm argument involving
twice the bilinear coefficient uses $c$.

In the odd projective linear chart normalize the separate
bilinear line to one by a scalar. Its stabilizing similitudes
can likewise be normalized on that line, leaving exactly
the moving norm-one torus. The measure assertion under lifting
to the linear chart is \eqref{pi:twisted-transfer-3}.
Indeed Haar disintegration by squares has the image of the
units of mass one in the square-class quotient. Equivalently
first integrate a linear test along the scalar with quotient
ambient measure, then vary the paired coefficients relative
to the line. The variables on the pairs are changed by
multiplication by that scalar, preserving their multiplicative
measures. This gives the projective test with the same
moving measure. A trace of trivial central character factors
through this integral. Counting square classes separately
at two would give the wrong measure.

For the indicated hyperspecial classical charts a ramified
negative discriminant contributes zero in the even linear,
symplectic and even orthogonal rows whenever the weight
varies by the selected norm characters. Indeed scale a
linear form by a unit or conjugate the isometry group by
an integral similitude of that multiplier. Such similitudes
exist on the hyperbolic planes and on the unramified norm
plane by surjectivity of the norm on units. They preserve
the torus coordinates, the Cartan cosets and the measure,
and multiply the weight by the discriminant of the negative
fields evaluated at the unit. Take a unit with value $-1$.

\begin{lemma}[Passage of the spherical identity]\label{iit:good}
Take an unramified endoscopic datum with hyperspecial
normalization as in \cite[\S\S2.7--2.8]{piLMW},
\cite[\S1]{iitLW}, including the unramified character
condition on the fixed center. On free regular charts as
above suppose the absolute weights, with the toral factors
removed as in \eqref{iit:jac}, agree on sufficiently close
mixed-characteristic fields with the same ordered embeddings.
Then the spherical identity holds on these charts for the
entire Satake algebra, including its polynomial filters.
\end{lemma}
\begin{proof}
\emph{Step 1: copying the test.} Fix a regular value, a small ball
about it and one spherical test function. Copy the finitely many Cartan functions, with the
same normalized Satake transforms. Indeed in the constant
term of a fixed double coset the torus coordinates range
over the finite weight bound. For each of them the radical
coordinates are bounded by the matrix and inverse bounds
in a faithful integral representation, since the radical
is closed. Membership is constant on sufficiently small
congruence boxes by compact openness. The counts agree on
the copied boxes by smoothness of the unramified models,
or by testing the Cartan inequalities on the highest
weight lattices after unramified splitting. For the latter
test take the matrix norm in each fundamental direction
up to a positive multiple, including a basis of the central
characters. On a Cartan representative the norms give
the extremal weights and integral left and right factors
preserve them. This also proves agreement on the target
after Satake restriction.

\emph{Step 2: copying the density.} For a fixed ordered component
compute the weighted density by
\eqref{iit:jac}. On a compact support the calculation copies
at finite precision. In detail the double coset is covered
by finitely many translates of compact congruence charts.
On the fiber use a nonzero transverse minor in each, and
shrink to boxes where Hensel inversion gives the invariant
coordinates and complementary variables, with constant
absolute Jacobian. The same inverse radii work on close
fields since the valuations of the chosen minors are fixed.
After disjoint refinement the compact complement misses a
smaller ball, a condition detected by finitely many
congruences. Thus no new box over that ball is lost.
The densities agree by the comparison of weights in the statement.
The root products and the transverse Jacobians are fixed
absolute values there. In the mixed formula the toral
determinant on the moving quotient cancels the Jacobian of
the norm on the fixed torus. Indeed on a permutation cycle
of size $m$ the two square-root factors are each $|m|^{1/2}$
and the norm is the $m$-th power on that direction.
This cancellation takes place before reduction.
Apply the characteristic-zero spherical theorem cited above
to the copied identity. The comparison is pointwise in the
regular value and requires no uniform bound on the depths
of the tori occurring in a spherical test.
\end{proof}

\subsubsection{Separation on the regular open set}\label{iit:regopen}

The trace comparisons below are made with test functions supported on
regular elements. The following lemma shows that nothing is lost:
such test functions already separate the characters of any finite list
of irreducible representations, and the same holds for twisted traces.

\begin{lemma}[Separation by regular test functions]\label{iit:cutoff}
Let $G$ be a connected reductive group over $K$ and $U$ a dense open
subvariety stable under conjugation.
\begin{enumerate}[(i)]
\item For a finite list of pairwise inequivalent irreducible
representations, test functions in $C_c^\infty(U(K))$ take arbitrary
prescribed traces on the list.
\item The same holds for the traces with a chosen invertible cyclic
intertwiner, for a fixed character of finite order pulled back from a
torus, on the representations fixed by the twist by that character.
\item Reflection-invariant test functions in $C_c^\infty(U(K))$ take
arbitrary prescribed values on the sums of the untwisted traces over the
reflection orbits. For traces with an inserted intertwiner the same
holds for the coinvariants of the induced action of the reflection on
the space of traces; this action includes its action on the
intertwining lines at the fixed points. Here the span includes the
reflected traces, with the twisting character transported as well, and
one representative is taken of each intertwining line. The orbit sums
in the untwisted assertion are taken on the resulting list.
\end{enumerate}
\end{lemma}
\begin{proof}
The point is that a trace on the list is determined by its restriction
to $U$. Near a singular element the traces are controlled by a cutoff
in a discriminant function. On cosets that are compact modulo the
center this cutoff is Lemma~\ref{pi:compact-cutoff}, and in general it
descends to a Levi subgroup through the Jacquet module; inserted traces reduce to untwisted traces
on a reductive cover.

\emph{Step 1: reduction to injectivity.} It suffices to show that
restriction to $U$ is injective on the span of the given traces.
Indeed, before the test functions are restricted we can interpolate by
Lemma~\ref{iib:square}, taking one common detecting level in the
kernel of the twist and using the inverse intertwiner on the chosen
matrix block. For a reflection we first intersect $U$ with its
translate and then average the test functions. A trace on which the
reflection acts by $-1$, possibly through its action on an
intertwining line, disappears in this average; this is why (iii)
concerns coinvariants.

The interpolation holds on all the intertwining lines at once. Indeed
the intertwining operators for distinct twisting characters on one
irreducible representation belong to distinct character spaces for
conjugation, so they are linearly independent. Their restrictions
remain independent on a sufficiently large common space of fixed
vectors, since otherwise the decreasing kernels of the restriction maps
on their finite span would have nonzero intersection. The matrix trace
pairing at that level therefore interpolates on all these lines
simultaneously, and the image after averaging is the dual of the
coinvariants. For the restriction argument we prove, for each trace
separately, that the contribution of the locus $|d|\le r^{-n}$ tends to
zero for every fixed test function, where $d$ is the function of
Step~2. Taking a product, we may use the same $d$ for the reflected
lists.

\emph{Step 2: cosets compact modulo the center.} First consider
untwisted traces. We shrink $U$ to the locus $d\ne0$ of a nonzero
invariant regular function $d$ divisible by a regular discriminant and
with strongly regular nonvanishing locus; the invariant product defining
it includes the exclusions of the fixed loci of the nonidentity Weyl
elements. Such a function exists: on the strongly regular torus locus the
complement is cut out by invariant equations, obtained by taking
products over the Weyl group and descending, and clearing the
denominators of the discriminant gives $d$. On a compact coset as in
Lemma~\ref{pi:compact-cutoff} the assertion follows by cutting off at
$|d|>r^{-n}$ and letting $n$ tend to infinity. Every element bounded
modulo the center has such a coset as a neighborhood: its cyclic group
fixes a point of the reduced building and normalizes a compact open
subgroup there, and its image modulo the split central lattice has
compact closure.

\emph{Step 3: the Jacquet identity.} Now let $g\in G(K)$ be arbitrary,
and let $MN$ be its contracting parabolic subgroup, with $g\in M(K)$
bounded modulo the center of $M$. It can be formed from the valuation
vector of a power of $g$ in the connected torus generated by its
semisimple powers, after clearing the denominators of the vector; the
centralizer of that vector is $M$. We use the product groups
$H_j=N_jM_j\bar N_j$ of \S\ref{pi:cyclic-pairs} for the identity
automorphism. For $m\in gM_{j_0}$ and $j\ge j_0$ the element $m$
normalizes $M_j$, contracts $N_j$ and inversely contracts $\bar N_j$,
with strict improvement after a bounded number of steps. Writing $e$
for probability averaging, we claim that
\[
  \tr(\pi(m)e_{H_j})=\tr(\pi_N(m)e_{M_j})
\]
for the unnormalized coinvariants $\pi_N$ on $V_N$. First, the map
$V^{H_j}\to V_N^{M_j}$ is onto: lift a basis, average by $M_j$,
translate by a common large positive power of $m$ to obtain
$\bar N_j$-invariance, and average by $N_j$; the images still span,
because $m$ acts invertibly on the target. Second, on the source
$(e_{H_j}\pi(m))^h=e_{N_j}\pi(m^h)$, by the product decomposition and
contraction, and this operator is nilpotent on the kernel of the map
along the indicated sequence of powers, since a finite basis of that
kernel is killed by averaging over $m^{-h}N_jm^h$ for large $h$. This
proves the claim.

\emph{Step 4: descent of the cutoff.} The identity of Step~3 also
compares the two traces with any locally constant invariant cutoff
inserted. To see this, consider the map
\[
 (mN_jm^{-1}\bar N_j)\times mM_j\longrightarrow mH_j,\qquad
                   (a,l)\longmapsto ala^{-1}.
\]
It is an analytic product chart preserving the normalized measures. On
the scaled root lattices its differential has the diagonal blocks
$1-\operatorname{Ad}m$, $1$ and $\operatorname{Ad}(m^{-1})-1$, using
$mN_jm^{-1}$ for the first coordinate; these are invertible by
contraction, and after shrinking once the remaining error is strictly
contracting. Let $D$ be an invariant distribution and pull it back by
the submersion $(x,l)\mapsto xlx^{-1}$ on $G(K)\times gM_{j_0}$. Left
translation in $x$ shows that the pullback is Haar measure times a
distribution in $l$, and right translation by $M_{j_0}$, accompanied
by its conjugation on $l$, shows that this distribution is conjugation
invariant. Passing to the displayed chart therefore integrates out the
redundant variable in $M$. The Jacobian relative to the product Haar
measures has constant absolute value on the chart, since the two root
determinants have constant absolute values there. Hence the resulting
distribution in $l$, in Haar density coordinates, is determined by its
normalized averages on the cosets $m'M_{j'}$ for $m'\in mM_j$ and
$j'\ge j$. Each such average uses precisely the corresponding chart on
$m'H_{j'}$, so by Step~3 these are the averages of the unnormalized
Jacquet character. Consequently a cutoff in $d$ on the coset $mH_j$
pulls back to the same cutoff on the Levi coset. The restriction of
$d$ to $M$ is nonzero, since $M$ contains a geometric maximal torus,
and Lemma~\ref{pi:compact-cutoff} on $M$ proves the assertion on this
coset.

More explicitly, on the displayed chart put
\[
  f_M(l)=\int_{mN_jm^{-1}\bar N_j} f(ala^{-1})\,da,
\]
with the normalized product measure. This is a fixed smooth function on
$mM_j$. In the normalized density coordinates above, the pullback of the
trace is Haar measure in $a$ times the Jacquet distribution in $l$.
Hence its value with the omitted part of the cutoff inserted is the
Jacquet distribution evaluated on $f_M{\bf1}_{|d|_M\le r^{-n}}$, up to
the fixed ratio of Haar volumes, where $|d|_M(l)=|d(l)|$. Here $m$
normalizes $M_j$, and some positive power of $m$ belongs to $A_M(K)M_j$,
where $A_M$ is the split center of $M$, by compactness modulo the
center. The nonvanishing locus of $d|_M$ is strongly regular in $M$,
since a strongly regular element there has the same centralizer torus
in both groups. Lemma~\ref{pi:compact-cutoff} therefore gives the
convergence for every test function supported on the chart. For a
general test function, take a finite clopen partition of its support
subordinate to a finite cover by such charts, and sum.

\emph{Step 5: inserted traces.} Finally let $I$ be the cyclic
intertwiner and $\eta$ the character. If $d_0$ is the order of the
twist, then $I^{d_0}$ is a nonzero scalar by Schur's lemma, so $I$ is
semisimple. Conjugation by $I$ shows that
the inserted trace vanishes off $\ker\eta$, and on this open subgroup
it is the sum of the untwisted traces on the eigenspaces of $I$,
weighted by the eigenvalues.

We realize $\ker\eta$ by a torus cover, following the proof of
Lemma~\ref{iib:cyclictori} over $K$. Write $\eta=y\circ\phi$ with
$\phi\colon G\to S$ a homomorphism to a $K$-torus and $y$ a character
of $S(K)$. We may take $y$ of finite order. Indeed, $y$ is trivial on
an open compact subgroup $S_0$ of $S(K)$, and $S(K)/S_0$ is a finitely
generated abelian group. The character induced by $y$ on the subgroup
$\phi(G(K))S_0/S_0$ has finite order, since $\eta$ has finite order,
so it extends to a homomorphism from $S(K)/S_0$ to the divisible group
of all roots of unity. The image of this extension is finitely
generated, hence finite, and we replace $y$ by it. By reciprocity for
tori the class of $y$ in $H^1(W_K,\widehat S)$ is then torsion. If its
order divides $c$, the sequence of $c$-th powers on $\widehat S$ gives
a representative with values in $\widehat S[c]$. This cocycle and the
action on $\widehat S$ factor through a finite Galois quotient
$\Delta'$ of $W_K$, since together they give a continuous homomorphism
to a finite semidirect product. Put $\Lambda=X_*(\widehat S)$ and
$J=\ker(\Z[\Delta']\to\Z)$. The exponential and augmentation sequences
turn the class into an extension of $J$ by $\Lambda$; taking it as the
sequence of cocharacter lattices of the dual exact sequence gives a
surjection $q\colon T_y\to S$ whose kernel is a torus. The component
group of the fixed points of the dual of this kernel is
$H^1(\Delta',J)=\Z/|\Delta'|\Z$, and the boundary of a generator is the
class of $y$ up to sign. By inflation, exactness and local reciprocity,
the characters of $S(K)$ trivial on $q(T_y(K))$ are exactly the
elements of $\langle y\rangle$. The image $q(T_y(K))$ is open, by
smoothness, hence closed, so by duality it equals $\ker y$. The same
construction applies to the transported characters in~(iii).

We pull back by the fiber product $G\times_ST_y$. It is a reductive
group mapping smoothly to $G$, and its image on $K$-points is
$\ker\eta$.
The representations in this sum are admissible and of finite length
there, by restriction to a subgroup of finite index and openness of
the surjection onto its image. Test functions lift by local sections
and probability densities in the kernel, and the preimage of $U$ is
dense. On the cover we use the pullback of the same function $d$. The
kernel of the cover is central and toral, so a lift of a strongly
regular semisimple point has a torus as its centralizer, and the cutoff
commutes with lifting the test function. The individual limits proved
above therefore apply to every linear combination of the inserted
traces, and the assertion for untwisted traces on that reductive group
finishes the proof.
\end{proof}

\subsubsection{Absolute factors on the classical charts}
\label{iit:weights}

We now specify the transfer factors used in the inversion of
Proposition~\ref{iit:inverse}. Only their values on free components of
the regular set are needed. We take a single global additive
character, the pinned splittings and the identifying right torsors of
\S\ref{pi:classical-transfer}, and we keep the Whittaker
epsilon factor of the virtual torus in each transfer. Write $\kappa_i$
for the quadratic norm character of $E_i/E_i^+$, trivial for a split
pair.

\begin{lemma}[Relative factors and the form condition]\label{iit:formweights}
For the isometry rows and the twisted linear rows of
Proposition~\ref{iit:inverse}, the relative factor of a change $(u_i)$
of the trace coefficients is $\prod_{i\in I}\kappa_i(u_i)$ on the
selection $I$. The absolute weights have product one on a rational
reference, and at good data they satisfy the comparison of
Lemma~\ref{iit:good}. For the orthogonal rows the form condition is the
product of \emph{all} the norm signs relative to a fixed model, with
the discriminant and the separate line prescribed. For hermitian forms
it is the corresponding determinant condition.
\end{lemma}

\begin{proof}
The form condition is a statement about torsors, proved with the spin
boundary; the relative factors are read off from explicit formulas for
the transfer factors; and all of it is copied to close fields of
characteristic zero at fixed precision.

\emph{Step 1: the form condition.} In dimension at least three the
boundary of the spin cover identifies the pointed set of torsors under
the special orthogonal group with $\operatorname{Br}[2]$, locally and
globally. Indeed the abelianization complex is $\mu_2[1]$, in flat
cohomology, by
\cite[Proposition~2.1]{DHfun}. In odd dimension at two we fix the nonisotropic
generator of the radical. In even dimension a choice of orientation
gives the torsor, and a rational symmetry exchanges the two choices.
Above the norm-one torus the spin cover has cocharacters of even
coordinate sum, hence is the pushout of the individual squaring covers
by the product of their kernels. On one norm-one factor its boundary is
the cyclic algebra of the ratio of coefficients. This follows by
putting the covering torus in the restriction of scalars and using
$z\mapsto z/\bar z$, which restricts to squaring. Corestriction gives
the stated product, also at two. For a plane we use the norm sequence
itself. For hermitian spaces the determinant changes by the norm from
the fixed algebra, so the projection formula gives the same product. In
both cases the local requirements suffice globally, by Brauer
reciprocity and the cyclic norm theorem. A nonsplit factor can realize
either local value, and the completely split list is hyperbolic off
the compulsory line (\S\ref{pi:twisted-transfer-s1}). This proves existence on the quasi-split
\emph{children} used for reverse lifting, that is, on the smaller
quasi-split groups in terms of which the diagonals of
Proposition~\ref{iit:inverse} are written.

\emph{Step 2: the isometry and even linear rows.} Write $Q$ for the
monic moving polynomial (\S\ref{pi:twisted-transfer-s1}), reciprocal of
degree $2n$, and $Q_\pm$ for its
two factors. In the coordinates of \cite[\S\S1.6--1.10]{piWa2}, write
$\eta$ for the pinned top pairing, $a$ for the bilinear coefficient of
the twisted row, and $c$ for the quadratic coefficient or for the skew
trace coefficient, as appropriate. In the splitting normalization the
arguments of the selected norm characters are
\[
\begin{array}{c|l}
 \text{odd quadratic} &-\eta c\,Q'(y)Q(-1)y^{1-n}(1+y)/(y-1)\\
 \text{even quadratic}& \eta c\,Q'(y)Q(-1)y^{1-n}(1+y)/(y-1)\\
 \text{alternating}&-\eta c\,Q'(y)Q_-(-1)y^{1-n}\\
 \text{even linear}&\eta a^{-1}Q'(y)Q(-1)y^{1-n}(1+y)\\
 \text{odd projective}&a^{-1}Q'(y)Q(1)y^{1-n}(y-1).
\end{array}
\]
In the odd projective row the additional twisting character of the
odd linear formula is trivial, and we take the compulsory line with
coefficient one. In the alternating row the replacement of $Q(-1)$ by
$Q_-(-1)$ records the correction calculated in Step~3. Equivalently one
can use the splitting cocycle, the root factors and the torus character of
\S\ref{pi:classical-transfer-s1}. In particular the alternating row
uses the embedding $(\delta_-z_+)\oplus z_-$ with $\delta_-=\det z_-$.
We explain the factor $\delta_-(Q_+(-1))$ relative to the expression
with the full $Q(-1)$.

\emph{Step 3: the Lie factor and the alternating row.} In the
calculation in characteristic zero put $X_i=2(y_i-1)/(y_i+1)$ and
$h_i=(1+y_i)/2$. The Lie factor on a selected field has argument
$-\eta c P'_X(X_i)$, where $P_X$ is the characteristic polynomial.
Indeed on the pinned opposite regular section the cyclic vector pairs
to zero through degree $2n-2$, and to $-1/\eta$ modulo squares in
degree $2n-1$, by the reciprocal simple entries. Lagrange interpolation
gives this factor on the section, and the torus pairing gives its
variation. Since
\[
 P'_X(X_i)=4^{2n-1}Q'(y_i)/
                  ((1+y_i)^{2n-2}Q(-1)),
\]
this gives the full polynomial modulo norms. For the group quotient
each extra root $e_i+e_j$ in signed coordinates (including $i=j$)
contributes the root character on $h_ih_j$, by dividing $\alpha(y)-1$
by $d\alpha(X)$. We pull the character of the two torus embeddings
back by $h/\bar h$. On a signed coordinate we put that line first in
both pinned orders; its stabilizer has pinned entry one there. In the
coset product of \cite[\S2.4]{piWa2}, the factors involving this line
run through each orbit of incident positive roots under its
stabilizer. Multiplying over the orbit is transfer of the root
character to the stabilizer of the line, once for each incidence and
twice for a long root. Thus the quotient of embeddings cancels
precisely the preceding root factors. The remaining entry is $\delta_-$
on the positive block. Its value is $\delta_-(\prod_{i\in +}h_i)
=\delta_-(Q_+(-1))$, since $2^{\deg Q_+}$ is a square. The norm
projection formula changes $Q(-1)$ to $Q_-(-1)$. For instance,
adjoining $u,u^{-1}$ on the positive side changes the extra factor by
$\delta_-(u)$, the required twist of the linear Levi subgroup. The odd
middle entry is twisted as well.

\emph{Step 4: the unitary rows.} For a quadratic field $E_0/K$, write
$\beta$ for the embedding character restricting to its quadratic
character. In sizes $a_+,a_-$ the exponents on the ordered blocks are
$(a_-,a_+)$ on the unitary group and $(a_-,a_++1)$ on the twisted
restriction of scalars. For the monic conjugate reciprocal polynomial
$P=P_+P_-$ we include the corresponding powers of
$\beta(P_\pm(0)/P_\pm(-1))$. The ratio of each argument to its
conjugate is the block determinant; in particular the direction of the
twist is fixed on the split components. With $A=P'(y)/P(-1)$ the
negative arguments in the even and odd cases are, respectively,
\[
\begin{array}{c|cc}
 & n\ {\rm even} & n\ {\rm odd}\\
 \text{unitary}&-\eta c A y^{1-n/2}&-\eta c A y^{(1-n)/2}(1+y)\\
 \text{twisted}&-\eta a^{-1} A y^{1-n/2}(1+y)&
                    -\eta a^{-1} A y^{(3-n)/2}.
\end{array}
\]
Here the twisted base coefficient is normalized to one. These are the
two unitary rows of \cite[\S1.10]{piWa2}. Using a different embedding
character changes both the list and this determinant factor. The
transfer of the whole positive linear block uses no twist. Globally such
a $\beta$ of finite order exists, by extending off the closed subgroup
of idele classes of the ground field: first kill a sufficiently small
open subgroup of the compact degree-zero subgroup, then extend on a
finitely generated abelian quotient.

\emph{Step 5: product one.} These formulas give the asserted relative
signs, and the central action on the even linear row by norm
projection. They have product one on rational data, by reciprocity.
The virtual pinned tori here have differences of characters which are
sums of quadratic characters minus trivial ones, so their global
epsilon factors are one, by the quotient of the two functional
equations of zeta functions. The quotient of normalizations in the
even orthogonal case retains the local factor for
$\delta_{\rm parent}-1$. The product of the Kottwitz signs is one by
the form condition of Step~1. Thus these computations apply also to
compositions through an intermediate stable row.

\emph{Step 6: copying and good places.} All the evaluations just made
are comparisons at fixed precision on a sufficiently small
neighborhood of each regular invariant. In characteristic two we lift
the quadratic polynomial, using $c/2$ in the symmetric bilinear
formula, so that the factor two has already canceled. In the odd case
with a radical line, we lift the even polar block and choose the value
on the line by the determinant equation. It tends to one with the
radical normalized, since in the residue characteristic the change of
determinant is the ratio of the two even Pfaffians. In the isometry
equations we keep the even quadratic coefficients, the polar cross
terms and the determinant; the last norm equation follows over the lift
by taking determinants. The retained Jacobian is onto, by
nondegeneracy of the even block and variation of the last coordinate.
For the even quasi-split pinning we use the norm plane with end vector
of norm one; the two middle steps give $-2$, canceled by the extreme
pairing $1/2$. In equal characteristic two a skew coefficient on a
quadratic factor is an arbitrary element $c$ of the fixed algebra. To
lift it, choose $u$ of trace one and lift $u$ and $c$, keeping trace
one by the surjectivity of the trace map of the separable algebra.
Then $\widetilde c(\widetilde u-\overline{\widetilde u})$ is skew, its
second factor is a unit, and it reduces to $c$, since $u-\bar
u=\operatorname{Tr}u=1$ in characteristic two. Away from two we lift a
skew coefficient by taking the skew part of a lift. The maps
$a\mapsto a/\bar a$ and the
relative norm are smooth. Their images on small boxes, the norm
classes, the separable paired fields and the values of the characters
of finite conductor therefore agree on the copies. This includes the
Gauss sums for the factors of the virtual tori. All these assertions
use one fixed separable algebra at a time. In the twisted unitary row
the two components have their product as invariant after splitting,
and exchange gives the usual root determinant. The toral factors cancel
as in Lemma~\ref{iit:good}. At good places one may check the
unramified normalization on an integral regular reduction with
distinct roots, after adding to $P$ the finitely many places with small
residue fields. On the unramified tori the unit class then has value
one with the integral pinnings. At a split place the exchange test
function is convolution on the two components, and the normalized
constant term gives precisely the restriction of the list with its
determinant characters. This proves the asserted spherical and
translation comparisons.
\end{proof}
\space
\space
\subsection{Separating a classical trace}\label{iit:diagonal}

Here we give the diagonal and scalar calculations for the classical
projection of Proposition~\ref{iib:classicaltrace}. We first compute
with orbits, then isolate the automorphic discrete trace, and finally
identify its characters at $s$. Proposition~\ref{iit:inverse} inverts
the geometric diagonals, Lemmas~\ref{iit:leading}
and~\ref{iit:filter} extract the automorphic trace at a moving split
place, and Lemma~\ref{iit:sorting} computes the scalar of the regular
reversal. The characters at $s$ are identified in
\S\S\ref{iit:pointed}--\ref{iit:innerordinary}:
Lemma~\ref{iit:sccomparison} proves the Whittaker-normalized comparison
on the simply connected cover, Lemma~\ref{iit:column} computes the
transfer of a stable character at a lift of $s$,
Lemma~\ref{iit:whole} the twisted linear character of a whole block,
and Propositions~\ref{iit:puretrace}, \ref{iit:spinordinary},
\ref{iit:unitaryinner} and~\ref{iit:vectortotal} give the automorphic
trace without multiplier on quadratic, symplectic and hermitian spaces,
on the spinor similitude groups and on the inner forms.

We use $B,C,D^\delta$ for odd special orthogonal, split symplectic
and even special orthogonal, respectively, and ${}^2\!A$ for a hermitian
space group of rank $n$. The superscript is the signed
discriminant character. We use $M_b,N_a$ here only for the twisted
even linear group of size $2b$ and twisted projective odd linear
group of size $2a+1$, with the pinned inverse transpose. Write
$L_j$ for the twisted linear group of size $j$ over the quadratic
field, with conjugate inverse transpose. A trace $T$ uses the
diagonal and $T_{A,B}$ denotes its product on the
\emph{ordered} restrictions of the test functions, allowing sums.
For $D$ we use the full outer test function on a quadratic space.
For the auxiliary twisted linear diagonals we use the quotient
by the split center \emph{fixed by the twist}, of rank zero
on $M_b,L_j$; in particular we use the full linear quotient
in even size and the projective one for $N_a$. Central lattices used
to parametrize discrete inducing data are accompanied by the degree
variables for the deleted directions of the lattice; omitting such a
variable would change the determinant of the Weyl terms.

\begin{remark}[Normalizations of the trace]\label{iit:local}
We use the following conventions and analytic results.
\begin{enumerate}[(i)]
\item At the places of $P$ we use the regular norm charts, with the
normalized orbital integrals. In reciprocal field coordinates a change
of the trace coefficient $c$ multiplies the transfer for a selection by
the product of the selected quadratic norm characters of the changes.
We use the absolute factors of product one at a rational reference,
the scalar action of the discriminant selected on $M$, and the factors
of the pure forms. These conventions apply also to the intermediate
stable restrictions in the inversion.
Lemmas~\ref{iit:density}, \ref{iit:good} and~\ref{iit:formweights}
give the assertions on regular charts, on translations and on
spherical functions for the same embeddings. For $C_a,D_b^\delta$
these include the $\delta$-twist on the full odd list, middle line
included.
\item We use the trace formula with these measures, the discrete
decompositions at finite level of the Levi subgroups, and the unitary
regularity of the intertwining operators entering the fine expansion
\cite[Theorems 7.1.1 and 11.3.1, Propositions 14.4.2--3 and \S14.5]{LL},
with the intertwining operators of \cite[\S\S5.2--5.3]{LL}. The
normalized Jacquet trace is used for the moving translation. At the
split place we use the unramified principal series, the geometric
lemma and its Iwahori comparison with the normalized Jacquet module.
On an irreducible spherical representation fixed by the twist the local
operator is normalized on its spherical line, retaining the global
scalar; for a prescribed Whittaker normalization on the linear group
this uses its spherical comparison.
\item For sorting rows we use linear induction by stages, the cocycle
and Eisenstein functional equations, the unfolded Whittaker coefficient
with unramified factors $L(1+z_i-z_j,\tau_i\otimes\tau_j^\vee)^{-1}$,
the spherical intertwining integral and convergence for strictly
ordered tempered data, together with irreducibility of the unitary
products on the linear group and the usual realization of the
Langlands quotient by the long intertwining map.
\end{enumerate}
\end{remark}

\begin{proposition}[Diagonal inversion]\label{iit:inverse}
With the normalizations of Remark~\ref{iit:local}, the
large-translation geometric diagonals satisfy
\begin{align*}
 T_B &\equiv 2T_{M_n}^1+
                 \sum_{a+b=n,\ ab>0}T_{M_a^1,M_b^1},\\
 T_C &\equiv T_{N_n}+
                \sum_{a+b=n,\ b>0,\ \delta}T_{N_a,M_b^\delta},\\
 \tfrac12 T_{D^\delta}
     &\equiv 2T_{M_n}^{\delta}+
       \sum_{\substack{a+b=n,\ ab>0\\\delta_+\delta_-=\delta}}
                          T_{M_a^{\delta_+},M_b^{\delta_-}},\\
 T_{{}^2\!A} &\equiv 2T_{L_n}+\sum_{a+b=n,\ ab>0}T_{L_a,L_b}.
\end{align*}
In the first row the errors contain a nonempty automorphic $D$
block, in the next two a nonempty automorphic $B$ block and in
the last an automorphic unitary block of the opposite conjugate
symmetry after embedding. Omit a split plane as a stable
elliptic $D$ block. A rank zero $N$ is the unit.
\end{proposition}
\begin{proof}
\emph{Step 1: the rational factors.} Choose distinct integral
translation coordinates $kl_i$ with no nonempty zero signed subsum
of the $l_i$, allowing a common multiple to lift the translations.
For a reciprocal invariant the $l_i$ are positive, in the reciprocal
coordinates. In the unitary case, with a conjugate reciprocal
invariant, the $l_i$ are the entries on one split component, of
either sign, and its partner carries the opposite entries in the
prescribed order. The direction
of $(l_i)$ in its chamber is chosen in Lemma~\ref{iit:filter}. For a
rational irreducible factor of the reciprocal invariant, the
valuation of its constant term away from the split place is bounded
independently of $k$ and supported on a fixed set. The product
formula forces each pair to be taken together for large $k$.
In the unitary case compare the subsets $J,J'$ at the two
components, whose valuations are opposite. The contribution of the
constant term at this split place, in units of its degree, is
\[
        k\Bigl(\sum_{i\in J}l_i-\sum_{i\in J'}l_i\Bigr).
\]
The remaining contribution is bounded, so for large $k$ this sum
vanishes. After cancellation of the common indices it is a signed
subsum, hence $J=J'$, and a common root identifies the factor with
its conjugate reciprocal. Thus the rational factors are nondegenerate field
spaces, with a possible separate line. In characteristic two
the radical line of an odd quadratic space is nonisotropic.
An invariant totally isotropic flag is impossible. The same
argument on the return of a duality rules out twisted
parabolic kernels, since the first space in the flag would
be orthogonal to itself. Parabolic radical translations
preserve the diagonal block polynomial.

\emph{Step 2: lattices and convergence.} At fixed $k$ the bounds on
its coefficients give finitely
many polynomials by adelic discreteness. Off a finite set
the generated order is maximal \'etale. In the odd quadratic
case we first split off the separate line. Outside a further
finite set the moving polynomial has unit value at $1$ and the
prescribed generator of the line has unit quadratic value. The
projector onto the fixed line is then integral, by the Chinese
remainder theorem, and a stable lattice is the sum of its
intersections with the line and with its complement. On a
perfect stable lattice the generator on the line has unit
quadratic value: in odd characteristic because the two
summands are orthogonal, and in characteristic two, where the
line is the radical of the polar form, because perfection means
a unit quadratic value on the line and a perfect polar pairing
on the complement. This generator differs from the prescribed
one by a unit, so there is no choice of lattice on the line.
On the moving algebra a perfect stable lattice is an ideal.
Duality imposes even valuation of the coefficient on an inert
field and determines the
second valuation on a split pair from the first. Thus only
unit norm classes occur and the lattices are one orbit under
the local torus. The anisotropic norm-one tori have compact
adelic quotient. This gives absolute convergence by unfolding
with absolute values. A projective form in odd linear size
can be scaled to fix its line coefficient. A further scalar
preserving this condition up to isometry is a square, already
a norm. The rational lift uses Hilbert 90.

\emph{Step 3: the Fourier expansion.} Fix $r$ paired fields. Relative
Brauer reciprocity for each
quadratic extension identifies the rational trace coefficients
modulo norms with the local tuples whose norm signs multiply
to one, separately on each field. Impose at the same time
the local conditions on the trace form, sufficient globally
by the Hasse principle. With $v(T^\vartheta)$ the volume of the
stabilizing torus of \S\ref{iit:orbitals} and $A_{I,v}$ the local
integral signed on the negative fields $I$, the unfolded expression is
consequently
\begin{equation}\label{iit:fourier}
       2^{-r}v(T^\vartheta)\sum_{I\subseteq\{1,\ldots,r\}}
                                      \prod_v A_{I,v}.
\end{equation}
Indeed expand the $r$ indicators by Fourier inversion. At
a rational choice of coefficients the extra constants multiply
to one, and their variations are exactly the signs of
Lemma~\ref{iit:formweights}.
The formula gives zero also when no rational tuple exists.

\emph{Step 4: the stable sums.} Write $\mathcal S$ in the following
display for the unsigned sum over fields with weight
$2^{-r}v(T^\vartheta)$, multiplied by two on a nonempty $B$, $D$ or
unitary child, per orientation. The splitting of volumes and
Lemma~\ref{iit:formweights} now give, with positive ranks on proper
ordered splits,
\[
\begin{aligned}
 T_B&=\mathcal S_B+\tfrac14\sum \mathcal S_{B_a,B_b},&
 \tfrac12 T_{D^\delta}&=\mathcal S_{D^\delta}
             +\tfrac14\sum_{\delta_+\delta_-=\delta}
                         \mathcal S_{D_a^{\delta_+},D_b^{\delta_-}},\\
 T_C&=\mathcal S_C+\tfrac12\sum_{b>0,\delta}\mathcal S_{C_a,D_b^\delta},&
 T_{N_n}&=\mathcal S_C+\tfrac12\sum_{b>0}\mathcal S_{C_a,B_b},\\
 T_{M_n}^\delta&=\tfrac12{\bf1}_{\delta=1}\mathcal S_B+
          \tfrac12 \mathcal S_{D^\delta}+\tfrac14\sum \mathcal S_{B_a,D_b^\delta}.
\end{aligned}
\]
Here empty and full selections on a quadratic space
have equal product by the form condition, and the two
orientations give equal terms on the indicated tests by
rational reflection. An ordered split is counted once for
each assignment of fields since the generator distinguishes
the factors. In the last row project by scalar translations
using the character $\delta$. Indeed the allowed
discriminants lie in a finite ray group by the compact
regular chart argument of \S\ref{iib:classical}, applied
also to all sublists. Choose ideles outside $P$ and
the moving place representing the dual of this finite
character group. Their scalar action filters the chosen
discriminant in \eqref{iit:fourier} and fixes precisely the
desired character among the surviving linear central
characters.

In more detail, we add to $P$ every place where a model is bad, and at
each place of $P$ we bound the conductors of all factors of the
original polynomials and of the determinants of all target sublists.
The image of each subsequent transfer is kept inside these original
compact sets, by subdividing into rectangles before taking exterior
products; thus no new subfactor occurs. Outside $P$ a ramified
selected character has average zero, by the unit action of
\S\ref{iit:orbitals}. The degree-zero part of the ray class group is
finite and the degree group is cyclic, so the group $\Delta$ of
quadratic characters with these bounds is finite. By Chebotarev's
theorem we choose the moving place split in the corresponding fields,
and the representatives of $\Delta^\vee$ away from it. At incidence
all the possible determinants belong to $\Delta$. The scalar filter
acts on the full linear test functions, so it remains in force in
every subsequent elimination. This does not require the group of
quadratic characters ramified only at places of $P$ to be finite.

\emph{Step 5: solving.} For $C,D$ solve the $N,M$ rows for
$\mathcal S_C,\mathcal S_D$ and resolve the remaining $\mathcal S_B$
by the automorphic $B$ row; each error retains a nonempty $B$. For $B$
solve the $M^1$ row for $\mathcal S_B$,
retaining $D$ in each error and resolving the smaller ranks
by the automorphic rows. This proves the first three assertions.

For ${}^2\!A$ the same indicator gives the unsplit stable value
and a quarter of the ordered proper values. For $L_n$
the two whole choices have coefficient $1/2$ each and a
proper pair has coefficient $1/4$. The whole negative
choice has the opposite conjugate sign. In a split of ${}^2\!A$
the two embedding characters have exponents $b,a$ in a
character restricting to the quadratic character. Hence a
subblock of size $j$ acquires the parity change $n-j$ by
telescoping. Solve for each stable child of ${}^2\!A$ once from
the positive whole choice of the linear identity. Resolve
the subtractions using quasi-split unitary diagonals
and descending ranks. A descendant of the negative child
still has the opposite symmetry. The coefficients are
$2$ and $2\cdot2/4$, as asserted.
\end{proof}

\begin{lemma}[The leading term at the moving place]\label{iit:leading}
We use the normalized Jacquet trace of Remark~\ref{iit:local}(ii).
For the unramified classes at a
split place sufficiently near the identity in the arithmetic
topology, the largest
Jacquet weights, with their full multiplicities including enhancements,
are on the irreducible spherical representation. For a fixed pinned toral
placement the trace on this sector counts the fixed
labeled Weyl orderings, with coefficient one each. The
assertion includes the split pinned order-three component.
\end{lemma}
\begin{proof}
\emph{Step 1: the place.} Choose the place by Chebotarev's theorem,
imposing also splitting
in the fixed finite extensions. For the finite-kernel
standard maps one may work near a central preimage of
one. Indeed the fibers on the placed tori are finite
and the inverse images of one are in the central
kernels. For sums of standard lists apply this to each
placed block. In a central cover by a simply connected
derived group times a torus choose a lift near a central
lift. A Weyl element stabilizing the point must stabilize
this lift, by separation from the other translates by
the finite kernel. Its centralizer is connected because
the Weyl stabilizer upstairs is generated by the
reflections with root value one. The same holds for
the unitary part on the Levi of equal real weights.
Indeed in that Levi the real part is central.

\emph{Step 2: the leading weights.} We use the chamber in which the
irreducible spherical representation embeds
in the full induction. On the zero-real Levi after
central translation the torus induction is irreducible.
For example its nilpotent space is zero and its enhancement on the quasi-split form is unique by connectedness. The multiplicity identity \eqref{pi:ordinary-stalks-2} for standard
modules and induction from the torus give the assertion.
Normalized adjunction for the embedding therefore gives
a surjection from the Levi Jacquet module onto this
whole representation. Its further torus Jacquet
module accounts for every ordering of maximal absolute
value at a strictly dominant translation. The geometric
lemma on the full induction leaves none for other
constituents. This applies in every principal ordering
since traces on compact tests are Laurent polynomials
and agree by generic intertwining. In particular a
constituent visible only after replacing hyperspecial
by Iwahori level has strict loss.

\emph{Step 3: the pinned trace.} For a pinned fixed toral placement
choose this chamber
invariant, allowing ties in its real part. On the
principal series use transport of functions, preserving
the spherical line. On the Jacquet filtration by Bruhat
length only fixed cells contribute. A fixed Weyl element
has a fixed representative, by the pinned lifts using
a reduced word and the braid relations. The cell Haar
measure is unchanged since the automorphism has finite
order. Thus the scalar on its one-dimensional quotient
is one, including for a repeated eigenvalue. The
maximal sector of the irreducible spherical representation inherits exactly
this trace. This calculation concerns the local
operator fixing the line. An intertwining scalar in a
proper global return must still be included.
\end{proof}

\begin{lemma}[Extraction]\label{iit:filter}
At a target of distinct Jordan blocks only the discrete term of the
full group and the isolated linear reversals contribute to the leading
coefficient in
Proposition~\ref{iit:inverse}. The same elimination works
for a prescribed similitude when the two weights of a pair
are read relative to that similitude.
\end{lemma}
\begin{proof}
\emph{Step 1: the expansion.} We use the fine expansion of
Remark~\ref{iit:local}(ii). The geometric integral is independent of
the truncation, by the exclusion of flags in
Proposition~\ref{iit:inverse}, including the terms integrated against a
radical. The spectral side uses the \emph{automorphic} discrete data on
the rational Levi subgroups. In particular Theorem~\ref{iia:forward}
and \eqref{iia:local} apply to their summands with these central
lattices, residues included; no case of the Main Theorem on a Levi
subgroup or on the full group is used. A normalizer fixes the inducing data up
to the specified character and twist. We impose these equations before
filtering. They are monomial equations on the degree tori up to their
finite stabilizers, since a self-twist fixes the central character and
the split central degrees have finite index. At a fixed level the
discrete space modulo the degree lattices is finite dimensional, and in
an induced term only finitely many levels of the Levi subgroup occur,
by the compact picture. These assertions also apply to any fixed finite
collection of ordered descendants.

\emph{Step 2: filters.} On the finitely many unitary families at the
fixed levels
complexify the degree variables. The good standard lists
have entries Laurent monomials times fixed entries before
permutation. On any finite sublist of places their images
are closed, by closedness of a torus image and finiteness
of the symmetric quotient. Finite coordinates detect
nonincidence with the whole list by Noetherianity on the
source torus. Multiply spherical polynomials vanishing on
the missing images and equal to one at the target. For a
degree constraint pass to the finitely many components.
We use the final Iwahori level at the moving place already
in forming the family list. The filters away from this
place use the good spherical algebra of Remark~\ref{iit:local}(i), so they
do not change this level list.
If derivatives of order at most $h$ occur, one can take
the $(h+1)$-st power of each vanishing factor.

\emph{Step 3: nonunitary incidence.} Even a complex incidence
restores arithmetic degree twists. Normalize the starting discrete
data so that their characters on the central lattices have finite
order, absorbing any other degree characters in the variables. At
one good split place lift both values to placed tori. Their
coordinates are $\ell$-adic units by arithmetic continuity.
The monomial map on varying coordinates has finite kernel,
also on a fixed subtorus for a normalizer. Thus a nonzero
power of each twist value is a unit. Such twists extend
continuously to the arithmetic degree group, since each
value lies in the compact unit group of a finite extension.
Chebotarev and semisimple compatibility now recover the
comparison at the moving place too. On conjugate lists the split places
suffice by linear Chebotarev over the quadratic extension,
using degree-one primes over the base there. Write $x$ for
the target real exponents and $y$ for those on the unitary
contour in the same normalization. In a common placement put $b=x-y$. This shift
is central in the inducing Levi and $y$ is orthogonal
to its center by unitarity of the central character.
We use an invariant metric on the compared torus. Thus
\[
                 \|x\|^2-\|y\|^2=\|b\|^2 .
\]
For linear lists with both dual blocks the last norm is
$\sum_i m_i b_i^2$ for block sizes $m_i$ and shifts $b_i$.
There are only finitely many $b$, by projecting the Weyl
placements of $x$ onto the inducing center spaces.
Thus nonunitary incidence gives a strict gap against the
maximum at $x$ for a common integral direction sufficiently
close to $x$ up to scaling, by Cauchy--Schwarz and finiteness.
Perturb into the required open chamber and avoid the signed
subsum walls. For a unitary list make the perturbation on the
first component of the split pair and transport it to the second.
There the chamber imposes only ordering inequalities on the first
list, whose entries may have either sign, and the excluded
equalities of signed subsums are finitely many proper hyperplanes,
so one may choose a rational direction in the open set of strict
gaps and clear its denominators.
At $x=0$ there is no nonunitary incidence.
The normalized translation on a finite Jacquet space is
bounded by a polynomial in $k$ times the maximum exponential.
For clarity, triangularize the commuting translations and
expand each nilpotent part by the binomial formula. In induced
families use the finite Jacquet filtration by inducing
permutations. The diagonal exponents vary by phases and the
off-diagonal entries of a fixed translation are bounded
on the compact contour. In its $k$-th power only a bounded
number of strictly upper steps are possible. Fixed derivatives
add polynomial factors. This proves the same bound uniformly
through collisions, without inverting differences of phases.
In \cite[Proposition 14.4.2]{LL} the derivatives in the weighted
operator are taken on the intertwining family. At these fixed levels
its matrices are bounded on the compact unitary tori, by unitary
regularity. Thus the gap survives integration and kills those terms.
In particular the growing test function is never used to increase a
level after the families have been selected.

\emph{Step 4: unitary incidence.} At unitary incidence subtract the
longest Jordan blocks first in
the combined pure list. A proper parabolic contributes a dual
pair, hence either a nonselfdual summand or a repetition.
A summand of the wrong symmetry cannot be a sublist either,
by uniqueness of the pairing on a multiplicity-one irreducible representation.
This removes every error in Proposition~\ref{iit:inverse}.
A linear reversing Weyl element cannot interchange two different
Jordan blocks, since every Jordan block is individually fixed; it acts
by minus one on each free degree. The inverse determinant in
\cite[\S14.5]{LL} is $2^{-j}$ for $j$ Jordan blocks, and $2^{1-j}$
when the total degree direction
is removed on $N$. Permutations of equal sizes give all
orderings of the distinct data on those Jordan blocks and cancel
the Levi Weyl divisor. Count automorphic fixed inducing data,
including the degree characters, modulo their stabilizers. In particular
one must not count just one representative of an unramified
twist family before solving the fixed point equation.
Indeed, for the pinned reversal the split center fixed in the full
group has rank zero, and on the block degrees the normalizer acts by
minus a permutation. The divisor of the permutations of equal sizes
counts placements of distinct data even when two bounded systems
coincide at different lengths. The fixed center of a scalar projection
without twist is instead integrated against its specified character.
On the full discrete term this leaves the factor one.

\emph{Step 5: the leading sum.} Finally label even coincident
eigenvalues. A maximizing
permutation determines the assignment to blocks and a
maximizing ordering on each block. Conversely such orders
contributing the maximal exponent assemble uniquely to
that permutation. For a signed pair put its chosen entry
in the positive position and the reciprocal in the other,
including both chambers as above. Thus Lemma~\ref{iit:leading} gives the same
leading sum on both sides. On the twisted linear group
the toral list has the reciprocal order with a possible
fixed middle entry. On a split unitary pair use that
list on one side and its prescribed partner on the
other. These are pinned fixed placements. Take a sequence of positive
powers on which the finitely many unit phases tend to one
simultaneously, by recurrence on a compact torus. Divide
by the leading exponential and then by the common strictly
positive limit. This extracts the automorphic trace with the
outside unit. Multiplying these inverse determinants by the diagonal
coefficients of Proposition~\ref{iit:inverse} gives the weights,
including the factor two on restoring the even orthogonal weak trace.
For example a split $C$ assignment has Jacobian
$2^{1-j_+}2^{-j_-}=2^{1-k_0}$, the whole odd block
included. In $D$ one restores the factor two on the left
before pairing complementary assignments.
\end{proof}

\begin{lemma}[Poles and ties]\label{iit:sorting}
With the conventions of Remark~\ref{iit:local}(iii), let $I$ be a
fixed linear sublist of Jordan blocks $\tau_i\boxtimes[d_i]$, with
$\tau_i$ cuspidal. The scalar of the automorphic regular reversal on
$I$ relative to the product of pinned local extensions is
\[
  \prod_{\substack{i<j\ \mathrm{in}\ I\\d_i\not\equiv d_j\ (2)}}
                                w_{ij}^{\min(d_i,d_j)} ,
\]
where $w_{ij}$ is the complete central root number of
$\tau_i\otimes\tau_j^\vee$, as in \eqref{iib:sorting}.
\end{lemma}
\begin{proof}
\emph{Step 1: models.} Embed each automorphic Speh representation
into increasing rows by the cuspidal
term of Theorem~\ref{iib:split}. Pinned transport reverses
and negates the exponents and on these models transports
the product Whittaker lines. Indeed the constant term commutes
with the pinned map to the transported parabolic, and the
global Fourier coefficient on the cusps is unchanged by
the rational change of variables. In conjugate duality use
a compatible additive character and transport the character
of the determinant as well.

\emph{Step 2: the scalar $C(z)$.} Shift each block by $z_i$ and stably
sort the concatenation
into increasing unshifted exponents. Write $A(z)=C(z)A_0(z)$
on the embedded product, with $A_0$ regular and nonzero at
zero. For the scalar the spherical formula gives up to a unit
\[
 C(z)=\prod_{\substack{i<j,\ a\in i,\ a'\in j\\ a>a'}}
       \frac{L^P(a-a'+z_i-z_j,\tau_i\otimes\tau_j^\vee)}
        {L^P(1+a-a'+z_i-z_j,\tau_i\otimes\tau_j^\vee)} .
\]
The common twisting character on a block cancels. At a place
of $P$ convergence holds for the strict crossings. To verify
nonvanishing on the embedded space, start with the totally
decreasing order with the same tie order. Sort into blocks
with decreasing rows, reverse within blocks and then apply
the displayed sort. Each unequal pair crosses exactly once,
and no tie crosses. The composite is the long map, nonzero
on a section on its open cell, and after the middle step
its image is in the product of opposite socles. This proves
the required nonvanishing even for linked rows.

\emph{Step 3: the order at zero.} On a generic line $z_i=t\lambda_i$, put
$q=\sum_{i<j,\ \tau_i=\tau_j}\min(d_i,d_j)$ in this sublist.
By purity of the complete middle-extension factors the only
possible positive real zeros are at $1/2$, and the pole at
one is simple exactly for identical cusps. Removed local
factors are units there. Difference $1/2$ occurs
$\min(d_i,d_j)$ times for opposite parities. Identical
cusps have distinct lengths of the same parity, and
difference one occurs $\min(d_i,d_j)$ times. Hence
\[
 \operatorname{ord}_0 C=
 \sum_{d_i\not\equiv d_j\ (2),\ i<j}
    \min(d_i,d_j)\operatorname{ord}_{1/2}
                L(\,\cdot\,,\tau_i\otimes\tau_j^\vee)-q .
\]

\emph{Step 4: the cocycle identity.} Let $R_b$ restore the order of
the blocks after pinned transport, and $R_a$ restore just the ties on
the sorted rows. By the cocycle identity
\[
                 A(-z) R_b(z)=R_a(z) A(z).
\]
Indeed on the row spaces the permutations agree, and
interchanging whole intervals integrates over the same
off-block radical as interchanging the induced blocks.
One can first take independent row variables. Only crossings
between different blocks are needed on either path after
embedding. Thus specialization of the inside differences
does not lie identically on a polar divisor.

\emph{Step 5: the ties.} The scalar of $R_a(0)$ is $(-1)^q$. To see
this, keep a
second variable multiplying every unshifted exponent
and compare the two unfolded global Whittaker functionals
by the Eisenstein functional equation. In the ratio of
the two Euler products the factors for unequal exponents
cancel in pairs $(i,a),(j,a')$ and $(j,-a'),(i,-a)$
by duality or field conjugation. Make this cancellation
meromorphically before setting the second variable to one.
On a tie the two arguments are $1\pm(z_i-z_j)$.
Their ratio tends to one except for equal cusps, when the
simple pole gives $-1$. There are precisely $q$ such ties.
The open-cell functionals at the places of $P$ are regular and nonzero
on suitable sections at the point. Unitary regularity and
irreducibility on each tied group identify this scalar
on the whole induction by induction in stages. Finally
$C(z)/C(-z)$ has limiting sign $(-1)^{\operatorname{ord}_0 C}$.
The two occurrences of $q$ cancel. The central order has
parity given by the complete functional equation. This proves
the formula, and multiplication over the two sublists gives
\eqref{iib:sorting}.
\end{proof}

\subsubsection{Transfer at a lift of \texorpdfstring{$s$}{s}}
\label{iit:pointed}

We give the local argument behind the additional comparisons of
characters used below; it determines which power of $s$, and which
weight, act on a regular character after transfer. Throughout, the
element $s$ is kept together with a lift, possibly to a central
enlargement. Write $D=Z_{\widehat G}(s)^\circ$. We
specify the action of the Weil group on $D$ by a \emph{pointed
section}, that is, a section into the centralizer of $s$ inducing the
pinned action on $D$. Changing the pointed section changes the
parameter on the smaller side and the torus character inversely.
Write $\mathcal T$ for ordered transfer with the absolute factor of
\S\ref{iit:weights}, and use the identifying right torsor. All
assertions about transfer in this subsection are made on common free
regular charts. Lemma~\ref{iit:sccomparison} gives the identity on the
simply connected cover of the derived group, on the quasi-split form,
with the Whittaker normalization; Lemma~\ref{iit:column} uses it to fix
a scalar. The virtual character $X_x(\dot s)$ of
Lemma~\ref{iit:column} is local; it should not be confused with the
common numerical coefficient \eqref{iib:column} of Part~IV.

\begin{lemma}[Whittaker comparison on the simply connected cover]
\label{iit:sccomparison}
Let $G$ be a quasi-split connected reductive group over a local
function field $F$, with a Whittaker datum, and let $G_{\rm sc}$ be
the simply connected cover of its derived group, with the induced
Whittaker datum. Let $\bar s$ be an element of finite order of the dual
group $\widehat{G_{\rm sc}}$, which is adjoint, and take an elliptic
endoscopic datum for $\bar s$, the action of the Weil group on
$Z_{\widehat{G_{\rm sc}}}(\bar s)^\circ$ being given by a pointed
section as above. Write $H_{\rm sc}$ for its quasi-split endoscopic
group (the subscript refers to $G_{\rm sc}$; the group $H_{\rm sc}$
need not be simply connected). Let $\Psi$ be a discrete bounded
L-parameter of $H_{\rm sc}$, let $\Phi_{\rm sc}$ be its composite with
the pointed L-embedding, and put
$C_{\rm sc}=Z_{\widehat{G_{\rm sc}}}(\Phi_{\rm sc})$. With the transfer
factors in the Whittaker normalization, on all common free regular
charts
\begin{equation}\label{iit:scidentity}
 \mathcal T_{\bar s}S_{H_{\rm sc},\Psi}=X_{\Phi_{\rm sc}}(\bar s),
 \qquad
 X_{\Phi_{\rm sc}}(t)=\sum_{\eta\in{\rm Irr}(\pi_0C_{\rm sc})}
        \tr\eta(t)\,\Theta_{\pi(\Phi_{\rm sc},\eta)} ,
\end{equation}
where $\pi(\Phi_{\rm sc},\eta)$ is the member of the L-packet of
$\Phi_{\rm sc}$ with enhancement $\eta$ (Theorem~\ref{pi:ordinary};
since $\widehat{G_{\rm sc}}$ has trivial center, every irreducible
representation of $\pi_0C_{\rm sc}$ is an enhancement). In particular
\[
 {\rm EP}\bigl(\pi(\Phi_{\rm sc},\one),X_{\Phi_{\rm sc}}(\bar s)\bigr)
   =\det\bigl(1-\Ad(\bar s)\mid\Lie C_{\rm sc}^{\circ}\bigr)>0 .
\]
No condition is imposed on the characteristic of $F$ or on the
ramification of $\Phi_{\rm sc}$.
\end{lemma}

Only the quasi-split form occurs in the lemma; for the groups of
Lemma~\ref{iit:column} the inner forms are treated in Step~7 of its
proof, where the enhancements of the weight of a basic form are tested; rigid forms are reduced to basic ones in Step~1.

\begin{proof}
The idea is to prove the identity up to a scalar by the trace-formula
argument of Lemma~\ref{iit:column}, run on the simply connected group
itself, and then to find the scalar from the germs of both sides at the
identity. In Steps~1--4 we compute the elliptic norms of the two sides,
show that they agree, and use the trace calculations of Steps~2--5
and~7 of the proof of Lemma~\ref{iit:column}, at weight zero, to show
that the two sides are proportional on all common free regular charts,
with a scalar $c$ of absolute value one. We also use the two flag
formulas of Step~1 of that proof and its calculations with the adjoint
torus and the injectivity for $Z(D)$ in Step~8. None of these uses the
present lemma, which enters the proof of Lemma~\ref{iit:column} only in
its Step~6, where it fixes the scalar. In Steps~5--11 we show that $c$
is positive.
The scalar $c$ is the Whittaker coefficient of the transferred
character, and the transferred character transforms under conjugation
by the adjoint group through a character $\chi$ of finite order. If
$\chi$ is trivial, Theorem~\ref{pi:whittaker-germ-result1}, applied to
both sides on a Borel torus, gives $c>0$ at once. Otherwise the
averaged Whittaker germ of that theorem vanishes, and we compute
instead its $\chi$-Fourier coefficient at points of the Borel torus of
$H_{\rm sc}$ that tend to the identity. On the endoscopic side the
transfer factor tends there to the epsilon factor of the virtual Borel
module (Step~6). On the other side the building calculation of
\S\ref{pi:whittaker-germ}, twisted by $\chi$, produces the same epsilon
factor as the phase of a product of local Gauss sums (Steps~7--11). The
two phases cancel, and $c>0$.

\emph{Step 1: reduction to an absolutely simple group, and notation.}
The group $G_{\rm sc}$ is a product of groups ${\rm Res}_{F_j/F}G_j$,
with $G_j$ absolutely simple and simply connected over a finite
separable extension $F_j$ of $F$, and both sides of
\eqref{iit:scidentity} are compatible with this decomposition. For
products this is clear on the endoscopic side, and on the other side it
is the compatibility of the regular kernel with products
(\S\ref{pi:central-branching-s4}). For a restriction of scalars we
evaluate at one factor over its field $F_j$. The other components of
an element centralizing a tuple are then forced by transport, with the
returning word on the chosen factor, so the centralizers, the
endoscopic datum and the enhancements are those over $F_j$, and the
regular kernels correspond by Proposition~\ref{pi:shapiro}. Tori and
their orderings are transported in the same way. On orbits of roots one
uses the same root fields; the splitting cocycles correspond by
Shapiro's lemma and the torus characters by reciprocity. The virtual
Borel module of Step~5 is induced from $F_j$ in dimension zero, with
the additive character composed with the trace, so the Whittaker
factors agree too. We may therefore assume that $G_{\rm sc}$ is
absolutely simple. In the rest of the proof we write $G$, $H$, $\Phi$
and $s$ for $G_{\rm sc}$, $H_{\rm sc}$, $\Phi_{\rm sc}$ and $\bar s$;
thus $G$ is absolutely simple and simply connected, and $\widehat G$ is
adjoint.

Let $D=Z_{\widehat G}(s)^\circ$, with the action of the Weil group
given by the pointed section, let $\Omega_0$ be the finite group
through which this action factors, as in Step~2 of the proof of
Lemma~\ref{iit:column}, and put
\[
 \begin{gathered}
 C=Z_{\widehat G}(\Phi),\qquad C_H=Z_D(\Psi)=C\cap D,\qquad
 A_s=Z(D)^{\Omega_0},\\
 A=(Z_{\widehat G}(s)/D)^{\Omega_0},\qquad
 B=(N_{\widehat G}(D)/D)^{\Omega_0}.
 \end{gathered}
\]
Since $\widehat G$ has trivial center, the group $Z$ of that step is
trivial, and its groups $A$ and $B$ are the present ones. If $s=1$, then $H=G$, the
transfer is the identity on stable functions, and both sides of
\eqref{iit:scidentity} are the stable sum $S_{G,\Phi}$ of
Theorem~\ref{pi:stability-result1} (a change of section changes the
parameter inversely). We assume $s\ne1$ from now on.

By ellipticity $A_s$ is finite, and by discreteness of $\Psi$ so is
$C_H$. Hence $Z_C(s)$ is finite: its identity component lies in
$Z_{\widehat G}(s)^\circ=D$, hence in $C\cap D=C_H$. Consequently the
connected reductive group $C^\circ$ is a torus. Indeed, $\Ad(s)$ is an
automorphism of finite order of $C^\circ$ with finitely many fixed
points. If the derived group of $C^\circ$ were nontrivial, $\Ad(s)$
would preserve a Borel pair of it, and the sum of the simple coroots in
one orbit of the induced diagram action would be a nonzero fixed
cocharacter. A fixed Borel subgroup exists because the Lefschetz number
of $\Ad(s)$ on the complex flag variety is the number of Schubert
classes it fixes, which is positive; a fixed maximal torus in it exists
because a finite group has no higher cohomology on the successive
vector quotients of the unipotent radical. For $l\in\pi_0C$ put
\[
 d(l)=\det\bigl(1-\Ad(l)\mid\Lie C^\circ\bigr),
\]
computed on any representative, which is possible since the torus
$C^\circ$ acts trivially on its Lie algebra; we use the same letter for
an element of $C$ and its image in $\pi_0C$. The action preserves the lattice
$X_*(C^\circ)$, so $d(l^{-1})=d(l)$. Moreover $d(s)>0$, since $s$ has
no fixed vector on $\Lie C^\circ$ and its nonreal eigenvalues come in
conjugate pairs.

\emph{Step 2: the elliptic norms.} Put
\[
 Y=\mathcal T_sS_{H,\Psi},\qquad X=X_\Phi(s).
\]
We show that $Y$ and $X$ have the same elliptic norm. In the elliptic
inner products we use the probability measures on the compact tori and
absorb the half discriminants into the character values.

First we describe how $A$ acts on stable characters of $H$: by the
based automorphism followed by a central correction of the section. For
a representative $g\in Z_{\widehat G}(s)$ of a class of $A$ preserving
the pinning of $D$, the correction on a value $\dot\gamma$ of the
section is $\zeta_g(\gamma)=g\dot\gamma g^{-1}\dot\gamma^{-1}\in Z(D)$,
as in Step~3 of the proof of Lemma~\ref{iit:column}; another
representative changes $\zeta_g$ by a coboundary. This defines an
action on L-parameters of $H$ up to conjugacy, and on stable characters
by transport of structure followed by the twist by the character of
$H(F)$ attached to $\zeta_g$. This character exists also when $Z(D)$ is
disconnected. Indeed, the simply connected cover $H_1'$ of the derived
group of $H$ times the connected center of $H$ maps onto $H$ with
finite kernel; embed this kernel into an induced torus $I_H$ and let
$H_1$ be the quotient of $H_1'\times I_H$ by the antidiagonal image of
the kernel. Then $H_1\to H$ is a central extension by $I_H$, with simply
connected derived group. The center of $\widehat{H_1}$ is connected,
since the coroot lattice of $H_1$ is saturated in its cocharacter
lattice, so the image of $\zeta_g$ comes from the torus
$H_1/H_{1,\rm der}$. This gives a character of $H_1(F)$, by
\S\ref{pi:central-branching-s4} and \eqref{pi:central-branching-1}
evaluated at one for the projection. It is trivial on $I_H(F)$ by
reciprocity for tori, and it descends to $H(F)$, since $H_1(F)\to H(F)$
is onto by Hilbert's Theorem~90. Its restriction to every ordered torus
is given by the same cocycle. The twists have finite order: the section
may be taken with finite image (Step~2 of the proof of
Lemma~\ref{iit:column}), so the correction class is inflated from a
finite group and is killed by its order. In particular the action of
$A$ is unitary. Write ${\rm Av}_A$ for the average over this action.

Next we count rational classes. Let $R_1$ be an elliptic maximal torus
of $H$. Its ordered type is realized in $G$ by
\cite[Theorem~7.4]{piGil1}, since $G$ is quasi-split. Conversely, on an
ambient torus whose Galois action on the common torus is $q_\gamma$,
the rational orderings are the cosets $W(D)w$ with $wq_\gamma
w^{-1}\in W(D)g_\gamma$, where $g_\gamma$ is the action of the section
on the common torus; this follows by descent of the ordered torus
isomorphism, using the same theorem on $H$. By Step~3 of the proof of
Lemma~\ref{iit:column}, with $Z=1$, the groups of rational classes in
the ambient stable class and in the stable class of $H$ have duals $\widehat R_1^{\,\Gamma}$ and
$\widehat R_1^{\,\Gamma}/A_s$; all these tori are anisotropic, so the
ratio of the two numbers of rational classes is $|A_s|$. An ordering
$W(D)w$ contributes a unit times the character of the ambient rational
classes given by $w^{-1}s\in\widehat R_1^{\,\Gamma}$, and two orderings
give the same character exactly when they differ by an element of $A$
(loc.\ cit.). This
action of $A$ on orderings is free. After transport by an element of
$A$ the splitting and root factors are unchanged, and the quotient of
the two torus factors is the correction $\zeta_g$, as one sees by
comparing the two embeddings on the ordered torus. Here we use the
factors of \cite[\S\S6.2--6.3 and \S7.3, (25)]{iibDil} with the
identifying right torsor. Fix one ordering $w$ in a fiber of the map
from orderings to these characters, and write $\Delta_w$ for its
factor at the given rational point, with the half discriminants
absorbed; it includes the character of the ambient rational class.
The sum of the contributions over the fiber is
\[
          |A|\,\Delta_w\,({\rm Av}_AS_{H,\Psi})(t_w),
\]
where $t_w$ is the corresponding point of $H$. Indeed, the ratios of
the other factors in the fiber to $\Delta_w$ are precisely the section
corrections in the transported summands.

On a small free ball, Weyl integration has one copy of the torus
measure for each rational class. Group the rational classes in a stable
ball according to the rational conjugacy class of their centralizer.
For a fixed such torus the rational Weyl group acts freely on the
points of the stable fiber, with orbits exactly the classes represented
in that torus, and its order cancels the denominator of the Weyl
integration formula. Corresponding ordered tori have the same Haar
probability, since the ordered map is an isomorphism, and on the side
of $H$ there is one stable ball for each ordering. Summing the squared
absolute value over the ambient rational classes kills the cross terms
between different fibers, by orthogonality of characters of the finite
groups of rational classes. Within each fiber $|\Delta_w|=1$, so the
squared absolute value is $|A|^2$ times that of the average. Passing
back to all orderings divides by $|A|$. Together with the ratio
$|A_s|$ of the numbers of classes this gives
\[
 \|Y\|_{\rm ell}^2=|A_s|\,|A|\,\|{\rm Av}_AS_{H,\Psi}\|_{\rm ell}^2 .
\]
The closed loci discarded here are null on each torus.

The stable discrete lines of distinct L-parameters of $H$ are
orthogonal, and the line of $\Psi$ has squared norm $|C_H|/|A_s|$, the
sum of the squared degrees of the irreducible representations of
$C_H/A_s$. Here the proof of
Proposition~\ref{pi:elliptic-orthogonality} applies with compact
center: the face stabilizers are compact, the proper Levi directions
still give the vanishing, and the unramified tangent space of the whole
group is zero. The same cutoff and Weyl integration identify the
elliptic Hermitian form on finite tempered sums with the Euler pairing,
extended conjugate linearly in the first variable, by
Proposition~\ref{pi:elliptic-tests-prop1} and
Lemma~\ref{pi:compact-cutoff}; this part needs no discreteness (apply
the cutoff to a square and polarize). The stabilizer of the class of
$\Psi$ in $A$ is $Z_C(s)/C_H$. Indeed, a stabilizing representative can
be adjusted by $D$ to centralize the whole composite $\Phi$, and an
element of $C$ fixing $s$ gives such a corrected symmetry. The orbit of
$\Psi$ therefore has $|A||C_H|/|Z_C(s)|$ elements, the translates are
again discrete stable lines of the same norm, and
$\|{\rm Av}_AS_{H,\Psi}\|_{\rm ell}^2=|Z_C(s)|/(|A||A_s|)$. Hence
\begin{equation}\label{iit:scnorm}
 \|Y\|_{\rm ell}^2=|Z_C(s)|=d(s)\,|Z_{\pi_0C}(s)|=\|X\|_{\rm ell}^2 .
\end{equation}
For the middle equality note that $1-\Ad(s)$ is an isogeny of the torus
$C^\circ$ of degree $d(s)$. Hence every component of $C$ whose image
centralizes the image of $s$ in $\pi_0C$ has a representative
centralizing $s$, and it has exactly $d(s)$ of them. For the last
equality use \eqref{pi:toral-euler-3} and column orthogonality: in the
positive coordinates the class function of $X$ on $\pi_0C$ is
$|Z_{\pi_0C}(s)|$ on the class of $s^{-1}$ and zero elsewhere. The same
calculation gives ${\rm EP}(\pi(\Phi,\one),X)=d(s)$, which is the
assertion of the lemma about the Euler pairing.

\emph{Step 3: proportionality on elliptic charts.} We now run, on $G$
itself and at weight zero, the trace calculation of Steps~2--5 of the
proof of Lemma~\ref{iit:column}, from the paragraph of Step~2 beginning
with the common torus $U$. These steps compare the alternating traces
of a selected global system up to a nonzero multiplier $m_0$; they use
no normalization of a virtual character at $s$. We list the
simplifications on the simply connected group and the points where the
argument must be specialized.

(a) \emph{Center and cyclic classes.} By the paragraph of Step~3 on the
orderings on the actual lattice, $A_s$ is the cyclic group generated by
$s$, and $B/A$ is abelian. Since $\widehat G$ is adjoint, the group
$K(U,\Omega_0)$ of classes invisible on cyclic subgroups is trivial and
$H^1(\Omega_0,Z(D))\to H^1(\Omega_0,U)$ is injective, by the adjoint
torus calculation in the paragraph of Step~8 on these classes and the
injectivity stated at the end of the paragraph on a separating local
parameter there. Hence the Satake parameters at the good places
determine the ambient Langlands parameter of the selected system, with
centralizer $A_s$, and the retained smaller systems are its aligned
$A$-translates. None of the constructions of Steps~8 and~9 is needed.

(b) \emph{The selection.} We use the repeated full places of Step~3 for
the finite section field, with the elliptic Euler test function of
${\rm Av}_AS_{H,\Psi}$ at the variable place; it has nonzero stable sum
by \eqref{iit:scnorm}. By (a) the detectors for the orderings need only
separate the characters of $B/A$. For each such character take a small
elliptic ball disjoint from its other $B$-translates; it exists, since
a Weyl representative acting trivially on the invariant quotient of $H$
lies in $W(D)$. Project a test function on it to the character by
inverse transport with the section correction. The projection keeps a
nonzero stable sum on the original ball. For the detector of a
character $\rho$ of $B/A$ write $f_\rho$ for the projected test. It is
$A$-invariant, so every smaller stable line $L$ contributing to it
satisfies
\[
          ({\rm Av}_AL)(f_\rho)=L(f_\rho)\ne0 .
\]
If $b\in B$ fixes ${\rm Av}_AL$, evaluation on $f_\rho$ gives
$\rho(b)=1$, by inverse transport. Every such average is fixed by $A$,
and the characters $\rho$ separate $B/A$, so the common stabilizer of
the contributing averages is exactly $A$. In particular an element of
$B$ fixing all the individual contributing lines lies in $A$; the
lines themselves may have nontrivial $A$-orbits, and we retain the
whole corrected $A$-orbit. The place $x_0$
of equal individual orbital integrals and the split place $x_1$ with
its finite cuspidal test are those of Step~3. At $x_1$ the test is on a
split group with its actual character lattice, the exclusions are
finitely many nonzero weights, and the return is a product of Coxeter
elements of $D$; at the hyperspecial point the finite cuspidal test
excludes every proper induction by the average over the radical, so
only the depth-zero cuspidal assertion of \S\ref{pi:tame-depth-s4}, or
reciprocity for a torus, is used. The regular inertia value forces the
return in the Weyl group, elliptic in the derived directions, so it can
be used before local semisimplification, as in Step~3. The root
separation and the argument with a faithful representation and its
extremal lines in Step~3 use no particular representation; they give a
dense derived image on the section kernel and a value $z'$ with trivial
Weyl stabilizer (for toral $D$ only the latter is required, and the
regular inertia value alone forces the centralizer into $U$). The
remaining ratio cocycle of the Satake calculation lies in $Z(D)$ and at
each $g\in\Omega_0$ in $(1-g)U$, so by (a) exactly one ambient class
remains, of centralizer $A_s$, and the retained smaller classes are its
aligned $A$-translates.

(c) \emph{The transfer factors.} The factors in this use of Step~3 are
those of the usual endoscopy with an actual section. For the global
product we use the splitting normalization and
\cite[Proposition~5.3]{iibGlobal}: the finite section has been
globalized with its action, $s$ is fixed and the group is quasi-split;
an ordered rational smaller torus embeds with the given type by
\cite[Theorem~7.4]{piGil1}, which gives the rational reference for the
product. The discriminants have product one, and a local Whittaker
rescaling at a variable place changes the common multiplier of both
comparisons by the same nonzero constant. At good places we use
Lemma~\ref{iit:good}. What it requires, the agreement of the absolute
factors on close fields of characteristic zero with the same ordered
embeddings, follows from the calculations of
\S\ref{pi:classical-transfer-s1} on the ordered torus: lift the torus
frame and the point over the finite splitting diagram by smoothness,
take differences of conjugates for the symmetric $a$-data, copy the
splitting cocycle and the finite torus characters by the cup products
of \S\ref{pi:classical-fields-s4}, and note that the root arguments are
nonzero. For the rational classes we use the torus kernels on
components, given by the same lattices, instead of the signed
coordinates there. All rational embeddings of a given torus type are
points of the smooth space of embeddings of that type, geometrically a
quotient of $G$ by a torus; we continue one embedding for each rational
class by Hensel's lemma, and the transporter cocycles of the continued
embeddings separate them by their pairings, while the count of kernels
exhausts the list in characteristic zero. Hence the frame calculation
copies the density in Lemma~\ref{iit:good} on every ball. The section
on the Frobenius coset is unchanged, and at these places the virtual
Borel module is unramified with additive conductor zero, so its root
number is one; no quadratic decomposition of the virtual module at a
bad place is needed. The exterior averages of Step~3 keep the specified
discrepancy class. The diagram image is cyclic or, in triality, the
symmetric group on three letters, whose subgroup of order three has no
invariants on $Z(\widehat G_{\rm sc})$ and no higher cohomology on it,
by coprimality; so the cyclic detection of that step applies in every
type. At the full place the image of $s$ in the dual torus and the
discrepancy determine the action up to $W(D)$ and the fixed rotations, since two choices with
the same discrepancy differ by a fixed central element and the
stabilizer of a lift is $W(D)$; the full place sees exactly the global
action. This gives the count of Step~3 with $|Z(\widehat G)|=1$.

(d) \emph{Steps 4 and 5.} The framed return and the two adjunctions of
Steps~4--5 are made for a reductive group with compact center and a
split spectator place. Here the center is finite, all weights are
zero, the sign $e_b$ of the intersection complex is one, and there is
no average over central lifts. The count on a torus in Step~4 uses the
Fourier variable $s^{-1}$ for the identifying right torsor, so a
spectator $V$ at the split point $x'$ contributes
$\tr V(s\,\sigma(\Fr_{x'}))$.

Consequently, on elliptic test functions at the variable place,
$\mathcal E=m_0Y$ with $m_0\ne0$, and the projector identity of Step~5
holds with $Z=1$:
\[
 |A_s|^{-1}\sum_{t\in A_s}\tr V\bigl(t\,\sigma(\Fr_{x'})\bigr)\,\mathcal Q_t
   =\tr V\bigl(s\,\sigma(\Fr_{x'})\bigr)\,\mathcal E .
\]
The minor of Step~3 is now the full minor: the elements $tz'$, $t\in
A_s$, are pairwise nonconjugate by the regular power test there, so
invariant characters interpolate them, and the minor is invertible at
the chosen return. Hence $\mathcal Q_t=|A_s|\one_{\{s\}}(t)\,\mathcal
E$ on these test functions.

All these uses of the trace are at a finite union of levels. The
elliptic space at the selected semisimple parameter is finite
dimensional by \S\ref{pi:finite-fibres}; we include $Y$ in the span of
the elliptic restrictions before choosing a detecting set of regular
test functions, and the same calculation at any deeper level, with
trivial spectator, gives the same transferred functional. For $V=\one$
the ambient trace is supported at $\theta_\Phi$, by the single aligned
class and the comparison of the old actions in Step~5, and its proper
standard terms vanish on elliptic elements. Hence $\mathcal E/m_0$
represents $Y$ on the elliptic set by a tempered virtual representation
at $\theta_\Phi$, hence at $\Phi$, by Lemma~\ref{pi:unique-open}. The
Euler pairings below factor through this restriction, by the cutoff of
Step~2, and in their second argument the proper standard modules may be
discarded, by the paragraph of Step~5 on Euler pairings with proper
induced representations. This justifies the use of the projector
identity for Euler test functions, although its geometric calculation
uses regular balls.

Write $\theta=\theta_\Phi$ and $p_\theta=\pi(\Phi,\one)$ for the generic
member. For $\eta\in{\rm Irr}(\pi_0C)$ choose a virtual lift
$U_\eta$ of $\eta$ on $Z_{\widehat G}(\theta)$
(\S\ref{pi:primary-projection-s4}), and use the source
$P_\eta=v^*T_{U_\eta^\vee}v_{0!}p_\theta$ of \eqref{pi:toral-euler-1},
whose class on the elliptic components is $\eta$. Moving the operation
by dual adjunction as in Step~5 inserts $\tr U_\eta(t)$ before the
invariants are taken. Since $A_s\subset C$ and the contraction of the
logarithm in that step fixes $A_s$, the trace at $s$ is $\tr\eta(s)$.
The projector identity, now with a single index, gives
\[
 {\rm EP}(P_\eta,Y)=\tr\eta(s)\,{\rm EP}(p_\theta,Y)
\]
in the positive coordinates. If $f$ is the class function of $Y$ on
$\pi_0C$ in these coordinates, \eqref{pi:toral-euler-3} gives ${\rm
EP}(P_\eta,Y)=|\pi_0C|^{-1}\sum_ld(l)\tr\eta(l^{-1})f(l)$. As $\eta$
varies, the characters span the class functions on $\pi_0C$, so $f$ is
supported, on the elliptic classes, in the class of $s^{-1}$. By Step~2
the class function of $X$ is $|Z_{\pi_0C}(s)|$ times the indicator of
that class. Therefore $Y=cX$ on the elliptic charts for some $c\in\C$,
and $|c|=1$ by \eqref{iit:scnorm}.

\emph{Step 4: proportionality on all charts.} We now run the paragraphs
of Step~7 of the proof of Lemma~\ref{iit:column} from the introduction
of a second full copy through the weak constant terms, at the weights
$(0,0)$. At the second copy we may take the same smaller parameter
$\Psi$, with its corrected average, and contract on an elliptic ball on
which its transfer is nonzero, by \eqref{iit:scnorm}; the first variable
can be kept free already in the empty comparison. The place $x_0$ of
equal orbital integrals and the second elliptic copy are retained.
Since the selection of Step~3 leaves a single ambient class, and the
smaller translates at the free variable give the same transfer, we
obtain on the full charts an identity between the transfer of a stable
combination at $\theta_\Psi$ and a combination at $\theta_\Phi$. On the
elliptic charts the smaller combination, after alignment or averaging,
is a nonzero multiple of $S_{H,\Psi}$ or of its corrected average. To
pass to larger levels we retain the prescribed traces on the same
finite lists, as in Step~3. Equivalently, take finitely many test
functions separating the sum of the spaces of ambient restrictions and
of transferred smaller restrictions on the full charts; these spaces
are finite dimensional because the semisimple parameters are fixed,
including the finitely many corrected translates, and we include their
levels and those of the elliptic contraction before the final spherical
separation.

Then we subtract the proper standard terms on both sides
simultaneously, as in Step~7. This uses the two flag formulas of Step~1
on induced characters. Along a split central direction all symmetric
roots vanish, the asymmetric $\chi$-data can be taken trivial and the
torus correction adds a unitary frequency, so the extremal real
exponents, and then the exponent zero, are compared exactly as there.
By Lemma~\ref{pi:unique-open} the remaining smaller tempered
combinations are discrete at their translates of $\Psi$, hence
determined by their elliptic restrictions. Dividing by the common
multiplier, we obtain $Y$ on all charts as a tempered combination at
$\Phi$. Its proper weak constant terms vanish by the comparison at
exponent zero, since a nonzero split direction remains noncentral on the
smaller side, whose center is compact; those of $X$ vanish by
\eqref{pi:chambers-4}. Such combinations are determined by their
elliptic coordinates and their proper weak restrictions. Indeed, a
proper weak restriction is tested, by adjunction, against induction from
the tempered packet of the Levi subgroup, whose component characters
are induced from the stabilizer of a nonzero direction. Conversely,
every nonelliptic element of $\pi_0C$ fixes a nonzero integral
direction of $C^\circ$ and lies in the component group of the Levi
subgroup centralizing that direction, and inducing its class indicator
gives a nonzero multiple of the ambient indicator. Applying this to
$Y-cX$ gives
\begin{equation}\label{iit:scline}
 Y=cX\qquad\text{on all common free regular charts}.
\end{equation}
So far only the parts of the proof of Lemma~\ref{iit:column} listed at
the beginning of this proof have been used, at weight zero, and no
normalization of a virtual character at $s$.

\emph{Step 5: the adjoint character, the Borel tori and the case
$\chi=1$.} We now determine $c$ locally. Write $p$ for the
characteristic of $F$, $q$ for its residue size, $\varpi$ for a
uniformizer, with $|\varpi|=q^{-1}$, and $\psi_F$ for the additive
character which, with the pinning, defines the Whittaker datum. Let
$B_G=TN_0$ be the pinned Borel subgroup, put $G'=G_{\rm ad}$, and use
primes for images in $G'$. Let $R$ be a Borel torus of $H$, that is,
the centralizer of a maximal split torus, realized with its ordered
type in $G$. On $T'(F)=\prod_iF_i^\times$ use the simple root
coordinates, with one field $F_i$ for each orbit of absolute simple
roots, as in \S\ref{pi:whittaker-germ-s2}. Let $\chi$ be the character
of $G'(F)$ by which the ordered transfer factor changes under $x\mapsto
hxh^{-1}$, $h\in G'(F)$, and write $\chi|_{T'(F)}=\prod_i\chi_i$.

We describe $\chi$. Embed the center of $G$ into an induced torus $I$,
an embedding dual to a surjection from a permutation lattice, and put
$P=(G\times I)/Z(G)$, with $Z(G)$ embedded antidiagonally, and
$P_{\rm ab}=P/G$. For the torus $R_P$ of $P$ above $R'$ we have the
exact sequence $1\to R\to R_P\to P_{\rm ab}\to1$. Lift $h$ to
$\tilde h\in P(F)$, which is possible by Hilbert's Theorem~90, and let
$\bar h$ be its image in $P_{\rm ab}(F)$. To make the lift a
conjugator in $G$, multiply it on the right by the inverse of a lift
$r\in R_P(\bar F)$ of $\bar h$: the transporter cocycle of $\tilde h
r^{-1}$ is $r\,\gamma(r)^{-1}$, the negative of the boundary of $\bar
h$. Place a lift $s_*$ of $s$ in the closed alcove of the simply
connected cover $\widehat G_{\rm sc}$ of $\widehat G$, write
$\delta_\gamma$ for the pinned action on $\widehat G$, and write
$g_\gamma=w_\gamma\delta_\gamma$ for the action of the pointed section
on the common torus $U$; then $g_\gamma(s_*)=\alpha_\gamma s_*$ with
$\alpha_\gamma\in Z(\widehat G_{\rm sc})$, the discrepancy of the lift.
The image of $s_*$ in $\widehat{R_P}$ lifts $s$ and has discrepancy
$\alpha_\gamma$ in $\widehat{P_{\rm ab}}$. This discrepancy is
unchanged by $W(D)$, which fixes $s_*$. By \eqref{pi:transport-1}
applied to the negative boundary, the ordered factor changes by the
character of $\alpha^{-1}$ evaluated at $\bar h$; explicitly, a dual
lift $t$ satisfies $t/{}^\gamma t=\alpha_\gamma^{-1}$ in the image of
$\widehat{P_{\rm ab}}$, and the inverse in \eqref{pi:transport-1}
cancels the sign of the torsor. The result is independent of the lift,
since the discrepancy dies on pullback to $I$, and of the ordering. In
particular $\chi$ is trivial on the image of $G(F)$ and on $R'(F)$,
where the lift can be chosen in $R_P(F)$. For a simple coordinate $i$
the corresponding cocharacter of $T'$ is the fundamental weight
$\omega_i$ of $\widehat G_{\rm sc}$. It lifts to the torus of $P$ over
$F_i$, since the cocharacter lattice of $I$ is a permutation lattice,
and evaluation shows that $\chi_i$ corresponds by reciprocity to the
character $\gamma\mapsto\omega_i(\alpha_\gamma)^{-1}$ of the Weil group
$W_{F_i}$. (With the inverse normalization of reciprocity all these
characters are inverted together.) The character $\chi$ has finite
order, also when $G'(F)/{\rm im}\,G(F)$ is infinite. From now on we
regard $\chi_i$ also as a character of $W_{F_i}$.

Hence $Y(hxh^{-1})=\chi(h)Y(x)$. This also holds for $Y$ as a virtual
representation. Indeed, by transport of the pinning and the change of
datum of \S\ref{pi:rigid-kernels-s4}, the translate of $Y$ by $h$ is
again a tempered combination at $\Phi$ with vanishing proper weak
restrictions, so by the detection argument of Step~4 it is determined
by its elliptic restriction. For simple scalars $b\in T'(F)$ let $d_Y(b)$ be
the Whittaker coefficient of $Y$ for the generic character with simple
scalars $b$ relative to $\psi_{i,{\rm tr}}=\psi_F\circ{\rm
Tr}_{F_i/F}$. Then
\begin{equation}\label{iit:scwh}
 d_Y(b)=\chi(b)^{-1}d_Y(1),\qquad d_Y(1)=c .
\end{equation}
The first equality follows by precomposition with $\Ad(b^{-1})$. The
second follows from \eqref{iit:scline} and Theorem~\ref{pi:ordinary}:
exactly the member with trivial enhancement is generic, and it has
coefficient one in $X$.

Let $V_G$ and $V_H$ be the complex character spaces of the Borel tori
$T$ of $G$ and $R$ of $H$, as representations of $W_F$. Then
\begin{equation}\label{iit:scborel}
 V_G\simeq\bigoplus_i\Ind_{W_{F_i}}^{W_F}\one,\qquad
 V_H\simeq\bigoplus_i\Ind_{W_{F_i}}^{W_F}\chi_i .
\end{equation}
The first isomorphism holds because the simple coroots are permuted. For
the second consider the action $\tilde u\mapsto
\alpha_\gamma^{-1}g_\gamma(\tilde u)$ on the maximal torus $\tilde U$ of
$\widehat G_{\rm sc}$. Undoing the central translation and then
translating by a coroot so as to fix $s_*$ gives an affine
transformation that preserves the walls through $s_*$ with their sides,
hence the alcove, and permutes the affine nodes with their marks (see
the paragraph of Step~3 of the proof of Lemma~\ref{iit:column} on the
orderings on the actual lattice). So this action fixes the exponential
$u_0$ of the barycenter of the alcove, where the Weyl group acts freely.
The characters $f_j$ of the fundamental representations are polynomial
coordinates on $\tilde U/W$, by highest weight triangularity, so their
differentials form a basis of the cotangent space at $u_0$. Since
\[
 f_j\bigl(\alpha_\gamma^{-1}g_\gamma(\tilde u)\bigr)
  =\omega_j(\alpha_\gamma)^{-1}f_{\delta_\gamma^{-1}j}(\tilde u)
\]
and the linear part of the action is $g_\gamma$, differentiation at
$u_0$ gives the monomial representation in \eqref{iit:scborel}, up to
duality. The real reflection representation is self-dual, which also
explains why \eqref{iit:scborel} does not depend on the normalization of
reciprocity.

Place the centralizer $M$ of the split part of $R$ in standard position,
with standard parabolic subgroup $MN$. By \eqref{iit:scborel},
\[
 n_R=\rank_FR=\#\{i:\chi_i=1\}.
\]
The simple orbits omitted from $M$ give cocharacters into the center of
$M'$, which lies in $R'$; so $\chi_i=1$ for these orbits, and since
there are $n_R$ of them, the simple orbits of $M$ are exactly those
with $\chi_i\ne1$. Every absolute derived factor of $M$ therefore has
type A. Indeed, only nodes whose fundamental weight of
$\widehat G_{\rm sc}$ is nonzero modulo the root lattice can occur; we
list them by the type of $\widehat G$. In type A every subdiagram is of type A. In type B only the spin node
occurs, in type C only the odd nodes, and in type D the even nodes of
the chain before the fork are excluded, as one sees by writing the
weights as partial sums of the orthogonal coordinates. In type $E_6$
the nodes $2$ and $4$ are excluded, since they are fixed by the
opposition and the center has order three; in type $E_7$ the Cartan
relations modulo two leave just the nodes $2$, $5$ and $7$, node $2$
being attached to node $4$. The other types have trivial center. Each
resulting subdiagram is of type A, and dualizing it preserves this.

Take regular points $x_m\in R(F)$ tending to one along a vector times
$\varpi^m$ in analytic coordinates. Over a fixed splitting field write
each root as a $p$-power of a character with nonzero differential, and
choose the vector outside the kernels of these differentials, which is
possible by extension of scalars since $F$ is infinite. Then every root
value $\nu(x_m)-1$ has valuation between $m-O(1)$ and $O(m)$, and within
each simple factor of $M$ these valuations differ by $O(1)$, since the
$p$-power exponent of a root is invariant under the Weyl group. Taking
first a fixed common power of the points preserves these properties. We
take a power clearing the denominators of the inverse of the isogeny
from the simply connected cover of the derived group of $H$ times the
connected center of $H$, at every Borel ordering; the resulting lifts
tend to one to at least linear precision. All exceptional closed sets
can be avoided before the power is taken, since power maps of tori are
dominant and the valuation conditions are open.

At every ordering the torus in $H$ has maximal split rank, so it is a
Borel torus of $H$, which is quasi-split. For a virtual representation
$X'$ of $G(F)$, identified with its character, write
$\widetilde\Theta_{X'}(x)=|D_G(x)|^{1/2}\Theta_{X'}(x)$, where $D_G$
is the root discriminant, and similarly on $H$. At each ordering
$\widetilde\Theta_{S_{H,\Psi}}$ tends along the points $x_m$ to the
order of the relative Weyl group of $H$, by
Theorem~\ref{pi:whittaker-germ-result1}, with trivial extension $E=F$,
on the simple factors of the simply connected cover of the derived
group of $H$. Indeed, the stable sum has Whittaker dimension one for
every Whittaker datum, by the change of datum, and the common radicals
and adjoint actions give the same average on restriction; the central
lift acts trivially near one, and on a torus the limit is one. Here,
and for the later central restrictions, the character of a restriction
of finite length along a central isogeny is the composed function at
regular points mapping to regular points. To see this, push a test
function on a small regular box forward as a measure; its operator has
finite rank by admissibility on the source. Convolve on the left by the
normalized indicator of a compact open subgroup fixing the image and
small enough to preserve the ambient character values on the support.
The resulting smooth test function gives the asserted equality of
traces, hence of the locally constant functions. This argument uses
\eqref{pi:central-branching-1} and works across an inseparable isogeny.

Suppose that $\chi=1$. Then $n_R=\rank_FG$, so $R$ is a Borel torus also
in $G$. On this torus the Galois action preserves the positive roots,
so all orbits of roots are asymmetric; with the Borel frames the
splitting and root factors are trivial, the torus character is one near
one, and $V_G=V_H$, so the Whittaker epsilon factor is one.
Theorem~\ref{pi:whittaker-germ-result1} on $G$ and \eqref{iit:scwh}
give the limit $|\Omega_F|c$ of $\widetilde\Theta_Y(x_m)$, where
$\Omega_F$ is the relative Weyl group of $G$. The transfer of the
stable sum has a positive limit, the sum over the orderings of the
limits on $H$, so $c>0$, and $c=1$ by \eqref{iit:scnorm}. We suppose
from now on that $\chi\ne1$. Then the averaged Whittaker germ of
Theorem~\ref{pi:whittaker-germ-result1} on $G$ is zero, and we compute
a Fourier coefficient instead.

\emph{Step 6: the transfer factor near the regular unipotent class.}
Suppose that elements of $G(F)$ stably conjugate to the points $x_m$
tend to a point of $N_0(F)$ all of whose simple coordinates are one,
while the ordered torus points tend to one. We show that for each of the finitely many
ordered types, the transfer factor with the discriminant factor removed
is eventually
\begin{equation}\label{iit:scphase}
 \epsilon_L(V_H-V_G,\psi_F).
\end{equation}
We use the lifts of \cite[\S2.1]{piKS}, with simple matrix
$\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$. Over a
fixed finite Galois splitting field write the conjugate as $hth^{-1}$,
with $t$ in the split torus $T$ and $h\in G$, by Hilbert's Theorem~90
for split tori. Every flag fixed by the conjugate approaches the
standard flag, by uniqueness of the flag fixed by the limiting regular
unipotent element and compactness. Write
\[
 h\dot w=\bar n_wa_wn_w\quad\text{in }N_0^-TN_0,\qquad
 a_1=1,\quad \bar n_w\longrightarrow1 ,
\]
where $a_1=1$ is arranged by right multiplication of $h$ by $T$, and
write $\sim$ for a ratio tending to one. For a simple root $\beta$ the
$\beta$-coordinate to the left of the torus gives
$\beta(a_w)(1-(w\beta)(t))(n_w)_\beta\sim1$. In a length-increasing
step from $w$ to $ws_\beta$ the torus factor is multiplied by
$\beta^\vee(-(n_w)_\beta)$, by the upper left entry of the rank-one
product; so the quotient of $ws_\beta(a_{ws_\beta})$ by $w(a_w)$ is
$(w\beta)^\vee\bigl((-\beta(a_w)(n_w)_\beta)^{-1}\bigr)$, and
consequently
\[
 w(a_w)\sim\prod_{\nu>0,\ w^{-1}\nu<0}\nu^\vee\bigl(\nu(t)-1\bigr).
\]
If $w$ is the Weyl part of $h^{-1}\gamma(h)$, comparison of the two
factorizations of $\gamma(h)$ gives $h^{-1}\gamma(h)=w(a_w)^{-1}\dot w$.

Choose $a$-data with $a_\nu\sim(\nu(t)-1)^{-1}$. On an asymmetric orbit
use these reciprocals, and their negatives on the opposite orbit. On a
symmetric orbit the conjugate of $(\nu(t)-1)^{-1}$ is
$-1-(\nu(t)-1)^{-1}$, so adding an element of trace one makes it anti-invariant, also
in characteristic two; transport it over the orbit. By
\cite[(2.1.2)--(2.1.4)]{piKS} the splitting cocycle in the ordered
coordinates then tends to one, and it is eventually a coboundary. Indeed,
a cocycle of precision $l$ is, additively in torus coordinates, a
cocycle modulo precision $2l-O(1)$; semilinear averaging with a fixed
element of trace one solves the additive coboundary equation to that
precision with bounded loss; we correct multiplicatively and iterate
with the new precision $2l-O(1)$, and the corrections converge.

Take fixed finite characters for the $\chi$-data, trivial on the
asymmetric orbits. No symmetric orbit consists of roots of $H$, since
the Galois action on the Borel torus of $H$ preserves a chamber. On a
symmetric orbit the root argument $(\nu(t)-1)/a_\nu$ may be replaced by
$a_\nu^{-2}$, and its value, also for the inverse convention, is the
quadratic character of $-1$ for the extension of the field of the pair
$\pm\nu$ by the field of $\nu$, since $a_\nu^2$ is minus the norm of
$a_\nu$. The torus factor is a fixed smooth character at the ordered
point, hence one near one. The product of the quadratic signs is
$\det(V_G-V_H)(-1)$. Indeed, the ratio of the two determinants at
$\gamma$ is the sign of $w_\gamma$, the product of the orientation
changes of the positive root pairs; an orbit of pairs contributes the
transfer of the sign character of the stabilizer of a pair, by the
coset formula, which is trivial on asymmetric orbits, and reciprocity
evaluates this transfer at the same $-1$ in the field of the pair.
Finally the Whittaker multiplier is $\epsilon_L(V_G-V_H,\psi_F)$ in
both sign conventions \cite[\S5.3, pp.~64--65]{piKS99},
\cite[(5.5.1)--(5.5.2)]{piKS}, and its square is $\det(V_G-V_H)(-1)$,
by self-duality and \cite[(3.6.8)--(3.6.9)]{iitTateSC}. Hence the
product of the Whittaker multiplier and the quadratic signs is
$\epsilon_L(V_G-V_H,\psi_F)^{-1}=\epsilon_L(V_H-V_G,\psi_F)$. This
proves \eqref{iit:scphase} for every ordering, also with a ramified
section correction.

\emph{Step 7: the $\chi$-Fourier coefficient of the Whittaker moments.}
We use the notation of
\S\S\ref{pi:whittaker-germ-s2}--\ref{pi:whittaker-germ-s3} with
trivial extension $E=F$, writing $\mathcal L$ for the lattice $\nu
T_{\rm ad}(F)=\bigoplus_i\Z b_i$ denoted there by $L$, $\Lambda=\nu
T(F)$, $\mathcal F$ for the finite set of apartment facets denoted
there by $\mathcal T$, $t_i(v)$ for the simple coordinates of $v\in
N_0(F)$, $r(v)=\sum_ir_ib_i$ for their valuation vector and $c_\tau(v)$
for the signed facet traces, extended linearly to the virtual
representation $Y$. Choose $u_i\in F_i^\times$ such that
$\psi_i=\psi_{i,{\rm tr}}(u_i\,\cdot)$ has conductor $\mathcal
O_{F_i}$, and write $\chi(u)=\prod_i\chi_i(u_i)$. For $\chi_i\ne1$ let
$a(\chi_i)$ be the conductor exponent of $\chi_i$, let $\varpi_i$ be a
uniformizer of $F_i$, and put, with the probability measure on the
units,
\[
 C_i=
 \begin{cases}
  (1-\chi_i(\varpi_i))^{-1}-\chi_i(\varpi_i)^{-1}/(q_i-1),
     & a(\chi_i)=0,\\[2pt]
  \chi_i(\varpi_i)^{-a(\chi_i)}\displaystyle\int_{\mathcal O_{F_i}^\times}
  \chi_i(v)\,\overline{\psi_i(\varpi_i^{-a(\chi_i)}v)}\,d^\times v,
     & a(\chi_i)>0 .
 \end{cases}
\]
Then $C_i\ne0$: in the unramified case $C_i=0$ would mean
$q_i\chi_i(\varpi_i)=1$, and in the ramified case $C_i$ is a Gauss sum,
nonzero by finite Fourier inversion (the transform of the primitive
character extended by zero vanishes at nonunits and has constant
modulus at units). For a rational dominant height $\xi$ as in
\S\ref{pi:whittaker-germ-s2} and $z>0$ small, put $t(v)=(t_i(v))_i\in
T'(F)$. We claim
\begin{equation}\label{iit:scmoment}
\begin{split}
 \mathcal C_\chi(z)&=\sum_{\tau\in\mathcal F}\int c_\tau(v)\,
        \chi(t(v))^{-1}e^{-z(h_\tau-\xi(r(v)))}\,dv\\
 &=z^{n_R}\,[\mathcal L:\Lambda]\,c\,
    \prod_{\chi_i=1}\xi_i
    \prod_{\chi_i\ne1}C_i^{-1}\chi_i(u_i)^{-1}
    +O(z^{n_R+1}).
\end{split}
\end{equation}
Indeed, multiply \eqref{pi:whittaker-germ-2} at simple scalars
$b=(\varpi_i^{\kappa_i}v_{0,i})_i$ relative to the $\psi_i$ by
$\chi(b)$, average over the units $v_0$ and sum over the
representatives $\kappa$ of $\mathcal L/\Lambda$, with the shifted
cutoff of the proof of \eqref{pi:whittaker-germ-3}. By \eqref{iit:scwh}
the coefficient at $b$ relative to the $\psi_i$ is
$d_Y(ub)=\chi(ub)^{-1}c$, so the stabilized value is
$[\mathcal L:\Lambda]\chi(u)^{-1}c$. On the other side, translation by
the tuple $(\alpha_i(t_\mu))_i$ from $T(F)$ leaves $\chi$ unchanged,
so the combined index $\ell=\mu+\kappa$ runs over $\mathcal L$; moving
the angular parts of the simple coordinates $t_i(v)$ into the unit
average produces the factor $\chi(t(v))^{-1}$. The Laplace transform
in the cutoff, as in the proof of \eqref{pi:whittaker-germ-3}, then
multiplies $\mathcal C_\chi(z)$ by the product of the series
\[
 \sum_{j\in\Z}\chi_i(\varpi_i)^je^{-z\xi_ij}
 \int_{\mathcal O_{F_i}^\times}\chi_i(v_0)\,
     \overline{\psi_i(\varpi_i^jv_0)}\,d^\times v_0 .
\]
At conductor zero the unit integral is
$\one_{j\ge0}-(q_i-1)^{-1}\one_{j=-1}$; at positive conductor only
$j=-a(\chi_i)$ survives, by integration over the congruence classes of
units. Thus the series has leading term $1/(z\xi_i)$ at the coordinates
with $\chi_i=1$ and the nonzero limit $C_i$ at the others, and the
claim follows. The exponential tails of Part~I justify the integration.
The formula also holds for a weakly dominant $\xi$ that is positive on
all nonzero dominant directions, by passage to the limit in each Taylor
coefficient.

The phase of the last product in \eqref{iit:scmoment} is the phase of
\eqref{iit:scphase}. Indeed, by \eqref{iit:scborel} and inductivity of
epsilon factors in degree zero, $\epsilon_L(V_H-V_G,\psi_F)$ is the
product over $i$ of $\epsilon_L(\chi_i-\one,\psi_{i,{\rm tr}})$
\cite[(3.4.8), (3.6.1), (3.6.6)]{iitTateSC}, and the factor
$\chi_i(u_i)^{-1}$ accounts for the change from $\psi_{i,{\rm tr}}$ to
$\psi_i$; the factors with $\chi_i=1$ are positive. At positive
conductor the phase of $C_i^{-1}$ is that of the
conjugate Gauss sum, including the factor $\chi_i(\varpi_i)^{a(\chi_i)}$,
hence that of $\epsilon_L(\chi_i,\psi_i)$ \cite[(3.6.3)]{iitTateSC}. At
conductor zero $\epsilon_L(\chi_i,\psi_i)=1$, and the phases of the
$C_i$ cancel in the product. Indeed, the opposition commutes with the
diagram action and takes each fundamental weight to the negative of its
partner modulo the root lattice; so distinct paired orbits have inverse
characters and conjugate constants $C_i$, while on a self-paired orbit
an unramified nontrivial character is quadratic, and then $C_i>0$.

\emph{Step 8: orbits near the regular unipotent class of $M$.} We show
that, for a suitable choice of rational orbit over the points $x_m$ of
Step~5, the measures
\[
 |D_M(x_m)|^{1/2}\,d\dot h\quad\text{on }R'(F)\backslash M'(F),
 \qquad y=h^{-1}x_mh,
\]
can be replaced, on each fixed compact open set, by a fixed positive
multiple of
\begin{equation}\label{iit:scmeasure}
 dk_0\,dv_M,\qquad y_0=k_0^{-1}v_Mk_0,\quad k_0\in K_M,\quad
 v_M\in(N_0\cap M)(F).
\end{equation}
Here $K_M$ is a special compact subgroup transitive on the Borel flags
of $M$, chosen in the special compact subgroup $K_0$ of $G$ at the
origin of the apartment; one can take the compact subgroup at that
vertex in the derived group of $M$, since the origin is special for the
roots of $M$. More precisely, we show that there is $\varepsilon>0$
such that, off a set of mass $O(q^{-\varepsilon m})$, the two measures
can be coupled with $y$ and $y_0$ equal to precision $\varepsilon m$.
We may pass to a subsequence with a fixed embedding of $R$. The details
are needed because the torus in $G$ can be wildly ramified.

Over the component fields the derived group of $M$ is a product of
special linear and quasi-split special unitary groups, by Step~5. The
center of $M'$ is induced in the omitted coordinates, so $M'(F)$ maps
onto the points of the adjoint groups and $R'$ is the preimage of the
adjoint torus. We may therefore work with conjugation by general linear
and unitary similitude groups, whose central kernels over the adjoint
groups are also induced. For the small coordinate in $M/M_{\rm der}$
choose a lift near one in $T$ by smoothness, and lift its adjoint image
near one to general linear or unitary matrices, again by smoothness;
identify the coset of $M_{\rm der}$ with the corresponding coset of
matrices by retaining the derived coordinate. This is equivariant for
conjugation, since the two lifts have the same adjoint image. The
matrices of the torus lie in fixed matrix tori. In the linear case we
subtract the identity, and in the unitary case we use the Cayley
transform
\[
 X=(g-1)(\vartheta g-\bar\vartheta)^{-1},\qquad
 g=(1-\bar\vartheta X)(1-\vartheta X)^{-1},
\]
for a fixed $\vartheta\ne\bar\vartheta$ in the separable quadratic
field; it takes unitary matrices near one to self-adjoint matrices near
zero, also in characteristic two. Both changes of variables are regular
along the limiting unipotent and nilpotent sets, and the characteristic
coefficients determine the old spectrum, including its determinant, so
the fibers used below return to the specified cosets of matrices.

Consider one factor, over a component field $F'$ with residue size
$q'$, on the space of all or of self-adjoint $n\times n$ matrices. Write
${\rm ch}$ for the map to the $n$ characteristic coefficients, and
${\rm cyc}(X)$ for the maximum absolute value of the coefficients, as a
polynomial in the vector $e$, of $\det(e,Xe,\ldots,X^{n-1}e)$; absolute values
extend that of $F'$. On a fixed compact set, the orbital measure just
specified is, for large $m$, a fixed positive multiple of $|dX/d{\rm
ch}|$ on its rational orbit. Indeed, after separable splitting the
transverse orbit determinant is the product of the eigenvalue
differences over ordered pairs, and the determinant of $d\,{\rm ch}$
on the commuting space is the Vandermonde product, up to fixed basis
constants. In absolute value their quotient is the half discriminant up
to a constant, since the eigenvalues before the change of variables
tend to one and its denominators have fixed absolute value. The
comparison extends by invariance, and it uses the full coefficient
space even when a scalar power map is inseparable.

The eigenvalues tend to zero to linear precision, and their pairwise
distances on each factor are comparable, by Step~5. After a small
scalar translation in $F'$ they satisfy $|\lambda_i|\le\delta$ and
$|\lambda_i-\lambda_j|\ge\delta/C'$ for some $\delta>0$ and a fixed
$C'$. Indeed, in a common Galois splitting field $E'/F'$ choose an
eigenvalue $\lambda_1$ and $u\in E'$ with ${\rm Tr}_{E'/F'}u=1$, and
subtract ${\rm Tr}_{E'/F'}(u\lambda_1)$; all conjugates of $\lambda_1$
differ by at most the diameter, and we may enlarge $\delta$ by a
bounded factor. Scalar translation preserves ${\rm cyc}$ and has
triangular Jacobian one on the coefficients.

We prove, on each compact set, the uniform bound
\begin{equation}\label{iit:sctail}
 \int_{{\rm ch}^{-1}(b'),\ {\rm cyc}\le q'^{-l}}|dX/d{\rm ch}|
     \ll q'^{-\varepsilon' l}\qquad(l\ge0)
\end{equation}
for some $\varepsilon'>0$, together with a bound for the total mass, for
the fibers ${\rm ch}^{-1}(b')$ of these separated spectra and for the
regular part of the nilpotent fiber. At a cyclic matrix $d\,{\rm ch}$
is onto, by the companion slice after splitting. Away from the nilpotent
fiber this suffices by compactness, since a nonzero limiting spectrum
in the centered family is separable.

At a nilpotent $X_0$ grade each Jordan chain of length $d$ by
$1-d,3-d,\ldots,d-1$ in the order of application of $X_0$. In the
hermitian case take a longest chain generated by a vector $e$ with
$\langle e,X_0^{d-1}e\rangle\ne0$; such $e$ exists by the nondegenerate
trace pairing of the separable extension, applied to the nonzero
hermitian form defined by $X_0^{d-1}$. The chain is nondegenerate. For
$j=1,\ldots,d-1$ replace $e$ by $e+u'X_0^je$ to kill $\langle
e,X_0^{d-1-j}e\rangle$, using the trace of $u'$ times the leading
value; the higher pairings stay unchanged. Repeating on the orthogonal
complement, the grading becomes a rational cocharacter $h_{X_0}$ of the
linear or unitary group, also in characteristic two.

Choose a graded complement $\mathfrak c$ to the orbit tangent space
$[\mathfrak h,X_0]$ for this group, where $\mathfrak h$ is its Lie
algebra. In the transverse slice $X_0+\mathfrak c$ the dilation
${\rm dil}_t(X')=t^2\Ad(h_{X_0}(t)^{-1})X'$ has positive weights.
Indeed, after splitting, the dual of the quotient by the orbit tangent
space is the commuting algebra, by the trace pairing; between two chains
of lengths $d_1$ and $d_2$ the commuting maps have weights
$|d_1-d_2|,|d_1-d_2|+2,\ldots,d_1+d_2-2$, by the possible images of a
generator, and the slice weights are these plus two. Their sum is
$n^2+z_{X_0}$, where $z_{X_0}=\sum\min(d_1,d_2)$ over ordered pairs of
chains. The $i$-th characteristic coefficient has weight $2i$, so the
fiber measure on the slice scales by $|t|^{z_{X_0}-n}$, with strictly
positive exponent at a nonregular nilpotent. Analytic group coordinates transverse to the
stabilizer, times this slice, give an invertible chart, by the
differential, with constant absolute Jacobian on small boxes. Thickening
a slice box by a fixed group box therefore compares its fiber mass with
the ambient mass by a fixed factor, and changes ${\rm cyc}$ by bounded
factors in both directions.

We proceed downwards in the dimension of the geometric nilpotent
orbit. In a sufficiently small weight box $\mathfrak c_0\subset
\mathfrak c$ at zero all other nilpotents of the slice have larger orbit
dimension: ranks of powers cannot drop there, and equal ranks specify
the geometric orbit, which is isolated in its transverse slice because
the matrix centralizer is smooth after splitting. A strict increase in
the dominance order strictly decreases $z_{X_0}$, the sum of the
squares of the column lengths. On the compact annulus $\mathfrak
c_0\setminus{\rm dil}_{\varpi'}(\mathfrak c_0)$, where $\varpi'$ is a uniformizer of
$F'$, the bounds follow by thickening and induction, starting from the
cyclic case. For the $j$-th dilate the mass is
$O(q'^{-j(z_{X_0}-n)})$.
Rescaling divides all eigenvalues by $\varpi'^{2j}$, which preserves
the separation ratio, and the rescaled roots on the annulus are bounded.
The condition in \eqref{iit:sctail} implies ${\rm cyc}\ll q'^{-l+C''j}$
before dilation, for a fixed $C''$, by the polynomial determinant and
the inverse changes of basis. For $j\le l/(2\max(C'',1))$ we use the
inductive tail, and above this range we sum the geometric bound. This
proves \eqref{iit:sctail}, and the total bound by compactness.

Next we pass to a single orbit. The rational regular nilpotents
correspond to a single adjoint orbit of regular unipotents. The kernel
flag is rational, and self-dual in the unitary case. Move it to the
standard flag by $K_M$, normalize the simple coordinates by $T'$ and
remove the higher coordinates successively: the map in height $j\ge2$
from height $j-1$ is the bracket with the sum of the simple root
vectors, which is onto after splitting, by successive differences on
the matrix diagonals, hence over the component field; fix linear right
inverses. The measure on the regular nilpotent fiber is a positive
multiple of \eqref{iit:scmeasure}. Indeed, the bundle of pairs of a
Borel subgroup and an element of its unipotent radical maps
isomorphically onto the regular part, by the kernel flag, and the
determinants on the flag and on the radical cancel; this gives the
invariant density, expressed with the compact flag measure as in
\eqref{iit:scmeasure}. The other points have measure zero in that
expression.

For the precision, cut off ${\rm cyc}<q'^{-l}$ with
$l=\lfloor\varepsilon_0m\rfloor$, where $\varepsilon_0$ is small. On
the rest a maximal minor of $d\,{\rm ch}$ has valuation $O(1+l)$, by
the Nullstellensatz applied to each cyclic determinant coefficient,
since the common zero set of the minors is the noncyclic locus. On the
nilpotent fiber the simple valuations in the compact flag frame are
also $O(1+l)$, since in triangular coordinates the cyclic determinant
contains every simple entry to a positive power; conjugation to a fixed
regular unipotent therefore costs $O(1+l)$ digits, by the successive
operations above. Partition the retained compact open set into balls of
precision $\lceil C'(1+l)\rceil$, with $C'$ sufficiently large, on which
the cut is constant. Replacing the input coordinates of the minor by
${\rm ch}$, and keeping the complementary coordinates, gives on each
ball an isomorphism onto a translate of the lattice of its differential,
with constant absolute Jacobian: after the inverse differential is
applied, the nonlinear error is strictly contracting. This lattice
contains the shift of the coefficients with the other coordinates
unchanged, since $\varepsilon_0$ is chosen small after $C'$. Thus the
moving and the limiting masses agree on every retained ball and can be
coupled there.

After the bounded loss just estimated, every moving point in these
balls is conjugate into a fixed small chart at the same regular
unipotent. In matrix coordinates a local section of ${\rm ch}$ there,
times conjugation transverse to the stabilizer, is invertible, by the
cyclic differential and the smoothness of the centralizer. Hence all
the retained moving points belong to the adjoint orbit of the value of
this section; we choose this orbit, having enlarged the compact sets
first to contain the reference chart. It is geometrically the orbit of
the given torus, and its rational embeddings up to conjugacy form a
finite list, by finiteness of $H^1(F,R)$; we pass to a subsequence and
transport the points into one fixed $R$. The estimates apply to
products, by the bounds for the total mass, with fixed changes of the
valuation units. This proves the claimed coupling. It also gives
$g_*\in G'(F)$, depending on $m$, such that $g_*^{-1}x_mg_*$ approaches,
to linear precision, a fixed upper unipotent element all of whose
simple coordinates are one. Indeed, take the section in $M$ with these
Levi coordinates at the limit, and then solve $n^{-1}yny^{-1}=v$ in
$N(F)$ for a fixed $v$ whose omitted simple coordinates are one. This
equation is triangular by height outside $M$, with invertible diagonal
$\Ad(y)-1$, and only the product $vy$ needs to be close to the chosen
unipotent.

\emph{Step 9: the radial integral.} Take for $\xi$ the restriction to
the apartment of \S\ref{pi:whittaker-germ-s2} of a nonzero dominant
minuscule weight of $G$ over a splitting field. Such a weight exists in
the types of $G$ left by $\chi\ne1$: a minuscule end node in type A, the
spin weight in type B, the vector weight in types C and D, node $1$ in
type $E_6$ and node $7$ in type $E_7$. It is positive on every nonzero
dominant direction, by irreducibility. Write $o$ for the special origin
and $b_o$ for the radial height of \eqref{pi:whittaker-germ-4} with
center $o$. In the following formulas $x=x_m$. On $G'(F)$ use the Haar
measure given by the Haar measure of $G(F)$ followed by the probability
measure on $G'(F)/{\rm im}\,G(F)$; this quotient is compact, with
representatives in a compact part of $T'(F)$, by the Bruhat
decomposition and the central isogeny, and the image is closed since
the isogeny is finite. For a finite set of representatives $\tau$ in
the apartment of the $G(F)$-orbits of facets put
\[
 \varphi_\tau(y)=(-1)^{\dim\tau}\,\one_{G_\tau}(y)\,
        \tr\bigl(Y(y)\mid V_\tau\bigr),\qquad
 G_\tau=\Stab_{G(F)}(\tau),
\]
using a common generating level, with the traces on the facet spaces
taken linearly in $Y$. On $R'(F)\backslash G'(F)$ use the measure
$|D_G(x)|^{1/2}\,d\dot g$, and put
\[
 \mathcal W_z(g,\tau)=\int_{R'(F)}
   e^{-z\max_{\lambda\in\bar\tau}b_o(ag\lambda)}\,da .
\]
Then
\begin{equation}\label{iit:scradial}
 \widetilde\Theta_Y(x)=\CT_{z=0}\sum_\tau\frac1{\vol G_\tau}
   \int_{R'(F)\backslash G'(F)}\varphi_\tau(g^{-1}xg)\,\chi(g)\,
   \mathcal W_z(g,\tau)\,|D_G(x)|^{1/2}\,d\dot g .
\end{equation}

To prove \eqref{iit:scradial}, apply the radial truncation of
\S\ref{pi:whittaker-germ-s4} to $b^{-1}xb$ with center $b^{-1}o$, for
each compact representative $b$ above; the center is fixed for large
$m$. The convexity and admissibility arguments there apply to this
height, which is affine on each simplex, and for fixed $x$ the argument
for stabilization works uniformly in $b$. Indeed, if $g^{-1}xg$ lies in
a fixed compact set, then $g$ moves $o$ by $O(1+m)$ modulo left
multiplication by $R'(F)$. To see this, use a fixed finite Galois
splitting field and a frame $p_0$ taking $T$ to $R$. In split Iwasawa
coordinates $p_0^{-1}g=t'n'k'$ the unipotent coordinates have
valuation at least $-O(1+m)$, by the height-triangular equations for
conjugation by $p_0^{-1}xp_0$, whose root differences have valuations
$O(m)$; such a unipotent element moves the origin by $O(1+m)$, as one
sees by conjugating with a strictly dominant cocharacter. Thus $go$ is
within $O(1+m)$ of the apartment of $R$. Average the nearby apartment
point over the Galois group: it stays that close, since $go$ is fixed,
and the invariant cocharacters evaluated at a uniformizer act
cocompactly on the fixed affine space. Here we use the equivariant
embedding of apartments of \cite[Theorem~11]{iitChanfiSC} for the
adjoint group, with the same valuation on the splitting field; its
direction map on the standard apartment is the usual inclusion, by
equivariance under split cocharacters, and only the inclusion of the
building over $F$ in the fixed set is used. The bound also holds for
sufficiently small regular torus perturbations with the same root
valuations.

In particular, for fixed $x$ all relevant conjugators modulo the torus
range over a compact set. A small torus perturbation preserves the
fixed facets and their traces in both directions at every radius.
Conjugation by a sufficiently small neighborhood fixing the center,
together with torus perturbation, gives an open chart, by regularity.
Average there as in the proof of \eqref{pi:whittaker-germ-6}: the
finite image of the averaging operator eventually lies in the span of
the retained vertex spaces, so the truncated trace stabilizes to the
character. One can use a common neighborhood after shrinking, since the
$b$ range over a compact set and there are finitely many centers.
Multiply by $\chi(b)$, average over the quotient, and put $g=bg_0$ for
the facet $g_0\tau$; this gives the Haar integral with the stabilizer
volume in \eqref{iit:scradial}. Taking the Laplace transform of the
cutoff with $ze^{-zR_0}\,dR_0$ in the radius $R_0$, and integrating
first over the left torus, gives $\mathcal W_z$. The integrand descends
to $R'(F)\backslash G'(F)$ since $\chi$ is trivial on $R'(F)$.

We next bound the terms, in order to take the constant term. Modulo a
compact set, with finitely many cosets, $R'(F)$ is a lattice of
translations, of rank $n_R$, by the values at $\varpi$ of cocharacters
of the split center of $M'$. Use \eqref{pi:whittaker-germ-4} with these
translations on the left. The height is a maximum of a fixed list of
rational linear forms in the lattice variable plus shifts $O(1+m)$, by
the displacement bound, after the origin of the lattice has been
translated; this holds also for the maximum over a facet. The unshifted
maximum is positive off zero. Hence the lattice estimate of
\S\ref{pi:whittaker-germ-s1} gives a pole of order at most $n_R$, with
positive leading coefficient independent of the shifts, and a constant
term $O((1+m)^{n_R})$; for $n_R=0$ the leading coefficient is the volume
of $R'(F)$. The same bounds, with $1+m+S$ in place of $1+m$, apply
after an extra shift of size $S$. In particular the constant term may be taken under compact
integrals, and discarded mass that is exponentially small in $m$ costs
$o(1)$. For shifts with exponential tails use the cone estimate after
\eqref{pi:whittaker-germ-7}, multiplying first by $z^{n_R}$. No bound on
the radius of stabilization as $x$ varies is needed.

Disintegrate $G'(F)$ in the order $M'(F)N(F)K_0$, with measures a
constant times $dh\,dn\,dk$. Indeed, $dh\,dn$ is a left Haar measure on
the parabolic subgroup, which together with $K_0$ acts transitively, by
the Iwasawa decomposition, and the formula follows by uniqueness of the
invariant measure, even if the image of $K_0$ is not open. With
$y=h^{-1}xh$, change variables by $v=n^{-1}yny^{-1}$. Its absolute
Jacobian is $|D_G(x)/D_M(x)|^{1/2}$, by the triangular calculation of
Step~8 and compactness of $x$. We are left with the normalized Levi
measure and $dv\,dk$, testing $k^{-1}vyk$. The contributing $y$ and $v$
lie in fixed compact sets, by the Levi projection and the compact facet
stabilizers. Couple $y$ with $k_0^{-1}v_Mk_0$ as in
\eqref{iit:scmeasure}, keeping $v$ and $k$. Then for the conjugator
$g=hnk$ the argument of the trace is within linear precision of
\[
 k_1^{-1}v_1k_1,\qquad k_1=k_0k\in K_0,\quad
 v_1=(k_0vk_0^{-1})v_M\in N_0(F).
\]
The limiting measure is a positive constant times $dv_1\,dk_1$, by
product Haar measure and compactness of $K_M$; we enlarge the initial
compact sets to contain the projections of all the limiting supports.
This coupling compares the arguments of the traces. It remains to
account for the cutoff and for the character of the conjugator.

\emph{Step 10: comparison of heights.} Suppose that $g_j^{-1}xg_j$ is
within precision $\varepsilon_1m$ of $v_j\in N_0(F)$, in a fixed compact
set, for $j=1,2$, with all simple valuations at most $\varepsilon_2m$,
where $\varepsilon_2>0$ is sufficiently small relative to
$\varepsilon_1$. Let $b\in T'(F)$ have simple coordinates
$t_i(v_2)/t_i(v_1)$. We claim that there is $a_0\in R'(F)$ such that
for every $a\in R'(F)$ and every bounded $\lambda$ in the standard
apartment, measured from $o$,
\begin{equation}\label{iit:scheight}
\begin{split}
 b_o\bigl(ag_2(o+\lambda)\bigr)
    &=b_o(aa_0^{-1}g_1o)+\xi(\lambda)-\xi({\rm val}(b)),\\
 \chi(g_2)&=\chi(g_1)\chi(b)^{-1},
\end{split}
\end{equation}
where ${\rm val}(b)$ is the translation vector of $b$.

Use the group $P$ of Step~5 to lift $g_j$ and $b$ rationally, with $b$
in the Borel torus of $P$. Take $p_0\in G$ over the fixed splitting
field as in Step~9, and write
\[
 g_j^{-1}p_0\dot w=\bar n_{j,w}\,a_{j,w}\,n_{j,w}.
\]
The negative factors are within precision $\varepsilon_3m$ of one, with
$\varepsilon_3$ much larger than $\varepsilon_2$, by the flag incidence
estimate of \S\ref{pi:whittaker-germ-s5} applied to the two nearly
unipotent elements. Put $d_w=a_{2,w}a_{1,w}^{-1}$, and write $\simeq$
for a quotient equal to one to some positive linear precision. Comparing
simple coordinates and applying the rank-one identity of Step~6 gives
\[
 d_{ws_\beta}\simeq d_w\,\beta^\vee\bigl(\beta(b/d_w)\bigr),\qquad
 d_w\simeq b\,w^{-1}(d_*),\quad d_*=b^{-1}d_1 .
\]
Indeed, the common root difference cancels in the ratio, and after
division by $b$ the recursion is a reflection; the precision is relative
on the torus, also for unbounded valuations. The two factorizations at
$w=1$ are transported by $\gamma$ to those at the Weyl part of
$p_0^{-1}\gamma(p_0)$, with the same right torus multiplier.
Consequently $p_0d_*p_0^{-1}$ is fixed by the Galois group up to this
precision in $R_P$, and it differs by a factor tending to one from some
$\tilde a_0\in R_P(F)$. For this assertion its valuation is exactly
invariant: translate by rational cocharacters evaluated at a uniformizer
into a fixed compact set, where every limit point is rational, and undo
the translation. This suffices, since from now on only a relative error
tending to zero is needed. The projection of $d_1$ to $P_{\rm ab}$ is
the image of $g_2^{-1}g_1$, so the smoothness of the character on
$P_{\rm ab}(F)$ and its triviality on $R'(F)$ give the second assertion
of \eqref{iit:scheight}.

For the first assertion extend the split minuscule representation whose
highest weight was chosen in Step~9 to $P$ by a character of $I$ agreeing on the finite
center, and call it $\rho_\xi$. Use an integral weight basis obtained
from a highest weight vector by pinned representatives; its weights
have multiplicity one, since the integral minuscule module consists of
the extremal lines, and its root strings have length at most one, so
the basis and the integral root matrices survive reduction. Write
$o_*$ for the split apartment coordinate of $o$ and $\Delta_\lambda$
for the diagonal scaling by $q^{-\mu(\lambda)}$ on the weight $\mu$, in
the semisimple directions. In the sup operator norm
\[
 b_o\bigl(g(o+\lambda)\bigr)=
 \log_q\frac{\|\Delta_{o_*+\lambda}^{-1}\rho_\xi(g^{-1})\Delta_{o_*}\|}
        {|\det\rho_\xi(g^{-1})|^{1/\dim\rho_\xi}} .
\]
Indeed, the weighted norm at a split apartment point is preserved by
its fixer: for root subgroups this follows from the integral root
matrices and the valuation bound at the point, and the normalizer acts
by its permutations and torus scalings. So one may compute on an
apartment containing both points, where the maximum of the weights on
the displacement gives the dominant height, all weights being
extremal. The rational direction is included with its original
valuation by the embedding of buildings of Step~9, and the denominator
removes the central scalar; equivalently, a lift to the simply connected
group over an algebraic extension gives the same formula without the
denominator.

The column of $\rho_\xi(g_j^{-1}p_0)$ indexed by $w$ applied to the
highest weight is, up to a common sign and a relative error tending to
zero, the highest weight vector times the extended highest character
of $a_{j,w}$; this follows by applying the factorization to the highest
weight vector. The leading entries for $j=2$ are those for $j=1$
multiplied by the highest character of $b$ and by the corresponding
column character of $p_0^{-1}\tilde a_0p_0$, up to relative errors
tending to zero. Right multiplication by the diagonal matrix of
$p_0^{-1}a^{-1}p_0$ preserves these columnwise bounds uniformly in $a$.
The remaining fixed invertible matrix $\rho_\xi(p_0^{-1})\Delta_{o_*}$
can decrease the maximum norm by at most a fixed factor, by its
inverse, so the errors have strictly smaller norm even after the
bounded scalings on the left, and the norm is exactly that of the
leading row. Taking the ratio, the determinant factors remove the
central part of $b$ by the same projection to $P_{\rm ab}$, and the
residual factor is $q^{\xi(\lambda)-\xi({\rm val}(b))}$, with $a_0$ the
image of $\tilde a_0$. This proves \eqref{iit:scheight}.

\emph{Step 11: evaluation.} For each $k_1$ and $\tau$ write
$k_1\tau=b_0\tau'$ with $b_0\in B_G(F)$ and $\tau'\in\mathcal F$, as in
\eqref{pi:whittaker-germ-2}; retraction along $N_0$ identifies the
orbits of facets with the apartment, so these are exactly the Borel
representatives, and only finitely many $b_0$ are needed, since $K_0\tau$
is finite. Put
\[
 v'=b_0^{-1}v_1b_0,\qquad g'=gk_1^{-1}b_0 .
\]
By transport and local constancy on the fixed compact sets, the trace
becomes $\varphi_{\tau'}(v')$; moreover $g'\tau'=g\tau$ and
$\chi(g')=\chi(g)$. Discard the sets on which a simple valuation of
$v'$ exceeds $\varepsilon_2m$; their mass is exponentially small, by
the tails of the simple coordinates in \S\ref{pi:whittaker-germ-s2}. Use
\eqref{iit:scheight} with the reference conjugator $g_*$ of Step~8 as
$g_1$ and $g'$ as $g_2$; the translation by $a_0$ disappears in the
torus integral. With
$\mathcal J_m(z)=\int_{R'(F)}e^{-zb_o(ag_*o)}\,da$ this gives
\[
 \chi(g)\,\mathcal W_z(g,\tau)
  =\chi(g_*)\,\chi(t(v'))^{-1}e^{-z(h_{\tau'}-\xi(r(v')))}\,
   \mathcal J_m(z).
\]
The original and the replacement integrals on the discarded sets both
cost $o(1)$ at the constant term, by the radial bounds of Step~9. For
unbounded simple valuations on an exceptional part of the coupling use
the Cauchy--Schwarz inequality and the exponential tails of the limiting
measure. Thus one may integrate over the whole limiting measure.

The substitution from $v_1$ to $v'$ contributes
$\delta_B(b_0)=|\det(\Ad(b_0)\mid\Lie N_0)|$. For each $\tau'$ in the
$G(F)$-orbit of $\tau$, Iwasawa integration in the order $TN_0K_0$
gives
\[
 \vol G_\tau=c_B\,\vol\bigl((N_0)_{\tau'}\bigr)
   \int_{k_1\tau\in B_G(F)\tau'}\delta_B(b_0)\,dk_1 ,
\]
where $c_B>0$ does not depend on the facets and the maximal compact
subgroup of $T(F)$ has volume one. Indeed, integrate the indicator of
$g_0\tau=\tau'$: at $k_1$ the allowed Borel set is the right translate
by $b_0^{-1}$ of the Borel stabilizer of $\tau'$, whose torus component
has valuation zero, by retraction. This gives the formula with exactly
the displayed modulus. Each $\tau'$ occurs for exactly one $\tau$, so
the remaining signed integrals have exactly the coefficients $c_{\tau'}$
of \eqref{iit:scmoment}, up to a common positive constant. We conclude
from \eqref{iit:scradial} that
\[
 \widetilde\Theta_Y(x_m)=c_R\,\chi(g_*)\,
   \CT_{z=0}\bigl(\mathcal J_m(z)\,\mathcal C_\chi(z)\bigr)+o(1)
 \qquad\text{for some } c_R>0 .
\]
The coefficient of $z^{-n_R}$ in $\mathcal J_m$ is strictly positive and
independent of $m$, by the lattice estimate (also for $n_R=0$), while
$\mathcal C_\chi(z)=O(z^{n_R})$. It follows from \eqref{iit:scmoment}
and Step~7 that
\[
 \frac{\widetilde\Theta_Y(x_m)}{\chi(g_*)\,\epsilon_L(V_H-V_G,\psi_F)}
   \longrightarrow c_+\,c\qquad\text{for some } c_+>0 .
\]
On the endoscopic side, $\widetilde\Theta_Y(x_m)/\chi(g_*)=
\widetilde\Theta_Y(g_*^{-1}x_mg_*)$, and by \eqref{iit:scphase}, applied
at the points $g_*^{-1}x_mg_*$, the same quotient tends
to the sum over the orderings of the positive limits on $H$ of Step~5,
and there is at least one ordering. Thus $c$ is real and positive, and
$c=1$ by \eqref{iit:scnorm}. Together with \eqref{iit:scline} this
proves \eqref{iit:scidentity}; the Euler pairing was computed in
Step~2.
\end{proof}
\space

\begin{lemma}[Transfer of the stable character at a lift of $s$]
\label{iit:column}
Let $\Phi=\iota\Phi_D$ be a bounded L-parameter factoring through the
L-embedding $\iota$ of the pointed section, and let $\dot s$ be a lift
of $s$ of finite order, possibly on a finite central enlargement. For
the isometry groups, their extensions by scalars and the central
pullbacks used below, one has on the form $x$
\begin{equation}\label{iit:pointedeq}
 \mathcal T_{x,\dot s} S_{D,\Phi_D}
  =e_x X_x(\dot s),\qquad
 X_x(\dot s)=\sum_\eta\tr(\dot s\mid\eta)
                   \Theta_{\pi_x(\Phi,\eta)} .
\end{equation}
Here $S_{D,\Phi_D}$ is the stable character on the quasi-split form, in
which each member is weighted by the dimension of its enhancement, and
$e_x$ is the Kottwitz sign. Put $C=Z_{\widehat G}(\Phi)$. For a basic
object $x=b$, $\eta$ runs over the positive enhancements of $\Phi$ of
weight $b$, and $\dot s=s$. For a rigid object $x$ of band in a finite
central subgroup $D_0\subset Z(G)$, $\eta$ runs over the positive
enhancements of central character $\chi_x$, that is, the irreducible
representations of $\overline C_{D_0}=\pi_0(p_{D_0}^{-1}C)$ with this
central character (\S\ref{pi:rigid-weights}), and $\dot s$ is a lift of
$s$ to $p_{D_0}^{-1}C$; on increasing $D_0$ any lift of finite order to
a finite central enlargement is of this form. In either case the sum
may be empty.
\end{lemma}

\begin{proof}
For the endoscopy of signs on the split groups, and for the indicated
pure forms on invariant test functions, this is the bounded case of
\eqref{pi:classical-transfer-2} and \eqref{pi:pure-labels-3}. We give
the extension. The local calculations in the proof are made at fixed
level, on elliptic data and on tori, for L-parameters, before any
projection to an Arthur character.

The plan is as follows. Two compatible flags reduce the identity to
the elliptic case (Step~1). In the elliptic case a pointed selection
with an auxiliary spectator at a split point shows which power of $s$
and which weight occur (Steps~2--4). The trace with the spectator in
Step~4 is a retracted trace on a framed finite level, compared with the
compact averages at every Newton stratum that occurs. A projector
calculation, in which the old actions are evaluated on a neutral
source, and an Euler pairing then fix the scalar and test each
enhancement (Steps~5--7). Finally we remove the central ambiguity in
the selected Langlands parameter by a separating local parameter and a
simultaneous selection at two places (Step~8), and we show that the
resulting common index is trivial by explicit reference calculations
(Step~9).

\emph{Step 1: the two flags.} Let $C=Z_{\widehat G}(\Phi)$ and choose a
generic cocharacter $y$ of a maximal torus $S$ of $Z_C(s)^\circ$. We
make $y$ dominant first in $D$, then in $\widehat G$, transporting the
first pinning. The transported action $q_\gamma$ lies in
$W_M\delta_\gamma$, for $M=Z_{\widehat G}(y)$ and the pinned action
$\delta_\gamma$ on $\widehat G$, by uniqueness of the dominant
representative. The small Levi subgroup is $D_M=Z_D(y)=Z_M(s)^\circ$.
The connected fixed centers of both Levi subgroups are $S$: they
contain $S$ and lie in its centralizer in $Z_C(s)^\circ$. For a torus
to be tested, with action $g_\gamma$, the common indexing set is
\[
 W_{D_M}v\in W_{D_M}\backslash W(\widehat G),\qquad
 vg_\gamma v^{-1}\in W_{D_M}q_\gamma\quad(\text{all }\gamma).
\]
Factoring through $W_D$ gives the small flag and its ordering;
factoring through $W_M$ gives the ambient rational flag and the
ordering of the Levi subgroup. In either case the second coset lies in
the stabilizer of the first. The deleted positive roots have positive
value on $y$, so they are asymmetric, and both inversion sets lie in
the Levi subgroups. The root factors and the splitting factors thus
agree, using the full $q_\gamma$ in the torus factor. The discriminants
are the two normalized determinants of the flags, and the right
torsor is transported along the ambient flag.

Put $S_0=(S\cap\widehat G_{\rm der})^\circ$. The omitted simple roots
are permuted in the pinned frame, which gives $Z(M)^\Gamma=Z(\widehat
G)^\Gamma S_0$. The basic weight extends trivially on $S_0$ precisely
when it kills the intersection; otherwise both the reductions and the
enhancements are absent. With that extension, the branching formula
\eqref{pi:chambers-4}, or \eqref{pi:rigid-weights-5} on a rigid form,
sums the restricted characters at the same $s$, and the differences of
split ranks agree. This reduces the identity to the elliptic case.

\smallskip
\noindent\emph{The finite band.} For a rigid object we reduce to a
group with torus center. Choose an inclusion $G\subset G_1$ suitable at
the semisimple parameter of $\Phi$, as in \S\ref{pi:rigid-kernels-s1},
and put $Q=G_1/G$. We lift the bounded parameter and the pointed
section across the dual quotient $\widehat G_1\to\widehat G$, whose
kernel $\widehat Q$ is a torus. The map of centralizers of the lifted
parameter is onto, with connected central kernel $\widehat Q^\Gamma$.
Hence $s$ has a lift $s_1$ centralizing the lifted parameter, and $s_1$
may be taken of finite order, by extracting in $\widehat Q^\Gamma$ a
root of a power of a first lift. The preimage of $D$ is connected, and
it centralizes $s_1$, by the common torus and the root equations. A
lifted section therefore centralizes $s_1$ as well, since on the Weil
group its values differ from those of the lifted parameter by elements
of this preimage. We transport the pinning and obtain the smaller
parameter by division by the lifted section. By
\eqref{pi:rigid-kernels-3} the pair $\dot s_1=(s_1,\dot s)$ is a lift
of $s_1$ to $\widehat{G_1/D_0}=\widehat G_1\times_{\widehat
G}\widehat G_{D_0}$.

By \eqref{pi:rigid-weights-3}, applied with the torus center of $G_1$,
the pushed rigid object is $x_1=y\,x_{b_1}$ for a basic object $b_1$ of
$G_1$. On a common sufficiently large band, the passage from the
identity for $b_1$ to the identity for $x_1$ multiplies both sides by
\[
       \epsilon_{b_1}(\dot s_1)^{-1}\chi_y(\dot s_1).
\]
On the spectral side this is \eqref{pi:rigid-weights-1} together with
\eqref{pi:rigid-weights-3}. On the side of transfer we apply the same
comparison to the identifying right torsor on the ordered torus: the
rational Newton functional there is the restriction of $\nu_{b_1}$,
since the Newton point is central, and multiplication of the torsor by
$y$ contributes its positive pairing; the other absolute factors are
unchanged. We then restrict to $G$ on regular charts, by
\eqref{pi:rigid-kernels-5} at $\dot s_1$ on the ambient side and by
\eqref{pi:central-branching-1} at one on the smaller side. In ordered
frames the two maps of tori are the same; the root values, the simply
connected splitting calculation and the difference of the Borel modules
agree; the torus character pulls back by reciprocity, as in Step~6; the
right torsor is pushed forward under the inclusion; and the signs agree
by the adjoint isomorphism. This gives the identity at the specified
lift. Descent to the original band is the finite descent of
\S\ref{pi:rigid-weights-s1}. In particular no averaging over lifts
occurs. After this reduction we remove the maximal split central torus
by a linear graph. This needs a pointed section with representatives on
the derived cover, which we construct first.

\smallskip
\noindent\emph{A pointed section on the derived cover.} Write $s=s_*z$
with $z\in Z(\widehat G)$ and $s_*$ in the simply connected cover
$\widehat G_{\rm sc}$ of the derived group, both of finite order, and put
$D_*=Z_{\widehat G_{\rm sc}}(s_*)^\circ$. We show that the prescribed
pinned action on $D$ is induced by a section of finite image whose
values have representatives in $\widehat G_{\rm sc}$; such a section
need not fix $s_*$ itself. Its image in $\widehat G$ differs from the
given pointed section by a $Z(D)$-valued cocycle, since two elements
inducing the same pinned automorphism of $D$ differ by an element
centralizing $D$, which lies in $Z(D)$ because $D$ contains a maximal
torus; we change the smaller parameter inversely. This change leaves
the discrepancy of the marking on the cover unchanged. We inflate the
finite action on the root data to the absolute Galois group of the
local field $k$ of the lemma.

For each element of this group the lifts to $\widehat G_{\rm sc}$
inducing the prescribed pinned action on $D_*$ form a coset of
$Z(D_*)$, nonempty since $\widehat G=\widehat G_{\rm
der}Z(\widehat G)^\circ$. Their multiplication errors form a two-cocycle
with values in $Z(D_*)$, and we must show that its class vanishes. We
work one orbit of simple factors at a time, on the stabilizer of a
factor, transporting by representatives of the other cosets
(equivalently, by Shapiro's lemma). Errors in $Z(D_*)^\circ$ of finite
order can be discarded. Indeed, for a complex torus $P$ with finite
action, $H^2(k,P_{\rm tor})=0$. For the torsion prime to the
characteristic, finite local duality in degree two and passage to the
direct limit give as dual the equivariant maps from this divisible
torsion to roots of unity; their images lie in the finite group of
roots of unity of a splitting field, so they are trivial. For the
torsion of order a power of the characteristic we use Artin--Schreier
vanishing on a pro-$p$ Sylow subgroup, and restriction and
corestriction. Thus, once the error class has been killed on
$\pi_0Z(D_*)$, we can correct by a continuous cochain of finite image,
lifting the first correction by torsion points and applying this
vanishing. The same local duality argument is used again in Step~8. It
remains to treat the component group.

In type A we use blocks of sizes $d_j$ on the defining space, of
dimension $N$. The pinned inverse transpose uses the alternating
antidiagonal matrix $J_d$, of determinant one and square
$(-1)^{d-1}$. For a block permutation $P_\gamma$ and a diagram bit
$a_\gamma$ we take the matrix
\[
 P_\gamma\,{\rm diag}(J_{d_j})^{a_\gamma}J_N^{-a_\gamma}
\]
over the pinned ambient action. Its multiplication errors are block
signs, given on composing two inverse transposes by $(-1)^{d_j-N}$. If
all the sizes are even, the determinants are one and the errors are
trivial. Otherwise we correct a negative determinant by $-1$ on one
block of odd size. The errors are still block signs, in the kernel of
$(z_j)\mapsto\prod_jz_j^{d_j}$, and they belong to its identity
component, since its component group has the odd order $\gcd_jd_j$.

In the vector realizations of types B, C and D the action carries the
eigenvalues of the marking to themselves or multiplies all of them by
$-1$, the latter only in even dimension. Write $\zeta$ for this
interchange character, in additive notation. We use the connected
centralizer in the vector group; in orthogonal type its inverse image
in the spin cover is connected, since it contains the full torus. On a
pair of eigenspaces that are not self-dual we use the general linear
pinning. Distinct inverse pairs exchanged by negation can be exchanged
by the ordinary permutation of the spaces and their duals, choosing
representatives $a,-a$. For the pair $i,-i$ of multiplicity $m$ we use
\[
 \begin{pmatrix}0&J_m\\ \varepsilon J_m^{-t}&0\end{pmatrix},
 \qquad \varepsilon=1\ \text{in orthogonal type},\quad
 \varepsilon=-1\ \text{in symplectic type}.
\]
It gives the pinned inverse transpose, and its square is the scalar
$\varepsilon(-1)^{m-1}$ in the connected block center. On the
symplectic spaces at $1$ and $-1$ we use the ordinary exchange if
required. This proves the symplectic case.

For the orthogonal case we use the pin group, with unit vectors of
square one. A pinned ambient diagram involution is represented by a
reflection of square one, so imposing the prescribed determinant in
the pin group gives exactly the calculation in the semidirect product
on the spin group. On an even orthogonal block we use a unit reflection
for the diagram bit, including inversion on a plane, and on an odd
block we correct the determinant by its scalar sign. We choose
identical pinnings on exchanged spaces. If some general linear
multiplicity $m$ is odd, the connected inverse image of its scalar
torus contains the spin kernel $-1$, since a turn of this torus turns
$m$ orthogonal planes; the same holds for an orthogonal plane. In these
cases all errors above the vector identities or the connected scalar
torus disappear on components.

We may thus take the general linear multiplicities even. An exchange of
two distinct hyperbolic pairs has a negative space of dimension $2m$,
and its lift has square $(-1)^m=1$. For $i,-i$ the displayed orthogonal
matrix squares to $-I$. Its $i$-eigenspace is a graph transverse to the
first isotropic space, hence lies in the same component of maximal
isotropic spaces, since $m$ is even; so the matrix is conjugate in
$\mathrm{SO}$ to $\mathrm{diag}(iI,-iI)$, matching the two
complementary spaces. The square of a spin lift therefore belongs to
the connected lifted scalar torus: conjugation fixes the two lifts of
$-I$ in this even block, and the diagonal element lifts into that
torus. These exchanges are even, and on the cover they commute with
the operations on disjoint blocks. The only possible remaining error
is in $\{1,-1\}$, from the orthogonal blocks at $1$ and $-1$.

In characteristic two this error dies by the same argument on
cohomological dimension. Otherwise let $M=\pi_0Z(D_*)$. By finite local
duality it suffices to treat the case of an equivariant map
$\lambda\colon M\to\mu_\infty(\bar k)$ that is nontrivial on $-1$,
since otherwise $H^2(k,\mu_2)\to H^2(k,M)$ is zero. On the stabilizer
of an orthogonal block of dimension $2j$, its volume element $v$
satisfies $v^2=(-1)^j$ and transforms by $v\mapsto(-1)^fv$, where $f$
is the diagram bit of the block. Applying $\lambda$ shows that $f=0$ for
$j$ even and that $f$ is the cyclotomic bit modulo four for $j$ odd. In
particular these bits are unramified. If these blocks are not
exchanged, the remaining error is therefore inflated from the
procyclic unramified group, of cohomological dimension one; the
correction of odd blocks by scalars is fixed by the same bits.

For two exchanged orthogonal spaces of dimension $2j$, the bit on their
stabilizer extends to $u=jc$ on the whole group, where $c$ is the
cyclotomic bit modulo four. By choosing the frame of the second space
we may take the two bits to be $u,u$, since their difference is a
cocycle of the permutation module that vanishes on the first
stabilizer, hence a coboundary; equivalently, we compose the exchange
with simultaneous unit reflections if needed when identifying the two
spaces. A lift of the exchange has square $(-1)^j$, a lift of the
simultaneous reflections has square $-1$, and their commutator is $-1$,
since the exchange interchanges the two Clifford factors. Thus the
error class is
\[
   j\,\zeta\cup\zeta+u\cup u+\zeta\cup u=0 .
\]
Indeed $u\cup u=0$, since $u$ is unramified, and $\zeta\cup\zeta=
\zeta\cup c$ by the norm of a square root in the quadratic extension,
$c$ being the class of $-1$. This finishes the calculation. If a
triality action occurs, we first restrict, in type $D_4$, to the
stabilizer of a vector node, of odd index. The component group above is
two-primary, by the affine relation with marks one and two in the
adjoint torus and the order of the covering center, so restriction is
injective on the obstruction, by corestriction. The calculation on the
stabilizer allowed arbitrary inverse pairs.

\smallskip
\noindent\emph{The compact-center reduction.} Write $A_0\simeq\mathbb
G_m^a$ for the maximal split central torus of $G$ and $i_0\colon A_0\to
G$ for the inclusion. Choose $d\colon G\to A_0$ restricting to the
power map $[n]$ on $A_0$, for some $n\ge1$: extend the coordinate
characters of $A_0$ rationally through the abelianization, average
over the Galois group and clear denominators. We use the linear graph
of \eqref{pi:stability-5} with
\[
 U_0={\rm GL}_n^a,\qquad L_0=G\times_{d,A_0,\det}U_0,\qquad
 G_c=L_0/\{(i_0(z),(z_jI_n)_j):z\in A_0\},
\]
and the same graph on the smaller group, by restriction of $d$ to the
common torus, which kills the smaller coroots. By ellipticity the
centers of the new groups have no fixed split direction. The dual group
of $L_0$ is the quotient of $\widehat G\times{\rm GL}_n^a$ by the
elements $(\widehat d(z),(z_j^{-1}I_n)_j)$, and $\widehat G_c$ is the
kernel there of $(g,h)\mapsto\widehat i_0(g)\det h$. As marking we take
the image of $(s,(\lambda_jI_n)_j)$, where $\lambda^n=\widehat
i_0(s)^{-1}$ and the $\lambda_j$ have finite order. The derived
representatives of the section constructed above, with auxiliary
component one, lie in this kernel and centralize the marking. Thus
only roots of a single element are chosen, and no root of a character
of the Weil group is needed. By the common torus and the root
equations, the connected smaller group is the corresponding kernel.

We lift $b$ uniquely to $L_0$, using the simply connected kernel of
$L_0\to G$ and the induced isomorphism of fundamental groups. Its image
$b'$ in the linear group has determinant $d(b)$, and its Newton point,
together with that of $b$, lies in the central graph; so the image on
$G_c$ is pure. At matching regular elements $t,t_b$ we choose, factor by
factor as in \S\ref{pi:stability-s4}, a bounded discrete linear
parameter with the inverse of the given central character on $A_0$,
whose character is nonzero at a regular elliptic element $h$ with
determinant $d(t)=d(t_b)$ and nonzero traces, and a matching element
$h_{b'}$; the construction there uses the division algebra of invariant
$1/n$ also when $b'$ is nontrivial. The central prescriptions on the
smaller and on the ambient side coincide, since the section has derived
representatives. The projected product parameters therefore land in
the kernels above, by torus reciprocity, and their derived Lie algebras
give the same discreteness test on the smaller side. No new Weyl
symmetry occurs on passage to the quotient, since a scalar preserving
each auxiliary characteristic polynomial preserves its nonzero trace.

We pull the identity for $G_c$ back to $L_0$ and compute there also by
restriction from $G\times U_0$, by \eqref{pi:central-branching-1}, at
the displayed marking on the ambient side and at one on the smaller
side. On ordered tori the root, splitting and Whittaker factors pull
back as in Step~6. The auxiliary roots cancel in the difference, and
the right torsor contributes the additional scalar $\langle
b',\lambda\rangle$, which is also the value at $\lambda$ of the
auxiliary central enhancement. The sign is $e_be_{b'}$. By the linear
comparison of \S\ref{pi:stability-s4}, the auxiliary character on the
form is $e_{b'}$ times the nonzero split value. Canceling the common
scalar and the split value gives the identity for $b$ on $G$. For the
separating test of Step~8 one may instead start with the derived
section and a parameter with trivial split central projection, using
principal triples on the added factors; the identification of the
cyclic kernels and of the scalar conjugators in Step~8 applies to this
test. The cancellation for the originally prescribed parameter uses the
unrestricted linear choice just made. In Step~8 the same reduction is
applied once more, after the free central directions have been
adjoined, and Steps~2--7 are applied to the resulting group, which has
compact center.

\emph{Step 2: separating the powers of $s$.} We recall the elliptic
calculation in more detail, since passing from an identity on the
quasi-split form to individual insertions by restriction of parameters
would lose this step. Consider first the problem with compact center
and discrete smaller parameter.

The scalar in Step~6 is fixed by Lemma~\ref{iit:sccomparison}, the
comparison on the simply connected cover $G_{\rm sc}$ of the derived
group at the image $\bar s$ of $s$ in the adjoint dual group. That
lemma is used only in Step~6, after proportionality on elliptic test
functions on the quasi-split form has been proved. Its proof uses the
following parts of the present proof: the two flag formulas of Step~1;
the calculation below, from the paragraph on the common torus through
Step~5; the paragraphs of Step~7 on the second full copy, on the
subtraction of the standard terms and on the weak constant terms, the
last with its own elliptic comparison in place of the one obtained in
Steps~6 and~7; and, in Step~8, the calculation with the adjoint torus
and the injectivity of $H^1(\Omega_0,Z(D))\to H^1(\Omega_0,U)$, in the
notation introduced below. None of these parts uses Step~6, the lemma
itself or a normalization of a virtual character at $s$, so they can be
run at weight zero on the simply connected cover. On the actual groups
we need instead the following statement on simultaneous spectral
support.

Let $U$ be the common maximal torus of $D$ and $\widehat G$, and let
$H$ be the quasi-split group dual to $D$, with its pointed action.
Write $\Omega_0$ for the finite group through which the pointed section
acts on the data, including its actions on the based root data, and
put
\[
  A_s=Z(D)^{\Omega_0},\quad Z=Z(\widehat G)^{\Omega_0},\quad
  B=(N_{\widehat G}(D)/D)^{\Omega_0},\quad
  A=\{a\in B:a(s)\in sZ\}.
\]
Thus $Z\subset A_s$ and $s\in A_s$, and in this compact elliptic
problem both groups are finite. The pointed section, which preserves
the pinning of $D$, may be taken with finite image. Indeed, inertia has
finite image, and a power of Frobenius acting trivially on the based
root data lies in $Z(D)$; after a further power it commutes with the
finite image of inertia, and then it lies in $A_s$. We call the finite
extension cut out by the pointed section the section field, and the
open subgroup of the Weil group fixing it the section kernel. The field
through which $\Omega_0$ acts may be smaller than the section field.

We select one Langlands parameter $\sigma_H$ of $H$ and use the Satake
parameters at the good places of its composite $\sigma=\iota\circ
\sigma_H$. We shall arrange that on the section kernel the Zariski
closure of the image of $\sigma$ contains $D_{\rm der}$, and that its
image contains an element $z'\in U$ which is regular, with trivial Weyl
stabilizer in $\widehat G$. In particular, writing $\sigma|_{\rm ker}$
for the restriction to the section kernel and $S_\sigma$ for the
centralizer of $\sigma$ in $\widehat G$, we then have
\[
 Z_{\widehat G}(\sigma|_{\rm ker})=Z(D),\qquad S_\sigma=A_s .
\]
Indeed, centralizing $z'$ puts an element into $U$, and centralizing
$D_{\rm der}$ then imposes precisely the root equations of $D$;
commutation with the remaining values imposes $\Omega_0$-invariance.
Other ambient
Langlands parameters with the same Satake parameters at the good places
are not excluded: we show in Step~3 that they differ from $\sigma$ at
most by the simultaneous central twists of Step~8, and we keep them
until Step~8 separates them. We use the same test functions away from
the distinguished place for the neutral comparison and for the
comparison with a single return, keeping the neutral variable of
Step~8 where it is required; we suppress that variable from the
notation. Denote by $\mathcal E$ the alternating trace of the selected
system with empty spectator, the test functions at all the other
places being understood. On the neutral elliptic tests at the
distinguished place, where the form is quasi-split, it is
\[
 \mathcal E=m_0\,\mathcal T_{0,s}S_{D,\Phi_D},\qquad m_0\ne0,
\]
that is, $m_0$ times the transferred character. With one spectator $V$
of weight $-b$ at a further split point $x'$, and with
$z=\sigma({\rm Fr}_{x'})$, the corresponding formula, to be proved by
the count of Step~4, is
\begin{equation}\label{iit:moving}
 \mathcal E_b(V,x')=m_0\,\tr V(sz)\ e_b\mathcal T_{b,s} S_{D,\Phi_D}.
\end{equation}
The same Langlands parameter and the same point $x'$ will serve for
both weights.

\emph{Step 3: selecting the system and recovering its trace.} We give
the selection for the finite list of full variables used in
Steps~7--9. Throughout, $K$ denotes the kernel $K(U,\Omega_0)$ of
classes invisible on cyclic subgroups, defined in Step~8. From Step~8
we use here only the calculation with the adjoint torus and the
injectivity in degree one for $Z(D)$. In particular $K$ has
representatives in $Z(\widehat G)$, and inflating the action to the
section field does not enlarge $K$.

The idea is as follows. We first compute the orderings and their
corrections on the actual character lattice, without using any
cyclicity of $A_s/Z$, and we prepare test functions at finitely many
full places. Then we choose one large split place $x_1$, at which a
depth-zero cuspidal test forces a single inertia value $z'$; all the
restrictions on the simultaneous inertia are imposed at this one
place. The Satake parameters at the good places
then determine the ambient Langlands parameter up to the central twists
in $K$. Finally we retain one nonzero simultaneous term, restore the
prescribed traces at the auxiliary places, and compute the multiplier
from the smaller trace to the ambient one.

\smallskip
\noindent\emph{Orderings on the actual lattice.} On each orbit of
absolute factors we project to one adjoint dual factor and use its
stabilizer. The affine walls containing the point of the alcove that
represents $s$, the zero walls, give the simple roots of the connected
smaller group there. The character group of its center in the adjoint dual
group is the free lattice on the other nodes, the positive nodes,
modulo the single vector of their marks; this follows by deleting the
zero walls in the presentation of the root lattice by affine
gradients. The action permutes the nodes, since the affine action
returning the image of $s$ preserves the chamber of the zero walls.
Taking rational coinvariants, finiteness of the fixed center forces a
single orbit of positive nodes, and their common coordinate is the
reciprocal of the sum of their marks. Thus, \emph{on this adjoint
factor}, the fixed center is cyclic, generated by the image of $s$.
Weyl representatives of $B$ preserve each of these cyclic groups, and
the kernel of their combined action is $A$, since an invariant central
ratio belongs to $Z$. In particular $B/A$ is abelian.

Write $\dot\gamma$ for the value at $\gamma$ of the chosen pointed
section. A pinning-preserving representative $g$ of a class in $B$ acts
on the smaller parameter by its based automorphism followed by the
twist
\[
       \zeta_g(\gamma)=g\,\dot\gamma\,g^{-1}\dot\gamma^{-1}
                    \in Z(D).
\]
This comparison lies in $D$, by invariance of the class, and it
preserves the pinning of $D$ with trivial based action, which proves
centrality. Multiplication proves the cocycle and composition laws,
and replacing $g$ changes the twist by a coboundary. On test functions
we use inverse transport. On stable lines the action has scalar one,
by the dimension weights, pinned transport and central twisting. These
corrections are unitary, their global product is one by reciprocity
for tori, and they commute with the representatives of $K$. For $a\in
A$ we write $z_a=a(s)/s\in Z$.

At a full place, on a common free elliptic torus $T$, the groups of
rational classes in a regular stable class of $T$ on the ambient group
and on $H$ have the duals
\[
       \widehat T^\Gamma/Z,\qquad \widehat T^\Gamma/A_s .
\]
Indeed, on either group the kernel in question is the image of
$H^1(T_{\rm sc})$ in $H^1(T)$, by the isomorphism of the two flag
quotients and the vanishing for simply connected groups, as in
\S\ref{pi:stability-s2}; one then dualizes on the anisotropic tori.
Two rational orderings give the same ambient coordinate exactly when
their ratio lies in $A$: equality in the adjoint torus normalizes the
connected centralizer, and comparison of the two actions gives
invariance modulo $D$; conversely, the central ratio is fixed. The
phases agree after the correction for the section, by the rule for the
section on the ordered torus. Thus Fourier inversion on the rational
classes realizes, by regular test functions, arbitrary corrected
$A$-invariant stable sums with zero on the other coordinates; locally
this is a finite Fourier matrix on a submersion box. In particular the
neutral transfer of a discrete stable line is nonzero: the average of
its distinct translates, with repetitions, is a positive sum of
independent discrete stable lines.

\smallskip
\noindent\emph{Preparations before the choice of the finite
character.} We use several full places, at which the decomposition
group realizes the whole action, and one further unused full place.
Fullness is needed for $\Omega_0$ only. Such repeated full places exist
for an arbitrary finite quotient, as follows. Let $F_0=\mathbb F((\varpi))$
be the local field of the lemma, with field of constants $\mathbb F$,
and let $E_0/F_0$ be the section field, Galois with group $\Gamma_0$.
Let $\Gamma_0$ act on the affine space $\mathbb A^{\Gamma_0}$ over
$\mathbb F$ by permuting the coordinates, and let $U_0$ be the open set
of vectors with distinct coordinates. The action on $U_0$ is free, so
$V_0=U_0/\Gamma_0$ is smooth and $U_0\to V_0$ is a finite \'etale
$\Gamma_0$-torsor. A primitive element $\theta$ of $E_0/F_0$ gives the
point $(g\theta)_{g\in\Gamma_0}$ of $U_0(E_0)$ above a point $y_0\in
V_0(F_0)$ whose fiber is ${\rm Spec}\,E_0$, with its action of
$\Gamma_0$. Choose \'etale coordinates $\phi\colon V'\to\mathbb
A^{|\Gamma_0|}$ on an open neighborhood $V'$ of $y_0$. By the implicit
function theorem over $F_0$, $\phi$ maps a neighborhood of $y_0$ in
$V'(F_0)$ homeomorphically onto an open set, and on this neighborhood
the fiber torsor is constant: the points of the fiber over $E_0$
continue uniquely, by \'etaleness, and $\Gamma_0$ and the Galois group
permute the continuations as at $y_0$. Approximate $\phi(y_0)$ by a
point $a$ with coordinates in $\mathbb F(\varpi)$, and let $y_1$ be the
point of this neighborhood with $\phi(y_1)=a$. It lies in the
\'etale fiber $\phi^{-1}(a)$ over $\mathbb F(\varpi)$, so it is defined over
a finite separable extension $F_1$ of $\mathbb F(\varpi)$ inside $F_0$. The
closure of $F_1$ in $F_0$ contains the dense subfield $\mathbb F(\varpi)$,
so the induced place of $F_1$ has completion $F_0$, and the field of
constants of $F_1$ is $\mathbb F$. The fiber over $y_1$ is a
$\Gamma_0$-torsor over $F_1$ whose localization at this place is
${\rm Spec}\,E_0$. It is connected, since it is connected there, so it
is a Galois extension $E_1/F_1$ with group $\Gamma_0$ and full
decomposition group at that place, with the given local
identification.

To obtain $h$ such places, choose distinct $c_1,\ldots,c_h\in F_0$ and
a second place $w$ of $F_1$, and approximate the coefficients of
$\prod_i(X-c_i)$ at the first place by those of a monic polynomial
$g\in F_1[X]$ that is Eisenstein at $w$. Then $g$ is irreducible; it is separable,
since its discriminant is close to that of $\prod_i(X-c_i)$, which is
nonzero; and by Hensel's lemma it has a root in $F_0$ near each
$c_i$. Thus $F_2=F_1[X]/(g)$ has $h$ places of degree one above the
first place, each with completion $F_0$, and its field of constants is
still $\mathbb F$. The torsor $E_1\otimes_{F_1}F_2$ is connected, since
at each of these places its localization is ${\rm Spec}\,E_0$; so it is
a field $E_2$, Galois over $F_2$ with group $\Gamma_0$ and with full
decomposition group at each of the $h$ places. The construction needs
no rational parametrization of $V_0$. Its last step, a separable
extension in which a given place splits completely, with an Eisenstein
condition at another place, is used again for the two fields of
Step~9.

On the global field so obtained we need weak approximation on the big
cell of $H$, with one full place $d_0$ left out. The unipotent
radicals of the pinned Borel subgroups are split, so it suffices to
treat a torus $T$ split by $E_2$, at a finite set $S$ of places not
containing $d_0$. Choose an exact sequence $1\to T'\to T''\to T\to1$ of
tori split by $E_2$, with $T''$ induced, from a surjection of a
permutation lattice onto $X_*(T)$. Let $t_u\in T(F_{2,u})$ be given
for $u\in S$, with boundaries $\partial t_u\in H^1(F_{2,u},T')$. The
decomposition group at $d_0$ is the whole of $\Gamma_0$, so by
inflation the first cohomology of the global field and of its
completion at $d_0$ with coefficients in $X^*(T')$ are both equal to
$H^1(\Gamma_0,X^*(T'))$, and localization at $d_0$ is injective there.
The argument of \S\ref{pi:cyclic-pairs-s2}, based on
\cite[Theorems~5.2 and~5.10]{piDHt}, with $d_0$ in place of $c$ and this
injectivity in place of the one proved there, therefore shows that
\[
 H^1(F_2,T')\longrightarrow\bigoplus_{u\ne d_0}H^1(F_{2,u},T')
\]
is onto. Indeed, for a family with finite support, the negative of the
sum of the finitely many local pairings is a functional on
$H^1(F_2,X^*(T'))$. By the identification at $d_0$ and local duality it
is the functional of a class at $d_0$. With this class inserted, the
family belongs to the kernel in \cite[Theorem~5.10, (45)]{piDHt} for the
complex $[0\to T']$, so it is the localization of a global class. Take
the global
class with localizations $\partial t_u$ at $u\in S$ and zero at the
other places different from $d_0$. Its image in $H^1(F_2,T'')$ vanishes,
by Shapiro's lemma and Hilbert's Theorem~90, so it is the boundary of
a point $t\in T(F_2)$. For $u\in S$ the point $t_ut^{-1}$ has zero
boundary, hence comes from $T''(F_{2,u})$, and weak approximation on
the induced torus $T''$, that is, approximation in the fields, gives
a rational point $t'$ of $T''$ whose image $\bar t'$ in $T$ makes
$t\bar t'$ arbitrarily close to $t_u$ for all $u\in S$. This proves the weak approximation we need on the
big cell of $H$. From now on $F$
denotes the global field $F_2$.

At the variables we use the cellular Euler tests of the corrected
$A$-averages of the desired discrete stable lines. Each of them has
nonzero stable sum on a free elliptic ball, by elliptic orthogonality
and the cellular orbital formula. At a separate full place $x_0$ we
take such a regular invariant test and require equal individual
orbital integrals. At independent full places we use the regular
frequency tests of Step~8, for a separating family of characters of
$(B/A)\times K$; their construction there uses only the smaller
principal parameter and local orthogonality of characters. We include
all the ramification of the pointed section among the places of $P$.

By the weak approximation just proved we choose $h_0\in H(F)$ in these
balls, adding the split Weyl classes and the integral reflections at
places outside $P$ of \S\ref{pi:cyclic-pairs-s3}, at places split also
in the section field. For a reflection we take the image of a ramified
quadratic norm-one torus in the root group of type $A_1$ times the
complementary root kernel, and a regular point near one in the
resulting smooth torus; this works on the actual lattice, since the
action is determined rationally. Over the section field the torus of
$h_0$ has full group $W(D)$, since no proper subgroup meets all conjugacy
classes. The chosen inertia groups normally generate this Weyl group.
At the places of $P$, including the additional poles of $h_0$, we
complete by regular matching functions that are nonzero there, using
a single ambient rational class when necessary. The matched sums are
invariant under the corrected global action of $A$, by the rule for
orderings, and we take invariant representatives by averaging. At
$x_0$ we shrink about the whole $A$-orbit to isolate it, by
discreteness of rational points in the affine invariant quotient and
compactness of the adelic supports. Elsewhere we keep hyperspecial
units.

We fix these levels. Over the section field we take the bounded list
of extensions of \S\ref{pi:cyclic-pairs-s3} for all the simple adjoint
projections of $D$, including all conjugates. The degree bounds are the
Weyl orders; the old wild bounds are fixed by the levels, since finite
wild images inject under Levi semisimplification; and the bound on the
different gives a finite list. Its compositum is unramified at the
reflection places and is therefore disjoint from the splitting field
of the chosen torus over the section field. By Chebotarev's theorem
with compatible lifts we choose a place $x_1$ of arbitrarily large
residue size $Q$, split in this compositum and in the section field,
whose Frobenius acts on the torus of $h_0$ by a product $w_1$ of Coxeter
elements of the simple factors, and at which $h_0$ has free regular
reduction. For toral $D$ we omit the root conditions and take $w_1=1$.

\smallskip
\noindent\emph{A single inertia value.} We use the full finite
reductive quotient at $x_1$, keeping its central characters. After the
choice of a tame generator, its torus characters are parametrized by
\[
  U_Q=\{u\in U:u^Q=w_1(u)\},\qquad
  X^*(U_Q)=X^*(U)/(Q-w_1^*)X^*(U).
\]
Choose an integer $M$ divisible by the exponent of $A_s$, by all the
Weyl orders and by all integers up to the Jordan bounds in the adjoint
dimensions. We impose the following conditions on the element $z'\in
U_Q$: the power $z'^M$ has trivial Weyl stabilizer in $\widehat G$ and
on each adjoint projection of $D$; the values of the roots of $D$ at
$z'$ are distinct across the whole product and different from one;
and, for the alignment below, $z'$ distinguishes the distinct weights
of a faithful representation and of the finitely many extremal
representations specified there. We close these lists under all Weyl,
diagram and ordering transports. The result is a finite list of
exclusions of nonzero characters; for $w\ne1$, for instance, we use
$M(w^*-1)\lambda$ with $(w^*-1)\lambda\ne0$. These exclusions give
\[
       w(tz')\ne t'z'
       \qquad(t\ne t'\text{ in }A_s,\ w\in W(\widehat G)),
\]
since an equality raised to the power $M$ would force $w=1$. This
argument works even if the residue characteristic divides $M$.

We normalize an invariant norm so that the shortest nonzero lattice
vector has length one. Then a fixed nonzero $\lambda$ has order at
least $(Q-1)/\|\lambda\|$ as a character of $U_Q$: if
$l\lambda=(Q-w_1^*)\mu$ with $l>0$, then $\mu\ne0$ and
$l\|\lambda\|\ge(Q-1)\|\mu\|$. Hence all the exclusions together remove
a proportion $O(Q^{-1})$ of the characters. We show that at the
prescribed reduction the $A$-averaged cuspidal test still has nonzero
stable sum for some remaining character. We inflate the primitive
central idempotent of the signed Deligne--Lusztig representation and
extend it by zero outside the hyperspecial subgroup. On regular
reduction, apart from a common nonzero factor, the stable sum is
$\sum_{i=1}^N\chi(g_i)$ on the finite torus, with $N$ positive and
bounded independently of $Q$. Indeed, reduction gives one rational
finite class, by Lang's theorem on its torus; a translate of different
torus type gives zero, and each of the others contributes the rational
Weyl sum, with the same sign, degree and positive orbital measure; the
identity translate occurs, and the section at $x_1$ is trivial. Here
we use the regular character formula and general position,
\cite[Theorem~4.2, Corollary~5.18, Theorem~6.8, Proposition~7.4 and
Theorem~8.3]{piDL}, as in \S\ref{pi:coxeter-test-s1}. Evaluated
formally on all characters, this sum has mean square
$\sum_{i,j}{\bf1}_{g_i=g_j}\ge N$ and maximum square at most $N^2$, so
it is nonzero on a proportion of at least $1/N$ of the characters.
Deleting the excluded characters therefore cannot remove its whole
support once $Q$ is large. In the torus case this is just
orthogonality of characters. The test stays within the old support at
$x_1$.

In every contributing smaller Langlands parameter at these levels,
tame inertia at $x_1$ now supplies such a value $z'$, up to the
indicated transports. Indeed, the finite cuspidal type excludes proper
induction, by the Iwasawa decomposition and the average over the
radical. We apply \cite[(4.12)--(4.13), Theorem~4.3.7 and
Corollary~4.8.4]{piEt} and \cite[Theorem~C]{iiaLHold} to this
depth-zero cuspidal representation, as in \S\ref{pi:tame-depth-s4};
for tori we use reciprocity. The trivial Weyl stabilizer forces
Coxeter position on the root factors. A proper parabolic subgroup
containing the local image would put the semisimplification into a
proper Levi subgroup, which is impossible by ellipticity modulo the
center. Hence the actual inertia value, before local
semisimplification, can be used.

We now state the density requirements precisely. We project the image
of the section kernel to each simple adjoint factor of $D$ and take
its Zariski closure $\mathcal M$. If $\mathcal M$ is finite, a normal
abelian subgroup contains the regular power and has that torus as its
centralizer, so $\mathcal M$ normalizes the torus; at every lift of
$x_1$ the corresponding regular power lies in it and forces inertia
itself into it, and the Weyl quotient then belongs to the bounded
list, contrary to the Coxeter return. Otherwise the Lie algebra of
$\mathcal M^\circ$ is stable under the full torus, by root separation.
The connected normalizer is reductive, since $\mathcal M^\circ$ is
reductive and connected automorphisms are inner, and it contains the
torus; the component group of the normalizer has order at most the
Weyl order, by conjugacy of maximal tori. At every lift the same Lie
algebra test puts the inertia torus into the connected normalizer, and
the bounded list then puts Frobenius there too. Its Weyl group
contains the Coxeter element, and the primitive eigenvalue and
highest-root argument in the density check of
\S\ref{pi:cyclic-pairs-s3} gives the whole simple group, so $\mathcal
M^\circ$ is everything, by normality. In the joint Lie algebra,
separation by the single element $z'$ across the factors now gives
each root line separately, and brackets give the derived algebra. The
possible central corrections of the section have no effect on this
argument.

\smallskip
\noindent\emph{What the Satake parameters determine.} We use Satake
parameters at good places, with compatible choices of lifts, outside
any further finite set. On the section kernel, split places in all
lifts give the $\widehat G$-conjugacy classes of the semisimple parts,
by Chebotarev's theorem. On the other cosets we use traces of
representations of the group extended by the based action. Both tests
are unramified Satake equations. For the latter one can induce a
representation from the stabilizer of its dominant highest weight,
extending by the pinning on the highest line. We use a faithful
representation and, for each $\omega\in\Omega_0$, such representations
for generators of $X^*(U)^\omega$, taking their ambient dominant
translates; here $\omega$ acts on $U$ through the pointed section. The
original weights are extremal and their lines in the induced
representations are single: the other dominant translates have the
same norm in an invariant positive definite metric, and strict
convexity of the norm on their Weyl polytopes excludes the given
weight. This includes weights with a central part.

Let $\sigma'$ be any other ambient Langlands parameter with the same
Satake parameters at the good places. In each of the chosen
representations the two linear representations have equal characters,
by density, and they are semisimple, since the Zariski closures of the
two images are reductive. Thus they are isomorphic. Choose $\gamma_1$
in the section kernel with $\sigma(\gamma_1)=z'$. The faithful
representation shows that $\sigma'(\gamma_1)$ has the same finite order,
so it too is semisimple, and the split comparisons on the kernel
identify its $\widehat G$-conjugacy class with that of $z'$. We conjugate
$\sigma'$ accordingly. Every one of the intertwiners then preserves the
weight spaces of $U$, since these are the eigenspaces of $z'$ in the
chosen representations; thus the intertwiners commute with $U$. (A
Langlands parameter with reductive Zariski closure need not take only
semisimple values, so this argument uses semisimplicity only at the
single element $\gamma_1$ of finite order.) The faithful intertwiner
conjugates the closures of the images of the section kernel, and hence
sends each root line of $D$ into the same one-dimensional ambient root line. We correct its
simple scalars by $U$, which maps onto the adjoint torus of $D$; the
opposite scalars follow by brackets. It now commutes with $D$ and
identifies the restrictions to the section kernel pointwise. All the
other intertwiners then commute with $D_{\rm der}$, by density, and
with $U$, hence with $D$. The ratio on a lift of $\omega\in\Omega_0$
lies in $Z(D)$, and these ratios form a cocycle. We cancel the
coordinate in the smaller group on that lift. On each of the
$\omega$-fixed extremal lines both the normalizer and the intertwiner
act by scalars, so each chosen weight kills the ratio, and duality of
tori places it in $(1-\omega)U$. Thus Step~8 gives a single class
$\kappa\in K$ on the whole group. Its central representative is
trivial on the section kernel, and the cocycle can be corrected in
$Z(D)$ by the injectivity of Step~8.

Now let $\sigma_H'$ be another smaller Langlands parameter with the
same \emph{ambient} Satake parameters. We first remove the central
twist. The conjugator then normalizes $D_{\rm der}$, by the derived
closure, and after adjustment by $D$ it normalizes $U$, by regularity
at $z'$; hence it normalizes $D$, and comparison of the two section
cosets shows that its class belongs to $B$. If the \emph{smaller}
Satake parameters are also equal, the $D$-class of $z'$ agrees as
well, and a further adjustment by $D$ centralizes $z'$, so that the
class in the normalizer is trivial. In particular distinct
$B$-translates of the initial smaller Hecke eigensystem remain
distinct after any central twist in $K$. This kernel argument is made
on the actual lattice and with the kernel $K$ retained.

\smallskip
\noindent\emph{Retaining a nonzero simultaneous term.} The smaller
trace is cuspidal by the finite test; in the torus case there is no
proper parabolic subgroup. The equal individual orbital integrals at
$x_0$ make it stable separately at the other variables, also with
spherical insertions at good places. One way to see this is to apply
\eqref{pi:stability-3} with $x_0$ in place of the omitted place: the
proof there uses only the simply connected torus and ellipticity at
that place, and its finite kernel, the torus volume and the common
individual orbital integral at $x_0$ multiply the stable sums
elsewhere. On the initial tests all surviving rational invariants lie
in the one isolated orbit, and their nonzero contributions agree under
the global action of $A$ with its product of corrections. We choose
one full \emph{smaller} Hecke eigensystem with nonzero projected trace,
by finite-dimensional spherical interpolation.

This stability argument at a finite union of levels retains $x_0$ and
the original cuspidal test at $x_1$. For the regular replacement at
$x_1$ we first include both sets of levels in the spherical separation
below. At the selected ambient Satake parameters at the good places,
the proper families on either side are excluded by the adjoint test
there. Every remaining smaller system is an aligned translate with the
same elliptic inertia and the same return modulo the center at $x_1$.
On those finite lists the replacement has the prescribed traces,
transported on each retained orbit. Hence on the selected sum we may
compute with the original test, also after the other variables are
changed. This uses only the equality of traces on the lists; no
cuspidality of the replacement operator is needed. The comparison is
applied on the orbits retained by the frequencies; on the other orbits
the detector tests vanish. The exclusion of the proper families uses
only the Satake equations and the invariant direction supplied by a
proper Levi subgroup, so this order of the arguments does not
presuppose the trace being computed.

To use this trace when several semisimple parameters are possible, we
expand it in
the actual simultaneous systems, by Theorem~\ref{iia:forward} and
\S\ref{pi:finite-fibres}. We explain why stability on elliptic tests
gives discrete dimension lines separately at each semisimple parameter,
as needed for the elliptic selection in Step~7. On these groups the center is compact. In particular the
cellular argument uses compact face stabilizers on the reduced
building, and the split direction used for a proper Levi subgroup is
still nonzero. Thus the proof of
Proposition~\ref{pi:elliptic-tests-prop1}(i)--(iii) applies in degree
one of the field extension, as in \S\ref{pi:stable-action-s3}. An
Euler test against any character of finite length factors through
elliptic restriction: cut the cellular function off by
Lemma~\ref{pi:compact-cutoff} and use Weyl integration on the remaining
regular compact sets. One may discard proper standard modules both
there and on regular elliptic tests.

For the geometric trace we use the actual cuspidal terms $X$, before
the subtraction of standard modules. They have admissible integral
models: intersect a cuspidal realization at the other fixed levels with
the lattice of functions over a finite extension of the coefficients;
at each further compact level this is a full lattice, by finite support
of cusp forms modulo the center. We apply the proof of
\eqref{pi:stable-action-4} with a neutral quasi-minuscule
representation $W$ of each simple adjoint dual factor. It uses this
integrality, the geometric split divisor and the translation of the
rational classes. The translating weights lie in the coroot lattice
and act on the actual kernel computed above; the terms at zero and on
the open part of that disc are unchanged, and no diagram operator is
traced. In particular, for a stable combination the difference
\[
             v^*T_Wv_{0!}X-(\dim W)X,
\]
summed with the same coefficients, vanishes on the elliptic open set.
Here $v_{0!}$ is extension by zero from the neutral basic stratum and
$v^*$ is basic restriction, on the neutral form. All the Euler pairings
of this difference therefore vanish.

We take these pairings at one semisimple parameter at a time, using the
spectral center.
After the proper standard modules are removed there is at most one
bounded completion at each semisimple parameter. If its connected
centralizer has
roots, the sum of the positive coroots in a chamber is a nonzero
direction fixed by every representative of the chamber, and the proper
Levi subgroup of parameters centralizing it maps onto the components of
the enhancements; thus \eqref{pi:chambers-4} makes the whole tempered
part at this semisimple parameter induced. In the remaining case \eqref{pi:toral-euler-3} tests
every elliptic component. Conversely, all the other component
indicators at neutral weight are induced. Indeed, a representative
fixing a nonzero direction belongs to the image of the Levi subgroup
centralizing that direction, and inducing the indicator of its
conjugacy class modulo the fixed center in that image gives a positive
multiple of the required indicator, to which \eqref{pi:chambers-4}
applies. Thus the elliptic coordinates detect the entire elliptic
quotient.

We apply \eqref{pi:toral-euler-1} with $Y=v_{0!}X$ at this semisimple
parameter,
using compactness of the source of finite length and the convention of
dual enhancements there. At a nonzero elliptic coordinate the vanishing
just proved forces $\tr W(t)=\dim W$ for each such $W$, where $t$ is
the elliptic representative; the same test works at $t^{-1}$ in
positive characters. Each lift has finite order, since its power in the
connected torus lies in the finite fixed subgroup. Faithfulness on the
simple adjoint factors forces $t$ to be central, and then it can be
elliptic only at the semisimple parameter of a discrete L-parameter. The surviving identity coordinate
modulo the fixed center is the dimension line. For a torus the
assertion is immediate. This argument uses no integrality of
arbitrarily chosen standard summands.

Consequently, in the finite tensor product of elliptic restrictions one
can collect terms by tuples of semisimple parameters. Some tuple has nonzero pairing
with the specified product, and it occurs in an actual simultaneous
system, since projection to an absent tuple would kill every term
before summation. The Euler tests force the prescribed semisimple parameters, up to
$A$, at all the variables. At a frequency place the line at a
contributing semisimple parameter pairs nontrivially with the frequency test. If a
member of $B\times K$ fixes the semisimple parameter up to $A$, it fixes the
normalized line up to $A$, by uniqueness of the bounded completion and
the corrected action, so its frequency is one; intersecting over these
places leaves $A\times\{1\}$. In collecting terms one can first group
the detector tuples up to the local actions of $A$ and keep one group
with nonzero pairing, and then choose $\sigma_H$ in it with nonzero
product term. In particular every other smaller system with the same
\emph{ambient} Satake parameters meeting the same detector orbits is a
global $A$-translate of $\sigma_H$, by the preceding kernel argument.
This proof does not separate two simultaneous systems by multiplying
independent marginal choices.

\smallskip
\noindent\emph{Restoring the prescribed traces.} At the frequency
places we prescribe the original elliptic traces on the chosen local
$A$-orbits and zero on every other orbit in the finite comparison
list. Discrete orthogonality on the free elliptic open set gives these
prescriptions, by finite-dimensional duality and averaging: all the
semisimple parameters compared here are translates of discrete ones, and proper
standard modules vanish on this open set. The ordering calculation
realizes the resulting stable sums by regular matching functions.

At $x_1$ the collision group is larger in general, namely
\[
  A_{x_1}=\{w\in W(\widehat G):w(s)\in sZ(\widehat G)Z(D)^\circ\}/W(D).
\]
Indeed, on the smaller tori that are elliptic modulo the center the
connected fixed dual torus is $Z(D)^\circ$, and on passing to the
ambient rational classes one divides also by the image of $Z(\widehat
G)$, by the same cohomological computation of kernels on components.
Such a $w$ normalizes $D$, since the connected centralizer of $w(s)$
contains $D$ and has the same dimension, and thus it preserves the
locus in question. The section is trivial at $x_1$, the connected
factor pairs trivially, and the central factor does not change the
neutral comparison. Fourier inversion therefore realizes
$A_{x_1}$-invariant stable sums there. This split interpolation
includes the actual center.

The selected local semisimple parameter has free $A_{x_1}$-orbit: a stabilizer could
be adjusted by $D$ to centralize $z'$, and it would then lie in $U$. We
prescribe the original traces of the finite test at that semisimple parameter and
transport them over this larger orbit; they are consistent on the
global $A$-translates. The local lists are finite and supercuspidal,
by their elliptic inertia and return modulo the center. To apply
discrete orthogonality in the presence of the split center, we first
separate the finitely many central characters by translations on its
valuation lattice, keeping the compact central characters as well. The
excluded locus and all its lattice translates form a null set, and on
the complement linear independence of characters on the lattice,
followed by orthogonality modulo a fixed central lattice, gives
independence on the common regular elliptic-modulo-center open set.
Thus the prescriptions are realized by a compact regular test function
there, averaged over $A_{x_1}$. Extra values at other semisimple parameters are
harmless, because of the tests at the full places. Only the traces on
the lists are restored; the original finite idempotent is not
transferred.

Within the initial smaller Hecke eigensystem the retained detector
orbits select just the chosen simultaneous class, since a nonidentity
$A$-translate changes the smaller Hecke eigensystem. Over the ambient
Satake parameters the translates have the same projected coefficient,
by transporting the global trace with the corrected invariant tests,
so the sum is the nonzero retained value multiplied by the number of
these translates. This argument persists at deeper levels: outside the
new finite set the same alignment applies, and the regular replacements
have the specified traces on the entire local lists. In particular
terms invisible to the original levels cannot change the retained
coefficient. At the free variables this gives the product of the
aligned stable lines on elliptic tests, with the same coefficient for
their simultaneous translates. For the one distinguished weight we can
use a global $A$-translate to align its variable exactly; at a neutral
variable the transfer is unchanged. With two opposite weights we
retain the actual alignments at both variables, and simultaneous
reordering acts on their transferred characters by the two inverse
factors.

\smallskip
\noindent\emph{The Satake equations after the replacements.} We now
specify the projection at the good places, in order to distinguish the
two uses of the center here. For the unprojected rational sum we use
the neutral Hasse calculation of \S\ref{pi:inner-stability-s3}. It
works for our splitting quotient: a locally trivial lattice class in
degree two vanishes over the splitting field, by Chebotarev's theorem,
and it is then detected at the full place by inflation, since degree
one of a trivial free lattice vanishes. We use the induced central
extension there and localization for tori. For a contributing torus
the kernel and volume factors are common to the two expansions.

First we prescribe the discrepancy of the image of $s$ on the simply
connected dual cover by the exterior adjoint averages, that is, by
averages of the test functions twisted by conjugation under the
adjoint torus. Over the splitting
field we twist by norms from the split Borel torus. The boundary of a
norm is the corestriction of the boundary, by the product map on
restrictions of scalars, so evaluation on the fixed torus gives the
split character of the restricted discrepancy. Integral twists at good
places preserve every spherical multiplier, and at the places of $P$
sufficiently deep units stabilize each of the finitely many tests. The
power coordinates of the split covering torus therefore give a common
ray bound, also in residue characteristic dividing the order of the
center. The ray group modulo that exponent and the inflation ambiguity
are finite. The extra torus character of the moving position is
constant on rational classes and does not change this bound.

A difference on an absolute factor, restricted to its stabilizer, is
seen on a cyclic subgroup: if it is nonzero on the kernel of the
diagram action we take an element of that kernel, and otherwise a
generator of the cyclic image of the diagram action. For symmetric
triality the full first cohomology of the covering center vanishes,
since the normal subgroup of order three has no fixed vectors. Shapiro's
lemma and Chebotarev's theorem give a detecting good place for each
difference. The pairing of the local adjoint twist detects the class,
by the boundary of the covering torus in the Borel subgroup: its simply
connected torus has permutation coordinates, hence trivial first
cohomology, and duality on the finite kernel gives the stated pairing.
There we average the ambient unit against the inverse character of the
twist, leaving the smaller unit unchanged. These finitely many averages
are fixed before the remaining multipliers at good places.

We lift with the resulting exact discrepancy and move to the alcove.
At $x_0$ the pure support fixes this choice up to rotation by fixed
elements of the covering center, since it sees the whole action, and
these rotations are also global. The remaining Weyl ambiguities lie in
$W(D)$, by connectedness of the centralizer of the lift on the cover.
Thus the global orderings above one projected class form exactly one
free $A$-orbit, and the products of the ordered factors agree by
reciprocity with the actual section. The ambient lift count is $|Z|$,
and at $x_0$ precisely the $|A_s|$ central lifts on the smaller side
survive, with equal values. This gives the multiplier
\[
                     \frac{|Z|}{|A|\,|A_s|}
\]
from the smaller trace to the ambient one, with pinned factors. The
count also applies with a balanced pair: lift the local classes to the
elliptic torus at the two full places; their total obstruction
vanishes on $Z$, so it is canceled at $x_0$ in the rational kernel,
whose annihilator on the fixed dual torus is exactly $Z$. Localization
for tori and the Hasse calculation give the required twist and its
uniqueness, as in \S\ref{pi:stability-s2}. With one unbalanced weight
we use instead the point contribution of Step~4.

At a fixed union of levels we apply Proposition~\ref{iia:point},
Theorem~\ref{thm:ordinary} and Theorem~\ref{iia:forward}, including the
proper inducing supports of residual points. A proper degree family on
either side has closed image in the Satake parameters at good places.
Indeed, at a fresh split place the characteristic polynomials of a
faithful ambient representation and of its dual make the degree
monomials and their inverses integral over the image, and their weights
span the effective rational lattice, also after the smaller inclusion,
since the torus is common; hence the map is finite. A hit would have
degree coordinates that are units in the coefficients, by the same
monomials and continuity at both ends, and the degree twists would then
be continuous on the profinite degree group. Comparison on the ambient
adjoint representation by Chebotarev's theorem gives zero invariant Lie
algebra, whereas a proper Levi subgroup supplies a nonzero invariant
direction. This excludes every proper hit. We interpolate against these
finitely many closed families and the other discrete systems, retaining
the entire ambient fiber of Satake parameters. This construction of the
separator uses only the isolation of Hecke eigensystems, before any of
the character identities at $s$ under proof.

On the smaller group the spherical substitution is restriction along
the actual section. Here we use Lemma~\ref{iit:good}, whose hypothesis
we verify with the calculations of \S\ref{pi:classical-transfer-s1} on
the ordered torus. We enlarge $P$ so that it contains all the
ramification of the finite section, of the groups and of the chosen
integral data, and the conductor of the additive character. The
character on the fixed center is unramified, since the section is, and
we use the hyperspecial measures. For the rational classes we use the
actual lattices in the two kernels of the maps from torus cohomology;
these kernels agree over close fields, by duality on components. We
lift each ordered embedding and each regular point by smoothness,
using the same finite splitting diagram; the transporter
pairings separate the continued classes, and the counts of the kernels
exhaust them. The nonzero root arguments, the splitting cocycle and the
finite cup products of \S\ref{pi:classical-fields-s4} give the same
factors on sufficiently small corresponding balls, and the unramified
Borel difference has root number one. This verifies the hypothesis of
Lemma~\ref{iit:good} on the absolute weights, with centers, and gives
the substitution for the entire Satake algebra along the actual
Frobenius section.

On elliptic tests the preceding count and restoration give the asserted
nonzero multiple $m_0$ of the empty trace, which absorbs the fixed
normalization. Under reordering by $a\in A$, the transfer of the
transported stable line at weight $b$ has ratio $b(z_a)^{-1}$, by
conjugating the lift back. At $x'$, conjugating back replaces $s$ by
$z_a^{-1}s$, which gives the inverse ratio on the weight $-b$. The same
$m_0$ therefore occurs with the spectator. For the auxiliary
nonvanishing line in Step~7 one may run just the smaller construction,
without averaging the test at that variable and with the support at
$x_0$ reduced to a single rational invariant, as explained there: any
regular elliptic test of nonzero stable sum then gives a contributing
discrete line by the same argument, and the pure place and the finite
test suffice for this assertion.

We specify the order of the final choices. First we compute the two
minors below at the inertia value $z'$; they give a finite list of
spectator representations. We use these and a finite set of tests
spanning the dual of the relevant elliptic quotient, and take the union
of their level and exterior requirements. We take the compact
polynomial projector $e_0p$ of Step~5 on the finite lists, multiplied by
the spherical separator $\Pi$ above, of value one at the selected
ambient system,
and we apply the same polynomial on the smaller side. The ray bound is
independent of the spherical multipliers, and the calculation of the
compact projector uses the generic positions; thus the cuts of Step~4
and their common lisse open set can be chosen before $x'$. Omitting any
further finite set of places retains the same comparisons, by
Chebotarev's theorem. On the ambient side this projection can still
contain several parameters $\kappa\sigma$ with $\kappa\in K$. Their
centralizers are all equal to $A_s$, and on the section kernel they
have the same value $z'$ in the same frame. The neutral functional of
Step~8 will select the required index. In the interpolation that
follows we start at the inertia point $z'$.

At a point $z'$ as above the elements $tz'$, $t\in A_s$, give distinct
points of the affine Weyl quotient. Its regular functions restrict onto
the full space of functions on this finite set, by the Chinese
remainder theorem, and they are spanned by virtual characters, by
highest-weight triangularity. The projection
$|Z|^{-1}\sum_{u\in Z}\chi(u)^{-1}[u]$, where $[u]f(t)=f(ut)$, retains
exactly the representations of central weight $\chi$, so their
evaluations span all functions with $f(ut)=\chi(u)f(t)$. We take finite
minors for $\chi=0$ and $\chi=-b$ at once; their nonvanishing is an open
condition. Finally we approximate the chosen inertia element, in the
section kernel and on the common lisse open set, by the Frobenius at a
further split point $x'$, by Chebotarev's theorem, imposing the
required divisibility of the degree by first extending the constants;
inertia survives that extension. This gives both ranks at the same
$z$, at which all the surviving ambient twists $\kappa\sigma$ take the
same value, and it leaves all earlier tests fixed.

\emph{Step 4: the trace with the spectator.} The trace used here is
the trace of a retracted correspondence. Let $X$ be a cut of finite
type, $X^\circ\subset X$ an open cut and $Y=X\setminus X^\circ$, and let
$p_1,p_2$ be the projections of a correspondence, proper over $X^\circ$
on the first side and quasi-finite over $X^\circ$ on the second, with a
large Frobenius power included on the first side. Suppose that
$Y=\bigcup_iY_i$ for finitely many closed sets $Y_i$, and that there
are closed sets $E_i\subset X$ with
\[
 E_i\cap Y_i=\emptyset,\qquad p_1\bigl(p_2^{-1}(Y_i)\bigr)\subset E_i ,
\]
and suppose that in every degree each member of the finite lattice of
open sets generated by $\emptyset$, $X^\circ$, $X$ and the
$X\setminus E_i$ injects into $X$ in compact cohomology. Then there is
a retraction $\mathrm{pr}_Y$ of the compact cohomology of $X$ onto that
of $X^\circ$, preserving the images of all members of the lattice, such
that the alternating trace of $\mathrm{pr}_Y$ composed with the map of
the correspondence from $X^\circ$ to $X$ is the sum of the naive local
terms at the fixed points lying over $X^\circ$. No equivariance of the
retraction is needed. This trace formula is proved below, with the
Lefschetz--Verdier formalism of \cite{iiaVar}, in the paragraphs on the
trace on the finite diagram and on the correction of the arrow. For the
cuts used here, the separation and the injectivity come from uniform
rectangular bounds for the instability on a splitting cover: finite
generation over the moving operators in the paragraph on uniform
kernels, and the injection for unions, whose last paragraph also
constructs the sets $Y_i$ and $E_i$. We construct the
framed finite level with its period, compare the compact averages with
it at all the Newton strata needed later, pass to a common generic
position, bound the heights on the framed spaces and prove the finite
generation and the injectivity needed for the retraction, compute the
retracted trace on the resulting finite diagram, and finally insert the
spectator.

\smallskip
\noindent\emph{The framed finite level.} Denote by $b_0$ the actual
return on the fixed discs, including all residue components, with the
identity at the discs used only for the level, and write $\tau$ for
the coefficient Frobenius with its permutation of the discs. After
removal of the fixed split center the basic Newton point is zero. We
choose the decent representative and a period $r$, divisible by all
the fixed residue degrees and the periods of the components, such that
\[
 b_0^{[r]}=b_0\tau(b_0)\cdots\tau^{r-1}(b_0)=1,\qquad
 \tau^r(b_0)=b_0 .
\]
This is a period of elements; a period in the group of classes alone
would not suffice.

For $m>0$ write $\mathcal P_m$ for the product of the $m$-th positive
congruence subgroups, put $\tau_0=\operatorname{Int}(b_0)\circ\tau$,
and set
\[
 \mathcal P(m)=\left(\bigcap_{0\le i<r}
       b_0^{[i]}\mathcal P_m(b_0^{[i]})^{-1}\right)^\circ_{\rm red},
             \qquad K_m=\mathcal P(m)^{\tau_0}.
\]
The transport of the equations preserves $\mathcal P(m)$. Each
conjugation, and its inverse, has bounded denominators on the affine
coordinates of the loop model, so the intersection contains a deeper
congruence subgroup and is defined at finite jet level. The deeper
subgroup is connected, with successive vector quotients, and passing
to the reduced identity component over the perfect constants preserves
this containment. For $l\ge m$ the group $\mathcal P(l)$ is normal in
$\mathcal P(m)$, by the intersection formula, and every finite
quotient $\mathcal P(m)/\mathcal P(l)$ is smooth, connected and
unipotent, with descent by $\tau_0$ since $\tau_0^r=\tau^r$. Lang's
theorem, applied successively to these quotients and their connected
kernels, solves
\[
                            k=\gamma\,\tau_0(k)
\]
pro-\'etale locally for $\gamma\in\mathcal P(m)$, and the solutions form
a right $K_m$-torsor. The groups $K_m$ are cofinal compact open pro-$p$
subgroups of the rational group of the return. Thus the geometric
level $\mathcal P(m)$ and the averaging group $K_m$ play different
roles.

We classify bundles off the fixed discs together with punctured frames
$\alpha$ from the trivial model into the bundle, modulo right
multiplication by $\mathcal P(m)$; gluing the standard lattices
identifies this presentation with the bundle stack at the
corresponding integral level. The rule
\[
                    \alpha\longmapsto\tau(\alpha)b_0^{-1},
\]
together with the usual transport off those discs, is well defined
modulo $\mathcal P(m)$ by its $\tau_0$-stability. It is algebraic on
the transported model, by gluing with a fixed bounded change of
lattice, and its $r$-th iterate is the usual coefficient transport by
$\tau^r$. This gives a descent datum, also on the disjoint Hecke
diagrams, and we use its graph for the moving modification with arrow
$a\colon\tau B\dashrightarrow B$. The condition at the fixed discs is
\[
             \alpha^{-1}a\,\tau(\alpha)b_0^{-1}
                                  =\gamma\in\mathcal P(m),
\]
and replacing $\alpha$ by $\alpha k$ makes $\gamma=1$ precisely by the
Lang equation above. The exact frames modulo $K_m$ therefore give this
graph diagram as stacks after perfection, including morphisms and
families. On a bounded cut the presentation is of finite type before
perfection: one uses a deeper full jet level and its
finite-dimensional smooth quotient, the bound on the moving Schubert
variety and the fixed lattice bounds.

This rests on the cartesian square of \cite[Theorem~3.10]{iiaLH}, with
a special position at each fixed place and a separate generic moving
position at $x'$. We pull it back at the fixed places to the return
with its punctured identifications, as in
\cite[Proposition~4.10]{iiaLH}, and at the moving place to the
Grassmannian chart of the proof of \cite[Theorem~5.11]{iiaLH}. The
identification of integral trivializations on a fixed disc is
unchanged by any of the moving arrows, since every such arrow is
integral there, and the coefficient is pulled back from the moving
local model alone. Compact base change applies on this pulled-back
diagram, first on bounded presentations. In each finite quotient the
normalized average on the solution tower projects exactly onto the
invariants, since the indices are powers of $p$ and the coefficient
characteristic is zero, and passing to the cofinal tower gives the
compact average at $K_m$. The construction uses no commutation of
nearby cycles with basic restriction.

An element $g$ of the rational group of the return acts by
$\alpha\mapsto\alpha g$, and it commutes with the displayed frame rule
because $b_0\tau(g)b_0^{-1}=g$. For two levels we use a common
refinement: the projections of the solution towers are finite \'etale,
and the averaging maps are the normalized finite sums. Rotation
carries the exact frame along the integral arrow on the fixed disc, and
the composite of $r$ successive changes of frame is the identity in
the transported coordinates, by $b_0^{[r]}=1$. Thus for $r\mid\deg x'$
the moving return is the usual Frobenius in the fixed frame. In the
argument with highest lines below we use this $r$-fold arrow, which is
integral on the fixed discs; in the second, commuting arrow of the
orbital count we retain the original one-step equation, which still
records $b_0$. All finite diagrams may be descended from perfections
after the same radicial precomposition on both legs of a
correspondence, since universal homeomorphisms preserve the cohomology
and the geometric points.

\smallskip
\noindent\emph{The compact comparison.} We now compare the compact
averages with the framed finite level, with moving positions and
including the other Newton strata needed for the adjunctions of
Step~5; on those strata only the usual restriction is used. Let $c$ be
the list of returns on the fixed discs, with chosen representatives
over a finite extension of the constants, and write $J_c$ for the group
of rational changes of punctured frame. Let $L$ be a sufficiently deep
product of compact open pro-$p$ subgroups of the stabilizers of the
integral lattices in these frames. On a closed split orbit $x'$ we make
the spherical modification at one chosen geometric lift and take the
integral hyperspecial test function there. Denote by $\mathcal A_V$ the
resulting compact arithmetic target, still unrestricted at the fixed
discs, and by $\mathcal I_{c,L}$ the finite framed space. We shall
prove
\[
  H^j(i_c^*\mathcal A_V)^L
     =\varinjlim_{\mathbf n}
        H_c^j(\mathcal I_{c,L}^{\le\mathbf n}|_{\bar x'},
                                         {\rm Sat}_V)
     \simeq\varinjlim_{\mathbf n}
        H_c^j(\mathcal I_{c,L}^{\le\mathbf n}|_{\bar\eta},
                                         {\rm Sat}_V),
\]
where $\mathbf n$ runs over a cofinal set of bounds on the initial
bundle, and the second identification uses a path. The same
specialization holds for several moving graphs, with their geometric
coefficients retained before any trace is taken.

\smallskip
\noindent\emph{The first equality.} We pull the compact integral back
to the framed point of the stratum. On the fixed discs this is the
cartesian description of \cite[Proposition~4.10]{iiaLH}. On the other
disc we use the two squares of the proof of \cite[Theorem~5.11]{iiaLH},
with the neutral tested end \emph{there}; they admit the same
simultaneous pullback, by \cite[Theorem~3.10]{iiaLH}. Explicitly, the
punctured identifications with return $c$ glue in the chosen trivial
lattices at all the fixed discs, and conversely one discards those
lattices and retains the punctured identifications. These operations
are inverse to each other, by Beauville--Laszlo gluing with frames.
Adding the integral spherical lattice at $x'$ commutes with both,
including on arrows, since its modification is invertible on the
entire fixed divisor. Thus the coefficient is pulled back from the
moving chart, and the projection giving the compact integral is the
same on this diagram. The argument does not extend the neutral
immersion $i_1$ at $x'$ to a nonbasic immersion at a fixed disc.

At a fixed place we use the full residue cycle, transporting the frames
so as to put the return into one step. The resulting local shtuka has
a fixed Schubert bound, and its integral automorphism group on reduced
bases is $\Gamma_c=J_c\cap G(\breve{\mathcal O})$ in that frame, with
the evident product convention; it is compact open, by the lattice
conditions in a faithful representation. By
\cite[\S\S2.5 and 2.14, Proposition~2.15 and Lemma~2.17]{iitHK}, the
integral isomorphism locus is closed in its Newton stratum, the full
integral quotient maps to the leaf by a universal homeomorphism, and
the infinite cover over the quotient by $L$ is a pro-\'etale
$L$-torsor with finite \'etale transition covers. These are assertions
for a local shtuka over a base. We apply them to the composite on the
fixed discs over the global moving diagram, successively at the
disjoint places; this is why a further moving modification away from
the discs is allowed even for a nonbasic $c$. The integral
automorphisms must be taken after framing: no quotient of the
cohomology by the positive-dimensional part of the unframed bundle
automorphism group occurs here.

Compact base change now applies on bounded presentations. With finite
coefficient rings of residue characteristic different from $p$, we push
from the tower to the finite level by the filtered union of the
sheaves of locally constant functions of the finite covers. There are
no higher direct images on the profinite fibers, as one sees on the
strictly local base from these finite covers. The normalized traces
project onto the constants and are compatible under refinement, since
the indices are powers of $p$, and tensoring with the moving
coefficient by the projection formula gives the compact average, with
the original coefficient at the finite level. For the algebraic
comparison we use the argument of \S\ref{iia:finitecharts} on each
bounded chart: after auxiliary level these are separated perfectly
finite type presentations, and the comparison with their diamonds
respects pullback and compact pushforward, as recalled in
\cite[\S5.3, before Proposition~5.3.2]{piHKW}. Finite group descent is
taken with rational coefficients. Equivalently, one first makes the
comparison with finite coefficients on the covers, completes on each
fixed finite cut after the pro-$p$ average, passes to rational
coefficients and takes the finite-group projector; the moving Satake
lattices and their rational retracts are those of
\S\ref{iia:finitecharts}. Only then is the filtered compact union
taken, which avoids completing an unbounded union. The range of degrees
is bounded independently of the level, by the sum of the fixed
local-model dimensions and the amplitude of the coefficients, since a
locally closed leaf and its finite covers do not increase dimension.
This gives the first equality, with the disjoint Hecke actions.

\smallskip
\noindent\emph{The moving system.} We work geometrically and allow any
sublist of the other graphs to be fixed at good points, even
coincident ones. Let $\mathscr H^j$ be the filtered compact cohomology
sheaf on the product of the remaining curves. The ordered
presentations may keep the fixed modifications in one separate stage.
Composing adjacent moving steps leaves the integral bundle and the
composite on the fixed discs unchanged, so the conditions of the leaf
and of its finite frame are pulled back from the composite
presentation. Proper base change through the bounded convolution
diagrams gives the fusion and partition maps, including insertion of
the unit. The creation and contraction maps on a repeated diagonal are
the two Satake maps on the moving factor, and their triangle identity
is preserved by compact integration.

Consider the rotation of a first moving step. In the convention of an
arrow into the Frobenius pullback, its integral isomorphism $a$ on a
fixed disc changes the return $\varphi$ to $(\tau a)\varphi a^{-1}$,
which in the transported frames is the same prescribed return. Inverse
rotation on perfections restores the original diagram, and composing
two such operations transports the frame by the composite. Thus all
the moving partial Frobenius maps commute on cohomology and respect
simultaneous fusion. A changed initial bundle changes the bounds by a
fixed amount, which does not change the filtered map. Creation of a
dual pair at a good point, rotation around its full orbit and
contraction give the usual spherical operator: in the calculation of
\cite[Lemma~6.0.7]{iiaXue} take the first exterior power, keeping the
unchanged complement of that orbit. The additional frame there is
pulled back on the graph as well as on the modification
correspondence, and the composite just computed gives exactly the
frame on the target of the good correspondence; the local Satake trace
is unchanged. For the action on the pinning we perform the calculation
on the splitting cover and descend by the pinned translates, inducing
the representation with its permutation coefficient and then selecting
the given component of ${}^LG$. In particular the full moving orbit
uses the action on that component. On a nonbasic leaf the product acts
by the composite of the specified partial maps.

\smallskip
\noindent\emph{Specialization.} We pass to a common geometric generic
position. This uses only the leading correspondences of the paragraph
on uniform kernels below, independently of the injection and trace
calculations that follow it, and the same leading maps work over the
whole moving base avoiding the fresh split place $u$. The fixed
modification bounds still bound the displacement when graphs
coincide, and the two extremal fiber counts are unchanged over every
geometric point, so the open-and-closed argument on the finite \'etale
covers is relative. On each high vector piece the compact direct image
complex is a summand of that of the lower piece: a section of the
trace is the pullback divided by the degree on the upper side,
transported through the isomorphism on the lower side. Therefore a
common dense lisse open set for the finitely many starting pieces and
degrees works for every vector piece. By successive localization it
works for the open cuts of bounded total height as well, since
kernels, cokernels and extensions of lisse sheaves are lisse on the
smooth base. This gives one dense open set for a cofinal family, even
when some of the positions have been fixed. The same leading maps
prove finiteness of the limit over the single sphere at $u$ on every
such configuration, by the generation argument below.

We use a finite extension of $\Q_\ell$ over which the finite data are
defined as coefficient field. With $I$ the set of positions that are
still free, the geometric generic fiber carries an action of the group
$\mathrm{FWeil}$ of \cite[1.2.6--1.2.9]{iiaXue}. Indeed, lift the
vector of powers on the perfect generic product fixing the geometric
constants, transport along the resulting geometric path and compose
with the specified partial maps; the group law follows from
functoriality of paths and the commutation of those maps. The action
is continuous on finite spans, since the fiber is the union of the
images of constructible generic fibers, and it is linear over the
disjoint sphere, a finitely generated algebra. The group assertion
\cite[Lemma~1.2.11]{iiaXue} gives factorization through the product of
the individual Weil groups.

We first work over the product $Y$, over the algebraic closure of the
constant field, of the generic points of the geometric curves in the
free coordinates. It is a localization of a smooth integral product,
hence normal, connected and noetherian. Independent forward powers move
every geometric point of $Y$ into the common lisse open set: each
coordinate has infinite orbit, and their product is dense, by fixing
one coordinate at a time. The same powers work for the generizations of
the point. The partial isomorphisms therefore make all specialization
maps on $Y$ isomorphisms. The bounds have a countable cofinal sequence,
so \cite[1.1.4--1.1.7]{iiaXue} gives a union of smooth stages of finite
rank on $Y$, with injective maps on generic fibers.

We now pull back to the product $\bar Y$ of geometric generic points.
Its geometric generic action is trivial on the union, by the
factorization just proved, since the restrictions to the individual
coordinates are trivial; hence it is trivial on each stage. For
constancy everywhere, note that the coordinate ring of $\bar Y$ is a
filtered union of normal domains, the tensor products over the
algebraically closed field of constants of finite extensions of the
respective function fields; each of them is a localization of a product
of smooth integral curves. The union is therefore a normal domain. A
finite \'etale cover split at its generic point is split, since the
generic idempotents extend by normality and each resulting factor is
finite of rank one. We apply this to the finite covers trivializing the
reductions of a stable lattice in each smooth stage. The
trivializations prescribed at the geometric generic point are unique
with that prescription, hence compatible with reduction and with the
transition maps, and passing to the limits gives constancy on the whole
of $\bar Y$. The same argument applies when no coordinate is free. This
verification holds for every
mixed choice of closed and generic positions; it is the pseudo-product
condition on products of strictly local traits, both for the list and
for the triple list with representations $W,W^\vee,W$. Creation and
contraction above are defined on the requisite products and compose to
the identity on the triple diagonal. Consequently
\cite[Proposition~3.3.4 and proof of Theorem~4.2.3]{iiaXue} gives the
specialization isomorphisms, first on the products of traits and then
on the strictly local schemes mapping to those products. This proves
the second identification. The independent Weil action on the legs is unramified on the
good curve by the same isomorphisms, and the maps commute with the good
operators, so the calculation also applies on their finite-order
quotients. At the basic return the period computation above identifies
the moving action at $x'$ with the Frobenius used on the finite
diagram, for $r\mid\deg x'$. For the other returns only the moving
system and its level bounds will be used.

\smallskip
\noindent\emph{Heights.} We now give the height argument with the old
frames in place; all cuts are chosen before $x'$. We use the bounded
paths of Lemma~\ref{iia:heightfinite}, retaining the given integral
frames at the old points, and we verify which parts of its proof apply
on the framed subspaces. In particular we need the leading
correspondences on these subspaces themselves: finiteness of the
cohomology of an ambient path space would not imply the assertion for
a locally closed leaf.

\smallskip
\noindent\emph{The cover and the old discs.} The rational group used
for this construction is quasi-split, and the inner return is carried
by the punctured frames. We choose a pinned splitting over a finite
Galois extension $F'/F$ and normalize the curve in $F'$, keeping all
its geometric components $\mathcal C_j$, and we take the same constant
split group on all of them. In this splitting the deck comparisons are
the pinned maps on the full based root datum, and the coefficient
Frobenius $\tau$ permutes the components with the same root indices.
If the splitting is specified on one component and its translates
instead, we relabel by the corresponding permutations. In particular
we do not take individual simple roots fixed under ${\rm Gal}(F'/F)$.

We keep the splitting integral on an unramified good open set, and we
include the omitted discs among the old ones, using the neutral return
and averaging over levels where necessary. For large $m$ let
$\mathcal G_m$ be the level model of $G$ whose integral points at the
fixed discs form the congruence subgroup $\mathcal P_m$; after pullback
it maps to the constant split model on the cover. Indeed, at each
omitted disc we clear the denominators of finitely many affine
coordinates of the generic splitting. After subtraction of the values
at the identity their numerators belong to the augmentation ideal, and
dilatation to order $m$ makes its image divisible by the $m$-th power
of the original uniformizer, also at ramified lifts. The group
equations and the deck identities extend by flatness, so the pinned
comparisons are integral on these models. This is the construction in
Step~1 of the proof of Lemma~\ref{iia:heightfinite}. For a different
rational trivialization with an inner correction, the two adjoint
lattices differ in a common frame only by the fixed correcting
element, with bounded poles in both directions; the pinned choice
suffices here.

For a basic return the frame modulo $\mathcal P(m)\subset\mathcal P_m$
supplies the required congruence frame. For the other returns we take
$L$ inside the corresponding $\mathcal P_m$ in the integral frames;
these choices can be made separately on the finite list. In the latter
case the frame of level $m$ is read on the integral isomorphism
torsor, and it descends because $L$ acts trivially on it. Thus the
split bundles themselves, and the bounds below, are defined on the
finite presentations in question. One may use additional disjoint
neutral levels, taking their finite averages throughout; all the
original double cosets act there by the usual correspondences with
their averaging projectors.

In these frames the single arrow $a\colon\tau B\dashrightarrow B$ has
local matrix $\gamma b_0$ in the basic construction, with
$\gamma\in\mathcal P(m)$. For an arbitrary fixed return in the list
$c$ the exact frame gives its fixed matrix, which changes by integral
factors when the integral representatives are changed. Consequently
both that matrix and its inverse have uniformly bounded poles after
splitting; in exact frames, for instance, this follows by evaluating
the fixed split representation on the finitely many return matrices.
All changes of frame in the prescribed congruence map to integral
matrices with integral inverses, and the same reasoning applies to a
compact family of punctured changes of frame, by taking finitely many
double cosets. Moving positions contribute only the chosen Schubert
bounds, with the sums of those bounds when positions collide.

In the basic case we enlarge $r$ so that $\tau^r$ fixes the geometric
components, the old residue cycles on the cover and the components of
${}^LG$. Then
\[
 \alpha^{-1}a^{[r]}\tau^r(\alpha)
   =\gamma\,\tau_0(\gamma)\cdots\tau_0^{r-1}(\gamma)\,b_0^{[r]}
     \ \in\mathcal P(m)\subset\mathcal P_m,
\]
since $\tau_0$ preserves $\mathcal P(m)$ and $b_0^{[r]}=1$; the product
formula includes the permutation of the fixed discs. Hence this arrow
extends as an isomorphism of the split bundles at every old lift, in
families, with no error divisor there. This stronger assertion is used
at the high levels in the specialization along traits below, and its
moving error is bounded by $r$ fixed steps. At a nonbasic return only
the single bounded comparison is used, for the leading maps and their
finite generation; no period is used at such a return.

\smallskip
\noindent\emph{Slopes and flags.} Let $\mathrm{sl}_j$ be the canonical
slope vector of the split bundle on $\mathcal C_j$, in the positive
convention, and put
\[
 \mathrm{ht}_{ji}=\langle\omega_i,\mathrm{sl}_j\rangle,\qquad
 d_{ji}=\langle\alpha_i,\mathrm{sl}_j\rangle,\qquad
 a_{(j,i)}=m_1\mathrm{ht}_{ji},
\]
where $\alpha_i$ are the simple roots, $\omega_i$ the fundamental
weights, chosen to vanish on the connected center, and $m_1$ is a
common positive denominator. The pairs $\delta=(j,i)$ are the
coordinates, and the $a_\delta$ are the height coordinates. These are
geometric degrees: coefficient transport does not multiply them by
$q$. We use Steps~3--6 of the proof of Lemma~\ref{iia:heightfinite} on
the split bundles, with \eqref{iia:gain} also for the inverse
positions. Specifically, a comparison of positions $\lambda_x$ at the
points $x$ of a component gives
\[
 -\sum_x\langle\omega_i,-w_{\rm long}\lambda_x\rangle
 \ \le\ \mathrm{ht}'_{ji}-\mathrm{ht}_{ji}\ \le\
       \sum_x\langle\omega_i,\lambda_x\rangle
\]
after relabeling on the source. These bounds hold at indices that are
not breaks too, by the argument with principal Cartan submatrices
there, and the Cartan matrix then bounds the displacements of the
$d_{ji}$. Thus the corresponding $\mathrm{ht}_{ji}$ and $d_{ji}$ differ
by bounded amounts under $(j,i)\mapsto(\tau j,i)$ and under
$(j,i)\mapsto(gj,gi)$ for $g\in{\rm Gal}(F'/F)$; for the pinned deck
comparison the latter differences are zero. The bounds are uniform in
the positions and in the degree of the closing Frobenius.

The abelianized degree vectors on the components have bounded
differences, by the same comparisons, using the full based action on
the lattice of abelianized degrees. The components form one orbit of
the coefficient Frobenius. Averaging first over that orbit and then
over ${\rm Gal}(F'/F)$ leaves a bounded difference from a constant
invariant vector, and the invariant rational space is zero in this
compact problem. Consequently bounded $a_{(j,i)}$ give bounded split
bundles. Step~6 of that proof applies to the congruence model
$\mathcal G_m$: after pullback a faithful representation of
determinant one embeds with fixed poles into a sum of split
representations, by the matrix-coefficient embedding, so pullback of a
subbundle of maximal slope bounds the original maximal slope, and the
determinant bounds the polygon. We use \cite[Proposition~2.2(b) and
Theorem~2.6]{iiaARH} under their condition (2.1). Adding finitely many
bounds on jets and modifications and the finite-level conditions on
the leaf above gives cofinal open cuts of finite type, up to
perfection. The individual coordinates are upper semicontinuous, by
the same split canonical comparison, and on a fixed layer of total
height their vector pieces are open and closed. For an empty root
system the degree argument already gives a bounded family, and there
are no high faces.

We now determine the gap needed to transport a flag. We take a common
sufficiently ample multiple $m_2\omega_i$ for the projective embeddings
of the maximal parabolic quotients, using the full linear series and
transporting the embeddings under the diagram maps. At a break the line
has degree $m_2\mathrm{ht}_{ji}$, and its quotient in the vector bundle
has maximal slope at most
\[
                     m_2\mathrm{ht}_{ji}-d_{ji}+C_{\rm gap}.
\]
Indeed, in the opposite cell every other weight loses at least the
contribution of the simple root $\alpha_i$. To find the constant
$C_{\rm gap}$, we filter by the canonical parabolic subgroup and
separate the central characters of its Levi subgroup on the graded
pieces. A central twist moves a semistable Levi bundle into bounded
degrees, because the cocharacter lattice of the center has finite
index in the free lattice of degrees; the maximal slopes of the
associated bundles there are bounded, by boundedness of the family;
and untwisting changes the central slope and the vector slopes
equally. This gives one constant $C_{\rm gap}$ for the finitely many
parabolic subgroups and weight pieces, without any assertion of
semistability for their representations. If the height displacement is
at most $\Delta_1$ and the pole divisor in the line representation has
degree at most $\Delta_2$, the transported other line has degree at
least $m_2\mathrm{ht}_{ji}-m_2\Delta_1-\Delta_2$ after clearing poles.
Thus it maps to zero in the quotient when $d_{ji}>C_{\rm gap}+
m_2\Delta_1+\Delta_2$, provided the other break is positive as well.
This proves rational agreement of the partial flags, and on discs
where the comparison is integral it proves agreement on all jets, by
separatedness. The constants can be chosen for the deck comparisons,
the one-step arrow, the basic $r$-step arrow and every fixed bounded
correspondence under consideration.

\smallskip
\noindent\emph{One horizontal flag.} Take a fresh place $u$,
completely split in $F'$ and disjoint from the moving and fixed
divisors. For an entire diagram orbit $\Upsilon$ of simple roots we use
the positive multiple $\lambda_\Upsilon$ of
$\sum_{i\in\Upsilon}\omega_i^\vee$ in the coroot lattice. If the sum of
the heights tends to infinity, some $d_{ji}$ does too, by invertibility
of the Cartan matrices. The two comparisons above put all the breaks of
its orbit, on all components, above any prescribed threshold once that
first break is large enough, and this remains true after subtraction
of the fixed shift below. The same propagation applies to a specified
large break in a rectangular band.

We intersect the canonical maximal flags at these breaks; they are
incident, since they come from the same canonical reduction. Under a
deck transformation the whole flag transports, with its types
permuted, and it descends on the generic bundle by Galois descent for
the flag variety. The single arrow transports it rationally, by the gap
estimate, and integrally at $u$. In particular the flags at the lifts
of $u$ come from one flag on the original disc, horizontal around its
residue cycle. We take a Lang frame at the jet order needed for the
double coset, using the connected smooth split jet group. The resulting
flag is defined over the rational jet ring, and it admits an adapted
integral frame there, by Lang's theorem on the parabolic subgroup and
smooth lifting. There is only one rational Hecke choice problem at $u$.

We record also the version used below at the elliptic place $x_0$ of
Step~3, which may be ramified in $F'$. The generic flag descends on the
punctured disc by the same deck identities. At $x_0$ the return is
neutral, and in its horizontal frame invariance under the residue cycle
says that this flag is rational over $F_{x_0}$, since on Laurent series
the fixed coefficients are precisely those in the residue field;
equivalently, one uses ratios of flag coordinates in a rational
projective embedding. At a fixed object the closing arrow
$\beta\colon\tau^nB\dashrightarrow B$ has the bounded positions of the
testing operators, and $n$ is divisible by the periods. The gap
estimate applies separately to $\beta$ and to $a$, with the respective
transports. Composing the rational flag identities for $a$ now shows
that $a^{[n]}\beta^{-1}$ preserves the proper rational parabolic
subgroup of this flag, which contradicts ellipticity at $x_0$. The
resulting height bound is independent of $n$. One must not estimate the
pole divisor of $a^{[n]}$ by a fixed constant.

\smallskip
\noindent\emph{Uniform kernels at the generic position.} Fix the
Satake coefficient $\mathcal F$ on the untruncated diagram. For a set
$\Sigma$ of coordinates and a vector $\mathbf n$ of bounds consider the
loci
\[
 X_\Sigma(\mathbf n)=
 \{a_\delta=n_\delta\ (\delta\in\Sigma),\quad
   a_\delta\le n_\delta\ (\delta\notin\Sigma)\},
\]
empty for negative bounds. Let $T_\Upsilon$ be the spherical sum at $u$
for the position $\varpi_u^{-\lambda_\Upsilon}$. Its vector of upper
shifts is
\[
 (\mathbf l_\Upsilon)_{(j,i)}
       =m_1\nu_j\langle\omega_i,\lambda_\Upsilon\rangle ,
\]
where $\nu_j$ is the number of geometric points of $\mathcal C_j$
above $u$. Indeed, $\lambda_\Upsilon$ is invariant under the diagram
action, so this is \eqref{iia:gain} at all lifts, and the shift in a
break of $\Upsilon$ is the corresponding multiple of $\nu_j$ in the case
of equality. For $\delta\notin\Sigma$ let $t_\delta$ increase the
bound by one, by open extension. We claim that
\[
 M_\Sigma^j=\bigoplus_{\mathbf n}H^j_c(X_\Sigma(\mathbf n),\mathcal F)
                  \quad\text{is finitely generated over}\quad
                  k[T_\Upsilon,t_\delta\ (\delta\notin\Sigma)],
\]
where $\Upsilon$ runs over the diagram orbits. To act on mixed loci,
restrict the bounded correspondence to the output equalities; the
input inequalities then force the corresponding input equalities. Thus
one restricts to a closed part of the source cover and extends on an
open part of the target cover. In a composite the terminal equalities
force equality at all intermediate stages in those coordinates, so the
usual spherical convolution, including commutation, holds at the
stated final bounds and on the mixed loci themselves.

Suppose first that all coordinates are equalities, let the target
vector be sufficiently high, and choose $\Upsilon$ as above. At maximal
gain all the inequalities are equalities. As in Steps~7--8 of the proof
of Lemma~\ref{iia:heightfinite}, in the adapted frame the unique
forward modification is $\varpi_u^{-\lambda_\Upsilon}$. Indeed, write a
candidate as $g_u\varpi_u^{-\lambda_\Upsilon}$ with $g_u$ integral.
Full gain on the lines makes
$\varpi_u^{\lambda_\Upsilon}g_u^{-1}\varpi_u^{-\lambda_\Upsilon}y_i$
integral for the highest generators $y_i$, $i\in\Upsilon$, and only
the highest line has maximal $\lambda_\Upsilon$-weight in each such
module. Hence $g_u^{-1}$ reduces to the parabolic subgroup
$P_\Upsilon$ stabilizing the flag. In the factorization
$g_u^{-1}=p^-p^+$ with $p^-$ in the opposite unipotent radical and
$p^+\in P_\Upsilon(\mathcal O_u)$, the conjugate of $p^+$ by
$\varpi_u^{\lambda_\Upsilon}$ is integral. The conjugated opposite
radical has integral flag coordinates with highest coordinates one,
and the closed flag embedding and the opposite cell then make that
radical element integral. This proves uniqueness, including higher
jets.

Conversely, the indicated change twists the full canonical Levi bundle
centrally and keeps its open face. Starting from the high end the
inverse choices are
\[
 P_\Upsilon(\mathcal O_u)\varpi_u^{\lambda_\Upsilon}
                      G(\mathcal O_u)/G(\mathcal O_u).
\]
The two adapted frames account for necessity. For sufficiency, the
Levi subgroup commutes with the cocharacter and the \emph{positive}
radical of $P_\Upsilon$ lies in the full canonical parabolic subgroup,
so the reverse central twist stays in the same face at these breaks.
Its rational root coordinates give $q_u^{\langle2\rho,\lambda_\Upsilon
\rangle}$ choices, counted once at $u$. Each choice keeps the old local
shtukas with their integral frames, since the isomorphism identifying
them off $u$ intertwines the return; conversely, the framed
modifications forget to precisely these choices. This holds over a
specified object with its identification, also at nonbasic returns.

Over the lower vector the leading part is closed, and over the higher
vector it is open, by semicontinuity and the inequalities. In a finite
\'etale cover either condition, with constant geometric fiber
cardinality, makes it open and closed, by splitting the cover \'etale
locally. Thus on reductions the map to the lower vector is an
isomorphism and the other map is finite \'etale of the stated positive
degree. The coefficients agree, by the disjoint modification. Pullback
divided by the degree on the higher side splits the trace, also on
compact direct images over any of the moving bases avoiding $u$. All
the counts just used hold fiberwise, and coincidences away from $u$
change only the fixed sum of modification bounds. This gives the
relative summands used in the specialization above. Each lower vector
has only the one stated leading destination for this operator. This
proves generation, by induction on the sum of the heights.

For the induction step that removes an equality we use the localization
injection
\[
           M_\Sigma^j/t_\delta M_\Sigma^j\ \longrightarrow\ M_{\Sigma\cup\{\delta\}}^j ,
\]
which respects the remaining operators by the construction above. By
Noetherianity the quotient is finitely generated; lifting homogeneous
generators and inducting on $n_\delta$ proves the claim. The kernels of the
powers of $t_\delta$ stabilize at a common exponent $N$, since the pairs
$\Sigma,\delta$ and the degrees are finite in number. This last finiteness
follows from the bound by the fixed local-model dimension and the
amplitude of the coefficients on the bounded presentations; finite
stabilizers do not enlarge the range in characteristic zero.

\smallskip
\noindent\emph{Injection for unions.} We use bounds within a fixed
width $w_0$ of $R\mathbf v$, for a strictly dominant integral template
$\mathbf v$ invariant under all translates, and take $R$ large, also
for the width enlarged by $N+2$ and by the bounded differences of
components. A coordinate in this band has a uniformly large break,
because in the Cartan matrix the diagonal coefficients are positive
and the others are nonpositive. We check that each such high value is
closed inside the enlarged box. Along a trait the canonical lines of
the generic bundle extend by primitive maps after finite base change,
and their specializations saturate to the new canonical lines, because
the possible increase in degree is bounded by the width whereas the
gap to the quotient tends to infinity. We use the $r$-fold arrow at
the leg, which in our model is integral at the fixed discs and
preserves the lines rationally. The isomorphism of lines and its
inverse are regular off the moving steps: at the vertical generic
points the primitive inclusions and the ambient isomorphism force
valuation zero, and one then uses normality. At a finite orbit
disjoint from these steps the valuations of the inclusions on the
trait over a point of the orbit are multiplied by $q^r$ around the
cycle, and hence vanish. On the special curve the saturation defect is
constant along consecutive points away from the exceptional steps, so
a nonzero defect would require either a finite orbit disjoint from the
steps or a string between two steps of one orbit. The former has just
been excluded. For the latter, projection to the base gives a
Frobenius relation between two of the first $r$ shifts of the generic
position under a nontrivial multiple of $r$, which is impossible; the
same argument for two different lifts of the same shift excludes a
string of positive length. Thus the degrees do not jump, and
constructibility and the trait criterion give the asserted closedness.

On any mixed locus in the original band, the kernel of raising one
bound $n_\delta$ by one is the image of the connecting map from the new
closed level. We restrict to $n_\delta-N<a_\delta\le n_\delta+1$: there the finitely
many levels are open and closed, so the connecting map restricts to
zero. A vector of the kernel therefore lifts from the bound $n_\delta-N$ by
localization, and its lift is killed by $t_\delta^{N+1}$, hence already by
$t_\delta^N$. This proves injectivity. In each coordinate we distinguish the
low part, up to $Rv_\delta-w_0$, and each higher value individually, and we
order the low part below the higher values, which are mutually
incomparable. Downward unions of cells are open. Splitting off high
values one coordinate at a time gives short exact sequences in every
degree, by the injections on mixed loci, so the dimension for the
entire box equals the sum of the dimensions of the cells in each
degree. Take any linear extension of the order on the cells starting
with a desired downward union. Every localization inequality for
dimensions along this filtration must then be an equality, so every
such union injects into the box. Finally we increase the template by
successive integral multiples, with unit increases within a fixed
extra width in between. This proves injection into the compact limit
at the geometric generic position.

We fix the finite projector $e$ at good places of Step~3 on all the slots
needed, and the finite support of the testing operators $h$. We choose
$w_0$ larger than their displacements, also allowing the component
differences, and let $X^\circ$ be the small open set at $R\mathbf v$ and $X$
the larger open set containing every image. We increase $R$ so that
$X^\circ$ contains representatives for the entire finite-dimensional image
of $e$ in each generic compact limit, and also every fixed object. For
the fixed objects we use the uniform bound at $x_0$ proved in the
paragraph on the horizontal flag, with the separate displacements of
$a$ and $\beta$.

For each exit coordinate let $Y_i$ be the closed set where its value
exceeds the small bound, and $E_i$ the closed set where it lies in the
band immediately below or at that bound, of width the displacement.
The two are disjoint, and the images under the first projection of the
inverse images of $Y_i$ under the second projection lie in $E_i$. One
can take individual coordinates by fixing all components in the common
period; otherwise one uses the maximum over an orbit, enlarging the
width by the component difference. The open sets $X\setminus E_i$ and
$X^\circ$ generate, together with $X$ and the empty set, a finite lattice of
downward unions, so in every degree all its members inject into $X$.
Only this finite diagram must now be specialized. By constructibility
the cohomology and the maps are lisse with these ranks on a common
dense open subset of the curve of positions, and closedness and
separation also spread there, since only finitely many bounded strata
occur; equivalently, the degrees of the possible defects bound the
lengths of the strings to be excluded.

\smallskip
\noindent\emph{The trace on this finite diagram.} We now compute the
retracted trace. We work on the coarse finite quotients of the bounded
diagrams, with the finite direct image of the coefficient followed by
invariants. This is possible: one can add deep level away from the
supports, carrying its frame along the correspondence, as in
\cite[Proposition~2.6(a),(b)]{VL}.

We give the argument for this diagram. We use \cite[Proposition~2.2(b)
and Theorem~2.6]{iiaARH} on the smooth affine model $\mathcal G_m$ over
the curve, with a representation on a vector bundle having quasi-affine
quotient. It suffices to treat a common sufficiently deep congruence
model, keeping the remaining old frame conditions at finite jet order.
Take a divisor $N$ at a good place, disjoint from the graphs and from
the old supports. For the finite union of bounded families of
associated vector bundles $E$, choose $a$ such that $E(a)$ is generated
by its sections and $H^1(E(a))=0$, and then increase $\deg N$ so that
\[
 H^0(E(a)(-N))=H^0({\rm End}(E)(-N))=0
\]
uniformly, by boundedness. The second vanishing kills all automorphisms
respecting a frame on $N$, also infinitesimally. By the first, the
space of sections embeds by restriction into the fixed vector space on
$N$ given by the frame. We use its image as a point of a Grassmannian,
and the evaluation quotient from the tautological space tensored with
$\mathcal O(-a)$ on the curve. The locally free locus of the relative
Quot scheme, with the frame on $N$, the isomorphism on sections and the
prescribed restriction map, represents these framed bundles, since the
two constructions are inverse to each other by generation and base
change; the frame is an open condition of invertibility, and the
equality of restrictions is closed there. There are finitely many ranks
and Hilbert polynomials, so we obtain quasi-projective schemes.
Reductions to $\mathcal G_m$ are relatively quasi-affine of finite
presentation, by the cited theorem, and compatibility on $N$ is the
equality with the prescribed reduction of the frame in the separated
quotient there.

The bounded modifications are obtained successively from the bounded
Grassmannians of modifications, or from the closed bounds of relative
position in the associated lattice diagrams. Keeping a frame to any of
the fixed old orders is a torsor under a jet group, and its transport
conditions are equalities of finite jets after the bounded poles are
cleared. For a subgroup between two sufficiently deep congruence
subgroups, the extra reduction uses the quotient of the corresponding
unipotent jet group by a closed subgroup, which is quasi-affine. The
closing identification is an Isom condition on bundles, affine over the
diagram. Thus at the auxiliary level one has separated quasi-projective
schemes, also after the indicated locally closed conditions are imposed.
One may keep a deeper full jet frame and take the prescribed invariants
of finite level in the horizontal diagram.

On $N$ the one-step arrow is an isomorphism. The horizontal frames there
form a finite \'etale torsor under the finite group of rational jets,
by Lang's theorem for the connected smooth jet group, and we transport
the frame through each modification. The bounded diagrams at the
original level are the quotient stacks by this finite group, and the
quotient schemes exist, since finite orbits in a quasi-projective scheme
have affine neighborhoods. A closing arrow at the original level allows
every closing transformation in this group. Finite pushforward to the
quotient followed by invariants is exact over the coefficient field and
commutes with the open restrictions of the diagram.

The bounded old frames are
finite-level conditions on the bounded modifications, and the same
additional level removes the automorphisms of the underlying bounded
objects. All open and closed conditions are pulled back from the
original level, and finite pushforward and invariants compute
cohomology and its restriction maps in characteristic zero. In
particular the injections are required only downstairs, even if the
auxiliary level depends on the cut. The projections on coarse
quotients have the indicated properness and quasi-finiteness, as one
checks on the finite covers. Write $Y=X\setminus X^\circ=\bigcup_iY_i$, and
let $p_1,p_2$ be the projections of a term of the correspondence,
proper over $X^\circ$ on the first side and quasi-finite over $X^\circ$ on the
second; the high Frobenius is included on the first side when the map
is formed. In each degree the spaces for the open sets of the lattice
form a distributive lattice of subspaces: Mayer--Vietoris gives
intersection and sum, because the map from the intersection is
injective also in the next degree. At each nonempty join-irreducible
member $O'$ we choose a complement to the sum of the spaces of its
strict predecessors. These choices give a direct sum decomposition, by
distributivity in a linear extension of the order, and the summands,
as diagrams, are copies of the representable diagrams
$O\mapsto k\,{\bf1}_{O'\subset O}$, which are projective. Consequently
the diagram of compact complexes splits coherently into these graded
diagrams, by lifting each projective summand to cycles. Retaining the
summands with $O'\subset X^\circ$ realizes the subdiagram of the sets $O\cap
X^\circ$, and the complementary summands give a section $s_Y$ of restriction
to $O\cap Y$ throughout the diagram. Write
$\mathrm{pr}_Y=1-s_Y\operatorname{res}_Y$ for the corresponding
cohomological retraction.

Next we compactify $X$ in $\bar X$, separating the closures of each
pair $Y_i,E_i$ by blowing up the product of the sums of their ideals;
on a chart where a generator from one side generates the sum, the
strict closure from that side misses the chart. We compactify the
correspondence by its graph closure $B'$, which is unchanged over the
first open set by properness. Put $L_i=\overline{p_2^{-1}Y_i}$, the
closure being taken from the original correspondence, and
$V_i=\bar X\setminus\overline E_i$. In $B'\times\bar X$ we take the
union of the graph of $p'_2$ and $(\bigcup_iL_i)\times\bar X$, with
first map induced by $p'_1$ and second map the projection to $\bar X$;
their intersection has no fixed point, by the separation, so the fixed
locus is the disjoint union of its open and closed parts on the graph
and off it. Write
$\mathcal F_{X^\circ},\mathcal F_X,\mathcal F_Y$ for the extensions by zero of
the coefficient on $X^\circ$, $X$ and $Y$; they form a triangle. We extend the
original arrow from $\mathcal F_{X^\circ}$ to $\mathcal F_X$ by zero on the
graph, and push it to this union.

\smallskip
\noindent\emph{Correction of the arrow.} For a nonempty set $I$ of
indices write $L_I$ and $V_I$ for the intersections, and for a complex
$W$ on $\bar X$ write $W_{V_I}$ for its restriction to $V_I$ followed
by extension by zero. We use the alternating complex in degrees
$1-|I|$ with terms
\[
 R\operatorname{Hom}\bigl(R\Gamma(L_I,(p'_1)^*\mathcal F_{X^\circ}),
                                  R\Gamma(\bar X,W_{V_I})\bigr).
\]
These are the correspondence complexes on $L_I\times\bar X$, by
properness and adjunction; the face maps are closed pushforward and
open extension, and the total complex maps to the correspondence
complex on the union. For $W=\mathcal F_X$ and $W=\mathcal F_Y$ the
second arguments are precisely the diagrams split above. The composite
of the graph arrow with the map to $\mathcal F_Y$ lifts to the complex
for $\mathcal F_Y$ through the graph itself. Indeed, restrict to the
closed set $\bar Y$ on the target. Over the first open set its inverse
image is exactly the exit set, and the source is zero off that open
set. We resolve the resulting source on $\bigcup_iL_i$ by its
closed-cover resolution, which is exact on stalks by the simplex
identity. On the graph above $L_I$ the target lies in $V_I$, so
extraordinary restriction there is unchanged by the open extension.
These identifications respect the face maps, and pushing from the
graph to the products gives the stated lift, with its comparison
homotopy supported on the graph.

We apply $s_Y$ to lift this correction to $\mathcal F_X$ and subtract
it. The triangle lifts the difference to an endocorrespondence of
$\mathcal F_{X^\circ}$ on the union, whose cohomology map, followed by open
inclusion, is the original map followed by $\mathrm{pr}_Y$, by
naturality of the section on the diagram. Off the graph the corrected
arrow factors through the same alternating complex for $\mathcal F_{X^\circ}$,
since the original lift to $\mathcal F_Y$ and the comparison homotopy
there are supported on the graph. Its trace there is zero: moving the
last inclusion $(\mathcal F_{X^\circ})_{V_I}\to\mathcal F_{X^\circ}$ to the first
coordinate by cyclicity of evaluation, one obtains a pullback with zero
source, since $p'_1(L_I)$ lies in every corresponding $\overline E_i$.
On a chain $I_0\supset\cdots\supset I_t$ the same argument uses
$V_{I_t}$ on $L_{I_0}$, so the trace vanishes on the total complex as
well.

We now use the proper Lefschetz--Verdier formula, with
\cite[Proposition~1.2.5]{iiaVar} for closed pushforward. On the graph
part of the fixed locus the complement of $X^\circ$ is locally invariant, by
the separation just proved, and the contraction argument of the proof
of \cite[Theorem~2.3.2(b)]{iiaVar} gives zero boundary terms, because
$\mathcal F_{X^\circ}$ vanishes there, and the usual stalk traces at the
isolated interior fixed points. Quasi-finiteness is used only at the
interior graph points. The bound is uniform after shrinking the open
set of positions, since all the compactifications, closures and
blow-ups of ideals just used lie in finitely many families: we take the
closures fiberwise, by generic flatness and shrinking; an exponent
killing the nilradical on a geometric generic inverse image descends
after a finite extension, and the reduction spreads with geometrically
reduced fibers on a smaller open set, so the same exponent suffices
there. This bounds the ramification in the contraction test, as do the
bounded lengths for the quasi-finite interior; the finitely many
auxiliary frame maps are included before these bounds are taken. On a
coarse fixed orbit the stalk is the invariant part of the sum over its
lifts. Expanding the finite averaging projector counts each lift with
each closing transformation, with weight the reciprocal of the group
order; equivalently, each fixed object is counted with the inverse of
the order of its automorphism group. The same computation on the fiber
of the correspondence retains the Hecke normalizations.

Finally we use one path and one retraction for all the terms of $he$.
On the common lisse open set the maps specialize from the finite
diagram just used, with the moving Frobenius acting by the arithmetic Weil action
on the leg. In the generic limit the image of their sum lies in the image
of $e$, since $h$ and this Weil action commute with $e$. Both cuts inject
into this limit and the smaller one contains that image, so the
retraction acts as the identity on the image of the sum. Hence its
trace on the small cut is the trace on the selected summand, since the
induced map on the quotient by that summand is zero. On the other hand
the retracted trace was just computed as the full mass of the fixed
objects. This is the comparison needed for the single framed return.

\smallskip
\noindent\emph{The count on a torus.} To insert the spectator we use
the count of fixed objects with one moving leg on a regular elliptic
stable class. It is a torus calculation and uses no classical
coordinates. Fix a geometrically strongly regular semisimple class of
$G$ with rational invariant, elliptic modulo the center, with
representatives at every place. Its centralizer $T$ is defined over
$F$, since two conjugators induce the same isomorphism of the abelian
centralizers, and the class gives a tautological point $t\in T(F)$;
the torus $T$ is anisotropic, since the center is compact. Write
$\breve F$ for the function field of the curve over an algebraic
closure of the constants, $\breve F_w$ for the completed maximal
unramified extension of $F_w$, $\tau_w=\tau^{\deg w}$, and
$\kappa_{T,w}\colon B(F_w,T)\to L_w=X_*(T)_{\Gamma_w}$ for the Kottwitz
isomorphism at a place $w$; put $L=X_*(T)_\Gamma$, a finite group.

Let $F_T/F$ be a finite Galois splitting field of $T$, with group $\Omega_T$
and decomposition groups $\Omega_{T,w}$, and put $M_T=X_*(T)$. By
\cite[Proposition~3.1 and Lemma~3.4]{iitHKi}, the group $B(F,T)$ of
$\tau$-conjugacy classes in $T(\breve F)$ is $(M_T\otimes{\rm
Div}(F_T)_0)_{\Omega_T}$, where ${\rm Div}(F_T)_0$ is the group of divisors
of $F_T$ whose coefficients have sum zero, and the localization at $w$,
$y\mapsto y\tau(y)\cdots\tau^{\deg w-1}(y)$ followed by $\kappa_{T,w}$,
is the projection to the places above $w$ followed by Shapiro's lemma.
Tensoring $0\to{\rm Div}(F_T)_0\to{\rm Div}(F_T)\to\Z\to0$ with $M_T$ and
taking $\Omega_T$-homology, with ${\rm
Div}(F_T)=\bigoplus_w\Z[\Omega_T/\Omega_{T,w}]$, gives the exact sequence
\[
 0\to \mathcal D_T\to B(F,T)\xrightarrow{\ ({\rm loc}_w)_w\ }
 \bigoplus_wL_w\xrightarrow{\ \Sigma\ }L\to0,
\]
where $\Sigma$ is the sum of the coinvariant maps and
\[
 \mathcal D_T=\operatorname{coker}\Bigl(\bigoplus_w
      H_1(\Omega_{T,w},M_T)\to H_1(\Omega_T,M_T)\Bigr)
\]
is finite.

Choose a representative $\gamma_*\in G(\breve F)$ of the class and
$\varrho\in G(\breve F)$ with $\varrho\,\tau(\gamma_*)\varrho^{-1}=
\gamma_*$. They exist because $\breve F$ has dimension at most one, by
Tsen's theorem: the class is neutral since $H^2(\breve F,T)=0$, the
resulting torsor under $G$ is trivial by Steinberg's theorem, which
holds over this imperfect field of dimension one by the work of Borel
and Springer \cite[\S8.6]{BoSp}, and the transporter from $\tau(\gamma_*)$ to $\gamma_*$
is a torsor under the centralizer of $\gamma_*$, a torus, hence
trivial by the same theorem. For a rational class $c_w$ at $w$ in the stable class
choose a representative $t_{c_w}\in G(F_w)$ and $g_w\in G(\breve F_w)$
with $g_w\gamma_*g_w^{-1}=t_{c_w}$, and put
\[
 h_w(c_w)=\kappa_{T,w}\bigl(g_w\,\varrho^{[\deg w]}\,
               \tau_w(g_w)^{-1}\bigr)\in L_w,\qquad
 \varrho^{[d]}=\varrho\,\tau(\varrho)\cdots\tau^{d-1}(\varrho);
\]
the element in the bracket centralizes $t_{c_w}$, and we identify its
centralizer with $T$. This value does not depend on the choice of
$g_w$ or of the representative; its differences at one place are the
usual invariants of pairs of rational classes; and for integral
choices it vanishes at almost all places, by Lang's theorem. We call
the $h_w$ the offsets of the count. Changing $\gamma_*$ and $\varrho$
changes them by the localizations of a single global class.

In a generic frame in which the horizontal element of a fixed object
is $\gamma_*$, the one-step arrow is $a=y\varrho$ with $y\in T(\breve
F)$, since $a\tau(\gamma_*)a^{-1}=\gamma_*$, and the closing arrow is
determined by $a^{[n]}\beta^{-1}=\gamma_*$, with $n=\deg x'$. A change
of frame by $u\in T(\breve F)$ replaces $y$ by $uy\tau_\varrho(u)^{-1}$,
where $\tau_\varrho=\operatorname{Int}(\varrho)\circ\tau$ is the
rational structure of $T$; so the class $[y]\in B(F,T)$ is defined, and
the automorphisms of the generic object form $T(F)$. Moreover
$a^{[d]}=y\tau_\varrho(y)\cdots\tau_\varrho^{d-1}(y)\,\varrho^{[d]}$. At
a place $w$ off the leg at which the return is neutral, a horizontal
integral frame $g_w^{-1}$ makes
$a^{[\deg w]}$ the identity for the semilinear transport,
$g_wa^{[\deg w]}\tau_w(g_w)^{-1}=1$, and the descended element
$g_w\gamma_*g_w^{-1}$ is rational, of class $c_w$; thus ${\rm
loc}_w[y]+h_w(c_w)=0$. At the leg the integral descent is that of
$\beta$, and $a^{[n]}=\gamma_*\beta$ gives in the same way ${\rm
loc}_{x'}[y]+h_{x'}(c_{x'})=m$ with $m=\kappa_{T,x'}(t)$; the next
paragraph explains why this is the position of the leg in the Satake
convention.
Hence, when the return is neutral at every place off the leg, a tuple
$c=(c_w)$ of local classes carries generic objects precisely for the
classes with
\[
 {\rm loc}_w[y]=-h_w(c_w)+{\bf1}_{w=x'}\,m\qquad\text{for all }w,
\]
and by the exact sequence there are exactly $|\mathcal D_T|$ of them if
$\sum_wh_w(c_w)=m$ in $L$, and none otherwise. Giving the local
lattices and levels, standard at almost all places, is equivalent to
extending a generic object over the curve, and the horizontal choices
at $w$ are the cosets of the level in $G(F_w)$, weighted by the test
function there and by the Satake function at the leg. Unfolding along
$T(\mathbb A)$ therefore gives the mass
\[
 |\mathcal D_T|\operatorname{vol}\bigl(T(F)\backslash T(\mathbb A)\bigr)
   \sum_c\prod_wO_w(c_w;f_w),
\]
the sum running over the tuples with $\sum_wh_w(c_w)=m$ in $L$. The
dual of the finite group $L$ is $\widehat T^\Gamma$, so writing the
condition by its characters gives the moving-leg formula
\[
 \frac{|\mathcal D_T|\operatorname{vol}(T(F)\backslash T(\mathbb A))}
      {|\widehat T^\Gamma|}
 \sum_{s_0\in\widehat T^\Gamma}\langle m,s_0\rangle^{-1}
 \prod_w\Bigl(\sum_{c_w}\langle h_w(c_w),s_0\rangle\,
                 O_w(c_w;f_w)\Bigr).
\]
Without the leg the factor $\langle m,s_0\rangle^{-1}$ is absent, with
the same constant in front. At a fixed place the local factor is
computed in the chosen frames, as follows.

\smallskip
\noindent\emph{The spectator.} It remains to insert the spectator. The
moving descent uses the length $n=\deg x'$, whereas the local transporter at a
fixed place uses its residue cycle, and the two lengths need not agree.
For the one-step arrow $a$ and the closing arrow
$\beta$ the horizontal element is $t=a^{[n]}\beta^{-1}$, as in the
flag calculation above. Off the leg the $a$-horizontal frame reads the
Hecke class of $\beta^{-1}$. On the leg we trivialize the integral
$\beta$-descent; after the other $n-1$ integral steps, $t$ measures the
single remaining step of $a$. The geometric modification is its
inverse, so in the Satake convention the position is
$m=\kappa_{T,x'}(t)$, with no factor $n$.

At a fixed place $v$ take one geometric lift, and put
$\tau_v=\tau^{\deg v}$ and $b_v=b_0^{[\deg v]}$ on that lift, in the
chosen frames. If $q$ transports the neutral rational origin into the
prescribed return, its right-torsor class is
$\xi_b=\kappa_{T,v}(q^{-1}b_v\tau_v(q))$. Write $t_0=g_0\gamma_*g_0^{-1}$
for the representative of the rational origin $c_0$ at $v$ used in the
definition of the offset $h_v(c_0)$, and put $d=\deg v$. In the frame
$g\in G(\breve F_v)$ at $v$ that carries the generic object to the fixed
object with the prescribed return we have $g\gamma_*g^{-1}=qt_0q^{-1}$
and $ga^{[d]}\tau_v(g)^{-1}=b_v$. Consequently $g=qhg_0$ with $h\in
Z_G(t_0)(\breve F_v)$, and
\[
 q^{-1}b_v\tau_v(q)
   =h\bigl(g_0a^{[d]}\tau_v(g_0)^{-1}\bigr)\tau_v(h)^{-1}.
\]
Applying $\kappa_{T,v}$ and using $a=y\varrho$ gives
\[
 \xi_b={\rm loc}_v[y]+h_v(c_0).
\]
At the other places, at which the return is neutral, write
$a_w=-h_w(c_w)$, with the offsets of the count above in the same
origins. Summing the local values of the generic torus class in the
global coinvariants, the condition becomes
\[
           \xi_b-h_v(c_0)+\sum_{w\ne v}a_w+m=0 .
\]
Equivalently, in the moving-leg formula $h_v(c_v)$ is replaced by
$h_v(c_0)-\xi_b$. The Fourier variable $s_0$ of that formula is $s^{-1}$
for the positive right-torsor label $s$, so the factor at $v$ is
$\langle h_v(c_0),s\rangle^{-1}\langle\xi_b,s\rangle$. The first factor
is exactly the factor of the origin in the neutral comparison, which is
the case $q=1$, $\xi_0=0$; it is common to the two counts. The remaining
factors are the positive right-torsor pairing $\langle\xi_b,s\rangle$
and the spectator factor $\langle m,s\rangle$. Without the spectator
$m=0$, and for $b=0$ this is the empty comparison.

At the split spectator we first perform this matching termwise on
ordered tori. Since $s\in Z(D)$, evaluation at $s$ kills the coroots of
$H$, so $\langle m,s\rangle$ is the value of the unramified character
of $H$ through $\pi_1(H)$ on the image of the torus position. It is
constant on each of the matched smaller classes. In the normalized
constant term it is trivial on the compact and unipotent factors and
multiplies the monomial of weight $\lambda$ by $\lambda(s)$. Thus
multiplication by it is the substitution $z\mapsto sz$ in the restricted
Satake polynomial. The restrictions of $\xi_b$ and $m$ to $Z$ have the
weights $b$ and $-b$.
Replacing a lift by $us$, $u\in Z$,
changes the right-torsor factor by $b(u)$ and the translated spectator
by $b(u)^{-1}$; these factors cancel before division by the number of
lifts. The same cancellation holds for the central discrepancy on
changing the ordering, using the inverse transport for the test, and
the torus stabilizer and its measure have not changed. For a coweight
$\lambda$ of central weight $-b$ the spherical intersection complex
contributes $(-1)^{\langle2\rho,\lambda\rangle}=e_b$, since this
parity is unchanged by adding a coroot, by the pointed action and by
negation. This accounts for the sign also when the spectator is the
only change away from the prescribed return. This proves
\eqref{iit:moving}, with the same $m_0$ as for the empty spectator; in
particular a single unbalanced local weight may be used.

\emph{Step 5: the projector.} For $t\in A_s$ write $\mathcal Q_t$ for
the alternating trace of $t$ before invariants are taken, and
$\bar{\mathcal Q}_t$ for its average over $tZ$. We first justify the
simultaneous use of the old actions and of the Euler pairing. Two
different restrictions occur in this calculation. On the prescribed
basic component we take the usual restriction of the compact
arithmetic integral with spectator $V$, and there we need the moving
trace of Step~4. Polynomial matrices are evaluated only after the dual
operation has been moved to a \emph{neutral} source; this comparison
involves two sets of legs, of total weight zero.

\smallskip
\noindent\emph{Finite localization.} We record the finiteness argument
also for the other Newton strata that occur in the adjunction. We use
the finite framed presentations compared in Step~4, with their
specialization, coalescence, disjoint Satake maps and independent Weil actions
on the legs. At a fixed return one takes a compact subgroup inside the
congruence conditions needed on the splitting curve; its initial
integral frame gives those conditions, while the return itself need
only have bounded poles and inverse poles in these frames, so the
one-step height inequalities hold. A sufficiently deep level is fixed
separately for each of the finitely many strata of the source. For a
nonbasic return we use the one-step leading correspondence of Step~4
and its inverse, both preserving the fixed frames. The
central degrees are bounded, since their differences from their finite
translates are bounded and their invariant rational space is zero.
Taking the compact limit in the finite-generation argument for the
open boxes, that is, putting all the open-extension variables $t_\delta$
equal to one, gives finiteness over one fresh split spherical algebra,
which is finite over its invariants under the finite diagram group.

We now localize at the scalar values. We use first the good
operators for representations of the global pinned group with its
components; they include the finite diagram invariants at the split
place, by induction of representations. On the finite lists, including
extra pairs for the matrix entries of \S\ref{iia:entries}, we work
modulo the square of the good maximal ideal; the coefficient spaces
there are finite-dimensional, by the finiteness at one place. On a
finite rational generating span in the regular coefficient module we
take the ring of matrix entries modulo its annihilator. The span of the
arithmetic matrices in a faithful representation is
finite-dimensional, by evaluation on the generators with a dual pair
retained, and it is an algebra by coalescence. The geometric action on
this span is continuous, by the comparison on finite spans. All good
trace equations hold on the reduced ring, including on the two added
slots, by disjoint creation, the Weil actions on the legs and contraction.

We recall the weight-zero argument of Proposition~\ref{iia:matrix} in
this situation. On every closed fiber the simple linear types are the
prescribed ones, by Lemma~\ref{iia:density} and power traces; this
holds also for the adjoint representation on the entire Lie algebra,
so the simultaneous Langlands parameters have finite centralizer. The
determinant of every simple type has finite image: the connected
center of the reductive closure has no nonzero cocharacter invariant
under the component group, since such a cocharacter would centralize
the parameter, so a character of the whole closure is finite. The
faithful simple types are pure of weight zero, by
Lemma~\ref{iia:weil} and its proof. No further simple type occurs in
the left regular module of the finite matrix algebra: a missing block
idempotent would lift to an idempotent acting by zero on every
composition factor on every closed fiber, hence by zero there, and
would have nilpotent entries. The ring of entries is of finite type,
by finite span.

On this regular module Lemma~\ref{iia:weil} therefore gives only the
semisimple part and a commuting exponential of the degree. As in the
proof of \eqref{iia:matrixformula}, the equations for the group hold
coefficient by coefficient on the closure of the matrices, also over
the nonreduced ring. The logarithm of the degree lies in the Lie
centralizer, which is zero, since the finite set of linear equations
defining it is injective on every closed fiber and so admits local left
inverses. The reductive part is locally conjugate to its closed value.
Indeed, prescribe the finitely many linear types in the faithful
representation. The homomorphisms from the reductive closure have
infinitesimal variations given by algebraic one-cocycles in the
adjoint module, and these are coboundaries by exactness of invariants;
equivalently, on each successive square-zero thickening a conjugation
removing the difference is obtained by averaging that cocycle. On the
reduced locus the orbits are open in the scheme of fixed types, by the
same tangent calculation and the smoothness of the orbit, so the
conjugations exist locally in the smooth topology. Thus the good
invariants take their actual scalar values already modulo the square,
which proves $\mathfrak nY=\mathfrak n^2Y$ for the good ideal
$\mathfrak n$ on each list $Y$.

Take the direct sum of the finitely many lists, and include one copy of
the selected scalar character, so that the point is present even if
the localization vanishes on all the original lists. For this sum $Y$
let $H_0$ be the image of the algebra of good spherical operators used
so far. It is finite over the invariant sphere, since it is contained
in the endomorphism module, and the finite $H_0$-module $Y$ remains
faithful on localization. By Nakayama's lemma applied to
$\mathfrak nY_{\mathfrak n}=\mathfrak n^2Y_{\mathfrak n}$ we have
$\mathfrak nY_{\mathfrak n}=0$, so $(H_0)_{\mathfrak n}$ is the residue
field. The point is open and closed, since a single element outside
$\mathfrak n$ annihilates a finite set of generators of $\mathfrak n$.
Write $e_0$ for the resulting polynomial idempotent. On the
finite-dimensional space $e_0Y$ take the image of all the remaining
good spherical operators, including those for individual choices of
component. This commuting algebra is Artinian, and its idempotent for
the selected local factor lifts to a polynomial $p$ in these operators,
by the Chinese remainder theorem. Then $e_0p$ is a single polynomial
projector on $Y$; this is the polynomial projector used in Step~3. When
we multiply by the spherical separator $\Pi$ of Step~3, we may use
$1-(1-\Pi)^N$, with $N$ large enough that it acts as the identity on the
selected generalized eigenspace. This preserves the required zeros and
the value one.

This construction retains the whole fiber of the individual Satake
parameters. In fact, on any one cyclic subgroup the correcting cocycle
of Step~8 is a coboundary in $U$: after the semisimple value in the
smaller coset is conjugated to $u\dot\gamma$ with $u\in U$, the
coboundary is effected by conjugation by an element of $U$. The
conjugator can depend on $\gamma$, so two points with the same
individual Satake parameters have the same value under every
polynomial in these operators. Invariant functions of simultaneous
tuples will occur below, on the neutral source; they are not among the
spherical multipliers used in the retracted trace.

The bounds on the cohomological range are the fixed
local-model bounds, independent of the compact subgroup, since
refining the frame on the leaf is finite \'etale, and exact compact
averaging commutes with localization. This proves bounded
admissibility on the required restrictions.

\smallskip
\noindent\emph{The two adjunctions.} Write $u_b$ for basic extension
in the component of weight $b$, and $\mathcal A_V$ for the localized
arithmetic target before restriction at the distinguished place. For a
finite source $B$ we compare the Euler traces of
\[
 R\operatorname{Hom}(B,\mathcal A_V),\qquad
 R\operatorname{Hom}(u_b^* B,u_b^*\mathcal A_V),
\]
the usual restrictions and the compact tests at all other places
having already been taken. We build the compact universally locally
acyclic source by finite triangles of objects $i_{c\sharp}X$ on a
quasi-compact Newton bound: at a closed stratum we take the cone of the
counit from $i_{c\sharp}i_c^*B$, whose restriction there vanishes, and
we continue on the complementary open set. We use
\S\ref{pi:connected-support-s2} for compact restriction and finite
length on the prescribed spectral tests, and
\cite[Theorem~7.1.3]{piHHS} for the preservation of universal local
acyclicity by $i_{c\sharp}$. For a basic generator the two expressions
agree. On a nonbasic generator the first is computed against
$i_c^*\mathcal A_V$. For the second we retain just the finitely many
Bernstein components $Y$ of $u_b^*\mathcal A_V$ meeting
$u_b^*i_{c\sharp}X$; then
\[
 R\operatorname{Hom}(u_b^*i_{c\sharp}X,Y)
       =R\operatorname{Hom}(X,i_c^*u_{b*}Y).
\]
Here the right extension $u_{b*}$ is used, not extension by zero. On
compact generators of the relevant blocks the target on the right has
perfect Hom, by applying the two adjunctions to the generator, since
$i_{c\sharp}$ and basic restriction preserve compact objects and $Y$ is
bounded admissible. This gives the required boundedness on those
blocks.

Both Euler traces vanish for a nonbasic generator. A multiple of the
noncentral Newton slope generates an infinite cyclic central subgroup
of the inner Levi subgroup, with nonzero valuation. We reduce to simple
coefficients on the finitely many blocks, retaining generalized
eigenspaces for the commuting endomorphism. Different central scalars
give zero Ext; for equal scalars we twist both by an unramified
character so that this subgroup acts trivially. The spectral sequence
of the central extension then has two identical rows, in degrees zero
and one of this infinite cyclic group, and the Ext groups for the
quotient are finite and bounded, by the building resolution with this
real direction removed. The alternating traces cancel on the second
page and hence on the abutment. Additivity now proves the equality of the
two Euler functionals, including the commuting Weil action on the legs and the tests
away from the distinguished place.

\smallskip
\noindent\emph{Neutral evaluation with the old coefficient.} We use the
source obtained by acting on the neutral generic member by the
specified dual coefficient; dual adjunction moves that operation to
$\mathcal A_V$. We resolve the neutral member by the finite projective
test objects. At each term the simultaneous diagram is that of
\eqref{iia:pointfunctor}, where now $x'$ is a fixed old split point and
$v$ is active. The tested end at $v$ is trivial, so this use of
\cite[Theorem~5.11]{iiaLH} is on the neutral open set. We keep the
entire old orbit and its chosen component. On the disc at $v$ its arrow
is an isomorphism, and the active modifications are isomorphisms at the
old orbit, so the two orders of restriction and gluing give the same
frames, with the old Satake complex unchanged; rotation transports the
intervening identification by the same isomorphisms. Hence the
comparison of the individual Weil actions on the legs in \S\ref{iia:geometric} and
Proposition~\ref{iim:insert} intertwines also the Frobenius of the old
coefficient. This statement is on cohomology in each degree, and no
simultaneous lifting of two independent paths to a single valued field
is required.

A polynomial matrix is obtained by inserting finitely many dual pairs,
moving one entry of each by its indicated Weil element, and
contracting by an intertwiner. A geometric intertwiner on a component
is available, by taking the family of its pinned translates with the
regular permutation coefficient and selecting the original component.
The preceding comparison respects each operation before the pairs are
contracted.

On the neutral source we can now decompose the regular coefficient
module of \S\ref{iia:entries} according to simultaneous orbits. Indeed,
finitely many inequivalent semisimple homomorphisms are distinguished
by a finite tuple of elements: otherwise the closed sets of possible
conjugators for the finite tuples would have the finite intersection
property, and hence a common point. We enlarge the tuple so that, for
each of the finitely many homomorphisms, its values in a faithful
representation span the finite-dimensional associative algebra spanned
by the image. Then every subspace invariant under the tuple is
invariant under the whole image, and the group generated by the tuple
has reductive closure, since its faithful module is semisimple. The
orbit of such a tuple is closed. Indeed, if a one-parameter subgroup
has a limit on the tuple, it puts this closure in its parabolic
subgroup; the closure is conjugate into a Levi subgroup there, since
the successive unipotent quotients have vanishing algebraic first
cohomology for a reductive group in characteristic zero. Conjugation by
the unipotent radical thus carries the tuple into the Levi subgroup of
the one-parameter subgroup, and the limit lies in its orbit. This also
works with the fixed finite components. Hence the orbits are closed and
disjoint, and invariant polynomials separate them. The matrix
calculation above gives the usual evaluation also on the infinitesimal
neighborhoods. These projections serve only to write the trace in the
neutral calculation as a sum of traces.

Write $\sigma_\kappa=\kappa\sigma$ for the surviving simultaneous
Langlands parameters in aligned frames, counting each orbit once. On
each orbit the equivariant module is induced by its fiber
$M_\kappa^j$, with stabilizer $A_s$. Denote the local coefficient in
this calculation by $U_{\rm loc}$, to distinguish it from the maximal
torus $U$. The evaluated space in degree $j$ is
\[
  \bigoplus_\kappa
   (M_\kappa^j\otimes U_{\rm loc}\otimes V)^{A_s},
\]
with the Frobenius on $V$ evaluated at the common element $z$ and each
local polynomial evaluated on the actual restriction of
$\sigma_\kappa$. For a generalized eigenspace we use its idempotent in
this formula. Along the contraction of the local logarithm the
stabilizer commutes with the triple, and each isotypic rank of the
equivariant idempotent is constant on the connected parameter line.
Consequently the restriction of the coefficient to the stabilizer is
unchanged.

We keep a neutral variable $w$ as in Step~8. All isotypic components
needed in the calculation are detected with total weight zero. Indeed,
the restrictions of the representations of the ambient group at the
split point contain all characters of $A_s$, by restriction of regular
functions to this finite group, or by tensor powers of a faithful
representation and its dual; we pair an isotypic component with its
inverse in such a representation and take invariants. The central
polynomial at $w$ still acts through the restricted tuple, by the
comparison before contraction, and the same applies at $v$ after the
dual operation has been moved. Thus the only possible pairs of
semisimple parameters are the restrictions of the \emph{same}
$\sigma_\kappa$, and different semisimple parameters give zero on the
corresponding Ext tests, by the spectral center.

More explicitly, on the finite test spaces let $\mathcal Q_{\kappa,t}$
be the alternating trace of $t$ on the fibers $M_\kappa^j$, with the
fixed test functions, including the one at $w$, before invariants are
taken. At the variable $v$ this is a virtual character, evaluated by
the indicated test function or Euler functional. The trace
$\mathcal Q_t$ of the beginning of this step is
$\mathcal Q_t=\sum_\kappa\mathcal Q_{\kappa,t}$. For $U_{\rm loc}=1$,
averaging over $A_s$ and comparing with \eqref{iit:moving} at $b=0$
gives, on neutral elliptic tests,
\[
 |A_s|^{-1}\sum_{t\in A_s}\tr V(tz)\bar{\mathcal Q}_t=\tr V(sz)\,\mathcal E,
 \qquad
 \bar{\mathcal Q}_t=(|A_s|/|Z|){\bf1}_{sZ}(t)\,\mathcal E.
\]
Indeed, the minor of weight zero of Step~3 permits testing the
indicator of each coset, and the comparison holds with the same test
functions away from $v$ and the same $m_0$ on both sides. Since
$\tr U_{\rm loc}(t)\tr V(tz)$ has weight zero for the weights $b$ and
$-b$, we obtain
\[
 \frac1{|A_s|}\sum_{t\in A_s}
      \tr U_{\rm loc}(t)\tr V(tz)\mathcal Q_t
     =\tr U_{\rm loc}(s)\tr V(sz)\mathcal E
\]
whenever the same function of $t$ acts on all the contributing
summands. In particular this applies after the neutral test of
Step~8. Before that test, a local projection depending on $\kappa$ must
be applied inside the sum over $\kappa$.

\smallskip
\noindent\emph{Euler pairings with proper induced representations.} We
explain why the second argument of \eqref{pi:toral-euler-3} may be used
here before the transferred distribution has been identified on
nonelliptic charts. We work on one basic form, with the central lattice
fixed. A proper induced representation $i_Q(\pi_0)$ has Euler pairing
zero, also in the second variable, against any source $X$ of finite
length. To see this, choose a nonconstant unramified one-parameter
twist of the inducing Levi subgroup, trivial on the prescribed lattice.
The Euler pairing against the resulting family is constant: we compute
it on a finite projective resolution of $X$ by summands of finite sums
of compact inductions modulo that lattice, as in the proof of
\eqref{pi:toral-euler-2}. On each compact induction the induced family
has constant finite rank, by the compact picture, and a summand is the
image of an idempotent over the Laurent polynomial ring, so it has
constant rank on the connected parameter torus. At a generic twist the
cuspidal support misses the finite set of supports of $X$, since the
twist has nonzero restriction to the cuspidal Levi subgroup and the
ambiguity of the orbit is finite, so every Ext group vanishes there, by
the Bernstein center. This proves the vanishing at the original point.
We now expand each cohomology class of the second argument in positive
standard modules and discard the proper ones. The remaining virtual
tempered class gives exactly the same Euler pairings and the same
elliptic character, since a proper induction has no fixed flag on an
elliptic torus. Thus \eqref{pi:toral-euler-3} applies with its stated
tempered second argument.

We give Steps~6 and~7 for the contraction at $w$ constructed in
Step~8. To record exactly what that argument must supply, denote by
$\kappa_*$ the index left by the contraction, put $\Phi_*=\kappa_*\Phi$
and write $\theta_*=\theta_{\Phi_*}$. In these two steps $U$ denotes
$U_{\rm loc}$, $X_b(s)$ denotes the sum in \eqref{iit:pointedeq} formed
at $\Phi_*$, and $C=Z_{\widehat G}(\Phi_*)=Z_{\widehat G}(\Phi)$ is the
centralizer of the bounded parameter, since the twist is central. The
centralizer used for lifting a coefficient is that of the semisimple
parameter, and the pullback to the simply connected smooth cover
removes the central twist. The calculation of the support at $w$ uses
only Steps~1--5.

\emph{Step 6: the Euler pairing and the scalar.} We apply the Euler
test in the \emph{first} variable, with source coefficient $U^\vee$ in
the convention of the joint fibers, that is, with operation $U$ in the
positive convention. The source is the one of the paragraph on neutral
evaluation in Step~5, the neutral generic member acted on by that
operation; it is compact and universally locally acyclic. The
nonbasic terms are removed by the two adjunctions of Step~5: the Euler
trace of $R\operatorname{Hom}(B,\mathcal A_V)$ equals that of
$R\operatorname{Hom}(u_b^*B,u_b^*\mathcal A_V)$, with the commuting Weil action
on the legs and the tests at the other places, and only the basic
generators contribute. We use here
the Euler pairing on the compact source, with the localized target
taken one cohomology group at a time. Moving the dual operation to the
target multiplies the preceding summands by $\tr U(t)$; for $U$ of
weight zero its eigenvalue is $\tr U(s)$. Indeed, with
$d(t)=\det(1-t\mid\operatorname{Lie} C^\circ)$, the elliptic pairing
\eqref{pi:toral-euler-3} in positive characters is
\[
 |\pi_0C|^{-1}\sum_{t\in \pi_0C}d(t)\chi_X(t^{-1})\chi_Y(t).
\]
At this elliptic semisimple parameter $C^\circ$ is a torus: an
elliptic element normalizing a nontrivial semisimple derived group
would fix a nonzero torus there, as one sees by taking a stable Borel
pair and summing the simple coroots in an orbit of the diagram, and the
fixed connected center was removed in Step~1. To pass from the
characters in the convention of the joint fibers to the positive ones
we replace $t$ by $t^{-1}$ in the sum; the two determinants agree,
since this finite action preserves a lattice. For $Y=X_0(s)$ character
orthogonality localizes at $s^{-1}$, so the eigenvalue in the source is
indeed $\tr U(s)$. The virtual extensions constructed in
\S\ref{pi:primary-projection-s4} give every class function on
$\pi_0C/{\rm im}\,Z$ at weight zero. Hence $\mathcal E$ lies on the
line of $X_0(s)$ on the elliptic quotient; recall that $\mathcal E$
includes the common multiplier $m_0$. To fix the scalar we pull this
\emph{proportionality} back, on regular elliptic charts, to the simply
connected cover $G_{\rm sc}$ of the derived group.

Let ${\rm pr}\colon\widehat G\to\widehat G_{\rm ad}$ be the projection
to the adjoint dual group, $\bar s={\rm pr}(s)$ and $\bar
D=Z_{\widehat G_{\rm ad}}(\bar s)^\circ$. Then ${\rm pr}(D)=\bar D$,
since the maximal torus maps onto the maximal torus and in both
centralizers exactly the roots with value one at $s$ survive. We use the
projected pointed section. The two maps of Lie algebras have the same
central kernel and split equivariantly along the decomposition of
$\Lie\widehat G$ into its center and its derived algebra. Hence the
projected smaller parameter $\Psi={\rm pr}\circ\Phi_D$ is discrete, the
projected endoscopic datum is elliptic, and the fixed Lie algebra of the
projected composite $\Phi_{\rm sc}$ is $\Lie C_{\rm sc}^\circ$, the
Lie algebra of $C^\circ$ with the fixed central directions removed;
these directions were already removed in Step~1. The central twist at
$\Phi_*$ disappears under ${\rm pr}$.

On the group side take the map $G_{\rm sc}\to G$ and the central map
$H_{\rm sc}\to H$ of smaller groups dual to $D\to\bar D$. For an ordered
torus these are the same map of tori in the two frames, and the Weyl
groups and their actions on the orderings are unchanged. Ellipticity
modulo the center is preserved, and all Weyl exclusions are proper
already on the derived torus, since the Weyl group acts faithfully
there; by local constancy we may shrink to these free balls. The root
fields, the root values and the discriminants agree. We compute the
splitting invariant in the same pinned simply connected frame and
evaluate it at $\bar s$. The torus correction pulls back by
functoriality of reciprocity; a different section changes this
character and the smaller parameter inversely. The virtual Borel module
is unchanged, since the deleted module is the same on both sides, so the
Whittaker factor agrees as well.

By \eqref{pi:central-branching-1}, evaluated at one on the smaller side
and at $s$ on the ambient side, the pullbacks of $\mathcal E$ and of
$X_0(s)$ are $m_0\mathcal T_{\bar s}S_{H_{\rm sc},\Psi}$ and
$X_{\Phi_{\rm sc}}(\bar s)$, in the notation of
Lemma~\ref{iit:sccomparison}; here regular functions are restricted as
in Step~5 of the proof of that lemma, also along an inseparable central
map. By that lemma the first pullback is $m_0X_{\Phi_{\rm sc}}(\bar
s)$, and $X_{\Phi_{\rm sc}}(\bar s)\ne0$, since its Euler pairing with
the trivial enhancement is $\det(1-\Ad(\bar s)\mid\Lie C_{\rm
sc}^\circ)>0$. Therefore $\mathcal E=m_0X_0(s)$ on the elliptic
quotient.

\emph{Step 7: testing an enhancement.} Now we test an enhancement
$\eta$ of weight $b$ by a virtual lift $U$ of that weight on the
centralizer of the semisimple parameter. The source on the generic
member $p_{\theta'}$ of a semisimple parameter $\theta'$ has
coefficient $U^\vee$ in the convention of the joint fibers. Only its
class on the elliptic quotient has to agree with the member of
Theorem~\ref{pi:bounded-translation}, and this is checked directly. In
\eqref{pi:toral-euler-1} take $Y=v_{0!}p_{\theta'}$ and $W=U^\vee$. The
generic member has trivial enhancement, so on every elliptic component
the tempered standard projection of the result is $\eta^\vee$, by
restriction of the virtual class; equivalently, this is the second
equality of \eqref{pi:coefficients-5}. On the other components the
determinant in the pairing vanishes. This checks the order separately
for each source. On moving the operation, $\tr U(t)\tr
V(tz)$ has weight zero, and the projector calculation of Step~5 gives
\[
 {\rm EP}_b(\pi_{b,\theta'}(\eta),\mathcal E_b(V,x'))
   =
 \begin{cases}
  m_0d(s)\tr\eta(s)\tr V(sz),&\theta'=\theta_*,\\
  0,&\theta'\ne\theta_* .
 \end{cases}
\]
At nonzero weight the normalization in this formula can also be seen by
projecting the character table to that weight. Let $B_C=\pi_0C$ and let
$Z_C$ be the image of $Z$ in $B_C$. For a weight $b$ descending to
$Z_C$, project the column orthogonality relation for the characters of
$B_C$ by averaging over $s\mapsto us$, $u\in Z_C$, with coefficient
$b(u)^{-1}$. The unrestricted sum $\sum_\eta\tr\eta(us)\tr\eta(t)$ is
supported at $t\sim(us)^{-1}$, with value $|Z_{B_C}(us)|$. Thus in the
Euler average the source gives $\tr\eta(us)=b(u)\tr\eta(s)$ and
$d((us)^{-1})=d(s)$. The factors $b(u)$ cancel, and the size of the
class cancels the order of the centralizer against $|B_C|$. A weight
which does not descend to $Z_C$ has no such enhancement.

It suffices to compute the pairing block by block at the finite level, and proper
standard modules pair to zero. The same determinant pairing in weight
$b$ gives exactly $d(s)\tr\eta(s)$ against $X_b(s)$. Nondegeneracy on
the elliptic quotient, followed by \eqref{iit:moving} with a nonzero
trace of the spectator, gives the assertion there, including the case
where $X_b(s)$ is zero.

For a general free chart we introduce a second full copy, of weight
$b'=-b$, and \emph{choose} the discrete parameter there. We use the
ordering group $A$ of Step~2, with the correction of the section; here
$z_a$ is the central discrepancy of the ordering $a$. Choose a free
small ball of elliptic invariants disjoint from its other
$A$-translates, and take a smaller test function supported above that
ball with nonzero stable sum there, for instance a nonnegative density
of positive orbital integral on one regular chart. (A nonzero test
function on the ball alone would not suffice: it can be a difference of
two conjugate test functions with zero orbital integrals.) Apply the
transpose of
\[
              |A|^{-1}\sum_{a\in A} b'(z_a)a
\]
to this test function. On the original ball only the identity term
remains, so the stable sum there is the original one divided by $|A|$.
To choose the auxiliary line we run the smaller construction of Step~3
alone, with this projected test function at the second copy. As noted
at the end of the paragraph on the Satake equations in Step~3, this
needs at that variable only a regular elliptic test of nonzero stable
sum, not averaged over the orderings, together with the pure full place
$x_0$, the finite test at $x_1$, and the repeated full places and the
weak approximation constructed there. The projected test transforms
under $A$ by the character $a\mapsto b'(z_a)^{-1}$, so the support at
$x_0$ must now isolate a single rational invariant rather than a whole
$A$-orbit. In this smaller construction we choose $h_0$ with its
component at the second copy in the original ball of the projected
test. At $x_0$ we take equal nonzero individual orbital integrals over a
single small elliptic ball about the invariant of $h_0$, without its
other $A$-translates; this is possible on disjoint rational submersion
boxes. After the other supports have been fixed, we shrink at $x_0$ to
isolate this one rational invariant, by adelic discreteness and
injectivity of the rational invariant coordinates in the completion.
The choice at $x_1$ gives nonzero stable sum at this invariant as
before. By \eqref{pi:stability-3} with $x_0$ omitted, the common
individual orbital integral at $x_0$ multiplies the product of the
stable sums elsewhere by the nonzero kernel and volume factor. Thus the
geometric side of the resulting smaller trace is nonzero, and the trace
is stable separately at the variable; equal individual orbital
integrals at $x_0$ are all that the stability argument needs there. By
the argument for discrete dimension lines in Step~3, the restriction of
this trace to elliptic tests at the second copy is, at each
contributing semisimple parameter, a multiple of a discrete stable
line. Some such line, of a discrete smaller parameter $\Phi'_D$, is
therefore nonzero on the projected test function. Its transfer at $b'$
is nonzero. Indeed, on an elliptic torus the ordered sum over one fiber
of the map from orderings to ambient coordinates is, up to a common
nonzero factor, $|A|$ times the value of the projected vector; the
other fibers give other characters of the rational classes; the
components on the prescribed form are a translate of those on the
quasi-split form, by surjectivity of $X^*(\widehat T^\Gamma)\to X^*(Z)$
on the elliptic torus; and Fourier inversion on them separates the
fibers.

After this auxiliary line has been extracted, we return to the
invariant tests of Step~3. We use the line in the balanced comparison:
we take
$S_{D,\Phi_D}$ at the first copy, with weight $b$, and
$S_{D,\Phi'_D}$ at the second, with weight $b'=-b$. Since $b+b'=0$, the
pure form of the global group with these local forms at the two copies
and the quasi-split form elsewhere exists and is unique, by the count
with a balanced pair in the paragraph on the Satake equations in
Step~3. On it the empty comparison of Steps~2 and~3 holds with the
same multiplier, and no spectator is needed. Simultaneous changes of
ordering have inverse factors on the two copies. After a simultaneous
reordering has aligned the first variable, a remaining translate at
the second variable multiplies its nonzero evaluation by
$b'(z_a)^{-1}$; we absorb this nonzero scalar in the contraction.
Every simultaneous translate of the pair then contributes the same
product, since $b+b'=0$; there is no independent reordering of the two
variables in the count of orbits. Contraction with the second copy
gives the first transferred functional in the prescribed generalized
eigenspace, possibly zero. Thus, with a fixed elliptic test at the
second copy on which the transfer of the auxiliary line is nonzero, we
obtain on every common free regular chart at the first copy an
identity $\mathcal T_{b,s}\Theta_H=\Theta_G$. Here $\Theta_H$ is a
stable finite combination of characters at the smaller semisimple
parameter whose elliptic restriction is a nonzero multiple of
$S_{D,\Phi_D}$, and $\Theta_G$ is a finite combination of characters in
the prescribed generalized eigenspace.

\smallskip
\noindent\emph{Subtraction of the standard terms.} We subtract the
proper standard terms on both sides simultaneously, as in the proof of
Proposition~\ref{pi:cyclic-pairs-result2}. What has to be checked is
the behavior of the transfer factors along split central directions.
Let $T$ be a common torus, $y$ a nonzero real direction of $T$ fixed by
the rational action, $M_y$ the Levi subgroup it defines and $A_y$ the
maximal split central torus of $M_y$. For each ordering $d$, with
factor $\delta_d$ on the chart, there is a unitary character
$\zeta_{d,y}$ of $A_y(F)$, independent of $t$, with
\[
 \delta_d(at)=\zeta_{d,y}(a)\,\delta_d(t)
\]
whenever $t$ and $at$ lie in the chart. Indeed, the root factors are
trivial on the asymmetric pairs, and on the symmetric pairs they
depend only on roots vanishing on $y$, since for a symmetric root
$\alpha$ the pairings of $\alpha$ and $-\alpha$ with the fixed
direction $y$ agree; such roots are trivial on $A_y$. The splitting
factors use fixed diagonalizers, the identifying torsor factors are
constant on the fixed embedding, and the remaining torus factor is the
evaluation of a cocycle with finite values, the ratio of the two
corrected torus embeddings, hence a unitary character of the torus.

Now translate $t$ by $a$ deep in the contracting cone of $A_y$ for the
opposite parabolic subgroup. By the contracting calculation of
\S\ref{pi:cyclic-pairs-s4}, the normalized values at $at$ on both sides
are, for fixed $t$, finite exponential sums in $a$ on the valuation
lattice of $A_y$, given by the normalized opposite Jacquet characters;
on the smaller side the direction is $dy$, a nonzero direction for $H$
as well. Multiplication by $\zeta_{d,y}$ permutes the frequencies of a
given real part and preserves the sum of their coefficients at the
origin of the lattice. Grouping the frequencies by real part and
evaluating at the origin, as there, the identity holds separately for
every real exponent, with the restricted factors on the Levi
subgroups. Take the maximal norm of the real exponents of the proper
standard terms on either side, for an inner product invariant under
the Weyl group and the based action. The extremal calculation with
\eqref{pi:positive-quotient-3} in the proof of
Proposition~\ref{pi:cyclic-pairs-result2} shows that the terms of that
norm in the direction of a standard exponent are exactly the leading
terms $i_P((r_{\bar P}X)_\nu)$, with the centralizer of the direction
as Levi subgroup on both sides, and induction is compatible with
transfer, by the induced character formula of that proof on both
sides, with the same factors. We subtract these terms on both sides,
even when an exponent occurs on one side only. Only strictly smaller
norms remain, and the process terminates by finiteness of the
supercuspidal supports. The smaller side stays stable, by the same
argument for two stably conjugate embeddings, and the elliptic
restrictions and the semisimple parameters are unchanged, since proper
standard modules vanish on elliptic elements.

\smallskip
\noindent\emph{The weak constant terms.} After the subtraction
$\Theta_H$ is tempered at the smaller semisimple parameter. By
Lemma~\ref{pi:unique-open} the only bounded parameter with this
semisimple parameter is $\Phi_D$, which is discrete, so $\Theta_H$ is a
combination of discrete series, determined by its elliptic
restriction, and hence a nonzero multiple of $S_{D,\Phi_D}$. Dividing
by this multiple we obtain $\mathcal T_{b,s}S_{D,\Phi_D}=\Theta'_G$ on
all common free regular charts, with $\Theta'_G$ tempered in the
packet of $\Phi_*$. Its weak opposite constant terms, the parts of real
exponent zero of the opposite Jacquet modules, vanish for every proper
parabolic subgroup given by a nonzero split direction $y$ of a tested
torus. Indeed, by the identity for real exponent zero just proved, such
a term is the transfer of the corresponding term of $S_{D,\Phi_D}$ along
$dy$, which is nonzero and hence proper on the smaller side, since the
center of $H$ is compact; and a discrete series has no exponent of
real part zero on a proper parabolic subgroup, by Casselman's
criterion. The weak constant terms of $X_b(s)$ vanish too, since its
component character is supported on the central translates of the
inverse elliptic class of $s$, which fix no nonzero direction of
$\operatorname{Lie}C^\circ$. Such combinations are determined by their
elliptic restrictions. Indeed, in the coordinates of class functions
on $\pi_0C$, the weak restriction to the Levi subgroup of a nonzero
direction is the restriction to the component group of the Levi
centralizer, by \eqref{pi:chambers-4} and the adjunction between
normalized induction and weak restriction on the tempered span, and
the elliptic restriction detects the values at the elliptic elements,
by \eqref{pi:toral-euler-3}. Every element of $\pi_0C$ is elliptic or
has a semisimple representative fixing a nonzero direction of
$\operatorname{Lie}C^\circ$. In the second case its fixed group in
$C^\circ$ is reductive of positive dimension, so it contains a nonzero
torus, whose centralizer is a proper Levi subgroup through which $\Phi$
factors and whose component group contains the element. Finally,
$\Theta'_G$ and $e_bX_b(s)$ agree on the elliptic charts, by the
elliptic identity obtained above from Steps~6 and~7, so they agree on
all common free regular charts.

\emph{Step 8: fixing the selected Langlands parameter.} We now treat
the central ambiguity in the selection of Step~2, which matters in
particular on an exchanged pair of components. On the simply connected
derived factors put $F_*=\prod_iF_i$ for the product of the finite
centers, and write $\alpha_\gamma$ for the discrepancy of the lift of
$s$. In the common enlargement we take the finite module
$F_*\oplus\Z/m$, with the action $(a,j)\mapsto(\gamma a-j\alpha_\gamma,j)$,
where $m$ is divisible by the orders involved, and we add free
permutation directions; the corrected lift is then fixed. A change
invisible to cyclic test functions has components $\beta_i$
satisfying
\[
 \beta_i(\gamma)\in\langle\alpha_i(\gamma)\rangle+
                           (1-\delta_\gamma)F_i
\]
on the stabilizers of the factors. The computation of cyclic kernels
first removes multiples of $\alpha_i$ on the kernel of the
diagram action, and then uses the stabilizers for the permuted
factors. For a cyclic image the multiple is fixed on a generator, and
for the Klein four-group a linear map preserving every line is
scalar. The only class that can remain on the pinned classical factors
is the odd class on an inverted cyclic center of even order; it occurs
only when the image of the rotation has even order and lies in
$2F_i$, and all the returning discrepancies are odd. Indeed, after the
multiple on the kernel of the diagram action has been removed, the
remaining class inflates from the diagram involution. Its first
cohomology group is zero on a permuted pair and is $F_i/2F_i$ for
inversion. An even returning discrepancy rules out the odd class, and
if the image of the rotation has odd order one can still subtract an
odd multiple killing that image. Thus the exceptional cyclic order is
divisible by four.

It remains to treat the shared center and to make one choice of index
throughout the calculation. A generic semisimple element of the
smaller torus alone need not separate the ambient parameters, so we
construct a separating parameter.

\smallskip
\noindent\emph{Classes invisible on cyclic subgroups.} Let
$\widehat G_{\rm sc}$ be the simply connected cover of the derived
group of $\widehat G$, $U$ the common torus, and $\Omega$ a finite
group carrying the actions, and put
\[
 K(U,\Omega)=\ker\left(H^1(\Omega,U)\longrightarrow
                   \prod_{g\in\Omega}H^1(\langle g\rangle,U)\right).
\]
We take complex points. This finite group does not change when the
action is inflated, since a cyclically trivial cocycle is trivial on
the ineffective kernel. The torus of the adjoint group has coordinates
at the affine nodes, with a single product relation with the marks on
each factor, and the action permutes these coordinates. For any
subgroup the product map onto the torus of factors is onto on fixed
points, by using a constant on each orbit of factors and taking a root
of degree the Coxeter number. Thus the first cohomology of the adjoint
torus injects into that of the torus of node permutations, which is
detected on cyclic subgroups by Shapiro's lemma. The connecting image
of the fixed adjoint torus in the first cohomology of the center is
generated by the marking discrepancies, one for each orbit of factors
for that subgroup. Indeed, on a representative the product equation on
fixed coordinates has as exponents the sums of the marks in each orbit
of nodes. For their greatest common divisor $d_0$ the component group
is $\mu_{d_0}$, and putting the same primitive Coxeter root at every
node generates it, after dividing the equation by $d_0$. The segment
in the closed alcove from this point to the marked point is fixed for
the affine action, and the discrepancy on the cover is finite and
constant on the segment. This proves the assertion on the connecting
image even when only the product marking lifts to a fixed point.

\smallskip
\noindent\emph{The enlarged center.} We now construct the free
directions used above. With $s=s_*z$ as in Step~1, we take $m$ also
divisible by the order of $z$. The module $E=F_*\oplus\Z/m$ above maps to
$Z(\widehat G)$ by $(a,j)\mapsto f(a)z^j$, where $f$ is the given map
of centers. We need an embedding of $E$ into a diagonalizable group $R$
with $R/E$ a regular permutation torus and with $R\to Z(\widehat G)$
onto, with torus kernel. Put $\Lambda_Z=X^*Z(\widehat G)$, with torsion
subgroup $\Lambda_Z^{\rm tor}$, and $\Lambda_E=X^*E$. The map
$\Lambda_Z\to\Lambda_E$ is injective on $\Lambda_Z^{\rm tor}$, because
$F_*$ covers the component group. Embed $\Lambda_E/\Lambda_Z^{\rm tor}$
into $(\Q/\Z)[\Omega]^k$ by the translates of separating characters,
and pull $\Q[\Omega]^k$ back along the resulting map from $\Lambda_E$.
The group obtained maps onto $\Lambda_E$, with kernel $\Z[\Omega]^k$ and
torsion $\Lambda_Z^{\rm tor}$. Lift $\Lambda_Z$ into it by lifting each
identity-coordinate map on the free lattice
$\Lambda_Z/\Lambda_Z^{\rm tor}$ to $\Q$ and taking the translates. Add
regular lattices and the translates of a dual basis of
$\Lambda_Z/\Lambda_Z^{\rm tor}$ to this map; the added identity
coordinates split the injection on free parts over $\Z$, so the
resulting injection has torsion-free cokernel. Dualizing gives $R$. We
have $F_*\twoheadrightarrow\pi_0R$, so the group
$(\widehat G_{\rm sc}\times R)/F_*$, formed with the antidiagonal
graph, is connected; its marking $s_*(0,1)$ is fixed, and its map to
$\widehat G$ has torus kernel. We use the lifting theorem of Labesse
recalled in \cite[\S8, p.~17]{piRaj}. The positive real part of an
abelianized lift lies in the real directions of the central kernel and
can be divided out, and the triple lifts uniquely. For the pointed
section we take the derived representatives constructed in Step~1,
compensating the discrepancy of $s_*$ by $(0,1)$ in $R$ and changing
the smaller parameter inversely.

For every subgroup the fixed points of $R$ cover those of $R/E$, by
surjectivity on invariant Lie algebras and the connectedness of the
fixed torus of the permutation torus, so $H^1(E)\to H^1(R)$ is
injective for that subgroup. By the preceding adjoint calculation a
class on the enlarged common torus that is invisible on cyclic
subgroups comes from $H^1(R)$, and its image in $H^1(R/E)$ vanishes by
cyclic detection. Its lift to $H^1(E)$ has zero projection to $\Z/m$,
again by cyclic detection, so it has the representative $\beta$ used
above. A boundary in $E$ adds only a multiple of the discrepancy
besides a usual boundary in $F_*$, and the connecting images orbit by
orbit take care of the individual multiples, by Shapiro's lemma. This
proves that the residual classes are detected by the exceptional
indicators computed above. In the compact-center reduction of Step~1,
applied now to the enlarged group, the linear graph is used with the
pointed section on the derived cover, so that no root of a character of
the Weil group is needed. On common tori, eliminating the first
diagonal coordinate on each added split linear factor removes the
corresponding graph torus, leaving just the original torus and trivial
factors. Passing to the kernel of the final split quotient leaves $K$
unchanged, since the fixed points cover the split quotient for every
subgroup and its first cohomology is detected on cyclic subgroups. An
added principal triple forces the added linear components of a
conjugator to be scalar; their discrepancies are trivial, and the
divided-out torus embeds in those scalar coordinates. So the same test
for self-twists is valid before and after this reduction.

\smallskip
\noindent\emph{A separating local parameter.} We now work on this
problem with compact center, and write $K=K(U,\Omega)$ there. The
ambiguity left by the kernel alignment in Step~3 is contained in the
simultaneous twists by $K$. Indeed, by the kernel alignment and the
extremal-line calculation of the paragraph of Step~3 on what the Satake
parameters determine, two lifts of a return differ at $g$ by an element
$\beta(g)\in Z(D)$ which is killed by every $\lambda\in X^*(U)^\omega$,
where $\omega$ is the image of $g$ in $\Omega_0$. The common kernel of
$X^*(U)^\omega$ in $U$ is a diagonalizable group with character group
$X^*(U)/X^*(U)^\omega$, which is torsion free since
$X^*(U)^\omega=\ker(1-\omega^*)$ is saturated; so it is a torus, and
it equals $(1-\omega)U$, the torus with the same character group
$X^*(U)/\ker(1-\omega^*)$. Thus $\beta(g)\in(1-g)U$ for every $g$, so
the class of $\beta$ in $H^1(\Omega,U)$ is trivial on every cyclic
subgroup and lies in $K$. The inclusion of $Z(D)$ into
$U$ is injective on first cohomology, since the quotient is a
permutation torus in the smaller simple roots, with connected fixed
torus. Thus the central representatives just constructed suffice also
on the smaller side.

We construct a discrete smaller parameter $\Phi_D^{\rm sep}$ whose
ambient semisimple parameters for different $\kappa\in K$ are
distinct. We shall use finite torus characters avoiding finitely many
equalities on a common splitting kernel. For a nonzero weight $\lambda$
choose a cocharacter $c$ with nonzero pairing, and map a regular
permutation torus to the given torus by the translates of $c$. By
Shapiro's lemma and reciprocity the resulting evaluations include the
composites of finite characters of the splitting field $L_0$ with
\[
 x\longmapsto\prod_{\gamma\in{\rm Gal}(L_0/k)}
             \gamma^{-1}(x)^{\langle\lambda,\gamma c\rangle}.
\]
After splitting this is a nonconstant monomial map. Even an open
subgroup of the units is Zariski dense, so its image is infinite, and
finite characters separate it. For each exclusion we take enough
characters to make its set of evaluations larger than the total number
of exclusions; their joint finite subgroup then cannot be covered by
the forbidden cosets. This still works after imposing triviality on
any given finite subgroup, which is a restriction of finite index.

On an exceptional factor where the connected smaller group in the
cover is a Levi subgroup we take its principal triple, varying its
central character as above. We exclude all roots outside the Levi
subgroup and all nontrivial Weyl differences on the central
directions, also after adjoint projection. A conjugator for a residual
self-twist must centralize the image of this kernel in the adjoint
group, so its Weyl part belongs to the Weyl group of the Levi subgroup,
the stabilizer of a generic vector of those directions. In the Levi
subgroup it commutes with the principal triple, hence lies in its
center on the cover. This covers type A. In odd type $D_\ell$ the
affine permutations act on the four tips by the translation by two and
an odd reflection of $\Z/4$, and on the interior by reversal. There is
only one orbit of positive nodes, since two would give a fixed
direction of the face. The four tips leave a Levi subgroup. The other
possibility is a pair $i,\ell-i$ with $2\le i\le(\ell-1)/2$, leaving
$D_i\times A_{\ell-2i-1}\times D_i$.

On this pair, over the quadratic field $k'$ that removes the diagram
involution, the two even orthogonal blocks have the same nontrivial
diagram character $\epsilon$, coming from the rotation. We make each
block irreducible over $k'$. For this we choose a separable extension
$L_1/k'$ of degree $i$ with $\epsilon$ trivial on $k'^\times\cap
L_1^{\times2}$. In characteristic two separability suffices; in odd
characteristic with $\epsilon$ unramified we use the unramified
extension; otherwise we take a uniformizer $\varpi$ in the kernel of
$\epsilon$ and use $X^i+\varpi X-\varpi$. At a root $x$ of the latter
$1-x$ is a square and $x^i=\varpi(1-x)$, and a nonsquare unit stays a
nonsquare, which proves the assertion. We extend $\epsilon$
quadratically to $L_1^\times$ by extending a linear functional on
square classes; the image of the compact group of square classes
downstairs is closed, so this can be done in a finite quotient. The
resulting quadratic tower gives a transitive permutation of the $2i$
vector weights in opposite pairs, whose sign is $\epsilon$ by transfer
of the sign on one pair. This realizes the required Weyl and diagram
action, with no invariant torus direction.

We lift this action to the normalizer of the torus in the smaller
cover. The pinned lifts have multiplication errors in the two-torsion,
and their obstruction dies with coefficients in the full group of
two-primary torsion of the torus. In characteristic two this follows by
restriction to a Sylow two-subgroup of the finite action, filtration
and Artin--Schreier vanishing. Otherwise finite local duality and
passage to the direct limit test the obstruction against equivariant
maps from this divisible group to roots of unity, whose images lie in
the finite group of roots of unity of a splitting field and are
trivial. The correcting cochain has finite image, by compactness. We
transport the choice over the other block and over the orbit of
factors. On the middle dual pair we take the principal triple, and we
vary its central character and the orthogonal torus characters by the
preceding monomial argument, separating the orthogonal weight lines
from each other and from the middle pair on the splitting kernel, and
separating the two middle characters; one may use the squares of the
differences to avoid any scalar ambiguity. Transitivity now gives the
claimed irreducibility. The other factors use principal triples. The
absence of invariant directions on the orthogonal tori, regularity on
the kernel and finiteness of the fixed smaller center prove
discreteness.

To check detection, lift a self-twist conjugator to $(h,r)$ on
$\widehat G_{\rm sc}\times R$. Its discrepancy $c$ on the derived
factors is central, and $[c]=[\beta]$ in $H^1(W_k,R)$, the difference
being the boundary of $r$. The triple commutes with $h$, since its
central discrepancy is trivial by connectedness. On the interior pair
above the conjugator commutes literally on vectors over $k'$: the
difference from $\beta$ at a rotation lies in
$(1-\delta)F_i+\langle\alpha_i\rangle$, by the surjectivity on fixed
points for $R/E$; here $\delta=1$, $\beta$ restricts to zero, and the
discrepancy of the rotation dies on vectors. Schur's lemma gives scalar
signs on the two orthogonal blocks and inverse scalars on the middle
pair. These belong to the common torus and kill every root of the zero
wall, so their lifts are central in the connected smaller cover. Thus
on every exceptional orbit $c$ is a torus boundary for the original
smaller action, and the calculation of connecting images puts it in
the multiples of $\alpha_i$. The equality in $H^1(W_k,R)$ holds already
on the quotient by the action for the difference, which is a boundary
in $R$ and hence in $E$. Projection to each stabilizer therefore gives
the same conclusion for $\beta_i$, which contradicts any nonzero
indicator. Applying the test to the difference of two twists, and
using the uniqueness of the bounded completion, proves that the
semisimple parameters are separated.

\smallskip
\noindent\emph{Simultaneous selection.} We take $\Phi_D^{\rm sep}$ at a
neutral full place $w$ and an arbitrary discrete smaller parameter at
$v$. First we make the smaller selection of Step~3 with the additional
frequencies of $K$. These frequencies are available. Indeed, twist the
smaller principal parameter by $K$. Conjugacy between two twists would
identify them in $H^1(\Omega,Z(D))$, since the principal centralizer
is $Z(D)$, so their discrete stable characters are independent on the
free elliptic open set. They are the original character times the
corresponding characters of rational points, and a missing evaluation
in $K^\vee$ would give a relation, by the finite Fourier projector. We
choose a small ball giving the required evaluation, disjoint from its
other ordering translates, and project to the desired character of the
ordering quotient, with the correction of the section. The evaluation
is preserved by the orderings, by centrality of the representatives,
and the projected test has nonzero stable sum on the original ball.
Using a full copy for each separating frequency leaves exactly the
prescribed ordering orbit.

We apply the simultaneous detector selection and the orbit count of
Step~3 to these frequencies and to the two neutral variables, keeping
the same simultaneous system at both. Upon ambient projection the only
extra smaller systems are normalizer translates and central twists, by
the kernel alignment, so keeping the selected orbit multiplies the
selected value by a positive orbit count. In particular the empty
comparison now reads
\[
                  m_0\,Y_w\boxtimes Y_v,\qquad m_0\ne0,
\]
on neutral elliptic tests, where $Y$ denotes the transferred stable
line; both lines are nonzero, since the neutral transfer of a discrete
stable line is nonzero, by the ordering calculation of Step~3. On
the ambient side the support lies in the sum of the tensor products of
the summands at the semisimple parameters indexed by the \emph{same}
$\kappa\in K$ at both places.

We first take $\Phi_D^{\rm sep}$ at both neutral places. For
$\kappa\in K$ let $L_\kappa$ be the space of elliptic characters at the
semisimple parameter of $\kappa\iota\Phi_D^{\rm sep}$. These spaces form
a direct sum, by the separation of the parameters and the elliptic
pairing. The nonzero tensor product of the same transferred line at the
two copies belongs to $\bigoplus_\kappa L_\kappa\otimes L_\kappa$, by the
empty comparison and Step~5 with trivial coefficients. Contracting one
factor first shows that the line itself belongs to
$\bigoplus_\kappa L_\kappa$. Two nonzero projections would give a
nonzero component of its square in $L_\kappa\otimes L_{\kappa'}$ with
$\kappa\ne\kappa'$. Hence exactly one projection is nonzero, and its
index $\kappa_0$ depends only on this local line.

Now we keep $\Phi_D^{\rm sep}$ at $w$ and let the datum at $v$ vary.
Take a regular elliptic test function at $w$ with value one on $Y_w$
and zero on the other spaces $L_\kappa$. It exists by duality on the
finite span of characters; it is an integration test on this finite
span, not a spectral projector on the entire group. It may be included
in the list of Step~3 from the start; alternatively one includes a
basis of test functions and contracts linearly. We retain the same test
function for every spectator, taking $x'$ split also in the fields of
the representatives, so that $z$ is common. On the neutral source the
action at $w$ computed in Step~5 places even the individual isotypic
components used in the mixed product at the corresponding restricted
parameter. The test function therefore removes all other indices, also
after the dual operation has been moved. The balanced comparison of
Step~7 has the same neutral variable. This supplies precisely
$\kappa_*=\kappa_0$ for Steps~6 and~7, uniformly in the basic weight
and in the datum at $v$. We have thus obtained the
identity with $\kappa_0\Phi$ on the right, and it remains to determine
$\kappa_0$.

\emph{Step 9: determining the common index.} We show that the index
$\kappa_0$ is the identity, by calibrations which we explain in their
order of use. For each exceptional orbit we can compare with a
single-factor reference, taking adjoint duals elsewhere. We build all
these projections into the same group $R$ as above, by adjoining the
reference centers to the target center and mapping the extra generator
to their correcting elements; they are tori, so the torsion injection
used in constructing $R$ is unchanged. The common multiple $m$ is
chosen first, and the projection to the original dual group retains
torus kernel. On a reference we only pull back the comparison at a
chosen lifted parameter. The derived cover on that orbit and the root
subsystem are the same, and the connected smaller center maps onto the
corresponding central directions. Required finite variations of
characters can be made upstairs by the monomial argument.
Equivalently, a character trivial on the finite kernel of the dual
torus map extends from its closed image, by first descending to a
compact open quotient and then extending on a finitely generated
abelian group; closedness follows from compactness on units and
injectivity on rational valuation directions. The other factors have
nonzero neutral comparisons, and their projected twist is trivial, so
they cancel. A nonzero reference at the untwisted semisimple parameter with distinct
odd
translate therefore excludes the corresponding indicator. This
argument uses the one common index even when the projected centers are
shared.

\smallskip
\noindent\emph{Torus reference.} In type $A_{n-1}$ with toral smaller
group the local affine image has all even rotations and an odd
reflection: it acts transitively on the $n$ positive nodes, and its
rotation subgroup has order at most $n/2$. We enlarge it globally to
$\Omega'=(\Z/n)\rtimes\{\pm1\}$, with discrepancy $(a,d)\mapsto a$. We
use the construction of $R$ with zero target lattice, and take the
kernel $R^\dagger$ of its maximal split quotient. The whole $F_i$
remains, since an invariant character kills the difference on the
extra generator under rotation by one. We correct that generator by a
fixed scalar into $R^\dagger$, which is possible on torsion by
surjectivity on invariant Lie algebras, and use
$(\SL_n\times R^\dagger)/F_i$. The fixed points cover the split
quotient for every subgroup, so passage to the kernel is injective on
first cohomology. The global cyclic kernels of the common torus and of
the center are zero, by rotation by one and the single-factor fixed
lift, while the local odd class remains nonzero, by the cyclic test of
Step~8 applied to the restricted permutation quotient. Both fixed tori
have dimension zero globally.

We now make the global field precise. We take a finite group of
representatives over $\Omega'$ containing the prescribed local section;
the pinned Weyl lifts and the torsion corrections in the torus
generate a finite group after adjoining their finitely many
translates. For two local prescriptions in a common pinned frame, the
ratios to fixed torsion representatives modulo torsion form a cocycle
on a finite group with values in a rational vector space, which
averaging removes by conjugation in the smaller center. We use the
free regular permutation cover, allowing a disconnected local
torsor; a primitive element of its separable algebra gives distinct
coordinates. An \'etale coordinate chart on the quotient and the chosen
local inverse branch preserve the prescribed torsor on an open ball.
We take a Hilbert specialization for the composite of the cover with
the generically finite separable chart over the rational function
field. To impose the balls simultaneously, we approximate their
centers by $a_j$ and substitute
\[
              a_j+t^M y_j/(1+t y_j^l),
\]
where $t$ has valuation one at all prescribed places and $l>2$ is a
prime larger than the degree of the normal closure. The fraction is
integral there for every $y_j$, by valuations. The generic
substitution has separable degree a power of $l$, so the composite
remains irreducible. Hilbert's irreducibility theorem over the rational
function field, in the form of \cite[Theorem~1.1 and
Corollary~1.3]{iitBSE}, applied to the minimal polynomial of a
primitive element, gives polynomial values of the $y_j$ at which it
stays irreducible, also outside the zero set of any given nonzero
polynomial in the $y_j$. The quotient field has the
prescribed completions, by the inverse branches, and the total field
gives the required torsor. In particular no full local image of the
representatives is needed.

At two further unramified places we take a generating rotation, by
Chebotarev's theorem; these supply elliptic supports. In the
calculation of Step~3 the exterior indicators prescribe the exact
discrepancy on the based center, whose action factors through the
diagram involution. A rotation by one forces every affine coordinate
of the global marking to be equal. The centralizer of the ordering in
the symmetric group consists of the identity and the half rotation,
since a permutation commuting with the rotation is a translation and
must also commute with inversion; both preserve the adjoint marking.
The torus and ambient Hasse kernels in the ordered orbital sum vanish:
on the smaller side by the common torus calculation, and on the
ambient side because the induced central extension with simply
connected derived group has dual abelian torus an extension of a
permutation torus by $R^\dagger$, whose cyclic kernel vanishes by the
exact sequence and the connected fixed points of the permutation
quotient. We now write the ordered orbital sum by torus duality. For
a rational elliptic invariant in the supports, with centralizing torus
$T$ and inverse image $T_{\rm sc}$ on the simply connected cover, the
rational classes in its stable class are indexed, at each place and
globally, by the image of $H^1(T_{\rm sc})$ in $H^1(T)$, since
$G_{\rm sc}/T_{\rm sc}\to G/T$ is an isomorphism and first cohomology
of simply connected groups vanishes, over the local fields and over the
global field (\S\ref{pi:stability-s2}). On the elliptic tori the local groups have
the duals $\widehat T^{\Gamma_w}/Z(\widehat G)^{\Gamma_w}$, as in the
calculation of orderings in Step~3. Since the two Hasse kernels vanish,
a tuple of local classes in these images comes from a global rational
class exactly when its obstruction vanishes, the global classes above
it forming a fiber of the same finite order for all tuples, by
\eqref{pi:stability-3} and torus localization
(\S\ref{pi:cyclic-pairs-s2}); and torus duality writes the obstruction
condition as an average over the characters of $\widehat T^\Gamma/Z$.
The exterior indicators of Step~3 then retain exactly the terms with
the one prescribed discrepancy on the simply connected dual cover.
Summing the rational Fourier classes therefore gives the usual torus
trace times a nonzero constant: the fixed central
lifts and the ordering multiplicity are constant, the centralizing
tori coincide and the phases multiply to one by reciprocity.

We choose the torus character regular on the splitting kernel at the
prescribed place and at the first rotation place, imposing the finite
exclusions of Step~3 on inertia. At the latter place we use $t^q=w(t)$
for the Frobenius action $w$. The order of each fixed nonzero character
modulo $q-w^*$ tends to infinity, by the inverse norm bound, so the
excluded proportion tends to zero. The compact prescriptions extend to
a finite automorphic character: their product subgroup embeds as a
closed subgroup of the profinite quotient of the torus, since a
rational point trivial elsewhere is one. On a small free ball near one
the orderings with the same Fourier coordinate have identical
splitting factor and the same deleted root factors, and all the
characters of the section are trivial there, so they add with nonzero
coefficient; different coordinates are separated by finite Fourier
inversion. Thus nonzero local pairings can be kept, also at the two
elliptic supports. The good projection retains a single ambient semisimple parameter,
by the calculation of the global cyclic kernel and the regular value
at inertia, and the smaller translates are just the two orderings with
the same transferred trace. Compatibility with the usual transfer now
puts the nonzero local transfer at the untwisted semisimple parameter. A local
self-twist conjugator must centralize the regular value of the kernel,
hence belong to the torus, contradicting the nontriviality of the odd
torus class.

\smallskip
\noindent\emph{Principal test.} For a smaller principal triple with
unitary central twist, the stable neutral character is the twisted
Steinberg character, by the Borel exponent and the uniqueness of the
bounded completion. We use an invariant metric and translate along
$y=\rho_H$, the half sum of the positive roots of the smaller smooth
group $H$. Its dual direction is regular in $D$; we move it to ambient
dominance and use the Levi subgroup $M$ fixing it. For every ordering
we move the image $y'$ to smaller dominance. The normalized Steinberg
Jacquet exponent pairs with that direction by $(\rho_H,y')$, using the
sign of the Borel Jacquet module on both sides; indeed the parabolic
exponent is the projection of $\rho_H$ to the center of the Levi
subgroup, by transitivity and the Borel exponent. The pairing is at
most $\|\rho_H\|^2$, with equality only at $y'=y$. We extract this
exponential in the half-discriminant character formula on large
integral translates. Unitary phases are separated by finite
exponential independence and their coefficients summed at the lattice
origin, so only the smaller Borel flags remain. Their orderings are
precisely those of the smaller torus in $M$, by Step~1 with
$W_{D_M}=1$, and the inversions, discriminants and restricted section
there give its actual torus transfer. Further translations in the open
face separate the full Levi exponent. The torus result just proved,
with Step~1 if necessary, makes this a nonzero character at the
untwisted composite semisimple parameter. Both conventions for the exponent give the
same ambient semisimple parameter, by the pinned longest element of the smaller
group. By compatibility with the usual Jacquet modules the initial
single semisimple parameter must therefore be this one. On all exceptional factors
of Levi type we choose the separating principal parameters constructed
in Step~8, which excludes their indicators.

\smallskip
\noindent\emph{Interior pair in odd type D.} We use the four-group of
affine actions generated by the rotation $r$ of discrepancy two and a
reflection $f$ of odd discrepancy, and $R^\dagger$ as above with this
group. The odd discrepancy on the extra generator kills the entire
center of order four under every invariant character; the same
fixed-point argument retains the odd class, and Step~8 applies. At an
auxiliary local field we take the diagram involution unramified and
the rotation ramified. On the two orthogonal blocks we use
$S_{2i-1}+1$ on each, and on the middle dual pair $S_{\ell-2i}$ and its
dual, where $S_j$ denotes the irreducible representation of dimension
$j$. We lift negation on the two trivial lines to the Clifford product
$t$ of the two unit vectors, whose square is $-1$. Frobenius acts by
$A=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$ on the
two multiplicity planes and exchanges the middle pair by the symmetric
form of the odd-dimensional principal module; its determinant is $-1$,
and its lift commutes with $t$, by the determinant on the trivial
plane. The marking has opposite signs on the two orthogonal blocks and
opposite fourth roots on the middle pair. Thus the discrepancy at $t$
is $-1$ and the other one is odd, and multiplying the Frobenius lift by
$t$ if necessary prescribes that odd value. These operations preserve
the smaller pinning: the reflection in a trivial line implements the
outer involution on an even block, and the signed antidiagonal form
implements the pinned inverse transpose on the middle block. In odd
characteristic we take residue cardinality $1\bmod4$ and send tame
inertia to $t$. In characteristic two we lift a ramified quadratic
character to a cyclic character of order four, by Artin--Schreier
vanishing, and use powers of $t$, adjusting the unramified part. The
middle pair is separated on the common kernel by a finite central twist
as before.

A self-twist conjugator then acts on the trivial plane by some
$B'\in{\rm O}_2$. Its spin discrepancy at $r$ is $\det B'$, by the
Clifford product, and the middle scalars give no discrepancy. On the
same plane $B'A(B')^{-1}=(\det B')A$, also with $-A$ in place of $A$.
Consequently, in additive coordinates, $c_r=2(c_f\bmod 2)$. Subtracting
that parity multiple of the original discrepancy and removing the
remaining even value at the reflection by a boundary contradicts the
odd class. Hence the principal test fixes the index at this auxiliary
place.

We use the two-place specialization described above, with the
original field at a place of degree one and this second field at a
sufficiently large even degree; both have full affine image. To obtain
further full copies we split both in a separable extension with an
Eisenstein condition at an unramified place of the field of
representatives; any common subextension would be both totally
ramified and unramified there. Now the simultaneous neutral comparison
of Step~8 pairs the original variable with the auxiliary principal
test, and only the identity index survives at the latter. At the
original variable we take the separating orthogonal parameter of
Step~8. Its derived choices lift on the common covers, and its central
inequalities survive pullback through the surjecting central torus, so
its nonzero component at the untwisted semisimple parameter excludes
the interior indicator in the common enlargement. Thus all indicators
vanish. We undo the linear graph by canceling its nonzero auxiliary
characters, then the central projections, the rigid lift and the
flags, as in Step~1. This proves
\eqref{iit:pointedeq} with the original marking.
\end{proof}

\begin{lemma}[The whole linear block]\label{iit:whole}
On the quasi-split isometry groups occurring as children, the positive
twisted linear character of the whole block equals the stable sum with
the Arthur involution inserted. In type D one value is taken for each
orientation, on invariant test functions. On disjoint blocks the
assertion may be used separately on each ordered restriction.
\end{lemma}

\begin{proof}
\emph{Step 1: types B, C and D.} For B, C and D this is
\eqref{pi:twisted-transfer-1}. We apply reverse lifting only to the
finitely many small invariant balls of a partition. The relative and
central characters on the whole rows are those of
Corollary~\ref{pi:twisted-ratios}. For the projective row we apply
Corollary~\ref{pi:twisted-projective}, with the measures of
\S\ref{iit:orbitals}. On split unitary components we use the trace of
the interchange, $\tr((A\otimes B){\rm swap})=\tr(AB)$.

\emph{Step 2: a quadratic field.} Let $E/K$ be the quadratic
extension; we use the positive embedding. The idea is to compare the
whole packet with a packet over a close field of characteristic zero,
where Mok's twisted identity is available, detecting the standard
restriction by its Plancherel divisor. On a copy in characteristic
zero the packet and its parametrization are those of
\cite[Theorem~2.5.1]{iitMok}, and the twisted identity is
\cite[Theorem~3.2.1(a),(b), (3.2.8) and (3.2.11)]{iitMok}, with the
one-block datum and with $s=1$ in the second identity. The insertion is
$s_\psi$, hence trivial in the bounded case.

It remains to compare the packets, so that this identity applies to a
bounded parameter. Denote by $R$ its standard semisimple restriction to
$W_E$, including the weights of the Deligne group. We work at a common
level detecting the whole finite packet over $K$, and use the pinned
quadratic descent and the comparisons of flags of
\S\ref{pi:classical-fields-s1} for the unitary group and for the
larger quasi-split unitary groups with Levi subgroup
$\operatorname{Res}_{E/K}\GL_m\times U_n$. These are comparisons of
fixed vectors, without any identification of enhanced parameters. We
copy the quadratic field with its automorphism, taking the truncation
above its breaks and those of the finite inertial quotients in the
calculation, so that the outside action and the square of an outside
lift are copied too. The transferred representation is tempered, by the
matrix coefficient test there. Let $R'$ be its standard semisimple
parameter over the copied quadratic field.

For each irreducible Weil summand of $R$ we remove its real twist and
write $A$ for the resulting unitary representation. We use the
supercuspidal test with parameter $A$ on the linear factor, varying
$|\det|_E^s$. The linear correspondence and the two opposite integrals
on fixed vectors compare as in \S\ref{pi:classical-fields-s2}, so the
two Plancherel divisors agree. On our field we use
\eqref{pi:plancherel-1}, and on the copy \cite[Theorem~2.5.1(4)]{iitCZu},
together with \cite[Theorem~2.5.3]{iitCZu} for the compatibility with
Mok's parametrization. To see the factors, decompose the standard space
upstairs into the linear block, the middle space and the conjugate dual
block. The two adjacent off-diagonal rectangles are exchanged, and they
give the induction from $W_E$ of $A\otimes R^\vee$. The extreme
rectangle has action $\operatorname{As}^{(-1)^n}(A)$ with twice the
exponent, because the negative transpose interchanges its two indices
with sign $(-1)^n$ once the opposite block is identified by the pinned
form. The two Asai terms in the opposite products agree on the two
fields, including the square of the outside lift, and we cancel them.
For the adjacent terms, induction from $E$ uses $q_E^{-s}$. In the
product of the opposite gamma factors the two end factors of each
Jordan block of the Deligne $\mathrm{SL}_2$ give exactly the divisor
obtained by multiplying the semisimple factors of
\eqref{pi:plancherel-1} along that block, since
consecutive factors cancel, and the epsilon monomials have zero divisor
on the punctured line.

In the coordinate $q_E^{-s}$ we therefore obtain an equality after
applying $2-[q_E]-[q_E^{-1}]$ to the multisets of inverse Frobenius
eigenvalues on $(A\otimes R^\vee)^{I_E}$ and on the corresponding space
for $R'$, where the brackets denote dilation. This operator is injective
on finite divisors, as one sees by looking one step beyond each
extreme. Restoring the twists and taking Frobenius invariants gives the
multiplicities of all the summands of $R$ in $R'$. They exhaust the
dimension, so $R'$ is the required copy.

For each unitary Weil type, the multiplicity at $a$ minus that at
$a+1$, for a half-integer $a\ge0$, recovers the multiplicity of the
Jordan blocks of size $2a+1$. The conjugate forms of the required signs on their
multiplicity spaces are unique up to isometry. The centralizer is a
product of general linear, symplectic and orthogonal groups, and its
component group and the image of the scalar center are the same over
the two fields. The parametrizations on the quasi-split forms thus give
equally many members, all with one-dimensional enhancements, and the
injection of packets just proved is a bijection. This identifies the
stable sum without matching any individual sign.

\emph{Step 3: test functions and standard modules.} We copy a finite
disjoint refinement of the regular boxes of
Lemma~\ref{iit:formweights}, including their absolute factors. All the
test functions and the averaging maps on fixed vectors occur at a single
sufficiently deep level. On the linear group we use the open-cell and
normalized maps of \S\ref{pi:twisted-transfer-s3}. Conjugation permutes
the blocks and preserves the additive character of the trace and the
chosen measures, and on each of the finitely many compact pieces its
action copies with the extension. This gives the bounded equality. For
a positive standard module we pair the two outside blocks by inverse
maps and keep the pinned map on the middle block. The open-cell
functional is preserved by this operation, since the opposite block
signs occur twice on equal central characters at $-1$ and the middle
sign is one. The traces in the compact picture are Laurent polynomials
in the varying unramified characters, so equality on generic unitary
twists gives equality at all exponents, ties included.

\emph{Step 4: the head.} On the mixed quasi-split group we apply
\cite[Proposition~8.4 and Theorem~11.1]{piCOk}: the first identifies
each stalk evaluation with its standard sum, and the second identifies
the distribution with the microlocal functional. Expanding that
functional on the orbit indicators gives $u(Y)$ of
\eqref{pi:marked-characters-3}, with trivial insertion. We apply Mok's
twisted identity \cite{iitMok} to the distribution and the standard identity of
Step~3 to every term; this gives \eqref{pi:classical-arthur-2}, with
conjugate duality on the linear side. The grading, the pairing up to
scalar on each factor, the orbits and the conormal indices are
unchanged on copying back. The positive extension descends through the
unique standard head, which occurs once, so the normalized map on that
head copies with the standard map. The two linear sides compare on our
fixed test function. Substituting the standard identity in equal
characteristic and the same formula for the normal indices proves the
assertion.
\end{proof}

\begin{proposition}[Quadratic, symplectic and hermitian spaces]
\label{iit:puretrace}
On the group of a quadratic, symplectic or hermitian space, the
automorphic trace without multiplier at the prescribed elliptic list
agrees with the projection of Proposition~\ref{iib:classicaltrace}. In
even orthogonal dimension one can take each orientation individually,
with the convention of Proposition~\ref{iib:orientation}.
\end{proposition}

\begin{proof}
\emph{Step 1: the local identity.} At an element $s$ we apply
Lemma~\ref{iit:column} on every connected fixed orbit in
\eqref{pi:marked-characters-3}. Over the two eigenspaces the fixed Lie
algebra is given by the product calculation. The real variation
preserves the two triples and uses the correcting characters on the
full standard lists. On exchanged components we apply the conjugate
inverse transpose also to the varying exponent. Thus
Proposition~\ref{pi:bounded-transfer} gives \eqref{pi:transfer-joint},
and Theorem~\ref{pi:arthur-sign-result1} applies to these classical
graded systems. Lemma~\ref{iit:whole} identifies each stable factor.
In type D the virtual modules for the endoscopic transfer and for the
combined twisted transfer are $1+\delta-\delta_+-\delta_-$ and
$2-\delta_+-\delta_-$, so the ratio to retain is the factor for
$\delta-1$. In type C both give $1-\delta_-$, in type B both vanish,
and in the unitary case the whole positive row has zero correction.
This accounts for precisely the factors of product one of
Lemma~\ref{iit:formweights}. Each local Kottwitz sign occurs once.
On these pure isometry groups the identity at a standard endoscopic
sign $s$ is also given directly by Lemma~\ref{iib:classicalsigns},
which uses on the quasi-split unitary group only the comparison
without enhancements in Step~2 of the proof of Lemma~\ref{iit:whole};
either argument may be used here.

\emph{Step 2: separating the characters.} These equalities hold on the
finite list of irreducible smooth representations that actually occur.
To compare two genuine actions we apply Lemma~\ref{iit:cutoff} and
then Lemma~\ref{iib:parity} on that list. On weak test functions only
the sum over an outer orbit is obtained.

\emph{Step 3: the global trace.} We use Proposition~\ref{iit:inverse},
the selection of the automorphic terms in Lemma~\ref{iit:filter} and
the sorting calculation of Lemma~\ref{iit:sorting}; with these
identities the finite summation in the proof of
Proposition~\ref{iib:classicaltrace} applies. To separate the two
orientations in type D we use Lemma~\ref{iit:lines} and the alternative
after Proposition~\ref{iib:orientation}. Reflection on the rational
quadratic space interchanges the global orientations without changing
the weak local data. At one fixed global orientation and in each given
local reflection orbit, at most one member has nonzero joint fiber, and
all the other members of that orbit are excluded by \eqref{iib:column}
and Corollary~\ref{iib:emptyrow}. Thus resolving a weak sum does not use
the individual multiplicities to be proved.
\end{proof}
\space
\subsubsection{The spinor similitude group}\label{iit:scalar}

Let $V$ be a quadratic space, $H={\rm GSpin}(V)$ its spinor similitude
group, $p:H\to{\rm SO}(V)$ the projection and $\nu$ the Clifford norm.
Thus $H$ is a z-extension of ${\rm SO}(V)$. We fix the scalar character
$\chi$, of finite order after a twist by a degree character composed
with $\nu$. On the standard representation of the dual group, of
dimension $2n$, the similitude multiplier is then $\chi$, and the
determinant is $\chi^n$ in type B and $\chi^n\delta$ in type D. The
scalar character is fixed before any trace with a normalizer is taken.

\begin{proposition}[The trace on the spinor similitude group]\label{iit:spinordinary}
Proposition~\ref{iit:puretrace} holds on the z-extension $H$ of the
special orthogonal group of a quadratic space, with the scalar
character $\chi$. Here the signs are those of the isometry group,
including the common sign, and the Arthur element $c$ is lifted to
$(c,1)$.
\end{proposition}

\begin{proof}
If $\chi$ is a square the statement reduces to the quadratic case, and
we first show when it is (Step~1). In general we compute the trace
before the identification of enhancements with an explicit equivariant
section of $p$ (Step~2). The identification then rests on three facts
about the whole linear row: it is a nonnegative combination of
characters (Steps~3--5), it is proportional to the stable character
with the right scale (Step~6), and it is compatible with the deletion
of hyperbolic planes and with the triangular change of basis
(Steps~7--8). Step~9 passes to the signs $(s,1)$.

\emph{Step 1: dual groups and square roots.} The isogeny $(p,\nu)$ has
kernel the scalar $\mu_2$, and on dual groups the map is $(g,z)\mapsto
zg$. Thus the inverse image of the centralizer of the Langlands
parameter is the centralizer in the isometry group times the scalar
torus. The weight on the common sign is the spin boundary of the given
pure quadratic torsor, by the torus calculation in
Lemma~\ref{iit:formweights}. In particular, using components only after
passing to similitudes would lose a weight.

If $\chi=\mu^2$, we remove $\mu\circ\nu$ and use the quadratic
calculation. This always suffices in characteristic two. Indeed an
idele whose square is principal is principal, since the principal
square has zero differential already in one completion, hence is the
square of a rational function. Thus squaring on the compact
degree-zero class group is an isomorphism onto a closed subgroup; we
extend the character defined on that subgroup, and then choose the
value on a generator of the degrees. The same argument for a local
group uses its compact units. In any characteristic a self-paired
summand of odd dimension gives a square root: if $R\simeq
R^\vee\otimes\chi$ has dimension $2a+1$, then $(\det
R)^2=\chi^{2a+1}$, so $(\det R)\chi^{-a}$ is a square root of $\chi$.
At a
local place of odd characteristic the only obstruction is
$\chi(-1)=-1$, by the same extension argument with kernel $\{\pm1\}$.

\emph{Step 2: the trace before enhancements.} In odd characteristic put
$d(y)=\det((1+y)/2)$ on the regular open set. The scalar part $a_0(h)$
of a Clifford element $h$ is the normalized trace of left
multiplication in the full Clifford algebra. On a hyperbolic plane,
$zef+fe$ with $ef+fe=1$ has scalar part $(z+1)/2$ and norm $z$, and
perpendicular products multiply these scalar parts. Hence
$a_0(h)^2=\nu(h)d(p(h))$, and $\varsigma(p(h))=h/a_0(h)$ is a rational
equivariant section of $p$ with norm $d(p(h))^{-1}$. Let $J_0$ be the
alternating matrix of the pinning, so that the twist is
$\vartheta(x)=J_0x^{-t}J_0^{-1}$. On the pinned linear coset put
$A=aJ_0$, $y=-AA^{-t}$ and
\[
 b(a)=\operatorname{Pf}((A-A^t)/2)/\operatorname{Pf}(J_0).
\]
Taking determinants, and then using congruence, gives
$b(a)^2=\det(a)d(y)$ and $b(x^{-1}a\vartheta(x))=\det(x)^{-1}b(a)$. On
the two projected charts we use
\[
 F_H(y)=\int f_H(z\varsigma(y))\chi(z)\,d^\times z,\qquad
 F_M(a)=\chi(b(a)) f_M(a).
\]
The two sections multiply under concatenation, with the same pinned
order in numerator and denominator, and rational sections contribute
one globally. Removing a local square root $\mu$ multiplies both test
functions by $\mu(d(y))^{-1}$. In particular at good places this gives
the spherical comparison, with the standard eigenvalues multiplied by
$\mu({\rm Fr})$, and the comparison of split translations. The scalar
integration uses the map $H(F_v)\to{\rm SO}(V)(F_v)$, which is onto by
Hilbert~90, so there is no index of square classes.

The proof of Proposition~\ref{iit:inverse} consequently applies, with
$\chi$-duality on every even linear block. The scalar Fourier integral
there imposes exactly the determinants above. The central lattice of
$H$ is removed with the fixed scalar character, while the degree
variables of the linear reversals are retained. We apply
Lemmas~\ref{iit:filter} and~\ref{iit:sorting}. This gives an equality
of the automorphic weak trace with the signed sum of the ordered
linear functionals $L_s$, for arbitrary reverse lifts.

\emph{Step 3: globalization at a nonsquare place.} We now prove, by an
auxiliary global argument, that the whole row is positive in the
bounded case. Take $k$ individually indexed self-paired centered Jordan
blocks of the prescribed symmetry; for positivity we allow repetitions,
even of identical blocks. They all have even size. We show that on the
quasi-split group the whole row on invariant test functions is a
nonnegative combination of the irreducible characters at the indicated
semisimple parameter, independently of the regular lifts.

Over $k_0(x)$, with the given completion at zero, we extend the
character on units by its inverse on constant units at a second large
place $w$, using a tame extension there, and prescribe its value on a
generator of the degrees. These are the only two nonsquare places. At
a third large place $u$ we use a square root of the unramified
character. We globalize each Jordan block separately, by the paired
linear trace. For size $2r$ at $u$ we induce from the unramified
extension of degree $2r$ a tame character of residue order $q_u^r+1$,
with value $1$ or $-1$ on a uniformizer for symmetric or alternating
pairing, respectively. The eigenlines $r$ steps apart are opposite,
and the pairing has the indicated symmetry, by applying the return
twice. We take disjoint inertial orbits even for two copies of the
same block at zero, so the global Jordan blocks are distinct even when
the prescribed local ones coincide. At $w$ we take disjoint principal
pairs $\lambda,\chi_w/\lambda$ on the tame units, which is possible
since the involution has no fixed point.

We first construct the three local test functions. We shall use the
linear cellular calculation of Step~6 below, through its evaluation of
the twisted linear norm; that calculation uses no globalization and no
positivity. In particular, for a single discrete segment it gives
squared elliptic norm two and a compact Euler test whose weighted
elliptic orbital integral is the conjugate character, with centralizer
of mass one. The trace of this test on every other tempered twisted
irreducible representation is zero: a centered segment is the only
tempered multisegment with its cuspidal support, by taking successive
differences of the multiplicities of the weights, so the Bernstein
center already separates the others.

We also use the detection of a nonzero twisted linear trace on the
regular open set. On the bounded charts this follows from the cutoff
proof in Step~6. For an arbitrary element $x=g\vartheta$ we use the
slopes of $x^2$. The slope parabolic subgroup, its Levi subgroup and
the opposite parabolic subgroup are rational and preserved by $x$,
since $x$ preserves the valuation cocharacter. In a basis ordered by
slopes the Levi component pairs the opposite slopes by the inverse
transpose, and its action on the reduced building of the Levi subgroup
is bounded. The cutoff proof applies to this product of linear groups:
the automorphism permutes the paired blocks and preserves both
triangular groups and the dominant cone, and the same orbit
determinants give the submersion on the triangular group. The
invariant polynomial restricts nontrivially, since a generic diagonal
entry on the component has regular return. We use the contraction
chart of Lemma~\ref{iit:cutoff} with $\operatorname{Ad}(x)$ in the two
radical directions and all averaging groups in the kernel of the
determinant character; contraction holds after squaring, which
suffices for the invertibility of the two differences and for
nilpotence on the Jacquet kernel. The local distribution is therefore
Haar measure in the small conjugating variables times the unnormalized
twisted Jacquet distribution on the Levi chart. Vanishing on the
regular part would thus imply vanishing on every chart, which is
impossible: take a common deep pinned corner and realize the inverse
intertwiner on its nonzero fixed space by the matrix algebra of that
corner.

\smallskip
\noindent\emph{First construction: a single pair of supercuspidal
representations.} Let $\rho$ be a self-paired unitary supercuspidal
representation of even size $a$, and let $T_\rho$ be a unitary
involution realizing its duality, with character $\chi_0$. Put
$\xi=\chi_0\circ\det$, and for a unit vector $h$ take
\[
  f(g\vartheta)={\bf1}_{0\le v(\det g)<2a}
              \overline{\langle\rho(g)T_\rho h,h\rangle}.
\]
This test function is compact, by compactness of the coefficient
modulo the center, and every integral over a two-sided translate of a
proper radical vanishes, by supercuspidality, since the determinant is
constant there. Among the twisted fixed representations the possible
central characters have square $\chi_0^a$. We average scalar
translates with the projector onto $\omega_\rho$ on this finite set,
using $K^\times/K^{\times2}$, which is finite since the residue
characteristic is odd. In that sector integration over scalar
translates gives two periods of the scalar valuation, so Schur
orthogonality isolates $\rho$ among the unitary supercuspidal
representations.

The weighted orbital integral on a regular elliptic orbit is a positive
constant times the conjugate twisted character of $\rho$. Indeed,
conjugation by $x$ changes the valuation of the determinant by
$-2v(\det x)$, so the window selects one representative modulo the
lattice of central uniformizers, and the weight $\xi(x)^{-1}$ cancels
the change of frame in the conjugated coefficient. Averaging the
resulting operator of rank one modulo this lattice gives the
reciprocal of the formal degree times the identity, by Schur
orthogonality. This calculation can first be paired with compact test
functions on a small regular elliptic chart: there the conjugators
have compact range modulo the compact stabilizer, by the submersion
and the bounded spectral projectors of the square, as in Step~6. Thus
one can take the trace of the integrated operator of finite rank
before shrinking the chart. The scalar projection leaves this formula
unchanged, by the central character, and some such integral is
nonzero, by the elliptic norm.

We globalize just this pair, using the given local field at zero and
at infinity on a rational curve, with the dual prescription at
infinity. We may first twist $\rho$ by an unramified unitary character,
of finite order if the multiplier is finite, so that the resulting
multiplier is one on the uniformizer, taking a square root of the
inverse of its value at the uniformizer; the twisted representation is
again unitary. The new multiplier has finite order in either case,
since it is trivial on the uniformizer and smooth on the compact units.
The desired
conclusion in projected coordinates is unchanged: a twist by $\mu$
changes the multiplier by $\mu^2$ and the projected character by
$\mu(\det g/b(g)^2)=\mu(d(y))^{-1}$, which is constant on the rational
classes of a fixed invariant. We put inverse unit characters at the
two points and the values one at their uniformizers. These extend on
the rational curve, since the units agree on constants in the product
and the relation between the two divisors of degree one is generated
by the coordinate, with unit parts one in these two coordinates;
equivalently, one prescribes the value one at zero on the generator of
the degrees and extends from the units modulo constants. All the
remaining places are unramified for this character.

At the two places we take the test function above and its conjugate,
at the same elliptic invariant, where one integral is nonzero. For
each of its field factors separately we approximate the half
polynomial in $Y+Y^{-1}$ by a rational monic polynomial at both
places; the reciprocal polynomial stays irreducible, by local
separability and Krasner's lemma. We take a rational trace coefficient
with prescribed ratio to its conjugate, by Hilbert~90, and prescribe
the reference classes at both places by weak approximation in the half
fields. We use small test functions about this rational representative
at the other exceptional places, and units elsewhere. At a good unit
the maximal \'etale order and unimodularity give only the reference
norm class. Only finitely many rational invariant polynomials meet
these compact supports, by the bounded poles of their coefficients,
and shrinking one more good test function isolates the chosen
polynomial without changing the two prescriptions.

We apply the twisted linear trace formula in the convention of Step~2.
There is no proper geometric term, since an invariant subspace of this
regular elliptic return is a sum of nondegenerate field factors. For
each global field factor the cyclic relative Brauer sequence imposes
the equality of the two remaining local signs and gives each allowed
tuple exactly once. The Pfaffian coordinate has product one at a
rational element, and the two local evaluations in those coordinates
are conjugate, with a common nonzero factor at the other places. The
orbit sum is thus a nonzero constant times the sum of the squared
absolute values of the orbital integrals just computed. On the
spectral side the supercuspidal test kills every proper induced
operator, also on the varying family and on its subquotients; this
excludes the proper spectral terms and all residual terms with longer
Jordan blocks. Hence a twisted fixed cuspidal datum occurs, with the
prescribed local supercuspidal representation, by the central
projection. The global irreducible Weil system has the indicated
symmetry, because its local restriction is irreducible with that
symmetry. Only the twisted linear trace formula and the split linear
theorem enter this construction.

\smallskip
\noindent\emph{The norm character of a single discrete segment.} Let
the segment be $\operatorname{St}(\rho,d)$ at our place, and give the
cuspidal system just obtained the Arthur length $d$. It is a single
Jordan block of the resulting symmetry. We use Step~2 on the
quasi-split space of this symmetry, taking the signed discriminant of
the block in type D. A proper partition cannot meet an irreducible
full block, and the two complementary whole terms agree on the
quasi-split form, so the product of the whole linear functionals
factors through the whole transfer. Here the local test functions can
be arbitrary on the regular linear open set: the whole stable values
are realized on the quasi-split space, by
Lemma~\ref{iit:formweights}. Values away from the prescribed
discriminant in type D transfer to zero there, and adding such a test
function changes only the discarded terms of
Proposition~\ref{iit:inverse} containing a nonempty block of the
opposite symmetry. At every other exceptional place we take a regular
linear test function with nonzero twisted trace, by the detection
argument above. Contraction shows that the local trace of the
transpose $\operatorname{Speh}(\rho,d)$ factors through the same whole
transfer. This argument uses only the identity of Step~2 before
enhancements.

It remains to pass from this transpose to the required segment. Let
$E$ be the set of the $d-1$ adjacent edges of the descending cuspidal
segment. For $F\subset E$ join precisely these edges, take the
induction $I_F$ of the resulting discrete subsegments in order, and
let $L_F$ be its irreducible quotient. Then
\[
                     [I_F]=\sum_{F'\supset F}[L_{F'}].
\]
Indeed each $I_F$ embeds in the full descending induction. Its ordered
cuspidal Jacquet terms are exactly the permutations respecting the
adjacent agreements in $F$, each occurring once, by the geometric
lemma, and every irreducible constituent is detected there. There are
$2^{|E|}$ possible multisegments with this support, all occurring as
the indicated heads. Orders belonging to the same constituent have the
same adjacent agreements, as one sees by testing each singleton $F$,
and every pattern of agreements occurs, by extending the resulting
ordering on a path. Thus each pattern belongs to one irreducible
constituent and each constituent to one pattern. The head $L_F$ has a
pattern containing $F$, so this bijection of a finite partially ordered
set is the identity.

The involution reverses the path, and only invariant $F'$ contribute
to a twisted character. At an invariant $F$ we choose the extension
pairing opposite subsegments inversely and acting on the middle one by
an involution. If $F\ne E$, the induction has a proper paired flag,
and its twisted character is zero on the elliptic open set, since such
a flag would give an invariant totally isotropic space. Each surviving
entry of the triangular matrix is $\pm1$, by multiplicity one, and
modulo two the matrix is the incidence matrix of the Boolean lattice of
orbits of edges. Its inverse has entry one on every comparable pair
modulo two, by Boolean inversion. Hence
$L_\varnothing=\operatorname{Speh}(\rho,d)$ has elliptic character an
odd integral multiple of that of $I_E=\operatorname{St}(\rho,d)$, up to
the sign of the extension. The two discriminants agree. The projected
character of the segment therefore has the whole norm character on
elliptic orbits: it is constant for alternating symmetry and, for
symmetric symmetry, proportional to the product of all the field
signs, with zero off its discriminant. Write $\Theta$ for the twisted
character in the linear coordinates. By the definition of $F_M$ its
projected density is $\Theta(a\vartheta)/\chi(b(a))$, and the projected
orbital integral of the Euler test is
\[
 \chi(b(a))\,\overline{\Theta(a\vartheta)}
       =\overline{\Theta(a\vartheta)/\chi(b(a))}.
\]
Indeed the covariance of $b$ gives exactly the orbital weight of
Step~6, and $|\chi(b(a))|=1$, since $\chi$ is unitary with the chosen
normalization of the degrees. (The Pfaffian ratio itself has no
constraint on its absolute value, even on elliptic orbits: for
$a\mapsto\varpi a$ the return $-AA^{-t}$ is unchanged, whereas
$b(\varpi a)=\varpi^nb(a)$.) The norm characters are real, so this
leaves the same norm character on each elliptic fiber, and some such
value is nonzero, by the elliptic norm calculation.

\smallskip
\noindent\emph{The simultaneous prescriptions.} We return to the curve
and the character, with the places $0$, $u$ and $w$ chosen above. We
use the Euler test of the segment at zero and the cut supercuspidal
test with central projection at $u$, at elliptic invariants where the
two vectors of orbital integrals are nonzero; they have the same kind
of norm character. At $w$ we take the Iwahori projector for the
distinct tame diagonal characters in the order of the chosen half
followed by its reversed twisted dual. It forces this multiset in the
cuspidal support. Indeed on the pro-unipotent Iwahori invariants the
Jacquet map is injective: a vector killed by the map is killed by a
sufficiently expanded radical average, hence by a power of the
projected contracting translation, and that translation is invertible,
by the elementary relations for the affine simple double cosets, whose
constant terms are the residue order times invertible torus operators,
and the additivity of length. The diagonal weight therefore occurs in
the Borel Jacquet module. Distinct unit characters rule out longer
tempered segments.

This projector has a nonzero integral at some split regular invariant.
To see this, take a unitary Borel induction with precisely those
paired characters. The weight line has dimension one, by the finite
Bruhat decomposition and distinctness; it is preserved by the twisted
operation, and its trace is nonzero. We remove a shrinking singular
neighborhood by the bounded cutoff proved in Step~6. The Borel flag
formula supports the remaining character on the fully split returns,
so at least one such orbital integral is nonzero. There is only one
coefficient class there.

Now we approximate the three half polynomials by a \emph{single}
rational half polynomial, imposing the irreducibility of its
reciprocal polynomial at a fresh place; a generator of the norm-one
group in the unramified extension of degree $2r$ has order $q^r+1$ and
full orbit of length $2r$, which gives this additional condition. We
choose the other test functions and isolate the rational polynomial as
in the construction for a single pair. There is just one global
product constraint on the local field signs, and the product of the
two nonzero projected vectors is constant on its solutions, for the
empty as well as for the full selection. Thus the trace is nonzero. At
$u$ only cuspidal terms survive, and linear purity makes their local
members tempered. The Euler test at zero now selects the prescribed
segment, and the local supercuspidal representation at $u$ fixes the
global symmetry. We repeat this for each index, with the same
character and the disjoint inertia orbits already chosen. This proves
the asserted globalization, repeated local segments included.

\emph{Step 4: separate expansions.} We show by repetition that each
$L_s$ descends separately to the finite space of weak traces. Let $P$
contain all exceptional places, including those of the scalar
character and of the arithmetic systems. At every place $v\in P$ other
than the given place choose a finite separable extension $E_v$ of
degree $d_v$ that splits the form and the finite inertia data and kills
the scalar character by the norm. Such an extension exists, by the
finiteness of inertia on the Weil semisimplifications and by
reciprocity; the Deligne operators may remain. Let $r$ be divisible by
$2$ and by every $2d_v$. For each $m=ra$, $a\ge1$, prescribe $m$ split
copies at the given place and $m/d_v$ copies of $E_v$ at each other
place $v\in P$. We realize these products by one polynomial of degree
$m$: we approximate at the places of $P$ products of distinct separable
minimal polynomials of primitive elements, and impose the Eisenstein
condition at one new unramified place. Every finite subextension of
the field of the joint image is unramified at that place, whereas each
subfield of the new field is totally ramified there. Their
intersection is trivial, so restriction preserves the joint image and
the global sign group.

The blocks of Step~3 have Arthur length one. At each repeated auxiliary
datum we take the quasi-split bounded member with trivial enhancement,
after removal of the square scalar; it exists by
Theorem~\ref{pi:bounded-translation}. In the weak convention we take
its reflection orbit. By Lemma~\ref{iit:cutoff} we choose a regular
test function with value one on this member and zero on every other
member of the finite list, taking the common value one on the chosen
orbit in type D. We use identical test functions and pinned
normalizations on the copies. By the square case each sign term
evaluates to a sign on this row, using one representative in the weak
convention. There is an even number of copies of each datum, so their
product is one for every $s$. A nonzero trace on one member alone
would not force the other traces to vanish, which is why the test
functions are prescribed on the whole finite list.

No correction occurs at a new branch point. Indeed, change the
differential by $b$ on a row of even size $j$ and central character
$\omega$. The diagonal with exponents $j-1,\ldots,0$ gives the change
of Whittaker normalization $\chi(b)^{j(j-1)/2}\omega(b)^{1-j}
=(\omega\chi^{-j/2})(b)$, since the latter character is quadratic.
Their product is one in type B and $\delta(b)$ in type D, where it is
canceled by the change of the factor for $\delta-1$. The crossing
systems $\tau_i\otimes\tau_j\otimes\chi^{-1}$ are self-dual with
determinant one, by evenness of both dimensions. Their root numbers
are signs, unchanged by the conductor, and all exceptional
contributions occur an even number of times. Thus if a test function
at the first place kills all permitted weak members, the trace of
Step~2 gives
\[
                  \sum_s L_s(f)^{ra}=0\qquad(a\ge1).
\]
The permitted list is finite, by the semisimple parameter and
\eqref{iia:local}. We keep the same local lifts on all copies of the
given place, for every $a$. The equality also applies to the zero test
function with lifts given by the differences of two allowed lifts of
the same test function, since all the regular matching conditions are
linear. For a test function $f$ annihilating the weak list, put
$z_s=L_s(f)^r$. The equalities $\sum_s z_s^a=0$ for all $a\ge1$ force
every $z_s$ to vanish. Indeed, if there are $h$ distinct nonzero
values among the $z_s$, the first $h$ of these equations give an
invertible Vandermonde matrix times the vector of their nonzero
multiplicities, each multiplied by the value; thus $h=0$. Each $L_s$ is
therefore independent of the lifts and kills the common kernel, and
Lemma~\ref{iit:cutoff} gives the separate expansions
$L_s=\sum_\pi l_{s,\pi}\Theta_\pi$ in the permitted characters.

\emph{Step 5: positivity.} Now we return to the original three places.
On the split principal pairs at $w$ we take the member with all signs
one: the exchange of each pair contracts the two outer factors to the
linear character and leaves the empty middle scalar. At the square
place $u$ each sign character trivial on the common minus sign occurs,
by the discrete bounded correspondence; we select any one, $\eta_u$,
on the finite list. On the remaining square places we select a fixed
nonzero row, with product of characters $\eta_0$. Since the global
Arthur lengths are one, $c=1$. The automorphic trace divided by the
number of global orientations gives
\[
             |A|^{-1}\sum_{s\in A}
                   (\epsilon\eta_0\eta_u)(s)\,l_{s,\pi}
                            \ \ge 0,
            \qquad A=\{\pm1\}^k.
\]
Complementary terms agree on the quasi-split form. Varying $\eta_u$
and adding the Fourier coefficients gives $l_{1,\pi}\in\Z_{\ge0}$.
Indeed the weak trace before division counts automorphic copies, and
in type D reflection interchanges the two Langlands parameters, so the
division by two still counts an integral multiplicity. This proof of
positivity uses only the trace on quadratic spaces before the
identification of enhancements, and comparisons at the square places
made independently of it.

\emph{Step 6: the line and its scale.} For the next calculation we take
the $k$ centered Jordan blocks distinct, still allowing repeated Weil
types at different lengths. The whole row is tempered. Indeed we
contract the outside linear entries of a flag with independently large
gaps, keeping the regular residual entries fixed. A paired flag on the
twisted side has return $Y=g_1\vartheta(g_2)$ on its first space; we
place the powers in $g_1$, keeping $g_2$ fixed. The character factors
obtained from the scalar, splitting and Pfaffian corrections have
modulus one. In the normalized Jacquet
trace of the linear tempered induction, every proper nonempty initial
cut of a centered segment has positive sum of exponents, and a whole
segment has sum zero, so the contracting values stay bounded. A
frequency of modulus greater than one on any ray of gaps is excluded
by Vandermonde inversion on consecutive translates. We vary the
remaining gaps and the regular entries of the Levi subgroup to
separate all frequencies and characters; positivity prevents the
cancellation of a Jacquet constituent. The usual criterion for
temperedness on Jacquet exponents applies. The centered differences
now give the discrete list, with $2^{k-1}$ members per orientation. A
self-paired Weil type of odd dimension is impossible, so the two proper
semisimple parameters in type D are distinct.

We now describe the two elliptic pairings used to measure this line.
On $H$ we work modulo the scalars, with central character $\chi$. On
$M=\GL_{2n}$ we retain the full determinant direction and write
$\xi=\chi\circ\det$. An intertwiner $T$ for the twist satisfies
$\Pi(g)T=\xi(g)T\Pi(\vartheta g)$, so the character at $z=g\vartheta$
transforms under $z\mapsto x^{-1}zx$ by $\xi(x)^{-1}$. On $H$ we set
$\vartheta=1$ and $\xi=1$ in this convention. The product of a
character and the conjugate of another with the same covariance is
invariant, and we use disintegration by conjugacy, with probability
measure on the compact elliptic centralizers, modulo the scalars on
$H$.

\smallskip
\noindent\emph{The elliptic trace.} We first justify the elliptic trace
calculation for this component. We use the system of levels of the
proof of Proposition~\ref{pi:elliptic-tests-prop1}, at a common depth
on which the determinant character is trivial. On $H$ the reduced
building suffices. On $M$ we take its product with the line with
integral vertices, on which $g$ translates by $v(\det g)$ and
$\vartheta$ acts by negation; the system of levels is pulled back from
the reduced factor. Its cellular chains of finite support resolve
$\Pi$, by the union of the finite convex resolutions and the augmented
chains of the line, and they are projective, by compact induction from
compact stabilizers, or by averaging modulo the scalars in the category
with fixed central character. For a representative $\Delta$ of an
orbit of cells let $K_\Delta$ and $C_\Delta$ be its stabilizers in the
group and on the component, and $W_\Delta$ its coefficient space,
including the orientation. We use the test function
\[
 e_\Pi(z)=\sum_\Delta
 \frac{(-1)^{\dim\Delta}{\bf1}_{C_\Delta}(z)}
 {\operatorname{vol}(K_\Delta)}
 \overline{\tr(\Pi(z)\mid W_\Delta)} .
\]
On $H$ all volumes and integrals here are taken modulo the scalars,
using the indicated covariance for sections. There are finitely many
orbits. In compact adjunction a fixed orbit contributes the trace on
$\Hom_{K_\Delta}(W_\Delta,\Pi')$ of postcomposition by $\Pi'(z_\Delta)$
and precomposition by $\Pi(z_\Delta)^{-1}$, for $z_\Delta\in C_\Delta$;
the two twists cancel, and averaging over $K_\Delta$ gives precisely
this summand of the test function paired with $\Pi'$. Moving orbits
contribute zero. Thus the trace against the test function is the
alternating trace of the intertwiner on smooth Ext.

\smallskip
\noindent\emph{Regular orbits.} Next we pass to regular orbits. On the
linear component we require $z^2$ to have distinct eigenvalues away
from $1$ and $-1$. Its stabilizer is a product of norm-one tori, on
which $\xi=1$. The regular rational orbits are closed in each fiber,
and their orbit maps modulo stabilizers are homeomorphisms onto them,
by the submersion and the finite open norm classes; hence there are
only finitely many fixed cells modulo the centralizer. If one cell is
fixed, the action is bounded, and the alternating trace on
sufficiently large invariant finite convex cutoffs is then the regular
character at $z$. Indeed, perturb the toral entry in a splitting
frame. In frames carrying any fixed face to a representative, the
spectral projectors of the square are uniformly bounded, by
interpolation with the separated eigenvalues on this chart, also with
the perturbation as starting point. Thus a single sufficiently small
perturbation preserves every fixed face and its trace, in both
directions. On $H$ we use the same argument on the regular projected
matrix, fixing a local scalar section. We choose root balls intersected
over the bounded orbit of their center, and on the line intervals
symmetric about the fixed point; they are invariant under a common
small compact open subgroup, and small conjugations there preserve the
sums. Averaging over a neighborhood of the submersion now gives the
assertion, by the finite rank of the averaged operator and the finite
convex resolution.

Unfolding the orbital integral with the weight $\xi(x)^{-1}$ cancels
the stabilizer volumes and the change of frame in the conjugated
trace; in the elliptic case this gives the conjugate character.
Otherwise take a translation lattice $\Lambda$ of positive rank $d$ in
the split part of the centralizer modulo the prescribed scalars, with
compact quotient. Unfolding modulo $\Lambda$ gives the finite sum over
the fixed cells modulo $\Lambda$, equal to the orbital integral times
the volume of the quotient. Each such orbit contributes
$C_0R^d+o(R^d)$ copies in the cutoffs of radius $R$, with the same
$C_0>0$: in an apartment for the split torus the gauge of the root
balls is a norm on the translation space, and each change of base
point or of the representative cell changes the gauge by a bounded
amount. On the linear component the centralizer translates the extra
line by zero. Dividing the eventual trace by $C_0R^d$ proves the
vanishing.

\smallskip
\noindent\emph{The omitted locus.} No distribution on the omitted
locus has to be added in this calculation. For $H$ we use
Lemma~\ref{pi:compact-cutoff} on finitely many scalar sections. On the
linear component we use the same proof, with the invariant polynomial
cutting out the exceptional returns; the changes in that estimate are
as follows. The truncated test function has level $O(1+h)$ at
discriminant depth $h$, so the same finite convex resolution, of radius
$O(1+h)$, computes its trace, including the reflection of the line. In
counting faces in Cartan position $t$ one bounds both $g$ and
$t^{-1}g\vartheta(t)$ in fixed compact sets. After subdivision into
cosets of a fixed pinned congruence subgroup $K_0$, the nonempty
intersections are translates of $K_0\cap\vartheta(t)K_0\vartheta(t)^{-1}$,
whose volume is that for $t$ and cancels the number of angular
positions up to a fixed factor. There are polynomially many translation
positions, including on the line. For dominant $t$ these intersections
contain, after translation, a common compact open subgroup of the
opposite triangular group $B$. The invariant polynomial is nonzero on
every $g\vartheta B$: vanishing would imply vanishing on $BgB\vartheta$,
hence on $B\vartheta$ by Bruhat closure, whose conjugates are dense, by
the invertible root blocks at a generic diagonal entry. In triangular
coordinates the degrees are bounded, and at least one coefficient is
bounded away from zero uniformly over the compact translating set, by
compactness. The polynomial sublevel estimate of the same lemma on
these triangular cosets therefore saves $O(q^{-\epsilon h})$
uniformly. This proves the cutoff assertion, since all coefficient
traces are bounded, by unitarity and the finiteness of the list of
face types. Consequently the alternating traces just computed are the
elliptic pairings, obtained first with the discriminant cutoff and then
in the limit. For a self-pairing this also proves convergence, by
positivity, and for mixed pairings by Cauchy--Schwarz.

\smallskip
\noindent\emph{Orthonormality and the linear norm.} On $H$ the
discrete series representations with this scalar character are
orthonormal. Indeed \eqref{pi:tempered-column-2} on the discrete
parameter has only the split central tangent line, which is removed by
\eqref{pi:central-period-3}, and fixing the compact scalar units is an
exact isotypic projection. For different infinitesimal characters the
Ext groups vanish, by the center, and for the discrete tempered
parameters at one infinitesimal character the centered completion is
unique. This proves the assertion also for the two proper
orientations.

On $M$ the $k$ distinct centered segments give $k$ infinitesimal
unramified twists, and their exterior algebra is the self-Ext algebra,
by \eqref{pi:tempered-column-2}. The action on its generators can be
identified as follows. In parabolic adjunction we project the geometric
lemma to the cuspidal support of the ordered discrete tensor product on
its Levi subgroup. In the first target block every nonempty proper
initial piece of a centered segment has positive sum of exponents,
whereas the required sum is zero, so only whole segments can enter, and
the uniqueness of the centered decomposition forces the prescribed
segment alone. Removing it and repeating leaves only the counit term.
The same proof applies to the opposite ordering and over the dual
numbers, since different supports are already separated on the
residue field. Thus the independent first-order twists of these
discrete factors give the individual generators, by adjunction and
\eqref{pi:central-period-3} on each factor. Reversal and
$\chi$-duality negate each such twist after the order has been
restored, since each segment is individually self-paired. The
reordering maps at unitary parameters are invertible, also to first
order, by the regular normalized intertwining operators of induction,
or by the counit just computed on the infinitesimal inductions, and a
scalar on the special fiber cancels on self-extensions. The resulting
alternating trace is $\sum_j(-1)^j(-1)^j\binom{k}{j}=2^k$.

\smallskip
\noindent\emph{The stable line and its scale.} Finally, the whole row on
the quadratic chart is constant on the rational classes in the
coordinates of $\varsigma$. On an elliptic invariant with $N_f$ fields
the classes in one orientation form a coset of the subgroup of even
parity of the field signs. Each proper selection has a nonempty proper
subset of the fields on any contributing component, and its character
sums to zero there. Therefore the row is orthogonal to the columns of
Lemma~\ref{iit:column} indexed by the elements of
$\{\pm1\}^k/\langle(-1,\ldots,-1)\rangle$ other than the identity. In
type D we take reflection averages. The finite character table and the
discrete orthogonality above leave just the stable line. In the
normalized invariant measure of \eqref{iit:jac} the linear side counts
$2^{N_f}$ classes, and the quadratic side counts $2^{N_f-1}$ in type B
and $2^{N_f}$, both orientations included, in type D; each orientation
in the latter average has coefficient $1/2$ before squaring. The
squared norms are consequently $2^{k-1}$ and $2^{k-2}$, respectively,
precisely the norms of the stable characters with these conventions.
Positivity fixes the scalar to be $+1$.

\emph{Step 7: deletion and standard modules.} We remove hyperbolic
pairs successively, including two identical good copies. On the
induction from three blocks the pinned operation flips the outside
factors, acts on the middle one by its given operation, and multiplies
a section at $g$ by $\chi(\det g)$. On the paired flag the outer
factors contract to $\chi(\det g_2)\Theta_\Lambda(Y)$, for the deleted
linear half $\Lambda$. The ratio of Pfaffians is $\det
g_2\,\det(1+Y)2^{-\dim Y}$, by the off-diagonal Pfaffian formula. The
first determinant cancels the scalar of the contraction, and the rest
is the change to the exterior section of the Levi subgroup. The two
opposite moving determinants cancel the tangent determinant and the
modulus. Thus one obtains the normalized induction of $\Lambda$ and of
the residual row, also for the stable sum, by branching. With zero
remainder we take the prescribed scalar, averaging the two Siegel
flags in type D.

For a residual nonsplit plane the rule for tori can be obtained by
adjoining a dual pair of copies of its two-dimensional induced
character. In dimension six the two contracting flags give twice the
linear character times the unknown row of the plane. Jacquet
restriction at an entry with nonzero linear character therefore makes
this row a finite Fourier sum on the quadratic field with scalar
$\chi$. No symmetric character occurs, since it would kill $-1$ by
Hilbert~90. In weak pairs the squared norm of the coefficients is one,
by the torus measure calculation above. Induction of each pair is
multiplicity-free, by the relative normalizer of order two and
unitarity, and different pairs have disjoint support. Positivity of
the six-dimensional row forces nonnegative integral coefficients, so
exactly one pair occurs. The semisimple parameter leaves precisely the
prescribed induced character on deleting the two outer copies. This
proves the bounded identity for the whole row, the plane included.

\emph{Step 8: the triangular change of basis.} The signed triangular
change \eqref{pi:classical-arthur-2} applies also with $\chi$-duality.
First we copy the finite \emph{linear} list, including the character
on determinants, to a sufficiently close field of characteristic zero,
as in \S\ref{pi:twisted-transfer-s3}. We take the space of vectors
fixed by a compact open subgroup inside the kernel of the determinant
character, with the averaging and open-cell maps. On a given test
function there are only finitely many valuations, and the character on
units factors through the copied quotient. Thus the same operation on
this space of fixed vectors copies, with the same normalized map and
its head.

It remains to justify the assertion about the signed transition
matrix; the calculation takes place on the linear group. For each
actual supercuspidal entry write $\rho|\det|^x$ with $\rho$ unitary.
The data to retain are the equality classes of the $\rho$, the real
numbers $x$ and the permutation $\rho\mapsto\chi\rho^\vee$ of the
unitary classes. We claim that these data determine the transition
from the invariant standard modules with their Whittaker extensions to
the invariant irreducible representations with the extensions from
their heads. This requires control of the integral intertwining
operators even where the specialized induction is reducible.

We complete the Bernstein block at this multiset. For each ordering
$o$ take the universal parabolic induction $P_o$ through that
ordering, with independent formal unramified exponents $x_i+z_i$, and
write $B_o=\mathbb C[[z_1,\ldots,z_N]]$ in the ordered coordinates. The
sum of these families is a projective generator of the completion.
Indeed, the universal cuspidal family on the unramified torus induces
a Bernstein generator, and the finite unramified self-twists act by
free translations there, so its completion splits into the indicated
formal discs, with isomorphic copies for the different lifts of each
point of the torus; see \cite[p.~3, Propositions~2.2 and~4.2, and
Theorem~5.4]{iitSol} for the generator, the self-twists and the
rational operators used here.

By adjunction and the geometric lemma, $\Hom(P_o,P_{o'})$ is free over
$B_{o'}$, with one successive quotient of rank one for each bijection of
matching actual entries. Indeed only whole cuspidal blocks can pass
through the Jacquet functor, Hom out of the universal cuspidal family
is exact, and on the chosen discs the cuspidal isomorphisms form one
free line on the matching graph, by the preceding \'etale description.
This finite filtration splits as a module over the target ring;
equivalently, one completes the finite Hom modules of the Bernstein
generators by flat base change. The Whittaker coinvariants give a free
line over each $B_o$, by the open cell, since the inducing characters
are trivial on the radical, and they commute with specialization, by
exactness. On fractions the operators on the lines have the form
\[
                        \sum_w f_w w,\qquad
                    f_w\in\operatorname{Frac}(B_{o'}),
\]
where $w$ identifies the ordered variables on a matching graph. Each
summand occurs generically, by irreducibility and the rational
intertwiner, and the field maps are linearly independent on functions,
so the realization is faithful, by freeness.

We determine the Hom lattice at every prime of height one.

\begin{enumerate}[(i)]
\item Different matching graphs are separated by the action of the
source coordinates, unless two identical entries have equal
increments: a unit difference of coordinate values separates the
corresponding graph ideals. On a separated graph the coefficient is
integral, by applying the operator to $1$. Interchanges of unrelated
entries are invertible at the generic point of the divisor, which
gives every integral coefficient. Distinct unitary phases on the same
inertial line cause no exceptional divisor through the given point.
\item A reducibility wall occurs when the unitary entries agree, the
exponents differ by one and the two increments coincide. We move the
pair involved next to each other by the preceding invertible
interchanges. For the two adjacent entries the opposite standard
intertwining integrals are regular at that wall and have nonzero
specializations, as one sees on compact open-cell sections. Their
composite has a simple zero, by the linear Plancherel formula in rank
one: the trivial unramified constituent of $\rho\otimes\rho^\vee$
occurs once, and the other self-twists have different phases. The two
images are the two distinct irreducible constituents, by the segment
theorem; the generic segment is the submodule in decreasing order and
the quotient in increasing order. Hence the arrow from decreasing to
increasing order has Whittaker coefficient divisible by $z_i-z_j$, the
reverse arrow has unit coefficient, and the zero is simple, by the
composite. The former arrow is not divisible by the equation of the
wall as a map, since its specialization is nonzero. This proves both
the necessity and the sufficiency of this one extra zero on each graph
with that crossing, and induction in stages preserves the calculation.
\item At a coincidence of identical entries the graphs collide in pairs
differing by their transposition $w_0$. On such a pair, after an
invertible identification of the orderings, an operator $f+gw_0$ must
have $f+g$ and $(z_i-z_j)g$ regular, by application to $1$ and $z_i$.
Conversely, the interchange normalized to have coefficient one on the
Whittaker line is an isomorphism at this wall: its simple pole before
normalization has invertible leading term, by the formula in rank one,
and on the residue field of the generic point of this divisor the
normalized interchange is the identity. Indeed, the equal adjacent
cuspidal entries induce irreducibly there and the other increments are
generic; the two orderings are identified in the compact picture modulo
$z_i-z_j$, and the scalar is one by the Whittaker normalization. Write
$R$ for the normalized semilinear interchange in the compact picture.
On each compact open fixed space the family is finite free over the
ordered power series ring, since the inducing unramified characters are
trivial on the compact subgroup and the inducing representation is
admissible, and the same holds after localization at $(z_i-z_j)$.
Consequently $R-1$ takes this lattice into $(z_i-z_j)$ times the
lattice. Division by $z_i-z_j$ is unique and compatible with the
inclusions of fixed spaces, so it defines a genuine intertwining map.
On the Whittaker line its operator is $(w_0-1)/(z_i-z_j)$. Every
allowed operator $f+gw_0$ equals
\[
 (f+g)+\bigl((z_i-z_j)g\bigr)\,\frac{w_0-1}{z_i-z_j},
\]
with the two coefficients integral at this prime. This proves
sufficiency as well as necessity.
\end{enumerate}

The free Hom lattice over the normal domain $B_{o'}$ is the
intersection of its localizations at the primes of height one in the
generic space, since it is free over the regular complete local ring
$B_{o'}$. The division in (iii) is made only at a coincidence of
identical entries, never at a reducibility wall. Thus the completed
algebra, together with its Whittaker
module, depends only on the stated data. This calculation is in
characteristic zero, after the comparison at fixed level, and it is
independent of the ranks of the individual cuspidal blocks.

The equivalence given by these generators identifies the ordered
families, hence their fibers, and the Whittaker functor, by projective
presentations; it identifies the images of the segments too. We
reverse each segment from increasing to decreasing order, normalizing
the interchanges on the Whittaker line. The calculation above shows
that each such arrow between two entries is regular and gives the
usual nonzero specialization on that pair. The long image is the
segment, by the classification of linear segments. Exact induction
applied to the several disjoint sets of positions gives their product
in the specified order, and decreasing order of the centers of the
segments gives the standard module and its unique irreducible
quotient.

The pinned operation with determinant twist transports a formal family
to the reversed family with entries $\chi\rho^\vee|\det|^{-x-z}$, and
it preserves the Whittaker functor. We divide each transport by its
unit on the chosen free line, so that the transport there is just the
change of coordinates. Conjugation by these changes is its action on
the faithful algebra, and its square is the identity there, so the
equivalence is equivariant on the whole category. An invariant
standard module has a unique extension fixing its Whittaker
functional: its endomorphisms are scalars, since its irreducible head
occurs once and a nonzero image in the kernel of the quotient would
itself have that head as a quotient. The extension on the irreducible
representation is then the one on the quotient. Taking a stable
composition filtration, exchanged pairs have zero trace, and the traces
on the multiplicity spaces of all fixed irreducible representations are
preserved. This proves the claimed signed transition, including at a
reducibility point.

Now we realize the same data with the usual duality over a field of
mixed characteristic with sufficiently large residue order. For the
paired classes we use distinct inverse pairs of unitary characters that
are not self-dual. For each fixed class we use a tame induction from
the unramified quadratic extension, with distinct nontrivial inverse
residue characters and Frobenius square $+1$ or $-1$ according to the
required symmetry; there are arbitrarily many such disjoint pairs as
the residue order increases. The symmetric or alternating forms on the
graded multiplicities, the equations of the arrows and the two triples
are unchanged, and a change of the trace form by a nonzero factor on a
multiplicity space is absorbed by inverse scaling of its dual arrow.
In type D we take the full orthogonal fusion on invariant test
functions. The normal indices in \eqref{pi:marked-characters-3} thus
agree. We apply \eqref{pi:classical-arthur-2} to the new data and
transport the signed transition just proved back to our list.

To check the operator at the head, note that each
tempered layer of a real Arthur exponent has even size: self-paired
types have even size, and the others occur in pairs. Hence the reversal
of the palindromic layers, retaining the internal order, has
determinant one and is fixed by the pinning; in fact all initial
positions keep their parities. The open-cell Whittaker functionals are
preserved on both inductions. Changing variables by the pinning in the
long integral intertwines the two operations, since the character is
trivial on the radical. The identity continues to the paired
exponents, and the image identifies the positive head with the
increasing socle, with the same operator locally. Polar continuation
now works as in Lemma~\ref{iit:whole}.

\emph{Step 9: the signs $(s,1)$.} At a sign $(s,1)$ the root groups,
the pinned Weyl lifts and the correcting sections in the two spinor
similitude z-extensions project to those on the special orthogonal
groups. The pinned correction lies in the isometry subgroup, and the
extra scalar direction cancels in the virtual torus. By functoriality
of the torus pairing the ordered factor is the pullback of the one for
the special orthogonal groups. The product of the two sections of the
children is the section of the parent, so the scalar integration is
performed only once. We apply Lemma~\ref{iit:column} and
Proposition~\ref{pi:bounded-transfer} as in
Proposition~\ref{iit:puretrace}; the graded spaces and the action of
the pure signs are unchanged by the extension by scalars. At a
nonsquare place the proper semisimple parameter separates the two
mates, and at a square place we use the quadratic calculation. This
proves the proposition.
\end{proof}
\space
\subsubsection{The total on the inner forms}
\label{iit:innerordinary}

We now compute the automorphic trace without multiplier on the inner
forms themselves: for unitary groups with division places in
Proposition~\ref{iit:unitaryinner}, and for the inner forms of the
split symplectic and quasi-split even orthogonal groups in
Proposition~\ref{iit:vectortotal}, after the field signs of
Lemma~\ref{iit:vector}. These give the independent totals used in
\S\ref{iit:scope}.

\begin{proposition}[Unitary inner forms]\label{iit:unitaryinner}
For a unitary group with division places, the trace comparison of
Proposition~\ref{iit:puretrace} holds on the inner form itself. At a
split place of index $d_v$ the extra factor on a negative block of size
$b$ is $(-1)^{b-b/d_v}$ on matching polynomials.
\end{proposition}

\begin{proof}
On the geometric side the inner form contributes an extra determinant
sign at the split places, which we compute in Morita coordinates
(Steps~1--3); on the spectral side the same sign comes from the basic
weight of the linear inner form (Step~4).

\emph{Step 1: a reciprocity for determinants.} Write $\Delta/E$ for the
division algebra, of degree $d$, with involution of the second kind.
Its corestriction is zero. At a nonsplit place corestriction on Brauer
invariants is the identity, so we use Morita coordinates there, with
matrix $H_v$ of the involution. For odd $d$ we scale the matrices to
have product of determinant characters one. For a rational
nondegenerate summand $W$ of reduced size $b$ we claim
\begin{equation}\label{iit:morita}
 \prod_{v\ {\rm nonsplit}}\omega_v(\det W_v)
       =\prod_{v\ {\rm split}}(-1)^{b-b/d_v}.
\end{equation}
The determinant relative to $b/d$ standard summands is the reduced
norm of a hermitian Gram matrix, hence rational. This proves the claim
in odd degree. For $d=2r$ we take the middle exterior power, with
volume pairing $\Omega$. It satisfies $\Omega^2=(-1)^r$ and $A_r^t
\Omega A_r=\det(A)\Omega$ for $A_r=\bigwedge^r A$. The
conjugate-linear operator $T_H=H_r^{-1}\Omega\circ{\rm conjugation}$
has square $(-1)^r/\det H$ and implements the outer action
projectively. For the hyperbolic matrix this descends the split
endomorphism algebra. We twist by the rational projective unitary
torsor for $(\Delta,*)$. At a split place the endomorphism algebra has
class $r[\Delta_w]$, by applying the exterior power to matrix lifts of
the descent. At a nonsplit place the exponentiated invariant is
$\omega_v((-1)^r\det H_v)$, by the square of $T_H$. The rational sign
cancels. Reciprocity gives $(-1)^{d-d/d_v}$ at the split places, since
the reduced numerator is odd for even $d_v$. Raising to the power
$b/d$ gives \eqref{iit:morita}.

\emph{Step 2: the rational summands.} At a split place we replace the
test function on each regular box by one with identical orbital
integrals on the matching linear classes and zero on the other classes.
This uses local sections and the common torus measure, as in
Corollary~\ref{iit:regular}. For the character calculation with
several Jordan blocks we use \eqref{pi:linear-2} on the entire linear
product. Each irreducible factor must have degree divisible by $d_v$,
since at full reduced degree its field must split the algebra and
occur through the minimal simple module; conversely, those modules give
the unique class. The rational factors $E_j/E$ selected by the moving
translation therefore split $\Delta$, by reciprocity. The simple module
of $E_j\otimes_E\Delta^{\rm op}$ gives the rational summand $W_j$. Its
conjugate dual is another such module, so the space of balanced
sesquilinear forms is a line over $E_j$, on which adjunction is
semilinear for the field involution. A nonzero fixed vector gives a
nonsingular hermitian form, and all choices differ by a scalar of the
fixed field modulo norms. Local isometry of a rational direct sum to
the given space suffices globally, by the reduced determinant, the
cyclic Hasse norm theorem and the vanishing for the simply connected
special unitary kernel.

\emph{Step 3: the split-place factor.} Relative to the rational trace
pairing of coefficient one on $E_j$, the ratio of determinants in
Morita coordinates is the norm from $E_j^+$ of the reference
coefficient, modulo norms from $E$. Projection of norm characters and
\eqref{iit:morita} give the asserted factor at the split places for
each selected field, and we multiply over the selection. If $d_v\nmid
b$ there is no compatible ordered restriction. The rest of the
geometric inversion takes place on quasi-split children.

\emph{Step 4: the spectral side.} On the spectral side put $m=n/d_v$
and choose the positive basic weight $mt$, with $t$ even for $d_v$ odd
(and necessarily odd otherwise). On a nonzero row the degrees $q_j$ of
the simple rectangles are divisible by $d_v$, by
Theorem~\ref{pi:linear-result2}. By \eqref{pi:linear-1} the extension
acting on the multiplicity spaces is
\[
 \prod_j\det(g_j)^{tq_j/d_v},\qquad
 s\longmapsto(-1)^{tb/d_v}=(-1)^{b-b/d_v}.
\]
This allows repeated localizations of global Jordan blocks. The
Kottwitz sign of the linear group is $(-1)^{n-n/d_v}$, and the value at
$c$ is the signed linear transfer of Theorem~\ref{pi:linear-result2};
we retain both factors. Equivalently, the first is the correction of
\eqref{iit:morita} for the whole selection. In even rank the product of
the Kottwitz signs at the nonsplit places is that same correction, and
in odd rank both products are one. Thus the global Kottwitz sign
cancels. Exchanging the two components dualizes the determinants and
negates the weight, which preserves this formula. At the nonsplit
places we use the calculation at a pointed lift of
Proposition~\ref{iit:puretrace}. The same extraction and separation now
give the automorphic comparison, including the vanishing of the rows
absent on the division form.
\end{proof}

\paragraph{Vector algebras.}
Let $\mathcal I$ be the adjoint inner torsor of a split symplectic or
quasi-split even orthogonal group $G^*$. Write $Z=\mu_2$ for the scalar
center of this vector group, $\mathscr G$ for the gerbe of lifts of
$\mathcal I$ to $G^*$, and $\beta$ for its Brauer class, the
\emph{vector Brauer class}. It is the class of the central simple
algebra with involution defining the inner form. The spin boundary of a
pure orthogonal torsor over a fixed vector algebra is a different
invariant. In type D we retain the specified identification of the
parity cover with the discriminant cover.

\begin{lemma}[Oriented field signs]\label{iit:vector}
For a selection of $b$ inverse pairs of discriminant $\delta_-$, the
factor of the rational norm test can be chosen with product one on a
rational reduction. On reversing the selected orientation it changes by
$\omega_\beta=\exp(2\pi i\,{\rm inv}_v\beta)$. With common lifts it
gives the calibrated rigid factor of \eqref{iid:R} on the global tensor
product.
\end{lemma}

\begin{proof}
We construct the factor as the invariant of the gerbe of lifts of the
torus frames relative to one rational lift of $\mathscr G$
(Steps~1--3), compare it with the positive rigid pairing (Step~4), and
compute the global product of the comparison factors with an auxiliary
torus (Steps~5--6).

\emph{Step 1: rational references.} Put $x=y+y^{-1}$, write $E/E^+$
for the algebra of inverse pairs, and take
\[
 m(X)=N_{E^+/F}(X-x)=\prod_{\{a,a^{-1}\}}(X-a-a^{-1}),
\]
the product running over the $n$ inverse pairs of eigenvalues. On the
free regular chart the $n$ values $a+a^{-1}$ are distinct, so
$m'(x)\in(E^+)^\times$. (The characteristic polynomial of $x$ on the
vector space is $m^2$.) For each oriented invariant
we take a rational reference on $G^*$. In type C we take a
nondegenerate alternating trace form. In type D we use
\[
 q(v)={\rm Tr}_{E^+/F}(v\bar v/m'(x)).
\]
The space of elements $A(x)+yB(x)$ with $A,B$ of degrees at most
$\lfloor(n-2)/2\rfloor$ and $\lfloor(n-3)/2\rfloor$ has dimension
$n-1$ and is isotropic: its numerator $A^2+xAB+B^2$ has degree at most
$n-2$, so the trace vanishes by interpolation. The remaining plane is a
scalar norm plane. We scale to the prescribed quasi-split form, and use
its rational symmetry for the other orientation. This works also at
two.

\emph{Step 2: the rational orbits.} The centralizer is $T={\rm
Res}_{E^+/F} E^1$. Local matching everywhere gives local reductions to
$T/Z$, so $\beta$ dies in $\operatorname{Br}(E)$ by reciprocity. Since
$H^2(F,T)$ injects into that group by the norm sequence, $\beta$ is
the boundary of a rational $T/Z$-torsor. We extend it to the adjoint
group and twist, to obtain a group $G'$ with a rational reference. The
difference from $\mathcal I$ has zero boundary. We choose a pure lift
$R_0$, including the adjoint identification. The rational orbits on
the desired group are then
\[
             \{z\in H^1(F,T):z\mapsto[R_0]\in H^1(F,G')\}.
\]
Indeed the torsor of frames taking the reference to an element is
exactly such a reduction. The last condition can be tested locally, by
the vanishing for the simply connected group in type C, and by the spin
boundary and Brauer reciprocity in type D. Thus the remaining
conditions are precisely the products of the norm signs on each field.

\emph{Step 3: the half sum and the factor.} For the empty selection
the factor is one and there is no orientation to reverse. To keep the
same presentation in the comparison of bands we use for it the split
cover $T\times\mu_2\to T$, with $w$ the character of the second factor
and with the neutral lift in that factor; thus $Z'=Z\times\mu_2$, in
the notation below $\Delta=1$ and $a_s=1$, and the sum lift gives the
identity under disjoint union. For a nonempty selection we adjoin to
the character lattice of $T$ the half sum of the selected coordinates,
with the selected orientation. The preimage $Z'$ of $Z$ in the covering torus
has character module
\[
  2z=0,\qquad 2w=bz,\qquad
   \gamma w=w+[\delta_-(\gamma)=-1]z ,
\]
where $z$ is the scalar character and $w$ the half sum. We choose a
rational lift $\mathscr L$ of
$\mathscr G$ to this band, with its equivalence over $\mathscr G$. The
obstruction lies in $H^3(F,\mu_2)=0$, in flat cohomology. At two we
use the divisibility by two of the global Brauer group, from the
invariant sequence, and the injectivity of multiplication by two on
$H^3(F,\mathbb G_m)$, by cohomological dimension one for the cokernel
of exponent two of squaring on the separable closure. For a torus
reduction $r$ the lifts of its frames give a gerbe $\mathscr C(r)$ over
the same $\mathscr G$. We put
\[
 \Delta(r,\mathscr L)=\exp(2\pi i\,{\rm inv}_v(\mathscr C(r)-\mathscr L)),
\]
the difference being taken over the specified equivalence. In flat
cochains we divide the differential of the lifted frame by the cocycle
of $\mathscr L$; both project to the same scalar cocycle, so their
ratio is $\mu_2$-valued. This gives product one on a rational reduction
and value one at integral unramified data. Changing $r$ by a torus
torsor multiplies the factor by the product of its selected norm signs,
by the squaring boundary on each pair. Reversing the orientation
replaces $w$ by $w+z$, hence multiplies by $\omega_\beta$.

\emph{Step 4: comparison with the rigid pairing.} To compare with the
positive rigid action, let $a_s$ on the cocharacter lattice of $T/Z$
have the values $-1$ on the selected coordinates, $1$ on the others,
and $i^b$ on $h=\tfrac12\sum e_j$. For a rigid frame $x_v$ write
\[
       \langle x_v^*r,a_s\rangle_+
                   =g_v(b,\delta_-,\mathscr L)\Delta(r,\mathscr L).
\]
The quotient $g_v$ is independent even of the torus. Indeed two
reductions give a torsor $q$ of $(T_1\times T_2)/Z_{\rm diag}$, and
the ratio of pairings is the usual pairing of $q$ with $a_1a_2^{-1}$.
On the kernel $Z'_1\times_Z Z'_2$ we push out by the rational character
$w_1-w_2$. The resulting double cover has just this dual character, by
the coordinate vectors and $(h_1,h_2)$. Its lifting boundary is the
Tate pairing. On lattices both classes are represented by $\gamma\tilde
w-\tilde w$ for the same half-character $\tilde w$, and the boundary is
the cup product with that extension. On frames this is precisely
$\mathscr C(r_1)-\mathscr C(r_2)$.

In particular $g_v^2=\omega_\beta^b$. Disjoint selections multiply for
the sum lift, since both the half sums and their cochain differentials
add. On a selection of trivial discriminant and even $b$ the character
$w$ itself is rational of order two, and $g_v=\exp(2\pi i\,{\rm
inv}_v(w_*\mathscr L))$. These rules also follow by evaluating on
auxiliary products of quadratic norm tori with the required
discriminant and number of pairs modulo four. Their $H^2$ is zero
locally, by injectivity of corestriction, so a reduction always exists
there.

\emph{Step 5: an auxiliary global torus.} We check the calibration
globally, including the case of an empty matching chart. Choose a
number $b'\ge3$ congruent to $b$ modulo four, and take $b'$ quadratic
characters of product $\delta_-$, each nonsplit at every place
supporting $\beta$. This can be done locally, since every character is
a sum of two nonzero classes in a binary space of dimension at least
two. We prescribe the first $b'-1$ by weak approximation, using
Artin--Schreier classes at two, and take the last by the product;
auxiliary places can ensure nontriviality. For the product $T_0$ of
these norm-one tori we select all coordinates. The presentation of
$Z'$ is unchanged. The push of $\mathscr G$ to $T_0$ is trivial, since
its restrictions to the quadratic fields are zero and $H^2(F,T_0)$
injects into their Brauer groups. Thus there is a rational reduction
$r_0$ on this gerbe. The ratio calculation of Step~4 applies, since
$i^{b'-b}=1$. In particular $\prod_v g_v$ is the product of the
positive pairings on $r_0$, as $\prod_v\Delta(r_0,\mathscr L)=1$.

\emph{Step 6: the global product.} We now use $T'=Z(\cP)$ and $C=Z(U)$
of \S\ref{iid:rigid}. We map $C$ to the scalar of $T_0$ by the vector
character, including its kernel in type D, and form the torus
$(T_0\times T')/C$ with the same central gluing as in $\cP$. The pure
lift $b_{\cP}$ supplies the inverse central cochain to the obstruction
to lifting the adjoint torsor to $U$. Pairing it with $r_0$ gives a
rational torsor of this torus. Indeed the differential of the
$T_0$-cochain is the vector image of the very same obstruction. On the
dual side the discrepancy on the half vector is $\delta_-$, by the
formula for $\gamma w$. Thus the coordinate $t$ of \eqref{iid:R} which
corrects $a_s$ also makes this auxiliary pair fixed. Locally we
evaluate the pairing after decomposing the pure lift as in
Lemma~\ref{iid:torsors}. The result is $\langle
x_v^*r_0,a_s\rangle_+\ell_v(t)^{-1}$, since $\ell_v$ is taken in the
convention of the joint fibers. Its product over $v$ is one, by torus
reciprocity. Therefore $\prod_v g_v=\prod_v\ell_v(t)$, which is
precisely the divisor in \eqref{iid:R}. Changing the rational lift
$\mathscr L$ changes the quotient by the localizations of one Brauer
difference, and does not change the product.

\emph{Step 7: the lift of the Arthur element.} Finally let $c_+$ be the
lift of the Arthur element $c$ to the spin group given by the Arthur
homomorphism. For length $2l$ and remaining dimension $r$, the latter is even,
so the positive odd weights give $i^{rl^2}=i^{rl}$ on $h$. For length
$2l+1$ the positive even weights give $(-1)^{rl(l+1)/2}$. Consequently
\[
 c_+=(-1)_{\rm spin}^{\,\sum_{2l+1}rl(l+1)/2}\,a_c
\]
in the positive orientation. This central factor cannot be dropped
locally. It cancels in the product, because the number of division
places is even.
\end{proof}

\begin{proposition}[The total on the vector inner forms]\label{iit:vectortotal}
On the inner form itself, of type C or of type D with a fixed vector
node, the comparison without multiplier holds, in type D summed over
the global orientations. This holds also in type D with a Clifford
scalar character.
\end{proposition}

\begin{proof}
\emph{Step 1: the oriented stable sums.} In even dimension we use an
oriented stable sum
\[
 \mathcal S_D^o=\tfrac12\sum_{\gamma,o}2^{1-k_\gamma}v(T_\gamma)
                     \prod_v s_{D,v}(\gamma,o_v).
\]
Here $\gamma$ runs once over the rational regular reciprocal data
modulo the full orthogonal group, before a proper orientation is
chosen; $k_\gamma$ is the number of rational field factors of
$\gamma$, and $v(T_\gamma)$ is the volume of the centralizer
$T_\gamma$. The variable $o$ ranges over the two \emph{global}
orientations of this datum, and each local integral uses the induced
orientation. For the
inner form $G$, of type C or D, the expansion of \eqref{iit:fourier}
over fields gives
\begin{align*}
 T_{G_C}&=\mathcal S_{C_n}
       +\tfrac12\sum_{a+b=n,\ b>0,\ \delta}\mathcal S_{C_a,D_b^\delta}^o,\\
 \tfrac12 T_{G_D}&=\mathcal S_{D_n^\delta}^o+
  \tfrac14\sum_{\substack{a+b=n,\ ab>0\\
                          \delta_+\delta_-=\delta}}
                   \mathcal S_{D_a^{\delta_+},D_b^{\delta_-}}^o .
\end{align*}
Indeed, relative to a rational torus reduction, Lemma~\ref{iit:vector}
inserts the selected norm characters, and the volumes multiply. A
choice of the selected orientation has two lifts for one unoriented
block, and each prescribed orientation of the parent has two preimages
for an ordered pair in type D. A reversal on a division algebra may
negate a local integral, but the reversals at all places together have
product one. This gives the displayed coefficients, with no
independent local averaging. The choices of an auxiliary rational
reduction have disappeared. For a Clifford scalar character the same
sections as in Proposition~\ref{iit:spinordinary} descend, by
equivariance under change of frame.

\emph{Step 2: resolving the stable terms.} We resolve these stable
terms by the same equations with quasi-split parents, on arbitrary
regular test functions. Their traces were evaluated independently in
Propositions~\ref{iit:puretrace} and~\ref{iit:spinordinary}. For type
D of length $j$ the result is
\[
  2^{1-j}\epsilon(c)\operatorname{avg}_{o}
                             \prod_v X_v^o ,
\]
where $X_v$ is the stable identity row with the Arthur involution
inserted. For a torus this is half the trace of the two characters.
For a proper assignment $j=j_++j_-$ the coefficient of the subtraction
is $2^{1-j_+}2^{1-j_-}/4=2^{-j}$, and its sign is $\epsilon(cs)$, by
\eqref{iit:fixed}. Independent orientations of the children give a
uniform orientation of the parent, since simultaneous reversal leaves
the product fixed. When a child has a Jordan block of odd dimension,
the parent has only one orientation. Thus every proper term cancels in
half the automorphic trace, leaving the empty and the full selections.
In type C the same induction has coefficient
$2^{1-j_+}2^{1-j_-}/2=2^{1-j}$, with the positive list twisted
throughout by $\delta_-$. This twist does not affect the adjoint sign.
The positive child of rank zero has its one compulsory line
(\S\ref{pi:twisted-transfer-s1}).

\emph{Step 3: the transfer from the inner form.} We insert these
expressions into the first transfers from $G$. On each ordered
restriction we use the identity at a pointed lift of
Lemma~\ref{iit:column}, with the lift of Lemma~\ref{iit:vector}, and
\eqref{pi:transfer-joint}. The central corrections and the corrections
by Kottwitz signs cancel, by the common calibration and reciprocity.
The result on the automorphic terms extracted by
Lemma~\ref{iit:filter} is
\begin{equation}\label{iit:vectorformula}
 \frac1{|A|}\sum_{o=1}^{N_o}\sum_{s\in A}
 \epsilon^o(cs)\,
 \tr\big(\cK^o_\alpha(f)R^o(cs)\big).
\end{equation}
Here $\cK^o_\alpha$ is the global arithmetic kernel before selection
for the orientation $o$, $A$ consists of the signs of determinant one
before dividing by a common sign, $N_o$ is the number of global
orientations, and $N_o/|A|=2^{1-j}$. In type C there is one
orientation. In type D the two whole terms represent the identity and
the common minus sign. In the case of a scalar character we use the
preimage in $\mathrm{Spin}_{2n}\times\mathbb C^\times$, with the
element $(a_s,1)$, by the same isogeny calculation with the full spin
center.

\emph{Step 4: the division factor.} Suppose that $t$ Jordan blocks have
odd dimension. We lift the sign vectors of even sum on these blocks;
in type D we fix one positive Jordan block of odd dimension to divide
by the common sign. In an ordered Clifford basis two lifts acquire the
factor $(-1)^{\sum_{i>j}x_i y_j}$, after rescaling the individual
generators to have square one. The commutator is the dot product,
which is nondegenerate on the space of even sum in type C, and after
dividing by the radical in type D. At a division place the central
sign acts by $-1$. Thus every nonidentity vector has trace zero, by
conjugation by a vector pairing nontrivially with it. If the
dimension of the unique projective irreducible representation is
$d_t$, this sign group has order $d_t^2$, by its matrix algebra. For
$r>0$ division places the actions tensor to $d_t^{r-2}$ copies of the
regular action, since $r$ is even: the tensor product has dimension
$d_t^r$ and vanishing character away from zero, hence contains the
regular representation $d_t^r/d_t^2$ times. This count is per tensor
product of one genuine irreducible representation at each division
place; any local multiplicity spaces tensor with this calculation and
keep their remaining actions. This is exactly the division factor
of \S\ref{iib:classical}. It is present already in
\eqref{iit:vectorformula}, before the projection to characters. The
remaining action on the Jordan blocks of even dimension is the
calibrated one, with the lift of $c$ computed in Step~7 of the proof of
Lemma~\ref{iit:vector}. If no Jordan block has odd dimension we keep
the full sign group.

\emph{Step 5: separation.} Finally we apply Lemma~\ref{iit:cutoff} on
the finite lists of \eqref{iia:local} and
Theorem~\ref{pi:joint-result}, taken together. This proves the
equality of the smooth totals for the inner form itself.
\end{proof}
\space
\space
\subsection{One member on a reference form}\label{iit:one}

Let $G'$ have simply connected derived group $U$, and let
$G'_{\rm ab}=G'/U$. In this subsection $G'_{\rm ab}$ is split, trivial,
or the norm-one torus of a quadratic extension; these are the cases
used below, and the case $G'=U$ is included. We use an aligned Langlands parameter, and let $X_{G'}\subset Y$ be
its subgroup in the graph of \S\ref{iib:graph}. The following device
gives the lower bounds of \eqref{iib:signsupport} from one member on a
reference form. It avoids replacing the determinant torus of a unitary
group by a split one.

\begin{lemma}\label{iit:onegraph}
Suppose that on a reference form there is an automorphic member $\Pi$
whose joint fiber is the single line $\mathscr E_\psi|_{S_{X_{G'}}}$.
Fix $y\in Y$, and let $\eta$ be the multiplier on $G'$ induced by $y$.
Suppose $\Pi$ is fixed by $\eta$, occurs once, and its automorphic
multiplication agrees there with $\epsilon(s)^{-1}R(s)$ for a lift of
$y$.
Then \eqref{iib:signsupport} holds on every finite target
family with $X\subset X_{G'}\langle y\rangle$, after adjoining
a reference test. For trivial $\eta$ only the occurrence
and the line are needed.
\end{lemma}
\begin{proof}
\emph{Step 1: the kernel $X_{G'}$.} We use $H_{G'}=G'\times_{U_{\rm ad}}M$
as in
Proposition~\ref{iid:enlarge}. The pullback of a multiplier
from $Y$ to $A_{G'}=H_{G'}/U$ is trivial on the kernel $B$ of
$A_{G'}\to G'_{\rm ab}$ since it preserves the central character on $M$.
This assertion on the induced torus $B$ is also true on
framed points by Proposition~\ref{iib:torus}. It descends
uniquely to $G'_{\rm ab}$. Indeed the sequence of framed groups is
exact here. For surjectivity the obstruction to lifting a
torsor lies in $H^2(F,B)$ and is locally zero, hence zero
by Brauer reciprocity for the induced torus. Lift the frames
by Hilbert 90, integrally almost everywhere. Exactness at
the middle follows by reduction with the given trivialization.
The same reasoning on degree spaces and at finite levels
gives descent of smooth characters. Thus $X_{G'}$ is the kernel
of this map on $Y$.

\emph{Step 2: the cyclic extension.} For $\eta\ne1$ use
$G''=G'\times_{G'_{\rm ab}}T_\eta$ with the
torus of Lemma~\ref{iib:cyclictori}. The preceding exactness
after pullback gives $X_{G''}=X_{G'}\langle y\rangle$.
On both sides of \eqref{iib:graphformula} first impose
$X_{G'}$ and then the cyclic quotient. This gives on $G''$
the $\eta$-fixed part of the corresponding $G'$-space pulled
back along the first projection. This is just taking the
two invariant spaces in stages on $M$, with compatible
aligning characters. The argument uses no theorem on restriction to
the fiber over $1$ for arbitrary torus quotients.

\emph{Step 3: a local constituent.} Locally the projected subgroup is
$\ker\eta_v$ in $G'(F_v)$.
If a second irreducible representation shares a constituent there, it differs
by a power of $\eta_v$: induce the common restriction up
the finite cyclic quotient and decompose its regular
representation. Since $\Pi_v$ is fixed, only $\Pi_v$ contributes.
Its restriction is multiplicity-free, with constituents the
eigenspaces of any generator normalized to cyclic power one.
Indeed Fourier decomposition of the commutant gives the
one-dimensional intertwining lines for all the powers.
All characters occur by faithfulness of the cyclic algebra.
We use the spherical eigenspace off finitely many places.
The product of the eigenvalues can be adjusted to give
a nonzero invariant, since
\[
        \operatorname{ord}(\eta)=\operatorname{lcm}_v\operatorname{ord}(\eta_v).
\]
This equality holds because $G'_{\rm ab}$ is split, the norm-one
torus of a quadratic extension (by the cyclic norm theorem) or
trivial, and $G'\to G'_{\rm ab}$ is surjective on local points. It is
not a consequence of the simple connectedness of $U$ alone: for a
general torus a framed character can have a part invisible on adelic
points.

\emph{Step 4: the determinant line.} The resulting constituent has a joint
fiber of dimension one on the graph, by branching before selection. On
the subgroup $S_{X_{G'}}$ it is the given line, and at $s$ it has the
required value, by the equality on $\Pi$. It occurs by the automorphic comparison
on this same constituent. For $\eta=1$ take $G''=G'$.
Restrict the line to $S_X$ and use the identity translate in
\eqref{iib:common}. This forces a copy of the dual of the determinant line.
\end{proof}

A useful scalar identity in all the ensuing calculations is
\begin{equation}\label{iit:fixed}
               \epsilon_\psi(cs)=\epsilon_{\psi_s}(c_s)
                \qquad(c=\psi_A(-1)).
\end{equation}
Here the adjoint system for $\psi_s$ is the $s$-fixed Lie
algebra with possible changes in directions of Arthur weight
zero. Indeed $c$ acts by $-1$ on the weight contributing to
\eqref{iib:sign}. The invariant pairing and middle duality
give equal dimensions for inverse eigenvalues of $s$ on
the generalized central Frobenius space. Their determinants
cancel in pairs for $cs$, the eigenvalue $-1$ of $s$ gives
one, and the eigenvalue one gives precisely the determinant
on the fixed space. The finite projector commutes with both
middle extension and generalized eigenspaces. This also proves
the formula for projective centralizers and, by finite
pushforward, over an inducing field.

\subsection{Localizing the selected line}\label{iit:rootline}

We give details because a character of the two commuting triples need
not be the restriction of a matched character of the L-parameter. We
construct local characters $\ell_v$ with product $\epsilon$
(Proposition~\ref{iit:swap}) and realize the selected line by one
member, which occurs exactly once on the reference form
(Corollary~\ref{iit:pick}). We use the unitary standard list over
its quadratic
field, or an orthogonal standard list of multiplier $\chi$
on a symplectic or even Clifford reference, with $\chi=1$
in the symplectic case. Let $T_b$ be the sum of the bounded
systems at Arthur length $b$. Omit empty lengths. In the
orthogonal case initially suppose
\begin{equation}\label{iit:parity}
            m_e=\sum_{d<e,\ d\ {\rm odd}}\dim T_d
                  \ \text{is even for each even }e.
\end{equation}
Write $W_v$ for the normalized local root number with the
self-dual measure. We use the local constant rules of direct
sum, duality, scaling and the monodromy determinant. On the
quadratic field use the trace character multiplied by a
nonzero trace-zero element, which can be one in characteristic
two. Its conjugate is its inverse.

\begin{proposition}\label{iit:swap}
There are characters $\ell_v$ on the components of the joint
multiplicity groups, trivial almost everywhere and invariant under the
self-twists of the parameter, whose product on global signs is
$\epsilon$. In the orthogonal case they are defined before
imposing properness. If $\omega_v$ is the determinant in
the normalized interchange of the two triples, then
$\omega_v\ell_v$ comes from the matched component group of the swapped L-parameter. In the unitary case the central weight is
trivial. In the even orthogonal case the central weights
are Hasse ratios with product one.
\end{proposition}
\begin{proof}
\emph{Step 1: the unitary case.} Only pairs $d<e$ with $d$ odd and $e$
even enter the sign. Take local negative subsystems $B^-\subset T_d$
and $C^-\subset T_e$ on involutions. In the unitary case use the two
factors
\[
             W_v(B^-\otimes T_e^\vee),\qquad
             W_v(T_d\otimes (C^-)^\vee)
\]
at a nonsplit place and one at split places. The odd
length is first in both. A conjugate hyperbolic pair
has root number one by transport of the additive character
and duality. A self-paired system has root number a sign.
Thus paired coordinates and symplectic multiplicities
contribute trivially and the rule is a character of the
orthogonal determinants. On the common sign the two
factors are equal.

\emph{Step 2: the orthogonal case.} For orthogonal lists put
$T_{<e}=\bigoplus_{d<e,\ d\ {\rm odd}}T_d$ and $2k_e=\dim T_e$.
Combine the negative systems in $T_{<e}$ into $B^-$. Fix $u_v^2=\chi_v(-1)$ with product one
and almost all $u_v=1$, possible by reciprocity. Use
\begin{equation}\label{iit:pair}
 W_v(B^-\otimes T_e^\vee)u_v^{k_e\dim B^-},
 \qquad W_v(T_{<e}\otimes (C^-)^\vee)\det T_{<e}(-1)^{\dim C^-/2}.
\end{equation}
These tensor products are symplectic. An odd-dimensional $B^-$ makes
$\chi_v$ a square by its determinant, so that the first value is a sign
too. On $B^-=V\oplus\chi_v V^\vee$ the first root number is
$\det(V\otimes T_e^\vee)(-1)=\chi_v(-1)^{k_e\dim V}$, canceled by
the factor $u_v$. For the analogous paired $C^-$ the root number is
$\det T_{<e}(-1)^{\dim V}$ by
\eqref{iit:parity}. This proves descent to the determinant
components. These calculations are valid for individual copies in a
repeated rectangle. A common twist cancels in each tensor product, and
the corrective determinants are unchanged under self-twists. Multiplication over the places
removes the corrections on each global Jordan block. Counting a
crossing once, and an internal pair twice, gives the sign
by the complete functional equation as in
\S\ref{iib:classical}. In particular the common central
weights multiply to one. We use the Hasse classification to
realize them on a quadratic space of the fixed discriminant
in even orthogonal rank at least four, keeping the given
pure frames. In type C restrict to proper components.

\emph{Step 3: the determinant of interchange.} We compute the
determinant of interchange of
\eqref{pi:swap-sign}. Write a rectangle
as $(\rho,a,b)$ with bounded irreducible Weil representation $\rho$, Deligne
length $a$, Arthur length $b$. A reflection $s_i$ changes
one copy of a symmetric multiplicity coordinate. In the
weight-zero Lie algebra its negative part comes from maps
between the copy and its complement. The reverse map is
prescribed by the pairing. For conjugate duality the outside
component exchanges the two directions with that same fixed
space. In the fixed Weil algebra we thus obtain one copy
per equal Weil type. Each $[p]\boxtimes[q]$ contributes its multiplicity
determinant just for $p\equiv q\bmod 2$. Thus
\begin{equation}\label{iit:omega}
       \omega_v(s_i)=(-1)^{
          \sum_{j\ne i,\ \rho_j=\rho_i}
                     \min(a_i,a_j)\min(b_i,b_j)} .
\end{equation}
Indeed on the required symmetry types the parity of $a+b$
is fixed for the same $\rho$, so all the Clebsch--Gordan
summands have equal parities in the two factors. The
opposite types occur an even number of times.

\emph{Step 4: the monodromy determinant.} For $V=\rho\otimes\sigma^\vee$
the monodromy determinant in a pair root number gives
\[
 W_v(\rho[a]\otimes(\sigma[c])^\vee)
       =W_v(V)^{ac}\det(-\Fr\mid V^I)^{ac-\min(a,c)} .
\]
This follows by summing length minus one over the
Clebsch--Gordan summands. In the product against a whole
layer paired Weil types have reciprocal determinants.
For self-paired types the eigenvalues on inertia invariants
are reciprocal, also under conjugate duality since conjugation
preserves Frobenius modulo inertia. Only the eigenvalue
one contributes to the sign of $\det(-\Fr)$ and its
multiplicity is $[\rho=\sigma]$. At opposite Arthur parities
with this same type the Deligne parities are opposite,
so $ac$ is even. The monodromy sign cancels precisely the
opposite-parity terms of \eqref{iit:omega}. At equal Arthur
parity the residual determinant is
$(-1)^{[a,b\ {\rm odd}](N_\rho-1)}$ where $N_\rho$ counts
the copies of that Weil type with both lengths odd.

\emph{Step 5: the bounded factors.} It remains to check the bounded
factors after forgetting
Deligne, replacing each $\sigma[c]$ by $c$ copies of
$\sigma$, denoted by a superscript $0$. The unitary factor
is the $a$-th power of a conjugate-self-dual sign. On the
odd orthogonal layer the base of the power is
$W_v(\rho\otimes(T_e^0)^\vee)u_v^{k_e\dim\rho}$.
For even $a$ the type $\rho$ is symplectic for $\chi_v$,
of even dimension, so the self-dual tensor has determinant
one. For odd $a$ the tensor is symplectic. In either case
the base is a sign. On the even layer, writing $r=\dim\rho$,
the factor is
\[
    W_v(T_{<e}^0\otimes\rho^\vee)^a\,\det T_{<e}(-1)^{ar/2}.
\]
For odd $a$ the type is symplectic of even dimension.
For even $a$ the square of the root number is
$\det T_{<e}(-1)^r$ by duality and even $m_e$, so the two
factors cancel. The resulting value is one for even $a$
and depends only on $(\rho,b)$ for odd $a$. Exactly those
odd lengths have a middle weight after interchange.
All other weights are paired in general linear groups.
Assign the computed value to the corresponding middle determinant and restrict to proper components.
The determinant of interchange is trivial on scalars.
This proves all assertions.
\end{proof}

\begin{corollary}[Choice on the given form]\label{iit:pick}
By Theorems~\ref{pi:ordinary} and~\ref{pi:joint-result}
the selected
line is realized by a smooth member fixed by the indicated self-twists.
On the resulting global reference form the tensor product of these
members occurs exactly once at the given Langlands parameter.
\end{corollary}
\begin{proof}
\emph{Step 1: the local members.} We choose the matched enhancement
after interchange using
$\omega_v\ell_v$ on the middle determinants.
Restriction to these generators is sufficient since the
other weights are paired. On a proper subgroup we use the
restriction of the full character. Its central weight is
the prescribed one. By Theorem~\ref{pi:ordinary} this enhancement
gives a member, and the smooth-orbit rule
\eqref{pi:arthur-fibre-5} gives its joint line.

We apply the inverse permutation of Proposition~\ref{pi:swap} on this
very inner form. Formula \eqref{pi:swap-fibre} removes
$\omega_v$ and leaves $\ell_v$, also on restriction at $z_v$.
A self-twist fixes the matched system by invariance of
the middle determinant character. Since the permutation
commutes with these twists, the member obtained is fixed too.

\emph{Step 2: the global member.} At split unitary places we take the
unique linear member, and at good places the matched spherical member.
The Hasse ratios of the quadratic references have product one by
Proposition~\ref{iit:swap}, and Lemma~\ref{iit:formweights} realizes
them simultaneously; for the unitary reference the central weight is
trivial. The tensor product of the local lines then has the required
global character, so its projection onto the sign has dimension one.
Propositions~\ref{iit:puretrace} and~\ref{iit:spinordinary} on this
reference, with the individual quadratic orientation, therefore give
its occurrence and its uniqueness. This is proved before any
comparison of the multiplication operator.
\end{proof}

\paragraph{Exact extra test at odd preceding rank.}
If \eqref{iit:parity} fails, some odd layer has odd dimension,
so an odd-dimensional Jordan block forces $\chi$ to be a square.
Untwist to $\chi=1$. In type D a nontrivial quadratic self-twist
would preserve each layer and change its determinant on
the odd-dimensional layer, an impossibility. There is also
just one orientation. For each even $e$ define the binary map
on its global Jordan blocks
\[
 p_e(t)_{v,\rho}=\sum_i t_i\sum_{a\ {\rm odd}}
                 [\tau_{i,v}:\rho[a]]\pmod2
\]
for symplectic irreducible Weil representations $\rho$. These occur at only
finitely many places. For $t\in\ker p_e$ the selected bounded
list after forgetting Deligne has the form $V_v\oplus V_v^\vee$.
Indeed symplectic irreducible representations have even multiplicity by the
kernel condition and orthogonal ones by their pairing.
The preceding construction on the even layers works exactly
when
\begin{equation}\label{iit:oddtest}
                 \prod_v\det V_v(-1)^{m_e}=1
                   \quad(t\in\ker p_e,\ e\ {\rm even}).
\end{equation}
To check this, keep the first character of \eqref{iit:pair}
on the odd layers. On a selection at $e$ the desired
global character times the swap determinant reduces by
the monodromy calculation to the product of the bounded
pair root numbers against $T_{<e}^0$. On the kernel, duality gives the
displayed determinant and $\prod_v\det T_{<e}(-1)^{\dim V_v}=1$ by
constant dimension
and reciprocity. This is independent of the isotropic
choices. A character on the image of $p_e$ extends by
binary linear algebra. Even lengths do not affect properness.
The total scalar weight supplies the Hasse choice as before.
In characteristic two the test is automatic. When the test fails,
only this construction from swapped matched members is unavailable;
that case is treated by a different argument in Step~5 of the proof of
Theorem~\ref{iit:classicalall}.
\space
\subsection{Traces at $s$}\label{iit:marked}

We now compute the multiplier terms on the reference forms: the
unitary determinant (Lemmas~\ref{iit:dihedral}, \ref{iit:dihedralmark}
and~\ref{iit:allocations} and Proposition~\ref{iit:powers}) and the
quadratic multiplier on Clifford groups (Lemma~\ref{iit:normmark} and
Proposition~\ref{iit:clifford}). In both cases the diagonal of the
trace with the multiplier inserted is first written in terms of
smaller groups, the \emph{children}, and the local distributions at
$s$ are then identified on the same transfers. Write $c$ for the
Arthur involution, with the convention of \eqref{iib:cosettrace}.

\paragraph{Unitary determinant.}
It is enough to do the twisted calculation on a hermitian
reference over $E/F$. Let $\zeta$ be a self-twist of the Langlands
parameter of order $m$ on the norm-one determinant. Put
$\xi(z)=\zeta(z/\bar z)$, and let $L/E$ be its cyclic field. The order
of $\xi$ is $m$ by Hilbert's Theorem~90, and $m\mid n$ by determinants.
Conjugation inverts $\xi$, and the square of a Weil lift of the outer
element has trivial $\xi$, by transfer from $F$. Thus
$L/F$ is dihedral with rotation $r$ and reflection $\tau$.
For odd $m$ use $K_0=L^\tau$. For even $m$ use also
$K_1=L^{r\tau}$. The case $m=1$ is the usual one.

The determinant twist on the hermitian reference is computed in two
steps. Lemma~\ref{iit:dihedral} writes the diagonal of the trace with
$\zeta\circ\det$ inserted in terms of unitary groups over the fields
$K_i$, the \emph{children}, and Lemma~\ref{iit:dihedralmark}
identifies the local distributions at $s$ on these same transfers.
Write $\tau_i=r^i\tau$, so that $K_i=L^{\tau_i}$.

\begin{lemma}[The determinant-weighted diagonal]\label{iit:dihedral}
On the regular and moving test functions of Lemma~\ref{iit:filter},
with the moving place split in $L$, the diagonal of the trace of the
automorphic multiplication operator $\zeta\circ\det$ is
\[
 \begin{cases}
 \displaystyle\sum_{\operatorname{Tr}W_0\simeq V}
                T_{U(W_0)/K_0},&m\text{ odd},\\[4pt]
 \displaystyle\sum_{b_0+b_1=n/m}2^{-|I_b|}
                \prod_{i\in I_b}\mathcal S_{U_{b_i}/K_i},&m\text{ even}.
 \end{cases}
\]
In odd order $W_0$ runs over the hermitian spaces over $L/K_0$ whose
trace form is isometric to $V$, and $T_{U(W_0)/K_0}$ is the diagonal of
the unitary group of $W_0$. In even order $I_b=\{i:b_i>0\}$ is the set
of nonempty blocks, and $\mathcal S_{U_{b_i}/K_i}$ is the stable
diagonal of the quasi-split unitary group in $b_i$ variables over
$L/K_i$. Products are taken on the joint restriction of the test
function. Thus the children enter through their diagonals in odd order
and through their stable diagonals in even order.
\end{lemma}
\begin{proof}
The idea is to unfold the twisted orbital integral of $U(V)$ over the
fields of the regular tori: the character $\zeta\circ\det$ kills the
terms of a regular torus unless each of its fields contains $L$, and
then the placements of $L$ identify the orbit with an orbit of a
child. The characters of
Step~1 make this identification exact, the factors $C_i$ of Step~3 take
care of the opposite roots in even order, and Steps~6 and~7 check the
normalizations at good places.

\emph{Step 1: the characters $\mu$ and $\nu_i$.} We extend $\zeta$ to a
finite character $\mu$ of the idele classes of $E$; thus
$\mu/\bar\mu=\xi$. We choose characters $\nu_i$ of the idele classes
of $K_i$ with
\[
          \nu_i\circ N_{L/K_i}=\mu\circ N_{L/E};
\]
this is possible by cyclic Hilbert~90 on idele classes and extension
from the norm subgroup. For odd $m$ we take $\mu=\xi^a$ with
$2a\equiv1\bmod m$, and $\nu_0=1$. For even $m$ let $\rho=r^{m/2}$ be
the central rotation of order two. Then
\[
                       \nu_i^\rho/\nu_i=\omega_{L/K_i},
\]
where $\omega_{L/K_i}$ is the quadratic character of $L/K_i$. Indeed
the quotient becomes trivial on restriction to $L$. Its value at a Weil
lift $\tilde\tau_i$ of $\tau_i$ outside the Weil group of $L$ is the
$\mu$-value of the commutator of $\tilde\tau_i$ with a lift
$\tilde\rho$ of $\rho$, and this value is $\xi(\tilde\rho)=-1$.

\emph{Step 2: the regular restriction.} For a tuple $y=(y_i)$ of
regular elements of unitary groups of hermitian spaces $W_i$ over
$L/K_i$, put $W=\bigoplus_i{\rm Tr}_{L/E}W_i$ and
$H=\prod_i\operatorname{Res}_{K_i/F}U(W_i)$, and let $T_y$ be the
common centralizer. We use the orbital integral
\begin{equation}\label{iit:dihedraltest}
 \left|D_{U(V)}(y)/D_H(y)\right|^{1/2}
 \prod_i C_i(y_i)\,\nu_i(\det W_i)
 \int_{T_y\backslash{\rm Isom}(V,W)}
                \mu(\det \phi)\,f(\phi^{-1}y\phi)\,d\phi ,
\end{equation}
with the Weyl discriminants $D_{U(V)}$ and $D_H$ and the factors $C_i$
of Step~3. The determinants are taken in fixed rational bases, and an
empty isometry space gives zero. A change of basis $h_i$ of $W_i$
divides $\det\phi$ by $N_{L/E}\det h_i$ and multiplies the Gram
determinant $\det W_i$ by $N_{L/K_i}\det h_i$, so these choices cancel
by the defining property of $\nu_i$. In even order we sum over
\emph{all} hermitian forms and rational classes at a fixed tuple of
characteristic polynomials. As usual, the regular submersions and a
finite partition realize the prescribed sums by test functions on the
quasi-split children.

\emph{Step 3: the factors $C_i$.} In odd order $C_0=1$. In even order
put $B_i=L^{\langle\rho,\tau_i\rangle}$ and $B'_i=L^{\rho\tau_i}$, so
that $L/B_i$ is biquadratic with quadratic subfields $K_i$ and $B_i'$.
Choose a character $\theta_i$ of the idele classes of $B'_i$
restricting to $\omega_{B'_i/B_i}$, and let
$\alpha_i=\theta_i\circ N_{L/B'_i}$. Then $\alpha_i$ has conjugate
sign $-1$, that is, it restricts to $\omega_{L/K_i}$ on the ideles of
$K_i$, and both $\rho$ and $\tau_i$ invert it. We suppress the index
$i$: write $b=b_i$, $D=\det y_i$, $\mathrm{ch}$ for the characteristic
polynomial of $y_i$ over $L$, and
$\mathcal R=\operatorname{Res}(\mathrm{ch},\rho\,\mathrm{ch})$. We use
the following factors $C_i$ and embedding characters $\beta_i$ on the
first component:
\[
\begin{array}{c|c|c}
 & C_i &\beta_i\\ \hline
 b\text{ even}&
 \omega_{B'/B}\big(\mathcal R/(D\,\rho D)^{b/2}\big)&1\\
 b\text{ odd}&
 \omega_{B'/B}\big(\mathcal R/(Q^{b^2}(q\,\rho q)^b)\big)\alpha_i(q)^b&
 \alpha_i^b .
\end{array}
\]
Here, for odd $b$, $q$ is an element of $L^\times$, or of
$(L\otimes_FF_v)^\times$ at a place $v$, with $q/\tau_iq=D$. It exists
by Hilbert's Theorem~90, since $D\,\tau_iD=1$; where $1+y_i$ is
invertible one may take $q=\det(y_i/(1+y_i))$. The factor $C_i$ does
not depend on this choice. Indeed any other choice is $aq$ with $a$
fixed by $\tau_i$, that is, with $a$ in $K_i^\times$ or in
$(K_i\otimes_FF_v)^\times$. This multiplies the argument of
$\omega_{B'/B}$ by $N_{K_i/B}(a)^{-b}$ and the last factor by
$\alpha_i(a)^b$, and the two changes cancel, because
$\omega_{B'/B}\circ N_{K_i/B}=\omega_{L/K_i}$ is the restriction of
$\alpha_i$ to $K_i$. Since $q\mapsto q/\tau_iq$ is a smooth surjection
of tori, $q$ can be chosen locally as a continuous function of $y_i$,
so that $C_i$ is locally constant; on rational data we take $q$
rational. Finally $Q\in B'^\times$ satisfies $\rho Q=-Q$ and
$\tau_i Q=-Q$; a nonzero element of $B'$ of trace zero over $B$ will
do, and $Q=1$ is allowed in characteristic two. The arguments of
$\omega_{B'/B}$ lie in $B$, because
\[
 \rho\mathcal R=(-1)^{b^2}\mathcal R,\qquad
 \tau_i\mathcal R/\mathcal R=(-1)^{b^2}/(D\,\rho D)^b,\qquad
 \tau_i q/q=1/D .
\]
Only differences of distinct roots were used. All the factors have
product one on rational data.

\emph{Step 4: the placements, and the odd case.} The moving valuations
force the absolute fields $A_j/E$ of the torus to be conjugate
reciprocal, by the determinant argument of
Proposition~\ref{iit:inverse}; the same holds on each further
subdivision over $L$, with its labeled sublists. On the $j$-th torus
the character of the conjugator at $u/\bar u$ is $\xi(N_{A_j/E}u)$. By
reciprocity the compact torus integral is therefore zero unless $A_j$
contains $L$. If it does, $L$ is a unique subfield of $A_j$ and its
involution is a reflection, and changing the embedding of $L$ by $r^k$
changes the index of this reflection by $2k$. Thus there is one
placement for odd $m$, and for even $m$ there are two placements, of a
unique type $i$. For each placement the trace pairing recovers the form
on the child uniquely, since a balanced pairing is determined by all
its traces against $L$; conversely, absolute regularity recovers the
full algebra from the generator. This proves the odd case, with no
stabilizer index. Only finitely many forms occur, by the integral
calculation below and the Hasse principle.

\emph{Step 5: the even case.} In the even case we switch the placement
on one field $A_j$ by $\rho$. In a fixed rational basis, the trace
coefficient $\gamma_j$ of that field contributes
$N_{A_j^+/K_i}\gamma_j$ to the Gram determinant, up to a fixed
discriminant, while the change in $\det\phi$ is a change of basis
independent of $\gamma_j$. By the formula for $\nu_i^\rho$ the ratio
of the two integrands is therefore $\omega_{A_j/A_j^+}(\gamma_j)$, up to
constants of product one. This comparison holds before integration,
even for vanishing terms. The stable masses $2^{1-\ell_i}$ for
$\ell_i$ fields in the block $i$, times $2^{-|I_b|}$, give a factor
$1/2$ per field. Averaging over the placements therefore imposes
exactly each norm-product equation. The resulting tuples are rational
by cyclic reciprocity, and the total trace form is rationally isometric
to $V$ by the Hasse principle. On them the lift has product one, and
the torus volumes agree throughout.

\emph{Step 6: places of complete splitting.} We now check the test
functions at good places. At a place of complete splitting we restrict
the spherical polynomial to the concatenated lists with their
$\beta_i$-twists. Every translating index is assigned to a labeled
component, retaining the order within each, and the triangular
Jacobian gives the ratio of the normalized discriminants. Suppose that
$v$ splits in $E$, choose a place $w$ of $E$ over $v$, and let
$\xi_w$ be the component of $\xi=\mu/\bar\mu$ at $w$, the determinant
twist on the first component. Put $k=\operatorname{ord}(\xi_w)$; this
is the residue degree of the unramified cyclic algebra cut out by
$\xi_w$ at one field factor over $E_w$. The characters $\beta_i$
remain in the Satake restriction. We take the normalized constant
term, with one block of size $kb_i$ for each such field factor; the
compact and unipotent factors are trivial for the determinant twist.
On each block we apply the cyclic linear unit identity of
Henniart--Lemaire \cite[Theorem~3.2.1]{iitHL} to the spherical test,
with this cyclic extension and its character. In the determinant in the power
basis all unordered cross-pair orbits have length $k$, except the
opposite pairs, of length $k/2$ for even $k$. Thus the remaining sign
is $-1$ raised to the sum of the valuations of the opposite
resultants. This is exactly $C_i$: on units the two denominator
valuations of an exchanged pair agree, and the norm character cancels
their contribution.

\emph{Step 7: inert places.} At an inert place the unramified
character $\zeta_v$ is trivial and Frobenius is a reflection. We remove
the split pairs by a constant term. In odd order there is one fixed
component, whose determinant class is prescribed by the total form. In
even order one type has two fixed components, on which $\nu_i$ takes
the unramified values $a_v$ and $-a_v$, where $a_v^2=\mu_v(\varpi_E)$.
If $d_+$ and $d_-$ are the two determinant valuations, their sum is
even and $\mu_v(\det\phi)$ supplies $a_v^{-(d_++d_-)}$. The remaining
sign $(-1)^{d_-}$ is precisely the unitary sign of two blocks, and the
cross resultant and the embedding twist above give its pinned factor,
by Lemma~\ref{iit:formweights}. Thus the units transfer with the
asserted normalizations.
\end{proof}

\begin{lemma}[One determinant insertion]\label{iit:dihedralmark}
Consider an allocation whose trace form has a rational realization. In
odd order take the unsplit stable term on the child, and in even order
the two stable blocks of the allocation. On the regular test functions
\eqref{iit:dihedraltest} the local distribution on the reference is
\begin{equation}\label{iit:detmark}
            k_v^{-1}e_v\,
            \tr\big(f_v R_v(cg)\mid\cK_v\big).
\end{equation}
Here $g$ lifts the inverse defect, and $\cK_v$ is the full local
arithmetic kernel on the reference form, before any member is tested;
we pass to the chosen member only by evaluating this identity on its
detecting test function. The constant $k_v$ belongs to the embedding
and $e_v$ is the form sign, with $\prod_v k_v^{-1}e_v=1$ for the common
lift.
In odd order it suffices to read this equality of products up to sign
on the selected line.
\end{lemma}
\begin{proof}
We enlarge the reference group and the children by a torus, so that
the inserted element lies in the centralizer and its connected
centralizer is the dual of the enlarged children. We then compute the
ordered transfer factor of Lemma~\ref{iit:column} on the enlarged
groups and compare it with the normalization \eqref{iit:dihedraltest};
the ratio is the constant $k_v$.

\emph{Step 1: the enlarged groups.} Put
$Z=\prod_i\operatorname{Res}_{K_i/F}U_{1,L/K_i}$, and let
$N_Z:Z\to U_{1,E/F}$ be the product of the norms. Its local image is
$\ker\zeta_v$, by Hilbert~90 and cyclic reciprocity, also on split
products. We use the connected groups
\[
\begin{aligned}
 \tilde U&=\{(p,z)\in U(V)\times Z:\det p=N_Z(z)\},\\
 \tilde H&=\{((y_i),z)\in H\times Z:N_Z((\det y_i)_i)=N_Z(z)\}
\end{aligned}
\]
over the reference and over the quasi-split children. The extra torus
puts the inserted element in the centralizer.

\emph{Step 2: the element $g$.} We index the blocks on the first
component by $(i,j)$, $j\in\Z/m$. A lift $s_0$ of $\tau$ takes $j$ to
$-j-i$, with inversion on scalars. With lifts $u_i$ and $w_j$ of
$\tau_i$ and $r^j$, $w_0=1$, put
\[
 \lambda_{ij}=\xi(w_j)^{-1}
  \sqrt{\mu(s_0^2)}\,\frac{\mu(s_0^{-1}u_i)}{\nu_i(u_i)} ,
\]
with one choice of square root. In odd order we simply take
$\lambda_{0j}=\xi(w_j)^{-1}$. In even order
$\nu_i(u_i)^2=\mu(u_i^2)$ gives $\lambda_{i0}^2=\xi(r)^{-i}$ and
$\lambda_{i,-j-i}=\lambda_{ij}^{-1}$, and the two cycles have $m$-th
powers $1$ and $-1$. Choose a common scalar $z_0$ making
$g=\operatorname{diag}(z_0\lambda_{ij}I_{b_i})$ proper, with $z_0=1$
in odd order. Then $[g,((z_0\lambda_{ij})^{-1})]$ is fixed in the dual
quotient, and the extra coordinate excludes block permutations from
the connected centralizer. This gives exactly the group $\tilde H$,
and the inverse defect, in the positive convention, on $\tilde U$.
Rotation gives the induced list, and the prescribed reflections give
its pairing. In odd order the block reversal with identical pinned
internal pairings suffices, since the reflected block signs agree.

\emph{Step 3: the ordered factor.} We verify that the ordered factor
of Lemma~\ref{iit:column} is the one just used. Put $Z_0=\ker N_Z$.
We compare two frames with determinant ratio $d$ and Gram determinant
ratios $a=(a_i)$. Their difference of descent projects to the boundary
of $(d,a)$ in the exact sequence
\[
 1\longrightarrow Z_0\longrightarrow
 \prod_i{\rm Res}_{L/F}\mathbb G_m
 \xrightarrow{\ \mathrm{pr}\ }
 \Big\{(d,a):N_{E/F}d\prod_i N_{K_i/F}a_i=1\Big\}
 \longrightarrow 1 ,
\]
where $\mathrm{pr}(t)=\big(\prod_i N_{L/E}t_i,(N_{L/K_i}t_i)^{-1}_i\big)$.
Indeed we take the ratios of diagonalizing determinants on the first
component, and their inverses times $a_i^{-1}$ on the other. The odd
transport is the inverse transpose with the change of Gram matrix.
Internal coroots and internal pinned permutation lifts have block
determinant one, and the block shuffle, the based reversal and the
external splitting terms are common to the two diagrams and cancel.
This argument keeps the based permutation even for unequal block
sizes.

The character of the boundary is $\mu(d)\prod_i\nu_i(a_i)$. To check
the direction, put $s_+=1$, $s_-=s_0$, $w_{j,+}=w_j$ and
$w_{j,-}=w_ju_i$. By cancellation over the Weil group of $L$, the
pulled-back character cocycle is the target divided by the source of
\[
        M_{j,\pm}=\mu(s_\pm^{-1}w_{j,\pm})\,
                         \nu_i(w_j^{-1}w_{j,\pm})^{-1} .
\]
The image of $M^{-1}$ on $Z_0$ has the ratios $M_{j,-}/M_{j,+}$, which
are precisely the $\lambda_{ij}$ above modulo a common scalar.
Equivalently, changing $\phi$ to $\phi\gamma$ in the orbital integral,
for $\gamma\in U(V)(F_v)$, contributes $\zeta_v(\det\gamma)$, which is
the convention of right frames. This checks the relative square roots,
even at a place with smaller decomposition group.

\emph{Step 4: the opposite roots.} External roots of value different
from $-1$ are asymmetric and take the trivial character. Within an
even cycle only $j$ and $j+m/2$ are opposite. Their unordered field is
$B$ and their directed field is $B'$, since both $\rho$ and $\tau_i$
reverse the direction. We keep the notation of Step~3 of the proof of
Lemma~\ref{iit:dihedral}, take $\kappa\in B'$ anti-invariant over $B$,
and inflate $\theta_i$ by the norm on the directed roots. The product
of the $b^2$ root evaluations is
\[
 \theta_i\big(\mathcal R/(\kappa^{b^2}(\rho D)^b)\big),
\]
since the entries are $(x/x'-1)/\kappa$ for roots $x$ of $\mathrm{ch}$
and $x'$ of $\rho\,\mathrm{ch}$. For the section we use the coroot sums
on the ordered block pairs and the pinned shuffles. The inversion sets
are unions of such pairs and the positive gauge is pulled back from
them, so the comparison cochain on the torus is trivial up to
conjugacy \cite[Proposition~6.9]{iitKal}. On the initial block the opposite pair contributes
the exponent $b$ at every coordinate, giving $\alpha_i^b$. For odd $b$
the argument of $\theta_i$ in the last display is
\[
 \frac{\mathcal R}{Q^{b^2}(q\,\rho q)^b}\,
              (Q/\kappa)^{b^2} N_{L/B'}(q)^b ,
\]
since $N_{L/B'}(q)=q\,\rho\tau_i q=q\,\rho q/\rho D$ for every choice
of $q$, and for even $b$ it is
$\mathcal R(D\,\rho D)^{-b/2}\kappa^{-b^2}N_{L/B'}(D)^{b/2}$. In the
even case the extra factor $\alpha_i(D)^{b/2}$ cancels on changing the
inclusion to $\beta_i=1$ by $\alpha_i^{-b}$, by Hilbert~90. Thus the
ratio of the transfer factor to the normalization of
\eqref{iit:dihedraltest} is a constant $k_v$, independent of the point
and of the torus coordinate.

\emph{Step 5: the constants.} We evaluate these constants on a rational
realization of the trace form. A generic rational self-adjoint $X$
gives an absolutely regular element $(1+\iota X)(1+\bar\iota X)^{-1}$
for $\iota\in E$ with $\iota\ne\bar\iota$; this also works in
characteristic two. Its determinant is used for the auxiliary
coordinate. The stable invariant on the quasi-split group is realized
by the trace form of the top coefficient, as in Lemma~\ref{iit:vector}.
Reciprocity and the rigid product formula
\cite[Proposition~5.7]{iibGlobal} give product one, since the rescaling
was a single global lift. The factors at good places are one by the
unit calculation.

\emph{Step 6: the identity at $cg$.} Finally, the block embedding gives
the identical fixed graded Lie algebra, with the same triples and all
the $\beta_i$ on the varying parameters. We apply
Proposition~\ref{pi:bounded-transfer} on $\tilde H$, using
Lemma~\ref{iit:column}. On the original group the inserted trace
vanishes outside $\det^{-1}(\ker\zeta_v)$ by covariance, and on that
subgroup the integration over the common central kernel cancels its
Haar measure. The lifts project to $g$ and $c$ by
\eqref{pi:transport-3} and simultaneous central branching. This gives
\eqref{iit:detmark} on the original test functions. In the odd unsplit
term we take the sum over the hermitian forms with the prescribed
trace form; their determinant products impose exactly the reciprocity
of the child, by the projection formula for the norm. The possible
remaining choice of a sign on a line will be immaterial below.
\end{proof}
\space

\begin{lemma}\label{iit:allocations}
There are $2^j$ ordered terms for $j$ orbits of Jordan blocks
under $\xi$, after expanding the unitary projector
in odd order. Each has coefficient $2^{-j}$ with the scalar
of Lemma~\ref{iit:sorting} on each twisted linear block.
\end{lemma}
\begin{proof}
\emph{Step 1: restriction orbits.} Restriction of a Jordan block to
$L$ is multiplicity-free. Indeed a
constituent extends to its cyclic stabilizer after rescaling
the generator to have the prescribed power. The remaining
multiplicity is an irreducible representation of a cyclic group.
Inducing
one constituent recovers exactly the orbit of the original
Jordan block under $\xi$. Different orbits therefore have disjoint
supports. On a restriction orbit of length $l\mid m$ the two
conjugate dualities act by $x\mapsto a-x$ and
$x\mapsto a+1-x$ on $\Z/l$. For odd $m$ there is one
fixed position for the first reflection. For even $m$
there are two fixed choices counted with the reflection,
one each for odd $l$ and two for one reflection when $l$ is
even. This includes $l=1$. Choose one fixed constituent
per orbit and place it on the corresponding field.
The pairing restricts nondegenerately by multiplicity one.
For a block of size $b_i$ in even order we correct by the inverse of
the character $\beta_i$ of Lemma~\ref{iit:dihedral}, so the resulting
sign is $(-1)^{b_i-1}$. In odd order $b_0=n/m$ has the required
parity.

\emph{Step 2: the stable terms.} We apply Lemma~\ref{iit:dihedral}.
Each stable unitary term is resolved by subtracting the proper ordered
products from the comparison of Proposition~\ref{iit:puretrace}. For
$l$ Jordan blocks the result is $2^{1-l}$ times the whole identity row,
with the sorting sign. Indeed the coefficient $2^{1-l_+}2^{1-l_-}/4$
cancels the term of each proper assignment in the average over the signs, as
in Proposition~\ref{iit:vectortotal}. In odd order the sum over the
hermitian forms on the single child has the same expansion. The
determinant of the trace form is a fixed rational discriminant times
the norm of the determinant of the child. Once the local trace forms
are isometric, the Hasse product is therefore exactly the reciprocity
of the child, and no extra determinant projector is inserted.

\emph{Step 3: the spectral side.} On the spectral side of the parent
we impose, before filtering, the normalizer equations on the families
fixed by the twist by $\xi$. The
standard character on the even component is invariant under $\xi$
there, also for a $\xi$-fixed Levi family. It vanishes off the Weil
group of $L$, so the spherical comparisons at completely split places
determine it by density. On the children we undo the
$\beta_i$-corrections. The concatenation over the $m$ embeddings from
a chosen constituent is the restriction of its induction. An orbit of
length $l$ occurs $m/l$ times in this concatenation, which is exactly
the number of extensions from its stabilizer. Since distinct orbits
are disjoint, nonnegative multiplicities at unitary incidence force
one choice in each orbit; a dual pair on a proper Levi subgroup would
use an orbit twice. Thus the extraction in Lemma~\ref{iit:filter}
applies to these assignments, using the split translations on all
components with their labeled indices. In even order a child with
$j_i$ Jordan blocks has reversal factor $2^{-j_i}$, and $\sum j_i=j$.
In odd order we expand the unitary answer of the single child on all
$2^j$ signs before identifying complements. Lemma~\ref{iit:sorting}
applies to the resulting blocks.
\end{proof}

\begin{proposition}[One calibrated term suffices]\label{iit:powers}
On the hermitian reference of Corollary~\ref{iit:pick}, the
automorphic operator on the unique copy of the selected tensor product
fixed by $\zeta$ is $\epsilon(g)^{-1}R(g)$, for a lift $g$ of the
inverse defect.
\end{proposition}
\begin{proof}
The idea is to compare the powers of the allocation terms over field
extensions of every degree: multiplicity at most one bounds all these
powers, which forces the terms to be equal, and one term is then
computed by Lemma~\ref{iit:dihedralmark}.

\emph{Step 1: normalization.} By Proposition~\ref{iit:puretrace} and
Lemma~\ref{iit:lines} the multiplicity is one on this tensor product
and at most one on its repetitions over the extensions of Step~2.
Choose cyclic generators $I_v$ on the local irreducible factors of the
tensor product, with $m$-th power one and acting trivially on the
spherical lines outside $P$. Normalize a detecting test function to
read coefficient one for this generator and zero on the other fixed
irreducible representations. For this we use the regular separation
of Lemma~\ref{iit:cutoff} on the norm graph; the twisted trace
vanishes outside its image by covariance. All the fixed irreducible
members of the finite diagonal are included, also when the local order
drops. Denote by $z_t$ the product of the local test values in the
allocation $t$, including its global sorting scalar.

\emph{Step 2: extensions of every degree.} For every $d\ge1$ choose a
separable field extension of degree $d$ by
approximating a product of distinct linear factors at the
places of $P$ and a separable Eisenstein polynomial at a
place outside $P$ of good reduction. Its intersection with any finite
Galois quotient field of the combined monodromy is trivial
by total ramification against unramifiedness. Thus the
arithmetic image is unchanged by closedness and its finite
quotients. This also preserves the restriction orbits,
characters and embedding data included in that image.
The places of $P$ repeat $d$ times. The unramified data stay
unramified even over new branch points. For a conjugate
self-dual pair root number use trace pullback of a global
additive character. On the good complement split conductor
changes cancel in pairs. At inert places the change is by
the determinant restricted to the base, trivial or the
quadratic character since it kills norms. The latter has
global root number one on both fields by the quotient of
the zeta functional equations. Its factors at the split
copies of the places of the old set $P$ already repeat exactly. Thus the
remaining product is one, and the sorting scalar also takes its $d$-th
power.

\emph{Step 3: equality of the terms.} Consequently
$|2^{-j}\sum_t z_t^d|\le1$ for every $d$,
with equality at one. This uses only multiplicity at most one on the
repeated tensor product and character multiplication
of finite order. If the largest modulus exceeded one,
divide by its $d$-th power and pass to simultaneous recurrence
of the maximal phases. The limit would be the positive number
of maximal terms. Hence every modulus is at most one, and
equality at one forces all $z_t$ to coincide.

\emph{Step 4: a rational realization.} In particular every allocation
is nonzero. We justify the rational realization needed for
Lemma~\ref{iit:dihedralmark} only now, \emph{after} this argument. At a
nonzero allocation we take local realizations of the trace forms at
the places of $P$, and integral ones elsewhere. For each child we
record the norm sign of the determinant relative to a rational
reference, multiplied over the local fields of the child at $v$. The
product over the children is fixed by the trace class of the parent
and has global product one. An index with a nonsplit factor can take
either sign, and all others have sign one. If two indices can vary
together at some place, we change both there if necessary. Otherwise
the signs are forced place by place; in this last case we run the
repetition argument again with $\nu_i$ replaced by
$\nu_i\omega_{L/K_i}$ for that index alone. The equality of all the
$z_t$ in both runs gives the same nonzero automorphic operator on
\emph{each} allocation. The ratio for the chosen allocation is exactly
the product of the forced signs, so it is one for each child
separately. The hermitian Hasse principle now gives rational forms on
the children whose trace is isometric to the reference. In odd order
one child already suffices.

\emph{Step 5: the calibrated term.} We apply
Lemma~\ref{iit:dihedralmark} to one such term, using the unsplit one
in odd order. On the calibrated
term \eqref{iit:fixed} gives the sorting scalar
$\epsilon(cg)$. The contribution of $R(c)$ on the selected
line is $\epsilon(c)$ by the projection onto the sign, so the
coefficient relative to $\bigotimes I_v$ is that of
$\epsilon(g)^{-1}R(g)$. If an undetermined sign remains in
odd order, choose the odd-order lift by taking the odd part
of a lift and a power inducing the given generator. Both
operators have odd order, hence that sign is one.
\end{proof}

\paragraph{Quadratic multiplication on Clifford groups.}
Let $\nu$ be the Clifford norm, $\chi$ the scalar multiplier
of the standard list, and $\xi\ne1$ a quadratic self-twist with field
$L$. We use a symplectic standard space
in type B and an orthogonal standard space in type D. Put
$A^o=\{\pm1\}^{k_0}$, $A=A^o$ in type B and
$A=\ker(\prod s_i^{n_i})$ in type D. Let $N_o=1$ in B and
$N_o=2/[A^o:A]$ in D. Before dividing by the common sign write
\[
 A_\xi^\lambda=\{s\text{ a proper isometry}:
               s\Psi^\lambda s^{-1}=\xi\Psi^\lambda\},
          \qquad 1\le\lambda\le N_o .
\]

Choose $\eta$ on $L$ restricting to $\chi$ on the ground
ideles by extension of finite characters as in
\S\ref{iib:partner}. Put $\mu_\eta=\eta^\gamma/\eta$, where $\gamma$ is the
nontrivial automorphism of $L/F$. Pull the group back by the norm
from $L$ on the $\nu$-coordinate, and twist the list by
$\eta^{-1}$ in that coordinate. The extra scalar pair in
the dual now has product one, since transfer of $\eta$
is $\chi$. Modding out the corresponding split scalar
gives the group $(U\times R^1_{L/F}\mathbb G_m)/\mu_2$,
using the vector kernel in D. On the dual the pair $(s,i)$,
$i^2=-1$, lies in the centralizer, since the outer inversion changes
$i$ by the same sign as the discrepancy of $s$.

A Jordan block fixed by $\xi$ restricts to two distinct conjugate
irreducible representations, while a pair restricts to one
irreducible representation twice. This
follows by index-two reciprocity as in the cyclic calculation.
The mutually orthogonal orbits have disjoint restrictions.
On a fixed orbit the two eigenvalues of $s$ are opposite,
$1,-1$ if the two summands are separately nondegenerate
and $i,-i$ if they are paired. On a pair the matrix exchanges
the two copies with two independent signs. For either
prescribed square there are two choices, exchanged by
conjugation by a Jordan block sign. Thus the child lists come from
the $1$ and $i$ spaces, of dimensions $2a,b$ with $2a+b=n$.
In D properness imposes the even dimension on the $-1$
space. The other spaces are recovered by the outer component.
The first child is of the same form type over $L$, with
multiplier $\mu_\eta$. The second is unitary over $F$ after
correcting the conjugate sign. Concretely on the paired
spaces use $(g,g^{-t})$ and the exchange matrix with blocks
$J_b,\ \pm J_b^{-t}$, where $J_b^t=(-1)^{b-1}J_b$ and
the lower sign is negative for a symplectic form. Its
square is $(-1)^b$ in B and $(-1)^{b-1}$ in D.
The correcting character on $L$ therefore restricts to
$\xi^b$ or $\xi^{b-1}$ respectively, by transfer. In D
the first discriminant $d$ satisfies
$\delta=\xi^b d|_{\A_F^\times}$ by the determinant of
the exchange. We use $d=1$ for an empty first child, excluding
a split binary elliptic child. Both embeddings are retained in D,
related by an improper isometry of the parent.

The following lemma is the analogue for the Clifford norm of
Lemmas~\ref{iit:dihedral} and~\ref{iit:dihedralmark}: it writes the
diagonal of the trace with $\xi\circ\nu$ inserted in terms of the two
children, and identifies the local distributions at $s$ on the same
transfers.

\begin{lemma}[The norm-weighted diagonal]\label{iit:normmark}
On the connected pullback by the norm, with the four eigenspaces of
$s$ just described, the regular stable transfers give the diagonal of
the automorphic $\xi\circ\nu$ trace, with coefficient $1/2$ per
nonempty child and per embedding. The local joint distribution of the
children, with the Arthur elements inserted, is the distribution at
$cs$ on the parent, with the common scalar integration and corrections
of product one.
\end{lemma}
\begin{proof}
As in the unitary case, the character $\xi\circ\nu$ kills the terms
of a regular torus unless $L$ embeds in each of its fields, and the
placements of $L$ then sort the fields into the two children
(Step~1). The
pullback by the norm makes the measures and the central laws on the
two sides agree (Steps~2 and~3), and the average over placements gives
the coefficients (Step~4). Steps~5 and~6 check the good places and the
identity at $cs$.

\emph{Step 1: the character on a regular torus.} Write $\omega$ for
the character of ${\rm SO}(V)$ induced by $\xi\circ\nu$, which is
trivial on the scalars. Let $T_E\subset{\rm SO}(V)$ be a regular
centralizer, with algebra of inverse pairs $E/E^+$ and fields $E_j$.
Then
\[
                 \omega(u/\bar u)=\xi(N_{E/F}u)\qquad(u\in E^\times).
\]
Indeed the spin cover of $T_E$ has the cocharacter lattice of even
sum, and on a single pair the flat square root is $u/\sqrt{u\bar u}$;
we multiply the boundaries and corestrict, also in characteristic two.
On the compact rational quotient of the torus this weight therefore
kills every term unless $L$ embeds in every field $E_j$. There are
then two choices of embedding per field. If $L\subset E_j^+$, then
$E_j$ is a reciprocal field over $L$ and contributes to the first
child. Otherwise $E_j=E_j^+\otimes_F L$, which contributes to the
unitary child. The generator and its chosen $L$-actions recover
exactly the ordered matching. In the first case we put $1$ and $-1$ on
the two components, and in the second $i$ and $-i$ on the root and
its inverse, with $i$ on the chosen component. Switching one embedding
multiplies all its paired entries by $-1$. There are no other
possibilities, since the invariant is absolutely regular.

\emph{Step 2: the pullback and the test functions.} For the local
measures put $T_L=R^1_{L/F}\mathbb G_m$, ${\rm SO}(V)^\omega=\ker\omega$
and
\[
 G^+=\{(h,t)\in{\rm GSpin}(V)\times\operatorname{Res}_{L/F}\mathbb G_m:
            \nu(h)=N_{L/F}t\}/\mathbb G_m ,
\]
with $\mathbb G_m$ embedded diagonally as scalars. Its image in
${\rm SO}(V)$ is ${\rm SO}(V)^\omega$, by Hilbert~90 and the norm
equation. For a test function $f$ on ${\rm GSpin}(V)$ we use on $G^+$
the function
\[
  f^+([h,t])=\eta(t)\int f(zh)\chi(z)\,d^\times z ,
\]
which is well defined since $\eta|_{\A_F^\times}=\chi$. On the first
child we integrate along its scalar against $\mu_\eta$, and on the second
we use the unitary test function. The central law is the same on both
sides, since $\eta^{-1}(r/\bar r)=\mu_\eta(r)$; if the first child is empty
we use just this law. The common extended torus projects onto $T_E$ on
points since $\omega|_{T_E}=1$, and the projection to the children is
onto by the scalar quotient and Hilbert~90. Its central measure
cancels in the quotient integration.

\emph{Step 3: stable classes.} In a stable class the lifted orbits are
indexed by the ${\rm SO}(V)^\omega$-orbits. Indeed the lift of a stably
conjugate point is independent of the conjugator, because the extended
torus is commutative. Under conjugation by $x\in{\rm SO}(V)$ the
boundary in $H^1(T_L)$ is the norm class of $\nu(h_x)$, for a lift
$h_x$ of $x$, and the element $(s,i)$ projects to $i^2=-1$ on the
central torus. Thus the relative factor is $\omega(x)$, and summing
these orbital integrals gives precisely the weighted integral over
$T_E\backslash{\rm SO}(V)$, with the restricted Haar measure on
${\rm SO}(V)^\omega$. Central translations add no roots, and the two
based sections agree on the central coordinate. Stable transfer on
$G^+$ therefore respects the central law of Step~2. Compact lifting, a
finite partition on regular charts and scalar integration, in either
order, give test functions on the two children.

\emph{Step 4: placements and masses.} For two placements the quotient
of the inserted elements on the oriented torus is $-1$ on exactly the
switched fields, with trivial scalar. By Lemma~\ref{iit:formweights}
the ratio of their relative weights is therefore the product of the
corresponding norm characters. We evaluate the absolute factors at a
rational reference for each ordering, using the trace models of
Lemma~\ref{iit:vector} with the additional line in type B. A rational
lift exists on the common torus by its description through the
children. Pinned transfer and the coherent rigid pairing have product
one there, by the same product formula as in
Lemma~\ref{iit:dihedralmark}. Thus the $2^r$ placements for $r$
rational fields average to the independent norm-product conditions.
Each nonempty child with $r_j$ fields has stable mass $2^{1-r_j}$, and
the factor $1/2$ per nonempty child gives $2^{-r}$ in total. In type D
the two embeddings exchange the orientations of the parent, and for
each prescribed orientation of the parent exactly one of them works
for each orientation of the child. Reversing the first child changes
the parity on both components. Thus the average over the global
orientations gives the same mass, also when the first child is empty.

\emph{Step 5: good places and the moving place.} At inert good places
$T_L$ is compact, and integral points lift integrally by the
unramified norm equation, so the extended units are the usual units.
At split places we set $t=(\nu(h),1)$, which changes the test function
by the first unramified character of $\eta$ on the norm. Scalar
integration of the spherical identity restricts the Satake polynomial
to the union of the two components and of the unitary list with its
$\chi$-dual mate, since the unipotent radicals are unchanged. For the
unramified comparison in characteristic two we use the fixed regular
copying of Lemma~\ref{iit:formweights}: above $u/\bar u$ the product
of the lifts $u_je_jf_j+\bar u_jf_je_j$ of the planes, for hyperbolic
bases $(e_j,f_j)$, has norm $N_{E/F}u$ and descends under changes of
the pairs, so no division by two occurs. The central norm equation is
smooth, and the two cosets of conjugators are copied by a uniformizer
on a split hyperbolic plane. This gives the spherical comparison on
these enlarged tori. At a completely split moving place we assign
disjoint sets of $a$ indices to each of the first components, and each
remaining index, with either sign, to the unitary list, sorting on
that list; in type D we retain the specified parity of the embedding.
Lemma~\ref{iit:density} gives the normalized orbital value, with ratio
exactly the ratio of the moving discriminants. The distinct absolute
valuations prevent any extra ordering.

\emph{Step 6: the identity at $cs$.} On the group before the scalar
quotient the change of the smooth character is $\eta(t)^{-1}$, which
cancels the factor $\eta(t)$ in $f^+$. The common band sends the
element $(s,i)$ of the centralizer to $s$ on the special group, and
the lifted Arthur element to $c$. By covariance the inserted trace on
the original group vanishes away from the inverse image of
${\rm SO}(V)^\omega$. On that subgroup simultaneous branching
identifies it with the integrated trace at $(s,i)$, and we apply
Lemma~\ref{iit:column} and Proposition~\ref{pi:bounded-transfer}
there. The fixed algebra on the eigenspaces for $1$ and $-1$ is the
pair of isometry algebras with the permutation of the components; on
the paired eigenspaces for $i$ and $-i$ it is the general linear
algebra with the conjugate inverse transpose action. Both triples
restrict, and the polar family carries the same character
corrections. This proves the claimed identity on the very transfers
counted in Step~4.
\end{proof}
\space

\begin{proposition}\label{iit:clifford}
The automorphic $\xi\circ\nu$ trace on the orientation sum is
\begin{equation}\label{iit:oriented}
 \frac1{|A|}\sum_{\lambda=1}^{N_o}\sum_{s\in A_\xi^\lambda}
    \epsilon^\lambda(cs)
    \tr\big(\cK^\lambda(f)R^\lambda(cs)\big).
\end{equation}
Here $\cK^\lambda$ is the global arithmetic kernel at the
orientation $\lambda$. The formula distinguishes the two embeddings
of the even orthogonal child, and all choices of the common scalar
sign are made globally. It holds on the matching test functions and
on the detecting spaces of fixed vectors.
\end{proposition}
\begin{proof}
\emph{Step 1: the fixed families.} We use Lemma~\ref{iit:normmark}
with the untwisted comparisons of Propositions~\ref{iit:puretrace}
and~\ref{iit:spinordinary}. In the trace on the parent only the
$\xi$-fixed families contribute. On such a family the
semisimple character vanishes on the other component, so its
restriction to $L$ determines the entire list. Equivalently, an
irreducible representation fixed by conjugation over $L$ has two
extensions with equal multiplicity, and the others give induced pairs.
Hence the spherical comparisons at completely split places in
Lemma~\ref{iit:filter} suffice on this fixed locus. At unitary
incidence purity recovers the Jordan blocks by successive differences.
A proper Levi subgroup would require a pair of mutually dual partners
or a repetition, and both are excluded. The remaining operator is
automorphic multiplication on the full discrete term, with no degree
determinant.

\emph{Step 2: the stable terms.} We resolve each stable sum by
subtracting the ordered proper pairs from its trace, with
factor $1/4$ on each ordered pair; for a D child we start
with half the full trace. Lemma~\ref{iit:filter} is applied on
the automorphic leaves. Each orbit is used once in the chosen half
over $L$. In fact, on restoring $\eta$ and the block corrections, the
full list is this half together with its conjugate. A
conjugation-fixed constituent has total multiplicity two, and either
member of a two-element orbit has multiplicity one. Thus nonnegative
multiplicities force one representative in the half, even when the
full restriction has repetitions. Write $\chi_L=\chi\circ N_{L/F}$. A
linear Levi pair in the first child would supply its dual times
$\chi_L$, and in the second its conjugate dual times $\chi_L$, since
the parity correction is inverted by conjugation; both would repeat an
orbit. A wrong symmetry would likewise require multiplicity at least
two. For a child with $j'>0$ Jordan blocks the remaining stable term is
\[
                2^{1-j'}\epsilon_{\rm child}(c_{\rm child})
                              X_{\rm child},
\]
using the orientation average in D. In fact a proper
assignment of $j_1',j_2'$ has subtraction coefficient
$2^{1-j_1'}2^{1-j_2'}/4=2^{-j'}$. Its sign is the inserted
sign by \eqref{iit:fixed}. This cancels that assignment
in the average over the signs, leaving the equal empty and full terms.
The induction starts with the character of a torus, with
the same half-trace convention when resolving a binary
orthogonal block. This calculation uses identities on the leaves with
the indicated scalar, independently of
any multiplier formula for the parent.

\emph{Step 3: the coefficients.} If there are $f_0$ fixed Jordan
blocks and $p$ pairs, then
$j_1+j_2=f_0+p$, $k_0=f_0+2p$. The coefficient per embedding
is $2^{-j_1-j_2}$ and the sign is $\epsilon^\lambda(cs)$ by
\eqref{iit:fixed}. In B this is $2^p/|A|$. In D the total
mass for an unoriented pair is
$N_o2^p/|A|=2^{1-j_1-j_2}$. Indeed the $2^p$ choices form a
single $A^o$-orbit. With two orientations the embeddings
exchange the two proper classes, one on each orientation.
With one orientation that orbit either stays one orbit
or splits into two equal $A$-orbits exchanged by an improper
sign. Changing the first child's orientation changes both
components by the same parity. This explains the two equal
weights also when their distributions agree. Conjugation
by $A$ preserves the total insertion. Summing proves
\eqref{iit:oriented} on the matching test functions. To pass to the
detecting spaces of fixed vectors we use regular separation of
characters there. Indeed, outside the local norm kernel the twisted
trace vanishes by covariance, and on it pulling back along the smooth
norm graph reduces it to a sum of characters of the finite-index
restriction, to which Lemma~\ref{iit:cutoff} applies.
\end{proof}

\subsection{Separating orientations}
\label{iit:orientation}

In type D with a fixed vector node, Step~3 of the proof of
Theorem~\ref{iit:classicalall} uses the comparison of multiplicities on
the \emph{sum} of the two orientations on the Clifford reference, at
fixed scalar, on separating tests. The following lemma shows that this
sum suffices. A weak sum that also identifies distinct irreducible
representations requires the extra check at the end of Step~3 of its
proof.

\begin{lemma}\label{iit:two}
For the member constructed in Proposition~\ref{iit:swap},
the orientation sum and \eqref{iit:oriented}
suffice for the individual comparisons in
Lemma~\ref{iit:onegraph}.
\end{lemma}
\begin{proof}
\emph{Step 1: conjugate triples.} If the member has nonzero joint
fiber at a second orientation,
their local triples are properly conjugate at every place.
To see this use the swapped description at the places where
it was used, applying interchange to both orientations.
Support first identifies the semisimple parameter. The second
lowering lies in the closure of the first orbit,
by support of the intermediate extension for the matched
member. The two orbits have equal dimensions by the improper
identification. The boundary of each connected orbit is
of smaller dimension. Thus the lowerings are properly
conjugate. The graded triples are then conjugate by the
unipotent radical of the stabilizer. On removing this
grading, the remaining real weights determine the other
triple. On each bounded type subtract the largest Jordan blocks,
or use uniqueness of the open orbit of compatible raising
operators in degree two by surjectivity of the bracket
from degree zero. The latter statement follows on each
irreducible triple summand. Hence the full pairs agree.

\emph{Step 2: the improper identification.} The resulting improper
self-identification $t_v$ centralizes
the local system with both triples. Its action preserves
the chosen character since this character was defined on
the full isometry components. In particular for the transported
element $s$ the change is $t_v s t_v^{-1}s^{-1}$ in the proper
centralizer group. Its evaluation is one since conjugation by $s$
preserves the full character, even on the improper component.
This is a computation with the central sign retained on
the vector band. It proves equality of the two normalized
arithmetic operators on the chosen tensor whenever both
orientations contribute.

\emph{Step 3: the automorphic side.} If the second joint fiber is
zero, its automorphic contribution
is zero by \eqref{iib:column}. Otherwise improper transport
fixes the chosen tensor by the matched description
and the preceding invariance. A rational reflection on
the quadratic reference exchanges the two Langlands parameters,
so their automorphic multiplicities on this type agree. The sum therefore gives one at the specified orientation.
For a weak test on the local outer orbit the same
argument first discards by \eqref{iib:column} each reflection
with zero joint fiber. Any remaining reflection fixes the
matched member by the local argument above, after the
possible simultaneous global reflection. Thus one may
use the weak sum if it counts the resulting orbit once per Langlands parameter, with the orbit normalization of
Proposition~\ref{iib:orientation}.

On a detecting space of fixed vectors remove the same smooth
implementation
on each copy. The automorphic scalar on each is a root of unity
after the same finite-power normalization. Equation
\eqref{iit:oriented} makes their sum equal to the sum of
one or two copies of the same arithmetic scalar. Equality
in the triangle inequality gives that scalar on each.
Nothing here uses a rational reflection on a vector algebra
of nonzero Brauer class.
\end{proof}

\subsection{The classical comparison}\label{iit:scope}

We now combine the preceding calculations into the comparison for the
classical factors that Part~IV uses (\S\ref{iib:starts}).

\begin{theorem}[Classical multiplier comparison]\label{iit:classicalall}
Let the factor be of outer type A, of type B or C, or of type D with a
fixed vector node, over its inducing field, and let $M$ be an aligned
z-extension, at the central lattices and on the inner form of
\S\ref{iib:product}. Then the automorphic and arithmetic modules on
$M$ are isomorphic, compatibly with the actions of the multipliers
preserving the list. In particular, for every $y\in Y$ the isolated
trace $\Theta_{\alpha,y}$ equals \eqref{iib:cosettrace} at every
detecting level. For several factors the comparison descends to any
one common graph.
\end{theorem}
\begin{proof}
The comparisons of multiplicities on the isometry groups, obtained
before any use of the multiplier formula, are
Propositions~\ref{iit:puretrace}, \ref{iit:spinordinary},
\ref{iit:unitaryinner} and~\ref{iit:vectortotal}. The proof shows how
little of the trace with a multiplier inserted has to be computed on
an individual member: in type B the whole inserted trace is known
(Step~1); otherwise it suffices to have an independent total on the
target (Step~2) and lower bounds from one member on a reference form
(Step~3), which together give equality (Step~4).

\emph{Step 1: type B.} In type B we take the general spin
z-extension. A multiplier character preserving the list is quadratic,
since the Clifford norm is the square on the scalars. For the identity
we use Proposition~\ref{iit:spinordinary}, and for every nontrivial
one Proposition~\ref{iit:clifford}. Translating the summation by $c$
in $S_{\tau_0}$ gives exactly \eqref{iib:cosettrace}: the two central
lifts give equal terms and the denominator counts them both, and the
sign is its own inverse. This proves the comparison of the actions, by
Theorem~\ref{iib:transport}.

This step uses the general spin z-extension. For another aligned
z-extension $M'$ we take as the targets $G_i$ of \S\ref{iib:graph} the
group $M'$ itself and its required cyclic graphs, all with the same
simply connected derived group, and we use the spinor extension as the
ambient group $M$ of that construction. Lemma~\ref{iib:lift} supplies
the torus characters for their prescribed parameters, on common
refinements of the central lattices. Proposition~\ref{iib:graphprop},
applied to the equivariant comparison just obtained on the spinor
extension, shows that its restriction to the invariants of each $X_i$
intertwines the actions on the graph after tensoring by the same
$\lambda_i^0$. The projection to $G_i$ has induced central kernel, so
pullback detects multiplicities on $G_i$. This gives the comparison of
multiplicities on $M'$ and on its cyclic graphs, and
Theorem~\ref{iib:transport}, now with $M'$ as the ambient extension,
gives the comparison of the actions on $M'$.

\emph{Step 2: the total.} For each remaining target we first obtain
the independent total \eqref{iib:total} by
Proposition~\ref{iib:lower}, from the comparison of multiplicities on
a compatible central form of that \emph{target}. If both orientations
in D remain together, we take the sum of these totals; the translation
calculation in that proposition is additive and uses the same smaller
group on both. The lower bounds are proved separately at each
orientation. It suffices to prove them on $M$ and on the graph of each
cyclic generator, since in the notation of Lemma~\ref{iit:onegraph}
the subgroup needed is contained in $X_{G'}\langle y\rangle$.

\emph{Step 3: the lower bounds.} For a unitary factor we take the
hermitian reference of Corollary~\ref{iit:pick}, also when the target
has division places. Its selected member occurs once, and
Proposition~\ref{iit:powers} identifies the automorphic determinant
action there. Thus Lemma~\ref{iit:onegraph} forces a copy of the sign
dual in the common coefficient for every tested finite family. In type
C we take $G'=U$ on the split reference; here $X_{G'}=Y$, and the
selected line alone suffices. In type D with a fixed vector node we
take the quadratic Clifford reference with the Hasse classes of
Proposition~\ref{iit:swap}, and apply Lemma~\ref{iit:two} to the two
possible orientations in Proposition~\ref{iit:clifford}. This gives
exactly the one test of the action required in
Lemma~\ref{iit:onegraph}. These constructions in types C and D use
\eqref{iit:parity} or the test \eqref{iit:oddtest}.

\emph{Step 4: equality.} The lower bound on each smaller multiplicity
and the equality of their finite sum imply equality on every tested
graph, by Proposition~\ref{iib:lower}; this also separates the two
orientations of the target in D. Theorem~\ref{iib:transport} gives
full equivariance.

\emph{Step 5: failure of the test.} If \eqref{iit:oddtest} fails,
there is an odd-dimensional Jordan block of odd length, the scalar can
be removed, and there is just one orientation in D. For a split vector
algebra we apply Corollary~\ref{iit:emptydivision}, and for a nonempty
set of division places Proposition~\ref{iit:returned}. The comparisons
of multiplicities used there at both ends are the propositions named
at the beginning of this proof, over the given and over the auxiliary
field, and on linear groups it uses Theorem~\ref{iit:linearall}. In
particular that proof does not use the present theorem at the enlarged
rank.

Corollary~\ref{iit:emptydivision} and Proposition~\ref{iit:returned}
give the equivariant comparison on the z-extension of
\S\ref{iit:stabilizers}, with its central coordinates. For another
aligned z-extension $M'$ we argue as in the last paragraph of Step~1,
with that z-extension in place of the spinor extension as the ambient
group of \S\ref{iib:graph}, and with $M'$ and its required cyclic
graphs as the targets. These groups have the same simply connected
derived group, Lemma~\ref{iib:lift} aligns the torus characters,
Proposition~\ref{iib:graphprop} restricts the equivariant comparison
to the invariants of each $X_i$, and pullback through the induced
central kernels detects the multiplicities on the targets.
Theorem~\ref{iib:transport}, with $M'$ as the ambient extension, then
gives the comparison of the actions on $M'$.

\emph{Step 6: several factors.} Finally we use Shapiro's lemma for one
tuple (Proposition~\ref{iid:induce}) with the aligned characters. The
equivariant identifications are tensored \emph{before} restricting to
the subgroup of the common graph; its single invariant projector then
intertwines, by Proposition~\ref{iib:graphprop}. This proves the
assertion also for a graph coupling distinct factors.
\end{proof}
\space
\subsection{The quaternionic case}\label{iit:return}

In this subsection the characteristic is odd, the vector algebra has a
nonempty set of places at which it is a quaternion division algebra,
and the scalar has been untwisted to one. In D there is an odd-dimensional
Jordan block of odd length. We work with the isometry group or the specified pullback by a torus of
its proper similitude group. We give details of the two ends of the
argument of Lemma~\ref{iib:oddreturn}: the signs available on the
quaternionic form (Lemma~\ref{iit:binary}) and the raising of a
length by a pole of an Eisenstein series (Proposition~\ref{iit:pole}).
At increased rank we use only comparisons of multiplicities and
independent tests on reference forms.

\paragraph{Available signs.}
We use the signs of the full isometry group before imposing properness.
For a fixed bounded self-paired Weil type with determinant
coordinates, write $\mathcal R$ for its diagram of rectangles $(a,b)$.
The graded space is orthogonal on integral grades or
symplectic on half-integral grades. Write $\delta=1,0$
respectively. Let $D_{\mathcal R}$ be the elementary binary group
with one determinant per distinct rectangle. We specify
the two local facts used below.

First, each irreducible representation of the full isometry group contributes
a line or zero by Lemma~\ref{iit:lines}.

Second, take point evaluations on graded segments as basis.
By \eqref{pi:marked-characters-2} the normalized conormal
row $m_{\mathcal R}$ has first term its lowering with coefficient one.
Every other term has strictly larger sum of cubed segment
lengths than $\sum_{\mathcal R} ba^3$. Its transpose Euler Fourier
transform $\Phi m_{\mathcal R}$ has sum at least $\sum_{\mathcal R} ab^3$.
Indeed take the trace norm on the defining space. A segment
of length $a$ contributes $(a^3-a)/12$ and total length
is fixed. We use classes of orbits modulo reflection as in
\S\ref{pi:marked-characters-s2}, so the two conormal bases
remain integral unitriangular after fusion.

For a reflection on one copy of each rectangle of a
subset $T$, \eqref{pi:marked-characters-5} before the
stalk change of basis gives
\begin{equation}\label{iit:markedcolumn}
                       m_{\mathcal R\setminus T}\otimes m_T
\end{equation}
over the common ring of paired segments. Indeed the fixed
Lie calculation splits into these two factors. On a centered
multiplicity the determinant records the parity of the
selected multiplicity. The combined multiplicity and this
parity give exactly the stalk test on the full orbit.
Paired segments have connected stabilizer. Fourier inversion
on the determinant characters and the triangular change to
intersection extensions are invertible and independent of
the insertion. The shift is the ambient orbit shift, so
multiplication by the Arthur involution only rescales
each character row by a fixed sign.

\begin{lemma}\label{iit:binary}
The available characters affinely
span $D_{\mathcal R}^\vee$. All characters occur if the interval
vectors of the distinct rectangles are independent modulo
two. The interval for $(a,b)$ has the centered lengths
$|a-b|+1,|a-b|+3,\ldots,a+b-1$.
\end{lemma}
\begin{proof}
\emph{Step 1: the point ring and $\Phi$.} Multiply point columns by
orthogonal direct sum. This is
a polynomial ring on pairs $u_{ij}$ of noncentered segments
of boundaries $i>j$ and centered segments $x_i$ of boundaries
$i,\bar i$, where $\bar i=-i-\delta$ and $i>\bar i$.
Segments have length $i-j$ and top grade $i-(1-\delta)/2$.
Put $u_{ij}=u_{\bar j,\bar i}$,
$u_{i,\bar i}=x_i^2$, $u_{ii}=1$ and $u_{ij}=0$ for $i<j$.
The paired subring uses the squares as independent variables.
Write $U_0=(u_{ij})$ and
\[
 n_{ab}=(a+b-1-\delta)/2,\quad I_{ab}=[n_{ab}-b+1,n_{ab}]\cap\Z,\qquad
 \mathfrak d_{ab}=\det(u_{i,\bar j})_{i,j\in I_{ab}} .
\]
On pairs $\Phi$ is multiplicative and takes $u_{ij}$ to
$(-1)^{i-j}(U_0^{-1})_{ij}$. Indeed scale isotropic halves
inversely. Euler localization leaves the linear chain and
the complement. On one chain successive cuts give all
partitions into consecutive segments, with sign minus for
each retained nonzero arrow. This is triangular inversion.
On arbitrary orthogonal sums multiplicativity holds modulo
two. Negate the first summand. Off the fixed set a free
involution gives even compact Euler characteristic, and the
fixed points are block diagonal. For the two pairings the
Euler value at zero minus the value at one multiplies
under convolution, by partition at zero and one and
$\chi_c(\mathbb C\setminus\{0,1\})=-1$. This proves the
assertion for the Euler Fourier convention up to the
irrelevant sign.

\emph{Step 2: the square of $m_{\mathcal R}$.} One obtains in the
point ring
\begin{equation}\label{iit:double}
                     m_{\mathcal R}^2\equiv\prod_{(a,b)\in \mathcal R}\mathfrak d_{ab}
                                                \pmod2 .
\end{equation}
Indeed every nonzero determinant monomial has $b$ paired
lengths with sum $ab$, allowing zeros. Strict convexity gives
the first bound, with equality only on the reversed
permutation, the doubled lowering. The complementary minor
formula on the block $[\bar n_{ab},n_{ab}]$ of size $a+b$ takes this
minor to $\mathfrak d_{ba}$ up to sign. This gives the second bound.
Both bounds add under paired multiplication. The square
on the left has the doubled leading term and satisfies the
second bound by multiplicativity modulo two. Uniqueness
survives reduction, since the basis is unitriangular and
the disjoint bounds concern its indices. Only Euler numbers
are being reduced.

\emph{Step 3: distinct prime factors.} We show that the minors
$\mathfrak d_{ab}$ of distinct rectangles are distinct primes of the
paired polynomial ring over $\F_2$, in which the diagonal variables
$x_i^2$ are independent indeterminates. Suppose first that $a\ge b$.
Then $I_{ab}$ lies on the centered side, and $\mathfrak d_{ab}$ is a
principal minor of the generic symmetric matrix $B=(u_{i,\bar j})$
there. Such a determinant is irreducible, by induction on the size.
For size one it is an indeterminate. For larger size it is linear in
the last diagonal variable, with coefficient the determinant of the
preceding principal block $B'$, which is prime by induction. This
coefficient does not divide the constant term: for
$B'=\operatorname{diag}(0,1,\ldots,1)$, with the last column coupled to
the first coordinate alone by the entry one and with last diagonal
entry zero, the whole determinant is one. The linear polynomial is
therefore primitive, and it is irreducible by Gauss's lemma. The
complementary-minor identity and the polynomial involution
$U_0\mapsto U_0^{-1}$ give the same assertion for $a<b$. For any given
finite list only a finite interval of indices is needed.

The primes of distinct rectangles are distinct. Setting all
noncentered pairs to zero turns $\mathfrak d_{ab}$ into the product of
the $x_i^2$ over the interval of centered lengths from $|a-b|+1$ to
$a+b-1$, whose endpoints recover the unordered pair $\{a,b\}$. It
remains to distinguish $(a,b)$ from its strict transpose. Take $a>b$
and let $i$ be the least index in the shorter minor. If $\delta=1$,
the minimum centered index is $0$ and $i>0$; inverting the triangular
block matrix with diagonal blocks $A$ and $A^t$ on the two halves, in
reflected coordinates, sends $B$ to $A^{-1}BA^{-t}$ in characteristic
two, and we put $B=1$ and $A^{-1}=1+tE_{i0}$. If $\delta=0$, the two
halves have the extra middle index zero; with $u_j=u_{j0}$ block
inversion sends $B$ to $A^{-1}(B+uu^t)A^{-t}$, and we take $A=B=1$ and
$u=te_i$. In both cases the two minors take the values $1$ and
$1+t^2$; in the first case the added coordinate lies outside the
minor. Thus all ordered rectangles give distinct primes.

\emph{Step 4: parity and the character table.} Let $R$ be the paired
ring and $\widetilde R$ the point ring. The monomials
$\prod_{i\in I}x_i$, for subsets $I$ of the centered indices, form a
basis of $\widetilde R$ over $R$. For a nonempty selection $T$ of
distinct rectangles, \eqref{iit:double} and Step~3 show that $m_T^2$
has odd valuation at every selected prime, so $m_T$ does not belong to
$R$. After extension to the fraction field of $R$, a basis coordinate
of the second factor of \eqref{iit:markedcolumn} other than the unit
one is therefore nonzero, and the first factor is nonzero by
\eqref{iit:double}. The identity column has only the unit coordinate
in the second factor, so the selected column is not proportional to
the identity column. The same argument modulo two excludes
proportionality in characteristic zero: proportional sign columns have
ratio $1$ or $-1$ on any nonzero character row, and the integral point
columns would then coincide modulo two. A proper affine subspace of
the binary dual would give exactly such a constant sign at an element
other than the identity. This proves affine spanning.

For the stronger assertion we retain only the centered
specialization. There the square in \eqref{iit:double} is the square
of a monomial with coefficient one. Since Frobenius is injective on
the point ring, the specialized column is precisely that monomial
modulo two. The total monomial is fixed, and its parity in the second
factor is the sum of the selected interval vectors. If these vectors
are independent, different selections occupy different basis
positions, so the columns are independent modulo two and hence in
characteristic zero. Since the character table is invertible, no
character row can be missing.
\end{proof}

For the original list, restrict the available characters at
each factor to the global signs. Write $V_f$ for the span of
their differences and $V=\sum V_f$. The desired sign must
first belong to the affine span of the global products.
If this fails, any argument for vanishing on other forms
must check their supports too. If it holds, choose a finite
list of factors generating $V$, with all exceptional places.
Choose a fixed baseline character at each selected place, and a basis
of $V$ consisting of differences relative to these baselines. On a
field split at these places of degree at least $\dim V$, one can then
use one copy per basis element: express the required difference as a
sum of basis differences, each realized on its own copy. This realizes
the line on the repeated list provided the sign and baseline
are repeated with the same power. Alternatively on the
original field, take final lengths $E_i$ larger than twice
the largest Deligne length with pairwise gaps larger than
twice that bound. The intervals for different $E_i$ are
disjoint and those for a fixed $E_i$ strictly nested for
distinct $a$. Lemma~\ref{iit:binary} gives arbitrary signs
on each factor. On either field, occurrence on the reference follows
from Proposition~\ref{iit:puretrace}, and the independent total on the
inner form from Proposition~\ref{iit:vectortotal}. The support
condition is verified in \S\ref{iit:repeat}.

\paragraph{Raising a length.}
For the Jordan block $T[e]$ let $\Delta$ be the primitive linear cusp
of reduced size $rk$, $r=\dim T$, with diagonal $T[k]$.
Lemma~\ref{iit:primitive} proves, independently of the present
argument, that $k=1$ or $2$, that all cuspidal terms of this bounded
type use this length, and that crossings of two copies at real
differences $>k$ are regular. We give the analytic details needed on
the groups and their rational Levi subgroups. We use the rational
continuation and the constant term formula
\cite[\S\S6,9, especially (6.17)--(6.18)]{BL}.

We first extend the criterion of Proposition~\ref{iia:point} for
square integrability to the Laurent coefficients of the Eisenstein
series, whose poles need not have order bounded uniformly in the
level. At a fixed level and central lattice, we use the finite
$R_o$-modules of compactly supported sections of
Lemma~\ref{iia:reduction}, for the spherical Hecke algebra $R_o$ at
one good place $o$. A pole of order at most $d$ on an individual
rational germ gives a negative Laurent part annihilated by the $d$-th
power of the spherical maximal ideal, as one sees by multiplying the
eigenvalue equations. We specialize modulo that power. The modules are
still finite-dimensional, and the commuting degree shifts on each
normalized constant term give finite exponential polynomials,
including their polynomial factors at repeated roots. The proof of
Proposition~\ref{iia:point} works in this quotient: the noncontracting
blocks must pair to zero by the escaping test functions, and
conversely on the other blocks the polynomials times strict powers
have summable squares on the finite cover by orthants. This proves the
criterion for these Laurent coefficients without a uniform bound on
the order of the poles across levels. For the cuspidal version,
suppose that a prohibited exponent occurs. We project to it and take a
nonzero cuspidal term on a refinement of its Levi subgroup; such a
refinement exists by continuing proper constant terms until
cuspidality. Transitivity keeps the ray and its exponent, and the two
half moduli multiply to the normalized one. This proves that testing
all cuspidal flags and translates suffices. The argument does not use
the automorphic realization of any Arthur parameter.

We add a hyperbolic pair with first half of reduced size $rk$.
Induce with first shift $s$ and multiplier correction
$|\operatorname{mult}|^{-rks/2}$. The reversed old
coefficient acquires the character $(\det T)^k$ of the
multiplier, trivial on the isometry group. This follows
by reversing $g$ to $\operatorname{mult}\,{}^*g^{-1}$.
Work at common central lattices on which this character is trivial.

\begin{proposition}\label{iit:pole}
If each other length is at most $e$ or sufficiently far above $e+2k$,
each old
discrete realization has a nonzero simple-pole image at
$z=(e+k)/2$, discrete at the list replacing $T[e]$ by
$T[e+2k]$. The assertion is for a noncolliding new segment.
\end{proposition}
\begin{proof}
\emph{Step 1: the exponent argument.} On a linear coefficient
choose the largest real prefix slope among all normalized
cuspidal flags and translates, using reduced sizes as weights.
Take the shortest prefix attaining it and project its central
exponent, killing polynomial dependence by finite differences.
After removing this slope the first coefficient is discrete,
since every proper prefix has strictly smaller slope by transitivity.
To keep a prescribed good list first isolate its joint
generalized character. In the second coefficient no larger
slope is possible, by adjoining a prefix to the first one.
Induction thus partitions a linear list into centered segments
shifted by at most the maximum, by Theorems~\ref{iia:forward}
and~\ref{iit:linearall} on the linear Levi subgroup. Apply this to a
cut of the old discrete
coefficient. Every initial union of old blocks is a union
of negatively shifted centered segments, since every prefix
in its first factor has negative sum by the discrete
criterion. On a putative growing term of a negative Laurent
coefficient the same maximizing argument produces a nonempty
prefix consisting of centered segments of a single positive
shift $a$. Exponent projection and finite differences only
use entries already present in the original terms.

\emph{Step 2: the growing prefix.} In the cuspidal constant term the
new block is inserted
whole with sign $+$ or $-$ into the ordered old blocks.
A proper cut of the new cusp vanishes, and proper last
induction dies on cuspidal projection. Minimal signed
representatives preserve the positive old roots and hence
the old order and signs in the quaternionic chamber.
In particular its last sign is constrained by the root
on the final reduced two-plane. The positive insertion
uses just linear crossings with the preceding blocks.
The growing prefix must contain the positive insertion.
Every old bounded type different from $T$ would have
negative total there, which is impossible. Absorb unitary
phases in the bounded systems. All weights of $T$ are in
one translate of $\Z$ fixed by symmetry, so negative
segment centers are at most $-1/2$ and $a\ge1/2$.

Put $u=z+(k-1)/2$. If an old block at shift $x$ has
$z-x\le k$, the old maximum $M$ in this prefix is at
least $u-k$. Reflect in its negative center and then
in $a$. This gives $u\ge M+1+2a$. Thus $k=2$, $a=1/2$.
Counting copies of $T$, the new total $N$ satisfies
$N/2\le2z-(N-2)/2$. The segment reaching $u$ has length
$2z+1$, so equality holds. The old minimum is then
$1-u=-(e+1)/2$. This is impossible by the following
endpoint test.

\emph{Step 3: the endpoint test.} At a good split place realize the
old irreducible spherical representation
as a subquotient of induction from the strictly negative
pieces of its centered unramified segments and the zero
weights on the residual group. Each piece is a determinant
character with the appropriate mean exponent. Equality of
the spherical parameters suffices. In D the odd summand
gives a middle eigenvalue $1$ or $-1$ permitting either
orientation. In the normalized geometric lemma the indices
of each source block increase in the order
$1,\ldots,n,-n,\ldots,-1$ by positivity on differences.
A negative entry in an initial target union is unflipped
and all earlier indices of its source block are present.
Consequently a negative minimum is an old negative endpoint.
The value $-(e+1)/2$ would require old length $e+2$.
This is excluded. We have proved $z-x>k$ for every
crossed block. Regularity of these crossings, also for
finite jets, rules out such a growing pole term.

\emph{Step 4: discreteness and simplicity.} Thus every coefficient of
a negative Laurent power has weak decay. Equality
on a proper ray gives a unitary constant-term component on
a proper Levi. Take a minimal such Levi and remove generalized
degree dependence. Every further proper cut decays strictly
by transitivity and minimality, giving a discrete Levi
occurrence. Its Langlands parameter from Theorem~\ref{iia:forward} contains a paired summand
in the standard list, impossible in the new elliptic list.
The two added end segments have precisely the weights of
the extended segment. Thus negative coefficients are
square integrable and discrete by their finite spherical
orbit. A higher pole gives a length-two Jordan chain for
a normal spherical operator with nonzero eigenvalue
derivative. Such an operator exists by taking a power sum
on the standard list. The variable part is a nonzero
power sum of $T$ times the centered $k$-sum and
$q^{ms}+q^{-ms}$ for some $m>0$. Some power sum is
nonzero by Newton identities. This proves simplicity.

\emph{Step 5: the residue is nonzero.} Finally write $E_k$ for the
centered weights of $[k]$.
Off a finite exceptional set $P$ the unnormalized reversing
integral has scalar
\[
 \prod_{i\in E_k,j}
 \frac{L^P(s+i-(b_j-1)/2,T\otimes T_j)}
      {L^P(s+i+(b_j+1)/2,T\otimes T_j)}
 \ \frac{L^P(2s,\wedge^2(T[k]))}
          {L^P(2s+1,\wedge^2(T[k]))}.
\]
This is the spherical product on the tensor and exterior
square parts of the dual radical, telescoped along each
old segment. Denominators and exterior-square arguments
are above one. The least tensor numerator argument is
$1+(e-b_j)/2$. For $b_j\le e$ the single pole at one
comes from the chosen segment and lowest shift. For the
longer Jordan blocks choose the gap so that even the largest
argument lies to the left of the real parts of all zeros
and poles of those finitely many partial rational functions.
In particular no nonvanishing at $1/2$ is needed.

In the inducing constant term project the first block to
the reversed cusp at shift $-z$. An old first cut with
this list would have minimum $-u$, requiring old endpoint
$e+2k$ by the same test. The identity term has positive
shift. The projection is regular on a germ by interpolation
on the finitely many different characters, keeping their
jet orders. Thus the reversal is alone. At omitted places
a section on the open cell with a compact bump gives the
chosen inducing vector times a nonzero volume. The integral
factors on these vectors first in the convergent chamber
by induction in stages and compact averaging, then by
continuation. Rational Levi transport is injective on the
given realization. This gives a nonzero pole on each such
copy. It also excludes a pole of an omitted local reversal
by testing any one entry and using bumps elsewhere.
\end{proof}

Choose the terminal lengths backwards in decreasing initial
order, in the progressions $e_i+2k_i\Z_{\ge0}$. For a later Jordan
block only finitely many steps up to its chosen
endpoint must be protected by the earlier, larger lengths.
Apply Proposition~\ref{iit:pole} in forward order. Character
multiplication on the old multiplier commutes with the
construction because the unipotent radical and the new
linear factor have multiplier one and the rational Weyl
element has trivial character. This proves equivariance
of the pole maps, including on an individual eigenline.

To apply Lemma~\ref{iib:oddreturn} one must carry a
\emph{fixed} constituent through this construction and
calibrate the same translation at the two ends. We now
give the stabilizer and repetition arguments.
\space
\subsection{The stabilizing translations in the return}\label{iit:stabilizers}

We keep the setting of \S\ref{iit:return}, allowing also an empty set
of division places in this subsection. In this subsection $H$ denotes
the isometry group in C and the general spin group in D (not a dual
group).
We use Propositions~\ref{iit:spinordinary} and~\ref{iit:vectortotal}
on the given form, also at increased ranks. They give the comparison
of multiplicities at the single Langlands parameter, with the scalar
fixed.
In D there is one orientation and the action factors
through the special vector group after the scalar twist.
Write $d:M\to L$ for the quotient of $M$ by $H$.
In C it is the usual multiplier to $\mathbb G_m$.
In D, for the discriminant algebra $E$, use the central
coordinates $(a,x_+,x_-)$ of
$\mathbb G_m\times\operatorname{Res}_{E/F}\mathbb G_m$
on the vector and two half-spin weights, in this order.
Then
\[
 L=\operatorname{Res}_{E/F}\mathbb G_m,\qquad
 d(a,x_+,x_-)=(a x_+/x_-,a x_-/x_+).
\]
Indeed the two characters kill the embedded spin center
by the half-spin weight relations. Adjoin the character
$x_+x_-/a$ in rank even, $x_+x_-$ in rank odd.
These three generate the lattice killing that center,
by determinant four. The last character restricts to
the square on the diagonal line $(1,z,z)$, which meets
the derived group in the vector kernel. This gives
$\ker d=H$. On the vector quotient the multiplier is
$u(l)=N_{E/F}l$, by $a^2$ on the center. In C put
$u(l)=l$. These calculations apply on inner forms
since they concern the center and the identified root
datum. The square of any $l$ lifts centrally, using
$a=Nl$ and $x=l$ in D, the scalar $l$ in C.

Write $S$ for the proper global signs, modulo the common
sign in D. These are all the symmetries here by the
odd-dimensional layer test following
Proposition~\ref{iit:swap}. In particular $Y$ acts
through $L$ and has exponent at most two. At $v$ let
$A_v$ be the proper isometry components of the joint
parameter, retaining the common sign. For signs $r$
write $W_r^-$ for the negative space. Put
\[
 b_v(r)(l_v)=\det(W_r^-)(u(l_v)),\qquad
 L_{G',v}=\bigcap_{r\in A_v}\ker b_v(r).
\]
The determinant is read by reciprocity. This is the
local defect. In the Clifford cover a volume on the
even-dimensional negative space is conjugated by the
determinant there. Pull back by the multiplier just
computed, using the dual inclusion from the vector
similitude quotient in D. The common sign then gives
the discriminant on a norm. This proof works also for
components of the diagonal and of a single lowering.
Let $L_{G'}$ denote the adelic intersection of these
conditions and $\Sigma_{\rm div}$ the set of division places.

For $r\in\{{\rm aut},{\rm ar}\}$ let $V_r$ be the automorphic and
arithmetic modules on $M$ of \S\ref{iib:graphact}, the arithmetic one
after the initial $S_1$-selection, and write $A_y$ on both sides for
the operator of $y\in Y$ described there. The \emph{multiplier-invariant
space} $V_r^Y$ is the image of the projector
$|Y|^{-1}\sum_{y\in Y}A_y$. For an irreducible representation
$\varrho$ of $H(\A)$, its multiplier-invariant multiplicity space is
$\Hom_{H(\A)}(\varrho,V_r^Y)$.

\begin{proposition}[Trace support]\label{iit:commutator}
Fix an irreducible representation $\varrho$ of $H(\A)$ occurring in
$V_{\rm aut}^Y$ or $V_{\rm ar}^Y$. At a stabilizing $m$ with $l=d(m)$
annihilating $Y$ globally, the traces of $m$ on the two
multiplier-invariant multiplicity spaces of $\varrho$, after removal of
a common smooth implementation on $\varrho$, vanish unless
some $s\in S$ satisfies
\begin{equation}\label{iit:support}
 b_v(r)(l_v)=
 \begin{cases}
  (-1)^{\dim(W_s^-\cap W_r^-)} & v\in \Sigma_{\rm div},\\
  1 & v\notin \Sigma_{\rm div}
 \end{cases}
 \quad(r\in A_v,\ \text{all }v).
\end{equation}
Here commuting signs are used on a decomposition refining the global
Jordan blocks. The proof uses Theorem~\ref{iim:comparison} on one form
only.
\end{proposition}
\begin{proof}
\emph{Step 1: the commutator.} The right side is the commutator on the
joint fiber.
In fact the two volumes commute up to the displayed sign
in the spin kernel, acting by the vector Brauer character.
An odd-dimensional joint rectangle cannot be repeated at
division on a nonzero coefficient. Rotation on two copies
lifts a full turn to the covering sign, putting it in the
connected preimage, impossible at genuine weight. Thus
the odd intersections do not depend on bases. This action
is computed before restricting at an extra logarithm.

\emph{Step 2: a graph.} Remove a common smooth implementation on
$\varrho$ and
write $\mu(m)$ for the remaining action on its multiplicity
in the whole arithmetic kernel. For a graph with
subgroup $X$ on which $m$ lifts, the multiplicity trace
is a linear combination of
\[
                  \tr\big(\mu(m) R(s)\big),\qquad s\in S_X .
\]
Indeed take all rows on $M$ meeting $\varrho$.
There are finitely many by Proposition~\ref{iid:tails}.
By \eqref{iib:column} the corresponding graph module is isomorphic there to the invariants of the
graph module before selection tensored with a common coefficient.
For the proposed answer use the sign dual. Expand the two
averages. Conjugate each term by a local $r$ on the
smaller coefficient. By the local covariance of
Proposition~\ref{iid:full} it multiplies $\mu(m)$ by
$b_v(r)(l_v)^{-1}$ and $R(s)$ by the commutator.
The removed smooth implementation is unchanged. This
proves the support assertion on this graph.

\emph{Step 3: the multiplier-invariant space.} For $V_r^Y$ itself
apply the projector $|Y|^{-1}\sum_yA_y$, that is, average the
multiplicity traces of $m A_y$ on the z-extension $M$. The term $y=1$ was just treated
with $X=1$. If $y\ne1$ and $y_v(l_v)=1$ everywhere,
the term is twice the trace on the graph of
$\langle y\rangle$ minus the unprojected trace, by
Lemma~\ref{iib:cyclictori}. Otherwise only irreducible
representations of $M(\A)$ fixed by $y$ need be considered. On each,
$A_y$ is the product of local self-intertwiners times an operator on
the multiplicity space on $M$, by Schur's
lemma and the spherical normalization. At a place
with $y_v(l_v)=-1$ the corresponding self-intertwiner
alone commutes with $A_y$ and negates the action of
$m$. It acts on the smaller multiplicity since the
character is trivial on $H$. This gives trace zero.
Thus the argument does not replace global annihilation
by separate local annihilation.
\end{proof}

\paragraph{Implementation on the arithmetic side.}
We use the transport \eqref{pi:transport-3}, the involution formula
\eqref{pi:sign} on a classical factor and the calculation of moved
orbits of \S\ref{pi:classical-arthur-s4}, and we apply
Lemma~\ref{iit:lines} on the isometry factors only.

\begin{lemma}\label{iit:implementation}
For \eqref{iit:support} one may use $s$ supported on
odd Arthur lengths. At division a necessary and sufficient
test for $l_v$ to stabilize the given member of $H(F_v)$ in the
arithmetic kernel is
\begin{equation}\label{iit:centered}
      \det\rho(u(l_v))=1
\end{equation}
for each even-dimensional orthogonal bounded Weil type
$\rho$ on integral grades with a centered segment in the leading system. On a stabilizing tuple,
$\mu(m)R(s)$ is scalar on the entire multiplicity space on $H$
for such an odd-layer $s$. In particular $\mu(m)$ is
scalar on the arithmetic multiplier-invariant multiplicity space.
\end{lemma}
\begin{proof}
\emph{Step 1: the transport character.} Jordan blocks of even Arthur
length have even dimension, trivial determinant and no odd joint
intersection, so they can be omitted. Work
at division. Orthogonal bounded types in integral grades
have orthogonal graded multiplicity spaces. Only their
grade-zero orthogonal groups have grading determinants.
By the defect formula the transport character of $m$
on the orbit system is the product of these
determinants with
$e_\rho=\det\rho(u(l_v))=-1$, restricted by properness.
This also follows by applying \eqref{pi:transport-3}
to the regular system over the orbits at the common
semisimple parameter, before applying
\eqref{pi:kernel-maps-5}.

\emph{Step 2: the odd-dimensional types.} Every odd-dimensional
self-dual irreducible Weil representation here is a
quadratic line. Indeed the orbit of its wild types has
odd cardinality and is stable by duality. A selfdual
irreducible of a finite group of odd order is trivial,
by the indicator and bijectivity of squaring. Tame
inertia likewise has one character of order at most
two and Frobenius then gives a line. By applying
\eqref{iit:support} to pairs of odd-dimensional
reflections, on the odd-by-odd rectangles of a quadratic
type all selection bits have a common value $s_\rho$,
with $e_\rho=(-1)^{s_\rho+c}$ for a single bit $c$.
With one such rectangle choose $c$ accordingly, with
none take zero. On an even-dimensional orthogonal
type with an odd-by-odd rectangle, a single reflection
is proper and forces $e_\rho=1$. Replace $e_\rho$ by
$e_\rho(-1)^{c\dim\rho}$ without changing the character
on the grading group.

\emph{Step 3: the criterion.} Take a volume $Z$ changing the sign on
the union of
the integral quadratic factors with negative adjusted
sign. The union is proper by the preceding bit rule
and properness of $s$. Its other dimensions contribute
evenly. It acts trivially on the lowering space and its
commutator realizes exactly this part of the transport
character. After removing $Z$ only the negative
even-dimensional types remain. On such a type a
centered segment would have odd length. Its reversal
is a proper volume central on the components of the
leading stabilizer. Indeed take representatives on
orthogonal copies, disjoint or equal, and use that this
volume has even degree. It acts by a scalar on the
irreducible leading system, contradicting negative
transport. Conversely if these segments are absent
the residual character is trivial on the leading
stabilizer. Multiply by it on translates of a leading
point, starting with the identity there, and restore
$Z$. This defines the required intertwiner of orbit
systems. The bijection proves the criterion.

\emph{Step 4: the scalar.} For each of the selected even-dimensional
types only
one connected orientation of the leading orbit can
contribute, by \S\ref{pi:classical-arthur-s4}. Indeed
there is no centered segment and the proper stabilizer
is connected. The moved-orbit argument applies to
this factor since the spin extension on the special
multiplicity group splits on an even number of copies.
Thus the residual character is constant between
contributing components. It acts by one scalar after
middle extension and the symbol. This proves that
$\mu(m)$ is, up to scalar, the action of $Z$ there.

For completeness the independent factors of even
bounded dimension can be separated on the full group.
On $k$ identical orthogonal copies with $k$ even take
the product of identical Pin lifts. It is independent
of lift. The excess sign in multiplication is
$(-1)^{\binom{k}{2}d d'}$ for determinant bits $d,d'$,
removed by $i^{\binom{k}{2}d}$. Such products commute
with the other factors and do not enter properness.
Symplectic multiplicity groups lift by simple
connectedness. Pulling back to the product with the
fixed kernel weights, irreducible orbit systems and
their symbols are exterior products. The separate full isometry factors therefore give scalars
by the line bound. Paired and connected joint factors
act through the scalar kernel. On a quadratic integral
factor $Zs$ has no sign on any odd-by-odd rectangle.
On the even-by-even rectangles it has one common sign,
since $s$ omitted all even lengths. Up to the kernel
this is identity or the Arthur involution of this
factor. By \S\ref{pi:involution} its scalar is given
by the parity of the difference of the leading and
Deligne orbit dimensions there. These dimensions agree
between connected summands as the full action preserves
the factor. This proves the scalar assertion on the
whole multiplicity. On $V_{\rm ar}^Y$ the operator $R(s)$ already
acts by its prescribed sign.
\end{proof}

For a stabilizing $l\in L_{G'}$ the scalar is the same on
the automorphic multiplier-invariant multiplicity space. Indeed use $s=1$ and the graph with $X=Y$, on which $m$ lifts by
the local annihilations. In \eqref{iib:column} the
scalar on the whole arithmetic kernel acts unchanged
on invariants with any common coefficient. For a general
surviving $l$ one can consequently remove its components
off $\Sigma_{\rm div}$, using this same argument, since that part still
stabilizes $\varrho$. Thus it remains to compare one
translation supported at division at a time.

\begin{corollary}\label{iit:emptydivision}
In the odd-layer case above with no division place,
the comparison of multiplicities on the isometry group gives
full equivariance on $M$, even
if \eqref{iit:oddtest} fails.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{iit:lines} to the vector list. In C
the isometry group is simply connected. In D the odd
layer excludes a nontrivial scalar self-twist, by determinant, so every
projective symmetry lifts to the centralizer in the special orthogonal
group. Thus $X_{G'}=Y$ in both
cases. Apply Proposition~\ref{iit:recover} to the
required cyclic graphs and Theorem~\ref{iib:transport}.
\end{proof}

\subsection{Carrying a single copy through the residues}\label{iit:repeat}

Now suppose $\Sigma_{\rm div}$ is nonempty. We carry a single copy of
a constituent through the residues of Proposition~\ref{iit:pole}: the
primitive length exists (Lemma~\ref{iit:primitive}), the stabilizer
test persists (Lemma~\ref{iit:positive}), and the signs at the two
ends can be compared (Proposition~\ref{iit:returned}).

\begin{lemma}[The primitive length]\label{iit:primitive}
The primitive length for
the quaternionic linear factor exists and is one or two.
All cuspidal terms at the bounded type use this length.
Crossings of two copies at real difference larger than this
length are regular.
\end{lemma}
\begin{proof}
\emph{Step 1: cuspidality at the shortest length.} We use the linear
constant-term formula and the criterion of square integrability for
Laurent coefficients, with finite shifts, proved before
Proposition~\ref{iit:pole}, and no raising map. Every linear discrete
representation has a single Jordan block, by
Theorem~\ref{iia:forward} and ellipticity modulo scalars.
Length two is available by \eqref{pi:linear-3} and
Theorem~\ref{iit:linearall}. Take the shortest available
length $k$. A nonzero proper cuspidal term would have a
block of the same bounded type of smaller length. Indeed
compare the shifted segments at good places and absorb
unitary phases in their bounded parts. This proves
cuspidality at $k$.

\emph{Step 2: two copies.} Induce two copies of a cusp of length $b$
with opposite
shifts $\pm z/2$. For real $z>0$ the only possible polar
cuspidal term is the reversal. It decays strictly. The
full cusp projection is zero by unfolding. Thus negative
coefficients are discrete. A higher pole is impossible, since a
spherical power sum with nonzero derivative on the two shifted
segments would give a nontrivial Jordan chain for a normal operator on
the discrete space. Such a power sum exists by the Newton identities,
since $q^{mz/2}+q^{-mz/2}$ has nonzero derivative for all $m>0$. The
two shifted segments can
make one centered segment only at $z=b$ by the two extreme
weights. At $b$ the product of the unramified factors
\[
           \prod_{i,j\in E_b}
             \frac{L^P(z+i-j,T\otimes T^\vee)}
                  {L^P(1+z+i-j,T\otimes T^\vee)}
\]
has a simple pole. The sole argument one gives a single
arithmetic Hom by irreducibility. All other arguments
are above one, and the weight bound on compactly supported
first cohomology prevents cancellation at one. We use the
open-cell sections at the omitted places as above. These
also prove regularity of each local crossing for $z>b$
and at $b$, since a pole of one factor would give an
additional global pole on a suitable entry.

\emph{Step 3: several copies.} With $n$ copies evaluate at shifts
$b E_n$ in decreasing
order after multiplying by $\prod_{i<n}(z_i-z_{i+1}-b)$.
Composition in stages leaves only the longest Weyl
term. Indeed the adjacent hyperplanes exhaust the possible
poles there and a permutation reversing every adjacent
pair is the longest one. For the series itself the same
bound follows by testing cuspidal terms on all flags
and translates. A higher polar coefficient invisible
there would be zero by the cuspidal decomposition.
The surviving operator is nonzero by the compact bump
for the entire longest cell at omitted places and the
nonzero spherical product elsewhere. The reversed exponent
decays strictly on every proper cut. This gives a discrete
copy at $nb$ supported on this cuspidal Levi subgroup. Two distinct
cuspidal lengths for $T$ would therefore give two different
cuspidal supports at a common multiple, contradicting
Theorem~\ref{iit:linearall}. This proves the assertions,
also after the unitary degree twists used to identify
the bounded types.
\end{proof}

\begin{lemma}[Preserving a stabilizer]\label{iit:positive}
Every simple quotient in a step of Proposition~\ref{iit:pole}
on the smaller group, from a member stabilized as in
Lemma~\ref{iit:implementation}, satisfies the same
stabilizer test for the enlarged list.
\end{lemma}
\begin{proof}
\emph{Step 1: positive intervals.} At division fix an even-dimensional
orthogonal type $\rho$
with $\det\rho(u(l_v))=-1$. On its line $\rho|\ |^{\Z}$
call a multiset of intervals positive if each interval
$[p,q]$ has $p+q>0$. For increasing arrows this says
\[
                N^{2j+1}:V_{-j}\to V_{j+1}
                   \text{ is injective for every }j\ge0 .
\]
Indeed an interval containing $-j$ must reach $j+1$,
and a nonpositive interval fails at $j=-p$. Thus the
condition is open. Products of positive linear blocks
have positive subquotients. Reorder in the Grothendieck
group to standard order by the induction character
identity. By \eqref{pi:ordinary-stalks-2} the closure
of the resulting orbit for a composition factor contains
the inducing one. Also a linear block on this line
commutes by isomorphism with one off the line. There
are no connecting arrows, the sum of open points for
two essentially square-integrable blocks is open and
the stalk formula gives length one. This suffices for
the interchanges below.

\emph{Step 2: the head.} Cover the original member and the new linear
factor by
their Langlands standards. The former has no centered
segment on the line by \eqref{iit:centered}. Thus no
such type occurs in the tempered remainder. The latter
has centers on this line equal to $z+i$, $i\in E_k$,
by \eqref{pi:linear-4} since $\dim\rho$ is even. They
are at least $(e+1)/2$. Move the selected linear blocks
to the front, grouping them into a linear module $D_1$,
the rest into an induction $D_2$ with no such type.
These are changes of flag inside a rational isotropic
half. The reduced sizes are even also in D. By second
adjunction a simple quotient $\pi$ gives a nonzero
map $D_1\boxtimes D_2\to r_{\bar Q}\pi$ for this cut.
Take an irreducible \emph{submodule of the image}. Its first
factor is positive and its second factor still has no
selected type by semisimple compatibility. Second
adjunction back gives a surjection from their induction.
Cover both by their standard modules and interleave
the two positive lists. All crossings needed are with
the complement and are isomorphisms. At equal centers
use the linear tempered product. Hence $\pi$ is the
Langlands head of this standard, with no centered
interval on the selected line.

\emph{Step 3: the support equations.} The equations
\eqref{iit:support} persist. The global
determinants, properness and dimensions modulo two
are unchanged. At division a joint rectangle of odd
dimension occurred once, so its Jordan block and bit can be
followed. Splitting a repeated even-dimensional type
with both lengths odd only repeats a determinant
equation with trivial right side. Joint reflections
with an even length have trivial defect and even
intersection. No distinct Jordan blocks with the same bounded type merge
in the chosen order. Thus on the constituents on $H$ of the residue with nonzero arithmetic
coefficient Lemma~\ref{iit:implementation} applies
again. The assertion about absence of centered
intervals holds without any nonvanishing condition.
\end{proof}

\paragraph{The sign at the two ends.}
Here is why just the comparisons of multiplicities suffice at
the endpoints of the repetition argument. Retain the
full isometry convention of Lemma~\ref{iit:binary} on the
reference groups. For the odd lengths use the first
character of \eqref{iit:pair}. The even-length signs
map to the full \emph{joint} determinants at all places.
On an element of their common kernel write the negative
space as $\sum Y_e[e]$ with $r_e=\dim Y_e$. Each
$Y_{e,v}$, including the Deligne group, is hyperbolic
as a symplectic system. Indeed symplectic irreducibles
have even multiplicity by the kernel condition,
orthogonal ones have symplectic multiplicity spaces
and the rest pair. We use the global volume lift specified
by the half of positive Arthur weights. At each place
the lift using the chosen multiplicity halves lies
in the connected preimage of the simultaneous
centralizer, by the torus scaling these halves inversely.
The two lifts differ by
\[
                         (-1)^{\sum_e r_e e/4},
\]
since their halves meet in dimension $\sum_e r_e e/4$
and interchanging one hyperbolic pair changes the
volume sign. The positive half is Weil invariant and
the comparison uses the same global lift at all
places, with the calibration of \S\ref{iid:rigid}.
The covering sign acts negatively precisely at division,
an even number of times. Thus the whole tensor is
trivial on this kernel, also after restriction at the
extra logarithm. If the required sign is nontrivial
there, the projection onto the multiplier-invariant space is zero, and the comparison of multiplicities on the automorphic side and translation give zero on
the z-extension $M$. Otherwise extend the sign on the image
to finitely many local determinant groups. Finitely
many suffice since the domain is finite. This proves
the span condition used after Lemma~\ref{iit:binary}.

On the distant list every one of these local characters
is available by that lemma. We use the full isometry lines on a vector-space reference, with
proper restriction in C and the corresponding Hasse
choices in D, whose product is one by the common sign.
Since $X_H=Y$, one such reference with occurrence suffices by
\eqref{iib:common} for every subgroup. We use
Proposition~\ref{iit:puretrace} for this occurrence and
Proposition~\ref{iit:vectortotal} for the independent total, and then
apply Proposition~\ref{iib:lower} on $M$ and the cyclic graphs, and
Theorem~\ref{iib:transport}. This proves the needed endpoint
comparison without a multiplier trace at higher rank.

Choose a cyclic geometric field of sufficiently large
odd prime degree $l'$ split at a finite set $\Sigma$
containing all exceptional data and at least one place.
To construct it take more than $|\Sigma|+1$ other
places with residue orders one modulo $l'$. The ray
group with principal units there and units elsewhere
has degree-zero subgroup containing the product of
the residue multiplicative groups modulo constant
units. The $l'$-rank of this finite subgroup exceeds
$|\Sigma|$. The degree quotient is free. Hence there
is a nonzero order-$l'$ character killing the indicated
Frobenii. Take $l'$ larger than the degree of one of
them to exclude a constant extension. Avoid primes
dividing the component order of the joint arithmetic
closure of the bounded list and components. Restriction
then preserves that closure by the index bound.
The ranks of the sign spaces are bounded by the number of Jordan
blocks. At both ends every exceptional factor
is repeated $l'$ times with the identical localization
map. Outside $\Sigma$ the Deligne lengths are one,
also over new branch points, so the interval test
gives independent distinct lengths there. At each endpoint we start
with the repeated baseline of Lemma~\ref{iit:binary}. A difference
from the desired product character is a sum of at most $\dim V$
independent differences, each realized on its own split copy. Here $V$
is the span defined after that lemma, whose dimension is at most the
number of Jordan blocks, and the prime $l'$ is taken larger than that
number.
At all remaining good places we use the spherical lines with their
fixed generators.

We now compute the global signs. Let $F'/F$ be this cyclic
extension. Each self-dual crossing system $\mathcal C$ which occurs in
the sign has complete root number over $F'$ equal to
\[
           \prod_{\xi\in\widehat{\operatorname{Gal}(F'/F)}}
                         w_F(\mathcal C\otimes\xi).
\]
Indeed the Euler factors on the cover are those of the direct image,
including the inertia invariants at a branch point, so the complete
functional equations give this identity, with the same constants since
the extension is geometric. Each nontrivial character $\xi$ pairs with
its inverse, which is distinct from it. The two terms are dual
systems, and their complete root numbers have product one, by applying
the two functional equations in succession; equivalently, the local
determinant factors at $-1$ have product one by reciprocity. The
remaining sign $w_F(\mathcal C)$ is its own $l'$-th power since $l'$
is odd. This applies at either endpoint and does not require good
reduction of the cover at every good place.

The primitive
lengths agree by the division criterion
\eqref{pi:linear-3}. Choose the gaps of the raising
sequence for the finitely many functions over both
fields together. All new summands outside the fixed
set use the same unramified hyperbolic building
blocks. Thus at both covering endpoints the line occurs, by
Proposition~\ref{iit:puretrace}, and on each covering target
Proposition~\ref{iit:vectortotal} gives the independent total, with
just one orientation in D. The same argument with $X_H=Y$ as at the
distant base endpoint therefore gives the entire comparison at both
covering endpoints. Only these three endpoint comparisons will be
used.

\begin{proposition}[Return on the original form]\label{iit:returned}
The equivariant comparison on the z-extension $M$ holds in the
quaternionic case of \S\ref{iit:return}, also when
\eqref{iit:oddtest} fails.
\end{proposition}
\begin{proof}
The idea is that of Lemma~\ref{iib:oddreturn}: a single eigenline of
the translation is carried through the residues of
Proposition~\ref{iit:pole} (Steps~1 and~2), and the construction is
repeated over the cyclic cover of odd prime degree $l'$ chosen above.
The comparisons at the two covering endpoints then force
$\eta^{-l'}=1$ for its eigenvalue $\eta=\pm1$, hence $\eta=1$
(Step~3).

\emph{Step 1: one eigenline, and induction.} Consider a surviving
translation supported at the division places. We remove the same
smooth map $Z_0$ on both copies of the isotypic component of the
smaller group. Lemma~\ref{iit:implementation} gives $Z_0\otimes1$ on
the arithmetic side, and the comparison of multiplicities on the
smaller group gives $Z_0\otimes B$ on the automorphic side. The square
of the translation lies in the center times the smaller group, with
the same central character, so $B^2=1$. We take a single eigenline of
$B$, of eigenvalue $\eta$; on that copy the map is $\eta Z_0$.
At the next rank take the old translation in the
middle group, identity on the first block and
multiplication by $u(l)$ on the opposite block.
We use the vector quotient in D. Restriction of the induction on $M$ to
the smaller group is induction of the
restricted module since the parabolic already maps
onto the multiplier quotient and the moduli agree.
The operator of $y\in Y$ on a section is
$f(g)\mapsto y(d(g)) A_y f(g)$. On restriction only
the old operator remains. Thus the induction on the smaller group uses
the multiplier-invariant space of the preceding rank. Translation there
uses
the old operator and conjugation of the argument,
with the stated modulus and scalar correction, so
is linear in the old operator.

\emph{Step 2: the residue.} Project the residue to its separated
reversed term.
Up to an injective identification of the target and
a nonzero constant, the map is the tensor of the smaller reversing integrals. Indeed the
unipotent and the rational reverser are in the
smaller group, and the reversed multiplier factor
is exactly the one in \S\ref{iit:return}. Take the
image in the induction before the realization map.
It is a quotient of a submodule of the multiplier-invariant part of the
automorphic residue space, hence embeds back as a module for the
smaller group and the specified translation. For this
use semisimplicity on the smaller group and average
a splitting over two conjugates, since the square is
central times the smaller group. The image of the
chosen copy is nonzero by the open-cell test and
the spherical factors. Its local images are semisimple,
by fixing the other factors and restricting this
semisimple restricted product to one place. At a
place outside $P$ retain the spherical constituent.
Continue on this whole image, including its multiplicities.
Induction and integration commute with split inclusions
by the integral in the convergent chamber and continuation.
Each constituent is a quotient as required by
Lemma~\ref{iit:positive}. This constructs the maps
on a nonzero final stable isotypic component.

\emph{Step 3: comparison on one repeated copy.} Fix the initial
isotypic space downstairs and one eigenline as in Step~1. By the
comparison of multiplicities on the smaller group its arithmetic
multiplicity space is nonzero; choose a nonzero vector $v$ there. We
use the same orthogonal realization of the list and the same lift of
the volume at all places above each place of $P$; they exist since
these places split completely. Form $v^{\otimes l'}$ and permute the
tensor factors so as to collect the $l'$ copies above each place. This
permutation is an isomorphism, so the resulting vector is nonzero. The
construction applies to a sum of decomposable vectors $v$, and it
requires no factorization of a selected multiplicity line into local
lines. Complete it by the fixed spherical generators
away from the split fibers. The preserved joint image identifies
the global symmetry groups. Its diagonal action on this vector
is the $l'$-th power of the old one, precisely the new selection
by the sign calculation above. The dual generators in
\eqref{iid:R} pair to one at the other places. At the split
fibers the pairing and the defect map are literally repeated.

Do this independently at the final endpoint. Denote the two
arithmetic smooth implementations downstairs by $Z_0,Z_f$.
Lemma~\ref{iit:implementation} makes the action after their
removal scalar on the corresponding invariant multiplicities.
The two arithmetic implementations upstairs are consequently
the repeated maps on the smooth copies, with identity at the
other places. These statements compare the operators on copies,
without identifying the old and new multiplicity spaces.

By Step~2 the successive maps on a chosen nonzero image are
induction, the reversing integral and passage to its image.
They are linear in the old translation. At the split places
these maps and the reversed multiplier correction are the same
at every copy. At all further places the translation is the
identity and the spherical image is nonzero. Semisimplicity and
averaging as in Step~2 allow this particular image to be used
at the next stage. Lemma~\ref{iit:positive} keeps the stabilizer
test on its constituents. Thus its repeated final constituent
can be followed on the cover as well.

Downstairs the initial automorphic operator on the chosen copy
is $\eta Z_0$ and its final operator is $Z_f$ by the distant
endpoint comparison. Transport of $Z_0$ alone would therefore
give $\eta^{-1}Z_f$. On the cover the initial comparison permits
the repeated $Z_0$ on a copy and the final comparison imposes the
repeated $Z_f$ on the resulting isotypic space. Linearity at the
split fibers gives the ratio $\eta^{-l'}$ between these maps.
Hence $\eta^{l'}=1$. Since $\eta^2=1$ and $l'$ is odd, $\eta=1$.
This works for every initial eigenline. Apply
Proposition~\ref{iit:commutator} for the other traces and
Lemma~\ref{iib:neutralaction} for the full action.
\end{proof}

In this return the comparisons of multiplicities at both endpoints are
applied on the quaternionic forms themselves, on the reference spaces
and on the corresponding forms over the cover. The intermediate
comparison needed in Lemma~\ref{iit:implementation} is only the
support, supplied by the same propositions. Only the smooth maps on
one copy have been repeated.
\space
\subsection{Triality on the split comparison group}\label{iit:fold}

This subsection and \S\S\ref{iit:bounded}--\ref{iit:foldscope} prove
the Main Theorem for the split group $G=G_2$, in the form of
Theorem~\ref{iit:g2product}. The
calculation uses only the split pinned component of order three in
type $D_4$. Write $\theta$ for the pinned automorphism of order three
of $\operatorname{Spin}_8$ and of its adjoint group
$\mathrm{PSO}_8=\operatorname{Spin}_8/Z(\operatorname{Spin}_8)$. We call
$\mathrm{PSO}_8\theta$ the twisted side and $G$ the untwisted side of
the comparison. For a parameter of $G$ we use the eight-dimensional
representation $V_8=1+V$, with $V$ the seven-dimensional
representation, and the characters $X_{v,s}$ at $s$
of \S\ref{iib:g2} together with their products $X_s$ over the places of
$P$. We first compare the regular traces on the two sides, with the
irreducible representations at the places of $P$ unknown. Two
auxiliary constructions with linear groups then fix the order of the
smaller terms (\S\ref{iit:order}) and the sign of the root terms
(\S\ref{iit:roots}). Only the untwisted comparison on the split group
$\mathrm{SO}_8$ is used to compute the pinned action.

\begin{lemma}[Changing the group in a regular chart]\label{iit:chart}
Over the ground field and its completions, passage from
$\operatorname{Spin}_8\theta$ to $\mathrm{PSO}_8\theta$ preserves the
rational twisted classes and their stabilizer tori on the part of the
free regular open set where the cube is also regular. At a place of
$P$ one may
match smooth compactly supported densities separately on these classes
in either direction, in residue characteristics two and three as well.
\end{lemma}
\begin{proof}
On the flat center $Z$ the sum $1+\theta+\theta^2$ is zero
and $1-\theta$ is invertible, with inverse $\theta$ since
$Z$ is killed by two. The same holds on its flat cohomology
and on the image of the boundary on points. Twisted conjugation
changes the boundary by $(1-\theta)$ of the conjugator's
boundary. Hence a representative lifts after such conjugation,
a conjugator between lifts lifts, and any remaining central
discrepancy is removed uniquely. The same unique correction
on flat-local lifts of centralizing elements gives the asserted
isomorphism of stabilizers.

Apply the kernel and cokernel sequence of $1-\theta$ to
the maximal tori. Both fixed and coinvariant tori agree
across the covering. Both pinned lattices have permutation bases. Therefore
Lemma~\ref{iit:density} gives identical transverse coordinates
and normalized measures, with the same products on the root
orbits since the central kernel acts trivially there.
In particular the transverse variable comes from the
coinvariants even at three. We never transport Haar measure
through an inseparable point map.

Shrink the ball so that the ordered torus has fixed splitting
data. The rational fiber classes on the cover are the torus
cohomology classes since $H^1$ of the simply connected group
vanishes. To check local constancy in these coordinates,
pass to a separable splitting field. Varying a diagonalizing conjugator
in a submersion chart gives differences of cocycles near
one. The coboundary map on the restriction of scalars onto
the coboundary component is smooth, since after splitting
it is quotient by the diagonal torus. Thus these differences
are coboundaries. The lifted sections give all the classes
downstairs as well. A small chart about each section realizes
an arbitrary locally constant base density by taking a compact
fiber function of integral one and including the Haar Jacobian.
We use a finite partition for compact support.
\end{proof}

\paragraph{Rational representatives.}
Write $T^\theta$ for the stabilizing torus and
$T_\theta=T/(1-\theta)T$ for the transverse torus $U_0$ of
\S\ref{iit:orbitals}. We distinguish the two lattices even where the
resulting tori are isogenous. Number the middle node $2$ and use the fundamental weights
$\lambda=\omega_1+\omega_3+\omega_4$, $\mu=\omega_2$.
The two orbit roots on $T_\theta$ are
$2\lambda-3\mu,-\lambda+2\mu$. The six positive root orbits
give the positive roots of $G$. On fixed root lines the
integral pinning sign is one by odd order. Thus the same
base $T_\theta/W(G)$ and the same discriminant $R$ of
\S\ref{iit:orbitals} work on both sides.
The map $T^\theta\to T_\theta$ has degree three. Its
differential need never be inverted.

We use the twisted traces in the tensor of the three outside
fundamental modules and in the adjoint module, with highest
vectors fixed. On the torus they are triangular coordinates
over $\Z$. Indeed only invariant weights contribute, each
highest orbit has coefficient one by the fixed Weyl lifts,
and the only possible lower dominant invariant weights
are $\mu,0$ for $\lambda$ and $0$ for $\mu$. Products of
the orbit sums generate by the same triangularity. On
\[
                     u_1(X)n_1u_2(Y)n_2\theta
\]
a monomial $X^iY^j$ on weight $\gamma$ requires
$(1-s_1s_2\theta)\gamma=i\alpha_1+j s_1\alpha_2$.
Thus $(1-\theta)\gamma$ lies in the span of the first
two roots, whose intersection with the image of
$1-\theta$ is zero in the rational lattice. Hence
$\gamma=i\lambda+j\mu$. The traces are triangular affine
functions with leading coefficients $\pm1$ by the
single raising step on each highest line. This gives
a section in all characteristics. The same two-root argument gives
the section on $G$.

On the free regular open with regular norm, the cube
has the invariant of $t\theta(t)\theta^2(t)$ by density
of the toral slice of Lemma~\ref{iit:density}. Indeed each
invariant of this norm is a polynomial in the two trace
coordinates. Conjugate the regular cube into the torus.
Both a lift $t\theta$ of the prescribed value and the
given element centralize the same cube, hence differ by
its torus. The trace coordinates and the pinned Weyl
lifts now give twisted conjugacy. Thus the section gives
rational representatives in the requisite class even
at three. The two centralizing tori are twists of
$T^\theta,T_\theta$ by the same ordering cocycle.

\begin{lemma}[Absolute weights on the folded plane]\label{iit:foldmatch}
Let $L\vartheta$ be either $G$, with $\vartheta=1$, or
$\operatorname{Spin}_8\theta$. On each side take the principal
endoscopic datum, whose target is $G$, and the two nonprincipal
ordered data determined after \eqref{iit:folded}. We work on the open
set of Lemma~\ref{iit:chart}: the free regular open set, where in
addition the cube is regular. For a target $H$ write $y$ for a value on one of its ordered
components, $\bar y$ for the common invariant, and $T_\gamma$ for the
stabilizer torus of a rational class $\gamma$ with invariant $\bar y$.
In the notation of \S\ref{iit:orbitals} there are matches
\begin{equation}\label{iit:foldmatch-eq}
 \sum_{\eta\mapsto y}I_\eta(f_H)
   =\sum_{\gamma\mapsto\bar y}\Delta(y,\gamma) I_\gamma(f),
\end{equation}
whose weights $\Delta$ have the following properties.
\begin{enumerate}[(i)]
\item The weight is one for the principal datum and on split
components.
\item Under a change of the rational class $\gamma$ the ratio of the
weights is the Tate character of the ordered point of
$\widehat T_\gamma$.
\item For a rational pair $(y,\gamma)$ over the global field the
product of the local weights over all places is one.
\end{enumerate}
Every compactly supported test function $f$ on the regular open set
of the source has a match $f_H$. At a hyperspecial place a spherical
$f$ is matched by the spherical function on $H$ whose Satake transform
is the restriction of that of $f$ along the constant dual embedding.
The same assertions hold on $\mathrm{PSO}_8\theta$, with the full
spherical Hecke algebra of $\mathrm{PSO}_8$.
\end{lemma}

\begin{proof}
The weights are the absolute transfer factors in the hyperspecial
normalization. We check the cochains and the measures explicitly,
since transporting an unweighted invariant density would lose the
nonprincipal terms. Galois elements are written $\rho$, to keep
$\sigma$ for the Langlands parameter.

\emph{Step 1: the formula for the weight.} Take a diagonalizing diagram
over a separable splitting field, with the Weyl action of the ordered
component. The diagonalizing elements exist there by Hilbert's
Theorem~90 for the split stabilizer. We compute first on the simply
connected source. In the hyperspecial formula of
Waldspurger \cite[\S\S2.2 and 6.3]{iitWal}
write $\gamma=\nu e$, with $e$ the transported pinning element, and
write $s$ for the dual lift of the ordered point. In the triality case
we take all arm values of $s$ equal to one for the representatives
chosen after \eqref{iit:folded}. The dual embedding is constant, the
twisting character of the source is trivial, the difference of the
two pinned torus modules in the normalization is zero, and there are
no multipliable roots. After the discriminants have been extracted,
the formula therefore reads
\[
 \Delta=
 \prod_\alpha\chi_\alpha\left(\frac{(N\alpha)(\nu)-1}{a_\alpha}\right)
       \big\langle(\mathcal V,\nu),(t,s)\big\rangle^{-1}.
\]
The product runs over the omitted restricted roots modulo Galois, and
$N\alpha$ is the product over the diagram orbit of $\alpha$. We use one
reciprocity convention throughout, with the inclusion of a torus in
degree one as in \cite[\S4.3]{piKS}. We use the pairing of the
hyperspecial formula with its displayed outer inverse, and on the
degree-one torus term we evaluate the character for the same
reciprocity convention; passing to the inverse convention inverts the
torus correspondence and the pairing together. Here $\mathcal V$ is the
splitting cochain, the product of the $a$-correction, the pinned Weyl
lift and the change of frame, and the dual cochain $t$ compares the
two $\chi$-corrected pinned Weyl lifts in the common dual group.

The pairing may be computed in the complex
$[T\xrightarrow{1-\vartheta}T]$ in degrees zero and one. Indeed, if
$e=g^{-1}\vartheta g$ and $u=g^{-1}\rho(g)$, rationality gives
$\nu^{-1}\rho(\nu)=u\vartheta(u)^{-1}$ in the diagonal frame. The first
two factors of $\mathcal V$ are fixed by the diagram action, so
$d\nu=(1-\vartheta)\mathcal V$ already on $T$, and functoriality pulls
back the dual pair from the formula with the adjoint point. On the
principal datum the two corrected paths coincide and $s=1$. On a split
component we use the rational diagonal frame and trivial characters.
This gives (i). Changing the rational representative multiplies
$\mathcal V$ by the transporter cocycle in $T_\gamma$. Restricting the
pairing to that subcomplex gives the relative character of (ii), with
the same inversion convention at every place.

\emph{Step 2: positive characteristic.} We explain how the pairing is
evaluated without inverting a power map on local points. For an arrow
$f\colon A\to B$ of tori, embed $A$ in an induced torus $A'$ by $i$ and
put
\[
 Q=(A'\times B)/\{(i(a),f(a)^{-1})\}.
\]
The map of complexes from $[A\to B]$ to $[A'\to Q]$ has as quotient
the identity complex of $A'/i(A)$. Choose $r$ with $dr=i(\mathcal V)$,
by Hilbert's Theorem~90, and a torsion lift $\tilde s$ of $s$ to
$\widehat{A'}$. The pairing then reduces to the value of the torus
character defined by $(d\tilde s,t)\in\widehat Q$ at the point
$[r^{-1},\nu]\in Q(K)$. Indeed $ds=\widehat f(t)$, and the two pairs
represent the same classes under the map of complexes. Another choice
of $r$ changes the point by an element of the image of $A'(K)$, on
which the character is trivial. The same computation works globally.
In particular no inverse of a power map on local points is involved.

\emph{Step 3: global $a$-data and $\chi$-data.} We use a finite Galois
diagram containing the splitting fields and the finite character data,
together with all their conjugates. At a symmetric root take
$a_\alpha=z-\bar z\ne0$, which is possible by separability, also in
characteristic two. The character $\chi_\alpha$ extends the quadratic
character of the unoriented field to a character of finite order of
the oriented field. Locally, we first kill the deep units of the
intersection and then extend on the finitely generated quotient.
Globally the same argument applies to idele classes. The smaller class
group is closed, by compactness in degree zero and since the map on
degrees is nonzero, and it embeds by intersection with the principal
ideles. An extension into the divisible group of roots of unity has
finite image on a finitely generated group. By the norm relation, the
conjugation of the oriented field over the unoriented one inverts the
extended character. On asymmetric pairs we choose the trivial
character.

\emph{Step 4: the corrected lifts and the product formula.} The
$\chi$-corrected lifts can be formed with these global data. In a
symmetric root orbit write $w_iw=v_i(w)w_j$, using representatives of
the oriented stabilizer, with $w_{-i}=w_0w_i$ for an element $w_0$
that reverses the sign. The factor at a positive index is the
corresponding coroot evaluated at $\chi_\alpha(v_i(w))$. In a product
of two such formulas, passage through a negative index inverts the
next character, as the sign of the coroot requires. Two sign
reversals contribute $\chi_\alpha(w_0^2)=-1$, by transfer to the
subgroup of index two, and this is precisely the square of the pinned
reflection on that coroot. Multiplication along a reduced word, using
the braid relations, therefore cancels the Weyl factor set. On an
asymmetric pair the same computation uses the two opposite roots and
the sign for a transition through the negative half, and the
$a$-correction uses $a_{-\alpha}=-a_\alpha$. Thus the two corrected
dual paths have the same Weyl image, one commuting with
$\widehat\vartheta$ and the other with $s\widehat\vartheta$. This is
the dual cocycle relation for $(t,s)$ used in Step~1.

For localization, choose representatives first for the places of the
unoriented field and then for the local orbits. Changing the oriented
representatives contributes a torus coboundary, since the incoming and
outgoing factors cancel. Changing $w_0$ to $hw_0$ contributes
$\chi_\alpha(h)^{-1}$ at the negative transitions, which is the
coboundary given by a square root on the positive half. If a symmetric
orbit splits locally, moving the negative representatives to the
positive half contributes $\chi_\alpha(w_0^{-2})=-1$ at the reversal,
which is exactly the sign of an asymmetric pair. Hence the global
classes localize to the local ones. Torus reciprocity for $Q$, together
with reciprocity in the oriented fields for the displayed root
arguments, proves (iii).

\emph{Step 5: comparison with characteristic zero.} We copy the data
to close local fields of characteristic zero by the separable diagram
and the calculation of Brauer invariants of
\S\ref{pi:classical-fields-s4}, whose last two paragraphs apply to any
lattice. The root characters copy on the full finite diagram by the
same calculation for $\mathbb G_m$ and transfer on finite groups. Lift
the ordered value and the diagonalizing element by the \'etale
component and the smooth slice of Lemma~\ref{iit:chart}, retaining the
chosen nonzero minor. The cochains $\mathcal V$, the toral point and
the root arguments then converge in splitting coordinates, and the
dual lattice cochains are unchanged. The solution given by Hilbert's
Theorem~90 can be continued as well. In induced coordinates it is
given by sums $\sum_\rho c_\rho\,\rho(a)$ or their inverses, a nonzero
choice exists by the independence of embeddings, and that choice still
works nearby. Thus the rational point of $Q$ copies, and its cup
product with the integral connecting cocycle of the finite dual
character has the same Brauer invariant. This proves the comparison
also at wild places, and the independence of the choices, by copying
any two diagrams together. On a compact regular chart finitely many
such neighborhoods suffice, so the argument uses no bound on
conductors that is uniform over all charts.

\emph{Step 6: the matches.} On each ordered component multiply the
density of the source by $\Delta(R_H/R_L)^{1/2}$. Realizing this
density on the target, \eqref{iit:jac} proves \eqref{iit:foldmatch-eq}.
The map of invariant spaces is finite, so this needs only finitely
many compact charts. For spherical test functions we apply
Lemma~\ref{iit:good}. In the mixed triality calculation the moving
toral determinant and the extra discriminant each contribute
$|3|^{1/2}$, and the compatible measure on the stabilizer contributes
$|3|^{-1}$; these factors are cancelled before reduction. The datum is
split, with a pinned rational component, finite action on the center
and trivial twisting character, as Lemma~\ref{iit:good} requires.

\emph{Step 7: passage to $\mathrm{PSO}_8\theta$.} Put
$N=\operatorname{im}(\operatorname{Spin}_8(K)\to\mathrm{PSO}_8(K))$ and
$C=\mathrm{PSO}_8(K)/N$. The split torus surjects onto
$C=H^1(K,Z(\operatorname{Spin}_8))$, a compact product of two groups
of square classes. For corresponding hyperspecial or pinned Iwahori
subgroups $\Omega\subset\operatorname{Spin}_8(K)$ and
$\Omega_a\subset\mathrm{PSO}_8(K)$ put $\Omega_N=\operatorname{im}\Omega$.
Then $\Omega_a=T_a(\mathcal O_K)\Omega_N$, with $T_a$ the split maximal
torus of $\mathrm{PSO}_8$, by the root subgroups, and
$\Omega_a\cap N=\Omega_N$, by integrality for a finite map and, in the
Iwahori case, reduction to the Borel subgroup. For a translation $a$
that lifts to $\operatorname{Spin}_8(K)$,
\[
 (\Omega_a a\Omega_a)\cap N=\Omega_N a\Omega_N .
\]
Indeed the integral torus commutes past $a$ and normalizes $\Omega_N$.
The same index computation gives equal volumes of the double cosets.
Disintegrate the Haar measure over $C$, giving the image of the
integral torus mass one and giving $N$ the image of the Haar measure of
$\operatorname{Spin}_8(K)$. For a lifted twisted representative only
that integral image contributes, since $1-\theta$ is invertible also
modulo it. A representative of the conjugator class taken on the right
in the integral torus leaves the indicator function unchanged. The
inner integral is then the one on the cover, by
Lemma~\ref{iit:chart}. On spherical vectors the same decomposition of
compact averaging gives restriction along the dual covering.

For a spherical double coset that does not lift we apply
Lemma~\ref{iit:good} directly on $\mathrm{PSO}_8$, and check the
compatibility of its weights as follows. On the dual side the central
covering identifies the connected centralizers of the two lifted
twisted elements. Indeed a lift of a centralizing element has a unique
central correction, since $1-\widehat\theta$ is invertible on the
kernel. Thus we have the same split datum and a constant embedding of
the cover. In the mixed formula both ambient groups use the same
complex $[T_{\rm sc}\to T_{\rm ad}]$, the same pinning corrections and
the same image of $s$ on the adjoint dual torus. This gives identical
weights on a lifted representative, hence on the corresponding
rational classes. To copy a given regular class, choose its lift once
by Lemma~\ref{iit:chart} and continue the conjugator and the lifted
toral slice. The composite slice for $\mathrm{PSO}_8$ is smooth in the
transverse variables, by the isomorphism on coinvariants and the
conjugating directions of $\mathrm{PSO}_8$, so it computes the copied
weight on a neighborhood. This proves the assertion without assigning
positive ambient Haar mass to $N$.
\end{proof}
\space

\paragraph{The four ordered corrections.}
We use Lemma~\ref{iit:foldmatch} and the split translation of
Lemma~\ref{iit:density}, and we evaluate the two factors of order two
on their respective sides. With the spherical filters fixed before
the translation is sent to infinity, the geometric identity in the
normalization of \S\ref{iib:g2} is
\begin{equation}\label{iit:folded}
 T_{\mathrm{PSO}_8,\theta}-T_G
   =\tfrac12 T_{\mathrm{SO}_4,\operatorname{Spin}_8}+T_{\SL_3,\operatorname{Spin}_8}
       -\tfrac12 T_{\mathrm{SO}_4,G}-\tfrac13 T_{\PGL_3,G}.
\end{equation}
It is evaluated on \emph{principal matches}: at each place of $P$, a
pair $(h,f)$ of a test function $h$ on $G$ and a test function $f$ on
$\mathrm{PSO}_8\theta$ with the same \emph{principal pushforward},
that is, with matching orbital integrals \eqref{iit:foldmatch-eq} for
the principal datum. The four small terms on the right are the
\emph{binary} and \emph{ternary rows} of the twisted side and of $G$,
named after the groups $\mathrm{SO}_4$ and $\SL_3$ or $\PGL_3$. Each
small $T$ uses the averaged test functions of Lemma~\ref{iit:averages}. To see the
normalization, unfold using an auxiliary strongly regular
translation with no vanishing proper rational parabolic
degree. Such directions avoid finitely many rational walls.
As in Proposition~\ref{iit:inverse}, the product formula
excludes the parabolics for large translations with fixed
other tests. On an elliptic torus $T_e$ the obstruction to
localization is the product of the local Tate characters.
Fourier expansion divides by $|\pi_0(\widehat T_e^{\,\Gamma})|$.
This cancels $\tau(T_e)|\ker^1(F,T_e)|$ by
\cite[Theorems 1.1 and 1.6]{iitRos} and torus duality.
The residual quotient volume divided by $\tau(T_e)$ agrees
on isogenous tori, using the rational character module and
the product formula for changes of top forms. The principal
terms cancel. In the rank-two Weyl group a nontrivial fixed
dual point on an elliptic component comes from the rotations
of order two or three. Their $1-w$ have determinants four
and three, whereas the primitive sixth rotation has
determinant one. An elliptic subgroup contains such a
rotation since two different reflections have nontrivial
rotation product. Let $A,B$ be the image of an arm coroot and
the middle coroot in the coinvariants, $E$ the sum of
the arms in the invariants. Write $\zeta$ for a primitive
cube root on the dual side. In the bases $(A,B)$ on $G$
and $(E,B)$ on the twisted side the three nonzero binary
points form one orbit represented by $(1,-1)$. The two
ternary points likewise form one orbit, represented by
$(\zeta,1)$ and $(1,\zeta)$ respectively. Indeed the arm
reflection and middle reflection generate the action.
For the binary point the positive centralizing dual roots
on both sides are $A,3A+2B$. For the ternary point they are
$B,3A+B,3A+2B$ on $G$ and $A,A+B,2A+B$ on the twisted side.
For the latter calculation lift with all arm values one
and take the product on each moving triple. The indices
of these root lattices are $2,3,1$ respectively and the
Weyl groups have orders $4,6,6$, the full stabilizer orders.
Consequently a rational invariant with a specified fixed
point corresponds to one rational ordered smaller invariant.
The smaller split groups are $\mathrm{SO}_4,\PGL_3,\SL_3$.
We use companion matrices, lifting a projective triple or
two ordered pairs of equal determinant through the common
scalar by Hilbert 90. Freeness makes the scalar discrepancy
unique.

\begin{lemma}[The smaller stable sums]\label{iit:averages}
In units of the stable orbital sum with volume divided by
the torus Tamagawa number, the elliptic terms of the trace formulas of
the three smaller groups just listed have coefficients $2,3,1$
after a finite adjoint average. The average can be chosen
before the spherical filters.
\end{lemma}
\begin{proof}
For a cubic field $L$ on the projective group there is one
rational class, also locally. The centralizer is the induced
torus modulo scalars. Its locally trivial $H^1$ vanishes by
Brauer reciprocity, and its dual fixed points are the three
constant determinant-one triples. This gives three.
On $\SL_3$ conjugator determinants give the norm quotient
for $L$. The dual fixed points are triples modulo scalar.
They are trivial for noncyclic $L$ since a character of
$S_3$ trivial on a point stabilizer is trivial. Thus torus
localization gives coefficient one. In the cyclic case
the order three cancels the Fourier denominator, leaving
the stable sum and two cubic character sums.

For $\mathrm{SO}_4$ use the equal-determinant linear pair
modulo simultaneous scalars. For the two quadratic fields
$L_1,L_2$ the classes are
\[
             F^\times/(N_1L_1^\times\,N_2L_2^\times)
\]
by the ratio of conjugator determinants, since centralizers
supply the two norms. The same holds locally. For distinct
fields prescribe signs of $L_1$ where both local fields
are the same nonsplit one. Complete by one sign at a place
split only in $L_2$, then use cyclic reciprocity. This proves
surjectivity. For a locally trivial element $d$, over each
place of negative $L_1$-sign choose one place of $L_2$
where $L_1 L_2/L_2$ is nonsplit. This is possible by local
triviality. The number is even. Realize precisely these
negative signs by $x\in L_2^\times$. The norm projection
formula and cyclic Hasse norm theorem give $d/N_2 x\in
N_1L_1^\times$. For equal fields there is the single
quadratic product obstruction and injectivity as usual.
These injections give $\ker^1(F,T_e)=1$ for the centralizer,
since $H^1(F,\mathrm{SO}_4)$ injects into the Brauer group
by the linear pair model. On the cocharacter lattice
$\Z^2+\Z(\tfrac12,\tfrac12)$ the two independent inversions
give coinvariants of order two, simultaneous inversion
order four. Thus distinct fields give twice the stable
sum and equal fields twice that sum plus twice the signed
one. There is no interchange of the two planes.

For $\SL_3$ and the first projective factor of $\mathrm{SO}_4$
conjugate by determinant units at the places of $P$ and average.
This average is finite on a compact test by smoothness.
It kills terms ramified there. Spherical tests and the
split translation are already invariant under these units.
Only everywhere unramified characters of orders dividing
three or two remain, a finite group by the Picard group.
Reserve detecting places outside $P$ and average
over uniformizer powers there. This keeps the stable sums
and kills every remaining nontrivial term, also in field
characteristics three and two. The reserved translates
have a common compact level. This proves the claimed
coefficients and hence the divisors in \eqref{iit:folded}.
\end{proof}

The same averages have a useful spectral interpretation.
Lift a binary parameter to a linear pair with opposite
determinants. The central lifting obstruction dies by
Lemma~\ref{iib:toruslift}, applied to the common scalar
correction of a setwise lift through the two special
groups. The ambiguity is opposite twisting. Apply
\eqref{iib:fibreformula} on the determinant ratio and
descend the scalar by \eqref{iid:push}. On the projector
for opposite self-twists $X$, adjoint conjugation of the
test multiplies the summand of each twist by that character
of the conjugating determinant. Hence only the identity
survives, leaving the full restricted trace divided by
$|X|$. This calculation uses averages over units even
when squares have infinite index. On the projective three
the lift is linear with trivial central character.

\paragraph{The common algebra and the pinned component.}
At a good place take the Weyl-invariant regular functions on the dual
adjoint torus of type $D_4$. We pull them back along
$\operatorname{Spin}_8\to\mathrm{PSO}_8$ for the twisted side, whose
dual group is $\operatorname{Spin}_8$, and restrict them along the
pinned $G_2$ and the four constant embeddings for the other terms of
\eqref{iit:folded}. Lemma~\ref{iit:foldmatch} realizes every such
polynomial, also products of them at any finite collection of good
places. The two binary embeddings agree in the projected group, with
the factors in the same order. In fact their representative $(1,-1)$
lifts with all arms one, fixed by triality, and the connected
centralizer of this lift in the fixed $G_2$ is contained in the
centralizer of the twisted element, with equal dimension by the root
calculation above. For the ternary embedding of the twisted side the
weights of the vector representation are two zeros and the six roots
of $A_2$, so they give the adjoint representation of the projective
three. This also follows by restricting the three reciprocal pairs on
the common torus to the three successive ratios.

Take the fine expansion on the
\emph{fixed} degree families of the twisted normalizers,
including all components, as in \cite[\S14.4, (4) and
Proposition 14.4.2]{LL}. Each individual good spin class
is then fixed by $\theta$. Indeed intertwining by the
normalizer identifies the inducing data after the Weyl
operation, and hence the classes after induction. This
identity extends to the complexified fixed family by
density of its compact form. Other summands in three-cycles
have trace zero. The full projected algebra separates the individual
projected good classes, since it is the coordinate ring of the finite
Weyl quotient. Over a projected class with a pinned lift the spin
classes form a torsor under a quotient of the Klein four center. The
stabilizer of the pinned class is invariant, and $1-\theta$ is
invertible on this quotient. Thus a $\theta$-fixed class above it is
the pinned one. This argument uses the pinned component before any
comparison of multiplicities.

\begin{lemma}[Alignment of the Langlands parameters]\label{iit:alignment}
The good classes, projected to the adjoint group of type $D_4$,
determine the Langlands parameter on $G$. For a $\theta$-fixed spin
lift over these classes they also determine its Langlands parameter
in $\operatorname{Spin}_8$.
\end{lemma}
\begin{proof}
\emph{Step 1: the orthogonal representation.} The eigenvalues of the
vector representation form a multiset of two ones and three reciprocal
pairs with representatives of product one. A common minus sign can
give another such multiset only if one pair is $-1,-1$; the other two
representatives are then negative reciprocals, so the change of sign
permutes the multiset. Thus the projected data recover the
seven-dimensional representation at the good places. By Chebotarev
density and equality of characters they determine one orthogonal
representation, since invariant forms of the same type on semisimple
modules are conjugate by the commutant.

\emph{Step 2: the spin lift.} For the spin lift the vector and both
half-spin characters are those of $1+V$. We align the vector actions,
using the trivial line to correct the orientation. The two lifts then
differ by a quadratic character $\nu$. The half-spin comparison gives
$V_8\simeq V_8\otimes\nu$, so if $\nu\ne1$ there is a nondegenerate
$\nu$-line, by semisimplicity. The lift of the product of the
reflections in this line and in the trivial line removes the
discrepancy, by the Clifford commutator.

\emph{Step 3: the parameter on $G$.} For $G$ take a special conjugator
on the seven, correcting the determinant by a scalar, and lift it to
$\operatorname{Spin}_7$. The image of the distinguished unit spinor
transforms by the possible quadratic discrepancy of the two lifts. If
this character is nontrivial, it occurs on a nondegenerate line in
$V$, by the spin decomposition $1+V$. The Clifford volume of the
orthogonal complement transforms by that character, and composing with
it removes the discrepancy. The connected centralizer in
$\operatorname{Spin}_7$ has an open orbit at every fixed unit spinor.
Indeed the tangent surjection for the transitive spin action on the
unit quadric stays surjective on the invariants of the reductive
image. The unit quadric of the fixed space is irreducible if its
dimension is positive, and if it consists of two points the central
sign exchanges them. Thus the spinors can be aligned, which gives
conjugacy in their stabilizer $G_2$. The uniqueness in
Theorem~\ref{iia:forward}(iii) of the pure Arthur parameter of a fixed
Langlands parameter now aligns the global Arthur triples. This order
of the argument matters at residual parameters.
\end{proof}

\begin{lemma}[The automorphic cycle on an elliptic eight]\label{iit:actualcycle}
Suppose that the full image of the given Arthur parameter has no
nonzero invariant vector in $V$. Then the centralizer of the spin lift
in $\operatorname{Spin}_8$ is $Z(\operatorname{Spin}_8)\times S$, its
reduced centralizer is $S$, and Arthur's character on this quotient is
$\epsilon_\psi$. The automorphic trace of the cycle counts
each $\theta$-stable selected tensor product once, with the canonical
actions defined in the proof.
\end{lemma}
\begin{proof}
\emph{Step 1: the centralizer and the sign.} The decomposition
$\mathfrak{so}(V_8)=\mathfrak g_2\oplus V\oplus V$ shows that $V_8$ is
elliptic, hence a multiplicity-free sum of irreducible orthogonal
representations. An element of its spin centralizer acts by signs on
the unique invariant lines of the vector representation and of one
half-spin representation. The center gives these two signs
independently, and fixing both unit vectors leaves exactly the pinned
$G_2$. Thus the centralizer in the spin group is the product of its
center with the centralizer in the pinned $G_2$, the two having
trivial intersection, and its reduced group is $S$.
Equivalently, a proper orthogonal sign on $V_8$ lifts to the centralizer
precisely when the determinant character of its negative summand is
trivial, since its Clifford volume transforms by that character. The
two extra copies of $V$ contribute the square of a sign in
\eqref{iib:sign}, which gives the equality of the two Arthur characters.

\emph{Step 2: the comparison on the special orthogonal group.} We use
the comparison of Proposition~\ref{iit:puretrace} on split
$\mathrm{SO}_8$ only through its weak outer sum: specifically, the
diagonal of Proposition~\ref{iit:inverse}, Lemmas~\ref{iit:filter}
and~\ref{iit:sorting}, and Lemmas~\ref{iit:column} and~\ref{iit:whole}
for the local identities \eqref{pi:twisted-transfer-1} and
\eqref{pi:classical-transfer-2} in
Proposition~\ref{iib:classicaltrace}. The trivial line gives one global
orientation. Locally the vector transposition fixes every special
member in the arithmetic kernel. Indeed it preserves the parameter, by
reflection in a trivial line, and a moving pair has zero coefficient
by Lemma~\ref{iit:lines}, since its two coefficients are then equal.
Thus an outer orbit of nonzero arithmetic weight consists of a single
local equivalence class, with weight one, and on an orbit of total
weight zero every automorphic multiplicity is zero, by positivity.
This gives the individual comparison on the special orthogonal group.
We then apply Proposition~\ref{iit:recover} to
$\mathrm{SO}_8\to\mathrm{PSO}_8$. The multiplicity-freeness it requires
is Lemma~\ref{iit:lines} on the special group, and the proof of the
proposition uses the automorphic restriction \eqref{iib:common} and the numerical
comparison of Theorem~\ref{iim:comparison}. In particular the adjoint
arithmetic kernel before selection restricts to the special one
without repetitions, by Proposition~\ref{iid:full}. No comparison of
twisted packet characters on $\mathrm{PSO}_8$ has been used.

\emph{Step 3: uniqueness of a fixed lift.} We check this independently
of a choice of enhancements on $\mathrm{PSO}_8$. At a local field $K$
put $N_0=\operatorname{im}(\mathrm{SO}_8(K)\to\mathrm{PSO}_8(K))$.
Two irreducible representations sharing a constituent on $N_0$ differ
by a character $\xi$ of $\mathrm{PSO}_8(K)/N_0$. Indeed on the
finite-dimensional intertwining space conjugation by this compact
abelian quotient is smooth, by fixing finitely many generators for
the restricted source and their images; take an eigenline. The
quotient is the multiplier modulo squares, by the split similitude
description. On the quotient by the image of
$\operatorname{Spin}_8(K)$ the flat boundary gives exponent two and
$1+\theta+\theta^2=0$, also in characteristic two. Thus
$\xi^\theta/\xi=\xi^{\theta^2}$. If both lifts are $\theta$-stable,
the right side is a self-twist of the first, hence so is $\xi$. This
proves uniqueness. More explicitly, let a $\theta$-stable candidate
$\Pi'$ have a special constituent in common with an automorphic lift
$\Pi$, and write $\Pi_v=\Pi'_v\otimes\xi_v$. The two rotations of
$\Pi_v$ differ by the twist $\xi_v^\theta/\xi_v^{\theta^2}=\xi_v$,
which is trivial on $N_0$. They have a common special constituent at
every place, the spherical one at almost all places. The rotations of
the automorphic tensor product are both automorphic, in the same
generalized eigenspace, so multiplicity one on restriction makes them
isomorphic. Then $\Pi$ is $\theta$-stable, and local uniqueness gives
$\Pi_v=\Pi'_v$. This does not require the collection of local
differences to be an automorphic character. Consequently the vector
transposition fixes each $\theta$-stable lift, since it conjugates the
cycle to its inverse.

\emph{Step 4: the canonical cycle.} On such an irreducible
representation take intertwiners $T,R_0$ for the cycle and the
transposition with $T^3=R_0^2=1$. If $R_0TR_0^{-1}=aT^{-1}$ then
$a^3=1$, and rescaling $T$ by the unique cube root with square $a^{-1}$
gives an extension to the permutation group. Two extensions differ by
a character, trivial on the cycle. This defines the canonical cycle
and fixes the spherical line. On a $\theta$-stable global tensor
product the pinned action likewise extends to this group, and the
tensor product occurs once. The same character argument therefore
fixes the global scalar. Moving triples of tensor products have zero
trace.
\end{proof}

\begin{lemma}[Two fixed lines]\label{iit:eight}
Suppose $V_8=2\cdot1+A+A^\vee$ with $A$ an irreducible
determinant-one three on the full product, either bounded
or $\chi[3]$ with $\chi^3=1$. There is no discrete contribution of the
whole group at this eight. The proper isolated contributions have
weight $1/6$ per fixed inducing datum under rotation, with a second
weight $1/2$ only for $A\simeq A^\vee$.
\end{lemma}
\begin{proof}
If a term of the whole group occurred, Theorem~\ref{iia:forward} would
give it a pure elliptic Arthur parameter at that very level. Linear
character comparison and purity recover the full Jordan blocks, even
for the three middle weights of equal dimension of the cubic list. The
connected centralizer in the orthogonal group is a torus of dimension
two: the first multiplicity plane gives $\mathrm{SO}_2$, and the other
gives a linear torus or another $\mathrm{SO}_2$. Passing to a central
cover does not change this dimension, since the commutator to a
finite kernel is constant on a connected torus. This contradicts
\eqref{iia:elliptic} for the Langlands parameter of such a term and for
each of its lifts to a central cover. It
excludes residual terms as well, including those at the singular
weights $(1,1,0,0)$ with $\chi=1$. In particular no vanishing is
inferred from the Main Theorem for an elliptic eight. The same
argument excludes a proper inducing Levi subgroup for an elliptic full
list, since its connected center centralizes the full list.

For a discrete Levi hit its connected center must be maximal
in this connected centralizer. Otherwise a larger torus
centralizing the center lies in the Levi and contradicts
Levi ellipticity. In vector coordinates the two torus
weights on the four planes can be taken as $(x,x,x,y)$
up to even signed permutation and the choice of the last
weight. The six vanishing roots are the differences among
the first three coordinates. This gives the $A_2$ Levi,
with linear three and one character, up to the scalar
quotient. The two inducing lists are $A,A^\vee$ with
trivial last character, once when identical. They give
multiplicity-one linear data by Theorem~\ref{iib:split},
including determinant characters for $\chi[3]$. A signed
permutation normalizing the three coordinates modulo their
permutations can only negate all four or none. Thus the
relative group has order two with nontrivial element $w=-1$
on the apartment. For a pinned representative use the
$A_2$ of the six triality-fixed roots. Its perpendicular
plane is the nontrivial rational rotation representation,
with characteristic polynomial $t^2+t+1$. The rotation
acts trivially on the linear derived roots and fixes the
specified central character. Hence $\theta$ fixes each
datum, and $w\theta$ fixes only a self-dual one. The
absolute determinants of $1-\theta,1+\theta$ are three
and one. Divide their inverses by two as in
\cite[\S14.5]{LL}. There is no additional division by
the number of distinct data.
\end{proof}

\begin{lemma}[The isolated terms of the leading comparison]\label{iit:selection}
For the bounded, root and subregular parameters no positive-dimensional
family of terms enters the leading comparison. The term of the whole
group on $G$ is the automorphic discrete trace at the prescribed
Langlands parameter, with the spherical idempotents outside $P$. The
only possible terms of proper Levi subgroups are those of
Lemma~\ref{iit:eight}.
\end{lemma}
\begin{proof}
\emph{Step 1: extraction.} We use the finite-level Levi sums, the
compact contours and the regular terms of the fine spectral expansion
\cite[Theorems 7.1.1 and 11.3.1, Propositions 14.4.2--3 and
\S14.5]{LL}, with the chamber operators of \cite[\S\S5.2--5.3]{LL}. Fix the
reserved averages of Lemma~\ref{iit:averages} and their compact
levels, then a moving split place as in Lemma~\ref{iit:leading}, whose
Iwahori level is included in forming the finite family list. We apply
the polynomial cut, the restoration of arithmetic degree twists and
the orthogonal norm identity of Lemma~\ref{iit:filter}. In fact each
inclusion of placed tori has finite kernel. Restriction to a component
of a fixed degree family still has finite fibers, since an unramified
degree twist at one good place is a nonzero power map on its torus.
Thus the closed-image argument there uses only the common algebra
described above. We use the invariant metric from the eight,
restricted to the smaller groups. The prescribed real vector $x$ lies
in the dominant fixed plane.

\emph{Step 2: the strict losses.} Choose a regular direction close to
$x$ in the fixed plane, or any regular direction there if $x=0$. One
may add a small vector in the image of $1-\theta$, orthogonal to this
plane, preserving strict dominance. After rational approximation and
scaling, take this addition in $(1-\theta)$ of the integral lattice.
The folded direction is unchanged, and one can avoid the finitely many
proper degree walls. The maximum at $x$ stays unchanged, and all the
strict losses for $b\ne0$ persist, also on the smaller placements. The
uniform estimate of Lemma~\ref{iit:filter} discards these families. In
detail, on every compact contour the normalized step on the finite
Jacquet filtration has phases times fixed diagonal absolute values. In
a power of this matrix the number of strict filtration steps is
bounded by the dimension, also for a fixed derivative after the
polynomial bound is increased. The chamber operators on this fixed
compact picture are bounded, and composing with the pinning preserves
the bound. Thus after division by the target exponential one gets
$O((1+k)^a e^{-\delta k})$ for some $\delta>0$ on every shifted family,
without dividing by any difference of unit phases. At $x=0$ the
squared norm identity excludes all such shifts already.

\emph{Step 3: the unitary terms on $G$.} At a unitary hit, the
restored Levi parameter is pure in its commuting part. Its full Jordan
blocks in a linear representation are recovered by successively
subtracting the longest ones. On $G$ and on its two centralizers we
use Lemma~\ref{iit:alignment}. In particular the restored full
image in $G$ is elliptic. This
includes the binary row of the twisted side, with the same torus
embedding.

\emph{Step 4: the twisted side.} On the triality component the unique
$\theta$-fixed lift of Lemma~\ref{iit:alignment} gives the prescribed
eight. When $V$ has no full invariant the eight is elliptic since
$\wedge^2V=V\oplus\Lie(G)$. Otherwise the long-root three and its dual
give Lemma~\ref{iit:eight}, as checked for the individual lists below.
Its two possible normalizers have zero-dimensional fixed spaces.
Finally the ternary row of the twisted side has eight $\End^0(B)$ for
a projective three. Its good eigenvalues also consist of two ones and
three reciprocal pairs with a choice of product one, by taking
successive ratios. The sign test of Lemma~\ref{iit:alignment}
therefore recovers the eight. If the eight is elliptic no proper Levi
subgroup can hit, by the finite kernel of the adjoint embedding. Even
a discrete hit of the whole group would have zero invariant Lie
algebra on this row, whereas $V_8$ has a fixed line. In the other case
pull the full image back under the central cover of the projective
group. Exactly two invariant vectors in $\End^0(B)$ force three
distinct character summands in $B$, by the sum of squares of
multiplicities. This contradicts the irreducible three in $V_8$. Thus
every surviving family has integration dimension zero.

\emph{Step 5: the leading sum.} On the fixed lift the leading sum with
enhancements for the twisted side is the folded Weyl sum. In fact the
fixed Weyl elements permute the chambers meeting the regular part of
the pinned plane simply transitively. Every invariant chamber meets
that plane, by averaging an interior point. The two folded walls give
the central simple reflection and the product of the three commuting
outer reflections, generating the twelve sectors. Apply
Lemma~\ref{iit:leading} on the pinned toral placement. For the smaller
groups the prescribed translation assignments are the corresponding
Weyl cosets, hence reconstruct the same sum. As in
Lemma~\ref{iit:filter} recurrence makes its leading coefficient
nonzero. This cancels only the local factor normalized on the
spherical line. The isolated operators, including the two proper ones,
retain their global scalars.
\end{proof}

\subsection{Bounded parameters and the local tempered identity}
\label{iit:bounded}

This subsection treats the trivial Arthur homomorphism. It proves the
projection for bounded parameters (Proposition~\ref{iit:boundedresult})
and, from it, a local identity for discrete tempered parameters
(Corollary~\ref{iit:coxeter}) that the cubic calculation uses. We
first record the local characters on the folded open set and the
order of the two endoscopic transfers.

\subsubsection{Local characters on the folded open set}\label{iit:germs}

We record the local properties of characters on the free regular open
set of Lemma~\ref{iit:chart} that the global argument uses: local
constancy, the Jacquet and induction formulas, separation, and the
generic coefficient read off from the germ at the identity. Throughout,
$L\vartheta$ denotes $G$ or $\mathrm{PSO}_8\theta$, and the characters on
$\mathrm{PSO}_8\theta$ are twisted characters of representations with an
intertwiner for $\theta$.

\begin{lemma}[Contraction, flags and separation]\label{iit:foldflags}
At the regular values $\gamma$ of Lemma~\ref{iit:chart} the characters
of representations of finite length, on $G$ and on
$\mathrm{PSO}_8\theta$, are locally constant functions. At an element
contracting a parabolic subgroup this function is the character of the
unnormalized Jacquet module. For the normalized parabolic induction of
a representation of the Levi subgroup $M$ of a pinned parabolic
subgroup, each fixed flag of $\gamma$ is transverse, and a fixed flag
at which $\gamma$ has Levi value $m\vartheta$ contributes
\[
  \Theta_{M,\vartheta}(m\vartheta)
       \left(R_M(m\vartheta)/R_L(\gamma)\right)^{1/2}.
\]
For corresponding pinned parabolic subgroups on the two sides, the
rational fixed flags are indexed by the same rational Weyl cosets. On
$G$, test functions supported in this open set separate the characters
of any finite list of distinct irreducible representations.
\end{lemma}

\begin{proof}
Let $x$ be a regular element, in $G$ or in $\mathrm{PSO}_8\theta$, and put
$d=1$ or $d=3$ respectively, so that $x^d$ lies in the group.

\emph{Step 1: local constancy when the power is compact.} First
suppose that $x^d$ is regular and compact modulo the split center, in
the group or in a Levi subgroup. We work with the level systems and
the finite convex exhaustions of \S\ref{pi:cyclic-pairs-s4}, retaining
the action on orientations, and give the details of the uniformity at
a nonsplit torus. Put $T_x=Z(x^d)^\circ$. After a small rational
conjugation, small perturbations of $x$ have the form $tx$ with
$t\in T_x$ near one. Indeed, conjugate the regular power into its
torus by the smooth slice. The perturbed element then normalizes that
torus with the same action, since the quotient of the normalizer by
the torus is discrete.

Choose representatives of the finitely many types of facets. If a
facet is fixed by $x$, carry it to its representative, conjugating $x$
at the same time. The conjugated powers stay in a compact set, since
they stabilize the representative and have bounded central degrees,
and the same holds for a perturbation fixing the facet. The root
discriminant of these powers stays bounded away from zero. In a
faithful matrix representation all the projectors onto the weight
spaces of the torus are then uniformly bounded in these frames. Indeed
they are regular on the finite cover ordering the torus of the regular
power, which over a splitting field is given by the Weyl cover of the
regular semisimple locus, and each entry satisfies a monic polynomial
whose coefficients are regular after inverting the discriminant.
Consequently $t-1$, a sum of these projectors times $\chi(t)-1$, is
uniformly small in every such frame. It fixes the face and acts
trivially on the coefficient space, in either direction of comparison,
so the same faces are fixed, with the same traces, at every cutoff.
The exhaustions can be chosen invariant under the bounded action on the
reduced building and under a small compact subgroup normalized by it,
as in \S\ref{pi:cyclic-pairs-s4}, and a small conjugation in that
subgroup does not change the truncated traces. Averaging over the
resulting neighborhood, and using that each compactly supported test
function has finite-dimensional image, proves local constancy. This
argument uses the regularity of the power and allows the diagram
action to have order $p$.

\emph{Step 2: the Jacquet formula.} In general take the parabolic
subgroup defined by the slopes of $x^d$. Its radicals and its Levi
subgroup of slope zero are preserved by $x$, and the power is compact
modulo the center on the Levi subgroup. The compact subgroup argument
of \eqref{pi:cyclic-pairs-C} applies verbatim to $x$, acting by the
diagram and by conjugation. Indeed positive powers contract the
contracting radical and inverse powers contract its opposite, because
their $d$-th powers do, and the action on the middle is bounded. With
the three product subgroups there, for $z$ in the small middle
translate of $x$, the map in \eqref{pi:cyclic-pairs-C} has unit
Jacobian on the rescaled lattices, so it carries the product
probability measure onto the double coset. On the invariant space the
Jacquet quotient kills precisely a subspace on which the averaged
action of $z$ is nilpotent, since $z^{-j}K_+z^j$ exhausts the radical.
Its image consists of all the middle invariants, as one sees by
translating lifts to make them $K_-$-fixed and averaging. Thus the
traces of these probability measures agree with those of the middle
translates, and refining the normal subgroups proves the equality on
the whole chart. For contraction in an outer radical with a noncompact
Levi value we first refine by the slopes inside the Levi subgroup. At
sufficiently large translations the total contracting radical is the
product of the two, so transitivity gives the stated formula for the
outer radical.

\emph{Step 3: separation.} A linear relation among characters on $G$
that holds on the indicated open set therefore holds for all test
functions. Indeed, on bounded charts we use
Lemma~\ref{pi:compact-cutoff}, multiplying its discriminant by an
invariant polynomial that excludes the extra divisors. On the chart of
slopes we use the same cutoff on the middle translate, restricting
that polynomial and multiplying it by the Levi discriminant; the
restriction is nonzero since the Levi subgroup contains a maximal
torus. The equality on double cosets of Step~2 returns the relation on
the whole chart. A finite covering and Lemma~\ref{iib:square} give
separation.

\emph{Step 4: induction and fixed flags.} In a compact chart of flags
the kernel of the translation by $\gamma$ is supported on
$z'=\gamma^{-1}z$. To take the trace, replace the delta function on the
diagonal by probability measures on shrinking balls. At a fixed flag
change variables by $z\mapsto z-\gamma^{-1}z$. The inverse Jacobian
divides the inducing trace times $\delta_N(m)^{1/2}$ by
$|\det(1-\Ad(m)\vartheta\mid\Lie N)|$, where $N$ is the radical and
$\delta_N(m)=|\det(\Ad(m)\mid\Lie N)|$ is the modulus character. The
opposite tangent space with the inverse action has the same
determinant, by pairing the roots, and this gives the displayed ratio.
For a representation of the Levi subgroup we first average in its
group variable in a product chart on the parabolic subgroup, so that
the trace there is the regular Levi character of Steps~1 and~2.
Compactness removes the complement of the neighborhoods of the fixed
flags. Over the splitting field only invariant Bruhat cells can
contribute. Their minimal representatives have fixed pinned lifts, and
in such a cell the origin is the only fixed point, by the height
filtration and the invertible blocks of the orbit roots. This also
proves transversality. The resulting list of flags descends by the
common ordering cocycle, and each rational flag is represented over
the ground field by its split Bruhat chart. This proves the rational
assertion, and shows why no toral Lie determinant enters the induction
formula.
\end{proof}

\begin{lemma}[Split generic coefficient]\label{iit:foldgerm}
On the common split invariant torus take a regular integral
cocharacter $\bar\lambda$. On the component choose any integral
lift $\lambda$ to the split torus of $\mathrm{PSO}_8$. Use
$\bar\lambda(1+\varpi^j)$ on $G$ and
$\lambda(1+\varpi^j)\theta$ on the component. As $j\to\infty$ the
limit of the character multiplied by $R^{1/2}/12$, with $R$ as in
\S\ref{iit:orbitals}, is the trace on the pinned Whittaker
coinvariants. Under this operation the transfers to $G$ of the
stable characters of bounded parameters of $\mathrm{SO}_4$
and $\PGL_3$ have value one.
\end{lemma}
\begin{proof}
\emph{Step 1: the Whittaker side.} We first show that the ray does
not depend on the lift. On the adjoint split torus the fundamental
coweights form a permutation basis, so the coinvariant lattice has one
generator for each orbit and the projection on cocharacters is
surjective. Two lifts differ by $(1-\theta)\mu$ for an integral $\mu$,
so the two arguments on the component are twisted conjugate over the
ground field. The fixed Weyl lifts move the projected ray to the
dominant chamber. The regularity needed concerns the orbit roots: for
an orbit $\mathcal O$ of absolute roots the integer
\[
           a_{\mathcal O}=
              \left\langle\sum_{\alpha\in\mathcal O}\alpha,
                                      \lambda\right\rangle
\]
is nonzero, and it depends only on $\bar\lambda$. The valuation of the
corresponding root difference is $jp^{v_p(a_{\mathcal O})}$, since
after the $p$-power has been taken out the remaining exponent is a
unit. The cube on the component has the pairings
$(3/|\mathcal O|)a_{\mathcal O}$, which are nonzero as well. Thus for
large $j$ these arguments belong to the required open set, also in
characteristic three, and all the valuations used in the radial
estimates are bounded above by a fixed multiple of $j$. The lift
itself is congruent to one to precision $j$. These are the only bounds
on the ray needed below.

On $G$ we apply \eqref{pi:whittaker-germ-1} with trivial extension;
its average over the lower data is a single value, because the center
is trivial. For $\mathrm{PSO}_8\theta$ we adapt the proof of
Theorem~\ref{pi:whittaker-germ-result1}, keeping the diagram action on
the face spaces and in the flag equation. In the
fixed apartment we use the basis $b_i$ of sums of fundamental coweights
over the two simple orbits $i$. The integral translation lattice is
the whole lattice $L$ in this basis. For a unipotent element $v_0$ put
$t_i(v_0)=\sum_{\alpha\in i}(v_0)_\alpha$ in simple coordinates and
$r_i=v_K(t_i(v_0))$. The fixed torus acts by independent scalars on the
two sums, and on compact sets these sums have geometric upper tails in
valuation, by the projection to simple coordinates. The horoball
calculation \eqref{pi:whittaker-germ-2}--\eqref{pi:whittaker-germ-3}
therefore gives
\[
 C(s)=s^2\xi_1\xi_2\,d_{\rm Wh}+O(s^3),
 \qquad
 C(s)=\sum_\tau\int c_\tau(v_0)
              e^{-s(h_\tau-\xi(r))}\,dv_0 ,
\]
where $r=\sum_i r_i b_i$, $\xi_i=\xi(b_i)$ for the invariant positive
functional $\xi$ there, and $d_{\rm Wh}$ is the trace on the pinned
Whittaker coinvariants. Indeed that proof uses the oriented fixed
facets modulo translations, with the level system preserved by the
pinning, and the traces $c_\tau$ now use the action of $v_0\theta$.
Translations permuting the types of vertices transport a face and its
orientation back by inverse maps. The averages over units give the
same two geometric sums, since the Whittaker characters are
nondegenerate on every simple coordinate.

\emph{Step 2: the radial sum.} For a torus argument $\delta$ the
radial change of variables $v_0=u^{-1}\delta\theta(u)\delta^{-1}$ is
triangular by height, with determinant $R^{1/2}$ by the orbit blocks.
Thus the inverse coordinates have valuations bounded below by
$-O(1+j)$, as in \eqref{pi:whittaker-germ-5}. The maximum in
\eqref{pi:whittaker-germ-4}, also on a fixed facet, may be taken over
$W^\theta$. Indeed the barycenter of the orbit of a maximizing vertex
still maximizes, since the height is affine there, and its direction
from the origin has an invariant supporting face in the spherical
link. The minimal Weyl representative $a$ of its position from the
pinned chamber is fixed. In the split residue a chamber containing
that face has a representative $b\dot a$ with $b$ in the Borel
subgroup, and $\dot a\dot w_0$ is an opposite chamber, since
$\dot a^{-1}b\dot a\in B^-B$ by ordering the roots. The opposite-germ
proof of \eqref{pi:whittaker-germ-4} thus gives equality with a fixed
Weyl element.

\emph{Step 3: the dominant part.} For the analogue of
\eqref{pi:whittaker-germ-7} one must keep the automorphism in the flag
equation. When all $t_i(v_0)$ are nonzero the only geometric flag fixed
by $v_0\theta$ is the pinned flag. Indeed an invariant Bruhat position
other than the identity takes a whole simple orbit to negative roots
under its inverse. Twisted conjugation by unipotent elements preserves
the simple sums, whereas membership in that position forces the
corresponding sum to vanish. On $r_i\le\epsilon j$ the projective
incidence estimate of \S\ref{pi:whittaker-germ-s5}, applied to this
equation with multiplier $\prod_i t_i(v_0)$, puts all the flags of
$v_0\delta\theta$ in the opposite cell to precision $cj$, with
$c>\epsilon$ for sufficiently small $\epsilon$. For $w\in W^\theta$
write
\[
 u^{-1}\dot w=\bar u_w a_w n_w,\qquad
 D_w=a_w w^{-1}(\delta)\theta(a_w)^{-1}.
\]
Then $D_w$ is near one to that precision, up to a bounded loss, so
$\nu(a_w)$ is fixed by $\theta$. After $\bar u_w$ has been removed, the
simple coordinates have the form $y_\alpha-\alpha(D_w)y_{\theta^{-1}\alpha}$
with $y_\alpha=\alpha(a_w)(n_w)_\alpha$, and we solve around the orbit.
The numerator has valuation $r_i$ and the denominator has valuation
$m_{wi}=v_K\bigl(1-\prod_{\beta\in i}(w\beta)(\delta)\bigr)$. Since the
simple roots in each orbit commute, the rank-one step of
\S\ref{pi:whittaker-germ-s5} changes $w\nu(a_w)$ by
\[
 (m_{wi}-r_i)\,w\sum_{\alpha\in i}\alpha^\vee .
\]
Thus $w\nu(a_w)=Q_w-r+wr$, with $Q_w$ independent of $v_0$ and of size
$O(1+j)$. This gives exactly the translated maximum in
\eqref{pi:whittaker-germ-7} on the fixed lattice. The exceptional
volume is exponentially small, and the constant-term estimate of
\S\ref{pi:whittaker-germ-s6} costs only a polynomial there. Translating
by $r\in L$ leaves the leading lattice integral $|W^\theta|/(\xi_1\xi_2)$.
Multiplication by $C(s)$ gives the assertion, since $|W^\theta|=12$.

\emph{Step 4: the smaller groups.} On the smaller groups the untwisted
calculation used on $G$ applies, with their own Weyl orders. For the
projective
group $\PGL_3$ and for $\GL_2$ one uses the reduced building, ignoring
a split center, and the full adjoint translation lattice. For the
linear pair modulo scalars the building is the product of the two
trees. One may use the two separate rank-one cutoffs and then the
product of their limits; equivalently, one uses the lattice sum of
\S\ref{pi:whittaker-germ-s6} on the product, with the products of
faces as cells and the two commuting rank-one steps. The translation
lattice has finite index in the adjoint lattice, and summing over the
missing centers as there averages the Whittaker data. The full
restriction of the pair has dimension one for every such datum,
because the radical and its nondegenerate characters are the same as
on the linear pair. On each split regular chart all weights are one,
and by \eqref{iit:foldmatch-eq} the normalized character of the smaller
group is summed over $12/|W_H|$ placements. This gives the value one.
\end{proof}
\space
\subsubsection{The order of the two endoscopic transfers}\label{iit:order}

The two smaller groups of $G$ enter \eqref{iit:folded} through
transfers, and one must identify which power of the vertex element
each transfer computes. We first prove the arithmetic identity in
which this order is not yet determined (Lemma~\ref{iit:unstable}), and then
identify the order by a global argument with auxiliary linear
parameters (Proposition~\ref{iit:orderedfold}).

For each of the two nonidentity vertices of the alcove, of orders
$m=2,3$, fix one embedding $\widehat H=Z_{\widehat G}(s_0)$, where $s_0$
is the vertex element. For $m=3$ the smaller group $H$ is $\PGL_3$. For
$m=2$ it is the group of pairs in $\GL_2\times\GL_2$ of equal
determinant modulo scalars. A bounded parameter is then a pair of
two-dimensional parameters with mutually inverse determinants, and we
use the whole restriction of the corresponding representation of
$\GL_2\times\GL_2$ to the pairs of equal determinant, with the scalars
divided out. For a bounded L-parameter $\Psi$ with values in $\widehat H$
write $Y(\Psi)$ for the stable character of $H$ at $\Psi$, the character
at $s=1$, tested on \eqref{iit:foldmatch-eq}; thus $Y(\Psi)$ is a
distribution on $G$. These descriptions follow from
Proposition~\ref{pi:linear-result1} and central branching, or from the
identity trace in Proposition~\ref{iid:full}. In particular the stable
characters do not depend on the choice of a test function on $H$ with
the prescribed stable orbital integrals.

Let $\sigma$ be a bounded Langlands parameter for $G$ whose
centralizer group $S$ is finite. For $s\ne1$ in $S$ we conjugate $s$
to $s_0$ and write $\Psi^s$ for the resulting parameter with values in
$\widehat H$. At a place of $P$ the localization $\Psi^s_v$ is formed in
the common frame before the Deligne triple is completed. Indeed $S$
centralizes the entire local restriction, hence the finite inertia,
the logarithm of the monodromy and the semisimple and unipotent parts
of the image of Frobenius. The weight grading of the pure
Weil--Deligne completion is therefore preserved, and the opposite
member of its centered triple is unique; this holds inside
$Z_{\widehat G}(s)$ as well. A further commuting logarithm only
restricts the coefficient, as in Theorem~\ref{pi:joint-result}. No
choice of generator is made after localization.

\begin{lemma}[Zero stable orbital integrals at one place]\label{iit:unstable}
Suppose that at one place of $P$ the test function $h_v$ on $G$ has
zero stable orbital integrals. Then
\begin{equation}\label{iit:smallonly}
 \Theta_{\sigma,P}(h)=\sum_{[s]\ne[1]}
 \frac{1}{|Z_S(s)|}\prod_{v\in P}Y(\Psi^s_v)(h_v),
\end{equation}
the sum running over the conjugacy classes of $S$ other than that of
the identity. This identity holds before the order of the transfers
has been identified on any parameter of $G$.
\end{lemma}

\begin{proof}
An element $s\ne1$ of $S$ has semisimple centralizer of full rank,
since a positive-dimensional central torus of the centralizer would
centralize the parameter. In the closed alcove the two vertices other
than the origin have coefficients two and three in the highest root,
with connected centralizers $\mathrm{SO}_4$ and $\SL_3$. The terms of
the smaller groups at $\sigma$ are indexed by the conjugacy classes of
the pairs $(\sigma,s)$, hence exactly by the classes $[s]\ne[1]$ of $S$.
Indeed two conjugations of $s$ to $s_0$ differ by an element of
$\widehat H$, and the class of the composite parameter in $\widehat G$
is determined by the seven-dimensional representation, by
Lemma~\ref{iit:alignment}. There is no term of a proper Levi subgroup,
by Lemma~\ref{iit:selection}. At the given place we take zero as the
principal match of $h_v$. In \eqref{iit:folded} this removes the entire
twisted side, including its corrections.

It remains to compute the centralizers. On the linear three,
irreducibility follows from the finiteness of the centralizer, and
Schur's lemma leaves the scalar group of order three. On the binary
side both two-dimensional linear factors are irreducible for the same
reason. A symmetry of the smaller parameter lifts to intertwiners of
the two factors with opposite scalar twists, and conversely two such
intertwiners can be rescaled to determinant one. The kernel consists
of the relative sign, so $|Z_S(s)|=2|X|$ for the group $X$ of opposite
self-twists. Thus Lemma~\ref{iit:averages} and its restriction
calculation give exactly the two denominators. This argument uses the
discrete linear spectrum and leaves the multiplicities on $G$ unknown.
\end{proof}

\begin{lemma}[Two independent linear prescriptions]\label{iit:linearplaces}
Let $F_0=\F_p(t)$ be the rational function field in characteristic
$p$, and write $S_n^D$ for the $n$-dimensional irreducible
representation of the Deligne $\SL_2$. For $m=2,3$ there is a bounded
global parameter of the smaller group over $F_0$, with cuspidal linear
factors, whose local components at distinct places are as follows. At
a place $d$ it is
\[
 \begin{array}{c|c}
 m&\text{linear data at }d\\ \hline
 2&S_2^D\ \text{and}\ B_d\\
 3&\omega S_3^D
 \end{array}
\]
where $B_d$ is an irreducible two-dimensional representation of the
Weil group of determinant one and $\omega$ is an unramified character
of exact order three. At each of two further places it is any prescribed bounded parameter
of the smaller group, exactly for the discrete linear factors and up
to an arbitrarily small change of the unitary inducing parameters for
the other linear factors. The composite parameter in $\widehat G$ is
pure of weight zero and has $S=\langle s_0\rangle$.
\end{lemma}

\begin{proof}
\emph{Step 1: lifting the binary parameter.} For $m=2$ the covering of
$\widehat H$ by the product $\SL_2\times\SL_2$ of the two special
factors has kernel the diagonal sign. Pushing this obstruction into the opposite scalars
gives zero locally, since $H^2(K,\Q/\Z)=0$ for the constant torsion
module. Its $p$-part vanishes by Artin--Schreier theory, and its other
primary parts by local duality, since the inverse limit of the roots
of unity in $K$ under successive powering is zero. To apply this to the
Weil part, first remove an unramified factor in the identity torus
centralizing the parameter, so that Frobenius has finite order. A
power of Frobenius centralizes the finite inertia and lies in the
connected closure of its own powers, so a commuting root in that torus
suffices. Lift the finite image as above, lift the Deligne group
through the isogeny, and restore the unramified factor through the
covering torus. The two lifts commute with the Deligne group by
connectedness. We obtain bounded two-dimensional parameters with
opposite determinants. Opposite unramified twists can change the first
determinant freely on a uniformizer, so we need only extend its
prescribed characters of the units to an idele class character of
finite order. Cancel their product on the constants by a character of
the units at a fresh place. After the deeper units are killed, the
character extends from the image of the units in the ray class group,
which is finite in degree zero with cyclic quotient by the degree.
Thus the two global central characters may be taken inverse to each
other. For the three we take trivial central character.

\emph{Step 2: local test functions.} We approximate with these central
characters fixed. On each linear group fix a compact open subgroup
whose idempotent $e$ is nonzero on the desired representations, and
work in $e\cH e$. The tempered cuspidal supports meeting it form a
compact set, with finitely many unitary families by the description by
segments. Each support determines the tempered member, by subtracting
the centered segments of greatest length first. The families for
distinct types of segments are disjoint after permutations and
unramified stabilizers have been identified, and an unramified orbit
of a discrete series with prescribed central character is finite.
Thus a prescription as in the lemma contains an open set of positive
Plancherel measure in this space of supports. Indeed, on a unitary
family the Plancherel density is positive off its proper root divisors,
and a discrete member has positive formal degree. Fixing the central
character only disintegrates along unramified scalar twists, which
preserve the density. We choose the compact open subgroup small enough
for $e\cH e$ to meet the whole chosen neighborhood.

Elements of the Bernstein center times $e$, and their adjoints,
separate the compact space of supports. Uniformly approximate a
nonzero continuous function supported in the desired open set and take
an adjoint square. Plancherel evaluation, of total mass $e(1)$ on
$e\cH e$, gives a test function $z=eze$, compactly supported modulo
the center, with
\[
 z(1)>\varepsilon e(1),\qquad
 \|\pi(z)\|\le\varepsilon
 \quad\text{off the prescribed set on the tempered spectrum}.
\]
This construction works on the product of the prescribed places. At a
fresh place we use in addition a matrix coefficient of a supercuspidal
representation with the specified unramified central character. Such a
representation is obtained by regular tame induction from the
unramified extension of degree two or three, with a tame character
trivial on the residue units of the base, followed by an unramified
twist; for example, take a generator of the characters of the quotient
of the residue multiplicative groups, whose Frobenius orbit has the
indicated prime length. The same construction gives $B_d$.

\emph{Step 3: the global parameter.} Form the Poincar\'e series of $e$
times this matrix coefficient, using any nonzero compactly supported
factors with the required central character at the remaining
exceptional places. It is cuspidal, since the integrals of the matrix
coefficient over the radicals vanish. Shrink the support about the
identity at one more unramified place. In the squared norm and in the
matrix entry against $z$ only the identity modulo the center now
contributes. Indeed, before the shrinking, both products of supports
project into a fixed compact subset of the adelic projective group.
Only finitely many rational points meet it, and every rational point
other than the identity stays away from the identity at the new place.
The two entries are therefore $e(1)$ and $z(1)$ times the same positive
factor. All cuspidal constituents are tempered by
\cite[VI.9--10, VII.4--6]{Laff}, so the strict inequality forces a
constituent in the prescribed set. We apply this separately to the
linear factors. No common ramification set outside the prescriptions
is needed here.

\emph{Step 4: the centralizer.} The resulting parameters are pure by
the linear theorem. At $d$ the centralizer of the composite completion
is exactly $\langle s_0\rangle$. For the pair of planes, the centralizer
of the Deligne $\SL_2$ of the first plane is the complementary
$\SL_2$, and $B_d$ leaves its center. For the three, the centralizer of
$\omega(\Fr)$ is $\SL_3$, and the principal triple leaves its center.
The global centralizer embeds in this local one by the completion
argument preceding Lemma~\ref{iit:unstable}, and it contains $s_0$ by
construction.
\end{proof}

\begin{proposition}[A common order at all places]\label{iit:orderedfold}
Fix the characteristic of the field and the conventions for the
coefficients. For each of the two embeddings there is a unit $e_m$
modulo $m$, independent of the residue degree and of the bounded
parameter, such that
\begin{equation}\label{iit:ordfold}
 Y(\Psi)= X_{v,s_0^{e_m}}
\end{equation}
on the free regular open set, where the right side is the character at
$s_0^{e_m}$ of the composite parameter in $\widehat G$. In particular
$e_2=1$. In every sum over the conjugacy classes of $S$ one may take
$e_3=1$, after a simultaneous reindexing.
\end{proposition}

\begin{proof}
The idea is to compare the global identity \eqref{iit:smallonly} with
the form of the discrete trace given by the matrix action of
Appendix~\ref{iim:main}, in which the exponent of $s_0$ is common to all places,
for the auxiliary parameters of Lemma~\ref{iit:linearplaces}.

\emph{Step 1: a common exponent.} For a global parameter as in
Lemma~\ref{iit:linearplaces} all the local changes of basic class are
trivial, since the group is simply connected. We can therefore apply
the assertion of Theorem~\ref{iim:comparison} for finite families on
this group itself. Its numerical consequence \eqref{iib:column} gives
\begin{equation}\label{iit:pairedpowers}
 \Theta_{\sigma,P}\ \in\
 \sum_{j=0}^{m-1} k\,\bigotimes_{v\in P}X_{v,s_0^j}.
\end{equation}
Indeed, at a bounded completion the Deligne orbit is open, so by
symbol support only this tempered list occurs, and
\eqref{pi:arthur-fibre-5} gives its enhancements on the dual joint
fiber. We expand the character of the common module against those
enhancements. We use only that the exponent $j$ is the same at every
place of $P$; its coefficient is unknown and may be zero. All the
lists are finite by \S\ref{pi:finite-fibres}, so one can take the union
of the test functions at a common detecting level. Equivalently, one
tests the resulting finite tensor against a finite spanning set of
evaluations and uses that one family throughout. This use of the
matrix action precedes any determination of the individual
multiplicities.

\emph{Step 2: the detecting place.} At $d$ we take a test function of
zero stable orbital integrals that selects the identity orientation of
the smaller parameter in \eqref{iit:smallonly}. It exists for the
following reason. On an elliptic torus $T_e$ the rational classes of
$G$ form a torsor under $H^1(K,T_e)$, dual to $\widehat T_e^{\Gamma_K}$,
since $H^1(K,G)=1$. Fourier projection onto the ordered point kills
the stable sum and all the other components of that order, since the
stabilizer is exactly the Weyl group of the smaller group, and the
nonzero absolute factor on the chosen component divides out. In the
binary case take an elliptic value at which the character of $B_d$ is
nonzero, and a regular value of the same determinant in the same
quadratic torus for the Steinberg factor. Such values exist by
elliptic orthogonality and variation on the norm-one torus, and the
Steinberg value there is the negative of the trivial value. In the
ternary case the two global orientations give the two smaller
parameters $\omega S_3^D$ and $\omega^{-1}S_3^D$ in the fixed
embedding. On the chosen component their elliptic characters are
linearly independent, by \S\ref{pi:stable-action-s3} on $\PGL_3$, so a
linear combination of these Fourier test functions retains just the
first. All choices can avoid the extra divisors, which have measure
zero. Equivalently, one can distinguish the determinants on a
separable totally ramified cubic torus.

\emph{Step 3: order two.} After this evaluation the term $j=0$ in
\eqref{iit:pairedpowers} is killed by \eqref{pi:inner-stability-1}. At
every place of $P$ without prescription take the split germ of
Lemma~\ref{iit:foldgerm}, which has value one on each smaller transfer,
and on each $X_{v,s}$ by the trivial Whittaker enhancement. Comparison
with \eqref{iit:smallonly} gives, for the two remaining variables,
\[
 Y(\Psi_1)\otimes Y(\Psi_2)\ \in\
 \sum_{1\le j<m} k\,
 X_{1,s_0^j}\otimes X_{2,s_0^j},
\]
where the subscripts $1,2$ denote the two further places. The scalar
from the detecting place is nonzero, and the passage to limits takes
place in a finite-dimensional span. The same proof works with one
remaining variable. This proves the assertion for $m=2$, the scalar
being fixed by the split germ.

\emph{Step 4: order three.} For $m=3$ take as reference the ternary
parameter of Lemma~\ref{iit:linearplaces} with a fixed primitive value
on geometric Frobenius over $\F_p((t))$, and use it at two rational
points of $\mathbb P^1_{\F_p}$ other than $d$; this is possible also for
$p=2$. Its three characters $X_{v,s_0^j}$ are linearly independent, by
the character table of $C_3$, the bounded correspondence and
Lemma~\ref{iit:foldflags}. A tensor square in the displayed diagonal
span has just one nonzero coordinate, and the germ fixes it to one.
Now keep one reference place and use an arbitrary specified place for
the other. Every residue degree is available on this curve, and
comparing the reference coordinate forces the same power at the other
place. The order is transported with the pair under a change of
frame, including a conjugation interchanging the two generators.

\emph{Step 5: all bounded parameters.} We pass from the dense
prescriptions to every bounded parameter. The exact discrete
prescriptions already include the composite in $\widehat G$, even when
it is not discrete, of a discrete parameter of the smaller group.
Otherwise a nonzero split central direction of the proper inducing
Levi subgroup in $\widehat H$ commutes with $s_0$ and with the entire
varying parameter. Its centralizer in $\widehat G$ is a torus or
$\GL_2$, and the centralizer of the parameter there is connected, so
$s_0$ acts trivially on the enhancements. By \eqref{pi:chambers-4} the
character at $s=1$ is induced from this Levi subgroup, with the linear
or toral parameter varying by unitary twists of its inducing blocks.
The stable character of the smaller group is likewise induced, with
the restriction to equal determinants in the binary case. The traces
are continuous, also at a point of reducibility, by the compact model
of induction. Taking limits therefore gives \eqref{iit:ordfold}
everywhere.

\emph{Step 6: reindexing.} Finally $s\mapsto s^{e_3}$ permutes the
global conjugacy classes of order three, with unchanged centralizers
and unchanged sign. Restriction in the common frame commutes with this
operation, also where the local component becomes trivial. Thus this
power disappears from the sum over the classes.
\end{proof}
\space

\subsubsection{The bounded projection}

\paragraph{Continuation to both triples.}
Proposition~\ref{iit:orderedfold} applies also to the bounded
variations in Proposition~\ref{pi:bounded-transfer}. Indeed each of the
two inclusions is the full connected centralizer of the indicated
element $s$. Taking invariants of the bounded part and then of $s$
gives precisely the calculation in the Lie algebra of the smaller
group, with both triples unchanged. Completing a graded orbit there
gives the same residual exponent in the ambient group, and the
inclusion is constant throughout its variation. The fixed space of
$s^{e_m}$ is the same, and we apply the proposition with that element
on the contributing orbits. The source in \eqref{pi:transfer-joint} is
the whole restriction to equal determinants with scalar descent, or
the descended linear three, by Theorem~\ref{pi:linear-result2} and
Proposition~\ref{iid:full}. The Arthur element $c=h_A(-1)$ of the
source is central and acts trivially on the split form. By
Theorem~\ref{pi:arthur-sign-result1} the insertion on $G$ is
$cs^{e_m}$, hence $1$ in the root calculation, where $s=c$, and
$s^{e_m}$ in the cubic calculation. The ternary sum is reindexed only
after the product over the places of $P$ has been taken.

\begin{lemma}[The stable line]\label{iit:stable}
Let $\Phi$ be a bounded L-parameter of $G$ at a place $v$. The only
stable combinations of the characters of the members of its L-packet
are the multiples of $X_{v,1}$.
\end{lemma}
\begin{proof}
The characters $X_{v,s}$ at representatives $s$ of the conjugacy
classes of $\pi_0 Z_{\widehat G}(\Phi)$ form a basis of the span of
these characters, since the members are parametrized by their
enhancements. Remove $X_{v,1}$, which is stable by
\eqref{pi:inner-stability-1}. A semisimple representative
$s$ of a remaining class and $\Phi$ centralize no common
nonzero cocharacter. Otherwise both lie in a proper
Levi, a torus or $\GL_2$, where the centralizer of $\Phi$
is connected. Thus $Z_{\widehat G}(s)$ has full semisimple
rank and the smaller parameter is discrete. The two
nonidentity alcove vertices have orders two and three
and give precisely the stated centralizers.

For one order conjugate all these representatives to $s_0$,
inverting the generator first if needed in \eqref{iit:ordfold}.
The resulting smaller parameters are pairwise nonconjugate
there, by conjugacy of pairs. Take an elliptic regular
value of the smaller group in the common open. Its torus
$T_e$ is elliptic in $G$. On the rational classes upstairs
take the Fourier coefficient specified by $s_0$. The
pairing is perfect by local torus duality and $H^1(K,G)=1$.
It kills a stable sum and selects just this ordered component,
since the Weyl stabilizer of $s_0$ is the Weyl group of
its connected centralizer. In particular it separates
the inverse ternary placements. Divide out the common
nonzero transfer factor. This gives a vanishing combination
of the smaller stable discrete characters. These are
independent on this open by the discrete orthogonality
of \S\ref{pi:stable-action-s3}, since their lists are
disjoint and the regular exclusions have measure zero.
This kills every remaining coefficient.
\end{proof}

\paragraph{The generic coefficient.}
We use Lemma~\ref{iit:foldgerm} to read the pinned Whittaker trace,
with twelve folded Weyl placements on either side. The
two binary transfers agree there. On an elliptic bounded
eight, Lemma~\ref{iit:actualcycle} and the generic enhancement give one line with genuine pinned action. We verify the
scalar also on the proper inductions of Lemma~\ref{iit:eight}
for bounded $A$. At the places of $P$ take pinned generic
coinvariants and elsewhere spherical lines, including
the conductor exceptions among the places of $P$. This gives
one line by the open cell and linear genericity. Transport
for the pinned permutations followed by the chamber
operators gives a genuine action by the chamber law and
unitary regularity \cite[\S2.3, Theorem (3)--(6)]{BL},
\cite[\S\S5.2--5.3, 7.2 and 14.1]{LL}. The pinned
derived group of the Levi is fixed and its cuspidal
representation descends to $\PGL_3$. Thus the cycle acts by one.

For $A=A^\vee$ it remains to evaluate $w$. We use the
nondegenerate coefficient of the Eisenstein map on this
very inducing space. In a convergence chamber only the
open cell survives, since on every other cell a simple
root subgroup acts through the inducing radical. There
the cuspidal coefficient factors by uniqueness. At the
places of $P$ compact sections on the open cell give local
integrals regular and nonzero at zero shift. Outside
$P$ the factor relative to the inducing spherical
functional at Satake value $t$ including the shift is
\[
           \prod_{\beta>0,\ \beta\notin M}
                     (1-q_v^{-1}\beta^\vee(t)).
\]
Indeed divide the spherical Whittaker integral by its
Levi counterpart, first with independent variables
\cite[\S5, Theorem 5.4]{piCS}. In vector coordinates
the nine roots are the three pairwise sums among the
first three entries and their six sums and differences
with the last. Up to changing chambers these give three
triples of $A$ or $A^\vee$ with central shifts. The
inverse partial $L$-values at one are finite and nonzero.
Compact cohomology in degrees zero and one has weights
at most zero and one by \cite{iiaWII}, and an eigenvalue
$q$ in degree two would require arithmetic coinvariants,
excluded by irreducibility. Thus the global coefficient
continues with nonzero value at zero. At that point the
functional equation identifies it with itself composed
with the global intertwining operator for $w$ on the automorphic
induced representation, by linear multiplicity one. This proves
scalar one for $w\theta$ as well, without normalizing any local
intertwining operator at a ramified place.

\begin{proposition}[Bounded projection]\label{iit:boundedresult}
Let $\psi$ be a pure elliptic Arthur parameter for $G$ with trivial
Arthur homomorphism, and let $\sigma=\sigma_\psi$. Then
\eqref{iib:projector} holds on $G$. For
trivial global centralizer its proof does not use
Proposition~\ref{iit:orderedfold} or Lemma~\ref{iit:stable}.
\end{proposition}
\begin{proof}
\emph{Step 1: reduction to the generic coefficient.}
Corollary~\ref{iib:emptyrow} excludes every irreducible representation
outside the tempered packet, since the Deligne orbit is open and the
other triple is zero. For $S=1$ the numerical assertion of
Theorem~\ref{iim:comparison} and \eqref{iib:column} give a common
multiple of $\bigotimes_vX_{v,1}$ on any finite collection of test
functions, also when the collection is enlarged by a generic test
function. Otherwise take a test function of zero stable orbital
integrals at one place. Lemma~\ref{iit:unstable} and
Proposition~\ref{iit:orderedfold} give the automorphic trace on this
test function as
\[
                  \sum_{[s]\ne[1]} |Z_S(s)|^{-1} X_s .
\]
Thus the difference from the right side of \eqref{iib:projector} is a
multiple of $\bigotimes_v X_{v,1}$, by Lemma~\ref{iit:stable} at each
place. It remains to evaluate the generic coefficient.

\emph{Step 2: the generic coefficient.} If $V$ has no fixed vector,
$1+V$ is elliptic. Indeed the seven has no nonzero invariant
alternating form, since $\wedge^2 V=V\oplus\Lie(G)$ and the second
invariant space is zero by ellipticity. Thus its orthogonal
centralizer has zero Lie algebra. There is no ordered ternary term,
since its centralizer fixes a line, and the comparison group gives one
by the generic line. If there is a fixed vector, the reductive image
fixes a nondegenerate line and lies in the long-root $\SL_3$. Its
three $A$ is irreducible, since otherwise a torus would centralize the
image. Thus this line is the whole fixed space of the seven. Its
pointwise stabilizer in $S$ contains just the center of $\SL_3$, by
Schur's lemma. The other component of the stabilizer of the line acts
by inversion on this center and by the contragredient on the three,
and it contributes exactly when $A\simeq A^\vee$, since an intertwiner
can be scaled to determinant one. Hence $S=C_3$ or $S_3$, and there
are respectively two or one ordered ternary classes. We use
Lemma~\ref{iit:eight}, and Lemma~\ref{iit:selection} excludes the
adjoint three on the twisted side. The two binary terms cancel at the
generic coefficient, with the same opposite self-twists on either
side. The ternary terms on $G$ give $2/3$ for a three that is not
self-dual and $1/3$ for a self-dual three. The totals are $2/6+2/3$
and $1/6+1/2+1/3$. Every proposed insertion also has generic
coefficient one by the Whittaker normalization. This kills the stable
difference.
\end{proof}

\begin{corollary}[A local comparison obtained before interchange]
\label{iit:coxeter}
Let $X_{v,1}$ be the character at $s=1$ of a discrete tempered
L-parameter of $G$ at a place $v$. For every principal match $(h,f)$
at $v$,
\begin{equation}\label{iit:beforeexchange}
       X_{v,1}(h)=\sum_{\theta\Pi\simeq\Pi}
              \tr\bigl(\Pi(f)T_\Pi\bigr),
\end{equation}
the sum running over the $\theta$-stable members $\Pi$ of the
corresponding bounded adjoint list, with the canonical cycles $T_\Pi$
of Lemma~\ref{iit:actualcycle}.
\end{corollary}
\begin{proof}
We use a curve with the prescribed completion and choose an
auxiliary place of large residue order $q$. On the dual
torus take a Coxeter element $w$. Its polynomial is
$t^2-t+1$, so $T^w=1$ and $\ker(q-w)$ has prime-to-residue
order $q^2-q+1$. Each root hyperplane meets it in $O(q)$
points by taking a nonzero two-row minor of the equation
lattice with a root as one row. Choose a regular element
in the kernel. A lift of $w$ has sixth power in $T^w$.
These elements give a finite tame Weil parameter with
trivial centralizer by the tame relation, using inverse
Frobenius if necessary. A proper cuspidal support would
put it in a proper Levi subgroup, so the member of its L-packet is
supercuspidal.

We use \cite[Appendix, Lemma A.1]{piGHS} with this member and a
discrete member at the prescribed place. The pseudo-coefficient test
function prescribes the cuspidal support. This fixes the semisimple
parameter, by compatibility with induction, and gives that very
supercuspidal representation at the auxiliary place. We take an
occurring Langlands parameter of this cuspidal space and use
Theorem~\ref{iia:forward}. At the auxiliary place a local L-parameter
whose orbit is not closed would have its semisimplification in a
proper Levi subgroup, so the restriction of this Langlands parameter to
the auxiliary place already has trivial centralizer. The global
centralizer is trivial, and the Arthur $\SL_2$ is trivial by
\eqref{iia:shadow} and purity. Indeed the largest real weight on a
local Jordan block is the sum of the two highest weights in half
units, whereas a semisimple parameter with finite image has only
weight zero. There is no fixed vector in the seven, since its
pointwise stabilizer would give the symmetry of order three. We apply
the bounded result just proved. At the prescribed place the tempered
completion of the semisimple parameter is unique, and the smaller
contributions are absent because the global centralizer is trivial.
In \eqref{iit:folded} the selected adjoint side is therefore the
unsigned product of Lemma~\ref{iit:actualcycle}, and the untwisted
side is the product of the characters $X_{v,1}$, by
Proposition~\ref{iit:boundedresult}. We contract at all other places
of $P$ by Lemma~\ref{iit:foldgerm}, which has value one on both sides.
This proves \eqref{iit:beforeexchange} before any calculation with a
subregular Arthur triple.
\end{proof}
\space
\subsection{Two root calculations}\label{iit:roots}

This subsection treats the two root homomorphisms
(Proposition~\ref{iit:rootprojection}). Their sign is a complete root
number, and the proof needs two globalizations in which it takes both
values at once. The auxiliary cuspidal place in the following
construction is common to the two globalizations, including its type
(Lemma~\ref{iit:twosigns}). The freedom to add unspecified
ramification in a globalization would lose control of both root
numbers.

\begin{lemma}[Two choices of sign]\label{iit:twosigns}
At a finite set $Q$ prescribe discrete series of $\PGL_2$.
There are two cuspidal representations with those members, spherical
outside $Q$ and two other places, whose two-dimensional parameters
have opposite complete root numbers, and whose symmetric cubes have
opposite complete root numbers as well.
\end{lemma}
\begin{proof}
At a fresh $u$ add Steinberg to one prescription and its
unramified quadratic twist to the other. At $Q\cup\{u\}$
take a compact projection $e$ seeing the prescribed tensor.
In the product of the tempered Bernstein supports seen by $e$ that
tensor is isolated. Indeed the unramified
ambiguity for a supercuspidal is finite, and the shifted
Steinberg supports are disjoint from the unitary principal
torus and from each other. The prescribed tensor has
positive Plancherel mass. The center and its adjoints
separate these supports, so by uniform approximation followed
by taking an adjoint square there is a positive compact test $z$ in
$e\cH e$ with
\[
      z(1)>\epsilon e(1),\qquad
      \|\pi(z)\|\le\epsilon
              \quad\text{on every other tempered tensor}.
\]
Indeed approximate the indicator with error tending to
zero. Plancherel evaluation on $e\cH e$ has finite mass
$e(1)$ and the limiting value at one is positive.

At a place $t$ of large degree take the central projection
$p_t$ of one finite cuspidal irreducible of
$\PGL_2(\F_q)$ of dimension $\gg q$, inflated to the vertex
compact of volume one, zero elsewhere. Such an irreducible
exists without a character table. The sum of squared degrees
of the noncuspidals is at most $(q/2+1)(q+1)^2$, by finite
Borel induction with inverse characters paired, using the
two Borel double cosets. Subtract from $q(q^2-1)$ and use
the $O(q)$ conjugacy classes by rational canonical form.
A nonidentity projective centralizer has size $O(q)$.
Column orthogonality therefore gives
\[
                 |p_t(g)|/p_t(1)=O(q^{-1/2})
                           \qquad(\bar g\ne1).
\]
The chosen finite type has no intertwiners off the vertex
compact. In a nontrivial Cartan coset the intersection
contains a root subgroup reducing onto the unipotent
on one side and to the identity on the other. Thus compact
induction is irreducible and this type determines one
supercuspidal. In particular integrals on translates of
a radical vanish by the finite unipotent average.

Form the Poincar\'e series of $e\otimes p_t$ with hyperspecial
units elsewhere. It is cuspidal by unfolding. Its norm
squared and its matrix entry against $z$ unfold, by the
projection identities, to sums over rational points with
local factors $e,p_t$ and $z,p_t$, respectively. Both
supports lie in a fixed adelic compact independent of $t$.
The finitely many nonidentity points reduce nontrivially
for all sufficiently large $t$. Dividing by $p_t(1)$
therefore gives limits $e(1)$ and $z(1)$ respectively.
Take the same sufficiently large $t$ and the same finite
type for both constructions. All the cuspidal local
members are tempered by the linear theorem
\cite[VI.9--10, VII.4--6]{Laff}. The strict gap forces the
wanted tensor in each expansion.

At $u$ the two systems to test are the Jordan blocks of the Deligne $\SL_2$
of lengths two and four. Cubing the quadratic twist leaves
it unchanged. The quotient by the monodromy kernel has
odd dimension in either case, giving ratio $-1$ by the
monodromy determinant. At other ramified places the systems
coincide. Unramified factors and additive conductor changes
give no ratio by determinant one. This proves both assertions.
\end{proof}

\paragraph{Extraction at one or two places of $P$.}
For the short and for the long root put $(D_1,D_2)=([2],B)$ or
$(B,[2])$ respectively, where $[d]$ denotes the irreducible
representation of dimension $d$ of the Arthur $\SL_2$. The centralizer
of the root triple is the other root $\SL_2$. Thus ellipticity says
that its two-dimensional representation $B$, of determinant one, is
irreducible, and $S=\{1,c\}$ with $c$ the common central involution.
In the Lie algebra the two adjoint representations are supplemented by
$\operatorname{Sym}^3D_1\otimes D_2$, the span of the four positive
mixed root spaces and their opposites, and this is the
$(-1)$-eigenspace of $c$. Reading off the Arthur weight $-1$ in
\eqref{iib:sign} gives respectively
\[
       e=\epsilon_\psi(c)=w(B)
            \qquad\text{or}\qquad
       e=w(\operatorname{Sym}^3 B),
\]
where $w$ is the complete root number over the original constants.
The eight is
$1+\operatorname{Sym}^2D_1+D_1\otimes D_2$.
In the long case $\operatorname{Sym}^2 B$ has no
trivial constituent and its orthogonal summands are distinct.
Indeed it is the trace-free endomorphism space of an irreducible
two, and a character in it occurs once by Schur. In
dimension three a repetition of a larger irreducible representation is impossible.
A pair that is not self-dual would force a remaining trivial line
by the determinant. Thus in either case the eight is
elliptic. Its proper Levi terms are excluded by
Lemma~\ref{iit:eight}. The ternary row of the twisted side would
have the adjoint of a projective three. In the case
of a nontrivial root grading of type $(2,1,1)$ its top
space has dimension one and the middle quotient comes
from the two plus one decomposition with complementary
torus. Its weight-one plane is a sum of characters,
whereas the root list has the irreducible $B$. The
other root has weights $(1,1,0)$ and is excluded by
the grading. The ternary row on $G$ would fix a vector
of the seven. The two binary rows use the equal-determinant
restriction of the ordered linear pair, a character on
one factor and $B$ on the other. There is no common
opposite twist since one factor is a character.

At each place of $P$ we use principal matches $(h_v,f_v)$ and set
$U_v=X_{v,1}(h_v)$ and $Y_v=X_{v,c}(h_v)$. Write $V_v(f_v)$ for the
full binary transfer from the twisted side with the specified
ordering. For the adjoint list put
\[
 (A_v,B'_v)(f_v)=
      \sum_{\theta\Pi\simeq\Pi}(1,b_\Pi)\tr(\Pi(f_v)T_\Pi).
\]
Here $\Pi$ runs through the $\theta$-stable members with nonzero
joint fiber, $T_\Pi$ is the canonical cycle, and $b_\Pi$ is the sign
of $c$ on the joint fiber, which is a line by the special restriction
in Lemma~\ref{iit:actualcycle}. By that lemma the two adjoint terms
have global weights $1/2$ and $e/2$. The binary transfer on $G$ is
$U_v$, by the continuation in \S\ref{iit:bounded}, since the insertion
is $c^2=1$. Thus \eqref{iit:folded} gives the identity
\begin{equation}\label{iit:rootidentity}
    2\Theta_{\sigma,P}(h)=\prod_v U_v+\prod_v A_v
                         -\prod_v V_v+e\prod_v B'_v .
\end{equation}
Here and below the products are over the places of $P$, with the
chosen spherical components outside $P$.

\begin{lemma}[One split coefficient]\label{iit:extreme}
Fix one of the two root gradings, with dominant half Arthur grading
$x$. On the Levi subgroup of $x$ take the central translation $a$ in
the direction of $x$ and a regular split ray $m_j$ tending to one, as
in the proof, with the matched elements on the component. There is one
linear functional $\mathscr L_v$ on the restrictions of the characters
of the two sides to the elements $m_ja^n$, computed as follows: for
each fixed $j$ it keeps the coefficient of the exponent $x$ in the
values at large $n$, and it then takes the germ as $j\to\infty$. It
has nonnegative integral values on the characters of irreducible
representations of $G$, and it has value one on each of
$U_v,Y_v,A_v,B'_v,V_v$ for a root parameter of this grading, with
arbitrary Deligne logarithm on the complementary two.
\end{lemma}
\begin{proof}
On $\mathrm{PSO}_8$ the vector coordinates of $x$ are
$(1,\tfrac12,\tfrac12,0)$ or
$(\tfrac12,\tfrac12,0,0)$. Thus the grading Levi has the
middle node or the three outside nodes. On $G$ it has
one node. Let $a$ be the translation by an integral multiple of the
metric direction of $x$ lifting to $\operatorname{Spin}_8$, and use its
projection on $G$. The pairings agree since $x$ is fixed. With ambient
half-discriminants the contracting formula gives the
normalized opposite Jacquet trace with Levi half-discriminants
by Lemma~\ref{iit:foldflags}. Fix a point $m_j$ of a regular split
ray in the Levi subgroup, of the form used in
Lemma~\ref{iit:foldgerm}.
For large $n$ the normalized trace at $m_ja^n$ is a finite sum
$\sum_\xi c_\xi\xi^n$ over distinct nonzero bases $\xi$, the
generalized eigenvalues of $a$ on the opposite Jacquet module. Indeed $a$ is
central in the Levi subgroup and fixed by the pinning, so the
nilpotent part of its action commutes with the other operators and
contributes terms of trace zero. Such an expansion is unique on every
tail of the integers. We keep the sum of the $c_\xi$ over the bases
$\xi$ whose absolute value is given by the exponent $x$ on $a$; this is
linear in the character, even when larger exponents occur. Only then
do we take the limit along the Levi ray: on the Levi subgroup of $G$
take the split generic germ
divided by two, using the rank-one calculation of
Lemma~\ref{iit:foldgerm}. This reads a nonnegative multiplicity on the
character of \emph{any} irreducible representation of $G$, even if a
larger exponent occurs.

Here is why on the joint lists this operation keeps exactly
the aligned head. The prescribed Deligne orbit $C$ lies in
the closure of the orbit $Y$ of a contributing irreducible representation by
symbol support. With $z$ the common half diagonal and $y$
the dominant real part for $Y$, the bound
\eqref{pi:marked-characters-1} gives
\[
   \|z\|^2-\|x\|^2=n(C)\le n(Y)=\|z\|^2-\|y\|^2,
\]
strict off the aligned orbit. We use connected representatives
meeting the closure. By \eqref{pi:positive-quotient-1} the
exponent in the unit direction of $x$ is at most $\|y\|$.
Equality at $\|x\|$ forces the entire Levi exponent to be
$x$, by first variation inside its face. Thus
\eqref{pi:positive-quotient-2} leaves the specified tempered
inducing member once.

For the nodes $I$ of this Levi on either adjoint group use
the cover
\[
           \prod_{i\in I}\GL_2\times\prod_{j\notin I}\mathbb G_m .
\]
We use the pinned derived maps, the fundamental coweights on
$\operatorname{diag}(t,1)$ and the remaining coweights
on the extra tori. The nodes in $I$ are nonadjacent, so
the maps commute. A scalar in factor $i$ maps by
$2\omega_i^\vee-\alpha_i^\vee$ into the remaining torus.
Compensating these scalars gives the whole kernel by
the simple-root basis. It is split, so the cover is onto
on points. Branching and Proposition~\ref{pi:linear-result1}
now give a single possible tuple with one generic line.
The trivial enhancement exists on the split group and
\eqref{pi:arthur-fibre-5} gives the trivial joint line.
The pinned permutations lift to the displayed cover.
On the three identical factors the canonical cycle is the
literal permutation, since both extend to the permutation
group. Its trace is the trace at the product by contracting
a basis around the cycle. On the fixed node the twisted trace is the
untwisted trace. This proves the assertion on $U_v$, $Y_v$, $A_v$ and
$B'_v$.
The same germ on both sides may use $z_0^2$ for
$z_0=1+\varpi^j$ since the valuation of $z_0^2-1$ lies
between $j$ and $2j$. No openness of squaring is needed.
Finally the two binary transfers agree on split boxes
by the identical ordered assignments of weight one,
so $V_v$ has the value of $U_v$.
\end{proof}

\begin{proposition}[Both root projections]\label{iit:rootprojection}
For either root homomorphism and every finite set $P$ of places,
\[
        \Theta_{\sigma,P}=\tfrac12(X_1+e X_c).
\]
\end{proposition}
\begin{proof}
The idea is to use the two globalizations of Lemma~\ref{iit:twosigns},
which differ only in the global sign $e$, to separate the four terms
of \eqref{iit:rootidentity}, and then to identify the signed cycle
trace by the common module of Theorem~\ref{iim:comparison}.

\emph{Step 1: an auxiliary twisted test function.} First let the
prescribed local partner at $v$ be discrete. For an auxiliary twisted
test function $g$ take the Steinberg partner at another place $w$ of
$P$, and two elliptic matrices of equal determinant in the same
separable quadratic torus. Vary their norm-one coordinates
independently to avoid the finitely many exceptional root equations.
The Weyl action is minus one, and its dual fixed torus has four
points. The three components of order two on the four rational boxes
are the three nontrivial characters, times nonzero absolute factors
in Lemma~\ref{iit:foldmatch}. Indeed the stabilizer lattice with this
Weyl action is the direct sum of two sign lattices. The placements of
the binary datum form the quotient of the folded Weyl group by its
subgroup of order four, and they give the three distinct nonzero
classes modulo two. Taking the signed sum for one component kills the
principal term and the other two. The Steinberg value there is minus
the trivial value, by the two flags, so $V_w$ does not vanish.

\emph{Step 2: the two globalizations.} We apply
Lemma~\ref{iit:twosigns} with $Q=\{w\}$, $\{w,v\}$ and $\{v\}$ in turn,
using the two elliptic root parameters furnished by the linear theorem
in each case. Contract every other place $u$ of $P$ by $\mathscr L_u$,
taken for the grading of the given root homomorphism, on the same
elements of the two sides and for both globalizations, and call the
resulting automorphic traces $D_Q^\pm$, according to the global sign.
By Lemma~\ref{iit:extreme},
\[
   2D_Q^\pm=\prod_Q U_u+\prod_Q A_u-\prod_Q V_u
                                     \ \pm\prod_Q B'_u .
\]
The factors at the retained places do not change between the two
choices. Put
$(h_w,f_w)=(0,g)$ and add the two equations, first for $w$ alone and
then retaining $v$ as well. The results are
\[
       A_w(g)=V_w(g),\qquad A_w(g)A_v=V_w(g)V_v .
\]
Consequently $A_v=V_v$ on every twisted test function, since its
principal pushforward can be matched on $G$. The equations for
$Q=\{v\}$ give $2D_v^\pm=U_v\pm B'_v$.

\emph{Step 3: the signed cycle trace.} We apply
Theorem~\ref{iim:comparison} and \eqref{iib:column} to the last two
globalizations separately. Write $L_v^\pm=(U_v\pm Y_v)/2$ for the
characters of the two eigenspaces of $c$. On the contracted places
the split extraction gives one on $L_u^+$ and zero on $L_u^-$, by
Lemma~\ref{iit:extreme}. Thus the coefficients of $L_v^+$ and $L_v^-$
in each $D_v^\pm$ are the dimensions of the corresponding eigenspaces
of its own multiplicity module. In particular they are nonnegative
integers, also when the generalized eigenspace is zero. The sum
$D_v^++D_v^-$ is $U_v=L_v^++L_v^-$, and the split values of $D_v^+$
and $D_v^-$ are one and zero. If $L_v^-=0$ the answer follows
immediately. Otherwise $L_v^+$ and $L_v^-$ are linearly independent,
by their split values. The only
alternative to $B'_v=Y_v$ is $B'_v=U_v$, since the negative split value
is zero and the single copy of $L_v^-$ must go to one of the two sums.
This alternative would make $U_v$ vanish on every test function on $G$
with zero principal pushforward, by taking zero as the twisted test
function. We use the same four-box test on $G$, with the torus of an
elliptic regular value at which the discrete two has nonzero
character; such a value exists by \S\ref{pi:stable-action-s3} on
$\PGL_2$. The first linear character has nonzero value there, and its
determinant can be matched by varying in that torus. This excludes
the alternative. The argument uses the ordered transfer on $G$ and the
identity on the regular component of order two, and avoids tensoring
a symbol by a character of the open stabilizer.

\emph{Step 4: toral partners.} For a toral partner $\chi+\chi^{-1}$
the complementary centralizer on $G$ is connected. On the eight, dual
pairs have linear centralizer and a repeated symplectic type has
symplectic centralizer. For the short root the two odd signs are
killed by the center. For the long root the only potential extra sign
is a simultaneous reflection at $1,\chi^2$ when $\chi^2$ is a
nontrivial quadratic character, and it has nontrivial determinant
obstruction to the spin lift. This also covers $\chi^2=1$, when the two
orthogonal multiplicity spaces in question coalesce. Thus, after the
Arthur $\SL_2$ has been moved to the Deligne $\SL_2$, the tempered
L-packets on the split groups are singletons. Induce the corresponding
twist of the Steinberg representation for the root or for the full
orbit of roots. By tempered induction and generic dimension one this
gives one copy. Corollary~\ref{pi:aubert-single} and the Aubert
induction formula give the normalized induction of the character on
moving back to the Arthur $\SL_2$. The cycle is literal transport,
since this extends to the pinned permutation group. Both signs on the
singleton are positive, by Lemma~\ref{iit:extreme}. On the binary
source one obtains the corresponding induced character by linear
restriction.

\emph{Step 5: nonsplit flags.} It remains to check the transfer of
these inductions on nonsplit flags. Place the root at a simple node
$i$ in each comparison. By Lemma~\ref{iit:foldflags} a rational flag
on the ambient side amounts to a rational component over the
invariant base in $T_\theta/\langle s_i\rangle$. On the smaller side it
specifies both the binary component and the flag above that
component. The inducing characters have the same value on the
quotient by this coroot. The numerators of the radical ratios agree,
by the orbit product in Lemma~\ref{iit:chart}, and the absolute
discriminant in \eqref{iit:foldmatch-eq} changes the denominator of
the smaller group into the ambient one.

The remaining factor is one. Indeed the Weyl image on a contributing
component is contained in $\langle s_i\rangle$. Outside the chosen
pair every orbit is asymmetric, with positive gauge preserved, so we
take trivial character data there. The common pair has the same
character data and the same Weyl lift on both paths in
Lemma~\ref{iit:foldmatch}, using the product over the orthogonal arms
for their reflection. Hence the dual torus cocycle is one. For the
splitting class we work on the simply connected chart. Write
$e_1,e_3,e_4$ for the arms and $b$ for the middle coroot, and put
$E=\sum_je_j$ and $a=\bar e_j$. The lattices $(E,b)$ and $(a,b)$ of
the fixed and the quotient torus have permuted bases for the
reflection: for $x\mapsto-x$, $y\mapsto y+dx$ with $d=1,3$, use
$y+(d-1)x/2$ and its translate. Thus the stabilizing torus has trivial
$H^1$, by Hilbert's Theorem~90. The projection to $(a,b)$ admits an
equivariant section. For the middle reflection take $a\mapsto e_1$,
$b\mapsto b$. For the arm reflection take
\[
        a\mapsto \tilde a=e_1+e_3-e_4,\qquad
        b\mapsto b+(E-3\tilde a)/2 ,
\]
since this reflection negates every arm and adds $E$ to $b$. Choose
the torus representative $\nu$ by this section, or by the identity for
the comparison on $G$. It is rational in the descended torus. The
cochain equation makes the first entry a cocycle in the fixed torus,
and trivializing it there leaves $\nu$ unchanged. The remaining
pairing of $(1,\nu)$ with $(1,s)$ is one. This proves the equality of
the five characters on matched test functions for toral partners.
Substituting both local calculations in \eqref{iit:rootidentity} gives
the assertion.
\end{proof}

\subsection{The cubic calculation}\label{iit:cubic}

This subsection treats the subregular homomorphism
(Proposition~\ref{iit:cubicprojection}). The subregular triple leaves
a permutation group on three letters. Let $\Gamma\le S_3$ be the image
defining the \'etale cubic algebra, and let $\delta$ and $P_2$ be the
sign and the standard representation restricted to this image. Then
$S=Z_{S_3}(\Gamma)$ acts through the same common frame at every place
of $P$. The eight is $1+\delta+P_2[3]$, by Example~\ref{pi:fold-sign}.
All Jordan blocks of the adjoint representation have odd length, so
$\epsilon_\psi=1$. For the tempered completion with the triples
exchanged, the groups whose irreducible representations are the
enhancements of the members on the split adjoint comparison group are
\[
 \begin{array}{c|cccc}
       \Gamma_v &1&C_2&C_3&S_3\\ \hline
       \text{group of enhancements on }\mathrm{PSO}_8&C_2&C_2&1&1 .
 \end{array}
\]
Indeed the two planes in the split case have simultaneous
determinant signs. For $C_2$ there are four signs with
properness and even parity on the two $\delta$ positions,
modulo the scalar. For $C_3$ the nontrivial pair has a
connected linear centralizer. For $S_3$ properness and
the determinant obstruction of $P_2[3]$ leave the scalar.
These calculations concern the adjoint comparison group. In particular
there are at most two tempered members, and each is $\theta$-stable.
Indeed the pinning preserves the unique generic member, and hence
also the other member if it is present. Each member therefore carries
the canonical cycle defined in Lemma~\ref{iit:actualcycle}.
On $G$ the split standard enhancement has dimension two.

\begin{lemma}[Interchanging on the folded open set]\label{iit:aubert}
On principal matches for the subregular triple,
\[
        A_v(f_v)=\sum_{\theta\Pi\simeq\Pi}\tr(\Pi(f_v)T_\Pi)
                              =X_{v,1}(h_v),
\]
the sum running over the complete list of $\theta$-stable adjoint
members.
\end{lemma}
\begin{proof}
Move the subregular triple to the Deligne $\SL_2$ with its entire Weil
action. The centralizer is $Z_{S_3}(\Gamma_v)$, so this gives a
discrete tempered L-parameter of $G$. We start with
\eqref{iit:beforeexchange} and apply the alternating
parabolic complexes on the two sides. The concentration
and simplicity assertion used here is
\cite[\S2.1, Theorem 3.3 and Corollary 3.4]{iitBBK}.
In the cycle trace moving parabolics have zero trace.
The orientation sign of any permuted triple of roots
is positive and removing it gives the same alternating
parity as removing the single folded root. The resulting
extension is still canonical on a cycle.

To check commutation with the local identity, translate
along a strictly contracting integral central direction
of a corresponding Levi, first for sufficiently large
positive powers. The opposite radical product gives the
same modulus on the two sides by Lemma~\ref{iit:chart}.
By Lemma~\ref{iit:foldflags} this gives the comparison of the Levi
traces with their Levi half-discriminants.
For a noncompact Levi element first take the contraction
parabolic of its cube inside the Levi. At large powers
the total contracting radical is the product of the
outer radical and this smaller one. Transitivity of
coinvariants gives the same comparison. On a fixed
Levi box, the normalized Jacquet trace as a function
of the power satisfies a recurrence with nonzero
constant term since the translating center acts
invertibly on the finite-length module. The identity
continues backwards to zero. Inducing back, the transverse
fixed flags give the same radical ratios. This proves
termwise matching of the two alternating sums.

For the signs and the whole lists apply
Corollary~\ref{pi:aubert-single} and
Example~\ref{pi:fold-sign}. The calculation at $s=1$ there gives the
dimensions $(4,2,2,1)$ and $(10,4,4,1)$ in the order $1,C_2,C_3,S_3$,
and hence the signs $+,+,+,-$
on both sides. The Arthur element $h_A(-1)$ acts trivially on these
summands of odd length. The Aubert involution commutes
with pinned automorphisms by its parabolic complex,
so it pairs just the $\theta$-stable irreducible representations on the two
lists for $\mathrm{PSO}_8$. On each, the orientation on the
complex provides an extension to the permutation
group, since the incoming extension was canonical.
The single nonzero cohomology carries this extension
and its sign in the alternating sum is the one just calculated. Any change by the sign character
of the permutation group is trivial on a cycle.
This proves the claimed cycle identity. It uses the computation of Example~\ref{pi:fold-sign} only after the
alternating complexes have been compared on the
matched open set.
\end{proof}

\begin{proposition}[Cubic projection]\label{iit:cubicprojection}
For every \'etale cubic algebra the automorphic subregular trace is
\[
             \Theta_{\sigma,P}=\sum_{[s]\subset S}
                                      |Z_S(s)|^{-1}X_s .
\]
\end{proposition}
\begin{proof}
\emph{Step 1: the terms of \eqref{iit:folded}.} For the global
comparison we use the ordered identities on the smaller groups at the
principal triples of the two orthogonal root groups and of the long
$\SL_3$. The sources are character representations by the linear
calculation. The ternary row of the twisted side does not occur, since the
possible gradings by three planes on a trace-free endomorphism eight
are zero, $(2,1,1)$ and $(4,2,2)$, whereas the required grading is
$(2,2,0)$. For the ternary row on $G$ the principal triple leaves the
center of $\SL_3$, so the three is $\chi[3]$ with $\chi^3=1$. We count
both ordered classes when $S=C_3$ and one when $S=S_3$; the common
powering in Proposition~\ref{iit:orderedfold} permutes the terms of
this global sum. The two binary rows occur exactly when there is a
transposition $s\in S$, unique up to conjugacy. Inside its centralizer
the triple is diagonal principal and the commuting data are central
quadratic, possibly trivial. Thus the two determinant characters
restrict to one character on the group of pairs of equal determinant,
with trivial group of opposite self-twists. Write $U=X_s$ for the
product on $G$, by \S\ref{iit:bounded}, and $V$ for the corresponding
product on the twisted side. Lemma~\ref{iit:selection} and
\eqref{iit:folded} give
\begin{equation}\label{iit:cubicreturns}
 \Theta_{\sigma,P}=\Theta_\theta+\mathbf1_{2\mid |S|}(U-V)/2
                  +\tfrac13\sum_{[a]\subset S,\ |a|=3}X_a .
\end{equation}
With $A=\prod_v A_v$ and $Z$ as specified below, the entire term
$\Theta_\theta$ of the twisted side is
\[
 \begin{array}{c|cccc}
 \Gamma&S_3&C_2&C_3&1\\ \hline
 S&1&C_2&C_3&S_3\\
 \Theta_\theta&A&(A+Z)/2&A/3&A/6+Z/2 .
 \end{array}
\]

\emph{Step 2: the twisted side.} When $\Gamma=S_3,C_2$ the eight has
distinct orthogonal summands and one trivial line. The global
centralizer groups are $1,C_2$ respectively, by
Lemma~\ref{iit:actualcycle}. The canonical cycle and the projector
therefore give $A$ and $(A+Z)/2$, with $Z$ the product of the signed
cycle factors. In the other two cases we apply Lemma~\ref{iit:eight}
with the full three $\chi[3]$. The local induction of
$(\chi_v\mathrm{St}_3)\boxtimes1$ on that Levi subgroup has the
tempered members once each, by the induction rule \eqref{pi:chambers-4}
and the one-dimensional enhancements in the adjoint table for
$\Gamma_v=1,C_3$. By Corollary~\ref{pi:aubert-single} and the
induction formula, the normalized induction of the determinant
character is the full positive list, once each. It is unitary, hence
splits. The pinned permutations preserve the six fixed roots pointwise
and the character on this Levi subgroup. They act by rational
transport followed by the chamber operator back to the original
parabolic subgroup, and the cocycle identity, continuation and
unitary regularity make this a genuine action of the permutation
group \cite[\S2.3, Theorem (3)--(6)]{BL},
\cite[\S\S5.2--5.3, 7.2 and 14.1]{LL}. The trace of the rotation on a
$\theta$-stable tensor product is consequently the product of its
canonical cycles. Thus one gets $2A/6$ in the cyclic case and
$A/6+Z/2$ in the split case.

\emph{Step 3: the second term is decomposable.} In the split case $Z$
is the term of $w\theta$ without its weight. To see that it has rank
at most one, we work at finite levels in the common compact picture.
In a chamber of convergence the inducing line, the radical measure and
the transport factor all factor over the places, which gives a product
of matrix entries at the places of $P$ up to a scalar from the places
outside $P$. Taking traces against pure tensors of test functions
preserves this property. All two-by-two minors for every separation of
one place of $P$ from the others therefore vanish identically, hence
also at the regular unitary value, by rational continuation. These
identities on every finite collection of test functions give
decomposability once there is a nonzero product evaluation. No
separate local regularity at a singular specialization is needed.

\emph{Step 4: $Z=V$ and the weights.} In both rows with $Z$ add two
split places of the cubic algebra to $P$ if necessary. At either of
them use the four-box binary test of
Proposition~\ref{iit:rootprojection}, now on two linear characters. In
fact $V_v$ is nonzero at every place of $P$, by the same test, since
the inducing character is nonzero on the entire free elliptic torus.
Thus the two slices have a common nonzero product evaluation on $V$.
Put the test function on $G$ equal to zero at the indicated place and
choose the other twisted test functions arbitrarily. Every term on $G$
in \eqref{iit:cubicreturns} vanishes, and $A_v$ vanishes by
Lemma~\ref{iit:aubert}. Thus the slice of $Z$ equals the nonzero slice
of the binary term $V$ of the twisted side. One slice identifies the
other factor lines, and the second identifies the omitted line and the
scalar. Hence $Z=V$. By Lemma~\ref{iit:aubert}, $A=X_1$. The weights of
the identity in the four cases are $1,1/2,1/3,1/6$ respectively, with
weight $1/2$ for a class of transpositions and $1/3$ for each ordered
ternary class present. These are precisely the inverse orders of the
centralizers. Restoring the spherical idempotents at the added places
proves the assertion for the original set $P$.
\end{proof}

\subsection{The projected product for \texorpdfstring{$G_2$}{G2}}\label{iit:foldscope}

We now combine the five calculations into the Main Theorem for one
factor of type $G_2$.

\begin{theorem}[The Main Theorem for \texorpdfstring{$G_2$}{G2}]
\label{iit:g2product}
Let $F$ and the coefficient field $k$ be as in \S\ref{iib:setting}, let
$G$ be the split group of type $G_2$ over $F$, let $\psi$ be a pure
elliptic Arthur parameter for $G$, and let $\sigma=\sigma_\psi$ be its
Langlands parameter. Let $P$ be a finite set of places containing the
bad places, and let $h=\bigotimes_vh_v$ with $h_v$ a compactly
supported test function for $v\in P$ and the spherical idempotent for
$v\notin P$. Then
\begin{equation}\label{iit:g2projected}
 \Theta_{\sigma,P}(h)=\sum_{[s]\subset S_\psi}
       \frac{\epsilon_\psi(s)^{-1}}{|Z_{S_\psi}(s)|}
       \prod_{v\in P}\sum_{\pi_v}
           \tr(s\mid E_{\pi_v,\psi_v}^{\vee})\,\Theta_{\pi_v}(h_v).
\end{equation}
Here $\Theta_{\sigma,P}(h)=\tr(R(h)\mid\cD_\sigma^{\sm})$ is the trace on
the discrete spectrum at $\sigma$, residual part included; it is zero
when $\cD_\sigma^{\sm}=0$. Consequently, for every irreducible
representation $\pi$ of $G(\A)$,
\[
 m_{\sigma,\pi}
   =\dim\Hom_{S_\psi}(E_{\psi,\pi},\mathscr E_\psi^\vee),
 \qquad
 \cD_\sigma^{\sm}\simeq
 \Hom_{S_\psi}\left(\mathscr E_\psi,
                   \bigotimes\nolimits'_v\cK_{\psi_v}\right).
\]
These assertions hold for arbitrary ramification, in every
characteristic, including two and three.
\end{theorem}

\begin{proof}
\emph{Step 1: forms and central data.} There is a single inner form
and a single rigid inner twist. Indeed $G$ is simply connected and
adjoint, $H^1(F,G)=1$, and the diagram action is trivial. The center,
the kernel $L_P$ of the calibration in \eqref{iib:E} and the
multiplier group $Y$ are trivial. Thus each insertion in
\eqref{iit:g2projected} uses only the localization of the same element
$s$.

\emph{Step 2: the five Arthur homomorphisms.} Let $(a,b)$ be the
dominant grading of the Arthur triple at the short and the long simple
root of the dual group. Its entries lie in $\{0,1,2\}$, by the rule
for weighted Dynkin diagrams. The seven-dimensional representation has
the weights zero and $\pm a,\pm(a+b),\pm(2a+b)$. The pairs $(1,2)$ and
$(2,1)$ miss a weight of a required Jordan block, $(2,0)$ would need
two zero weights, and $(1,1)$ would give a single symplectic four in
an orthogonal space. The remaining pairs are
\[
 (0,0),\quad (2,2),\quad (1,0),\quad (0,1),\quad (0,2).
\]
A grading determines the triple, since the raising element lies in
the open orbit of the group of degree zero in degree two, by the
decomposition into Jordan blocks. For either root the group of degree
zero is generated by the torus and the orthogonal root group; fixing
the root vector kills the primitive root character of the torus,
leaving just the orthogonal $\SL_2$. For $(0,2)$ the space of degree
two has the four weights of a binary cubic, and the group $\GL_2$ of
degree zero acts by $\operatorname{Sym}^3$ times the inverse
determinant, up to duality. Three distinct projective roots have
permutation stabilizer $S_3$, with a unique scalar adjustment. This is
the triple of Example~\ref{pi:fold-sign}.

\emph{Step 3: the five projections.} In the principal case
Proposition~\ref{iib:principalprop} gives the constant line, with all
other irreducible representations absent. In the other four cases we
use respectively Proposition~\ref{iit:boundedresult},
Proposition~\ref{iit:rootprojection} for either root, and
Proposition~\ref{iit:cubicprojection}. The selection in
Lemma~\ref{iit:selection} isolates the prescribed Langlands parameter.
On the regular open set of $G$ arbitrary test functions have twisted
matches, by Lemma~\ref{iit:foldmatch}.

\emph{Step 4: all test functions.} To pass from that open set to all
test functions, fix the spherical components outside $P$. At a place
of $P$ the fixed semisimple parameter gives a finite list, by
\S\ref{pi:finite-fibres}, and Corollary~\ref{iib:emptyrow} excludes,
at every level, all irreducible representations with zero joint
fiber. This use of Theorem~\ref{iim:comparison} and \eqref{iib:column}
requires only a common multiplicity module, with no specification of
its character. Hence testing at a finer level in
Lemma~\ref{iit:cutoff} still interpolates on a common finite list. We
apply it separately at each place of $P$. The components outside $P$
contribute one on the prescribed spherical line, by
Proposition~\ref{pi:spherical-prop}, so additional places can be
removed from $P$. This proves \eqref{iit:g2projected}, which is the
projected comparison of Proposition~\ref{iib:appT}(iii).

\emph{Step 5: multiplicities.} Finally, the coefficient of an
individual tensor product $\pi$ is the trace of the averaging
idempotent on $\mathscr E_\psi^\vee\otimes E_{\psi,\pi}^\vee$.
Proposition~\ref{iib:trace} separates even a tensor product that is
missing on one side, and it gives zero also when a nonzero global
joint fiber $E_{\psi,\pi}$ satisfies
$\Hom_{S_\psi}(E_{\psi,\pi},\mathscr E_\psi^\vee)=0$. Taking the direct
sum over the irreducible constituents gives the asserted isomorphism
of smooth representations, compatible with all inclusions of levels
and with the normalized averages. The excursion operators act by
scalars on the generalized eigenspace, by Theorem~\ref{iia:forward}.
This proves the Main Theorem for $G_2$ at the prescribed Langlands parameter,
using only the pinned component of the split group of type $D_4$.
\end{proof}
\space
\clearpage
\setcounter{section}{18}
\section{\texorpdfstring{Groups of types ${}^3D_4$, ${}^6D_4$, $F_4$, $E_6$, ${}^2E_6$, $E_7$ and $E_8$}{Groups of types 3D4, 6D4, F4, E6, 2E6, E7 and E8}}\label{iis:main}

This appendix proves the comparison on one z-extension,
Proposition~\ref{iis:factor}, for the simple factors of types
${}^3D_4$, ${}^6D_4$, $F_4$, $E_6$, ${}^2E_6$, $E_7$ and $E_8$. Together
with Appendix~\ref{iit:main}, which treats the classical factors and
$G_2$, it supplies the comparisons on the simple factors used in
Theorem~\ref{iib:conditional}.

The proof follows the criteria of
\S\S\ref{iib:ordinary}--\ref{iib:components}. At trivial Arthur
homomorphism, occurrence of the members of a complete fiber and one
upper bound for a positive Hecke trace force the Main Theorem on the
fiber (\S\ref{iib:regular}). The bound is expressed through dimensions
of Whittaker coinvariants (\S\ref{iib:tworef}), and much of the
appendix computes these dimensions for every member of every complete
fiber, with arbitrary ramification. At nonzero Arthur grading the
multiplicities are measured on a proper Levi subgroup, where the
Arthur homomorphism is trivial, and the remaining character on one
invariant line is computed geometrically.

We use Liu's existence theorem \cite[Theorem 25.7]{iibLiu} at
trivial Arthur homomorphism on the quasi-split simply connected
groups, allowing all characteristics and arbitrary ramification.
It gives a witness for each member of each complete fiber. Subtraction
then gives a nonnegative error for each tuple of local parameters
(Corollary~\ref{iis:occurrence}). This sign is what permits a single
descent argument, even at primes dividing the order of the center.
The positions of the lines, the passage to inner forms and the
comparison in nonzero grading require further arguments.

\subsection{The statement and its reduction to multiplicities}\label{iis:tests}

\paragraph{Conventions.}
A simple factor of the adjoint group is the Weil restriction of an
absolutely simple group from a finite separable extension of the
ground field, its \emph{inducing field}. By
Proposition~\ref{iib:appD}(iii) the comparisons are made over the
inducing field, and throughout this appendix we work over it: $q$ is
the cardinality of its field of constants, and $\Delta$ is the image
of its Galois group acting on the pinned dual group (the \emph{pinned
action}). We use the geometric Frobenius normalization, the square
roots of $q$ and the central lattices of \S\ref{iib:product}, and the
coefficient field $k=\overline{\Q}_\ell\simeq\C$ with $\ell\ge3$,
$\ell\ne p$. The curve has arbitrary genus, and the parameters may be
wildly ramified and have nonzero local monodromy. For a nontrivial
Arthur homomorphism, the Langlands parameter $\sigma_\psi$ of $\psi$ is
always distinguished from its pure Weil part, an elliptic parameter
with trivial Arthur homomorphism on the pure inducing Levi subgroup of
\S\ref{iib:twolevi}.

A Hecke eigensystem specifies a semisimple conjugacy class at every
place outside a finite set containing the places of bad reduction.
Its \emph{complete fiber} is the set of Langlands parameters with these
Frobenius classes (Lemma~\ref{iib:goodsource}). The finite set $P$
contains the places at which the test functions may be nonspherical;
we also use auxiliary places at which the levels are prescribed
separately. A generalized eigenspace is always taken for a commuting
family of operators, and we say which: the spherical Hecke operators
at the good places, or all the excursion operators. For a Hecke or
excursion operator with legs, the \emph{coefficient} of a leg is the
representation whose Satake sheaf is placed at that leg. We fix an
element of degree one of the Weil
group. Its image under a Langlands parameter, or under any
representation or deformation of one that we consider, is called the
\emph{return}. At a place $v$ the \emph{local return} is the image of a
Frobenius element of the decomposition group; it is defined up to
inertia.
On compactly supported cohomology with legs this element acts on each
leg through the Weil action on that leg; at a place it is the partial
Frobenius that moves the legs placed there once around their orbit, the
return of \S\ref{iia:exc}.

\paragraph{Cohomology with legs and test objects.}
We use the compactly supported cohomology of moduli stacks of shtukas
with legs and the operations on it of \S\ref{iia:exc}. These stacks are
not of finite type. A \emph{cut} is an open substack of finite type
defined by bounds on the heights of Lemma~\ref{iia:heightfinite}; a
correspondence maps a cut into a larger cut. A \emph{band} is a set of
heights that lie, in each coordinate, in a fixed interval; the length
of the interval is the \emph{width} of the band. In an operator built
from creation, Weil actions on the legs and contraction, as the
excursion operators are, a leg on which a Weil element acts is
\emph{moving}, and the other legs are \emph{stationary}. The
coefficients of the stationary legs are the \emph{stationary
coefficients}: they are the coefficients of the cohomology on which the
operator acts and on which traces are taken, whereas the coefficients
of the moving legs occur only in the maps. An operator from the
cohomology with stationary coefficient $V$ to that with stationary
coefficient $V'$ obtained, as in \S\ref{iia:entries}, by moving
further legs and contracting into the stationary coefficients is a
\emph{stationary operation}; written in bases of $V$ and $V'$ it is a
\emph{stationary matrix}, and it is \emph{rectangular} if $V'\ne V$.
A representation kept as a stationary coefficient is \emph{retained},
and so are the stationary operations on it. A \emph{spectator} is an
additional leg, with its coefficient, on which the construction at
hand acts only through the Weil actions on the legs and permutations
of the legs.

A \emph{test object} is a finitely generated projective smooth
representation at the places of $P$, used with the spherical
idempotents outside $P$ (\S\ref{iib:tests}). Its \emph{measurement}
of a Langlands parameter $\sigma$ is the graded space $\mathscr P(a)$
of Proposition~\ref{iib:appM}: the compactly supported cohomology, in
all degrees, of the compact integrals of $a$ with coefficients, at the
character of the excursion algebra given by $\sigma$. In degree zero
its invariants are the maps from $a$ to the discrete generalized
eigenspace of $\sigma$. The \emph{generic test} is the functor of
Whittaker coinvariants for the fixed Whittaker datum at the places of
$P$. On a smooth tower we apply this functor itself. On a finite list
at trivial Arthur homomorphism we realize it on the rows by a test
object, the \emph{generic test object}: the sum, at a common
sufficiently deep level, of the primitive test objects
(Proposition~\ref{iib:appM}(iii)) of the distinct generic members of
the list. Indeed, by Theorem~\ref{pi:ordinary}(vi) and uniqueness of
the Whittaker functional, the functor and this test object both have
dimension one on each such member and zero on the other bounded rows.
Choosing the identifications on these lines identifies the two on
semisimple sums of the members. The resulting measurement is the
\emph{generic measurement}. At a good place $v$ the \emph{free} test
object is the compact induction
$c\text{-}{\rm Ind}_{K_v}^{G(F_v)}\one$ from the hyperspecial subgroup,
whose $K_v$-invariants are free of rank one over the spherical Hecke
algebra at $v$.

\paragraph{The z-extension.}
Fix a pure elliptic Arthur parameter $\psi$ and keep the notation of
\S\S\ref{iib:graph}--\ref{iib:graphact}. Thus $U$ is the simply
connected cover of the derived group, on the specified inner form, $M$
is the z-extension with $M/U=D_0$, and $\alpha$ is the lift to $M$ of
Lemma~\ref{iib:lift}. Put $Y=b(S_{\tau_0})$ and $S_X=b^{-1}(X)$
for $X\le Y$, as in \eqref{iib:defect}. Thus $S_1=\ker b$ is the group
$S_\psi$ of $\alpha$, also when the pinned action is nontrivial, and
the arithmetic module $V_{\rm ar}$ on $M$ is cut out by $S_1$. For
$s\in S_{\tau_0}$ with $b(s)=y$ put $R'_y=\epsilon_\psi(s)^{-1}R(s)$. Replacing
$s$ by $sh$ with $h\in S_1$ does not change this operator on $V_{\rm
ar}$, since $h$ acts there by $\epsilon_\psi(h)$.

\begin{proposition}[Comparison on one z-extension]\label{iis:factor}
Let $\psi$ be a pure elliptic Arthur parameter on a factor of type
\({}^3D_4,{}^6D_4,F_4,E_6,{}^2E_6,E_7\) or $E_8$, with the local
arithmetic kernels of Parts~I and~II. There is an isomorphism of smooth
$M(\A)$-modules
\begin{equation}\label{iis:equiv}
        (V_{\rm aut},A)\ \simeq\ (V_{\rm ar},\epsilon_\psi^{-1}R)
\end{equation}
carrying $A_y$ to $R'_y$ for every $y\in Y$. Here $V_{\rm aut}$ is the
whole discrete generalized eigenspace of the Langlands parameter of
$\alpha$, summed over all the rational forms of the specified inner
form, with the central data of the lift $\alpha$. This holds
\textup{(a)} when the Arthur homomorphism of $\psi$ is trivial, and
\textup{(b)} when its Arthur grading is nonzero.
\end{proposition}

The proposition concerns operators. The next lemma reduces it to
inequalities between multiplicities on finitely many groups: $M$
itself, and one graph for each cyclic subgroup of $Y$ used in
Theorem~\ref{iib:transport}. For $X=1$ write $M_1=M$ and $\alpha_1=\alpha$.
For $X=\langle y\rangle\ne1$ put
\[
 M_X=M\times_{D_0}T_y,\qquad
 \alpha_X=\operatorname{pr}_{\widehat M_X}(\alpha,1),
\]
with $T_y\to D_0$ as in Lemma~\ref{iib:cyclictori}. This is a graph in
the sense of \S\ref{iib:graph} with $X_i=X$, and the group $S_\psi$ of
$\alpha_X$ is $S_X$, by \eqref{iib:reduced}. Let $\lambda_\psi$ be the
character of the dual $\mathscr E_\psi^\vee$ of the determinant line,
in the convention of \eqref{iib:hformula}.

\begin{lemma}[From multiplicities to the isomorphism]\label{iis:pass}
Suppose that \eqref{iib:total} holds on the specified inner form, and
that for $X=1$ and for each cyclic group $X=\langle y\rangle$ with $y$
used in Theorem~\ref{iib:transport} the following holds: every
irreducible representation of $M_X(\A)$ with positive arithmetic
multiplicity belongs to a finite family of test objects whose common
coefficient in \eqref{iib:common} contains $\lambda_\psi|_{S_X}$. Then
\eqref{iis:equiv} holds.
\end{lemma}
\begin{proof}
Fix $X$, and write $m_\pi$ and $h_\pi$ for the automorphic and the
arithmetic multiplicity of an irreducible representation $\pi$ of
$M_X(\A)$. By Proposition~\ref{iib:lower}, the total \eqref{iib:total}
and the lower bounds $m_\pi\ge h_\pi$ for all $\pi$ give $m_\pi=h_\pi$
for all $\pi$. For the lower bounds apply \eqref{iib:common} to the
graph $M_X$ itself. Since $X_i=X$, its left side is the single
multiplicity $m_\pi$. If the common coefficient $W_X$ contains
$\lambda_\psi|_{S_X}$, its right side is at least
$\dim(E^\vee_{\alpha_X,\pi}\otimes\lambda_\psi)^{S_X}=h_\pi$. Where
$h_\pi=0$ the bound is trivial. Thus the multiplicities agree on $M$
and on the graphs of $T_y\to D_0$ for the elements $y$ used in
Theorem~\ref{iib:transport}, and that theorem gives
\eqref{iis:equiv}.
\end{proof}

\paragraph{Organization of the proof.}
Case~(a) is proved first, on the quasi-split simply connected group
over the inducing field. Theorem~\ref{iib:refreturn} of
\S\ref{iib:returnordinary} reduces it to three facts on each complete
fiber: the bound \eqref{iib:onescalar}, the value $N_i=1$ of every
reference dimension, and the identities \eqref{iib:frequency} at the
nonzero frequencies. Subtraction on proper groups and occurrence
control the sign of the error, and equality of a positive weighted
sum suffices to kill it. To compare the sums,
\S\ref{iib:trialsep} chooses auxiliary
places at which the fibers become singletons for tame characters of
high order, and \S\S\ref{iis:graphtrace} and~\ref{iis:compacttrace}
construct integral arithmetic and automorphic traces whose values at
all these characters come from single elements of a group ring
$\mathcal O[\Z/\ell^n]$. Sections~\ref{iis:transfer}--\ref{iis:principal}
give the trace expansions and the local character identities behind
the subtraction. Lemma~\ref{iis:scalarallocation} then reduces the
computation of the $N_i$ to singletons with regular auxiliary inertia.
For connected image of full rank the starting value is the spherical
calculation of Proposition~\ref{iis:fullspherical}. The same trace
inequality descends it through cyclic towers
(Proposition~\ref{iis:fullvalue}) and across diagram fields
(Proposition~\ref{iis:outerinitial}). This gives conclusion~(i) of
\S\ref{iis:ranges}. Only then are the identities at the nonzero
frequencies proved (Proposition~\ref{iis:freq}). By
Theorem~\ref{iib:refreturn} they put every reference line at the
identity twist, which gives conclusion~(ii)
(Proposition~\ref{iis:ordinaryqs}). Proposition~\ref{iis:rigid} passes
to the z-extension on every inner form.

In case~(b) the multiplicities are measured through the pure Weil
part, a parameter with trivial Arthur homomorphism on the pure inducing
Levi subgroup, which is a proper Levi subgroup
(\S\ref{iib:gradedproper}). This requires the comparison with the Levi
subgroup at the generic point of the ordered family, with retained
matrices inserted (Proposition~\ref{iis:gradedarrays}). The
geometric calculation of \S\ref{iib:grdslice} gives the determinant
shift in \eqref{iis:Dstar}, Lemma~\ref{iis:componentEuler} gives the
Euler character on the components, and
Proposition~\ref{iis:gradedstabilizer} gives the restriction in
\emph{each} cohomological degree. Proposition~\ref{iis:grdalt} isolates
the two remaining questions: the character on the invariant line of
\eqref{iis:rankline}, and a possible cancellation over a nontrivial
stabilizer. For the first we use the linear calculation of
Lemma~\ref{iis:linearvalue}, or the wall and fixed-direction
calculations of Lemma~\ref{iis:wallcharacter} and
Proposition~\ref{iis:fixedtransport}. For the second we use a trace
with a commuting insertion at positive corank,
Proposition~\ref{iis:jointmoment}. The applications to the individual
root data end in \S\ref{iib:obligations}, which completes the proof.

\subsection{Complete fibers at trivial Arthur homomorphism}\label{iib:returnordinary}

This subsection prepares case~(a) of Proposition~\ref{iis:factor}. We
show that complete fibers are finite and do not depend on the
coefficient prime (Lemma~\ref{iib:goodsource}), define two dimensions
of Whittaker coinvariants and express them through the reference
dimensions \eqref{iib:refmeans}, and show how these dimensions
determine the multiplicities (Theorem~\ref{iib:refreturn}). The last
part gives a choice of large coefficient primes
(Lemma~\ref{iib:auxprimes}).

Here $\phi=1$ and $\lambda_\psi=\one$. We work on the quasi-split
simply connected absolutely almost simple group over its inducing
field, with the trivial rigid inner twist, and keep the notation of
\S\ref{iib:regular}: the complete fiber $I$, its local equivalence
classes $Q$ with groups $D_Q$, the rows $\eta\in\operatorname{Irr}D_Q$,
the groups $S_i\supset C_i$ with $B_i=S_i/C_i$ and $b_i=|B_i|$, the
character twists, the multiplicities $m_{i\eta}(\beta)$ at a twist
$\beta\in B_i^\vee$, the common coefficient $W_i$, and $H_i$, $h_i$,
$K_i$, $V_i=W_i^{K_i}$. The
\emph{reference row} of $i$ is the row $\eta=\one$; its multiplicities
$m_{i\one}(\beta)$ are the \emph{reference dimensions}, and
$N_i=\sum_\beta m_{i\one}(\beta)=\dim W_i^{C_i}$. Hyperspecial subgroups
and generic characters are those of the fixed pinning and Whittaker
datum.

\subsubsection{Two Whittaker dimensions on the quasi-split group}\label{iib:tworef}

Write $H$ for the adjoint dual group. On the simply connected group we
never project to a single central character: all central characters
are taken together. This matters at two points, the change of coefficient prime
and the production of a witness.

\begin{lemma}[Complete fibers at two coefficient primes]\label{iib:goodsource}
Fix a nonempty open set of good reduction and the finite quotient
$\Delta$ through which the pinned action factors on it. Consider
continuous semisimple Langlands parameters with finite centralizer in
the adjoint dual group.
\begin{enumerate}[(i)]
\item A complete fiber $I$, that is, the set of such parameters with
prescribed Frobenius classes at the good places, is finite.
\item For two coefficient primes different from $p$, with compatible
isomorphisms of their coefficient fields with $\C$, the complete fibers
with the same Frobenius classes correspond bijectively, with the same
groups $S_i$ and the same discrepancy homomorphisms.
\end{enumerate}
In particular the numbers
\[
             r=|I|,\qquad d=\sum_{i\in I}1/b_i
\]
agree at the two primes, where $B_i$ is the image of the obstruction
to a fixed lift (\S\ref{iib:prime}) and $b_i=|B_i|$.
\end{lemma}
\begin{proof}
Write $\Pi$ for the arithmetic fundamental group of the open set.

\emph{The members of a fiber.} In a faithful representation of
$H\rtimes\Delta$, two parameters with the same Frobenius classes are
isomorphic as linear representations, by Chebotarev's theorem and
semisimplicity. The Frobenius values outside any finite set suffice,
together with the component of ${}^LG$. In particular, after shrinking
the open set, the kernel of one member still acts trivially on every
other member. The dimension of the invariants in the adjoint
representation is also common, so every semisimple member of the fiber
of an elliptic parameter again has finite centralizer.

\emph{Finiteness.} Fix the Zariski closure $L$ of the image of one
member in the faithful representation. Every other member is obtained
by composing that member with a conjugate of the inclusion of $L$ that
lands in $H\rtimes\Delta$ and has the specified projection to
$\Delta$. These conjugates form a family of homomorphisms of finite
type: the matrix entries on $L$ lie in the
fixed finite span of the matrix coefficients of the inclusion, and the
conditions to be a homomorphism, to land in the target and to have the
given projection are equations in that span (inverse determinants, if
needed, have the fixed determinant character). A tangent vector,
translated back by the homomorphism, is a regular $1$-cocycle of $L$ in
$\Lie H$, hence a coboundary by linear reductivity in characteristic
zero. Thus each $H$-orbit has full tangent dimension and is open in
this space of finite type, and there are only finitely many orbits.

\emph{The group $L^\circ$ is semisimple.} Over the cover attached to
the components of $L$, every character of $L^\circ$ pulled back to the
arithmetic fundamental group has finite geometric image, by class field
theory as in \S\ref{iib:twolevi}. Its ratio with a conjugate under a
component has finite image, since conjugation preserves degree; by
connectedness and density this ratio is trivial. Thus the connected
central torus of $L^\circ$ is fixed by the components, hence lies in
the finite centralizer, and $L^\circ$ is semisimple. Consequently these
parameters factor through the pro-semisimple completion of $\Pi$.

\emph{Change of prime.} By \cite[Theorem 1.4.1 and Proposition
2.3.3]{iibDrinfeld}, homomorphisms into $H\rtimes\Delta$ up to
conjugation by the identity component correspond at the two primes,
preserving the map to the component group and the Frobenius classes.
Here one uses the algebraic closure of $\Q$ in the common complex
realization and factors each homomorphism through a quotient of finite
type; the ambiguity of inner conjugation on the connected source is
absorbed in $H$. The new homomorphism has the same algebraic image up to
this comparison, hence the same centralizer. A lift of an element of
this centralizer to the simply connected cover has discrepancy in its
finite center. This cocycle on $L$ is constant on components and has
the same pullback to $\Pi$ at the two primes. Taking its class gives
(ii), including the pinned action.
\end{proof}

\paragraph{Cuspidality and the local rows.}
Let the complete fiber of a Hecke eigensystem consist of parameters as
in the lemma. Then the generalized eigenspace of the Hecke eigensystem
has zero residual part. Indeed, a nonzero proper constant term would,
on passing to a minimal parabolic support, give the Hecke eigensystem
induced from a cuspidal one on a proper rational Levi subgroup, with a
possibly nonunitary degree character. To pass to an eigencharacter,
take the normalized constant term, which is cuspidal on the Levi
subgroup by transitivity, and use its finite span under central
translations (the exponent expansion of
Proposition~\ref{iia:point}). Take a central eigenvector in that span,
remove the degree character and apply Theorem~\ref{iia:forward} on
the Levi subgroup. Normalized Satake restriction identifies the induced
classes at almost all places. The adjoint representation of the
resulting Weil parameter contains the Lie algebra of the split
component of the dual Levi subgroup as a trivial summand. This
contradicts Lemma~\ref{iia:density}, applied to its trace and that of
the given parameter. Conversely, by Proposition~\ref{iia:primary} and
spherical compatibility, every Langlands parameter occurring in the
cuspidal generalized eigenspace belongs to the complete fiber. These
assertions therefore concern the whole generalized eigenspace of the
Hecke eigensystem, even when the generalized eigenspaces of the
excursion operators for some members of the fiber are zero.

The proof of the lemma shows that $L^\circ$ is semisimple. This and
\cite[Theorem VII.6]{Laff}, applied to the irreducible constituents of
a faithful representation, give purity of weight zero in every
realization. Thus the local L-parameters are bounded
(see \S\ref{iia:localpoint}). The regular
kernel and its spherical line in Theorem~\ref{pi:joint-result} and
Proposition~\ref{pi:spherical-prop} give the rows of
\S\ref{iib:regular}(i). Theorem~\ref{pi:ordinary}(vi) and uniqueness
of the Whittaker functional give exactly one generic coinvariant
on the trivial row and zero on the others. In these Whittaker
coordinates the calibration character is trivial, by
Proposition~\ref{iib:whittaker}. The common coefficient of
\S\ref{iib:regular}(iii) is given by Theorem~\ref{iib:visible} on the
simply connected diagram, with all translated test objects in one
list. Corollary~\ref{iib:emptyrow} excludes the other rows. The
finiteness of the lists follows by fixing a compact open subgroup for each of the finitely
many rows and applying Proposition~\ref{iid:tails}. These arguments
apply at either prime.

\paragraph{The two Whittaker dimensions.}
Choose $P$ to contain all exceptional places, and keep it fixed for
now. On the cuspidal generalized eigenspace of the Hecke eigensystem,
which is a complex space common to the two primes (see below), take the
hyperspecial invariants outside $P$ and then the coinvariants under
the unipotent radicals at the places of $P$ with their generic
characters. Denote the dimension by $w_1$. For a finite family of
character twists take the same dimension at the translated levels
outside $P$, and let $\bar w$ be its mean. The twists are to be uniform
on each $B_i^\vee$ at both primes; we now construct them.

\emph{The group of discrepancies.} Use the induced tori $B$ and $D_0$ of
\S\ref{iib:graph}. By the injection of \S\ref{iib:prime} and torus
reciprocity, the discrepancies generate a finite group $A$ of characters
of $D_0(F)\backslash D_0(\A)$. The embeddings $B_i\hookrightarrow A$ are
the same at the two primes, by Lemma~\ref{iib:goodsource}, since it suffices
to evaluate the component cocycles by reciprocity on each inducing field
of $D_0$, in the common realization of the roots of unity.

\emph{Evaluation outside $P$.} Evaluation at the points of $D_0$ outside
$P$ maps onto $A^\vee$. Indeed, an element of $A$ that is trivial at all
these points factors through the product of the groups $D_0(F_v)$ for
$v\in P$ and is trivial on the diagonal image of $D_0(F)$. This image is
dense, by weak approximation for the induced torus, so the element is
trivial, and finite duality gives surjectivity. Choose for each element
of $A^\vee$ a point outside $P$ evaluating to it, the identity for the
trivial element. By continuity and density of the subgroup of points with
finite support, these points may be taken with finite support. Lift them
locally to $M$, and translate the hyperspecial tests outside $P$ by
conjugation with the lifts. Lifts exist already in the inverse image of
$D_0$ in the maximal torus of $M$ of the fixed pinning: the kernel of
this map is the corresponding maximal torus of $U$, whose character group
has the permuted basis of fundamental weights, so the kernel is an
induced torus and its first cohomology vanishes.

\emph{The effect on the spherical lines.} Before comparing the lines
we specify the conductor convention. At a place $v$ with hyperspecial datum $\mathfrak w_v^0$,
Proposition~\ref{pi:spherical-prop} identifies its spherical
position with the trivial line. For a different generic datum
$\mathfrak w_v$ use the element of the adjoint torus taking
the simple characters of $\mathfrak w_v^0$ to those of
$\mathfrak w_v$. In simple-root coordinates these are the
ratios of the multipliers in the root fields, also when the
valuations of the multipliers differ. By
\S\ref{pi:rigid-kernels-s4} its character on $s\in S_i$
is the evaluation, up to inversion, of the local discrepancy
of $s$. In particular the spherical position and the line
measured with $\mathfrak w_v$ agree on $C_i$, with the same
parity. This applies also to the full spherical product on
restriction to $C_i$. We take $P$ to include the exceptional
conductors of the global datum whenever we use the original
hyperspecial position outside $P$.

In the original Whittaker
coordinates, conjugating a test outside $P$ by such a lift multiplies the
spherical line by the character of the Whittaker datum of
\S\ref{pi:rigid-kernels-s4}, that is, by the evaluation of the local
commutator of the lift. The product over the places is the evaluation of
\eqref{iib:defect}, up to inverting all the indexing characters.
Since the restriction
$A^\vee\to B_i^\vee$ has fibers of equal size for every $i$, the
resulting finite family of twists has the uniform distribution on each
$B_i^\vee$, also when several members of the fiber share an irreducible
representation. The coinvariants are still taken at the
original set $P$: the finitely many places outside $P$ used by the twists
are added only to the list of local tests of the common coefficient.

The two dimensions do not depend on the coefficient prime. Indeed at
any fixed compact level the cuspidal equations, the convolution and the
conditions outside $P$ define the same complex space, and on it the
decomposition for the Hecke operators at the good places is intrinsic.
The places used by the twists may be omitted from these Hecke
operators, by the observation on kernels in the proof of
Lemma~\ref{iib:goodsource}. Pass to the union of levels at the places
of $P$ and take the indicated quotient. Decomposing this space into
irreducible representations and using the reference normalization gives
\begin{equation}\label{iib:refmeans}
         w_1=\sum_i m_{i\one}(1),\qquad \bar w=\sum_i N_i/b_i .
\end{equation}
The argument allows several Langlands parameters to share one
irreducible representation. It identifies neither a ramified
enhancement nor an excursion idempotent across primes.

For a list of test objects as in \S\ref{iib:regular} put
$n_i=\dim V_i$. We shall use the bound
\begin{equation}\label{iib:onescalar}
        \sum_i\frac{n_i-1}{b_i h_i}\ \le\ \bar w-d ,
\end{equation}
which Lemma~\ref{iis:subtraction} proves, with equality, from the
principal identity on proper groups. It concerns the whole fiber. The
next theorem shows where the individual values $N_i$ enter.

\begin{theorem}[From the reference dimensions to the multiplicities]\label{iib:refreturn}
In the setting above suppose \eqref{iib:onescalar}, and $N_i=1$
for each $i$. Then $V_i$ is a line inflated from $B_i$ and for
some $\beta_i\in B_i^\vee$
\begin{equation}\label{iib:binaryref}
             m_{i\one}(\beta)=\mathbf1_{\{\beta=\beta_i\}} .
\end{equation}
If \eqref{iib:frequency} holds at the nonzero frequencies, then
$\beta_i=1$ for every $i$ and \eqref{iib:comparison} holds
individually at every twist. In particular $w_1=r$ and $\bar w=d$.
\end{theorem}
\begin{proof}
Since $K_i\subset C_i$, we have $W_i^{C_i}\subset V_i$, so each
$n_i\ge N_i=1$. By \eqref{iib:refmeans} we have $\bar w=d$, so every
term in \eqref{iib:onescalar} is zero. Thus $V_i=W_i^{C_i}$ is a line
on which $C_i$ acts trivially, and the formula for $m_{i\eta}(\beta)$
in \S\ref{iib:regular} gives \eqref{iib:binaryref}. At a nonzero
frequency $\zeta$, the real part of \eqref{iib:frequency} now reads
\[
           \sum_{i:\zeta\in B_i}
                  \frac{1-\Re\beta_i(\zeta)}{b_i}=0 .
\]
Each summand is nonnegative, hence zero, and every $\beta_i$ is
trivial, also when $B_i=1$. Thus $V_i=\one$. Every row is trivial on
$K_i$, so $m_{i\eta}(\beta)=\dim\Hom_{S_i}(j_i^*\eta\otimes\beta,\one)$,
which is \eqref{iib:comparison} on that row, including the rows where
both sides vanish.
\end{proof}

\subsubsection{Choice of a large coefficient prime}\label{iib:markedprimes}

\begin{lemma}\label{iib:auxprimes}
Fix a finite list of elliptic Langlands parameters into the adjoint
dual group with its pinned action, realized at every coefficient prime
$\ell\ne p$ as in Lemma~\ref{iib:goodsource}. For all sufficiently
large $\ell$ the residual adjoint representation on any invariant
lattice is semisimple and has neither a trivial nor a cyclotomic
composition factor, and $\operatorname{ord}_\ell(q)$ exceeds any
prescribed bound.
\end{lemma}
\begin{proof}
Take the finitely many distinct irreducible constituents of the adjoint
representations. Their determinants are finite, since the identity
component of the image is semisimple (proof of
Lemma~\ref{iib:goodsource}). They have compatible realizations, with
characteristic polynomials over one number field, by
\cite[Theorem VII.6]{Laff} and \cite[Theorem 1.4.1]{iibDrinfeld}. By
\cite[Proposition E.10.1]{iibDrinfeld} all of them remain absolutely
irreducible on reduction outside finitely many primes, and a trace at a
good place distinguishing each pair keeps them distinct. Neither a
trivial nor a cyclotomic factor can appear: for the former, use
ellipticity and distinguish any one-dimensional constituent from the
trivial one at a good place; for the latter, use one characteristic
polynomial at a good place $x$, whose roots have complex absolute value
one, and exclude the primes dividing its nonzero values at $q_x$ and at
$q_x^{-1}$, the values of the cyclotomic character and of its inverse at
that Frobenius element.

Choose one stable lattice in each distinct constituent, over a
sufficiently large discrete valuation ring of coefficients. The span of
the arithmetic image in the product of the endomorphism rings is the
whole product: modulo the maximal ideal this follows from the
semisimple quotient of the finite image algebra acting on distinct
absolutely irreducible modules, and it lifts by Nakayama's lemma. The
matrix units now split any invariant lattice, including on repeated
constituents, into these lattices tensored with lattices of
multiplicities. This proves semisimplicity without any choice of a
preferred integral model. Finally the primes $\ell$ with
$\operatorname{ord}_\ell(q)\le c$ divide $\prod_{j=1}^c(q^j-1)$.
\end{proof}
\space

\subsection{Separation by tame characters}\label{iib:trialsep}

To separate the members of a complete fiber we add auxiliary places at
which the inertia of the parameters is prescribed, and show that
suitable choices make the complete fibers singletons. We give two
separation arguments. The first (Proposition~\ref{iib:trialregular})
uses the actions on extremal weight lines and applies at regular tame
characters, which vary with the level; it rests on the vanishing of
certain locally trivial cohomology classes. The second
(Lemma~\ref{iis:select}) uses invariant functions on tuples of matrices
and will be applied at the trivial character. It bounds the
denominators even when infinitely many different levels occur in the
argument. Lemma~\ref{iis:simultaneous} combines the two.

\subsubsection{Locally trivial cocycles}

Let $J$ be the adjoint dual group, $T$ its pinned maximal torus,
$Q=X^*(T)$, $W$ the Weyl group, and $W^+=W\rtimes\Delta$. We use
algebraic points for tori. We need the kernel of restriction from
$H^1(A,T)$ to all cyclic subgroups, for a subgroup $A$ of $W^+$. When
$A$ itself is cyclic this kernel is zero. The next two lemmas treat
the other cases that occur.

\begin{lemma}\label{iib:trialcohom}
Let $T$ be the adjoint torus of type $D_4$, and let
$A\subset{\rm Aut}(\Phi)$ be a subgroup whose image in the group of
diagram automorphisms has order three or six. Suppose that $A\cap W$ is
cyclic and central in $A$. Then
\[
  \ker\left(H^1(A,T)\longrightarrow
        \prod_{g\in A}H^1(\langle g\rangle,T)\right)=0 .
\]
\end{lemma}
\begin{proof}
Restriction and corestriction reduce the assertion to the noncyclic
Sylow subgroups. Use the character lattice
$Q=\{x\in\Z^4:\sum x_i\in2\Z\}$. The Weyl group $W$ consists of the
permutations with an even number of sign changes; its order is $192$.

\emph{Step 1, the prime three.} A noncyclic Sylow $3$-subgroup has order
nine. Its generator $w$ in $W$ is conjugate to $(123)$, by removing the
signs along the cycle and correcting the parity on the remaining
coordinate. The coinvariants $Q_w$ are free of rank two: at three one
can use the permutation lattice $\Z^4$, and away from three one can
average. Thus $T^w$ is connected. A complementary generator acts without
fixed vectors on the fixed plane of $w$; otherwise it acts trivially on
that real plane, and the group acts faithfully by rotations on the other
real plane, which is impossible. Kill the cocycle on $w$. Its remaining
value lies in $T^w$ and is a coboundary there, by surjectivity of one
minus the complementary generator.

\emph{Step 2, the prime two, the structure.} A noncyclic Sylow
$2$-subgroup requires diagram image of order six. It is generated by an
element $w\in A\cap W$ of $2$-power order and a commuting involution $d$
outside $W$. Indeed, if the square of a lift generates the cyclic Sylow subgroup of
$A\cap W$ the Sylow subgroup is cyclic, and otherwise one can adjust the
lift by a power of $w$ to have square one. Choose the coordinates so
that $d$ is a signed permutation with an odd number of sign changes.

The element $w$ commutes with a lift of a diagram three-cycle. No
involution in $W$ with two negative eigenvalues can commute with such a
lift. Up to signed permutations such an involution either flips two
coordinates or exchanges two disjoint pairs, with signs allowed on the
exchanges. Of the vector and the two half-spin weight sets, exactly one
then has four fixed weights and the others have none: for the flips the
fixed weights are vector weights, and for the exchanges they have
half-integral coordinates with a single prescribed sign parity. Triality
cycles the three sets, which excludes such an involution, and also such
a square of $w$. A negative four-cycle is excluded by sign parity, so
the only remaining order above two is four, with $w^2=-1$. Then $w$ has
two negative two-cycles. A signed involution commuting with it preserves
the two blocks or interchanges them; in the first case it is $1$ or $-1$
on each block, and in the second its two signed block maps are inverse.
Both give even sign parity, contradicting the choice of $d$. Thus
$w=-1$, $s_\alpha$ or $-s_\alpha$ for a root $\alpha$, as one sees from
the signed involutions with one negative or one positive eigenvalue and
the two scalar possibilities.

\emph{Step 3, a lattice identity.} We claim
\begin{equation}\label{iib:triallattice}
       (Q_d)^w={\rm im}(Q^w)+{\rm im}(Q^{wd}),
       \qquad Q_d=Q/(1-d)Q .
\end{equation}
The inclusion from right to left is immediate. Suppose
$(1-w)x\in(1-d)Q$. For $w=-1$ this gives $dx=-x$. In the other two cases
put $m=(x,\alpha)$, so that $s_\alpha x=x-m\alpha$ and $d\alpha=\pm\alpha$.
For $w=s_\alpha$ we have $m\alpha\in(1-d)Q$. When $d\alpha=\alpha$ this
forces $m=0$. Otherwise, for even $m$ subtract $(1-d)y$ with
$(y,\alpha)=m/2$ to obtain a vector orthogonal to $\alpha$; such
pairings are integral and surjective on $Q$, by using one coordinate
outside the root. For odd $m$ we have $\alpha\in(1-d)Q$, since also
$2\alpha\in(1-d)Q$; choose $(1-d)y=\alpha$. Then $(y,\alpha)=1$,
$dy=s_\alpha y$, and $x-my$ is orthogonal to $\alpha$.

For $w=-s_\alpha$ we have $2x-m\alpha\in(1-d)Q$. If $d\alpha=\alpha$
this gives $x+dx=m\alpha$, hence $wdx=x$. Otherwise $dx=-x$. Put
$\alpha=e_1-e_2$ by a change in $W$. The signed involution $d$ either
exchanges these two coordinates positively or negates them separately.
In the first case $x_1=-x_2$, and in the second the first two
coordinates of $(1-d)Q$ are even. Thus $m$ is even in both cases. Now
$(m/2)\alpha$ is fixed by $w$ and the remainder is fixed by $wd$. This
proves \eqref{iib:triallattice}, including any torsion.

\emph{Step 4, conclusion.} Kill the cocycle on $d$. Its value on $w$
lies in $T^d$ and equals its value on $wd$. Triviality on those cyclic
subgroups says that it kills $Q^w$ and $Q^{wd}$. By
\eqref{iib:triallattice} and duality for diagonalizable groups it lies
in $(1-w)T^d$, as required.
\end{proof}

\begin{lemma}\label{iis:e6coc}
Suppose $J$ is of type $E_6$, $d$ is the pinned involution and
$A=\langle w,d\rangle$ with $w\in W$, $wd=dw$. Restriction to
$\langle w\rangle$, $\langle d\rangle$ and $\langle wd\rangle$
has zero kernel on $H^1(A,T)$.
\end{lemma}
\begin{proof}
We prove \eqref{iib:triallattice} for this pair. Here $Q_d$ identifies
with $p_+Q$, $p_\pm=(1\pm d)/2$, since $d$ permutes the simple roots.
Write $Q_- = Q\cap\ker(1+d)$. For $y\in(p_+Q)^w$ take $x=y+z\in Q$
with $z=p_-x$. Then $2z\in Q_-$ and $wz-z=wx-x\in Q_-$, so $[2z]$
is fixed in $Q_-/2Q_-$. The differences of corresponding roots on the
two arms of length two give a basis of $Q_-$ with Gram matrix
$\left(\begin{smallmatrix}4&-2\\-2&4\end{smallmatrix}\right)$.
The six shortest vectors form a regular hexagon. The three opposite
pairs represent the three nonzero classes modulo two. Hence $[2z]$
has a representative $b$ with $wb=b$ or $wb=-b$, including $b=0$
for the zero class. The vector $y+b/2$ lies in $Q$ and lifts $y$,
fixed by $w$ or by $wd$. This proves the lattice identity.
After killing the cocycle on $d$, its value on $w$ lies in $T^d$
and equals its value on $wd$. The two remaining tests and the lattice
identity put it in $(1-w)T^d$, as claimed.
\end{proof}

\subsubsection{Singleton fibers at regular tame inertia}

\begin{proposition}\label{iib:trialregular}
Let $L_0\subset J\rtimes\Delta$ be the Zariski closure of the image
of an elliptic Langlands parameter; it is reductive. Choose finitely
many elements $t_v\in L_0\cap J$, at least one, each the image of an
inertia element at a split place $v$, regular semisimple with free
Weyl orbit and with the weight separation of Step~1 below. Let $L$ be the closed
subgroup generated by $L_0$ and the tori $T_v=Z_J(t_v)$, and put
$A=L/L^\circ$. Identify $A$ with a subgroup of $W^+$ by means of a
maximal torus of $L^\circ$ and a base of its roots. The complete fiber
is a singleton if $A$ is cyclic, or if Lemma~\ref{iib:trialcohom} or
Lemma~\ref{iis:e6coc} applies to a conjugate of $A$.
\end{proposition}

\begin{proof}
\emph{Step 1, the tests.} For each element $g$ of the extended Weyl
group choose a basis of $Q^g$. For each chosen weight use the
irreducible representation with its dominant translate as highest
weight. Require separation of distinct weights in each of these
representations and in the adjoint representation, also after diagram
changes, and a free orbit under $W$. One primitive cocharacter outside
finitely many proper rational subspaces, evaluated at roots of unity of
sufficiently high order, suffices.

\emph{Step 2, the common isomorphism.} Equality of the
Frobenius classes at good places gives equal characters on the common
arithmetic source, by density, also on the inverse image of any cyclic
diagram subgroup for representations extended over that subgroup,
since the test there is $J$-invariant on each indicated component. One
may use the closure of the image of the pair of parameters.
Semisimplicity gives
intertwiners. The adjoint action of $J\rtimes\Delta$ on the Lie algebra
is faithful, so this intertwiner identifies the two images. For a split
$t_v$ take its image under the isomorphism of the two closures given by
the adjoint intertwiner. This image is semisimple and lies in $J$,
since the isomorphism respects the Jordan decomposition and the map to
the components. The two projections of the paired closure have equal
values on every class function of $J$ on the split component. Indeed,
this holds on the split Frobenius classes, with both entries
transported by the same diagram element, and hence, by density, on
that whole component. The affine quotient of $J$ by conjugation
separates semisimple classes. Thus $t_v$ and its image are
$J$-conjugate, also when $t_v$ was chosen in inertia. After this
identification the intertwiner preserves
every weight space, by separation, so it centralizes the whole torus.
Consequently it implements an isomorphism $u$ from $L$ onto the group
generated by the second image and its centralizing tori at the same
places, inner on each torus $T_v$, and the same holds for all their
conjugates under $L_0$. Step~4 shows that this group is $L$.
Each extra intertwiner implements the same $u$ on the inverse image of
its diagram subgroup, since that inverse image is generated, after
closure, by the corresponding part of $L_0$ and all the conjugate tori.

\emph{Step 3, $u$ fixes $L^\circ$.} The connected group $L^\circ$ has
full rank and is reductive. Otherwise the normalizer of its unipotent
radical stabilizes a proper parabolic subgroup of $J$, by the canonical
parabolic subgroup of a unipotent subgroup. The reductive group $L_0$ in
its extended normalizer is conjugate into the normalizer of a Levi
subgroup preserving the parabolic subgroup, and an integral multiple of
the sum of the defining fundamental coweights there gives a nonzero
commuting cocharacter, contradicting ellipticity. Align one torus
$T=T_v$ pointwise. The roots of $L^\circ$ and of its image now agree,
and conjugation by one element of $T$ corrects the scalars on the simple
root lines. Brackets give the opposite lines, so $u$ fixes $L^\circ$. In
particular the two enlarged groups have the same identity component.

\emph{Step 4, the component group.} Representatives $n$ normalizing $T$
and preserving a base of the roots of $L^\circ$ exist, uniquely modulo
$T$, in each component. This embeds $A$ in the extended Weyl group. For such a
representative $n$ the element $z(n)=u(n)n^{-1}$ lies in
$Z_J(L^\circ)=Z(L^\circ)\subset T$, since $L^\circ$ contains a maximal
torus. Hence $u(n)\in L$, the two enlarged groups agree, and $z$ is a
cocycle with values in $Z(L^\circ)$.
For the element $g$ of such a representative, the dominant translate of
each chosen $g$-fixed weight is fixed by its diagram part. Extend the
representation over that cyclic diagram subgroup by the pinned operator
fixing the highest line. Its intertwiner commutes with $T$, so on the
extremal line the operators of $n$ and $u(n)$ have the same scalar.
This kills the chosen basis on $z(n)$ and gives $z(n)\in(1-g)T$.
By the stated hypotheses the class vanishes in $H^1(A,T)$. Finally
$T/Z(L^\circ)$ has a permuted basis of characters given by simple roots;
its fixed group is a connected torus, and the fixed Lie spaces surject
by averaging. Thus $T^A\to(T/Z(L^\circ))^A$ is onto, and the class
already vanishes in $H^1(A,Z(L^\circ))$. A single conjugation suffices.
\end{proof}

\subsubsection{Selectors that exclude new local monodromy}

For a representation $\rho$ of the arithmetic fundamental group, let
$L_0$ be the Zariski closure of its image, and put
$D_\rho=[L_0^\circ,L_0^\circ]$ and $d_\rho=\dim D_\rho$. In this
calculation $L_0$ may be any reductive group. Fix a faithful linear representation of
$J\rtimes\Delta$ on $V$, of dimension $a$.

\begin{lemma}\label{iis:select}
Fix $\rho$, a finite set of other semisimple representations, and a
finite quotient of the arithmetic group through which the pinned
action factors. Prescribe a nonempty finite list of elements of the image of
$\ker\kappa_\ell$ in this quotient, where $\kappa_\ell$ is the
cyclotomic character. For every sufficiently large $n$ we can take one
new place per prescription, distinct from any specified finite set,
with $q_v\equiv1\bmod\ell^n$, with the prescribed Frobenius class, and
an invariant regular function $f_n$ on tuples, evaluated on
representations at tuples of elements of the arithmetic group (a
\emph{selector}), with the following properties.
\begin{enumerate}[(i)]
\item $f_n(\rho)$ tends to a nonzero constant and $f_n$ vanishes on the
other specified representations.
\item It vanishes on every semisimple representation $\sigma$ with
$d_\sigma\le d_\rho$ and nonzero inertia logarithm at any new place.
\item One can use finitely many fixed invariant tensors, on a fixed
number of arguments, with uniformly bounded denominators. Only the
Galois arguments and integral scalar coefficients need vary.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Words in the derived group.}
There is a single integer $m=m(a)$ such that
\[
        [x^m,y^m]\in[D^\circ,D^\circ]\qquad(x,y\in D)
\]
for every reductive $D\subset\GL(V)$. Indeed the normalizer of a
Borel pair of $D^\circ$ meets every component, with kernel the torus
of the pair. It has a finite subgroup $E$ still meeting every
component. In fact for a quotient of order $b$ the class of this
extension of groups of points is killed by $b$ by transfer. The
$b$-power sequence on the torus then represents the class by a
cocycle in its $b$-torsion. Use the adjusted section and that torsion.
By Jordan's finite linear group theorem take $m$ divisible by all
indices up to the Jordan bound in dimension $a$, so the $m$-th powers
in $E$ commute. Take it also divisible by $a!$. The action on
$Z(D^\circ)^\circ$ permutes at most $a$ weights generating the
character lattice. Modulo the connected derived group every element
is a product of an element of this torus and an element of $E$. Its
$m$-th power has the same description with the finite part now an
$m$-th power centralizing the torus. This proves the assertion.

On $\rho$ these words generate a Zariski dense subgroup of $D_\rho$,
since the power map is dominant on the identity component by its
differential at one. Finitely many suffice. Indeed, in the compact
closure of the group generated by the words, filter by congruences
modulo $\ell^r$, $r\ge2$, on a stable lattice over a finite extension.
The successive images under $1+\ell^r X\mapsto X\bmod\ell$ are
nested subgroups of a fixed finite additive group, by taking
$\ell$-th powers. Once they stabilize, lifts of generators at this
layer and of the preceding finite quotient generate densely by
successive approximation. They may be chosen from the word subgroup.
This argument applies also to the original compact image.

\emph{Specialization.} Keep the finite tuple $u$ of arguments of these
words. Adjoin a matrix $g$ and a scalar $z$. In the tuple space take
the closure $Z$ of the locus on which some connected semisimple
$D'\subset\GL(V)$ of dimension at most $d_\rho$ contains all the word
values and admits a nonzero nilpotent line $[Y]\subset\Lie D'$ with
$\operatorname{Ad}(g)Y=zY$. This is the closure of a constructible
set. The possible $D'$ up to linear conjugation are finite. The ranks
are bounded, and for each root system every simple coroot coefficient
of a highest weight in $V$ is at most $a-1$ by its root string.
Use a conjugating matrix for each possibility and the projective
space of matrix lines.

If $\operatorname{Ad}(g)$ fixes no nonzero nilpotent in $\Lie D_\rho$,
then
\[
                      (u(\rho),g,1)\notin Z.
\]
Otherwise specialize incidence data to this point over a discrete
valuation ring in characteristic zero, by taking a curve through the
point meeting a dense constructible piece, normalizing and extending
the generic field by a finite extension. The schematic closure of
$D'$ over the trait is a flat subgroup. Its coordinate algebra is
torsion free, as is that of its square, so the group operations
extend. Its special fiber has dimension at most $d_\rho$ by the
dimension formula and is smooth in characteristic zero. It contains
the limiting words, hence $D_\rho$, and has Lie algebra $\Lie D_\rho$.
A primitive representative of the line reduces to a nonzero
nilpotent in this Lie algebra, since it kills the differentials of
all equations of the closure at the identity. It is fixed by $g$,
a contradiction. This includes $d_\rho=0$.

\emph{Choice of $g$.} Work in each prescribed coset inside
$\ker\kappa_\ell$. The closure of its image contains a translate of
$D_\rho$, since the kernel of the finite quotient has image dense
in at least the identity component and its commutators lie in the
cyclotomic kernel. On this translate a nonempty open has the required
property. The bad condition is closed by projectivity. To avoid it
multiply by an inner element of $D_\rho$ to preserve a pinning and
then by a general element of the pinned torus. On each orbit of roots
the product of the root characters is nontrivial, since the roots
have the same sign. Avoiding eigenvalue one on these orbits leaves
only a toral fixed space. Choose an element of the coset in this
open set.

Append a fixed tuple generating a dense subgroup of $L_0$. The
enlarged tuple with $g$ now has closed orbit. A regular invariant
vanishing on $Z$ and equal to one on the orbit exists by the Chinese
remainder theorem and exactness of reductive invariants, on the given
components with simultaneous $J$-conjugation. A further fixed
invariant separates the other specified closed orbits, using a common
enlargement of the tuple.

By Chebotarev, using increasing congruence quotients of $\rho$ and
$\kappa_\ell$ and choosing the decomposition groups to align the
conjugates, take geometric Frobenii approaching the chosen matrices
with the prescribed images. Evaluate the separators there and at
$z=q_v^{-1}$ and take their product with the fixed selector.
A nonzero local logarithm lies in $\Lie D_\sigma$, since the
unipotent one-parameter subgroup dies in the torus quotient. It is
nilpotent with this eigenvalue for the full Frobenius. This proves
(i) and (ii). Expanding the fixed polynomials in the scalar variables
leaves fixed invariant matrix coefficients on tuples. Express these
in tensor powers of a faithful module and its dual by the coordinate
algebra of the closed embedding and exactness of invariants. Choose
stable algebraic lattices and clear the denominators of the finitely
many tensors once. The $q_v^{-1}$ are integral units. This proves (iii).
\end{proof}

\subsubsection{Choice of the auxiliary places}

Fix a nonempty finite set $P$ of old places and a semisimplified
residual adjoint representation, keeping the pinned quotient
separately. At the new
places take a common cyclic variable of order $\ell^n$. At a split
place the semisimple tame parameter is the value of the cocharacter
of Proposition~\ref{iib:trialregular} on this variable, up to Weyl
conjugacy. We also use inert places with a strictly dominant
primitive cocharacter fixed by the pinned action, for instance the
primitive vector on the ray of the sum of the fundamental coweights.
Take all $q_v\equiv1\bmod\ell^n$. These values give
characters of the finite torus. Indeed its character group identifies
with the fixed points of $q_v$ times the pinned action on the
prime-to-$p$ torsion of the dual torus. Primitivity preserves the order.

\begin{lemma}\label{iis:simultaneous}
A fixed positive number of such places can be chosen, with the
selectors of Lemma~\ref{iis:select}, so that at every character of
order $>\ell^c$, for a fixed $c$, the elliptic Langlands parameters
with the given residual adjoint representation, unramified outside the
old and new places, have singleton complete fibers. For sufficiently large $\ell$ with
$\operatorname{ord}_\ell(q)$ prime and $>|W^+|$, the component group
$A$ of the enlargement is exactly $\Delta$. In the split case at these
primes the algebraic image itself is connected semisimple of full rank.
\end{lemma}
\begin{proof}
Choose $c$ so all the separations at the split places hold, and so
at each inert place the tame element even after raising to $|W^+|$
has free Weyl orbit and no root value one. At these orders regularity
excludes a logarithm. In the notation of
Proposition~\ref{iib:trialregular}, both inertia and Frobenius at
a split place lie in $T_v$ by the tame relation. They die in $A$.
At an inert place the indicated power of inertia lies in $L^\circ$
and a maximal torus of $L^\circ$ through it is the ambient centralizing
torus. Hence inertia itself lies in that torus. In the Weyl chamber
determined by this inertia element, Frobenius acts by its pinned
element $d$, since the Weyl stabilizer of the inertia element is
trivial. The ambient chamber induces a positive system of the
full-rank subgroup stable under $d$. Transport of a Borel pair of
$L^\circ$ exhibits the class in $A$ as a Weyl conjugate of $d$.

The possible maps to $A$ on the old open form a finite list before
choosing the places. Indeed $|A|\le |W^+|$. On the common kernel of the
residual semisimplification and the pinned quotient the adjoint
image is pro-$\ell$, by upper triangular reduction in a composition
series and the congruence filtration. Deep wild inertia there is
pro-$p$ and thus trivial. The uniform upper ramification bounds give
bounded different in the regular permutation representations.
Bounded degree and different give bounded genus by Riemann--Hurwitz,
also after allowing the bounded constant extensions. There are finitely
many curves of bounded genus with such maps over these fields. Use a
very ample multiple of the pullback of a fixed positive divisor on the
base and the graph of the map in the product. The Hilbert polynomials
range over a finite list and each Hilbert scheme has finitely many
rational points. This accounts for all the maps to the finite
quotient.

Write $\chi$ for the pinned quotient. In the joint finite quotient
choose split targets generating the image of
$\ker\chi\cap\ker\kappa_\ell$, including the identity if necessary.
For \({}^2E_6\) add one inert target in $\ker\kappa_\ell$ if available.
For the trialitarian groups, at the large primes of the second
assertion, add likewise a target for each nonidentity conjugacy class
of $\Delta$. They exist since the cyclotomic image then has no
nontrivial common finite quotient with $\Delta$.
Apply Lemma~\ref{iis:select}. The group $A$ kills the split targets,
so it is a quotient of the image of $(\chi,\kappa_\ell)$ over $\Delta$.
Thus the kernel of $A\to\Delta$ is central and cyclic. For the
trialitarian groups this is
the hypothesis of Lemma~\ref{iib:trialcohom}. For the outer involution,
either $\chi$ factors through $\kappa_\ell$, giving cyclic $A$, or the
inert target gives the involution of Lemma~\ref{iis:e6coc} after
conjugation. This proves the singleton assertion in all cases. With
the stated order condition and $\ell>|W^+|$ the cyclotomic factor
contributes nothing.

Suppose now that $\Delta=1$ and $L$ is connected. Its center is
finite by ellipticity. The Lie algebra of $L_0$ is stable under every
$t_v$, hence under the entire $T_v$ by weight separation. It is an
ideal of $\Lie L$. If it misses a simple ideal, project to the
corresponding adjoint factor. The image of $L_0$ there is finite
and has a normal abelian subgroup of bounded index by Jordan's theorem.
Take $\ell$ larger than this bound and prime to the fundamental group
orders of all possible factors, a finite list by full rank. The images
of the $t_v$ lie in this subgroup. Each is regular with centralizer
the projected torus. Indeed the roots are among those of $J$, and
the unique lift of $\ell$-power order to the simply connected cover
has connected centralizer. The finite abelian subgroup consequently
lies in every projected torus. It is normalized by the group these
tori generate together with the finite image, hence by the entire
connected adjoint factor. This is impossible since it contains the
nontrivial regular elements. Thus $L_0=L$, as claimed.
\end{proof}

The primes of the second assertion exist outside any prescribed
finite set. For a prime $h>q$ larger than the given bounds, let $\ell$
be a prime divisor of $(q^h-1)/(q-1)=1+q+\cdots+q^{h-1}$. If $\ell$
divided $q-1$, this sum would be congruent to $h$ modulo $\ell$, so
$\ell=h>q$, which is impossible. Hence $\operatorname{ord}_\ell(q)=h$,
and $\ell\equiv1\bmod h$, so $\ell>h$.
\space

\subsection{The integral arithmetic trace}\label{iis:graphtrace}

The separation of the members of a fiber in \S\ref{iis:individual}
compares arithmetic and automorphic sums at the trivial tame character
and at the tame characters of high order of
Lemma~\ref{iis:simultaneous}, where the fibers are singletons. The
point is that each of these families of sums consists of the values of
one element of the group ring $\Lambda$ below. This subsection
constructs the arithmetic element (Proposition~\ref{iis:arithmetictrace})
as a trace on the coherent cohomology of a proper tame stack of
parameters with flags; \S\ref{iis:compacttrace} constructs the
automorphic one.

We use the old unrestricted places $P\ne\varnothing$, a set $P_{\rm fl}$ of
earlier flag places and the new places $L_n$ of
Lemma~\ref{iis:simultaneous}. At $P_{\rm fl}$ inertia is unipotent, and at
$L_n$ we prescribe the ordered tame characters of that lemma. The
pinned action is unramified at all these flag places. We retain the
semisimplified residual adjoint representation $\bar r$, whose
restriction to inertia at $P_{\rm fl}$ can be unipotent. Put
$\Lambda=\mathcal O[\Z/\ell^n]$, where $\mathcal O$ is a complete
discrete valuation ring finite over $\Z_\ell$, enlarged when necessary.
We write $w=|W(J)|$ and $Z_*=\ker(J_{\rm sc}\to J)$. Elements of the
group ring of a finite cyclic group are evaluated at characters, so a
group element $h$ has value $\theta(h)$ at a character $\theta$.

For an elliptic Langlands parameter $i$ in characteristic zero with
these local conditions and for $s\in S_i$, define $Y_i(P_{\rm fl};s)$ as
follows. Use arithmetic local Frobenius
in the equation $G t G^{-1}=t^{q_v}$, i.e. invert our geometric
Frobenius for this calculation. At regular inertia take the factor
one. At unipotent inertia let $N=\log t$, $z=G_{\rm ss}$, and take
the factor
\begin{equation}\label{iis:Yflag}
   \chi_{\rm top}\{B\in\mathcal B^z\mid N\in\Lie R_uB,\ sB=B\},
\end{equation}
where $\mathcal B$ is the variety of Borel subgroups of $J$, on which
the group acts by conjugation, including the diagram action. The
product of these factors over all the flag places is $Y_i(P_{\rm fl};s)$. There
is no flag factor at the unrestricted places.

Fix an old elliptic parameter $i_0$. Choose finitely many words
$\gamma_j$ in the arithmetic fundamental group and integers $a_j$ such
that
\begin{equation}\label{iis:det}
   D(i)=\det\bigg(\sum_j a_j(\Ad i(\gamma_j)-1)\bigg),
                  \qquad D(i_0)\ne0 .
\end{equation}
Indeed, on the sum of the adjoint representation at $i_0$ and the
trivial representation, the image algebra is the product of the
matrix algebras on the distinct simple constituents. The augmentation
ideal maps onto all the adjoint blocks. The determinant polynomial is
therefore nonzero, and the integers are Zariski dense. Here and below
the words may include elements of nonzero degree, and the adjoint
action includes the pinned action.

\begin{proposition}\label{iis:arithmetictrace}
Let $f$ be an integral invariant function of tuples containing a
positive power of $D$ as a factor, and $u$ an integral equivariant
endomorphism of an algebraic coefficient $W'$, evaluated on a tuple.
There is an element of $\Lambda$ whose values at the augmentation and
at the characters of high order of Lemma~\ref{iis:simultaneous} are
\begin{equation}\label{iis:arithmeticvalue}
      w r_0\sum_i\frac{f(i)}{|S_i|}
             \sum_{s\in C_i} \tr_{W'}(u_i s)Y_i(P_{\rm fl};s).
\end{equation}
The sum runs over the elliptic Langlands parameters with the given
residual adjoint representation and the specified local data at that
character, each counted once. The positive integer $r_0$ can be taken
independent of $n$. There is also a version with $S_i$ in place of
$C_i$ and $r_0=1$.
\end{proposition}

The proof occupies the rest of this subsection. The factor $w$ comes
from an auxiliary flag with its own equation. This flag makes the
stabilizers finite and linearly reductive at the residual points, also
when $\ell$ divides the order of a stabilizer of multiplicative type.

\subsubsection{An auxiliary flag and the stable quotient}

Let $X$ be the product of a finite list of prescribed components
$J\delta$ over $\mathcal O$, with the simultaneous $J$-action.
Use the split adjoint Chevalley model here and its pinned operators.
On $X\times\mathcal B$ use the dual of the highest line of a strictly
dominant weight $\lambda$ in the root lattice, chosen off the
hyperplanes
\[
  \left\langle w'\lambda,\sum_{a\in A}\varpi_a^\vee\right\rangle=0
         \quad(w'\in W(J),\quad A\ne\varnothing)
\]
for subsets of the simple roots. Semistability is stability. To
check this over a field take a dominant one-parameter subgroup $\xi$.
An entry $x\delta$ has a limit precisely when $\delta\xi=\xi$ and
$x\in P(\xi)$. Equality of the two dominant coweights follows by
comparing Cartan double cosets over the Laurent field, and the second
condition then follows from the definition of $P(\xi)$. In each
frame the feasible cone is cut out by these equalities and vanishing
of simple coordinates read from the Bruhat cells of the entries.
Its rays are among the displayed sums. For the flag in the cell
$b w'B$ the least occurring weight pairs as $w'\lambda$ against
$\xi$, by the triangular action of $b$. The numerical criterion
requires nonpositivity on that cone. Our choice gives strict
negativity on every nonzero ray and hence stability. In particular
every auxiliary flag over an elliptic tuple in characteristic zero
is allowed.

For the relative construction take the Proj of the invariant section
ring over $X/\!/J$. Finite generation, adequacy on homogeneous charts
and lifting of powers of invariants on the affine cone give the same
semistable open on geometric fibers
\cite[\S\S5--6,9]{iisAlper}. The quotient stack has quasi-finite
separated diagonal, so its adequate space is its coarse space and it
has finite inertia by \cite[Theorem 8.3.2]{iisAlper}. It is proper
over the affine invariant base by separatedness, universal closedness
of the adequate map and projectivity of the Proj.

We now show that the stabilizers embed in a torus, hence are linearly
reductive. The stabilizer is contained in the Borel subgroup of the
flag. Suppose it contains a nonidentity element in the radical or a nonzero tangent vector in the Lie algebra
of the radical. Write $y$ for this element or vector, with target
$1$ or $0$. Among cocharacters contracting $y$ maximize the order of
approach divided by a Weyl and diagram invariant norm from the roots.
For a fixed torus this amounts to minimizing the squared norm subject
to the pairings on the weight support being at least one. One can
use a faithful closed matrix embedding and the entries of $y-1$ or
the differential for this assertion. The order is intrinsic, measured
by the ideal of the target. There are finitely many possible supports
as the torus varies, and the minimum on each feasible polyhedron is
unique and rational. Thus an optimal ray exists and is unique in any
torus containing an optimum.

Conjugating an optimum $\xi$ by its parabolic preserves optimality,
since the additional conjugating matrices along the approaching
section are integral and invertible. Two optimal parabolics have a
common maximal torus. Moving the cocharacters into it by their
parabolics shows that the parabolics coincide. Each tuple entry fixes
$y$ and takes the optimal cocharacter to one of the same norm, hence
to a conjugate under this parabolic. Thus each entry has a limit
under $\xi$, also on an outside component.

Put the optimum in a torus common to this parabolic and the flag
Borel. In the radical coordinates for the latter, contraction and
order are read on the positive roots in the support, also for the
tangent vector. The least-norm point is a nonnegative linear
combination of the metric duals of these roots, by the normal cone
condition for the minimum. The flag weight pairs strictly positively
with it, contrary to semistability. Thus the kernel of the map of
the stabilizer to the abstract torus has neither nonidentity points
nor nonzero tangent space. The finite stabilizer embeds in that torus.
It is linearly reductive, including its nonreduced part. The stack is
therefore tame by \cite[Theorem 3.2 and Corollary 3.3]{iisAOV}.
Coarse pushforward is exact and commutes with base change. Additional
projective flag factors with diagonal action preserve properness and
tameness, since the map forgetting them is representable and proper
and their stabilizers are subgroups of diagonalizable groups.

\subsubsection{The geometric presentation and the two diagonals}

Let $\Gamma$ and $\Gamma_g$ be the arithmetic and geometric fundamental
groups of the curve with the places of $P$, $P_{\rm fl}$ and $L_n$ removed.
Let $F_0\in\Gamma$ be the inverse of the element of degree one that
defines the return (\S\ref{iis:tests}). In this presentation we use
$F_0$ as the generator of the constant quotient and index the
punctures of a cycle in its direction, so that the product of the
transporters around a cycle is an arithmetic local Frobenius element
up to inertia. Accordingly, in this subsection the \emph{return} of a
tuple is the image of $F_0$, and the \emph{local return} is the image
of this arithmetic local Frobenius element; they are the inverses of
those of \S\ref{iis:tests}. In evaluating words, the entry for the
element of degree one is $g^{-1}$ if the entry for $F_0$ is $g$. In
the intersection of $\Gamma_g$ with the common kernel
of $\bar r$ and the pinning, pass to the maximal pro-$\ell$ quotient,
i.e. quotient $\Gamma_g$ by the kernel of this operation. This kernel
is normal in $\Gamma$. The resulting group $\Gamma_*$ is topologically
finitely generated by finiteness of geometric $H^1$ with
$\mathbb F_\ell$ coefficients on the finite cover. Take free profinite
generators mapping onto it, and one more mapping to $F_0$ in
$\Gamma_*\rtimes\widehat\Z$.

Form the product $X_g$ of the prescribed components for the first
generators and $X=X_g\times J\delta_{F_0}$. Complete on $X_g$ at
the condition, modulo the coefficient uniformizer, that the words
(elements of the abstract free group) in the kernel of the prescribed
finite quotient act unipotently. On $X$ complete at the full residual
adjoint characteristic polynomials of the words. These are invariant ideals of definition
generated by finitely many functions by noetherianity. The second
condition implies the first. On the identity component the adjoint
representation is faithful on geometric points even at the small
coefficient primes here. Its kernel is normal, the action is nontrivial
and the adjoint group has trivial center. Thus unipotence can also be
tested in a faithful closed matrix embedding, by Jordan decomposition.

These completions have two properties that we use. Over a geometric
point of either residual locus the specified finite-index kernel has
simultaneously upper unipotent image. It has uniformly bounded order
for the fixed presentation. Indeed it is generated by a bounded
number of elements by finite index, and its nilpotence class and
exponent are bounded by the matrix size and the characteristic.
The lower central quotients are generated by the corresponding
commutators of bounded length. Thus a common finite-index subgroup
of the abstract free group is trivial at every such point, by
intersection of the finitely many subgroups of bounded index.
Its universal image is congruent to one modulo the radical of the
ideal of definition. Successive congruence quotients are additive
of exponent $\ell$, so induction gives finite image at each finite
depth, using finite generation of finite-index subgroups at every
step. The radical and original adic topologies are equivalent.
Evaluation consequently extends to profinite words and is compatible
with change of frame.

Moreover the invariant values at these residual points are finite
in number. Otherwise slice a finite-source representation scheme to
an integral curve with a nonconstant invariant and take a pole on its
smooth completion. The finite image preserves a point of the split
building over the completed function field by the fixed point theorem
for bounded subgroups. The barycenter of its facet is rational and
fixed, also for the pinned action. In an apartment clear its coordinates
by a finite ramified extension and translate it to the standard special
vertex by a cocharacter. The resulting matrices are integral, since
the diagram action fixes that vertex and its stabilizer in the split
group there is the hyperspecial group. This contradicts the pole.
The same reasoning applies to a compact image over a local coefficient
field. Surjectivity on geometric points of the adequate affine quotient
now gives a finite union of complete noetherian local invariant bases
with finite residue fields. We denote the full completed invariant
base after tensoring with $\Lambda$ by $\operatorname{Spec} A$.

Impose the relations of $\Gamma_*$ on the geometric completion. The
closed formal scheme so obtained represents the indicated continuous
framed geometric representations on finite local coefficient rings.
Every such lift factors through $\Gamma_*$ by the pro-$\ell$ kernel
argument. For each flag place use a cycle of geometric punctures,
with generators $t_j$ of pro-$\ell$ tame inertia and transporters
$\omega_j F_0$ carrying $t_j$ to $t_{j+1}^q$. Here $\omega_j$ is
geometric, the composite of the transporters around the cycle is the
local return, an arithmetic local Frobenius element up to inertia, and
$\delta_j$ denotes the diagram automorphism of the transporter. The omitted wild
and prime-to-$\ell$ tame kernel acts trivially, also at $P_{\rm fl}$, by
reduction and the pro-$\ell$ congruence kernel. Start each cycle
at the prescribed universal Cartan value (one at $P_{\rm fl}$) and set
\[
           \theta_{j+1}^q=\delta_j(\theta_j).
\]
The condition closing the cycle at the local return holds over
$\Lambda$ by the choice of cocharacters
and $q_v$, also on an inert cycle. Add flags $B_j$ with $r(t_j)\in B_j$
of abstract Cartan coordinate $\theta_j$, where $r$ is the framed
geometric tuple.

Both the geometric scheme before flags and the resulting incidence
$\mathcal Y_g$ have smooth formal coordinates over their coefficient
bases at closed points. The geometric obstruction in degree two
vanishes on the affine curve. With flags, first allow independent
local frames. For $M=\Lie(J)_{\Ad r}$ the restriction
\[
 H^1(\Gamma_g,M)\longrightarrow
                \bigoplus_{j\ {\rm at}\ P_{\rm fl}\cup L_n} H^1(I_j,M)
\]
is onto. In the localization sequence including all punctures the
old summands alone map onto $H_c^2$ by duality, since restriction of
global invariants of the dual Tate twist to even one old inertia group
is injective. This is a calculation on the original geometric group.
For a small extension lift the global tuple first, correct its local
classes by this surjection and use independent frames for the
coboundaries. The resulting lift still factors through $\Gamma_*$.
In these frames the prescribed incidence is a translate of a unipotent
bundle over each flag variety. Removing the smooth frame changes proves
the assertion.

Let $g$ be the free entry above $F_0$, the return of the framed
tuple. On the full completion form the
derived equalizer over $\Lambda$ of the identity on $\mathcal Y_g$
and the transformation
\[
      r'(\gamma)=g r(F_0^{-1}\gamma F_0)g^{-1},
                   \qquad B'_{j+1}=r'(\omega_j)g B_j .
\]
Transport uses inverse $q$-power on pro-$\ell$ inertia. This is also
an isomorphism of the formal charts since the differential of the
power map at a residual unipotent is a sum of powers of a unipotent
operator with sole eigenvalue $q\ne0$. At an integral solution the
powers of $g$ extend continuously to $\widehat\Z$, so the relations
give exactly the arithmetic representation. For the auxiliary flag
$F$ impose, by a second derived diagonal on $\mathcal B$,
\[
                 g^eF=F,\qquad e=|\Delta|\exp Z_* .
\]
Use stability for $(r,g,F)$ alone. Both diagonals have bounded locally
free resolutions by smooth formal coordinates. Restricting to the
full invariant completion has not changed the completed local rings
at the indicated closed points. Thus the resulting structure complex
on the completed proper tame stack with all the flags has finite
Tor amplitude over $\Lambda$, bounded for this presentation. Extension
from the closed geometric incidence does not affect that relative
bound.

We use coherent existence for proper Artin stacks
\cite{iisOls} over $A$, extended to complexes as follows. Ext sheaves
of coherent sheaves commute with completion by flatness and finite
free resolutions to each finite order on a smooth atlas. Coherent
cohomology commutes with completion by exact tame pushforward and
formal functions on the proper coarse space. On the finite quotient
charts invariants are a direct summand, so completion for an ideal of
the base commutes with this pushforward. The local-to-global Ext
sequence gives full faithfulness in each degree. Lift the successive
truncation extensions. This algebraizes the complex, its endomorphisms
and the classical closed equation locus supporting its cohomology.
For any finite base module each cohomology sheaf of the derived
tensor is coherent. Vanishing outside the relative Tor interval
can be checked on the closed atlas completions by properness over the
complete semilocal base. This proves the bound on the algebraization
as well.

\subsubsection{Finite support and perfect sections}

Consider the image in $\operatorname{Spec} A$ of the classical
equation locus. If the special fiber over $\mathcal O$ has positive
dimension, take a nonconstant equal-characteristic arc with finite
residue field by normalizing a one-dimensional complete quotient.
Choose a point over its generic point after finite extension and lift
the arc to the stack by properness. Trivializing the smooth $J$-torsor
after a further extension gives integral matrices and flags. The
trait is complete with closed point in the specified completion, so
these data give a continuous arithmetic representation over a power
series ring over a finite field.

For the geometric image we use the consequence of
\cite[Theorem 3.6]{iisGai} for $\ell>2$ used in the proof of
\cite[Theorem 5.13]{piBHKT}. To apply it on a projective curve we
first kill the finite local inertia images on a cover. Wild inertia has
finite image, by compactness and since the congruence kernel is
pro-$\ell$. After a finite local extension a tame generator is conjugate
to its power by the residue order, hence has roots of unity as
eigenvalues, and so it has finite order in equal characteristic. Open
normal subgroups cutting out these finitely many images give the cover.
Over a finite extension of the Laurent series field take the absolutely
simple geometric constituents. A power of Frobenius preserves each
isomorphism class, and its intertwiner can be taken from its action on
the isotypic component of a semisimple quotient of the geometric socle
filtration: write that action as $F_1\otimes F_2$ on a simple
constituent tensored with its multiplicity space, and take an eigenline
of $F_2$, which gives a Frobenius-stable copy after a finite extension.
Its Frobenius powers are bounded in both directions, as on the original
compact representation, so this is a continuous arithmetic extension,
and the geometric finite-image assertion applies to it. On the common
geometric kernel the remaining image is upper unipotent, pro-$\ell$ and
finitely generated, by the finiteness of the geometric $H^1$ on the
cover; bounded nilpotence class and bounded exponent then give
finiteness, by the lower central series. A power of $g$,
divisible by $e$, now centralizes the tuple and fixes the auxiliary
flag. It belongs to the finite stabilizer. The entire image is
finite, so the finite-source pole argument gives constant invariant
values on the arc. These values and the cyclic coefficient ring,
whose special fiber has dimension zero, determine the arc in the
completed base. This is a contradiction.

The image with any fixed thickening is therefore finite over
$\mathcal O$, by completeness and topological Nakayama. Some such
thickening supports all the cohomology. The derived global sections
have bounded finite cohomology over $\Lambda$. They have finite Tor
amplitude by the bound proved above, exactness on the tame charts and
finite cohomological dimension on the proper coarse space; to tensor
with a finite $\Lambda$-module, use a bounded-above resolution with
finite free terms. The projection formula follows
by truncation in view of these bounds. This proves perfectness and
the existence of the trace in $\Lambda$, also after tensoring with a
finite locally free sheaf with an endomorphism. Characteristic-zero evaluation
commutes with sections by flat localization and splitting of the group
ring.

\subsubsection{Evaluation over a characteristic-zero tuple}

First omit both the inertia flags and the equation on the auxiliary
flag, keeping this last flag free for stability. Write $\mathcal E$
for the arithmetic equalizer without the flag variables. Work over an
invariant value in the finite support above. Invariant functions of
words in the abstract free group are constant on each invariant
fiber. The same holds for profinite
word functions by approximation on integral representatives. To
obtain such representatives, extend a point over a finite extension
of the coefficient field over its valuation ring, after further
extension, by properness over the invariant base. The equations give
a continuous representation there. Conversely a continuous
representation with the stated residual condition can be conjugated
to an integral one by the building argument. Its reduction has the
specified characteristic polynomials, independently of the lattice.
All auxiliary flags over an elliptic tuple in characteristic zero are
stable and extend by properness after a possible change of frame.
Thus the generic calculation uses the entire flag fiber.

If the tuple preserves a proper parabolic, taking its limit under the
sum of the omitted fundamental coweights gives a fixed Lie vector and
leaves $D$ unchanged. Here one takes the invariant sum on the omitted
orbits for the pinned action. Hence $D=0$, and multiplication by $D$
is nilpotent on the supported cohomology. It commutes with the other
endomorphisms and the contribution is zero. Otherwise the tuple is
closed with finite centralizer. A unipotent radical would give an
invariant proper parabolic by the optimal cocharacter argument, and
a centralizing torus would do so by taking any nontrivial cocharacter.
No larger orbit can specialize to this orbit of dimension $\dim J$.
There is only one orbit over this invariant value.

For the adjoint local system $M$ at this orbit, $H^1(\Gamma,M)=0$.
Indeed $M$ has weight zero by Lemma~\ref{iib:goodsource} and the
purity argument following it. The geometric $H^1$ has weights at least
one, by \cite[Th\'eor\`eme 3.3.1]{iiaWII} applied to $H^1_c$ of the
dual $M^\vee(1)$ and Poincar\'e duality. On geometric $H^0$ the
coinvariants under the degree are zero, since the invariants are zero
and this space is finite dimensional. Hochschild--Serre gives the
vanishing. The
differential kernel of the unflagged framed equations consists of the
arithmetic cocycles, by differentiation of the geometric group law
and the Frobenius relation. For this comparison of germs, clear
denominators on infinitesimal entries and use continuity of the
profinite words at every finite order. Completion at the closed point
of an integral section does not alter its Taylor rings over the generic
point. Indeed the quotients by powers of the section ideal are finite
over the complete valuation ring, hence already complete, and one can
invert the uniformizer and complete at this section. This argument
applies on the smooth atlas and to its coherent complexes.

Thus the kernel has dimension $\dim J$, the dimension of the
infinitesimal orbit. The geometric diagonal imposes exactly the number
of geometric coordinates, leaving $\dim J$ free coordinates from $g$.
It is transverse. The unflagged equalizer is classical here and after
adding the free auxiliary flag and taking the quotient we obtain
$[\mathcal B/S_i]$, with no further length. Indeed the orbit with
all flags is closed in this fiber and the completed germs agree.

\paragraph{The local relation.}
On each cycle let $\mathcal R_v$ have variables $g_j,t_j$ on their
prescribed components with equations
$g_jt_jg_j^{-1}=t_{j+1}^q$. Its flag model
$\widetilde{\mathcal R}_v$ imposes $t_j\in B_j$ with coordinate
$\theta_j$, $g_jB_j=B_{j+1}$ and these equations in the radicals,
the Cartan equalities already holding. Use derived equations. The
first equalizer with inertia flags is
\begin{equation}\label{iis:graphpull}
   \mathcal E\times^{\mathbf R}_{\prod_v\mathcal R_v}
                                      \prod_v\widetilde{\mathcal R}_v .
\end{equation}
Indeed, before taking the equalizer the geometric incidence is a
pullback over the inertia matrices, derived-correct by smoothness
in independent frames. The equalizer identifies the geometric tuples
and hence the inertia matrices with their specified homotopy. The
remaining datum is a lift of this homotopy to the flag incidences.
The transporters $r'(\omega_j)g$ can be replaced by $r(\omega_j)g$
using the first homotopy. After identifying the flags one equates
two elements of the same radical translate. This gives
\eqref{iis:graphpull} and explains why there is only one copy of
the matrix relation.

To pass to the algebraized local model, tensor this pullback over the
unflagged graph with the structure sheaf of its classical truncation.
The map on the truncation is algebraic by coherent existence applied
to the tuple matrices on the tautological bundles. The tensor changes
nothing over the transverse orbit. More explicitly, on each finite
cohomological interval the cone of the comparison has a filtration
with terms supported on the negative cohomology of the unflagged
graph, by the tensor filtration for connective algebras. One may use
bounded-above resolutions finite in each degree over the local Koszul
presentation. Coherent comparison transfers this support assertion in
each degree. We can therefore evaluate the algebraic local pullback
at the orbit. Eliminate all but one inertia and one flag by backwards
substitution around the cycle. Each such substitution is a graph
also on the radical translates. The final equation is
$G t G^{-1}=t^{q_v}$, with $G$ in the component of the local Frobenius. The other
transporters are free coordinates on both sides.

\paragraph{Local Euler characters.}
For a regular ordered character the local projection is an isomorphism
on the selected branch. The Cartan element is regular with free Weyl
orbit, hence orders a unique Borel subgroup, and the local return
preserves it by the Cartan relation. Infinitesimally the local return
fixes the toral coordinate
by an equation with derivative the diagram operator minus $q_v$,
invertible in characteristic zero. The remaining coordinates are the
conjugating frame modulo the torus and the free toral part of the
local return. The
contribution is one.

At Cartan value one use logarithm at the unipotent element and write
$G=zu$ in Jordan form. Put
\[
  H=Z_J(z),\qquad E=\mathfrak j^{\Ad(z)=q_v},\qquad
                   [\Lie H,N]=E.
\]
For the last equality use the local purity of \S\ref{iia:localpoint}
and the adjoint strings of the Deligne triple. In the invariant part
for the bounded factor the raising map from weight zero onto weight
two is onto, and absolute values exclude other weights. This works
with the diagram action included. In particular $N$ lies in the open
$H^\circ$-orbit. In a conjugation slice write $G'=zv$, $v$ near $u$
in $H$. The nonresonant coordinates of the logarithm cancel by
invertible equations. The remaining relation $vX=X$ on the open
orbit of $N$ in $E$ is smooth by differentiation in $v$. In the flag
equation the normal directions to $\mathcal B^z$ cancel, since
$1-\Ad(zu)$ on these normal spaces is invertible at a fixed flag.
The fixed locus of $z$ is preserved by $v$ near $u$. Its components
$c$ are smooth homogeneous $H^\circ$-spaces, as follows also by
taking $z$-invariants on the tangent sequence of a flag. The
nonresonant radical coordinates cancel as before. On $c$ the vector
bundle of $E\cap\Lie R_uB$ maps smoothly over the open orbit wherever
nonempty, by the same differential. Write $X_c$ for its smooth
projective fiber at $N$. The remaining equation is the relative
derived fixation by $v$ on this bundle over the open orbit. Indeed
the equation on $c$ alone is transverse by homogeneity, and taking
the base equation first leaves the relative diagonal.

For $s\in S_i$ vary $u$ to one by $\exp(a\log u)$ in the centralizer
of $z,N,s$. The whole path centralizes them by density of integral
powers. Proper pushforward over the smooth relation is perfect there,
so its virtual trace of $s$ is constant by passage to the finite
character summands. At one the diagonal Tor sheaves are
$\Omega^j_{\coprod X_c}$ in degree $-j$. The trace is consequently
the de Rham Lefschetz number of $s$, equal by comparison over $\C$ and
finite-order Lefschetz to \eqref{iis:Yflag}. This includes permuted
components. At the auxiliary flag, $g^e$ lies in $Z_J(s)^\circ$.
Indeed the commutator of lifts of $s$ and $g^{|\Delta|}$ is killed
by $\exp Z_*$, and the centralizer of the semisimple lift is connected.
Vary $g^e$ to one in this connected centralizer in the auxiliary
equation alone. The same perfect graph argument gives the de Rham
Euler number of the flag variety, with trivial action since $J$ is
connected. Its Bruhat cells give $w$.

\subsubsection{The discrepancy and the translated levels}
\label{iis:decorations}

It remains to impose $C_i$. On $\Gamma^+=\ker(\Gamma\to\Delta)$ the
discrepancy of $s\in S_i$ is the homomorphism
\[
       \gamma\longmapsto
          [\widetilde s,\widetilde{i(\gamma)}]\in Z_*,
\]
with arbitrary individual lifts. Its triviality detects $C_i$.
Indeed $H^1(\Delta,Z_*)=0$. For the outer involution the center has
order three. For triality the normal three-cycle has order prime to
the center order and has no fixed vector on the two-dimensional
$\mathbb F_2$-vector space $Z_*$. Apply inflation and restriction. In the
split case the assertion is immediate.

On the Galois cover with group $\Delta$ that trivializes the pinned
action, these homomorphisms range over a fixed finite group $A_0$, simultaneously at the augmentation and at high order,
independently of the changing new places. At the augmentation inertia
has a unique unipotent lift, which commutes with the lift of $s$.
At high order the inertia centralizer is a torus, with commuting
lifts. Thus the characters are unramified there. The same applies
at $P_{\rm fl}$. At $P$ the wild bound of Lemma~\ref{iis:simultaneous}
applies. For the prime-to-$p$ part use finiteness of first cohomology
of the fixed open with finite prime-to-$p$ coefficients. For the
$p$-part pass to the fixed residual cover. The remaining wild inertia
acts trivially and the tame groups have no $p$-quotient. The characters
are now unramified on the complete curve, including a finite choice of
degree character. Restriction has finite kernel. This proves the
assertion after taking the span.

Choose a fixed list $\gamma_1,\ldots,\gamma_t$ in the absolute split
subgroup detecting every element of $A_0$ by evaluation. The empty
list suffices when $A_0=1$. Evaluate profinite word representatives
in the presentation and pull back the function algebra of
$J_{\rm sc}\to J$ along each of these words. Their tensor is finite
locally free of rank $r_0=|Z_*|^t$ even at a divisor of $|Z_*|$.
Conjugation on the cover is independent of the lift of the conjugating
element, so this is a bundle on the quotient. Tensor it and the
coefficient $W'$ into the complex before taking sections, using
multiplication by $f$ and the covariant $u$ on $W'$. At an arithmetic
solution the words have their prescribed values. In characteristic
zero $s$ translates each set of lifts by the commutator or its
inverse. The resulting trace is $r_0\mathbf1_{C_i}(s)$.
The quotient over the transverse tuple takes one set of invariants
of the tensor product of all these factors. This proves
\eqref{iis:arithmeticvalue}, and omitting the lift bundle proves the
other version of Proposition~\ref{iis:arithmetictrace}.

For later use the same sum is implemented on automorphic functions by
$r_0$ translates of the spherical levels at auxiliary places outside
$P$. Take one split place per word with its
joint evaluation vector, using Chebotarev on the normal closure and
choosing the corresponding frames. Use all the elements of
$Z_*^\vee$ there, realized by the coweight classes of adjoint
translations. By the local commutator pairing in
\S\ref{pi:rigid-kernels-s4} their sum is the trace calculated above.
One may keep these finitely many places fixed outside $P,P_{\rm fl}$ and
exclude them when choosing $L_n$. Indeed the bound defining $A_0$
is determined before that choice. Alternatively the places may move
with bounded averaging denominators. For each prescription choose one
admissible degree $m_0>0$ and impose also the congruence of the degree
to $m_0$ modulo the order of $q$ modulo $\ell^a$, with
$a>\max_k v_\ell(q^{km_0}-1)$ over the fundamental degrees of $J$.
The two constant conditions are compatible. The finite reductive
indices in the level projections then have bounded $\ell$-part by
the order formula, and the deeper indices are powers of $p$.
\space

\subsection{Integral automorphic traces}\label{iis:compacttrace}

This subsection constructs the automorphic counterparts of
Proposition~\ref{iis:arithmetictrace}: elements of the group ring
$\Lambda$ whose values at the characters of the level at $L_n$ are
weighted dimensions (Proposition~\ref{iis:scalartrace}) or weighted
Euler traces (Proposition~\ref{iis:openintegral}) on the automorphic
side. We use two constructions. For the scalar trace, which must allow
the two nontrivial diagram actions, we work on functions and use
integral excursion operators only after passing to cusp forms. To keep
an open pair of coefficient indices on a split group we need the
cohomological construction of the second part, which uses only split
groups. Lemma~\ref{iis:finiteold} gives the finiteness of Whittaker
coinvariants used in both.

\begin{lemma}\label{iis:finiteold}
At fixed levels away from a nonempty finite set $P$, let $M$ be an
admissible smooth integral module for the groups at $P$ generated
by the images of the vertex idempotents of some common depth. Its
generic coinvariants at $P$ form a finite $\mathcal O$-module.
The generation condition holds for a torsion-free admissible module
of finite length after inverting $\ell$.
\end{lemma}
\begin{proof}
Use products over the places of $P$ of the consistent pro-$p$ vertex
averages and the support projections on finite convex subcomplexes
of \cite[\S2.2 and Theorem 2.12]{piMS2}. They are integral over
$\Z[1/p]$. For the last assertion take a depth putting the groups at
base vertices inside a generating level over the fraction field.
Each individual vector rationally belongs to a sum of the vertex
images on finite convex subcomplexes. The product support projection
is the identity on it. Torsion-freeness makes the equality integral,
and expanding the projection as an alternating sum of polysimplex
averages puts the vector in the integral sum of vertex images.

There are finitely many vertex orbits and the corresponding fixed
modules are finite. For finite generators include their translates
by a compact set of representatives of the rational Borel quotient,
a finite set of vectors by smoothness. Take a small common congruence
subgroup $D$ fixing them, obtained by intersection from the split
Chevalley model over the local splitting fields. It has both big-cell
factorizations by uniqueness and descent. Write $j$ for the quotient
map. The images $j(tv)$ for $v\in M^D$ and rational torus elements
$t$ span the quotient. A nonzero image requires the generic character
to be trivial on $t(D\cap N)t^{-1}$ for the positive radical $N$,
since a nontrivial $p$-th root minus one is a unit. The images of
$D\cap N$ in the simple coordinates are independent open ideals in
the root fields. Indeed the distinct simple roots in every diagram
orbit here are nonadjacent, so their conjugate factors commute.
Consequently the requirement gives lower bounds on the simple
valuations, including the trace conductor at each ramified orbit.
The attained valuation vectors satisfying them have only finitely
many minimal elements in the coordinatewise order, by Dickson's
lemma. Choose representatives $t_0$ for them. Every allowable $t$
has the form $t_0z$ with $z$ weakly contracting the positive radical.
Then
\[
                    j(tv)=j(t_0 e_D z v).
\]
Indeed $zv$ is fixed by the opposite congruence radical and torus,
and the remaining positive average is trivial in the quotient after
$t_0$. Thus finitely many copies of $M^D$ suffice.
\end{proof}

\subsubsection{A scalar trace with arbitrary pinned action}

Keep the whole Iwahori invariants at $P_{\rm fl}$, and at $L_n$ take the kernel
of the map from the product of the Iwahori subgroups to the common
cyclic quotient of order $\ell^n$. This quotient is dual to the common
prescription of characters, and the map is surjective by primitivity
at one split place. For a character $\theta$ of the quotient write
$X_i(\theta)$ for the dimension of the generalized eigenspace of the
excursion operators for $i$, with generic coinvariants at $P$, the
$\theta$-isotypic part at $L_n$, and the prescribed spherical levels at
the other places. At the augmentation one thus has Iwahori invariants
at $P_{\rm fl}\cup L_n$. For the translated spherical levels sum over the $r_0$
translates of \S\ref{iis:decorations} and write $X_i^\Sigma(\theta)$,
with repetitions.

\begin{proposition}\label{iis:scalartrace}
For an integral invariant function $f$ of tuples, the values
\[
               \sum_i D(i) f(i) X_i^\Sigma(\theta)
\]
with $i$ running over the parameters with the residual adjoint
representation of Proposition~\ref{iis:arithmetictrace}, are
specializations of one element of $\Lambda$. The same holds with $X_i$
alone. Fixed denominators in the tensors defining $f$ can be cleared by
the same fixed multiple for every $n$.
\end{proposition}
\begin{proof}
\emph{The operator on compact functions.}
Work first at a fixed full level. At good places use all characteristic
coefficients of the adjoint Satake class on the indicated component.
These are integral Hecke operators by triangular Satake inversion.
The orbit sums are obtained in order of dominance since the leading
coefficient is a power of $q_v^{1/2}$ and the lower terms are
integral with $p$ inverted. The adjoint characteristic coefficients
are invariant integral Laurent polynomials there, with the diagram
action on the weight spaces. Normalize central lattices before degree
twisting as in \S\ref{iib:product}.

By Proposition~\ref{iia:point} and Theorem~\ref{thm:ordinary} there
are finitely many discrete coefficients on each rational Levi modulo
degree twists at this level. Use their parameters of
Theorem~\ref{iia:forward}. On covering degree tori for the proper
families, adding also the proper cuspidal supports of residual points,
and on the remaining discrete points take the image $R$ of the good
algebra in
\[
       B=\prod_\nu\mathcal O[T_\nu]\times\prod_j\mathcal O .
\]
Here one can enlarge the coefficient ring finitely for this level.
The base parameters are continuous, with invariant lattices on all
torus weight spaces. At one completely split place the characteristic
polynomials make the degree monomials integral over the algebra of
their coefficients, and likewise their inverses by self-duality.
The weights on a split Levi center span up to finite index by
faithfulness on the ambient adjoint group. Thus $B$ is finite over
this noetherian subalgebra, $R$ is noetherian and $B$ is finite over
$R$. The action on compact functions factors through $R$ by Fourier
inversion.

Complete at the maximal ideal prescribing the residual adjoint
coefficients, allowing zero localization. The injection into $B$
stays injective and the latter completion is the product at the
finitely many points above this ideal. The tuple of determinant
values \eqref{iis:det} belongs to the completed $R$. In fact after
a fixed integer clearing, Newton identities express it as a polynomial
in traces of words. Alternatively use the integral determinant
expansion in characteristic coefficients of words obtained by
expanding $\det(1-\sum_j t_j A_j)$ as the product of
$\det(1-t_{j_1}\cdots t_{j_l}A_{j_1}\cdots A_{j_l})$ over primitive
cyclic words, through degree $\dim J$. This identity follows by
taking formal logarithms in characteristic zero and grouping cyclic
rotations and repetitions. Include the identity matrix for the
constant terms. Approximate each word by good Frobenius conjugacy
classes. On a covering torus a summand of the trace has the form
$\tr(D_\lambda(\gamma))\lambda(z)^{\deg\gamma}$, and the same
argument applies to exterior powers. The first coefficient is
continuous, and the monomial extends to profinite degrees since it
is a unit of finite order in each finite Artinian quotient.
The image of the completed $R$ is closed by finiteness. This proves
the assertion integrally.

Let $I$ be the kernel of projection to the proper families.
The completed element lies in the completion of $I$, by exactness
of completion and the fixed Lie vector on each such family. Approximate
by elements of $I$, making them also tend to zero on discrete points
of other residual characters by the Chinese remainder theorem.
Each integral spherical representative maps compact functions into
cusps. Indeed the continuous part vanishes identically, and the
compact image in the finite discrete sum can be separated into
compact eigenfunctions by polynomial interpolation. Apply
Proposition~\ref{iia:point}. The values on each compactly supported
function converge in the finite cusp lattice. To see convergence choose finitely many
operators of $I$ spanning their evaluation space on the discrete
spectrum and solve for coefficients by a nonzero minor. This avoids
any continuity assertion about complex orthogonal projections.
The limit is the integral operator with scalar $D$ on the prescribed
residual discrete points and zero elsewhere. Its action is unique and
is compatible with all old level changes and local translations,
by the spectral description. The finite extensions used for the
calculation may be removed by uniqueness and descent.

\emph{The operator on the cusp lattice.}
Now insert $f$. The integral construction
\cite[\S13, (13.1)--(13.2) and the paragraph following (13.2)]{VL}
applies to the Hecke-finite part with the adaptations of
\cite[\S12.3]{VL} for the pinned group. In particular use the
lattice of cusp functions at the full level, create and contract the
integral tensors there and then pass to the union over the old
levels. Its rationalization gives the operators of
\S\ref{iia:exc}. Their action on a generalized eigenspace of the
excursion operators has trace the scalar times the dimension. The
determinant eliminates the generalized eigenspaces of all nonelliptic
parameters. The composite has image in the
saturation $M$ of the elliptic part of the indicated residual
localization inside the smooth cusp lattice.

At fixed $n$ only finitely many such elliptic parameters occur even
before fixing the old depth. Indeed the finite-support argument in
\S\ref{iis:graphtrace} applies with all the exceptional places
unrestricted and with the auxiliary flag alone. Every elliptic
representation there admits a flag fixed by $g^e$ since this element
is in $J$, and each contributing invariant value has a single orbit.
The full-level condition outside the punctures gives the required
unramified parameters by spherical compatibility. By the finite local
rows of \S\ref{iib:tworef} and admissibility at one level per row,
$M$ has finite length after inverting $\ell$. Thus its generic
coinvariants $M_{N,\chi}$, under the unipotent radicals $N$ at the
places of $P$ with their generic characters $\chi$, are finite over
$\mathcal O$ by Lemma~\ref{iis:finiteold}.

\emph{The cyclic trace.}
The generic coinvariants $C$ at $P$ of all compactly supported
functions, with the same spherical levels at the other places and the
same level at $L_n$, are flat over $\Lambda$. Indeed at cofinal pro-$p$
level at one place of $P$ every rational stabilizer of an adelic
coset is finite and injects into a pro-$p$ group there. Its image in
the cyclic quotient is trivial. Thus permutation bases make the compact
modules free over $\Lambda$. The twisted averages over an increasing
compact open exhaustion of the unipotent groups at $P$ split over
$\mathcal O$, commute with the cyclic action and compute coinvariants
by filtered colimit. They give both flatness and exactness of passage
to coinvariants (the splittings are $\Lambda$-linear).

The map $M_{N,\chi}\to C$ factors through a finite free
$\Lambda$-module since its source is finitely presented and the
target flat. To see this directly, express the images of a finite
list of generators as a solution of a finite matrix of relations.
Flatness expresses that solution as a finite linear combination,
with coefficients in $C$, of solutions over $\Lambda$. Use those
solutions as the coordinates of the factorization. Close the cycle
with the constructed map $C\to M_{N,\chi}$ and take the matrix
trace starting at the free module. At each characteristic-zero
character the identity $\tr(ab)=\tr(ba)$ for rectangular matrices
gives the trace on $M_{N,\chi}$. This gives the assertion for one choice
of spherical levels. Sum over the $r_0$ translates. No division by the
order of the cyclic group has occurred.
\end{proof}

\subsubsection{Open coefficients on the split group}

We next prove an integral assertion on all cohomological degrees.
Only split groups are used in this construction. The letter $W$ in
this calculation denotes the retained coefficient, not the Weyl group.

\begin{lemma}[Integral trace of a retained operator]\label{iis:perfecttrace}
Let $\mathcal O$ be a discrete valuation ring with fraction field of
characteristic zero, and $\Theta$ a finite abelian group. Let $\mathcal
C$ be an object of the derived category of $\mathcal O[\Theta]$-modules
of finite Tor amplitude, with cohomology in degrees $[a,b]$, and let
$\phi$ and $\phi'$ be endomorphisms of $\mathcal C$ in the derived
category such that every $H^j(\phi)$ has finitely generated image. Then
the alternating traces of the finite-rank operators induced by
$\phi'\phi^{b-a+1}$ at all the characters of $\Theta$ in characteristic
zero are the specializations of a single element of $\mathcal
O[\Theta]$.
\end{lemma}

\begin{proof}
Put $R_\Theta=\mathcal O[\Theta]$, a commutative noetherian ring. The idea is
that a power of $\phi$ factors through a bounded complex of finite free
$R_\Theta$-modules, on which traces are defined in $R_\Theta$ itself.

\emph{Step 1, a factorization through finitely generated cohomology.} We
show by induction on $n=b-a+1$ that $\phi^n$ factors through an object
with bounded, finitely generated cohomology. For $n=1$ use the image of
$\phi$ on the single cohomology module. For the induction step put
$I=\operatorname{im}H^b(\phi)$, and let $\mathcal F$ be the fiber of the
composite
\[
  \mathcal C\longrightarrow H^b(\mathcal C)[-b]
                     \longrightarrow I[-b].
\]
The composite $\mathcal F\to\mathcal C\xrightarrow{\phi}\mathcal C$
lifts to $\tau_{\le b-1}\mathcal C$, since its composite to
$H^b(\mathcal C)[-b]$ is zero. By functoriality of truncation and the
induction hypothesis, applied to the endomorphism of
$\tau_{\le b-1}\mathcal C$ induced by $\phi$, the composite
\[
            \mathcal F\longrightarrow\mathcal C
                        \xrightarrow{\phi^n}\mathcal C
\]
factors through an object $\mathcal B$ with bounded, finitely generated
cohomology. Let $\mathcal F'$ be the fiber of the resulting morphism
$\mathcal F\to\mathcal B$. Then $\phi^n$ vanishes after precomposition
with $\mathcal F'\to\mathcal C$, so it factors through the cone of this
morphism. By the octahedral axiom for $\mathcal F'\to\mathcal F\to\mathcal
C$, this cone is an extension of $I[-b]$ by $\mathcal B$; it has bounded,
finitely generated cohomology, since $R_\Theta$ is noetherian.

\emph{Step 2, a perfect factorization.} Write $\mathcal D$ for this cone.
The morphism $\mathcal D\to\mathcal C$ factors through a bounded complex of
finite free modules. Indeed, take a bounded-above resolution of
$\mathcal D$ by finite free modules and a bounded-above free resolution
of $\mathcal C$, truncated below its Tor bound; the bottom term of the
latter is flat, by dimension shifting. Represent the morphism by a chain
map. In the bottom degree of the target it factors through the cokernel
of the preceding differential in the source, which is finitely
presented, and a map from a finitely presented module to a flat module
factors through a finite free module: the images of finitely many
generators satisfy a finite matrix of relations, so by flatness the
tuple of images is a finite linear combination, with coefficients in the
flat module, of solutions over $R_\Theta$, and these solutions give the
factorization. Use this finite free module in the bottom degree. In each
successive degree take a finite free coordinate summand of the target
containing both the image of the source and the image under the
differential of the module chosen in the preceding degree. This
constructs the required complex, and the original chain map factors
through it.

\emph{Step 3, the trace.} Write $\phi^n=\nu\mu$ with
$\mu:\mathcal C\to\mathcal Q$ and $\nu:\mathcal Q\to\mathcal C$ for the
resulting factorization through a bounded complex $\mathcal Q$ of finite
free modules. The alternating matrix trace of $\mu\phi'\nu$ on
$\mathcal Q$ is an element of $R_\Theta$, and at each character in
characteristic zero it specializes to the alternating trace on
cohomology. Since the intermediate spaces are finite dimensional, the
rectangular trace identity turns this into the trace of
$\phi'\nu\mu=\phi'\phi^n$ on the cohomology of $\mathcal C$ at that
character. This proves the assertion, also when the residue
characteristic divides $|\Theta|$.
\end{proof}

\begin{proposition}\label{iis:openintegral}
Let $J$ be split, and use the levels of
Proposition~\ref{iis:scalartrace}. Let $f$ be an integral invariant
function of tuples as in Proposition~\ref{iis:scalartrace}. For each
fixed coefficient $W$ and integral covariant $u$ there is an element
of $\Lambda$ whose values at
the augmentation and at the characters $\theta$ of high order of
Lemma~\ref{iis:simultaneous} are
\begin{equation}\label{iis:Xopen}
     r_0\sum_i\frac{\omega(i)f(i)}{|S_i|}
        \sum_{s\in C_i}\tr_W(u_i s)X_i(P_{\rm fl},\theta;s),
\end{equation}
where $X_i(P_{\rm fl},\theta;s)$ is the Euler trace of $s$ on the generic
measurement at $i$ (with generic coinvariants at $P$), before
$S_i$-invariants, with the flags at $P_{\rm fl}$ and $L_n$ described above.
Here $\omega$ is a fixed nonzero integer times a positive power of
\eqref{iis:det}, the exponent and the integer independent of $n$. The
same $\omega$ can be used on closing $W$. At the trivial character the
flag places in this formula are those of $P_{\rm fl}\cup L_n$.
\end{proposition}
\begin{proof}

\emph{(a) The places.} We work over the inducing field, with its own
constants, and write $J$ for the split adjoint dual group. As before,
$P$ denotes the nonempty set of old unrestricted places, disjoint from
the flag places $P_{\rm fl}$ and from the new places $L_n$. The full set of places with nonspherical tests is the union of
these three sets, and in (k) the translating places are chosen away
from this full set. If a further place in $P$ is needed, choose a good
place at which the semisimple value of the
selected old point has connected centralizer. This can be arranged by a
finite splitting condition requiring the value to be sufficiently near
one in a faithful representation: in a maximal torus the components
away from one of the fixed groups of the finitely many Weyl elements can
then all be excluded, so that a Weyl element fixing the point
centralizes a connected torus containing it and is generated by roots
trivial on the point. At this bounded unramified place the spherical and
generic lines lie in the same irreducible representation, with the same
even normalization, so the enlargement leaves the selected coefficient
unchanged.

\emph{(b) Coefficients and levels.} We use two stationary
coefficients (\S\ref{iis:tests}): the representation $W$ and its
closure, the trivial representation $\one$. All other representations occur only in the
maps of~(d). Enlarge the coefficient discrete valuation ring $\mathcal O$ and
clear once the denominators of the fixed covariant diagram: write the
functions on the tuple as coefficients of finite tensor words in the
representations and their duals, lift the equivariant map in
characteristic zero by reductivity, and clear denominators on the
resulting finite free lattices. This also clears the diagram obtained by
closing $W$. Let $\Theta$ be the product of the $\ell$-primary quotients
of the residual tori at the places of $P_{\rm fl}\cup L_n$, and $R_\Theta=\mathcal
O[\Theta]$. At these places we take the kernel of the map from the
Iwahori subgroup to this quotient; over principal level one this uses
averaging by a subgroup of order prime to $\ell$, since the radical has
$p$-power order. At the places of $P$ we take principal level of
positive depth, and a common principal refinement at the exceptional
places outside $P$.

\emph{(c) A common Tor interval.} At a finite cut on the geometric
generic diagonal, push the coefficient down to the Iwahori base of the
finite \'etale $\Theta$-torsor. This tensors the stationary Satake
complex with a locally free $R_\Theta$-local system of rank one, with the
convention for the deck action chosen to give the prescribed character.
The stabilizers of the base have order prime to $\ell$: an automorphism
of finite order prime to $p$ that is trivial at the old level is trivial
on the formal disc, by the successive additive congruence quotients,
hence on the integral curve and on every modification. For this
Deligne--Mumford cut of finite type, passage to the coarse space is
therefore exact on the torsion coefficients in question. The dimension
of the cut is bounded by the fixed local Schubert supports, through the
smooth local model with its relative dimension subtracted, and the
Satake complex has uniformly bounded amplitude, also after derived
reduction over $\mathcal O$. To check the bound relative to $R_\Theta$, tensor
the compact complex derivedly with the residue field of the local ring
$R_\Theta$. By the projection formula the rank-one factor becomes constant, and
we obtain the compact complex of the reduced coefficient on the base.
One may use successively longer finite free truncations of a resolution
of the residue field, since the compact cohomological dimension of the
base is at most twice its dimension and the local system is flat over
$R_\Theta$. This gives a common interval $[a,b]$ for the two coefficients,
independent of the cuts, the levels and the fresh orders. Each cut has
finite cohomology, so its minimal free resolution over $R_\Theta$ lies in this
interval, and filtered homotopy colimits and direct summands keep the
Tor bound. No averaging by $\Theta$ has occurred.

\emph{(d) The morphisms.} The morphisms on the colimits over the cuts are
obtained from \cite[Propositions 8.1.2 and 8.2.6,
Constructions 8.3.1 and 8.3.3, Lemmas 8.3.2 and 8.3.5]{iisXueInt}.
For each of the
finitely many Weil elements acting on
the legs choose a lift to the partial Frobenius Weil group, and compose
specialization to the generic product, the geometric stalk maps and
partial Frobenius, and the inverse of specialization. Specialization is
invertible in $D(R_\Theta)$, since it is an isomorphism on integral
cohomology, and the partial Frobenius maps are invertible there by the
identity for the total Frobenius. These geometric maps carry the deck
coefficient along, because the level is disjoint from the legs. Create
the auxiliary coefficients with their duals, move the indicated factors,
and use the contraction of coefficients with $W$ at both ends; closing
the two remaining indices gives the other morphism, on $\one$. The
auxiliary representations occur only in maps. For a change at an old
place, the squares of modifications and level refinements are
Cartesian, by transport of the level away from the legs; the coefficient
maps pull back from the modification data, and Frobenius transports the
level by the closing identification. Base change and the naturality of
the finite \'etale trace and of specialization therefore give commuting
squares in $D(R_\Theta)$ between these chosen morphisms and pullback, translation
and trace, and the cuts in these squares can be enlarged. The
independence of the lifts and the excursion relations are needed only
on cohomology.

\emph{(e) The determinant.} Put $d=\dim J$ and use
$\delta=D$ in \eqref{iis:det}. Antisymmetrization on $d$ tensor factors
followed by exterior projection gives $d!\,\delta$. For each proper
standard Levi subgroup split off a central fixed vector rationally;
after this splitting every term of the alternating input has a fixed
tensor factor, since the complement has rank $d-1$. Clear a common multiple $c_0$ of the denominators in these
factorizations of the \emph{input maps} on the original lattices; the
resulting equality holds integrally, by torsion-freeness of their
targets. In a constant term along a Levi subgroup, also on each central
weight slice, the difference of a Weil element and the identity on the
fixed tensor factor vanishes by forgetting the trivial leg. Thus
\cite[Proposition 8.4.2 and Theorem 3.2.1]{iisXueInt} give a scalar
morphism $\phi$ with value
$c_0\,d!\,\delta$ whose integral cohomological image is finite at each
full level and in every degree, also with the spectators and torsion.
This passes to the summands prime to $\ell$ above.

\emph{(f) The Whittaker telescope.} Let $\mathcal M$ be the smooth
tower over the levels at $P$ in one such degree. Its image $\phi\mathcal M$ is admissible, by
pro-$p$ averaging of preimages. At a fixed generating depth take the
vertex projections of Lemma~\ref{iis:finiteold} and let
$\mathcal M_0$ be the sum of their images, using products over the
old places. The support projections $u_\Sigma$ of
\cite[Theorem 2.12]{piMS2} for
finite convex subcomplexes $\Sigma$ are integral and are the identity on
the corresponding finite sums. Let $e_r$ be the twisted averages for an
increasing exhaustion of the old unipotent group $N$ by compact open
pro-$p$ subgroups $N_r$; choose exhausting finite convex sets
$\Sigma_r$ with $N_r\Sigma_r\subset\Sigma_{r+1}$, and cofinal decreasing
old levels $H_r$ such that $e_ru_{\Sigma_r}$ is bi-$H_r$-invariant. We
use the inclusion followed by this operator as the transition to level
$H_r$; on its image the next transition is $e_{r+1}$. Each vector
of $\mathcal M_0$ is eventually fixed by the support projections, and
each finite sum of twisted relations eventually dies under the averages,
so the cohomology of the telescope is $(\mathcal M_0)_{N,\chi}$, the
coinvariants under $N$ with its generic character $\chi$. The cone of
the difference between the identity and the shift on the direct sum
realizes the telescope and preserves the Tor bound, and the commuting
squares of (d) give endomorphisms of this cone with the indicated
actions on its cohomology, by the axiom on morphisms of triangles.

\emph{(g) Finite image.} Before the twisted quotient the image is
$(\phi\mathcal M)_0$, which is generated by a finite module of
invariants at principal level, by admissibility and the finiteness of
the vertex orbits. Its twisted quotient is finite over $\mathcal O$.
This follows from Lemma~\ref{iis:finiteold}, including with
torsion. Indeed $\phi$ commutes with the vertex averages so its
image on the sum is the sum of their images on $\phi\mathcal M$.
Exactness of the twisted quotient proves the finite-image hypothesis
of Lemma~\ref{iis:perfecttrace} on the telescope.

\emph{(h) The fiber before invariants.} Work in one degree over the
fraction field. Write $H(L)$ for the cuspidal cohomology with
stationary coefficient $L$, and form the sum
$\bigoplus_L H(L)\otimes L^\vee$ over the irreducible $J$-modules $L$.
Tensoring with $W$ and taking $J$-invariants recovers $H(W)$.
The constant-term diagrams apply also before contraction of a
created pair. Every output slice is obtained from the restricted
input slices with the same shifts, hence is zero on this sum.
Consequently the word matrices act here with the multiplication
relations of \S\ref{iia:exc}, and their scalar invariants act by
excursion operators with the original coefficient retained.

Take a finite-dimensional $J$-stable starting space in one generalized
eigenspace, stable under the excursion operators. These spaces exhaust
it since each finite set lies in finitely many summands
$H(L)\otimes L^\vee$, each finite by cusp finiteness. Modulo the
annihilator of the starting space the commutative algebra of functions
of tuples is of finite type. Indeed the entries for all group arguments
in a faithful representation and its dual span a finite space on the
generators. Creation with the two indices left open lands in the fixed
finite enlarged coefficient. Evaluation on the generators is
injective as a linear map on the quotient. These entries generate by
the tensor rules and give continuous matrices on geometric arguments
by \cite[Theorem 6.0.12 and Proposition 6.0.13]{iiaXue}. The invariant
ring is local Artinian by exactness of reductive invariants and the
generalized character. Thus the spectrum has a unique closed orbit,
given by the semisimple tuple of Proposition~\ref{iia:primary} (use
the same matrix argument with the stationary coefficient).

When the determinant is nonzero this tuple is elliptic. The connected
monodromy argument of Lemma~\ref{iib:goodsource} applies also to the
Weil tuple continuous on geometry. On the finite component cover the
ratios of conjugate characters have finite image because their degrees
agree. Its connected image is therefore semisimple, and the degree
operator has bounded powers over the coefficient field. Indeed its
conjugation preserves the compact geometric image. The latter is
Zariski dense in the connected group up to components, since the
quotient by its closure is abelian. Finitely many geometric elements
span the matrix algebra of the geometric image. Conjugation by all
degree powers and their inverses is bounded on this span. The kernel
of this algebraic conjugation on the connected image is finite, so
the inverse image is bounded by finiteness of the map onto its closed
image. Hence the tuple is continuous on the profinite group and pure
as before.

A tangent vector gives a cocycle continuous on geometry by the same
finite matrix span. Its geometric class vanishes by weights and its
degree part by infinitesimal ellipticity, as in the transverse
calculation of \S\ref{iis:graphtrace}. Thus the embedding dimension
at the orbit equals the orbit dimension. The local ring is regular of
that dimension and maps onto the orbit ring of the same dimension,
hence is that ring. The support of the orbit ideal cannot be nonempty,
since it is invariant and misses the only closed orbit. This proves
scheme equality. The same evaluation ideal therefore annihilates the
entire generalized summand. Descent along the orbit recovers the
literal fiber tensored with $W$, followed by $S_i$-invariants, with
$u_i$ acting on $W$. This assertion includes the zero fiber. The
unrestricted cohomology at this point is already cuspidal, since the
determinant becomes a unit and has cuspidal image.

\emph{(i) The old places of $P$.} At the old places of $P$ we apply the
matrix comparison of Proposition~\ref{iim:insert}, with the frame
retained. In the notation of \S\ref{iia:pair}, the open orbit of
the logarithm gives
$[\mathfrak k_v',N_v]=V_v$ on the local norm space, by the adjoint
strings in the bounded centralizer; the positive entry annihilates this
image, by the bracket relation, and is therefore zero. Consequently the
spaces of fixed vectors in every degree factor through the joint
matrices of the finitely many bounded heads at this point, by
\eqref{pi:local-product-4}. All of them are detected at one sufficiently
small level, and admissibility there bounds their multiplicities, since
each isotypic space of the finite stabilizer is detected by a finite
representation. Thus one generating depth suffices for the finitely many
required elliptic points, degrees and characters of this configuration.
Support projection and the twisted quotient are exact, by the finite
convex projections and compact averaging, so the trace uses the whole
old generic coefficient, with its stabilizer action. At the earlier
flags we retain the full Iwahori spaces, and at the regular places we
take the specified ordered space; no assertion of connected centralizers
at the earlier flags is used.

\emph{(j) The integral trace.} We apply Lemma~\ref{iis:perfecttrace}
with $\phi^{b-a+1}$ acting first and all the remaining operations in
$\phi'$. In $\phi'$ include the scalar excursion operator for $f$,
with the stationary coefficient retained, and the same scalar
excursion operator on closing $W$. By the paragraph following (13.2)
in \cite[\S13]{VL}, the integral invariant function $f$ has the form
$(g_1,\ldots,g_m)\mapsto\langle\xi,(1,g_1,\ldots,g_m)\cdot x\rangle$
with a representation and vectors $x,\xi$ defined over $\mathcal O$.
Hence this operator is obtained integrally by the constructions
of~(d). By~(h) it acts on the fiber at $i$ by the scalar $f(i)$, so it
multiplies the contribution of $i$ to the trace by $f(i)$. For linear
combinations of a fixed finite set of tensors one common clearing of
denominators suffices, independently of the Weil arguments and
of~$n$. On cohomology the scalar $\phi$ commutes with them, so the trace
can be taken on its finite image, and on a generalized block the
filtration by the powers of the radical of the scalar gives the
multiplier $\omega(i)=(c_0\,d!\,\delta(i))^{b-a+1}$ on both
coefficients. To select the residual adjoint representation we use all
the adjoint characteristic coefficients at finitely many good
places distinguishing the residual semisimplifications on this finite
image; they are integral, by triangular Satake inversion or by the
exterior powers. Take an integral polynomial in them with residue one on
the desired list and zero on the others, over the common finite residue
field. Its $\ell^j$-th powers, inserted in $\phi'$, tend on the graded
pieces to this selection, and since the image of $R_\Theta$ under the finitely
many evaluations is closed, by compactness, the selected tuple is
integral.

\emph{(k) The translates.} Take the quotient of the level deck
group trivial on $P_{\rm fl}$ and specified at $L_n$. Project at the translating
places to the translated hyperspecial levels in
\S\ref{iis:decorations} and sum. These projections can be inserted
in $\phi'$ after a fixed clearing by the index bound there. The
commutator pairing then gives $r_0\mathbf1_{C_i}(s)$, with the
denominator $|S_i|$ from the one invariant space. Taking the trace
on $W$ gives \eqref{iis:Xopen}, absorbing the fixed clearing into
$\omega$. All Tor intervals can be enlarged to the same interval for
the two stationary coefficients. This proves the proposition.
\end{proof}
\space

\subsection{Endoscopic transfer at a fixed lift}\label{iis:transfer}

This subsection sets up the untwisted endoscopic transfer on strongly
regular elements that is used at trivial Arthur homomorphism in
\S\S\ref{iib:scalarind}--\ref{iis:boundedsection} and in the cyclic
comparison of \S\ref{iis:cyclic}. The endoscopic data are indexed by
elements of the dual torus whose adjoint image has a lift to the
simply connected cover fixed by the Galois action
(Lemma~\ref{iis:paircount}). We then construct the $L$-embeddings
(\S\ref{iis:weilcoordinate}), normalize the transfer factors and prove
the spherical identity at the unramified places
(Lemma~\ref{iis:sphfactor}), and show how an average over translated
test functions detects the obstruction to a fixed lift
(\S\ref{iis:detect}).

Let $G$ be a quasi-split group and $J=\widehat G$ its dual group, with
$\Delta$ acting by pinned automorphisms. Let $q_*\colon J_*\to J_{\rm
der}$ be the simply connected cover of the derived group, and put
\[
  Z=(Z(J)^\Delta)^\circ,\qquad c_G=|Z(J)^\Delta/Z|,\qquad Z_*=Z(J_*).
\]
Let $T_J\subset J$ be the maximal torus of the pinning, $W$ its Weyl
group and $T_{J_*}\subset J_*$ the maximal torus above it. A \emph{regular
invariant} of $G$ is a regular semisimple stable conjugacy class. It
is \emph{free} if the stabilizer in the Weyl group of a point of its
torus over $\bar F$ is trivial, that is, if it is strongly regular.
The centralizer of a free invariant is a torus, even when the derived
group of $G$ is not simply connected. We work on the open set of free
invariants and use every rational conjugacy class in each of them.
When a list of parameters is pulled back along an $L$-embedding, the
whole preimage is taken before central characters or orderings are
forgotten.

\subsubsection{Endoscopic pairs with a fixed lift}

An \emph{ordered torus} of $G$ is a maximal torus $T$ over $F$
together with an ordering of its roots over $\bar F$, which identifies
$\widehat T$ with $T_J$. The Galois action transported to $T_J$ is
$g_\gamma=w_\gamma\delta_\gamma$, with $w_\gamma\in W$ and
$\delta_\gamma$ the pinned action; we call $g$ the \emph{descent} of
$T$. If $T$ is elliptic, then $(\widehat T^{\Gamma})^\circ=Z$, and the
component group of $\widehat T^{\Gamma}$ is $\widehat T^{\Gamma}/Z$.

For $s\in\widehat T^{\Gamma}$ lift its image in the adjoint group to
$a\in T_{J_*}$. The obstruction to choosing this lift fixed by the descent
is the class
\[
             \partial s=\big[\gamma\mapsto a^{-1}g_\gamma(a)\big]
                          \in H^1(F,Z_*),
\]
and we say that $s$ \emph{has a fixed lift} if $\partial s=0$. The
same definition applies to an element of the centralizer of a
Langlands parameter, with the action of the parameter on $J_*$. If the
reciprocity convention for tori is inverted, $s$ is replaced by
$s^{-1}$ here and below. The class $\partial s$ depends only on $sZ$,
because $Z$ has trivial adjoint image. If $\partial s=0$ there are
exactly $|Z_*^\Delta|$ fixed lifts, since $W$ acts trivially on $Z_*$.
We count pairs $(sZ,a)$ consisting of a class and a fixed lift, and
divide by $|Z_*^\Delta|$ only at the end. For the enumeration in
Lemma~\ref{iis:paircount}(i) we use pairs on elliptic tori, or pairs
for elliptic Langlands parameters as in Lemma~\ref{iis:paircount}(iii).
In either case the group of classes modulo $Z$ is finite, so if
$(sZ)^m=1$, then choosing $z\in Z$ with $z^m=s^m$ gives the element
$sz^{-1}$ of finite order in $sZ$; we always represent $sZ$ by such an
element. For arbitrary tori we still use the obstruction $\partial s$,
without a condition of ellipticity.

\begin{lemma}\label{iis:paircount}
\begin{enumerate}[(i)]
\item Up to the action of $W$, the pairs $(sZ,a)$ with a fixed lift,
with $s\in\widehat T^{\Gamma}$ for an elliptic ordered torus $T$ or
$s\in Z_J(i)$ for an elliptic Langlands parameter $i$, are
represented by the elements $a$ of the closed product alcove of
$T_{J_*}$ fixed by $\Delta$, together with $s=q_*(a)z$,
$z\in Z(J)^\Delta/Z$, subject to
\[
        D=Z_J(s)^\circ,\qquad (Z(D)^\Delta)^\circ=Z .
\]
Here $\Delta$ acts on $Z(D)$ by the restriction of the pinned action.
The stabilizer of such a pair in $W$ is the Weyl group $W(D)$, and
there are finitely many such pairs.
\item Fix such a pair $d$ and let $H_d$ be the quasi-split group with
dual group $D$ and the $L$-embedding of \S\ref{iis:weilcoordinate}.
The rational free elliptic torus points of $G$ carrying the pair $d$
correspond bijectively to the rational elliptic invariants of $H_d$
in the free open set of $G$. The torus is the same on the two sides.
\item Let $i$ be an elliptic Langlands parameter and put
\[
      \widetilde S_i=Z_J(i)/Z,\qquad \widetilde S_i^+=\ker\big(\partial\colon \widetilde S_i\to
      H^1(F,Z_*)\big),
\]
with $\partial$ formed using the action of $i$ on $J_*$. For every
class function $f$ on $\widetilde S_i$,
\begin{equation}\label{iis:pairweights}
 \frac1{|Z_*^\Delta|}
     \sum_{[(sZ,a)]}\frac{f(sZ)}{|\Stab_{\widetilde S_i}(sZ,a)|}
             =\frac1{|\widetilde S_i|}\sum_{sZ\in \widetilde S_i^+} f(sZ),
\end{equation}
where the sum on the left runs over the $\widetilde S_i$-conjugacy classes of
pairs with $sZ\in \widetilde S_i$ and $a$ a fixed lift. These classes are the
conjugacy classes of \emph{placements} of $i$, that is, of Langlands
parameters $j$ of the groups $H_d$ with $\iota\circ j$ conjugate to
$i$, where $\iota$ is the $L$-embedding~\eqref{iis:corrected}. The
stabilizer in a summand is the centralizer of $j$ in $D$, modulo $Z$.
\item The \emph{central pairs}, those with $s$ central, number
$c_G|Z_*^\Delta|$. For them $D=J$ and $H_d=G$.
\end{enumerate}
\end{lemma}
\begin{proof}
\emph{Representatives and stabilizers.} A compatible system of roots
of unity identifies the torsion subgroup of $T_{J_*}$ with
$(X_*(T_{J_*})\otimes\Q)/X_*(T_{J_*})$. The translation lattice of the
affine Weyl group of $J_*$ is the coroot lattice, so every torsion
point of $T_{J_*}$
is $W$-conjugate to a unique point of the closed product alcove. Let
$a$ be that point. Since $g_\gamma(a)=a$, the point $\delta_\gamma(a)$
is $W$-conjugate to $a$; as $\delta_\gamma$ preserves the alcove,
uniqueness gives $\delta_\gamma(a)=a$. The centralizer of $a$ in
$J_*$ is connected, $J_*$ being simply connected, and its Weyl group
is the stabilizer of $a$ in $W$, generated by the reflections in the
walls through $a$. Its image in $J$ times $Z(J)^\circ$ is $D$, as one
sees by comparing roots. The remaining factor $s/q_*(a)$ is central
and fixed by $\Delta$. An element of $W$ fixing $a$ lies in $W(D)$, so
the stabilizer of the pair is exactly $W(D)$. In this frame every
$w_\gamma$ fixes $a$ and so lies in $W(D)$. Hence the descent agrees
with the pinned action on $Z(D)$, and ellipticity of $T$ gives
$(Z(D)^\Delta)^\circ=Z$. For a pair with $s\in Z_J(i)$, with $i$ an
elliptic Langlands parameter, conjugate so that $a$ lies in the
alcove. Each pinned translate $\delta_\gamma(a)$ is again conjugate
to $a$, since $a$ is fixed by the action of $i$ on $J_*$, and hence
equal to $a$, both points lying in the alcove. The coordinates in $J$
of the image of $i$ then lie in $D$, by the centralizer calculation in
the paragraph on placements below. Thus $(Z(D)^\Delta)^\circ$
centralizes the image of $i$, and ellipticity of $i$ gives the same
equality, the inclusion $Z\subset(Z(D)^\Delta)^\circ$ being clear.

Conversely, an elliptic invariant of $H_d$ in the free open set of $G$
determines by the same description the pair on its torus, viewed as a
torus of $G$. Freeness makes the descended torus unique, the ordering
compatible with the pair is unique modulo $W(D)$, and these
constructions preserve ellipticity. For the existence of rational
representatives use \cite[Theorem 7.4]{piGil1} for the torus type in
each quasi-split group and take the ordered point in the descended
torus. This applies over the global field and over all the local
fields in use, and proves (i) and (ii) apart from finiteness.

\emph{Finiteness.} On one simple factor, with its stabilizer in
$\Delta$, the vanishing affine coordinates of $a$ give the simple
roots of $D$: they are the inward gradients of the walls through $a$.
The positive coordinates of $a$ satisfy the single linear relation
$\sum_jm_jx_j=1$, where the $m_j$ are the coefficients of the highest
root and $m_0=1$, and this relation is $\Delta$-invariant. Hence the
$\Delta$-invariant tangent space of the face of the alcove containing
$a$ has dimension equal to the number of $\Delta$-orbits of positive
coordinates minus one. This is the dimension of the invariant central
directions of $D$ beyond those of $J$, which vanishes by the condition
in (i). So the positive coordinates form a single $\Delta$-orbit, and
the relation fixes their common value. When $J$ has several simple
factors, work over the field of definition of each $\Delta$-orbit of
factors. This proves finiteness. The center of $D$ may be larger than
that of $J$: the condition excludes only additional invariant
directions. The groups $H_d$ whose center contains an anisotropic
torus not coming from $G$ therefore occur, and they must be kept.

\emph{Placements.} Let $s\in Z_J(i)$ have a fixed lift $a$, and
conjugate so that $a$ lies in the alcove. The coordinates in $J$ of
the elements of the image of $i$ then fix $a$. They therefore lie in
the image of the centralizer of $a$ in $J_*$ times $Z(J)$, hence in
$D$, since $Z(J)\subset T_J\subset D$. A connected subgroup centralizing
$s$ centralizes its lift $a$. Two conjugations carrying $(s,a)$ to the
same representative differ by an element of $D$, by the same
centralizer calculation in $J_*$. Conversely the $L$-embedding
\eqref{iis:corrected} constructed below fixes the pair. This
identifies the stabilizer of the pair with the centralizer of the
placement modulo $Z$, and gives the asserted bijection of orbits, even
when $\widetilde S_i$ permutes the fixed lifts. Each $sZ\in \widetilde S_i^+$ has
$|Z_*^\Delta|$ fixed lifts, so \eqref{iis:pairweights} is the
orbit--stabilizer formula. For a central pair $a\in Z_*^\Delta$, and
$sZ$ runs independently over the $c_G$ elements of $Z(J)^\Delta/Z$.
This gives (iv).
\end{proof}

The groups $G$ and $H_d$ have the same maximal split central torus,
with the same cocharacter lattice. Indeed the invariant central Lie
algebras of $J$ and of $D$ agree. Using a common invariant metric on
the rational span of the roots, the annihilators of the roots of $G$
and of $H_d$ in the invariant rational cocharacter space therefore
agree, and intersection with the common lattice gives the same split
subtorus. Hence one central lattice $\Xi$ serves for $G$ and for all
the groups $H_d$: an element central in $G$ remains central in $H_d$,
which has fewer roots.

\subsubsection{The $L$-embeddings}\label{iis:weilcoordinate}

With $a$ in the alcove, we embed the $L$-group of $H_d$ in that of $G$
by
\begin{equation}\label{iis:corrected}
           (x,\gamma)\longmapsto(xu_\gamma,\gamma)\qquad(x\in D),
\end{equation}
where $u$ is a cocycle of finite image with values in $J_*$, projected
to $J$ by $q_*$, such that $u_\gamma\delta_\gamma$ fixes $a$ and
preserves a pinning of $D$. Thus ${}^LH_d$ is formed with the action
$\operatorname{Ad}(u_\gamma)\circ\delta_\gamma$ on $D$, which is the
pinned action for this pinning. We now construct $u$.

First let $J$ be simple over the field of definition of its factor.
If the pinned action is trivial, take $u=1$. Suppose next that the
diagram is simply laced and that the orbits of the pinned action on
the simple roots consist of mutually orthogonal roots. We claim that
every diagram automorphism fixing a root acts trivially on its pinned
root line. For a simple root this is the definition of a pinning. For
a positive nonsimple root $\alpha$ fixed by the diagram element choose
a simple root $\beta$ with $\langle\alpha,\beta^\vee\rangle>0$; this
pairing equals one on the whole orbit of $\beta$ under the element.
The product of the reflections in the roots of this orbit, which are
orthogonal, lowers the height of $\alpha$, keeps it positive and
commutes with the diagram element, also on the pinned representatives
of the reflections. Here positivity holds because the support of
$\alpha$ could be contained in the orthogonal orbit only if $\alpha$
were simple. Induction on the height, using the bracket with the
negative root, proves the claim. Consequently the root vectors of the
simple roots of $D$, the inward gradients at the walls through $a$,
can be chosen equivariantly, and $u=1$ works. The argument covers the
full group of triality automorphisms, applied to every element of each
stabilizer.

The remaining diagram is the reversal of $\mathrm{SL}_n$, $n$ odd,
attached to a separable quadratic extension $E/F$. The involution is
the inverse transpose followed by conjugation by the symmetric
antidiagonal matrix with alternating signs. The reversal fixes only
the affine vertex of the diagram, so for noncentral $a$ the positive
coordinates form an orbit $\{i,n-i\}$ with $1\le i<n/2$, each equal
to $1/2$. Evaluating the
two fundamental coweights shows that $a$ has entries $-1$ in the first
and the last $i$ places and $+1$ in the others. Put $n_+=n-2i$ and
$n_-=2i$, and order the entries with the $+1$ block first. The
centralizer of $a$ in $\mathrm{SL}_n$ is $S(\mathrm{GL}_{n_+}\times
\mathrm{GL}_{n_-})$. To make the form on the even block alternating,
multiply the inverse of its original pairing matrix on the left by the
alternating antidiagonal matrix, and scale the result to a matrix
$B_-$ of determinant one. Then $B=\operatorname{diag}(I_{n_+},B_-)$
converts the action into the pinned one, and
\[
                     B\delta(B)=\operatorname{diag}(I_{n_+},-I_{n_-}).
\]
Indeed the two transpose symmetries have opposite signs on the even
block, and a scalar cancels against its inverse transpose.

Take a character $\xi$ of finite order of $E^\times$, or of the idele
class group of $E$, whose restriction to the base field is the
quadratic character of $E/F$. Such a character exists. Locally, take
on the units a finite quotient separating the kernel of the
restriction, extend the finite character, and choose a root of its
value on a uniformizer. Globally, the image of the idele class group of
$F$ is closed, by compactness in degree zero and finite index on the
degrees; extend first on the compact part through a finite quotient
and then on the degrees. The same argument allows one to modify the
local components at finitely many nonsplit places by prescribed
characters of finite order trivial on the base field. Indeed the
product of the local groups modulo the base scalars injects into the
quotient of the idele class group of $E$ by that of $F$, because an
element of $E^\times$ that lies in $F_v$ at one further place $v$ lies
in $F$, as one sees by expansion in a basis of $E/F$. This quotient is
compact, and at nonsplit places the local quotients are compact as
well. Hence the injection is a homeomorphism onto a closed subgroup,
and a character of finite order of this subgroup extends through a
finite quotient. For $c\in W_F\smallsetminus W_E$,
reciprocity gives $\xi^c=\xi^{-1}$ and $\xi(c^2)=-1$, by the norm and
the transfer respectively. Put
\[
 u_\gamma=\operatorname{diag}\big(\xi(\gamma)^{n_-} I_{n_+},
      \xi(\gamma)^{-n_+}I_{n_-}\big)
             \quad(\gamma\in W_E),\qquad u_c=B .
\]
The determinant of $u_\gamma$ is one. Conjugation by $B\delta$ gives
the required relation between $u_\gamma$ and $u_{c\gamma c^{-1}}$ for
$\gamma\in W_E$, and the square gives $u_{c^2}=B\delta(B)$, because
$n_-$ is even and $n_+$ is odd. These two relations define a cocycle
of finite image.

For permuted factors take elements $r_j$ carrying one chosen factor to
the factor $j$. The coordinate of the cocycle at $\gamma$ on the
factor $\gamma j$ is $r_{\gamma j}(u_{r_{\gamma j}^{-1}\gamma
r_j})$, where $r_{\gamma j}^{-1}\gamma r_j$ lies in the stabilizer of
the chosen factor. The cocycle relation follows from
$r_{\gamma\eta j}^{-1}\gamma\eta r_j=(r_{\gamma\eta j}^{-1}\gamma
r_{\eta j})(r_{\eta j}^{-1}\eta r_j)$. Project the whole cocycle by
$q_*$ and keep the given action on the central torus. A change of the
pinning of $D$ conjugates the construction. For a fixed pinning two
such cocycles differ by a cocycle with values in $Z(D)$, since their
ratio acts trivially on $T_J$ and on every root line of $D$. When the
$L$-embedding is changed in this way, the character attached to this
cocycle enters inversely in the transfer factor and in the parameter
of $H_d$.

\subsubsection{Absolute transfer factors and measures}

Let $y$ and $\gamma$ be matching free regular elements of $H=H_d$ and
$G$, with common ordered torus $T$. Use quotient measures defined by
the same measure on $T$, and normalized orbital integrals
$I=|D_{\rm Weyl}|^{1/2}O$ as in \S\ref{pi:classical-transfer}, where
$D_{\rm Weyl}$ is the Weyl discriminant. Denote by $\Delta^0$ the
transfer factor normalized by the Whittaker datum, with the
discriminant term removed. On free regular charts the stable orbital
integrals on $H$ are prescribed by
\begin{equation}\label{iis:regularfactor}
                SI_y(f_H)=\sum_{\gamma}
                           \Delta^0(y,\gamma) I_\gamma(f_G).
\end{equation}
Dually, normalized character densities on $H$ are transferred to $G$
by summing over the rational orderings of $H$ with the same factors.
We write $\mathcal T$ for this operation on distributions, with
subscripts for the pure change of $G$ and for the pair $d$ or the
element $s$ when needed. There is no division by the order of a group
of outer automorphisms. Indeed the quotients of the free tori by the
Weyl group are \'etale, and a change of variables on a small ordered
ball cancels the Jacobian of its quotient map in the two integrations.
The determinant transverse to the orbit is the product of $1-\alpha$
over the roots, by the root-space calculation in \eqref{iit:jac}. The
assertion follows by disjoint refinement, with one term for each
preimage of a regular invariant. On compact subsets of the free open
set, \eqref{iis:regularfactor} can always be realized by compactly
supported smooth functions: on the chart of one rational class take a
compactly supported density of integral one along the fibers times
the prescribed stable orbital integral in the transverse coordinate,
and zero outside the chosen charts. No extension across a singular
fiber is needed.

We now check the normalization, including its dependence on the
embedding. Use \cite[\S\S6.2--6.3, 7.3]{iibDil} and the convention of
\S\ref{pi:classical-transfer}, with the simultaneous change of
reciprocity of \cite[\S\S4--5]{piKS}. Let $V_G$ be the splitting
cocycle of \cite[\S6.2.1]{iibDil}, formed from the splitting of the
simply connected cover $G_{\rm sc}$ of the derived group of $G$ and
the $a$-data, with values in the torus $T_{\rm sc}$ of $G_{\rm sc}$
above $T$. In a frame $h$ from the pinned torus to $T_{\rm sc}$ it is
$\sigma\mapsto h\,x(\sigma_T)\,n(\omega_T(\sigma))\,\sigma(h)^{-1}$.
It lies on the group side and does not depend on the $L$-embedding.
Let $\xi_T^G$ and $\xi_T^H$ be the admissible embeddings of ${}^LT$
into ${}^LG$ and into ${}^LH$ in the common ordering. With the torus
pairing in geometric reciprocity they are formed with the inverse
$\chi$-data, while $\Delta_{II}$ keeps the original $\chi$-data, as in
\cite[(5.1.1)--(5.1.2)]{piKS}. Put
\[
   t_T(w)=\xi_T^G(1,w)\big(\iota\,\xi_T^H(1,w)\big)^{-1},
\]
where $\iota$ is the $L$-embedding \eqref{iis:corrected}. The two
embeddings $\xi_T^G$ and $\iota\circ\xi_T^H$ agree on $\widehat T$, so
$t_T$ takes values in $\widehat T$ and is a cocycle for the
transported action; it is the inverse of the cocycle of
\cite[\S6.3.4]{iibDil} formed with these data. Only the second
embedding passes through \eqref{iis:corrected}, so the correction
enters $t_T$ inversely: $t_T$ contains $u_\gamma^{-1}$, also on the
kernel of the action on the diagram.
Before the Whittaker multiplier the factor is
\begin{equation}\label{iis:pinphase}
    \Delta_{II}(y,\gamma)\,
        \langle V_G,s_{\rm ad}\rangle^{-1}
        \langle\gamma,t_T\rangle^{-1}.
\end{equation}
For a fixed lift the two Galois modules of the pinned tori in the
Whittaker multiplier are isomorphic. In the first pairing $s$ enters
through its adjoint image, because the splitting cocycle lies on the
torus of the simply connected cover; in the second, the torus point
$\gamma$ itself is paired. The same formula results from the choice of
section in \cite[\S6.3]{iitWal} over one unramified generator. Lift
its correction in the derived group to the simply connected cover, use
the inverse section as the splitting of the endoscopic extension, and
project the comparison of the two torus embeddings to $\widehat T$.
The auxiliary character is then trivial and the comparison is exactly
$t_T$. This uses a lift of one generator only.

For these embeddings transfer commutes with simultaneous translation
by an element $z$ of $Z(G)(F_v)$, viewed in the common torus. Indeed
$t_T$ lifts to a cocycle with values in the torus $T_{J_*}$, with the
transported action. To see this, perform the two torus constructions
first in $J_*$ and in $D_*=Z_{J_*}(a)$, whose image times $Z(J)^\circ$
is $D$, with the compatible pinnings on the root subgroups. The Weyl
representatives lift by the pinned root homomorphisms, and the factors
formed from the $\chi$-data lift by the same coroots. The correction
$u$ was constructed as a cocycle with values in $J_*$ that fixes $a$
and gives the pinned action on $D_*$. Thus the two lifted embeddings
agree on $T_{J_*}$, and their ratio is a cocycle with values in
$T_{J_*}$ projecting to $t_T$. The torus $T_{J_*}$ with this action is
dual to $T/Z(G)$, so by functoriality of the torus pairing the
character of $T(F_v)$ attached to $t_T$ is trivial on $Z(G)(F_v)$. The
splitting term depends only on the embedding of the torus, and the
root terms and the discriminants are unchanged by $z$. This proves the
assertion, also for the relative factor on a pure form. In particular
each translate in the sums over $\Xi$ can be transferred with the same
translating element.

If a frame carries $\gamma$ to another rational representative, the
class of the new representative relative to the old one is the class
in the original torus of the cocycle $\sigma\mapsto
(\text{frame})^{-1}\sigma(\text{frame})$. In the splitting cochain the
transporter back to the pinned torus is composed with the inverse of
the frame, so the cochain changes by the inverse class. The other two
terms do not change. Consequently the ratio of the factors at the two
representatives is the pairing of their relative class with $s$, not
with $s^{-1}$. This calculation can be made on the simply connected
flag variety, which maps isomorphically to the adjoint flag variety,
using its smooth torus torsor of frames. On a pure inner form one uses
the right torsor of identifying frames, with the given twist in its
descent. For rational matching elements of the quasi-split groups,
\begin{equation}\label{iis:prodphase}
                         \prod_v\Delta_v^0(y,\gamma)=1 .
\end{equation}
Indeed, take the globally matching pair itself as reference in
\cite[Definition 5.4 and Proposition 5.7]{iibGlobal}. The auxiliary
rigid classes are trivial on the quasi-split forms, and the
discriminant factors have product one. Equivalently, the splitting
pairing has product one by global duality, the torus ratio by
reciprocity for tori, and the root characters by reciprocity over
their root fields. A common change of the global $L$-embedding
cancels in the same way.

\begin{lemma}\label{iis:sphfactor}
Let $v$ be a place at which $G$, $H$ and the $L$-embedding
\eqref{iis:corrected} are unramified, the pinnings are integral and
the additive character has conductor zero. Then
\eqref{iis:regularfactor} holds on every free regular chart for a
spherical function $f_G$ and its image $f_H$ under the Satake map
dual to \eqref{iis:corrected}.
\end{lemma}
\begin{proof}
We verify the hypothesis of Lemma~\ref{iit:good}, the agreement of the
absolute factors with those over sufficiently close fields of
characteristic zero. The endoscopic datum is unramified, the group and
its hyperspecial subgroup are untwisted, the twisting character is
trivial, and the $L$-embedding is given by the inverse splitting of
the extension described above. These are the hypotheses of the
unramified identity in characteristic zero
\cite[\S\S2.7--2.8]{piLMW}, \cite[\S\S1--2]{iitLW}. Use a common
finite splitting diagram for the torus, its rational embeddings and
the root characters, as in \S\ref{pi:classical-transfer-s1}. For a
symmetric root the $a$-datum $b-\bar b$ can be chosen nonzero by
separability; extend the quadratic character of its unoriented root
field to a character of finite order as in \S\ref{iis:weilcoordinate}.
On an asymmetric orbit take the trivial character. The ordered
embeddings, their frames on the simply connected flag varieties and
these finite data are copied to the close field by the smooth charts
and the Brauer invariant calculation of \S\ref{pi:classical-fields-s4}.
We give the details for an arbitrary torus lattice.

The rational classes in a stable class of the quasi-split group over
the local field $F_v$ form a torsor under
\[
  {\rm im}\big(H^1(F_v,T_{\rm sc})\to H^1(F_v,T)\big),
\]
since $G_{\rm sc}/T_{\rm sc}=G/T$ as homogeneous spaces and
$H^1(F_v,G_{\rm sc})=1$. The pairing of these classes with elements of
the dual torus is obtained from the map on coinvariants by
Tate--Nakayama. This computation uses the whole cocharacter lattice of
the torus, so it is identical over the two fields. Embeddings of a
fixed type are smooth charts of the form $G/T$ over the splitting
field, with the Weyl descent. Lifting a frame to the simply connected
cover is a smooth torus problem, even for an inseparable central
quotient. The transporter pairings are copied by the cup-product
argument of \S\ref{pi:classical-fields-s4}, which uses only integral
lattice cochains and the crossed product for a finite splitting
diagram. Thus distinct classes remain distinct, and the equal counts
of the kernels exhaust the copied stable class.

The pinned Weyl representatives and the finite value of $u$ on the
unramified generator are identical on the two diagrams. The
root-field expressions $(\alpha(\gamma)-1)/a_\alpha$ are nonzero, and
the character values agree by the same cup-product argument for
points. All additional signs from permuting the root spaces are
included in the pinned representatives on both sides. The splitting
cocycle is the same finite product of the coroot values, the
representatives and the frame. The direct torus embedding and the one
through \eqref{iis:corrected}, which define $t_T$, use only the coset
maps on this finite diagram and the copied character values. Thus both pairings of \eqref{iis:pinphase}
are copied, with no restriction on the residue characteristic. Apply
the finite-precision calculation of Lemma~\ref{iit:good} to the regular
invariant and the compactly supported spherical function in question.
\end{proof}

\subsubsection{Detecting the obstruction to a fixed lift}\label{iis:detect}

In the trace formula the elements $s$ of the dual torus appear as the
frequencies of a Fourier expansion over the torus (see
\eqref{iis:torusweight}). We show that an average of the test
functions over translations by points of the adjoint torus retains
exactly the frequencies with a fixed lift. The local ingredient is
that the boundary map of the adjoint torus, followed by the pairing
with $s$, is the evaluation of the obstruction $\partial s$.

Let $R$ be the maximal torus of the pinning of the simply connected
cover $G_{\rm sc}$ of $G_{\rm der}$, let $R\to R_{\rm ad}$ be its map
to the adjoint group and $A$ its kernel. On a maximal torus $T$ of $G$
there is the central map $A\to T$, possibly with a kernel. We claim that
for $s\in\widehat T^{\Gamma_v}$ the composite
\[
 R_{\rm ad}(F_v)\longrightarrow H^1_{\rm fl}(F_v,A)
                  \longrightarrow H^1(F_v,T),
\]
followed by the pairing with $s$, is the evaluation of the class
$\partial s$ on $R_{\rm ad}(F_v)$, with the same choice of inversion
at every place. Here $\partial s\in H^1(F_v,Z_*)$ is viewed as a
character of $R_{\rm ad}(F_v)$ through its image in $H^1(F_v,T_{J_*})$,
where $T_{J_*}$, with the pinned action, is the dual torus of $R_{\rm
ad}$. We give the verification, because the finite group scheme $A$
need not be smooth.

Use the extension of smooth tori
\[
      1\longrightarrow T\longrightarrow(T\times R)/A
              \longrightarrow R_{\rm ad}\longrightarrow1,
\]
with $A$ embedded antidiagonally. Its boundary is the map above, as
one sees with flat lifts. In an ordering extend $A\to T$ to the map
$\phi\colon R\to T$ of the derived group. The splitting coordinates on
the middle torus are $(p\phi(r),r_{\rm ad})$, and in them the dual of
the isogeny from $T\times R$ is $(s,v)\mapsto(s,s_{\rm ad}v_{\rm
ad})$. A lift of $(s,1)$ is therefore $(s,a^{-1})$. A change of
ordering by $w$ changes the first coordinate by the correction
$\phi(r)/w\phi(r)$ after applying $w$. This ratio descends to $R_{\rm
ad}$, and the second dual coordinate becomes $(wa)^{-1}$; this holds
on the simply connected cover, and then on the torus by connectedness.
The pinned action operates on both entries. The dual connecting class
is therefore the image, up to inversion, of $\partial s$ in the
covering torus with the pinned action.

For the pairing, test on a basis cocharacter of the induced torus
$R_{\rm ad}$ over its stabilizer field and take norms. Restriction
and norm are adjoint, so it suffices to check a quotient $\mathbb
G_m$. Lift its generator to a cocharacter $\nu$ of the middle torus
and put $c_\sigma=\sigma\nu-\nu$. The boundary of $x$ is $c_\sigma(x)$.
For $s=\exp(2\pi i h)$ of finite order, the integral cocycle $\sigma
h-h$ cupped with $c$ is the boundary of the rational cochain $\langle
h,c_\sigma\rangle$, and reduction modulo the integers gives
$s(c_\sigma)$. Cupping with $x$ and taking the invariant gives the
asserted evaluation, by local reciprocity. The connected fixed factor
contributes trivially.

For the pinned action, locally and globally, the map
\begin{equation}\label{iis:inj}
          H^1(\Gamma,Z_*)\longrightarrow H^1(\Gamma,T_{J_*})
\end{equation}
is injective. Indeed the character lattice of the adjoint torus has
the simple roots as a permuted basis, so its fixed group is connected,
and the fixed points of the covering torus surject onto it, by
averaging on Lie algebras. The covering torus is induced as well, by
the fundamental weights. Thus it suffices to detect characters of
finite order of the fields of definition of the nodes of the diagram.
On the automorphic side, translation of a spherical function by a
point of $R_{\rm ad}(F_v)$ multiplies the spherical line by the same
evaluation, by \S\ref{pi:rigid-kernels-s4}.

It remains to make the choices uniform in the geometric terms. At a
fixed place a compactly supported locally constant function is
invariant under an open neighborhood of the identity in the adjoint
group. Even on a pure inner form the boundaries of this neighborhood
contain those of an open neighborhood of the identity in $R_{\rm ad}$.
Indeed, in $(G_{{\rm sc},x}\times R)/A$ the projections to the adjoint
group and to the torus quotient have smooth kernels $R$ and $G_{{\rm
sc},x}$; pull the neighborhood back and project it by the second map.
Its image is open, and the two boundary values agree up to sign. All
the required adjoint translations lift, because the first cohomology
of the simply connected cover vanishes locally. At the places where
the functions are spherical use the whole integral adjoint torus. The
same holds for the split translation test of Lemma~\ref{iit:density},
independently of its length. Hence a frequency with a nonzero weighted
orbital sum is trivial on these open subgroups. The corresponding
characters of the node fields have bounded conductor and order
dividing the exponent of $Z_*$. The ray class group, including its
degree part, shows that they form a finite list, also in their
$p$-parts. By \eqref{iis:inj} and Chebotarev, finitely many additional
good places, outside any given finite set, detect all the nonzero
classes in this list; we include also the obstructions of the
finitely many Langlands parameters in the spectral lists. By finite
duality, evaluation at the chosen points of $R_{\rm ad}$ at these
places maps onto the dual of the group generated by these characters.
Hence the average of the test functions over the translates by these
points kills exactly the frequencies with nonzero obstruction, and
weighting the translates by the inverse of a given character retains
exactly the frequencies with that obstruction.
\space

\subsection{Stabilization of the isolated trace}\label{iib:scalarind}

We use two traces isolated at one Hecke eigensystem at trivial Arthur
homomorphism: in this subsection the trace of a test function on
automorphic forms, and in \S\S\ref{iis:cutsection}--\ref{iis:orderedtrace}
the trace on compact cohomology in which one coefficient on a leg is
kept until the trace is taken. In both, the term of an endoscopic
group is at first only a sum of orbital integrals. We stabilize the
first trace here (Proposition~\ref{iis:stableexpansion}), by isolating
the eigensystem with a spherical multiplier, making the geometric side
regular elliptic with one auxiliary Iwahori test, and counting the
rational classes in each stable class with the obstruction of
\S\ref{iis:detect}. The local identities that evaluate the endoscopic
terms are proved after both expansions, in \S\ref{iis:boundedsection}.

Fix a Hecke eigensystem of $G$ at trivial Arthur homomorphism,
unramified outside a finite set $P$ of places, whose Langlands
parameters are elliptic, and let $i$ run over all of its continuous
semisimple Langlands parameters, that is, those with the given
Frobenius classes at the places outside $P$. Fix a central lattice
$\Xi$ and work with $\Xi$-invariant functions. The characters of
$G(\A)$ through the degree map are then trivial on $\Xi$, so the
projections of the parameters to the abelianization have finite
order. Let $x$ be a global pure change of $G$, possibly trivial, with
given local identifications away from $P$. On each side we use the
whole space of automorphic forms, including all locally trivial
rational forms. Denote by $\mathcal A_{G,x}$ the trace of the test
function on the discrete spectrum of $G_x$ at this Hecke eigensystem,
averaged over the translates of
\S\ref{iis:detect}. A spherical level is always translated together
with the test function. Put
\[
  S_i=\widetilde S_i/(Z(J)^\Delta/Z),\qquad C_i=\widetilde S_i^+/(Z(J)^\Delta/Z),
\]
which makes sense because a central element has the lift $1$, so
that $Z(J)^\Delta/Z\subset \widetilde S_i^+$. On an endoscopic group $H_d$ the
\emph{inverse list} consists of \emph{all} Hecke eigensystems of $H_d$
that map to the given one under the $L$-embedding
\eqref{iis:corrected}, with the same central lattice.

\begin{proposition}\label{iis:stableexpansion}
There are stable distributions $\mathcal P_G$ on the free regular
charts of the quasi-split groups at the places of $P$, one for each
group of the diagram below and each inverse list, such that
\begin{equation}\label{iis:closedidentity}
 \mathcal A_{G,x}= c_G\mathcal T_{x,1}\mathcal P_G+
       \frac1{|Z_*^\Delta|}\sum_{d\ {\rm proper}}
                        \mathcal T_{x,d}\mathcal P_{H_d}.
\end{equation}
Here $d$ runs over the noncentral representatives of
Lemma~\ref{iis:paircount}, the distributions $\mathcal P_{H_d}$ are
summed over the inverse lists, and the transfer acts on the variables
at the places of $P$. For $x=0$ the operation $\mathcal T_{x,1}$ is
the identity. The identity \eqref{iis:closedidentity} determines
$\mathcal P_G$ on the quasi-split group by induction on the number of
roots. It is compatible with adding a good place with a spherical
function and with the subdivision of the supports into disjoint
regular boxes.
\end{proposition}

\subsubsection{Isolation and regular support}\label{iis:regularsupport}

We first make the choices for the proof. Iterating
Lemma~\ref{iis:paircount} gives a \emph{diagram} of endoscopic groups:
its nodes are $G$ and, below each node, the groups $H_d$ for the
noncentral pairs $d$ of that node, and its edges are the
$L$-embeddings \eqref{iis:corrected}. The number of roots decreases
strictly along each edge, so the diagram is finite. There are finitely
many Hecke eigensystems on the whole diagram. Indeed the proof of
finiteness in Lemma~\ref{iib:goodsource}(i) works in the presence of a
center, with a faithful representation that includes the central
torus. A Hecke eigensystem in an inverse list at an edge gives a
semisimple Langlands parameter at the node above, because the image of
its parameter is a finite extension of its identity component and the
correction $u$ has finite image. It is therefore a placement of one of
the finitely many parameters above, by Lemma~\ref{iis:paircount}.
Ellipticity and the finiteness of the central characters on $\Xi$
hold at every such placement. In particular a positive-dimensional
anisotropic center does not give a new free degree coordinate. For
every such parameter the identity component of the Zariski closure of
the image is semisimple, by the character argument of
Lemma~\ref{iib:goodsource} and the finiteness on $\Xi$. So the purity,
the bounded local parameters and the exclusion of the residual
spectrum of \S\ref{iib:tworef} apply, after removal of the fixed
central Lie algebra. These are statements about the possible
eigensystems; they do not presuppose that the eigensystems occur.

Choose a good place $u$ that splits completely in a common finite
Galois extension killing the pinned actions, the component groups of
the Zariski closures of the images of all the parameters of the
diagram, and all the corrections \eqref{iis:corrected}; for the
latter use the finite semidirect product of the image of the pinned
action with the finite image of the cocycle. Require moreover that the Frobenius values at $u$ of all
the parameters of the diagram have connected centralizers. To arrange
this, require these values to be sufficiently near one: in faithful
linear representations the compact images preserve lattices, and
trivial reduction modulo a sufficiently high power of the coefficient
prime is a condition on a finite quotient. All these conditions can be
imposed simultaneously, by Chebotarev. In each torus the semisimple
class of such a Frobenius value then has a
lift near one in the product of the simply connected derived cover
and the central torus, by the finite torus quotient and the inverse
function theorem in characteristic zero. All the nontrivial
translates of that lift by the kernel are far from it, even after
Weyl conjugation, so a Weyl element fixing the class fixes the lift.
Connectedness of centralizers in the simply connected cover and the
description of the components of a centralizer by the normalizer of
the torus give the assertion. Take Iwahori level at $u$.

At the places of $P$ take arbitrary compactly supported functions
supported in free regular charts, and transfer them to the endoscopic
groups by \eqref{iis:regularfactor}. We enlarge $P$ at the start to
contain all the ramification of the fixed parameters, the places of
bad reduction and the supports of the generators of $\Xi$. For the
latter use translations of the test functions by central elements in
a fundamental domain, or one test function summed over $\Xi$; transfer
commutes with these central translations, by \S\ref{iis:transfer}.
A further place with spherical test function but ramified
$L$-embedding is
avoided by choosing the global correction first. All the variable
levels, and the translating places of \S\ref{iis:detect}, can now be
fixed in advance. Indeed the conductor bound at $u$ there does not
depend on the length of the Iwahori translation, and every new
spherical function is invariant under the whole integral group.
Finitely many small balls at the places of $P$ and their transfers
need only finitely many levels, and for each translate we take the
conjugate level. These choices are made before the following
multiplier is chosen.

\begin{lemma}\label{iis:separator}
There is an element $\Pi$ of the spherical Hecke algebra of $G$ at
finitely many further good places, outside any given finite set of
places, with the following property at the chosen levels. At every
node of the diagram, $\Pi$, or at the nodes below $G$ its Satake
pullback through the successive $L$-embeddings, acts by one on the
prescribed Hecke eigensystems, and by zero on the other discrete
points and on every proper family in the spectral decomposition.
\end{lemma}
\begin{proof}
Use Proposition~\ref{iia:point} and the Fourier inversion of
Theorem~\ref{thm:ordinary} at the given levels. Modulo twists there
are finitely many discrete data on each rational Levi subgroup. Keep
the full algebraic tori of their twists by unramified characters
trivial on $\Xi$, and also the proper cuspidal supports of the
residual points. The spherical Hecke operators act on these tori by
the characters attached to the induced parameters of
Theorem~\ref{iia:forward}, with the unramified characters restored.
The maps from these tori to the spectrum of the spherical Hecke
algebra of the node are finite. Indeed, at a new completely split
place the characteristic polynomials in a faithful representation and
in its dual make the monomials in the unramified characters and their
inverses integral over the image. Their exponents span the lattice of
effective rational characters over $\Q$. Indeed the weights of the
faithful representation span the character group of the common
maximal torus over $\Q$, hence by restriction that of the torus of
effective twists; the degree of the split place and the finite
isogenies in the choice of coordinates affect only the index. Thus each character and its
inverse have positive powers that are integral over the image, so
they are themselves integral. This proves finiteness already over a
finitely generated subalgebra, and shows that the images are closed.

Suppose the image of such a torus contains the prescribed point. Then
the unramified coordinates are units of the coefficient field, by
these monomials and continuity of the given parameter and of the
untwisted parameters. They lie in a finite extension of the
coefficient field, so their powers extend continuously to the
profinite completion of the degree group. The resulting parameter is
semisimple, as one checks on a subgroup of finite index on which the
unramified twists are central. Compare the traces in the derived Lie
algebra of the node by Chebotarev. A proper inducing Levi subgroup
supplies an invariant vector modulo the center of the node. This
vector stays invariant, since the parameter at the lower node was
included with its own pinned action, and it stays noncentral, by
equality of the invariant central Lie algebras along the inclusions.
This contradicts ellipticity. Hence no proper image contains the
prescribed point. A discrete point in the image lies in the prescribed
inverse list, by the same comparison and the description of the
possible parameters. Choose a polynomial that vanishes on each of the
other closed images and equals one at the point, and multiply them.
The proof uses all places outside a finite set, and therefore works
unchanged when any further finite set of places is removed.
\end{proof}

After multiplication by $\Pi$ the test operator has finite rank and
cuspidal image. Indeed the coefficient functions of the continuous
spectrum vanish before synthesis, and the discrete part is finite at
this level. The integral kernel of the operator on double cosets is
the usual integral kernel summed over $\Xi$, with the masses of
\eqref{iid:mass}, as one sees by evaluation on the indicators of
single double cosets. Its diagonal with these masses is absolutely
summable, by Cauchy--Schwarz for the finitely many operators of rank
one.

To unfold the trace on regular elements, choose a strictly dominant
$\lambda$ in the coroot lattice of the split group at $u$ off the
hyperplanes given by pairing with the determinant characters of the
unipotent radicals of all proper parabolic subgroups on the whole
diagram, in all Weyl orders. We also exclude the roots and the Weyl
translates of the fundamental weights on the diagram. Use the
normalized Iwahori test of Lemma~\ref{iit:density} for $k\lambda$. On
an endoscopic group use the sum of the Iwahori tests over the
translates of its valuation vector that are dominant for that group,
the \emph{dominant shuffles}. In particular the supports at $u$ are
split, regular and free. A rational nonelliptic invariant would have a
rational noncentral split direction in its torus. The sum of the
roots positive on that direction is a rational character of the
torus, and it is one of the determinant characters just excluded. Its
valuation at $u$ is nonzero and linear in $k$. The other valuations
have bounded total absolute degree, by the fixed bounds on the
supports of the test functions and of their inverses in the derived
action; translations by $\Xi$ do not affect this bound. This
contradicts the product formula for large $k$.

For such a fixed $k$ only finitely many translations by $\Xi$ occur,
by the degrees of rational characters. Finitely many rational
invariants meet the supports, by discreteness in affine coordinates.
Over each invariant there is one integral class at the places of good
regular reduction, by Lang's theorem for the integral torus, and
finitely many local classes elsewhere. There are finitely many
rational classes with the same local classes, as shown in
\S\ref{iis:balance}. The absolute orbital integrals are finite, since
the regular orbits are closed and the torus quotient is a chart, and
the volumes of the elliptic tori modulo $\Xi$ are finite. Thus the
diagonal also unfolds absolutely. The argument applies to every fixed
translate and to all the sums on the endoscopic groups.

\subsubsection{Torus fibers and their rational weights}\label{iis:balance}

We now count the rational classes in a free elliptic stable class and
compute their weights in the unfolded trace. For an elliptic torus $T$
of a free rational invariant take a Galois splitting field with group
$\Omega$ and decomposition groups $\Omega_v$, and put
\[
 L=X_*(T)_\Omega,\qquad L_v=X_*(T)_{\Omega_v},
\]
\[
 D_T=\operatorname{coker}\Big(
   \bigoplus_v H_1(\Omega_v,X_*(T))\longrightarrow
   H_1(\Omega,X_*(T))\Big).
\]
There is an exact sequence
\begin{equation}\label{iis:torusloc}
 0\longrightarrow D_T\longrightarrow B(F,T)
 \longrightarrow\bigoplus_v L_v\longrightarrow L\longrightarrow0.
\end{equation}
Indeed, as in \cite[Proposition 3.1 and Lemma 3.4]{iitHKi}, take the
coinvariants of $X_*(T)$ tensored with the augmentation sequence of
divisors, with the \emph{unweighted} sum of coefficients, and apply
Shapiro's lemma in degrees zero and one. The local convention sends
a split uniformizer to one. The kernel $D_T$ is finite; it is the
kernel of the localization map for $T$. More generally the torsion
subgroup of $B(F,T)$ is the image of $H^1(F,T)$. For the nontrivial
inclusion take a torsion class, and pass to a constant extension
containing a representative and a witness of its torsion relation.
The product of the representative over the cycle of Frobenius has a
power equal to one, so over a further constant extension this product
itself is one, which gives a class in $H^1(F,T)$. Conversely a class
in $H^1(F,T)$ splits over a finite extension and is torsion, by
restriction and norm. The local statement identifies the image of
$H^1(F_v,T)$ with $(L_v)_{\rm tors}$. For a family of local torsion
elements the global preimages in \eqref{iis:torusloc}, if there are
any, are torsion, since the kernel is finite.

Choose a rational representative on the quasi-split group, as in
Lemma~\ref{iis:paircount}. For a tuple of rational classes $c_v$ on
the form $G_x$ in its stable class, let $\xi_v(c_v)\in L_v$ be the
class of the identifying frames from this representative to $c_v$.
Its image in the group is $x_v$. If $x_v$ is represented by $b_v$,
with $\tau$ the $q$-th power Frobenius of the constant field, so that
$\tau^{\deg v}$ is the Frobenius automorphism of the completed maximal
unramified extension of $F_v$, and $q_v$ is the transporter from
the representative to $c_v$, then
\[
          \xi_v(c_v)=\kappa_{T,v}\big(q_v^{-1}b_v\tau^{\deg v}(q_v)\big),
\]
where $\kappa_{T,v}$ is the Kottwitz map of $T$ at $v$. A change of
the transporter changes the argument by a coboundary. At unramified
integral positions the representative may be taken integral, so
$\xi_v(c_v)=0$ at almost all places. The free part of $L$ pairs with
the connected torus $Z$, and by ellipticity the dual of the torsion
subgroup of $L$ is $\widehat T^{\Gamma_F}/Z$.

For the trace without insertion the condition for a tuple $(c_v)$ to
come from a global class is $\sum_v\xi_v(c_v)=0$ in $L$, and then
there are $|D_T|$ global classes with these local classes. Indeed the
groupoid of rational representatives on the varying torsors is the
groupoid of $T$-torsors, by taking the transporter from the reference,
with inverse extension of the structure group and transport of the
element. Requiring the local forms $x_v$ selects exactly the whole
rational sum of $G_x$, by twisting back by $x$. Thus the whole kernel
in \eqref{iis:torusloc} must be kept, even when several of these
classes give the same inner form. Every centralizer is the same torus
$T$, so unfolding gives in each case the common volume times the
product of the local orbital integrals. Indicators of discs, or
finite sums of their translates, give the quotient measures with the
convention of \eqref{iid:mass}.

For later use put
\[
   d(T)=\frac{|D_T|\vol(T(F)\backslash T(\A)/\Xi)}
                        {|\widehat T^{\Gamma_F}/Z|}.
\]
After Fourier inversion the contribution of the invariant is
\begin{equation}\label{iis:torusweight}
 d(T)\sum_{sZ\in\widehat T^{\Gamma_F}/Z}
     \prod_v\left(\sum_{c_v}
                \langle\xi_v(c_v),s\rangle I_{c_v}(f_v)\right).
\end{equation}
We call the elements $sZ$ in this sum the \emph{frequencies}. The
normalized orbital integrals may replace the usual ones, because the
product of the absolute values of the discriminant at a rational
invariant is one. The finitely many translations by $\Xi$ are summed
separately. The volume in \eqref{iis:torusweight} is that of the same
torus at all placements, so neither a formula for its Tamagawa number
nor a Hasse principle for a group is needed.

\begin{proof}[Proof of Proposition~\ref{iis:stableexpansion}]
\emph{The endoscopic terms.} Average the translated test functions
before evaluating \eqref{iis:torusweight}. By \S\ref{iis:detect} the
surviving frequencies are exactly those with a fixed lift, and
translation acts trivially on them. So we may restore the
untranslated functions and index the terms by the pairs $(sZ,a)$,
dividing by $|Z_*^\Delta|$. A central frequency has value one, also on
the pure change $G_x$, by reciprocity for the global class. Call the
term of the central frequency $s=1$ on the quasi-split form the
\emph{principal sum}. Its local factors are stable orbital integrals.
At a noncentral frequency we compare with the principal sum on the
endoscopic group. The torus, $d(T)$ and the central lattice are
unchanged, by Lemma~\ref{iis:paircount}. In an ordering, passing from
the factors $\langle\xi_v(c_v),s\rangle$ to the absolute transfer
factors multiplies by the product of the factors at the global
reference, which is one by \eqref{iis:prodphase}. Thus the local
functions on the endoscopic group are those of
\eqref{iis:regularfactor} at the places of $P$, the Satake pullbacks
at the good places, by Lemma~\ref{iis:sphfactor}, and at $u$ the sum
of the translation tests for the chambers of the endoscopic group. For
the last assertion note that at $u$ the torus is split, its splitting
invariant is trivial and the $L$-embedding is trivial; each ordered
valuation is counted once by the dominant shuffles, by
Lemma~\ref{iit:density}. In particular the sum obtained on the
endoscopic group is the single principal sum of that group, before
multiplication by its number of central frequencies. The calculation
on $G_x$ uses the same sum on the endoscopic group. These
identifications hold also on a chart that contains no rational point
of $G_x$, because the transfer there has zero stable orbital
integral.

\emph{Isolation of the principal sums.} We start at the minimal nodes
of the diagram. For a torus, Fourier inversion on the compact adelic
quotient gives its sum of characters, each character once. Reciprocity
for tori identifies the Hecke eigensystems, and $c_H$ equal central
frequencies occur in its expansion. At a larger node apply the same
argument to the averaged trace, with the transferred spherical
multiplier. The sum of the noncentral terms has already been
identified. Subtract it and divide by $c_H$ to obtain the principal
sum of the node. In particular only the prescribed inverse lists
contribute. To see that the result is a sum over inverse lists even
when a list contains several Hecke eigensystems, choose simultaneous
separators for the finitely many distinct eigensystems of the node,
pulled back down the rest of the diagram. Their sum has exactly the
required action at every remaining node. Subtraction, going up the
diagram and starting from the equality of the traces, proves
additivity and independence of the separator. Stability in each
variable at the places of $P$ holds before this subtraction, by the
description of the central frequencies. All these operations are
linear in the test functions, and the union of finitely many lists of
levels and separators suffices for any given relation between boxes.

\emph{The multiplier at $u$.} Let $t_u$ be the Satake parameter of
the given eigensystem at $u$ and $W$ the absolute Weyl group. The
multiplier to be removed at every node is
\begin{equation}\label{iis:weylremove}
                  \Omega_k=\sum_{w\in W}(w\lambda)(t_u)^k .
\end{equation}
Indeed the monodromy at $u$ is zero for every inverse list, by the
comparison of the parameters at the good places. As the centralizer
of $t_u$ is connected, the bounded unramified induced representation
has only the trivial enhancement, with multiplicity one, by
\eqref{pi:chambers-4}. On its Iwahori invariants the trace of the
positive translation is the sum of its torus exponents, with
multiplicities. This follows by passing to the normalized Jacquet
module on the torus units, where the translation acts by the value
of the cocharacter, and by the geometric lemma (see
Lemma~\ref{iis:localregular} for this passage). Summing over the
dominant shuffles gives exactly \eqref{iis:weylremove} also at an
endoscopic node. The translation is used at the chosen Iwahori
subgroup in each chamber, after conjugation to the standard one. All
the values $(w\lambda)(t_u)$ have modulus one, by purity, and along a
sequence of $k$ tending to infinity they tend simultaneously to one,
by recurrence in a compact torus. Thus $\Omega_k\ne0$ for arbitrarily
large $k$, and we cancel it after the subtraction. If the node is a
torus, the place $u$ may be omitted and the direct calculation used.

This proves \eqref{iis:closedidentity}, including the normalization of
the stable distributions on arbitrary boxes. The same proof with
additional spherical functions uses the pullback of each additional
function at all nodes, which gives the asserted compatibility. More
explicitly, on the trace at each node the new spherical function acts
through the Satake parameter of the eigensystem, and all its preimages
have the same eigenvalue after pullback. By induction the same holds
for the principal sum. The argument also allows spherical functions at
such places on the whole group, because the place $u$ alone ensures
the regularity of all global invariants.
\end{proof}
\space

\subsection{One coefficient on a leg, on finite cuts}
\label{iis:cutsection}

We now keep a representation $V$ of the adjoint dual group on a single
leg, and compute the alternating trace of a Hecke operator composed
with a power of Frobenius on the part of compact cohomology at the
given Hecke eigensystem. One leg suffices, even to separate the two
generators of a cyclic subgroup of order three; the weights for this
are chosen in Corollary~\ref{iis:oneleg}. For a nonsplit group we use a
geometric component of the induced representation of the $L$-group and
place the leg at a split point, as in \S\ref{iia:exc}. Every weight of
$V$ lies in the root lattice of $J$, so the leg changes no central
degree and the Satake parity is even.

The moduli stack is not of finite type, so we work on its cuts
(\S\ref{iis:tests}), the open substacks of finite type defined by
bounds on the heights of Lemma~\ref{iia:heightfinite}; a
correspondence maps a cut into a larger cut. A retraction of the compact cohomology of the larger cut
onto that of the smaller (Lemma~\ref{iis:retract}) makes the
Lefschetz--Verdier formula count exactly the fixed points in the
smaller cut. Lemma~\ref{iis:boxlemma} produces cuts with the required
injectivity, Lemma~\ref{iis:compactproject} isolates the eigensystem by
a spherical projector, and \S\ref{iis:cutapply} combines them. The
argument uses no identity for the principal terms in the given rank.

\subsubsection{The retraction}

For an open subset $O$ and a complex $K$ write $K_O$ for the
restriction of $K$ to $O$ followed by extension by zero.

\begin{lemma}\label{iis:retract}
Let $X$ be a separated scheme of finite type, $U\subset X$ open, and
$K$ a constructible complex on $X$. Let $b=(b_1,b_2)\colon B\to U\times
X$ be a correspondence, or a finite list of correspondences, with
$b_1$ proper over $U$ and $b_2$ quasi-finite over $U$; the projections
need not be finite. The first coordinate includes a large power of
Frobenius. Suppose that
\[
 X\setminus U=\bigcup_i D_i,\qquad
 b_1(b_2^{-1}D_i)\subset E_i,\qquad E_i\cap D_i=\varnothing
\]
for closed subsets $D_i,E_i$ of $X$, with the correspondence and these
sets defined over the field of the chosen Frobenius. Let $\mathscr U$
be the lattice of open subsets generated by $\varnothing,U,X$ and the
$X\setminus E_i$, and suppose that the maps
\[
                H_c^j(O,K)\longrightarrow H_c^j(X,K)
                            \qquad(O\in\mathscr U)
\]
are injective in every degree. Then there are linear retractions
$P^j\colon H_c^j(X,K)\to H_c^j(U,K)$, the same for all
correspondences, such that for every cohomological correspondence
$v\colon b_{2!}b_1^*K_U\to K_X$ with this Frobenius
\begin{equation}\label{iis:retracted}
 \sum_j(-1)^j\tr(P^j H_c^j(v))=
       \sum_{y\in\operatorname{Fix}(b),\, b_2(y)\in U}
                                      \tr_{\rm alt}(v_y).
\end{equation}
In a family of finite type the retractions can be transported along a
common lisse open set, and after shrinking that open set the lower
bound on the power of Frobenius is uniform.
\end{lemma}
\begin{proof}
\emph{The simultaneous section.} By the injectivity hypothesis we
regard all the $H_c^j(O,K)$, $O\in\mathscr U$, as subspaces of
$H_c^j(X,K)$. Then intersections and unions of open sets give
intersections and sums of subspaces, by Mayer--Vietoris; for the sums
one uses injectivity in the next degree. For each nonempty
join-irreducible element $A$ of the finite distributive lattice
$\mathscr U$ choose a complement, in the value at $A$, to the sum of
the values at its predecessors. In a linear extension of the order
these complements form a direct sum. Indeed the intersection of a
value with the preceding sum is the sum of its intersections with the
preceding values, each the value at a strict predecessor; and the
complements span, by induction. Thus in each degree the diagram
$O\mapsto H_c^j(O,K)$ is a direct sum of the representable diagrams
$O\mapsto k\,{\bf1}_{A\subset O}$. These are projective in the category
of diagrams. Lifting them to cycles in a complex computing the diagram
of compact cohomology gives a quasi-isomorphism from the diagram of
cohomology, with zero differential. The subdiagram evaluated at
$O\cap U$ keeps the summands with $A\subset U$. Consequently the
restriction to $O\cap D$, where $D=X\setminus U$, has a section $r$ on
the whole derived diagram, by the localization triangle. Put
$P=1-r\operatorname{res}_D$, with its image identified with the
cohomology of $U$. The section $r$ need not commute with Frobenius.

\emph{Keeping track of the support.} Compactify $X$ to $\bar X$ so that
the closures of $D_i$ and $E_i$ are disjoint for every $i$, for
instance by blowing up the sums of the two ideal sheaves successively:
on a chart on which a generator of one ideal generates the sum, the
strict transform of its zero set misses the chart. These operations
are isomorphisms over $X$. Compactify $B$ over the two targets by the
closure of the graph, obtaining $B'$, which agrees with $B$ over $U$
by properness. Put $L_i=\overline{b_2^{-1}D_i}$ and
$V_i=\bar X\setminus\overline E_i$. In $B'\times\bar X$ consider the
proper union
\[
          C=\operatorname{graph}(b'_2)\ \cup\
                     \Big(\big(\bigcup_i L_i\big)\times\bar X\Big),
\]
with first coordinate $b'_1$, including the Frobenius, and second
coordinate the last projection. Its two closed parts have no common
fixed point, by the separation. Extend the coefficient complexes by
zero to $\bar X$, so that $K_U\to K_X\to K_D$ is a triangle. The morphism
$v$ on the graph extends by zero from the open part over $U$, and
closed pushforward gives a morphism $u_0$ on $C$ from $K_U$ to $K_X$.

We construct a correction with prescribed support. For a nonempty set
$I$ of indices put $L_I=\bigcap_{i\in I}L_i$ and $V_I=\bigcap_{i\in I}
V_i$. For a target $Q$ take the alternating complex with terms in
degrees $1-|I|$
\begin{equation}\label{iis:supported}
 R\operatorname{Hom}\left(R\Gamma(L_I,(b'_1)^*K_U),
                           R\Gamma(\bar X,Q_{V_I})\right).
\end{equation}
By properness and adjunction these are the complexes of
correspondences on $L_I\times\bar X$ with the indicated target. The
face maps use closed pushforward of morphisms and extension from open
subsets on the targets. The total complex maps to the complex
$R\operatorname{Hom}(c_{2!}c_1^*K_U,Q)$ of correspondences on $C$. It is
exact in $Q$, and $r$ splits the map from the total complex for $K_X$
to that for $K_D$, through the second entries of \eqref{iis:supported}.

The composite of $u_0$ with $K_X\to K_D$ lifts to this last total
complex by an element carried by the graph. Indeed, restrict first to
the closed set $\bar D$ in the target, using the adjunction unit on
its inverse image. On this inverse image the source is the extension
by zero of its part over $U$, where the inverse image is exactly
$\bigcup_ib_2^{-1}D_i$. Hence the morphism is pushed forward from the
graph on $\bigcup_iL_i$. Resolve the source there by the alternating
resolution attached to the finite closed cover by the $L_i$, which is
exact on stalks by the simplex identity. Applying derived Hom gives
the degrees in \eqref{iis:supported}. On the graph above $L_I$ the
target lies in $V_I$, so the extraordinary inverse image is unchanged
when $K_D$ is replaced by $(K_D)_{V_I}$, compatibly with the faces.
Pushing these morphisms into the products gives both the lift and its
comparison homotopy on the graph.

Apply $r$ to the lift and subtract the result from $u_0$. By the
triangle, this gives an endocorrespondence of $K_U$ on $C$. On
cohomology, followed by the inclusion into the cohomology of $X$, it
induces $PH_c(v)$. Indeed the evaluation of \eqref{iis:supported} on
cohomology uses restriction to $L_I$ and extension from open subsets
on the target, which commute with the section on the diagram.

\emph{Local terms.} Away from the graph the lifted morphism lies in the
image of the restricted total complex for $K_U$. Indeed both the
original morphism and the lift on the graph to $K_D$ restrict to zero
there, and the given homotopy gives a class in the fiber of the map
induced by $K_X\to K_D$. On that image the trace vanishes. For one
summand move the inclusion $(K_U)_{V_I}\to K_U$ across the trace to
the first coordinate. Its pullback there has zero source, since
$b'_1(L_I)\subset\bigcap_{i\in I}\overline E_i$. This cyclicity holds
on mapping complexes, because both evaluations use the same pairing of
the dual of $K_U$ with $(K_U)_{V_I}$. For a chain $I_0\supset
\cdots\supset I_t$ the same comparison uses $V_{I_t}$ on $L_{I_0}$ and
factors through zero, so it gives zero on the total complex. Closed
pushforward respects the trace, by \cite[Proposition 1.2.5]{iiaVar}.

Near the fixed points on the graph the correction is absent, and the
closed complement of $U$ is locally invariant there. Indeed a point
leaving $U$ has its images in one of the separated pairs of closures,
so its closure misses the diagonal. The contraction argument of
\cite[proof of Theorem 2.3.2(b), (c)]{iiaVar} on this graph gives zero
boundary terms, because $K_U$ vanishes there, and the naive stalk
traces at the isolated fixed points in the interior. Quasi-finiteness
is needed only at these points. The proper Lefschetz--Verdier formula
on $C$ now gives \eqref{iis:retracted}.

\emph{Families.} Only the original graph needs a large power of
Frobenius. For a finite list in a family, form the compactifications
and the blow-ups of the ideals at the generic point and spread them
out. The closures commute with taking fibers after shrinking, by
generic flatness and density of the given open sets in the components.
The ramification bound on the boundary uses an exponent killing the
nilradical of the inverse image of the boundary. Choose one on the
geometric generic fiber, descend the reduction and its nilpotence
relation after a finite extension, and shrink so that this reduction
has geometrically reduced fibers and the relation persists. This gives
the same exponent on all geometric fibers there. The lengths of the
quasi-finite fibers in the interior are bounded by a finite
stratification. These are the bounds in the contraction argument. The
other choices concern finite diagrams of vector spaces, which are
transported along a path in a common lisse open set. This proves the
assertion for families.
\end{proof}

\subsubsection{The geometric cuts}\label{iis:boxes}

Use a common level, deep at the places of $P$, also for every
translate in the average of \S\ref{iis:detect}; it suffices to treat
each translate on its own finite diagram. For a global pure change
$G_x$ the compact integral with the given coefficient is described by
\eqref{iim:value}. In detail, take isomorphisms from the chosen global
twisting torsor to every bundle in the chain, with Frobenius acting
through its given descent. The factors from this torsor cancel on each
intermediate isomorphism, so this gives the untwisted chain for the
group $G_x$, with the inverse contracted product. This works on the
punctured frames and on the integral models over a good open set. At
the discs of the fixed level the twist is now trivial, and the levels
are the given compact open subgroups of $G_x(F_v)$. A change of the
rational or integral trivialization transports the two lattices
together. Thus we may do the geometry of the cuts on $G_x$ itself, with
the same Satake coefficient and Weil action. This use of
\S\ref{iim:ordered} requires that the whole form be twisted by one
global object.

Write $a\colon\tau B\dashrightarrow B$ for the single modification,
where $\tau B$ is the pullback of $B$ by the Frobenius of the base
scheme, as in the definition of shtukas, and take the compact
integral with $V$ at a geometric generic point of the good open curve.
The correspondences at the old places, those of the fixed level, are
the usual Hecke correspondences, disjoint from the moving point of
the leg. At a closed split point of degree $n$ choose one geometric
lift and take the $n$-th power of Frobenius, which returns the leg to
its position; it is the total Frobenius of this one-leg diagram. A
Hecke correspondence at the old places maps a cut into a larger cut,
whereas this power of Frobenius preserves the cuts used below, since
their bounds are invariant under the permutation of the indices.

\begin{lemma}\label{iis:boxlemma}
For any finite list of levels, test functions and coefficients there
are two open cuts $U\subset X$ of finite type, at the geometric generic
position, such that
\begin{enumerate}[(i)]
\item the compact cohomology of both cuts injects into the \emph{compact
limit}, the colimit of the compact cohomology of all cuts, and $U$
contains representatives of any given finite-dimensional subspace of
that limit;
\item the old correspondences map $U$ into $X$, and the separation and
all the injections of Lemma~\ref{iis:retract} hold for them.
\end{enumerate}
The finite diagram, including the injections in (ii), specializes on
a common dense open set of positions. The cuts can be taken
arbitrarily large.
\end{lemma}
\begin{proof}
\emph{Mixed equalities and bounds.} Use the splitting curve and the
heights of Lemma~\ref{iia:heightfinite}. In the notation of its proof
put $a_\delta=m\,\mathrm{ht}_{ci}$ for $\delta=(c,i)$, with $m$
clearing denominators. We take an integral splitting at the good
places and the deep level model at the other discs, as in Step~1 of
that proof. In particular the map from the level model to the split
group on the cover is integral, also over the ramified discs. For an
untwisted chain the morphism is an isomorphism on the old discs in this
model. The deck changes of the splitting may still have fixed poles,
and we use their bounds when comparing heights. For the argument at
the geometric generic position below, increase a common integer $r$
until $\tau^r$ fixes all the components, the indexing of the split
bundles and the old discs. The iterated modification $a^{[r]}$ is
then integral there, in families, and at the moving points its
exceptional sets project to the first $r$ Frobenius translates of the
position. The central degrees have bounded differences between the
components, by the same comparisons, and their invariant part is
bounded on representatives modulo $\Xi$. The heights used below vanish
on central translations. In a bounded cut there are finitely many
degree slices on representatives, and bounded Hecke operators use
finitely many shifts between them. The large power of Frobenius costs
no shift of its own.

On a \emph{mixed locus} impose
\[
 a_\delta=b_\delta\quad(\delta\in I),\qquad
 a_\delta\le b_\delta\quad(\delta\notin I),
                    \qquad b_\delta\in\mathbb N .
\]
For each $I$ and $j$ take the sum over all $\mathbf b$ of the
degree-$j$ compact cohomology of these loci. It is a finite module
over the polynomial ring in the following operators. For $\delta\notin
I$ let $t_\delta$ raise the bound $b_\delta$ by one, by extension from
the open subset. For an orbit $\Upsilon$ of the diagram action take
the spherical operator of Step~7 of Lemma~\ref{iia:heightfinite} at a
new split place $o$, with multidegree
\[
           l_{ci}=m\nu_c\langle\omega_i,\lambda_\Upsilon\rangle ,
\]
where $\nu_c$ is the number of geometric points over $o$ on the
component $c$; the bounds come from \eqref{iia:gain}. A terminal
equality forces the initial equality and, in a composite, all the
intermediate equalities in that coordinate. Thus the restrictions of
the source and the extensions from open subsets on the target give
commuting actions on the mixed loci. When all coordinates are
equalities, the calculation of maximal gain in Steps~7--8 of that
proof applies vector by vector. At a sufficiently high target a whole
orbit of large breaks remains large after subtraction of the shift. At
the lower vector the adapted rational flag gives exactly one leading
choice, and at the higher vector the reverse choices have cardinality
$q_o^{\langle2\rho,\lambda_\Upsilon\rangle}$. The maps are of degree
one and finite \'etale on these pieces, and the old level and the
coefficient are transported through the disjoint modification. Thus
the leading map is onto, and generation follows by descent to bounded
total height. On removing one equality, the quotient by its
$t_\delta$ injects into the previous module, by the localization
sequence for the new bound, and this injection is equivariant by the
same calculation with terminal equalities. Noetherianity and lifting
of homogeneous generators prove finiteness by induction on the number
of missing equalities. In particular the kernels of $t_\delta^l$
stabilize for $l\ge N$, with one $N$ for all these modules. There are
only finitely many degrees, since the dimension is bounded by the
fixed bounds of the modifications and the amplitude by the Satake
complex; finite stabilizers do not enlarge the range in
characteristic zero.

\emph{Closed levels near a high bound.} Choose a strictly dominant
vector $\mathbf v$ of height coordinates, invariant under the diagram
action and integral after multiplication. Consider bounds within a
fixed width of $R\mathbf v$ for $R$ large, allowing an additional
$N+2$ on either side. At any coordinate in this band the
simple break is at least a positive multiple of $R$ minus a constant,
by the signs of the Cartan matrix and the upper bounds on the other
coordinates. The same holds at every translate, by the bounded
comparisons on the cover. We claim that, at the geometric generic
position, the locus of a given height in this band is closed in the
box with enlarged bounds.

For the specialization, in a trait extend the generic canonical
highest line by a line bundle and a primitive inclusion into the
representation of the line, after a finite base change. Take its
limit in the projective Quot scheme, and then the kernel of the
quotient, which on the special smooth curve is torsion free of rank
one. The special line saturates to the new canonical line. Indeed its
degree differs from that of the new one by a bounded amount, by
semicontinuity and the width, while the quotient by the new canonical
line has maximal slope smaller by an unbounded amount, by Step~5 of
Lemma~\ref{iia:heightfinite}. Use the same construction at the
translates. The modification $a^{[r]}$ carries the lines rationally, by that
gap calculation, and is integral with integral inverse away from its
exceptional steps. On the surface over the trait the induced map of
the two line bundles is therefore invertible there: at horizontal
points of codimension one by saturation on the generic curve, and at
the vertical generic point by primitivity and integrality of the
ambient isomorphism. Normality extends this to the whole open set.

It follows that the saturation defect on the special curve is
constant between successive exceptional steps of a $\tau^r$-orbit. A
nonzero defect on a finite orbit disjoint from the steps is
impossible: at a point of that orbit the minimum valuation in the
trait of the coordinates of the inclusion is finite, since on the
generic curve it is a subbundle, and it is multiplied by $q^r$ at each
return of the orbit, by the isomorphism of lines and the ambient
integral isomorphism, so it is zero. On an infinite orbit a nonempty
finite string of defects needs two exceptional edges. Their
projections would give a Frobenius relation, by a nonzero multiple of
$r$, between two of the first $r$ translates of the geometric generic
position, which is impossible, also for two lifts of one translate.
Thus the degree does not jump, and constructibility and the trait
criterion prove the claimed closedness.

\emph{The injections.} On a mixed locus in the band, the kernel of
raising the bound $b_\delta$ by one is the image of the connecting map
from the new closed level. Restrict that sequence to
$b_\delta-N<a_\delta\le b_\delta+1$. The individual levels are open
and closed there, so the connecting map vanishes. By localization
every class in the kernel comes from the bound $b_\delta-N$. Its lift
is killed by $t_\delta^{N+1}$, hence already by $t_\delta^N$. This
proves injectivity. Increasing $R$ successively and interpolating by
unit steps within a fixed additional width, the same argument gives
the injection of the boxes into the limit.

In each coordinate take one low interval and then the individual
higher values in the band, with the low interval below the mutually
incomparable higher values. Downward closed unions of the product
cells are open, by the closedness just proved and semicontinuity. In
each degree the dimension on the box equals the sum over its cells.
Indeed one can separate the high values one coordinate at a time by
the mixed injections, which gives short exact localization sequences.
Now take a linear extension of the order beginning with any given
downward closed union. Every localization inequality of dimensions
along this filtration must be an equality, by the equality of the
total dimensions. This gives the injection for that union.

\emph{The cuts and the separation.} Use the map to the split group on
the whole normalization in Step~1 of Lemma~\ref{iia:heightfinite},
before the geometric components are separated. It is defined over
$\F_q$, since the generic splitting is defined over the function field
of this normalization and its extension after dilatation is unique.
Hence conjugation of a bundle by the Frobenius of the base permutes
the height indices: there is a permutation $\sigma$ of the indices
with $a_\delta(\tau B)=a_{\sigma\delta}(B)$, computed with the
conjugate splitting on each component. The comparisons with the deck
transformations need only have bounded poles, as above. The old level
conditions and modifications are taken on the full closed discs, with
all their geometric lifts, so they too are preserved as a diagram.

Take $U$ at $\mathbf b=R\mathbf v$. Since $\mathbf v$ is invariant
under the diagram action, the bounds are constant on each
$\sigma$-orbit, and $U$ is stable under the Frobenius of the base. For
$X$ enlarge all the bounds by a common constant, so as to include
every image under the fixed test functions, using \eqref{iia:gain} in
both directions. Let $M$ be a common bound for the absolute change of
a height under any of these correspondences before the Frobenius
twist, again by \eqref{iia:gain} in both directions. The same estimate
for the bounded modification $a\colon\tau B\dashrightarrow B$ and its
inverse bounds $|a_{\sigma\delta}(B)-a_\delta(B)|$. Summing along the
finitely many indices of an orbit gives a common bound $M'$ for the
difference of any two heights in one orbit, independently of $n$.
Take the fixed width in the preceding arguments large enough for these
constants and for the enlargement defining $X$.

For each $\sigma$-orbit $O$ of indices take the closed subsets
\[
  D_O=\bigcup_{\delta\in O}\{a_\delta>b_\delta\},\qquad
  E_O=\bigcap_{\delta\in O}\{b_\delta-M-M'\le a_\delta\le b_\delta\}
\]
of $X$; the second is closed by the closedness of the individual high
levels. These sets are disjoint, and the sets $D_O$ cover $X\setminus
U$. If the second projection of a point of a correspondence exceeds
the bound at some $\delta\in O$, then its first projection before the
Frobenius twist lies in $U$, which is stable under the Frobenius, and
within $M$ of the bound at $\delta$. It is therefore within $M+M'$ of
the bounds throughout $O$. Twisting by any power of Frobenius preserves
this condition, so $b_1(b_2^{-1}D_O)\subset E_O$. With the low
intervals taken below all these bands, $U$ and the complements of the
sets $E_O$ are downward closed unions of cells, and hence so is every
member of the lattice of Lemma~\ref{iis:retract}. This gives all the
required injections. Enlarge $R$ for the finite subspace, using the
definition of the colimit. These choices prove (i) and (ii).

All the finite diagrams used at the end spread to a common dense open
set of positions, by constructibility, including the closedness of
the levels and the ranks of all the maps; remove also the conjugates
of the exceptional points. The conditions on the orbits descend, since
they are invariant under the permutation of the geometric indices. At
a point split for the pinned action a chosen lift for the coefficient
is defined over the residue field, and $U$, $X$, $D_O$ and $E_O$ are
defined over that field as well. Apply the family assertion of
Lemma~\ref{iis:retract} to the graphs before the Frobenius twist of
the first projection. Its uniform ramification and fiber bounds are
exceeded by $q^n$ for every sufficiently large degree $n$. No
condition of divisibility on $n$ and no injection into the
unrestricted limit at a closed point has been used.
\end{proof}

\subsubsection{Finite projection and evaluation}\label{iis:cutprojector}

\begin{lemma}\label{iis:compactproject}
For each finite list as above, the spherical polynomial of
Lemma~\ref{iis:separator} can be chosen so that it acts on all the
compact limits of the list, with the given old coefficients, as the
projector onto the generalized eigenspace of the given Hecke
eigensystem. Its image in each degree is finite dimensional. On this
image an element $\gamma$ of the Weil group preserving the chosen
geometric component of the induced coefficient acts on the leg, for a
given Langlands parameter $i$, on
\begin{equation}\label{iis:cutvalue}
              \big(\mathscr P_i(P_x)^{Z(J)^\Delta}
                                      \otimes V\big)^{S_i}
\end{equation}
by the matrix $V(i(\gamma))$ on the second factor. Here $P_x$ denotes
the whole test object of the level on $G_x$, and $\mathscr P_i(P_x)$
is its coefficient at $i$, formed as in \S\ref{iim:frame}. For the full
Weil action, including that of the geometric Weil group, use the
direct sum over the components: the same formula with the induced
representation gives the map from each summand to its translate, by
Proposition~\ref{iim:strict}.
\end{lemma}
\begin{proof}
After the change of torsor, the compact limits are exactly those of
\S\ref{iia:exc}, with one leg of fixed position. Use the algebra of
spherical operators at good places attached to representations of
the full pinned group with its components, before the operators that
single out one component. At a new split place $o$, write $Q^\vee$
for the coroot lattice and $W$ for the Weyl group. In Satake
coordinates the algebra contains
$(k[Q^\vee]^W)^\Delta$. Indeed the characters of the representations
with highest weights in $Q^\vee$ span $k[Q^\vee]^W$, and inducing to
the group with components gives their orbit sums under the diagram
group, up to nonzero multiplicities. The spherical Hecke algebra
$k[Q^\vee]^W$ of the coroot lattice is finite over this noetherian
invariant algebra, the diagram group being finite. Thus the sum $Y$
of the indicated cohomology groups is finite over the latter, by
Lemma~\ref{iia:heightfinite}. Use a finite extension of the
coefficient field for these arguments and extend scalars at the end.
Include one copy of the given eigensystem, so that the point is
present even if the cohomology vanishes. The commutative image algebra
$R$ is finite over the subalgebra, being a submodule of its
endomorphisms.

Let $\mathfrak n$ be the maximal ideal of the eigensystem in $R$. We
claim that $\mathfrak nY=\mathfrak n^2Y$. On the quotient modulo the
square, the spaces at the fixed finitely many legs are finite dimensional.
Use the regular sum of \S\ref{iia:entries}, starting with these legs.
The quotient is formed by the same spherical ideal in every
additional leg, and the operations are linear over that ideal by
disjointness. Thus the original legs, with their coefficients, are recovered by taking the
indicated isotypic components, which is exact. The covariance argument
there makes the span of the matrices of all Weil elements in a
faithful representation a finite-dimensional algebra; indeed their
entries on generators are read with one additional dual pair kept. The
action is continuous in a fixed degree, by the ind-smoothness and the
product action in \S\ref{iia:exc}. On closed fibers the trace
identities of the spherical operators at good places hold by
creation, return and contraction with the original leg kept.

In particular the irreducible linear constituents in those fibers are
exactly those of the given linear representation, by
Lemma~\ref{iia:density} and power traces, and they are pure of weight
zero. No further irreducible constituent occurs in the left regular
representation of the span of the matrices, by the idempotent argument
of Step~1 of Proposition~\ref{iia:matrix}: an idempotent lifting a
missing simple block would act by zero on every composition factor at
every closed point, so its entries would be nilpotent in the ring of
entries, which is of finite type, and the idempotent itself would be
zero. Now use Steps~2, 3 and 6 of that proposition. In weight zero
there are only the reductive representation and the commuting
exponential of the degree. The latter lies in the derived Lie algebra,
by the central translations, which have finite order at the given
level modulo $\Xi$. Its value is zero by ellipticity, also over the
nonreduced ring, since the finite linear centralizer equations on that
Lie algebra are injective on every closed fiber and therefore have
local left inverses. The reductive restriction is locally conjugate to
its value at the closed point: its linear constituents are fixed, and
an infinitesimal variation is an algebraic $1$-cocycle, hence a
coboundary by reductivity. Thus the spherical operators at good
places act by their scalar values on this quotient. This proves the
claim without any assertion that the whole cohomology is semisimple.

Now localize at $\mathfrak n$. Nakayama's lemma gives $\mathfrak
nY_{\mathfrak n}=0$, so $R_{\mathfrak n}$ is the residue field, by
faithfulness. Hence an element outside $\mathfrak n$ annihilates a
finite generating set of $\mathfrak n$, and the point is open and
closed in the spectrum of $R$, with a polynomial projector and
finite-dimensional image. On this image use the Artinian algebra of
the remaining spherical operators and take its idempotent for the
whole Hecke eigensystem. Both projectors lift to spherical
polynomials. Multiply their product by the separator $\Pi$ of
Lemma~\ref{iis:separator}, replaced by $1-(1-\Pi)^h$ for large $h$ so
that it preserves the selected generalized eigenspace. These
operations preserve all the required zeros on the other groups.

At each character of the excursion algebra the weight cocharacter is
zero, so the open subspace of the raising operator is the whole
selected space. Taking the frame at $i$ and descending along its orbit
gives \eqref{iis:cutvalue}, by \S\ref{iim:frame}. The fixed center
acts trivially on $V$, so its invariants may be taken first. The
assertion on the Weil action on the leg is
Proposition~\ref{iim:strict}; it also follows directly from the
evaluation of the matrix entries after the restriction to the frame
above. This also proves that the whole measurement of each fixed test
object is finite before the $S_i$-invariants are taken. Indeed all
irreducible representations of $S_i\subset J_{\rm ad}$ occur in the
restrictions of finitely many such $V$, by restriction of regular
functions to the finite subgroup, and their multiplicities are bounded
by the dimensions with these legs kept.
\end{proof}

\subsubsection{Application of the retraction}\label{iis:cutapply}

Use the common projector $e$ just obtained, all the translated levels,
and the test function $h$ at the old places of $P$ and at $u$. Choose
the exponent $k$ of the translation after the finite support of $e$
has been fixed, and take $o\ne u$. In Lemma~\ref{iis:boxlemma} include
all the terms of $he$ and all the images of $e$. We verify two points
in the use of \eqref{iis:retracted}.

First, the correspondence is proper over the small cut on the first
side and quasi-finite over it on the second. Indeed the Hecke
modifications are away from the position of the leg. They are given by
change of level and change of frame, finite \'etale on the diagram of
returning paths before restriction to the source cut. For a finite
double coset use the intersection of the two compact levels. The
transported frame is horizontal, and the two projections forget its
finite refinements. The convention for the morphisms is pullback on the
first side followed by summation on the second. The power of Frobenius
on the first side accounts for the return of the leg, as in
\S\ref{iia:rotation}.

One may work on finite coarse quotients. In detail, add a horizontal
level on a sufficiently large auxiliary divisor away from the fixed
supports and the position, as in Step~3 of \S\ref{iia:rotation}. The
bounded initial vector bundles are represented by the open conditions
on the framed Quot presentation there, and the reductions are
quasi-affine over it, by \cite[Proposition 2.2(b) and Theorem
2.6]{iiaARH}. The bounded modifications in vector coordinates are
finite Grassmannian conditions, with the reduction and the closing
isomorphism imposed on the resulting bundles. Equivalently, bound the
poles in a faithful representation in both directions, use the affine
spaces of sections with those poles, and impose the inverse and
reduction conditions and the Schubert bounds. This gives
quasi-projective charts for the framed scheme over the curve, after
shrinking the curve of positions. The finite rational frame group
admits a scheme quotient, using an ample bundle tensored over its
translates. The same applies to the correspondences, with finite
induced maps before restriction. Push the coefficient forward and take
the invariants of the finite group, which is exact over $k$. All the
conditions defining the cuts are pulled back from the original level.
Hence the injections needed for the lemma are those on the quotient,
and no injection at a new level depending on $R$ is needed. A fixed
orbit on the quotient contributes the trace on the invariant sum of
the stalks at its lifts. Expanding the averaging idempotent counts
each lift with each closing transformation, divided by the order of
the frame group. This is precisely the groupoid weight, the reciprocal
of the order of the automorphism group. For the correspondence itself
the same calculation on its finite fibers gives the normalized Hecke
summations.

Second, for $R$ sufficiently large, independently of the degree $n$ of
the closing, every fixed point lies in the small cut. Write
$\beta\colon\tau^nB\dashrightarrow B$ for the closing Hecke modification. The
horizontal element is
\[
                            t=a^{[n]}\beta^{-1}.
\]
Its invariant is rational and free, since $a$ intertwines its
coefficient transform with itself and at $u$ it has the regular
valuations prescribed in \S\ref{iis:regularsupport}. Its torus is
elliptic. Indeed the determinant of a proper unipotent radical for a
rational split direction would have nonzero valuation at $u$, linear
in $k$. Away from $u$ and the position of the leg, the degree
contribution is bounded independently of $k$ and $n$ by the supports of
$he$ off $u$, and at the position of the leg it is a multiple of $n$.
Thus taking first $k$ and then $n$ sufficiently large excludes this
equality, by the same product formula as in \S\ref{iis:regularsupport}.

If the height were unbounded, a whole diagram orbit of breaks would be
arbitrarily large on every component. By the gap estimate of Step~5 of
Lemma~\ref{iia:heightfinite} the corresponding partial flags are
transported rationally by the deck comparisons and by $a$ and $\beta$
separately. Their bounds do not depend on $n$, since $\tau$ preserves
the degrees of the coefficients and the position of $\beta$ uses only
the fixed test functions. Intersecting the incident canonical flags at
these breaks gives a proper flag on the generic fiber that descends
by the deck identities, is preserved by $t$ and is horizontal for
$a$. Since $t$ is regular, this flag is a choice of positive unipotent
radical on its ordered torus. Horizontality and descent make that
choice rational on the torus of the invariant. The sum of the coroots
of that radical is then a rational noncentral cocharacter,
contradicting ellipticity. This proves the bound. In particular no
uniform bound on the poles of $a^{[n]}$ is needed.

Choose $R$ also for this bound, and then specialize the finite diagram,
outside the resulting finite exceptional set, to any point split for
the pinned action of sufficiently large degree. On a common geometric
path
use one retraction for all the terms of $he$. In the compact limit the
sum has image in the image of $e$, since the test functions and the
Weil action on the leg commute with $e$. This image lies in the small
cut, and both cuts inject at the generic position. Consequently, after
transport, the retraction is the identity on the image of the sum.
The map induced on the quotient of the small cut by the selected
subspace is zero, so its trace is the trace on that subspace. This
reasoning uses the specialization of the finite diagram and the
action in the generic limit, where the comparison is given by
\S\ref{iia:exc}. Lemma~\ref{iis:retract} now computes the alternating
trace on \eqref{iis:cutvalue}, summed over $i$, as the sum over the
fixed groupoid with its groupoid weights. The calculation holds for
all split points of sufficiently large degree outside a fixed finite
set.
\space

\subsection{The trace with one coefficient on a leg}\label{iis:orderedtrace}

We now compute the trace of \S\ref{iis:cutapply} in two ways. On
compact cohomology it is a sum over the Langlands parameters $i$ of
the eigensystem of the traces of $s\,i(\gamma)$ on $V$ against the
coefficient, weighted by the virtual characters at the places of $P$.
On the geometric side the fixed points are torus classes with one
shifted local condition at the leg \eqref{iis:positive}, and the
stabilization of Proposition~\ref{iis:stableexpansion} applies with one
additional spherical polynomial. The result is
Proposition~\ref{iis:openidentity}. For a single parameter with a
separating tame value at a split place, as in
Corollary~\ref{iis:oneleg}, the functions of $s$ obtained in this way
span all the functions on $S_i$.

For a representation $V$ of $J_{\rm ad}$ and an element $\gamma$ of
the Weil group in the kernel of the pinned action, put
\[
            p_i(s)=\tr_V(s\,i(\gamma))\qquad(s\in Z_J(i)).
\]
We allow linear combinations of such functions, including the
constants, and we may require $\gamma$ to lie in the subgroup on which
a prescribed finite extension and the common action on the constants
are trivial; inertia elements of this subgroup are used as well. For a
Hecke eigensystem $j$ in the inverse list on $H_d$, define $p_d(j)$ by
evaluating the same expression at the element $s$ of the pair $d$ and
the Langlands parameter $\iota\circ j$. It depends only on the
Frobenius classes of $j$. Indeed, on the kernel of the pinned action
of $G$ the correction $u_\gamma$ of \eqref{iis:corrected}, projected
to $J$, lies in $D$, since it fixes $a$, and its inner action on $D$
preserves a pinning, hence is trivial; so $u_\gamma\in Z(D)$, and the
pinned action on $D$ is trivial on this subgroup too. Write
$j(\gamma)=(x_\gamma,\gamma)$. Since $s$ and $u_\gamma$ lie in
$Z(D)$, the function
\[
           x\longmapsto\tr_V(s\,x\,u_\gamma)\qquad(x\in D)
\]
is a linear combination of characters of $D$, obtained by decomposing
$V$ under $Z(D)$. On the kernel in question the traces of these
representations of $D$ at $x_\gamma$ are determined by the Frobenius
classes of $j$ at the places split for the pinned action, with the
chosen lifts, by
Lemma~\ref{iia:density}, and the correction at $\gamma$ does not
depend on $j$. This proves the assertion, also on any further
prescribed subgroup.
Since $Z(J)$ acts trivially on $V$, at a central pair $p_d(j)$ equals
$p_i(1)$.

Write $A_i^\bullet$ for the graded measurement of the generic row on
the quasi-split form, with the invariants under $Z(J)^\Delta$ taken as
in \eqref{iis:cutvalue}. Since the joint fiber of the generic row is
the unit, $A_i^\bullet$ is identified with the graded common
coefficient. For a local parameter $\Phi_v$ and a local pure class
$x_v$ put
\[
 X_{x_v,\Phi_v}(s)=\sum_\eta\tr\eta(s)\,\Theta_{\pi_{x_v,\Phi_v,\eta}},
\]
with the positive enhancements $\eta$ in the pure coordinates.

\begin{proposition}\label{iis:openidentity}
On the free regular charts at the places of $P$,
\begin{equation}\label{iis:openedidentity}
 \begin{split}
 \sum_i\frac1{|S_i|}\sum_{s\in C_i}
   p_i(s)\tr_{\rm alt}(s\mid A_i^\bullet)
            \boxtimes_{v\in P} X_{x_v,\Phi_{iv}}(s)
  =\frac1{|Z_*^\Delta|}\sum_{d}\sum_{j}
                      p_d(j)\,\mathcal T_{x,d}\mathcal P_{H_d,j}.
 \end{split}
\end{equation}
On the left $i$ runs over the Langlands parameters of the eigensystem.
On the right $d$ runs over the representatives of
Lemma~\ref{iis:paircount}, the central pairs included, and $j$ over
the \emph{Hecke eigensystems} in the inverse lists, each with its
whole principal distribution $\mathcal P_{H_d,j}$. In particular a
function vanishing at $1$ on the given list involves no principal
distribution of $G$ itself.
\end{proposition}

\begin{proof}
\emph{The cohomological side.} Use the trace of \S\ref{iis:cutapply}
at a split closed point $z$ of sufficiently large degree $n$.
Take $\gamma$ to be the Frobenius at $z$, in the convention for the
Weil action on the leg, choosing the path and the lift of the point
in the cover that trivializes the pinned action. The trace of
$1\otimes V(i(\gamma))$ on \eqref{iis:cutvalue} is
$|S_i|^{-1}\sum_{s\in S_i}\tr_{\rm alt}(s\mid\mathscr
P_i(P_x)^{Z(J)^\Delta})\tr_V(s\,i(\gamma))$,
so the same element $s$ acts on the coefficient and on $V$. On the
generalized eigenspace at trivial Arthur homomorphism the orbit of the
logarithm of the monodromy is the open one, by the calculation with the
raising operator on each bounded string. The other rows have zero
joint fiber, so their identity elements act by zero in
Theorem~\ref{iim:comparison}. At a nonzero row the joint fiber is the
dual enhancement of \eqref{iib:raw}, and the level factor is the dual
of the space of fixed vectors, by \S\ref{iib:local}. The measurement is
a \emph{right} module for the local matrix algebra. Thus, by
\eqref{iib:column}, the enhancement and level factors in its trace are
the positive ones. In the coordinates of the inner forms the products
of the degree characters cancel on $Z(J)^\Delta$, because the
localization of a global pure class is balanced
(\S\ref{iib:calibration}). The common correction on rectangles cancels by
\S\ref{iim:action}. Changing the local system on the matched orbit
gives no sign, since the orbit dimension is unchanged, and the product
of the Kottwitz signs over the places is one for a global pure change,
by reciprocity. These statements compare the given level with the
generic row on the quasi-split form, with the old coefficient kept
until the invariants are taken. The coefficient is finite by
Lemma~\ref{iis:compactproject}, since the rows at trivial Arthur
homomorphism have a finite generating depth. Equivalently, one can
use the finite sums of compact inductions that contain the
corresponding projective covers as summands, as in \S\ref{iim:action}.

Translation acts on the spherical line by the character attached to
the obstruction $\partial$ (\S\ref{iis:detect}), so the average
retains exactly the elements of $C_i$, with the factor $1/|S_i|$. The
place $u$ contributes \eqref{iis:weylremove} also on these
measurements. Indeed its component group is trivial by the choice of
$u$, and its whole space of Iwahori invariants is the level factor of
the same spherical row. At the other places outside $P$ the spherical
line is trivial on $C_i$, by the fixed lift and the change of
Whittaker datum. Thus the trace on compact cohomology is the left side
of \eqref{iis:openedidentity} times $\Omega_k$.

\emph{The generic classes in the fixed groupoid.} We compute the fixed
points directly. Fix the rational invariant of $t=a^{[n]}\beta^{-1}$
and the rational reference on the quasi-split group of
\S\ref{iis:balance}, with its torus $T$. After a geometric
identification with the reference, the generic equations are
\[
        a\in T(\breve F),\qquad \beta=a^{[n]}t^{-1},
\]
where $\breve F$ is obtained from $F$ by adjoining the algebraic
closure of the constants. Indeed $a$ intertwines the Frobenius
transform of $t$ with $t$, and then the second equation is forced;
conversely these equations give the commuting square. The geometric
identification exists because the torsor of transporters under $T$ is
trivial over $\breve F$, by the vanishing for tori of
\cite[\S2.2]{iitHKi}. A change of the identification acts by Frobenius
conjugation in the torus. Thus the generic class lies in $B(F,T)$, with
automorphism group $T(F)$.

Away from the leg, a horizontal frame for $a$ gives the Hecke class of
$\beta^{-1}$. On one geometric lift of a place $v$ the required
localization of $[a]$ is $\xi_v(c_v)$, in the notation of
\S\ref{iis:balance}: composing over the cycle of residue fields gives
exactly $q_v^{-1}b_v\tau^{\deg v}(q_v)$ modulo coboundaries of the
torus. This works in the chosen pure frame even when its adjoint image
is trivial. At the leg it is $\beta$ that is integral. Trivialize that
descent and use the other $n-1$ integral steps. At the remaining step
the condition on $a^{[n]}$ is shifted by $t$, so the required
localization is $\xi_z(c_z)+m_z$, where $m_z=\kappa_{T,z}(t)$ in $L_z$,
transported to the reference. Indeed the horizontal condition in this
frame is that $a^{[n]}t^{-1}$ have the old class. The geometric
modification is the inverse change of lattice, so the Satake function
is evaluated at $t$ in the convention of \S\ref{iia:exc}; in
particular $m_z$ enters once, without a factor $n$. The condition is
necessary and sufficient at each disc, since equality of classes in
$L_v$ is exactly the existence of a change of horizontal frame by the
torus. The additional shift vanishes in the free quotient of $L$,
because the weights of $V$ lie in the root lattice. Thus the global
condition is
\begin{equation}\label{iis:positive}
                      \sum_v\xi_v(c_v)+m_z=0\quad\text{in }L .
\end{equation}

By \eqref{iis:torusloc} the number of generic classes when
\eqref{iis:positive} holds is again $|D_T|$. For each of them the local
choices are lattices in the horizontal frame with the given levels,
modulo the rational torus. At the leg use the horizontal frame of
$\beta$ and propagate the lattice along the integral steps. These
choices glue on the curve, uniquely up to the generic automorphisms.
The weighting by stabilizers therefore gives the same torus volume and
product of local orbital integrals as in \S\ref{iis:balance}. For the
sheaves of \cite[Theorem 12.16]{VL}, the stalk trace at the moving
step is the Satake function of $V$ times the sign
$(-1)^{\langle2\rho,\lambda\rangle}$, with $\lambda$ the highest
weight of a constituent of $V$, by
\cite[\S12.3.1, paragraph following (12.10)]{VL}. This sign is one,
since $\lambda$ lies in the root lattice of $J$. A shift by an
element of $\Xi$ can be absorbed in the Hecke data away from the leg:
one initial representative of the degree fixes the shift, and a change
of representative gives exactly the quotient of the torus volume by
$\Xi$. The finite sums are justified as in \S\ref{iis:regularsupport},
now for each fixed $z$.

Consequently, in the Fourier expansion \eqref{iis:torusweight}, the
additional factor is $\langle m_z,s\rangle$. This verifies the sign
also for $s$ of order greater than two. If the inverse transporter is
used for the generic class, the Fourier index in that convention is
$s^{-1}$ and the shift is inverted as well, which gives the same
result.

\emph{The endoscopic terms.} The average over translates and the
ordering are exactly those in the proof of
Proposition~\ref{iis:stableexpansion}. The point $z$ adds no conductor
condition, since its local function is spherical and the shift depends
only on the invariant. For a placement on $H_d$, the image of $m_z$ in
the fundamental group of $H_d$ is the Kottwitz invariant of the
matching point. The pairing with $s$, now central in the dual group
$D$, is trivial on the hyperspecial and unipotent subgroups and takes
the value $\lambda(s)$ on $\lambda(\varpi_z)$. In the Satake integral
it therefore evaluates the transferred polynomial at $s$ times the
parameter, with the correction of \eqref{iis:corrected}. This gives
exactly $p_d(j)$. The term of the identity frequency on $H_d$ with this
additional spherical polynomial is evaluated by
Proposition~\ref{iis:stableexpansion} and its compatibility with
additional spherical functions. Its proof uses the same $k$: the only
change in the exclusion of proper rational parabolic subgroups is a
contribution divisible by $n$ in the degree equation. The projector
$e$ still isolates the prescribed Hecke eigensystems at every node,
and the spherical multiplier can be evaluated there before summing
over the inverse lists. The dominant shuffles give $\Omega_k$ as
before. Cancelling it proves \eqref{iis:openedidentity} for these
closed points.

\emph{All Weil elements.} On the finite lists, the two sides,
evaluated on a test function, are finite linear combinations of
matrix coefficients of the Weil action on the leg. Apply
Lemma~\ref{iia:density} for the finite quotient given by the pinned
action of $G$, discarding the finite exceptional set and the bounded
degrees. The paths and lifts at the split points allow the conjugates
in that lemma, with their transported components. This gives the
identity on the entire kernel of the pinned action, hence also on any
further subgroup specified in the statement, and by linearity for all
the functions of the statement.
\end{proof}

\begin{corollary}\label{iis:oneleg}
Suppose that the eigensystem has a single Langlands parameter $i$, and
that at a split place the value of $i$ on a generator of tame inertia
is a free element $t$ of the torus separating the weights of each
representation in a sufficiently large finite list of representations
of $J_{\rm ad}$. Then \eqref{iis:openedidentity} holds with the
indicator function of any element of $S_i$. The list can be fixed in
advance in terms of the root datum.
\end{corollary}
\begin{proof}
The stabilizer lies in the torus of $t$, and $S_i$ embeds in its image
in the adjoint group. The order of $S_i$ is bounded in terms of the
root datum and the finite pinned group. Indeed the centralizer of $i$
is cut out in a fixed faithful matrix group by linear commutation
equations; a bounded number of these equations suffices, by their
span, so the degrees of the components, and hence their number, are
bounded by the degree bound for linear sections of the fixed affine
group. Its identity component is $Z$. Take $m$ divisible by all the
possible orders. Choose representatives of the character lattice of
the adjoint torus modulo $m$ times that lattice, and for each take the
irreducible representation whose highest weight is the dominant
translate of the representative. The representative occurs as an
extremal weight. The required separations can be added to the finite
choices in Proposition~\ref{iib:trialregular} and
Lemma~\ref{iis:dense}. For such a representation $V$ the values
\[
       \tr_V(st^j)=\sum_\mu(\dim V_\mu)\,\mu(s)\mu(t)^j
\]
determine every $\mu(s)$, by the Vandermonde determinant on the
distinct values $\mu(t)$. These include all characters of $S_i$, since
the characters of the torus restrict onto the characters of a finite
subgroup. Fourier inversion on $S_i$ uses only linear combinations.
In particular no product of two legs with independent Weil actions is
needed.
\end{proof}
\space

\subsection{A globalization with prescribed tempered support}
\label{iis:densesection}

For the transfer of characters in \S\ref{iis:boundedsection} we need
Hecke eigensystems on an endoscopic group $H$ with prescribed
tempered local components at finitely many places, whose Langlands
parameters are as large and as rigid as possible. They are produced by
a limit of traces of cuspidal representations of $H$, with a
supercuspidal function of regular tame parameter at one auxiliary
place and a Steinberg-type parameter at another. Neither a
multiplicity formula nor an existence statement for a prescribed
global parameter is needed.

\begin{lemma}\label{iis:dense}
Let $G,H,J,D$ and $a$ be as in Lemma~\ref{iis:paircount}, over a global
function field. If $J$ is not adjoint, assume that the image of the
pinned action has cyclic Sylow subgroups; this holds for the split,
quadratic and triality actions, also together with linear factors
split by the same field of the diagram. Let $P$ now denote any finite
set of places. At each $v\in P$ take a unitary discrete series modulo
the center of a Levi subgroup of $H_v$. In the product of the tori of
their unitary unramified twists there is a dense set, up to the
intertwining identifications, on which a constituent of the
normalized induced representations is the local component of a
cuspidal representation of $H$. The Hecke eigensystem of this
representation is at trivial Arthur homomorphism and elliptic, and
its Langlands parameter $\sigma$ can be chosen with the following
properties.
\begin{enumerate}[(i)]
\item At a further split place $c$, the value of $\sigma$ on a generator
of tame inertia is an element $t$ of the common maximal torus that is
free in $J$ and separates the distinct weights in any given finite
lists.
\item The identity component of the Zariski closure of the image of
the geometric Weil group contains $D_{\rm der}$, and the centralizers
of $\sigma$ in $D$ and of $\rho=\iota\sigma$ in $J$ are both
$Z(D)^\Delta$.
\item The Frobenius classes of $\rho$ at the good places determine
$\rho$ up to $J$-conjugacy, with the given projection to the diagram
group. The stabilizer of $\sigma$ modulo the whole fixed center is
trivial.
\end{enumerate}
Here $\iota$ is the $L$-embedding \eqref{iis:corrected}. We may use a
central lattice in the split center supported away from $P$ and from
the auxiliary places.
\end{lemma}
\begin{proof}
\emph{The two auxiliary places.} Take $c$ split also for the
correction $u$. Let $r\in W(D)$ be a product of Coxeter elements of
the simple factors, elliptic on the derived apartment. For residue
cardinality $Q$ choose $t\in T_J$ with $t^Q=r(t)$. For a nonzero
character $\mu$ of the common torus, the order of its restriction to
this finite group of solutions grows at least linearly in $Q$. Indeed,
if $j\mu=(Q-r^*)\nu$ with $j>0$, then $j\|\mu\|\ge(Q-1)\|\nu\|$ for a
Weyl-invariant norm, and the lengths of the nonzero lattice vectors
are bounded below. Avoid the kernels of all the required differences
of weights, of the roots, and, for each $w\ne1$ in the Weyl group of
$J$, of one nonzero character of the torus $(1-w)T_J$ pulled back to
$T_J$ by $t\mapsto t\,w(t)^{-1}$. At sufficiently large split places the
union bound shows that this is possible. Fix a faithful
representation $V$ of $J\rtimes\Delta$, and include also the weights
of the adjoint representation of $J$, of $V$ and of the
representations in the last step below. The solutions have order
prime to the residue characteristic.

Taking a lift of $r$ of finite order in the normalizer as the image of
Frobenius gives a bounded tame $L$-parameter of $H_c$. Its centralizer
modulo the center is finite, and its semisimple parameter lies in no
proper Levi subgroup. Indeed a centralizing cocharacter lies in the
torus, by freeness, and is fixed by $r$, hence central. Its generic
member $\tau$ is supercuspidal: by Theorem~\ref{pi:ordinary}(iii) its
Fargues--Scholze parameter is this semisimple parameter, and by the
compatibility with parabolic induction \cite[Theorem I.9.6]{iiaFS} a
proper cuspidal support would put it in a proper Levi subgroup. The argument includes the case of a torus,
with trivial Weyl group. At a second split place $c'$ take the
discrete $L$-parameter with principal $\mathrm{SL}_2$ on every derived
factor and trivial bounded Weil part. This prescription is needed only
up to unramified twist.

\emph{A faithful family of tempered representations.} At $c$ let
$H_c^1$ be the common kernel of the valuations of the rational
characters. Restricting a matrix coefficient of $\tau$ to this open
subgroup and extending by zero gives, for a suitable choice of
vectors, a nonzero compactly supported cuspidal function $f$. It is
compactly supported because the coefficient is compactly supported
modulo the center and $Z(H_c)\cap H_c^1$ is compact. The restriction
does not affect the vanishing of the constant terms, because every
unipotent radical lies in $H_c^1$. Only unramified twists of $\tau$ can
have nonzero trace against $f^**f$. Indeed the subgroup
$Z(H_c)H_c^1$ has finite index, by the isogeny from the connected
center to the abelianization. After an unramified unitary twist,
central characters that agree on $Z(H_c)\cap H_c^1$ can be made equal,
by extension of characters of the lattices of valuations, and the
coefficient forces this agreement. Extend the coefficient by the
common central character to $Z(H_c)H_c^1$; integration modulo the
center differs by a compact central volume. On that subgroup the left
translates of the coefficient lie in the restriction of $\tau$ or of
its contragredient, according to the convention for convolution. With
the convention of \S\ref{pi:discrete-globalization-s2}, a nonzero
operator gives a common constituent of the restrictions. Inducing back
tensors $\tau$ with the regular representation of the finite abelian
quotient, and every character of that quotient is unramified. This
proves the assertion.

Consider the trace on cuspidal forms with $f^**f$ at $c$, a variable
function $h$ at the places of $P\cup\{c'\}$, the fixed unit functions
elsewhere, and the unnormalized functions of the principal congruence
subgroups of depth $n\to\infty$ at a further split place $z$. On the
quotient by the chosen central lattice the limit is
\begin{equation}\label{iis:plimit}
             \lim_{n\to\infty}\sum_\pi m_n(\pi)\tr\pi(h)
                         = c_0 h(1),\qquad c_0>0,\quad m_n(\pi)\ge0 .
\end{equation}
The weights $m_n(\pi)$ include the trace at $c$ and the volume at $z$.
To apply the proof of \eqref{pi:discrete-globalization-1} in the
presence of a center, note that the norms on the split center have a
compact fundamental set modulo the central lattice. The remaining
rational chamber is the derived split chamber, and its rays can be
taken integral in the derived group, by clearing denominators. Thus
the same sector bound $O(D_\lambda^{-1})$ of
\eqref{pi:discrete-globalization-2} and the linear truncation for
cuspidal functions hold. On those rays $\log D_\mu$ is bounded below
by a positive multiple of $\|\mu\|$, as in
\eqref{pi:discrete-globalization-5}. In the integral kernel summed
over the central lattice only finitely many lattice elements occur,
since rational characters have bounded adelic norm on the fixed
compact supports, also at $z$, and the degree lattice has full rank.
These elements are supported away from $z$. In the count by the
product formula, absorb their finitely many matrix and inverse bounds
away from $z$ into the constant. In the comparison with the identity
use the rational element itself, which is close to one at $z$. If that
element is one, a nonidentity element of the lattice could still
contribute through the support away from $z$. Choose the lattice
sufficiently sparse at the place supporting it, where the function is
the hyperspecial unit: a nonidentity central translation there has
nonzero valuation, so it is excluded for all $h$. The estimates of
\S\ref{pi:discrete-globalization-s1} now give the same zero limit for
the nonidentity terms, with $c_0$ the quotient volume times the values
at one of the fixed functions. In split central rank zero use the
trivial lattice. This proves \eqref{iis:plimit}.

\emph{Temperedness.} Every representation occurring with positive
weight is tempered at the variable places. Indeed the Langlands
parameter of the cuspidal representation, restricted to the
decomposition group at $c$, has the given elliptic semisimplification
up to a central twist, by the local-global compatibility of
\S\ref{pi:discrete-globalization-s3}. An orbit of this
semisimplification has maximal dimension on the derived group, so it
is not in the boundary of another orbit. The centralizer of the global
parameter has Lie algebra contained in the center of $D$, hence in its
invariant part. The unramified characters have finite order, because
of the central lattice, and on the remaining central directions the
identity component of the image is trivial, by the character and
degree argument of Lemma~\ref{iib:goodsource}. More explicitly, on a
common finite cover the characters of the connected central torus of
the closure have finite geometric image, and their conjugates agree up
to finite order. Thus an infinite central direction would be fixed in
the Lie algebra of the closure. Its projection to the split central
quotient would have infinite image, since the invariant center maps
isogenously to that quotient, and this contradicts the choice of the
central lattice. Apply purity to the constituents as in
\S\ref{iib:tworef}, and the local support calculation of
\S\ref{iia:localpoint}. This gives a bounded completion at every place
and the tempered members of that completion on the generalized
eigenspace. The argument uses only the lifting theorem
(Theorem~\ref{iia:forward}) and the local matrix comparison.

\emph{Density.} Let $h$ be compactly supported and smooth, and apply
\eqref{iis:plimit} to $(h^**h)^{*j}$ for each $j\ge1$. With
$M=\sup_\pi\|\pi(h)\|$ over all the representations of positive weight
at any depth, positivity gives
\[
      (h^**h)^{*j}(1)\ \le\ M^{2j-2}(h^**h)(1).
\]
The limit of the $j$-th roots of the left side is the square of the
norm of $h$ in the reduced algebra. Indeed, in a corner of a
bi-invariant idempotent the trace at one is finite and faithful, so
the spectral measure of a positive element meets every neighborhood of
the top of its spectrum. Thus these representations are faithful on
the reduced algebra, by density of the compactly supported smooth
functions and temperedness. On the tori of discrete inducing data this
gives the asserted density. Indeed, on an open set that is missed,
choose a smaller open set of regular twists and a nonzero smooth field
of operators of finite type supported there. Transport it by the
normalized intertwining operators and take it zero off its associate
class; on the regular locus the translates by the identifications of
the inducing data are disjoint. By the wave-packet and Plancherel
theorems \cite[Theorems VII.2.5 and VIII.1.1]{Wal} this gives a
nonzero Schwartz function, hence a nonzero element of the reduced
algebra, annihilated by all these representations. This contradicts
faithfulness. Apply the argument jointly with the unramified twists of
the discrete series at $c'$. It gives the density in the original
variables with that second condition imposed, and it imposes no
discrete series condition on the original variables.

\emph{The connected image.} At $c'$ the logarithm of the monodromy is
a regular nilpotent element of $\Lie D_{\rm der}$, by the uniqueness of
the pure completion of its semisimple parameter, which is that of the
principal $\mathrm{SL}_2$ on each factor.
It lies in the Lie algebra of the Zariski closure of the image of the
geometric Weil group, since a power of every inertia element acts
unipotently. This Lie algebra is stable under the common torus, by the
separation of weights at $t$. It is reductive, because the geometric
closure is normal in the reductive arithmetic closure. We claim that
it contains all the root spaces of $D_{\rm der}$. To see this,
intersect its connected group with $D_{\rm der}$ and take the
connected derived group, with its root subsystem relative to the
torus. The omitted central summand of the Lie algebra is toral, so the
regular nilpotent lies in this derived group. Conjugate it into a
positive unipotent radical there. The torus normalizes the subgroup
and centralizes one of its maximal tori, obtained from the centralizer
of the torus in the subgroup. Indeed the action of the torus on the
derived group is inner, and its image lies in a maximal torus of the
adjoint group. We may therefore use a Borel subgroup of the subgroup
stable under the torus. Its positive roots extend to a positive system
of $D$, by a regular perturbation of a defining cocharacter. In that
positive system a regular nilpotent element has nonzero coordinates on
every simple root line, so each of these lines belongs to the
subgroup. The opposite lines and brackets give $D_{\rm der}$.

The centralizer of $\rho$ in $J$ now lies in the common torus, by $t$,
and centralizes $D_{\rm der}$, so it is contained in $Z(D)$.
Commuting with the remaining elements of the image imposes invariance
under the given action on this center. This proves (ii),
including ellipticity in $J$, by Lemma~\ref{iis:paircount}.

\emph{Uniqueness from the Frobenius classes.} We need the uniqueness
also when $D$ has a larger geometric center than $J$. Enlarge the image
of $\rho$ by the common torus. The identity component of the result is
$D$, by the preceding argument, and it has the components of the
pinned image, since the correcting cocycles lie in $D$. Let $\rho'$
be a second semisimple parameter with the same Frobenius classes and the same
projection to the diagram group. We use Step~2 of
Proposition~\ref{iib:trialregular}, with the restrictions of the
faithful representation $V$ of $J\rtimes\Delta$ to the two images in
place of the adjoint representation. Equality of the Frobenius classes
gives, by density, equality of the traces of the two representations
of the Zariski closure of the image of the pair $(\rho,\rho')$
obtained through its two projections. These projections are the
closures of the images of $\rho$ and $\rho'$, which are reductive, so
the two representations are semisimple and admit an intertwiner. Since
$V$ is faithful, conjugation by the intertwiner identifies the two
image closures. On the split component compare
all the characters of $J$. After conjugation at $t$, the separation of
weights makes the intertwiner commute with the common torus, so it
extends the isomorphism of the two images to their enlargements.
Correct the scalings of the simple root vectors as there. On the other
components the discrepancy is a cocycle with values in $Z(D)$, for the
given action. To see that it is locally trivial in $T_J$ on cyclic
subgroups, include the extremal tests for generators of $X^*(T_J)^\delta$
for every $\delta$ in the pinned image. For each such character its
dominant translate extends as a highest weight over the cyclic
subgroup of the diagram group, and the extremal line gives the
required scalar, as in Step~4 of Proposition~\ref{iib:trialregular}.
Use a separate intertwiner on each such subgroup. The action on $T_J$ is
the pinned one, since the corrections of \S\ref{iis:weilcoordinate}
are toral.

For the adjoint torus the simple roots are permuted, so a class that
is locally trivial on all cyclic subgroups is zero, by Shapiro's lemma.
For the whole torus $T_J$ the same conclusion holds when the image of the
pinned action has cyclic Sylow subgroups, by restriction and
corestriction. This is the case for the split, quadratic and triality
actions used in the lemma, also with an induced center and the
accompanying linear factors split by the same field. Finally
$T_J/Z(D)$ has the simple roots as a permuted basis of characters, so an
invariant class there lifts to an invariant element of the torus, by
averaging on Lie algebras and connectedness. We may therefore make the
coboundary correction in $Z(D)$ itself. This proves (iii) for these
actions. When the lemma is applied to a product of restrictions of
scalars, the construction is made over each inducing field, with its
original pinned action.
\end{proof}
\space

\subsection{Character identities at a fixed lift}
\label{iis:boundedsection}

We now prove the endoscopic character identities, at elements with a
fixed lift, that evaluate the endoscopic terms of
Propositions~\ref{iis:stableexpansion} and~\ref{iis:openidentity}: a
local identity on the quasi-split group, and a product identity over
the places of a global pure change (Theorem~\ref{iis:fixedtransfer}).
The product form treats all the places of a nontrivial pure change in
one calculation. This matters because, on a single inner form, an
individual central character could introduce a scalar into the local
identity. The proof is global. The trace identity
\eqref{iis:openedidentity} at the Hecke eigensystems of
Lemma~\ref{iis:dense}, normalized by the Whittaker germs of
Lemma~\ref{iis:germ}, gives the product identity on a dense set of
tempered parameters, and continuity and parabolic induction extend it
to all bounded parameters. The local identity follows by globalizing
the local field, first when the invariant central Lie algebras of $D$
and $J$ agree, and then in general by reduction to a Levi subgroup.

For a bounded $L$-parameter $\Phi$ and a local pure class $x$ put, as
in \S\ref{iis:orderedtrace},
\[
  X_{x,\Phi}(s)=\sum_{\eta}\tr\eta(s)\,\Theta_{\pi_{x,\Phi,\eta}},
           \qquad S_{H,\Psi}=X_{0,\Psi}(1).
\]
In the first sum $\eta$ runs over the enhancements of $\Phi$ on $G$
with the central weight of $x$; the second expression, the stable
virtual character of $\Psi$, is on the quasi-split group $H$. The
homomorphisms between centralizers use the given frames. An identity
between virtual characters always means equality on the common free
regular charts, or equivalently on all compactly supported functions
supported in them.

\begin{lemma}[The normalization on the Borel torus]\label{iis:germ}
Let $s$ have a fixed lift and $\Phi=\iota\Psi$, and let $\Omega_F$ be
the relative Weyl group of $G$. Along the regular elements $t_n$ of the
Borel torus constructed in the proof, both $\Theta=X_{0,\Phi}(s)$ and
$\Theta=\mathcal T_{0,s}S_{H,\Psi}$ satisfy
\[
  \lim_{n\to\infty}|\Omega_F|^{-1}\,
    |\det(1-\operatorname{Ad}(t_n)\mid\mathfrak u(F))|_F\,
    \Theta(t_n)=1 ,
\]
where $\mathfrak u$ is the Lie algebra of the unipotent radical of the
Borel subgroup. The same elements can be used through a finite tree of
fixed lifts and for the norm from a cyclic extension.
\end{lemma}
\begin{proof}
Write $\Lambda_v$ for the image of the local pinned action. Choose an
invariant regular integral cocharacter $\nu$ of the Borel torus. After
multiplying it by the finite indices of the lattices, it lifts through
the products of the simply connected derived covers and the central
tori at the finitely many ordered positions; a lift is invariant, by
injectivity of the map of lattices. For a cyclic algebra of local
degree $e$ in each factor put $\nu(1+\varpi^n)$ in one factor and one
in the others. Its norm is $t_n=\nu((1+\varpi^n)^e)$, with $e=1$ in the
untwisted case. The valuation of $1-\alpha(t_n)$ is
$p^{v_p(e\langle\alpha,\nu\rangle)}n$, as one sees by separating the
$p$-part of the integer exponent; this includes negative exponents.
The points $t_n$ are free, and these linear bounds give the hypotheses
of \eqref{pi:whittaker-germ-1}, also after restriction of scalars and
the fixed rescalings by the ramification.

In the untwisted case, pull back along the product of the simply
connected derived cover and the central torus. The character of the
restriction at a regular point is the original character at its image,
by \S\ref{pi:stable-action-s4}. Indeed, for a compactly supported
function on the covering group, average in the ambient group by an open
compact subgroup fixing the finite-dimensional image of the integrated
operator; this replaces the pushforward of the measure by a smooth
function without changing that operator, and we use local constancy on
a sufficiently small regular box. Restriction has finite length by
\S\ref{pi:central-branching-s1}, the unipotent radicals are identified,
and the probability measure on the quotient of the adjoint torus pushes
forward to the corresponding probability measure. The character of the
torus is one near the identity. Apply \eqref{pi:whittaker-germ-1} with
trivial extension on each simply connected factor over its field. The
average of the generic Whittaker traces of the stable virtual
character is one. The same holds for $X_{0,\Phi}(s)$: only the generic
member, with trivial enhancement, contributes, with trace one, and its
changes of Whittaker datum have the same value at $s$, since the
obstruction $\partial s$ is trivial.

For the transferred character write $W'=W(D)$. There are
$|(W')^{\Lambda_v}\backslash W^{\Lambda_v}|$ orderings. In each coset
the representative whose inverse maps the positive roots of $D$ to
positive roots is unique, so it is rational when its coset is
rational. Here we may first change from the chamber of the alcove to
the chamber inherited from $J$: both are preserved, and the unique
element carrying one to the other is invariant, with rational pinned
representative. The stable classes in the Borel torus are single
rational classes, since the Borel torus of the simply connected cover
is induced. In the corresponding common torus the splitting invariant
is trivial and all the additional roots are asymmetric. The remaining
character of the $L$-embedding is trivial for large $n$, by
\eqref{iis:pinphase}. Multiplication by the number of orderings
converts the order of the relative Weyl group of $H$ exactly into that
of $G$. The norm calculation above concerns only the elements $t_n$;
the additional pairing in the twisted identity is evaluated in
\S\ref{iis:cyclic}.
\end{proof}

\begin{theorem}[Character identities at a fixed lift]\label{iis:fixedtransfer}
\begin{enumerate}[(i)]
\item Let $G$ be quasi-split over a local function field, $\Phi$ a bounded
$L$-parameter of $G$, and $s\in Z_J(\Phi)$ an element of finite order
whose adjoint image has a fixed lift to $J_*$. Let $H$ be the
endoscopic group with dual group $D=Z_J(s)^\circ$, and $\Psi$ the
bounded $L$-parameter of $H$ with $\Phi=\iota\Psi$. Then
\begin{equation}\label{iis:neutral}
                   \mathcal T_{0,s} S_{H,\Psi}=X_{0,\Phi}(s).
\end{equation}
\item Let $G$ be quasi-split over a global function field, with pinned
action as in Lemma~\ref{iis:dense}, let $(s,a)$ be a pair of
Lemma~\ref{iis:paircount} with endoscopic group $H$, and let $x$ be a
global pure change of $G$. Let $P$ be a finite set of places containing
all the places where $x$ is nontrivial. Then for all bounded local
$L$-parameters $\Psi_v$ of $H_v$ and $\Phi_v=\iota\Psi_v$,
\begin{equation}\label{iis:pureproduct}
  \boxtimes_{v\in P}\mathcal T_{x_v,s} S_{H_v,\Psi_v}
                =\boxtimes_{v\in P} X_{x_v,\Phi_v}(s),
\end{equation}
with the same global element $s$ at all places. The product of the
Kottwitz signs in this identity is one.
\end{enumerate}
\end{theorem}
\begin{proof}
The argument for the global group also gives the local identity. For
the global group use the trace of \S\ref{iis:orderedtrace} in the form
\eqref{iis:openedidentity}, before any endoscopic term is evaluated by
a character identity. It is important here that
\eqref{iis:openedidentity} is obtained from regular orbital integrals
and compact cohomology alone; it uses neither assertion of the present
theorem. For central $s$ both assertions follow directly from
Theorem~\ref{pi:stability-result1}, since the additional weight on the
pure change is the value of its degree character.

\emph{The calculation at an isolated eigensystem.} Take a Hecke
eigensystem of Lemma~\ref{iis:dense}. For this step enlarge $P$ to
contain all the bad places of that eigensystem, of the $L$-embedding
and of the diagram. The centralizer of $\rho$ modulo the whole fixed
center is
\[
                 S=Z(D)^\Delta/Z(J)^\Delta ,
\]
by Lemma~\ref{iis:dense}(ii). It is abelian. Use
Corollary~\ref{iis:oneleg}, with all its weight separations at $c$, to
select the class of $s$ in $S$. The selecting function is a linear
combination of traces with a single leg, with no symmetrization of the
class with its inverse. Neither this function nor the choice of
$\sigma$ uses an action of $S$ on automorphic representations of $G$.

In \eqref{iis:openedidentity} the endoscopic terms of the pair $(s,a)$
are all at the single placement $\sigma$, after transport. In detail,
for any of the fixed lifts conjugate the pair back to the given $s$
and the original lift. Its connected centralizer is $D$. Replacing $s$
or its lift by a central multiple before conjugating back preserves
this connected centralizer. The eigensystem on $G$ is unique, and in
this frame removing \eqref{iis:corrected} recovers $\sigma$. All the
conjugating elements preserving the ordered lifted pair lie in $D$. A
change of the $L$-embedding in this process changes both sides inversely
by the same character of the torus. The $|Z_*^\Delta|$ choices in
\eqref{iis:pairweights} cancel their common divisor, and the $c_G$
choices of the central component act trivially on the product on the
quasi-split form and, because the localization of a global pure class
is balanced, on the product on the pure change.

In fact the complete fiber of $H$ at the Hecke classes of $\sigma$
consists of $\sigma$ alone, up to conjugation by $D$. Let $\sigma'$ be
a member. The parameters $\iota\sigma'$ and $\iota\sigma=\rho$ have
the same Frobenius classes and the same projection to the diagram
group, so by Lemma~\ref{iis:dense}(iii) there is $g\in J$ with
$g(\iota\sigma')g^{-1}=\iota\sigma$. The correction in
\eqref{iis:corrected} is trivial on the decomposition group at $c$,
since $c$ is split for it, so the value of $\sigma'$ at the chosen
generator of tame inertia at $c$ is $J$-conjugate to $t$, hence
semisimple. The two projections of the Zariski closure of the image of
the pair $(\sigma,\sigma')$ have equal values on every regular class
function of $D$ on the part lying over the kernel of the finite action
that defines the $L$-group of $H$, by density of the Frobenius
elements at the good places split for that action, as in Step~2 of
Proposition~\ref{iib:trialregular}, now for $H$. The tame generator at
the split place $c$ lies in that kernel. Since the affine quotient of
$D$ by conjugation separates semisimple classes, the value of $\sigma'$
at this generator is $D$-conjugate to $t$, and after a conjugation by
$D$ we may assume that it equals $t$. Then $g$ centralizes $t$, so
$g\in Z_J(t)=T_J\subset D$, because $t$ is free in $J$. Removing the
common correction in \eqref{iis:corrected} shows that $g$ conjugates
$\sigma'$ to $\sigma$ in the $L$-group of $H$. This argument uses no
character identity on $H$.

No noncentral endoscopic term lies above $\sigma$ in $D$. Indeed the
centralizer of $\sigma$ is the whole fixed center, and any further
placement above the selected classes on $G$ would again give a
placement at the pair $(s,a)$, hence the same eigensystem of $D$; a
noncentral pair for it is impossible. Consequently the principal
stable term at this node, multiplied by $c_H$, is the automorphic trace
on $H$ at $\sigma$. The reduced group \eqref{iib:reduced} of $\sigma$,
of the elements with a fixed lift modulo the whole fixed center, is
trivial. Since the complete fiber of $H$ consists of $\sigma$ alone,
Theorem~\ref{iim:comparison} and \eqref{iib:column} show that this
trace, in all the variables at the places of $P$, is
\[
                    n_\sigma\boxtimes_v S_{H_v,\Psi_v}
                         \qquad(n_\sigma>0).
\]
Indeed every row contributes its dimension times the multiplicity of
the unit, and the global construction supplied a nonzero row. We may
include that row and the test rows in one family. Thus this step uses
only the lifting theorem (Theorem~\ref{iia:forward}) and the common
coefficient for a trivial stabilizer. The trace is taken on the whole corresponding rational
sum.

On the cohomological side, before the final invariant pairing, write
$A^\bullet$ for the generic measurement in the coordinates of the
quasi-split form. For fixed $s$ the contribution on the pure change is
\[
                   \chi(A^\bullet)(s)
                     \boxtimes_v X_{x_v,\Phi_v}(s),
\]
where $\chi(A^\bullet)(s)$ is the alternating trace of $s$ on
$A^\bullet$. This follows from the rectangles of
Theorem~\ref{iim:comparison} with both ends included. In
\eqref{pi:local-product-2} the operation on the measurement is
precomposition, so the multiplicity factor uses the dual of the joint
fiber, hence the positive enhancement at $s$. The central correction
is the one evaluated on the identifying right torsors. The orbit of the
logarithm is open, by the calculation with the raising operator, so the
orbit dimensions, and hence the parity changes of the rectangles, are
the same in all contributing rows. The products of the additional
Kottwitz signs are one, by \eqref{pi:inner-stability-2} and reciprocity
for the global pure class. The same $A^\bullet$ is used on the
quasi-split form and on the pure change, even for summands invisible
on all the test rows of the quasi-split form: one may take the union of
the finite lists before the matrix comparison. Adding places with the
canonical spherical position preserves the coefficient, by the
transition in that theorem. At a place where the parameter is
unramified, the spherical line and the local generic line have the
same restriction at $s$, since $s$ has a fixed lift.

The normalization on the cohomological side is $1/|S|$. On the side of
regular orbital integrals it is $c_G/c_H=1/|S|$, by the count just
made. We have therefore proved, on both forms and with $P$ still
enlarged,
\begin{equation}\label{iis:scalarneutral}
  \chi(A^\bullet)(s)\boxtimes_v X_{x_v,\Phi_v}(s)
        = n_\sigma\boxtimes_v\mathcal T_{x_v,s} S_{H_v,\Psi_v}.
\end{equation}
On the quasi-split form apply Lemma~\ref{iis:germ} at every place of
$P$. Both normalized limits are one, so $\chi(A^\bullet)(s)=n_\sigma$;
in particular the common scalar is nonzero. On either form take the
same limits at the added places, where the change is trivial. The
resulting equality is \eqref{iis:pureproduct} for the dense tuples of
Lemma~\ref{iis:dense}, including the case where one factor on the pure
change is zero.

\emph{Continuity, including points of reducibility.} Choose a Levi
subgroup of the $L$-group of $H_v$ with a discrete bounded inducing
parameter, and vary its unitary unramified twists. The stable virtual
character is the normalized induction of the stable virtual character
on the Levi subgroup, by \eqref{pi:chambers-4}. This holds also on all
the walls, since the branching multiplicities paired with the
dimensions give the dimension of the restricted enhancement. On the
side of $G$ let $y$ be a generic cocharacter of the connected fixed
center of this dual Levi subgroup and put $M=Z_J(y)$, $D_M=Z_D(y)$.
The image of the parameter factors through the corresponding
$L$-Levi subgroup of $G_v$, and $s\in M$. Indeed $y$ is fixed by the
Weil action of this Levi subgroup, and making it dominant gives the
standard position, since two dominant elements of one orbit coincide.
The fixed connected center of $M$ is the chosen torus: it contains the
torus by genericity, and it is contained in the center of $D_M$ since
the common maximal torus is unchanged. Thus the twisting variables on
the Levi subgroup of $H$ map to central twists on $M$. This reasoning
applies also when the local decomposition group is smaller than the
global one.

For the pure change, a reduction to this Levi subgroup is possible
exactly when its weight extends trivially on the derived directions of
the fixed connected center, by the proof of Lemma~\ref{pi:weight}. If
it is impossible, no enhancement of the parameter of $G$ has this
weight, since these directions lie in $(C_v\cap J_{\rm der})^\circ$
for the centralizer $C_v$ of the parameter, and all the enhancements
are trivial there by \eqref{pi:notation}. Otherwise use the unique
such reduction. The value at $s$ of a restricted enhancement is the
sum of the values of its constituents, with their branching
multiplicities. By \eqref{pi:chambers-4} this shows that the virtual
character $X_{x_v,\Phi_v}(s)$ is induced from the corresponding virtual
character on the fixed Levi subgroup, also at reducible parameters.
Hence on each fixed compactly supported function both sides of
\eqref{iis:pureproduct} are continuous in the unitary parameters; on
compact sets they are finite sums of monomials in the unramified
characters. The transfer of the function on the free chart was fixed
before the variation. Apply Lemma~\ref{iis:dense} on each product of
these tori. The intertwining identifications do not change the
characters, since the conjugations on $H$ fix $s$. The density gives
(ii) everywhere.

\emph{Central comparisons at a single place.} We prove (i) first when
the invariant central Lie algebras of $D$ and $J$ coincide. The
following functorialities reduce this case to one absolutely simple
adjoint factor with an induced central extension split by the field of
its own diagram.

First, only the image of the covering point matters. The factor
$s/q_*(a)$ is central and fixed, and it has weight one on the
quasi-split form. The pairing with a change of frame is unaffected,
since the change is trivial on $G$. For the absolute factor this
follows directly from \eqref{iis:pinphase}. Next, let a central map
induce an isomorphism of adjoint groups. Use the same point on the
simply connected cover of the dual group, and take parameters related
by the dual map. The map on the endoscopic groups is given by the same
map on tori, keeping the roots of $D$. It respects the $L$-embeddings,
since their corrections are made on the cover. Pullback of characters
takes one $X$ to the other, by evaluating
\eqref{pi:central-branching-1} at the given point and using
\S\ref{pi:stable-action-s4}. On the endoscopic group take the
evaluation at one, as in \eqref{pi:stability-4}. The ordered terms
correspond separately. The Weyl orderings and descents agree, as do the
splitting cocycles on the torus of the simply connected cover of $G$.
The ratio of the two torus embeddings pushes forward to the
corresponding ratio, and all the root characters are evaluated at the
same arguments. These verifications may be made where both adjoint
images are free, and then extended by density in the tori and local
constancy on the common regular charts; freeness of the adjoint image
excludes only finitely many proper closed conditions on the torus. For
a common twist by a character of the torus, the value of the twist at
ordered points is the same, since the common torus maps identically to
the abelianization of $G$.

We also use this for a change of the $L$-embedding. After a conjugation
by the torus aligning the root vectors, let the new embedding be $\nu$
times the old one, with $\nu$ a cocycle in $Z(D)$. Then $t_T$ is
multiplied by the image of $\nu^{-1}$ and the factor on values by
$\chi_\nu$, by \eqref{iis:pinphase}. The parameter of $H$ changes by
$\nu^{-1}$, so the two effects cancel. To see the twist rule without a
connectedness condition on $Z(D)$, pull back to an extension of $H$ by
an induced torus with simply connected derived group. There the
cocycle gives a character through the abelianization, trivial on the
kernel by the dual sequence and reciprocity for tori. It descends by
Hilbert's Theorem~90, and restriction to the inverse image of each torus
gives exactly the indicated evaluation. The twist rule then follows
from \S\ref{pi:central-branching-s4} on the extension and the pullback
just proved. This covers ramified changes of the $L$-embedding.

For the adjoint group $A$ of $G$ take the group $P_A$ of
\S\ref{pi:simultaneous-s1}, using a separate permutation lattice over
the field of the diagram of each inducing factor. Use a bounded
parameter there with the same projection to the adjoint dual group, as
proved in that section. The action on the covering point is unchanged.
On $G\times_AP_A$ the two pullbacks differ by a twist by a character of
the torus, by \eqref{pi:simultaneous-2}. Thus the identity for $P_A$
gives it on the fiber product, and hence on $G$, since the projection
has an induced torus as kernel. The condition on the fixed center
depends only on the additional invariant Lie algebra in the adjoint
dual group, and it passes separately to each inducing factor. Both the
identities and their orderings are products over these factors.
Indeed the common torus of a restriction of scalars has the product
root system, and an ordering commuting with the descent is determined
by its ordering at one factor, commuting with the action of the
stabilizer there. Reciprocity for tori and the splitting pairing then
use Shapiro's lemma, and the absolute values in the discriminants use
the norm.

\emph{Globalization of the splitting field.} Write the local field as
$k((T))$. For the factor with induced center, realize its splitting
field of the pinned action over $k(T)$, with the given completion and
the full decomposition group at $T$. For a quadratic extension
approximate its defining separable polynomial, and for the symmetric
group on three letters approximate a defining polynomial of the cubic
subfield. Krasner's lemma preserves the local algebra, hence also its
normal closure, and the full local permutation group forces the same
global group. For the cyclic cubic group in characteristic three use
Artin--Schreier approximation. In the other characteristics use Kummer
approximation if $k$ contains the third roots of unity. Otherwise pass
first to the quadratic constant extension, with involution $\tau$. The
local Kummer class is anti-invariant, because the two cyclic Galois
actions commute and $\tau$ inverts the roots of unity. Approximate a
representative of half this class by an element $b$ of the extended
rational function field and take $b/\tau b$. The involution extends by
inversion on its cube root and commutes with the cubic action. Taking
invariants under it realizes the required cyclic extension. The
trivial action needs no extension. The root datum with its pinned
action, the permutation lattice and the pair now descend to the global
field, with the same invariant central Lie algebras. Use the finite
correction of \S\ref{iis:weilcoordinate}, changing the local
$L$-embedding by the preceding rule if necessary. Apply (ii) with $P$
a single place and trivial $x$. This proves (i) when the invariant
central Lie algebras are equal.

\emph{Reduction to a common Levi subgroup.} For a general element $s$
of finite order use again the fixed position of the lift in the
alcove. The construction of the pinning still applies. For instance,
in odd unitary degree the coordinates have middle entry one and a
negative block of even size. Use the matrix $B$ of
\S\ref{iis:weilcoordinate} on this block and the identity on its
complement, with $n_-$ the size of the negative block and $n_+$ the
size of its whole complement. For the subsystem use the induced positive roots.
On the positive block the simple roots are paired, on the negative
block the middle simple root vector is fixed by the alternating form,
and all the other eigenvalue blocks are exchanged. This gives the
pinning by transport. With no negative block use the original
involution. In the calculation for orthogonal orbits the proof for a
fixed root did not depend on the face.

Put $C=Z_J(\Phi)$ and choose a maximal torus $L$ of $Z_C(s)^\circ$.
Conjugate it into $T_J$ by $D$, and make a generic integral direction in
$L$ dominant for $D$. Its transforms under the pinned action are
dominant and conjugate by $D$, since the parameter centralizes the
direction, so the direction is fixed. Move it to the dominant chamber
of $J$ by an invariant Weyl representative, using the unique shortest
transporter modulo the stabilizer of the dominant image, and transport
the positive system of $D$ by the same pinned representative. For
$J_M=Z_J(L)$ and $D_M=Z_D(L)$ this gives rational Levi subgroups of the
parameters with
\[
  D_M=Z_{J_M}(s)^\circ,\qquad
  (Z(J_M)^\Delta)^\circ=(Z(D_M)^\Delta)^\circ=L .
\]
Indeed the two centralizers of the direction are the indicated Levi
subgroups, and the components of the parameter lie there because they
preserve the direction. The connected centralizer of the parameter of
$H$ inside $D_M$ is $L$, by maximality. Both fixed connected centers
contain $L$ and centralize this parameter. The equality for the
connected centralizer of $s$ follows on root spaces.

Let $M_*$ be the corresponding Levi subgroup of the simply connected
cover of the dual group. The characters of its quotient by the derived
group have as basis the fundamental weights at the omitted nodes.
These are permuted, so the fixed quotient torus is connected. The fixed
connected center of $M_*$ surjects onto it, by surjectivity on
invariant Lie algebras. Correct the covering point by a fixed central
torsion point to obtain a fixed lift in $(M_*)_{\rm der}$ itself. To move
it into the alcove of the Levi subgroup one can again use a
representative fixed by the pinned action. Indeed the transporters form
one coset of the Weyl group of its connected centralizer in the cover,
and prescribing the positive systems of the centralizing roots selects
one representative. The two pinnings can then be aligned as above. The
restriction of the $L$-embedding to $M$ is allowed, by the calculation
for a change of the $L$-embedding. Thus the identity already proved
applies in $M$.

Finally we verify that induction gives the required orderings and
factors. Write $g_\gamma$ for the descent of the torus being tested and
$\delta_\gamma$ for its pinned part. On each side the indices in the
normalized formula for a fixed flag are
\[
 W(D_M)v\ \in W(D_M)\backslash W,\qquad
 v g_\gamma v^{-1}\in W(D_M)\delta_\gamma
                               \quad\text{for every }\gamma .
\]
Factoring the coset first through $W(D)$ gives an ordering and a
rational flag of the type of $H$. Factoring it first through $W(J_M)$
gives a rational flag of $G$ and an ordering in its Levi subgroup.
Indeed the geometric flags containing the torus correspond to the Weyl
cosets, and rationality is exactly the invariance of these cosets.
Transport to a standard pair is unique up to the Levi subgroup. In
particular flags giving conjugate points still enter separately. Use
the two pinnings restricted to their Levi subgroups. The Weyl parts of
the splittings now lie in the Weyl groups of the Levi subgroups, so they
have only inversions in the Levi subgroups. The roots outside the Levi
subgroup are asymmetric, since the nonzero sign on the defining
invariant direction is preserved; use trivial root characters there.
The splitting pairing in \eqref{iis:pinphase} restricts to that of the
Levi subgroup, and the two corrected torus representatives use the
restricted $L$-embedding. The remaining absolute determinants in the
formulas for flags are the relative half discriminants. This proves
commutation with normalized induction on regular values. The character
on each side is induced, by the branching calculation above. This
proves (i).
\end{proof}
\space

\subsection{The local calculation at the flag places}
\label{iis:flagsection}

At a flag place the test is by vectors fixed by the pro-unipotent
radical of an Iwahori subgroup, on which the Iwahori subgroup acts by a
prescribed character. The flag factor \eqref{iis:Yflag} stands for
these vectors in a whole $L$-packet, weighted by the characters of the
enhancements. This subsection proves that identity: at a place with
unipotent inertia it is Proposition~\ref{iis:flagcharacter}, and at a
fresh place with regular tame inertia, where the factor is one, it is
Lemma~\ref{iis:localregular}(iii). The proof of the proposition treats
each exponent of the Borel Jacquet module
separately, that is, it computes the Iwahori character with the
ordering of the torus character retained.

Let $K$ be a local function field whose residue field has $r$
elements, and let $G$ be a quasi-split unramified group over $K$ with
a pinning. Write $I$ for the Iwahori subgroup of the pinning, $I^+$
for its pro-unipotent radical and $B=TN$ for the rational Borel
subgroup of the pinning, so that $I/I^+$ is the group of points of
the residue torus. On the dual side write $J$ for the dual group,
$\delta$ for the pinned automorphism of $J$ by which Frobenius acts,
$W$ for the absolute Weyl group and $W^\delta$ for the rational Weyl
group. We use the arithmetic Frobenius convention of
\eqref{iis:Yflag} and the matching convention for reciprocity on
tori. By a character $\theta$ of $I/I^+$ we mean the character itself,
not its $W^\delta$-orbit; the $(I,\theta)$-space of a representation
$\pi$ is the subspace of $\pi^{I^+}$ on which $I$ acts by $\theta$.

\begin{lemma}\label{iis:localregular}
Let $\pi$ be an irreducible smooth representation of $G(K)$, let
$\theta$ be a character of $I/I^+$ and let $r_B\pi$ be the normalized
Jacquet module.
\begin{enumerate}[(i)]
\item The $(I,\theta)$-space of $\pi$ injects, $T(\mathcal O)$-equivariantly,
into the subspace of $r_B\pi$ on which $T(\mathcal O)$ acts by
$\theta$. In particular, if it is nonzero, the cuspidal support of
$\pi$ is a character of $T(K)$ whose restriction to $T(\mathcal O)$
is a $W^\delta$-conjugate of $\theta$.
\item For $\theta=\one$ one has $\dim\pi^I=\dim(r_B\pi)^{T(\mathcal O)}$.
\item Suppose that $J$ is adjoint. Let $\theta$ be one of the regular
tame characters of Lemma~\ref{iis:simultaneous}, with trivial
stabilizer in $W$, and let $\Phi$ be a bounded $L$-parameter whose
restriction to inertia is given by $\theta$. Then the $L$-packet of
$\Phi$ consists of the member with trivial enhancement, and its
$(I,\theta)$-space is a line.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $a\in T(K)$ be a translation strictly contracting $N$. The
double coset operator $T_a=[I^+aI^+]$ acts invertibly on
$\pi^{I^+}$. Indeed, in the pro-$p$ Iwahori--Hecke algebra
\cite{piVig} the quadratic relation of the operator of a lift of a
simple affine reflection has as constant term a nonzero power of $r$
times a unit of the group algebra of the residue torus, so these
operators are invertible; a reduced expression of $a$ in simple
affine reflections and an element of length zero, together with the
braid relations, writes $T_a$ as a product of invertible operators.
For $v\in\pi^{I^+}$ the vector $\pi(a^j)v$ is fixed by
$I^+\cap N^-$ and by $I^+\cap T$, so by the Iwahori factorization
its $I^+$-average is its average over $I^+\cap N$, and this average
is a nonzero multiple of $T_a^jv$. It equals $\pi(a^j)$ applied to
the average of $v$ over $a^{-j}(I^+\cap N)a^j$. If $v$ lies in the
kernel of the Jacquet quotient, this last average vanishes for large
$j$, because these subgroups exhaust $N$; then $T_a^jv=0$ and $v=0$.
This proves the injectivity, and the map commutes with the action of
$T(\mathcal O)$.

If the $(I,\theta)$-space is nonzero, so is $r_B\pi$. An irreducible
quotient $\chi$ of $r_B\pi$ gives, by Frobenius reciprocity, an
embedding of $\pi$ into the normalized principal series $i_B\chi$,
and the geometric lemma, compatible with the action of
$T(\mathcal O)$, shows that the exponents of $r_B\pi$ are
$W^\delta$-conjugates of $\chi$. This is the second assertion of (i).

(ii) If $r_B\pi$ has no unramified exponent, both sides vanish by
(i). Otherwise $\pi$ embeds as above into $i_B\chi$ with $\chi$
unramified. On $i_B\chi$ both dimensions equal $|W^\delta|$: the
Iwahori-fixed vectors by the Bruhat decomposition
$G(K)=\coprod_{w\in W^\delta}B(K)wI$, the $T(\mathcal O)$-fixed
vectors of the Jacquet module by the geometric lemma. Both functors
are exact, and by (i) the first dimension is at most the second on
every subquotient of $i_B\chi$. Since the totals agree, equality
holds on each subquotient, in particular on $\pi$.

(iii) Since the tame inertia value $t$ is regular, its centralizer is
the torus, the tame relation places Frobenius in the torus on the
component of ${}^LG$ given by $\delta$, and the nilpotent part of the
parameter, which commutes with $t$, is zero. The centralizer of the
parameter in $J$ is then the fixed torus of $\delta$. It is
connected, because $J$ is adjoint and $\delta$ permutes the simple
roots, a basis of the character lattice. Thus the enhancement
is trivial. The parameter corresponds to a character $\chi$ of
$T(K)$, unitary because $\Phi$ is bounded, whose restriction $\theta$
to $T(\mathcal O)$ is already regular. By Frobenius reciprocity and
the geometric lemma the endomorphism algebra of $i_B\chi$ is
one-dimensional, and since $i_B\chi$ is unitary, hence semisimple,
it is irreducible. Its $L$-parameter is $\Phi$ by
Theorem~\ref{pi:ordinary}. Finally, a vector of the $(I,\theta)$-space
of $i_B\chi$ is supported, in the Bruhat decomposition, on the double
cosets $B(K)wI$ with $w\theta=\theta$, that is, on $B(K)I$ alone, so
this space is a line.
\end{proof}

\subsubsection{The character at a torus ordering}

From now on $G$ is semisimple and simply connected, so that $J$ is
adjoint. Consider a bounded $L$-parameter whose restriction to inertia
is unipotent, in its Deligne form $(z,e)$: $z\in J\delta$ is the image
of arithmetic Frobenius in the semisimplification, and $e\in\mathfrak j$
is the nilpotent Deligne operator, with $\Ad(z)e=re$. Let
\[
  C=Z_J(z,e),\qquad A=\pi_0 C,\qquad
  X=\{B'\in\mathcal B^z\mid e\in\Lie R_uB'\},
\]
where $\mathcal B$ is the variety of Borel subgroups of $J$.

The group $C$ is the centralizer of the bounded parameter, so the
enhancements are the irreducible representations of $A$. Indeed,
write $z=uh$ with $u$ bounded and commuting with an
$\mathfrak{sl}_2$-triple through $e$, and $h$ the value of its
grading cocharacter at $r^{1/2}$. The Zariski closure of the group
generated by $z$ contains $u$ and the grading torus separately: a
character of the closure of $\langle u\rangle$ times the grading torus
that is trivial on $z$ has absolute value one on the grading, hence
is trivial there, and then it is trivial on the closure of $\langle
u\rangle$. Thus $C$ fixes $u$, $e$ and the grading, and therefore the
whole triple, because the centralizer of $e$ in $\mathfrak j$ lies in
the weights $\ge0$ of the grading. The action of $C$ on the
cohomology of $X$ factors through $A$.

For $B'\in\mathcal B^z$ the element $z$ acts on the torus
$B'/R_uB'$, and its class modulo $(1-\delta)T$ is an unramified
character of $T(K)$, the \emph{Cartan class} of $B'$. Fix an
unramified character $\xi$ of $T(K)$ over the semisimple class of $z$,
as a character and not up to $W^\delta$, and let $X_\xi\subset X$ be
the flags with Cartan class $\xi$. We take the Borel subgroup of the
Jacquet functor to be opposite to the inducing Borel subgroup of
\eqref{pi:free-induction-1}. Thus, with $z$ in the arithmetic
convention, the Cartan class is evaluated at geometric Frobenius
through $z^{-1}$. For instance, a positive logarithm of rank one in
the flag has root ratio $r$ on $z$, and the corresponding exponent
of the normalized Jacquet module on the simple coroot at a
uniformizer is $r^{-1}$.

\begin{proposition}\label{iis:flagcharacter}
Let $\pi_\eta$ be the member of the $L$-packet of $(z,e)$ with
enhancement $\eta\in\operatorname{Irr}A$, and let $[r_B\pi_\eta:\xi]$
be the multiplicity of $\xi$ in the normalized Jacquet module,
counted with generalized eigenspaces. For every $a\in C$ of finite
order,
\begin{align}
 \sum_\eta\tr\eta(a)\,[r_B\pi_\eta:\xi]
              &=\chi_{\rm top}(X_\xi^a),\label{iis:orderedflag}\\
 \sum_\eta\tr\eta(a)\dim\pi_\eta^I
              &=\chi_{\rm top}(X^a).\label{iis:localflag}
\end{align}
Both identities also hold with $\eta^\vee$ in place of $\eta$. If
$e=0$ and $a$ has a lift to the simply connected cover of $J$ fixed
by a lift of $z$, the right side of \eqref{iis:localflag} is
$|W^\delta|$.
\end{proposition}
\begin{proof}
We compute, for one character $\xi$, the fiber of one induced
projective at the point $e$ in two ways: spectrally, where it is the
sum \eqref{iis:openingfiber} of the dual enhancements with the
multiplicities $[r_B\pi_\eta:\xi]$, and geometrically, where its
class is the Hodge--Euler class of the smooth projective variety
$X_\xi$. Comparing traces gives \eqref{iis:orderedflag}, and summing
over $\xi$ gives \eqref{iis:localflag}.

\emph{The induced projective.} The unramified block of $T(K)$,
completed at $\xi$, is the category of modules over the group
algebra of the lattice $T(K)/T(\mathcal O)$ completed at $\xi$. Let
$P_\xi$ be this completed algebra, a free module of rank one. Since
the unipotent radical of a torus is trivial, $P_\xi$ is the generic
projective at $\xi$, and its framed module is the free module over
the equation algebra \eqref{pi:incidence-tests-1}. Its normalized induction from the opposite
Borel subgroup is a finite completed projective in which the
projective cover of an irreducible $\pi$ occurs with multiplicity
$[r_B\pi:\xi]$: by second adjointness its $\Hom$ into $\pi$ is the
$\Hom$ from $P_\xi$ into the normalized Jacquet module of $\pi$,
which is exact in $\pi$ and has dimension the generalized
multiplicity of $\xi$. Finiteness and the passage to the completed
block follow as in \S\ref{pi:free-induction-s3}, from commutation
with sums and the finiteness of the map from the torus to the block.
We work on the trivial class of the torus. There
\eqref{pi:filtered-induction-4} identifies geometric induction after
extension by zero with extension by zero of normalized induction,
since the Newton point is zero; by the completed compact
construction of \S\ref{pi:open-projectives-s3} this applies to the
projectives as well.

\emph{The spectral fiber.} Write $H=Z_J(z)$ and
$E=\mathfrak j^{\Ad z=r}$, and use the equation algebra
\eqref{pi:incidence-tests-1} for the action of $H$ on $E$, with
geometric Frobenius inverted as above. The $H$-orbit of $e$ is open
in $E$, because $[\Lie H,e]=E$ by the raising calculation of
\S\ref{iis:graphtrace}. Over this open orbit the framed module of the
induced projective is free over the stabilizer matrices, with fiber
at $(e,0)$ over the equation algebra
\begin{equation}\label{iis:openingfiber}
                    \bigoplus_\eta
                 (\eta^\vee)^{\oplus[r_B\pi_\eta:\xi]}
                          \quad\text{in degree zero}.
\end{equation}
Indeed, Theorem~\ref{pi:open-projectives-result2}, applied to the
projective cover of each $\pi_\eta$, gives the summand of $\eta$.
Equivalently, over this open the calculation at a maximal orbit in
\S\ref{pi:endpoint-recognition-s3} gives the free module with the
multiplicities of the standard modules, and over the open orbit the
standard modules are the tempered irreducible representations
themselves; this explains both the degree and the use of the
equation algebra for the fiber. There is no correction by a central
weight, since we are on the trivial class.

\emph{The flags of Cartan class $\xi$.} We compute the same fiber by
Proposition~\ref{pi:free-induction-result1}, with trivial coefficient
on the free torus module. Choose $B'\in\mathcal B^z$ of Cartan class
$\xi$, conjugated so that $z$ normalizes a maximal torus of $B'$, and
put $P=H\cap B'$ and $E_-=E\cap\Lie R_uB'$. The $z$-fixed flags of
Cartan class $\xi$ form exactly $H/P$. Indeed, a semisimple element
preserving a Borel pair modulo the unipotent radical can be moved into
the torus by an element of the radical: the obstruction lies in the
first cohomology of the diagonalizable closure of the element with
coefficients in the successive quotients of the radical, which
vanishes by linear reductivity. What remains is the Cartan class,
taken modulo $(1-\delta)T$ in the dual torus. Hence two flags with the
same Cartan class are conjugate under $H$, also when $\delta\ne1$.
The finitely many Cartan classes give disjoint closed pieces of
$\mathcal B^z$, by the quotient map to the torus and the Weyl action.

\emph{The geometric fiber.} Consider the smooth variety
\[
             \widetilde E=H\times^P E_-\ \xrightarrow{b}\ E,\qquad
                   [k,u]\longmapsto\Ad(k)u .
\]
The map $b$ is proper, since $\widetilde E$ is closed in
$H/P\times E$, and it is smooth over the open orbit of $e$, because
it is surjective on the tangent spaces of the orbit. Its fiber at
$e$ is $X_\xi$, which is therefore smooth and projective. The
complex of \eqref{pi:free-induction-1} is the pushforward of the
derived zero locus on $\widetilde E$ of the infinitesimal action of
the universal matrix $Y\in\Lie H$. Indeed, the horizontal part of
this equation on $H/P$ cuts out, transversally, the condition that
$Y$ lie in the parabolic at the moving point. At the base point the
remaining algebra is
\[
 k[\Lie P,E_-]\otimes\Lambda(E_-^\vee[1]),
                        \qquad d\epsilon=Y u ,
\]
where $Yu$ is the infinitesimal action of $Y$ on $u\in E_-$. This is
exactly the nonpositive algebra of that formula, because the
$r$-eigenspace of $\Ad(z)$ on the Lie algebra of the torus is zero.
Its map from the equation algebra on $E$ is induced by $db$: after
the horizontal equations are eliminated, the vector field on $E$
restricts to the vertical one.

Over the open orbit one can eliminate the equation on $E$ first. As
$db$ is surjective there, its quotient equation is the pullback of
the transverse part of the action equation on $E$, and the remaining
vector field is relative to the resulting bundle of stabilizers;
this is the relative tangent exact sequence applied to the two
Koszul complexes, in each local splitting. Take the fiber at $(e,0)$
over that bundle by proper derived base change. The relative vector
field becomes zero, so the class of the fiber is
\[
                 \sum_{i,j}(-1)^{i+j}
                        [H^j(X_\xi,\Omega^i)].
\]
The eliminations may be carried out before the flat completion of
the invariants, since the fiber is taken at matrix zero, and the
result depends only on the class and not on the local splittings.
By the Hodge decomposition and the Lefschetz formula for
automorphisms of finite order, the trace of $a^{-1}$ on this class
is $\chi_{\rm top}(X_\xi^a)$. Comparison with
\eqref{iis:openingfiber} proves \eqref{iis:orderedflag}. Since $X$
is the disjoint union of the $X_\xi$ over the characters $\xi$ in the
$W^\delta$-orbit, summation and Lemma~\ref{iis:localregular}(ii) give
\eqref{iis:localflag}. The version with $\eta^\vee$ follows because
$a$ and $a^{-1}$ have the same fixed points.

\emph{The case $e=0$.} Here $X=\mathcal B^z$. By Steinberg's theorem
\cite[Theorem~8.1]{iisSteinberg} the fixed group of the lifted semisimple automorphism of the simply
connected cover is connected, so $a\in H^\circ$ and $a$ acts
trivially on the cohomology of $\mathcal B^z$. Since $z$ is
semisimple, conjugation by $z$ is a semisimple automorphism of $J$, so
it stabilizes a Borel pair \cite[Theorem~7.5]{iisSteinberg},
\cite[\S1.1]{piKS99}. Conjugate that pair to the pinned pair, with
maximal torus $T_J$. Then $z\in T_J\delta$, so $z$ acts on $T_J$ by $\delta$ and the torus
$(T_J^\delta)^\circ$ centralizes $z$. This torus contains a regular
cocharacter, the sum of all the positive coroots, which is fixed by
$\delta$ and pairs to two with every simple root. Hence it acts on
$\mathcal B^z$, and its fixed points there are the Borel subgroups
containing $T_J$ that are fixed by $z$. These are the conjugates of
the pinned Borel subgroup of $J$ by representatives of the elements
$w\in W$ with $\delta(w)=w$. Taking fixed points under this torus
preserves the Euler characteristic, so $\chi_{\rm top}(X^a)=|W^\delta|$.
\end{proof}

\begin{lemma}\label{iis:genericflag}
The member $\pi_{\one}$ of the $L$-packet of $(z,e)$ with trivial
enhancement has nonzero Iwahori-fixed vectors.
\end{lemma}
\begin{proof}
The unramified principal series with the semisimple parameter of
$(z,e)$ has a generic constituent, by the open Bruhat cell, and by
Theorem~\ref{pi:bounded-translation}(ii) and
Theorem~\ref{pi:ordinary}(vi), applied to the socle of the Whittaker
induction with this parameter, this constituent is $\pi_{\one}$. Its
cuspidal support is therefore the unramified character of the torus,
up to Weyl conjugacy, so by the uniqueness of cuspidal support
$\pi_{\one}$ embeds in a principal series of this kind and has a
nonzero unramified torus Jacquet module. Lemma~\ref{iis:localregular}(ii)
gives the assertion.
\end{proof}
\space

\subsection{The principal identity and subtraction}\label{iis:principal}

The stable expansion \eqref{iis:closedidentity} writes the automorphic
side of a complete fiber as a principal term $\mathcal P_G$ on $G$ plus
transfers of the principal terms of proper endoscopic groups. This
subsection identifies $\mathcal P_G$. We state its expected value, the
principal identity \eqref{iis:principalvalue}; we show that the terms
at the identity always give this value up to the Euler dimensions
$a_i$ (Lemma~\ref{iis:identitypart}); and we deduce that, once the
principal identity holds for the proper groups, the two sides differ
by a multiple of the product dimension vector (Lemma~\ref{iis:subtraction}).
Lemma~\ref{iis:graphmean} computes the two reference means on a group
with a central quotient, in terms of its simply connected factors.

For a complete fiber, with members $i$, write
\[
    \mathscr X_{i,x}(s)=\boxtimes_{v\in P}X_{x_v,\Phi_{iv}}(s),\qquad
    \mathscr X_i(s)=\mathscr X_{i,0}(s),\qquad
    a_i=\tr_{\rm alt}(1\mid A_i^\bullet),
\]
where $X_{x_v,\Phi_{iv}}(s)$ is the virtual character at $s$ and
$A_i^\bullet$ the graded generic measurement of
\S\ref{iis:orderedtrace}, so that $a_i$ is the Euler dimension of
$A_i^\bullet$. The \emph{principal identity} of the fiber is
\begin{equation}\label{iis:principalvalue}
                    \mathcal P_G=\sum_i\frac{\mathscr X_i(1)}{|\widetilde S_i|}.
\end{equation}
Here $\widetilde S_i=Z_J(i)/Z$ is the centralizer modulo the \emph{connected}
fixed center $Z=(Z(J)^\Delta)^\circ$, as in \eqref{iis:pairweights},
so that $|\widetilde S_i|=c_G|S_i|$.

\begin{lemma}\label{iis:identitypart}
One always has
\begin{equation}\label{iis:actualprincipal}
                  \mathcal P_G=\sum_i\frac{a_i}{|\widetilde S_i|}\,\mathscr X_i(1).
\end{equation}
\end{lemma}
\begin{proof}
Take $\gamma=1$ in Proposition~\ref{iis:openidentity}, and take for
$p_i$ a linear combination, with coefficients in $k$, of the functions
$s\mapsto\tr_V(s)$ for representations $V$ of $J_{\rm ad}$, as allowed
there, that is one at the identity and zero at the other classes of
the finite list of semisimple elements of $J_{\rm ad}$ that occur.
Such a combination exists because the affine quotient separates these
classes and, by highest-weight triangularity, the regular class
functions are linear combinations of characters. The
image of $s\in S_i$ in $J_{\rm ad}$ is trivial only for $s=1$, since
a central representative in $Z_J(i)$ is fixed by the pinned action.
On the right of \eqref{iis:openedidentity} all the noncentral terms
vanish. Each of the $c_G|Z_*^\Delta|$ central pairs has the given
Hecke eigensystem alone as inverse image, with coefficient one and
the identity as transfer on the quasi-split form with trivial rigid
data; after division by $|Z_*^\Delta|$ they give $c_G\mathcal P_G$.
On the left, at $x=0$, the term of $i$ is $a_i\mathscr X_i(1)/|S_i|$. Dividing
by $c_G$ gives \eqref{iis:actualprincipal}.
\end{proof}

Thus the identity terms determine $\mathcal P_G$ in terms of the Euler
dimensions $a_i$, which are not known individually at this stage.

\begin{lemma}[Subtraction]\label{iis:subtraction}
Suppose that \eqref{iis:principalvalue} holds for the proper inverse
lists. Then on each complete tuple of bounded local parameters the
difference between the automorphic and the arithmetic means is a
multiple of the product dimension vector.
\begin{enumerate}[(i)]
\item On the simply connected group this gives \eqref{iib:difference},
\eqref{iib:twoerrors} and equality in \eqref{iib:onescalar}. If
$N_i=1$ for every $i$, or if every member has a witness and
$\bar w\le d$, the individual means are those of the arithmetic
side and \eqref{iis:principalvalue} holds on this group.
\item On a quasi-split group with a central quotient,
\eqref{iis:principalvalue} holds as soon as the two reference means
agree on each complete tuple.
\end{enumerate}
\end{lemma}
\begin{proof}
In the proper terms of \eqref{iis:closedidentity} insert
\eqref{iis:principalvalue} and use \eqref{iis:neutral}: the virtual
character on the smaller group is evaluated at one, and its transfer
to the ambient group at the corresponding $s$. This applies also to
placements with reducible or induced local parameters. Adjoin the
central terms, using the right side of \eqref{iis:principalvalue} as
their proposed value. By the conjugation argument of
Lemma~\ref{iis:paircount}, the order of the smaller centralizer modulo
the connected fixed center is $|\Stab_{\widetilde S_i}(sZ,a)|$. Summing over the
placements with their multiplicities and dividing by $|Z_*^\Delta|$
as in \eqref{iis:pairweights} gives
\[
       \sum_i\frac1{|\widetilde S_i|}\sum_{sZ\in \widetilde S_i^+}\mathscr X_i(s)
                =\sum_i\frac1{|S_i|}\sum_{s\in C_i}\mathscr X_i(s),
\]
which is the arithmetic translated mean, by orthogonality of the
character twists. The automorphic expression differs from it only in
the central terms, and by Lemma~\ref{iis:identitypart} its excess is
\begin{equation}\label{iis:dimerror}
                   \sum_i\frac{a_i-1}{|S_i|}\,\mathscr X_i(1).
\end{equation}
In particular no description of the space of stable distributions on
an induced packet is needed.

The irreducible characters are linearly independent on the common
regular charts, by Lemma~\ref{iit:cutoff}(i) applied in each
variable. By Theorem~\ref{pi:ordinary}, distinct tuples of
$L$-parameters have disjoint supports, and all the members of one
tuple are retained, including those with coefficient zero on the
automorphic side. On the tuple $Q$ the excess is therefore $c_Q$
times the product dimension vector, with
\[
                   c_Q=\sum_{i\in Q}\frac{a_i-1}{|S_i|}.
\]
The coefficient $c_Q$ is read on the generic product, which has
dimension one on each factor and occurs in exactly one row. This
proves the first assertion and (ii): if the reference means agree,
every $c_Q$ vanishes, hence so does \eqref{iis:dimerror}, and
\eqref{iis:actualprincipal} becomes \eqref{iis:principalvalue}.

On the simply connected group the first assertion is
\eqref{iib:difference}. Evaluating at the unit row and using the
regular representation of $D_Q$, as in \eqref{iib:regularcost}, gives
\[
 \bar w-d=\sum_Q c_Q,\qquad
 c_Q=\sum_{i\in Q}\frac{N_i-1}{b_i}
       =\sum_{i\in Q}\frac{\dim V_i-1}{b_i h_i}.
\]
Since $K_i\subset C_i$, one has $N_i\le\dim V_i$; so $N_i=1$ implies
$\dim V_i\ge1$, and a witness also gives $\dim V_i\ge1$. In the first
case of (i) every $c_Q$ vanishes by the first expression. In the
second, every $c_Q$ is nonnegative by the second expression, and their
sum $\bar w-d$ is not positive, so again every $c_Q$ vanishes. In both
cases the second expression gives $\dim V_i=1$ for every $i$. Then
$N_i\le1$, and the first expression gives $N_i=1$ individually. Each line $W_i^{C_i}$ is then trivial on $C_i$, which
gives the arithmetic mean on every row. The excess vanishes, proving
\eqref{iis:principalvalue}.
\end{proof}

\begin{corollary}[Occurrence and positivity]\label{iis:occurrence}
Work on the quasi-split simply connected group over the inducing
field, before any central projection, at trivial Arthur homomorphism.
Each member $i$ of a complete fiber has a witness. Suppose in addition
that the principal identities on the proper inverse lists hold.
Then $c_Q\ge0$ on every tuple of local parameters. In particular,
on a singleton with $S_i=C_i$,
\begin{equation}\label{iis:positiveexcess}
                  N_i-1=(\dim V_i-1)/h_i\ \ge 0 .
\end{equation}
On a finite union of complete fibers it suffices to bound one
nonnegative weighted sum of the automorphic means by the corresponding
arithmetic sum, provided that on each tuple some row has positive
weight. Such a bound gives $\dim V_i=N_i=1$ for every member.
\end{corollary}
\begin{proof}
The dual group is adjoint. The centralizer is finite by ellipticity,
and the identity component of the Zariski closure is reductive.
By \S\ref{iia:weights} the parameter is defined over a finite
coefficient extension. Its defect is zero and its projection to the
abelianization of the connected dual is trivial. Thus
Proposition~\ref{iia:criterion} gives continuity on the arithmetic
fundamental group of a good open $U$. The Weil image is dense in
the extended image, so neither the closure nor the centralizer
changes. Shrink $U$ so that both the
group and the parameter are unramified there. The group is absolutely
almost simple over the inducing field. Liu
\cite[Theorem 25.7, pp.~525--526]{iibLiu} gives
\begin{equation}\label{iib:liuocc}
                  (\cD_i^{\cusp})^{\prod_{v\in U}G(\mathcal O_v)}
                       \ne 0 .
\end{equation}
Indeed, the degree lattice is zero and there is only one rational
form in the locally trivial sum. The common excursion eigenvector
belongs to the indicated generalized eigenspace by the extra argument
equal to one in \eqref{iia:closed} and Proposition~\ref{iia:primary},
with the same geometric Frobenius convention.

Take a constituent for each member. If needed, use
\S\ref{iia:localpoint} and Theorem~\ref{pi:ordinary} for its central
character. Form the complete lists of \S\ref{iib:tworef} with all
nonspherical places included, and then add the required twists.
Theorems~\ref{pi:ordinary} and~\ref{pi:joint-result} and
Corollary~\ref{iib:emptyrow} place each constituent on one of these
lists. The witness is taken before imposing any flag test. Its row
is trivial on $K_i=C_i\cap\ker j_i$, so $\dim V_i\ge1$. We have
used no specification of a local enhancement.
By Lemma~\ref{iis:subtraction},
\[
 c_Q=\sum_{i\in Q}\frac{\dim V_i-1}{b_i h_i}
     =\sum_{i\in Q}\frac{N_i-1}{b_i}.
\]
The first expression proves positivity, and on a singleton we get
\eqref{iis:positiveexcess}. For weights $u_{Q,\eta}$ the excess of the
weighted sum is
$\sum_Q c_Q\sum_\eta u_{Q,\eta}\dim\eta$.
The bound forces every $c_Q$ to vanish. The first expression then
gives $\dim V_i=1$, and the second, since $N_i\le\dim V_i$, gives
$N_i=1$ for each $i$.
\end{proof}

\begin{lemma}[The reference means on a central quotient]\label{iis:graphmean}
Take one member of a quasi-split fiber with the presentation of
\S\ref{iib:graph}, and write $N_j$ for the translated totals on the
simply connected factors of $U$, over their inducing fields. The
reference means at this member on the graph $H_i$ of $G_i$, on the
automorphic and the arithmetic side respectively, are
\begin{equation}\label{iis:graphnumbers}
                  \frac{\prod_j N_j}{|X_i|},\qquad\frac1{|X_i|},
\end{equation}
with all central torsors used in the torus comparison. The first
formula also holds with an additional probability average over the
changes of generic datum at the places of $P$.
\end{lemma}
\begin{proof}
\emph{The tests.} In \eqref{iib:graphformula} take $V_r$ on $M$ with
its multiplication action for $r={\rm aut}$ and its arithmetic action
for $r={\rm ar}$. Let $D_0=M/U$ be the induced torus, and put
\[
           L_r=(V_r^{K_U^P})_{N_P,\chi_P},
\]
the hyperspecial invariants of $U$ outside $P$ followed by the
generic coinvariants at $P$. These spaces are finite-dimensional, by
the finiteness of the local lists and Proposition~\ref{iid:tails}. At
each good place the invariants under $K_{U,v}$ and under $K_{M,v}$
coincide on the given $M$-summand. Indeed, a character of the compact
quotient appearing on the former extends from $D_0(\mathcal O_v)$ to
$D_0(F_v)$, and twisting it off makes the vector spherical, by
surjectivity on integral points, which follows from smooth lifting
and Lang's theorem. The semisimple parameters before and after the
twist are both unramified, so injectivity of $\widehat D_0\to\widehat M$
and reciprocity for tori make the twisting character unramified. The
integral graph lies over the two integral groups and contains
$K_{U,v}$, the aligning torus character is unramified there, and the
map to the integral points of $G_i$ is onto because its kernel is
induced. Consequently these are exactly the tests on the graph. The
unipotent radicals are identified by the central maps, and the
idempotents of the finite multiplier groups commute with all these
tests and quotients.

\emph{The isotypic components.} For $\gamma\in X_i^\vee$ choose a
character twist $m$ in $M$ with $y(m)=\gamma(y)^{-1}$ for $y\in X_i$.
To do so, extend $\gamma$ to $Y$ and evaluate on the induced torus
$D_0$ outside $P$: a character trivial there is trivial on the
product of the local groups at $P$, by weak approximation, since it
is trivial on rational points. Finite duality gives surjectivity,
and the twists lift to $M$ through its induced center or the simply
connected kernel on local points; they can be taken of finite support
and trivial at $P$. By the covariance in \eqref{iib:graphformula},
$V_r(m)$ carries the invariant part with the correspondingly
translated spherical test onto the $\gamma$-isotypic part
$L_r[\gamma]$, and the torus line contributes one. The frequency group
of this member is exactly $X_i$: \eqref{iib:defect} identifies its
reduced centralizer with $b^{-1}(X_i)$, and the kernel of the
obstruction is $\ker b$, by \eqref{iis:inj} applied to the torus of
the covering group, where the connecting homomorphism is, up to the
common inversion, the central commutator defining $b$. Thus each
isotypic component is counted once, and we divide by $|X_i|$.

\emph{The two dimensions.} For the graph of $U$ itself this
calculation, \emph{before} the division, gives
$\dim L_{\rm aut}=\prod_jN_j$, by the product decomposition and the
identification of restriction of scalars, and $\dim L_{\rm ar}=1$,
because only the generic and spherical lines survive and their joint
character is trivial on $\ker b$, by the calibration and
\eqref{iib:raw}. A different lift to $M$ is a twist by a torus
character, invisible on these tests, since the places of $P$ are
common. A change of generic datum lifts to $M$ through its induced
center and permutes the isotypic components by the same covariance.
This proves \eqref{iis:graphnumbers}.
\end{proof}

\paragraph{Averaging over generic data alone.}
The proof shows more: the average over the generic data \emph{alone},
with spherical tests and no character twists outside $P$, already
gives \eqref{iis:graphnumbers}, provided the places of $P$ detect the
full multiplier group. To arrange this, enlarge $P$ by finitely many
good places evaluating onto $Y^\vee$, which is possible by
\S\ref{iis:detect}. When a place passes from outside $P$ into $P$,
the spherical and the generic lines of an unramified bounded
parameter have the same character on the matched packet, by
Proposition~\ref{pi:spherical-prop} and Theorem~\ref{pi:ordinary}(vi).
More explicitly, the component group is detected by the Frobenius
commutator on the simply connected dual cover, because the centralizer
there is connected in the split case, and by the same fixed-point
argument for a pinned component; thus the generic member for the
hyperspecial datum is the spherical one. The common measurement on
the enlarged list therefore has the same totals. At the new places of
$P$ lift the changes of datum to $M$ in the Borel torus. They evaluate
onto $X_i^\vee$, and the uniform probability on the adjoint torus
quotient pushes forward to the uniform probability on $X_i^\vee$,
while the elements coming from the group itself evaluate trivially on
$X_i$, by the definition of the graph. The reference average on this
list is therefore again \eqref{iis:graphnumbers}.
\space

\subsubsection{The classical groups}\label{iis:classicalbase}

For the classical starting values in \S\ref{iis:properlists} we use
only the comparisons without an inserted multiplier. On a group with
torus quotient we take the reference mean of
Lemma~\ref{iis:graphmean}.

\begin{proposition}\label{iis:classicalnumber}
Let $G$ be a quasi-split simply connected group of type $A$, $B$, $C$
or $D$ over its inducing field, split or unitary in type $A$, and in
type $D$ with a pinned action fixing the node of the vector
representation. Then $N_i=1$ for every elliptic member of every
complete fiber with trivial Arthur homomorphism.
\end{proposition}
\begin{proof}
In split type~A use Theorem~\ref{iib:split} with Jordan blocks of
length one, and in type~C use Proposition~\ref{iit:puretrace} on the
symplectic group. By Corollary~\ref{iib:generic} the reference joint fiber is the
trivial line. The translates in \S\ref{iib:tworef} give the
characters $\beta$ of $B_i$, up to simultaneous inversion.
The Arthur sign is trivial. Thus
\[
 N_i=\sum_{\beta\in B_i^\vee}\dim\Hom_{S_i}(\beta,\one)=1 .
\]

In outer type~A take the quasi-split unitary group $H$, and in
types~B and~D the quasi-split spinor similitude group $H$, using the
fixed vector node in type~D. In each case $H_{\rm der}=G$. The kernel of
$\widehat H\to\widehat G$ is dual to $H/G$, the norm-one torus or
$\mathbb G_m$, respectively. As in Lemma~\ref{iib:lift}, lift the
Weil part setwise to the simply connected cover of $\widehat G$.
Push the finite central defect into this dual torus and cancel it by a
finite-image torsion cochain using Lemma~\ref{iib:toruslift} on a
sufficiently small open curve. The lift has finite abelian projection
over the identity component. It remains pure by the central isogeny
to the product of the adjoint group and the abelianization, and
elliptic by the identification of derived Lie algebras. Use compatible
central lattices and the graph of $H$ in the enlargement of
\S\ref{iib:graph}. The induced center is required on the enlargement
only.

For this lift apply Proposition~\ref{iit:puretrace} in the unitary
case and Proposition~\ref{iit:spinordinary} in the spinor case, with
the given scalar character. The latter comparison includes nonsquare
scalars and retains the common sign. In type~D the individual
orientation follows as in Step~3 of the proof of
Proposition~\ref{iit:puretrace} and Step~5 of the proof of
Proposition~\ref{iib:classicaltrace}, using Lemma~\ref{iit:lines}
and Corollary~\ref{iib:emptyrow}. These untwisted traces of
Appendix~\ref{iit:main} precede the multiplier comparison.

Enlarge $P$ by good places detecting the multiplier group. The
comparison on $H$ gives equal dimensions after taking spherical
invariants outside $P$ and generic coinvariants at $P$ for each
change of datum. Indeed the graph has the same unipotent radicals,
the aligning torus character is trivial there, and the good-place
tests agree by the proof of Lemma~\ref{iis:graphmean}. Average over
the changes of datum as in the paragraph following that lemma.
There is just one simply connected factor, so \eqref{iis:graphnumbers}
gives
\[
                     \frac{N_i}{|X_H|}=\frac{1}{|X_H|},
\]
where $X_H$ is the graph subgroup of the lift. This proves the
assertion for the given member, without a field descent.
\end{proof}

\subsubsection{Order of the induction}\label{iis:properlists}

The principal identity is proved by induction over the groups that
occur, each time assuming it for the proper groups. On a torus
\eqref{iis:principalvalue} follows from the compact quotient and
reciprocity, as in the proof of Proposition~\ref{iis:stableexpansion}.
For a larger group assume the identity for the proper groups. As soon
as the individual totals $N_j$ on its simply connected factors are
one, Lemma~\ref{iis:graphmean} gives equality on the reference row,
member by member; summing over the members of each tuple and applying
Lemma~\ref{iis:subtraction} gives \eqref{iis:principalvalue} for the
group, including groups with a common central quotient, tori, and
factors permuted by the pinned action. An individual $N_j$ is computed
on the \emph{complete} fiber of its factor over the inducing field of
that factor, and only the prescribed placements are taken in the
inverse list. This determines the order in which the hypothesis of
Lemma~\ref{iis:subtraction} on the proper groups is established.

We list the root systems that occur at fixed lifts. By
Lemma~\ref{iis:paircount}, for a split simple factor one deletes from
its affine diagram the vertex whose affine coordinate at the point of
the alcove is positive; for a nonsplit factor one deletes the orbit of
vertices with positive coordinate and keeps the action on the other
vertices. For the
classical diagrams the result has classical components: a cycle of
type $A$ gives chains, the two forked ends of the orthogonal diagrams
give chains or single forks after deletion, and the two ends of the
symplectic diagram give chains with one end. Over an inducing field
any remaining action has order at most two, and in type $D_4$ it
therefore fixes the vector node after relabeling. Thus
Proposition~\ref{iis:classicalnumber} starts the whole induction. For
the split exceptional diagrams the proper root systems, up to
repetition and written on the dual side, are
\[
\begin{array}{c|l}
 F_4 & B_4,\ C_3+A_1,\ A_2+A_2,\ A_3+A_1\\
 E_6 & A_5+A_1,\ A_2^3\\
 E_7 & D_6+A_1,\ A_7,\ A_5+A_2,\ A_3+A_3+A_1\\
 E_8 & D_8,\ A_8,\ D_5+A_3,\ A_4+A_4,\ A_5+A_2+A_1,\\
     & A_7+A_1,\ E_6+A_2,\ E_7+A_1 .
\end{array}
\]
To read the table: the extended $F_4$ diagram is a chain whose double
edge joins the third and fourth vertices counted from the affine end,
and the extended simply laced diagrams are stars with arms of lengths
$(2,2,2)$, $(1,3,3)$ and $(1,2,5)$ respectively. Deleting the hub
gives the product of the arms. Deleting the vertex at distance $j$ on
an arm of length $l$ leaves $A_{l-j}$ and, on the component of the
hub, shortens that arm to length $j-1$. The vertices with coefficient one
in the highest root give central elements and are omitted.

For an action on $D_4$ transitive on three of the tips, the four tips
of the extended diagram form one fixed tip and an orbit of three;
removing the orbit or the hub gives $A_2$ or $A_1^4$. On the extended
${}^2E_6$ star, deleting the pair of exchanged tips or the pair of
exchanged inner vertices gives $D_5$ or $A_3+A_1+A_1$; the fixed arm
and the hub give a central element, $A_5+A_1$ and $A_2^3$. For
example, after the paired tips are removed the shortened arms have
length one and are still interchanged, and after the two inner
vertices are removed the two isolated factors are defined over the
quadratic field. At each deletion keep the whole invariant lattice,
including any anisotropic central direction. Thus only for split
$E_8$ do the proper fixed lifts require exceptional values, namely on
split $E_6$ and $E_7$, and these are determined first.

In particular, the proper part used in
Proposition~\ref{iis:splitretained} is obtained as follows. On a
fiber with one member, apply the indicator of Corollary~\ref{iis:oneleg}
at an element other than the identity. Only the proper terms of
\eqref{iis:openedidentity} remain. Using \eqref{iis:principalvalue}
there, \eqref{iis:neutral} in the variables at $P$, and
\eqref{iis:pairweights} gives exactly the weighted arithmetic term at
that element. The equality extends from regular tests to the finite
Iwahori and generic measurements, by separating the finite lists with
Lemma~\ref{iit:cutoff}(i). This computation precedes any use of the
total of the fiber. For the split projections at nonzero grading only
proper groups of those projections are needed.
\space

\subsection{Separation of the individual members}\label{iis:individual}

The integral traces of \S\S\ref{iis:graphtrace}--\ref{iis:compacttrace}
are evaluated at the fresh places $L_n$ of Lemma~\ref{iis:simultaneous},
where inertia is regular and every fiber of high order is a singleton.
For dimensions a single comparison on a suitable residual summand
suffices. Positivity recovers every member even if their reductions
coincide (Lemma~\ref{iis:scalarallocation}). For the character of a
retained coefficient we need signed traces at a prescribed prime.
Here we use divisibility (Lemma~\ref{iis:divide}) and selectors
to isolate the individual generalized eigenspace
(Proposition~\ref{iis:splitretained}).

\begin{lemma}\label{iis:divide}
Let $\mathcal O$ be a torsion-free ring of characteristic zero, and
let $z_n\in\mathcal O[\Z/\ell^n]$ vanish at every character of
$\Z/\ell^n$ of order $>\ell^c$, with $c\ge0$ independent of $n$. Here
evaluation at a character takes values in
$R=\mathcal O\otimes_{\Z}\overline{\Q}$, by extension of scalars on
the group ring. Then the augmentation of $z_n$ satisfies
\begin{equation}\label{iis:allocation}
         {\rm aug}(z_n)\in\ell^{n-c}\mathcal O\qquad(n>c).
\end{equation}
The same bound, with a fixed loss, holds after one common clearing of
denominators and with finite extensions of the coefficient field
depending on $n$, in the normalization $v(\ell)=1$.
\end{lemma}
\begin{proof}
Let $h$ be a generator. Every evaluation of $(h^{\ell^c}-1)z_n$ in
$R$ is zero, since the first factor vanishes at the characters of
order at most $\ell^c$ and the second at the others. Evaluation at all
the characters is an isomorphism from $R[\Z/\ell^n]$ onto a product of
copies of $R$, by orthogonality of characters, since $\ell^n$ is
invertible in $R$. Hence $(h^{\ell^c}-1)z_n=0$ in $R[\Z/\ell^n]$. As
$\mathcal O$ is torsion-free, it injects into $R$, so
$(h^{\ell^c}-1)z_n=0$ in $\mathcal O[\Z/\ell^n]$. Thus the coefficients of $z_n$
are constant on the cosets of the subgroup of order $\ell^{n-c}$.
Summing them gives \eqref{iis:allocation}.
\end{proof}

\paragraph{The two normalized means.}
Let $P_{\rm fl}$ be a finite set of earlier flag places, as in
\S\ref{iis:graphtrace}. Write $X_i^\Sigma(P_{\rm fl})$ for the sum of
Proposition~\ref{iis:scalartrace} without fresh places, and put
\[
  x_i(P_{\rm fl})=r_0^{-1} X_i^\Sigma(P_{\rm fl}),\qquad
  y_i(P_{\rm fl})=|S_i|^{-1}\sum_{s\in C_i} Y_i(P_{\rm fl};s),
\]
where $Y_i(P_{\rm fl};s)$ is the product of the flag factors \eqref{iis:Yflag}.
These numbers do not depend on the choice of the family of $r_0$
translates. Indeed, one may take the generic measurements with the
local spaces at $P_{\rm fl}$ expanded into all their irreducible constituents,
and the translations cut out $C_i$ in the sum of their joint matrix
coefficients, by \S\ref{iis:decorations}. Thus $x_i(\varnothing)=N_i/b_i$
and $y_i(\varnothing)=1/b_i$, and these values do not change when $P$
is enlarged by a place at which the parameter is unramified, because
the unramified generic and spherical lines restrict trivially to the
subgroup with fixed lifts. If the generalized eigenspace of $i$ is
zero, its automorphic values are taken to be zero.

Adjoining a set $L$ of further unramified Iwahori places multiplies
both $x_i$ and $y_i$ by
\begin{equation}\label{iis:flagfactor}
                    w_L=\prod_{v\in L}|W^{\delta_v}|.
\end{equation}
Indeed, by Proposition~\ref{iis:flagcharacter} each local insertion
from $C_i$ has this trace on the Iwahori-fixed space, also at the
identity. Using the same family in Theorem~\ref{iib:visible} before
and after enlarging the level proves the assertion for $x_i$ as well,
with any previously imposed flags. By contrast, the flag at a fresh
regular tame place contributes one, by Lemma~\ref{iis:localregular}(iii);
in particular the regular test and the generic test at that place
have the same value.

\begin{lemma}[Specialization of the translated sum]\label{iis:scalarallocation}
Work on a simple factor of one of these types, with the local conditions of
\S\ref{iis:graphtrace}, $P\ne\varnothing$ and no earlier flags.
Suppose the semisimplified residual adjoint representation has no
trivial constituent and the principal identities on the proper
inverse lists hold. Use $L_n$ as in Lemma~\ref{iis:simultaneous}.
If the translated means agree on all rows at one character of
order $>\ell^c$, then $\dim V_j=N_j=1$ for every member of the
list at the augmentation.
\end{lemma}
\begin{proof}
Use generic coinvariants at $P$ and all $r_0$ translates of
\S\ref{iis:decorations} away from $P\cup L_n$. We compare the
two totals on the entire residual summand. We need the complexes
and lattices in the proofs of Propositions~\ref{iis:arithmetictrace}
and~\ref{iis:scalartrace}, since the trace of an arbitrary integral
endomorphism need not be constant as the character varies.

\emph{The arithmetic sum.}
Every characteristic-zero lift is elliptic. Indeed, conjugate
a putative invariant proper parabolic to a standard one.
Its type is stable under the pinned action. In the Lie algebra
of its Levi quotient the sum of the fundamental coweights over
an omitted diagram orbit is a nonzero central vector fixed by
the tuple, since the inner Levi action is trivial on the center. A centralizing torus would
likewise give a fixed vector. Saturated lattices in the corresponding
filtration preserve a trivial factor on reduction. This contradicts
the residual condition, imposed by all characteristic coefficients.
Thus the proper orbits discarded using the determinant in
\S\ref{iis:graphtrace} are absent. Tensor the perfect complex there
with the locally free lift bundle of \S\ref{iis:decorations} and take
the identity. The Euler rank is constant, by a bounded finite free
resolution over the local ring $\Lambda$. At either character the
evaluation in \eqref{iis:arithmeticvalue} gives
\[
           w r_0\sum_j |S_j|^{-1}\sum_{s\in C_j}Y_j(L_n;s)
\]
on the corresponding list, with factor one at a regular tame place.

\emph{The automorphic sum.}
At a fixed level and translate, use the algebra $R$ of good
operators and the finite $R$-algebra $B$ in the proof of
Proposition~\ref{iis:scalartrace}. The completion of the product
of proper families at the specified maximal ideal is zero. Indeed
the unit degree monomials at a residual point give continuous
residual degree characters. Frobenius density and Brauer--Nesbitt
would then give the forbidden trivial factor from the Levi, also
at a discrete point with proper cuspidal support. By exactness of
completion for finite modules, the ideal annihilating the proper
families completes to the whole completed ring.

Approximate one by elements of this ideal tending to zero at the
other discrete residues. Interpolation on the finite discrete
evaluation space, as in that proof, gives an integral projection
$e$ with cuspidal image, zero if the residue is absent. Its
characteristic-zero description and torsion-freeness make it
compatible with changes of old levels and translations. Hence it
acts on the generic coinvariants $C$ of compact functions. These
are flat over $\Lambda$ by the free permutation bases and split
unipotent averages of \S\ref{iis:compacttrace}. The summand $eC$
is finite by Lemma~\ref{iis:finiteold}: use the finite-support
calculation with all exceptional places unrestricted and just the
auxiliary flag, as in the proof of
Proposition~\ref{iis:scalartrace}. This also bounds the old depth
contributions at intermediate characters. Thus $eC$ is finite
free. The dimension at the two characters is the same. Sum over
the translates and normalize in characteristic zero.

\emph{The weights at the augmentation.}
The normalized sums agree at the high character by hypothesis and
Lemma~\ref{iis:localregular}(iii), hence at the augmentation.
The latter list $\mathcal T$ is a union of complete Hecke fibers.
Equal good classes give isomorphic semisimple adjoint representations.
The pinned quotient is fixed and the adjoint representation is
faithful on $J$, so the unramified complement and unipotence of
inertia at $L_n$ agree throughout each fiber.

The flag condition does not remove a member of
such a fiber. Write the local return as $G=zu$ in Jordan form
and let $N$ be the inertia logarithm. The projective variety
of $z$-fixed flags with $N$ in the Lie algebra of the unipotent
radical is nonempty by \eqref{iis:localflag} at the identity
and Lemma~\ref{iis:genericflag}. Since $\Ad(G)N=q_vN$,
$u$ centralizes $N$ and commutes with $z$. The connected
unipotent closure of its powers therefore acts on this variety
and has a fixed point. This gives a flag fixed by $G$ itself.

Use the full local lists at $P\cup L_n$, including rows of weight
zero. For $\eta\in\operatorname{Irr}D_Q$ put
\[
 u_{Q,\eta}=\prod_{v\in P}\dim(\pi_{\eta,v})_{N_v,\chi_v}
             \prod_{v\in L_n}\dim\pi_{\eta,v}^{I_v}.
\]
The detecting words of \S\ref{iis:decorations} embed $B_j$ into
$Z_*^t$, so each character of $B_j$ occurs $r_0/b_j$ times among
the translates. A fixed change of spherical datum permutes this
average. By orthogonality, \eqref{iis:localflag} and
\eqref{iib:difference}, the difference of the normalized totals is
\begin{equation}\label{iis:weightedsum}
 0=\sum_{j\in\mathcal T}\bigl(x_j(L_n)-y_j(L_n)\bigr)
   =\sum_Q c_Q\sum_{\eta\in\operatorname{Irr}D_Q}
                    u_{Q,\eta}\dim\eta .
\end{equation}
The weights are common to each tuple and at least one per tuple
is positive by local genericity and Lemma~\ref{iis:genericflag}.
Corollary~\ref{iis:occurrence} proves the assertion.
\end{proof}

\subsubsection{Retaining a matrix at a split projection}

Let $A_i^\bullet$ be the generic measurement of
Theorem~\ref{iim:comparison} before invariants, on the quasi-split
simply connected group, with the parity of the matched orbit
normalized to be even. For a representation $W'$ and an equivariant
endomorphism $u$ of $W'$ evaluated on a finite tuple, put
\[
       b_u(i,s)=\tr_{W'}(u_i s)-\tr_{W'}(u_i).
\]
We use the Euler trace $X_i(P_{\rm fl};s)$ on the automorphic measurement with
flags before invariants, as in \eqref{iis:Xopen}.

\begin{proposition}[The character with the earlier flags retained]%
\label{iis:splitretained}
On the split projections of \S\ref{iib:gradedproper}, at every
prescribed odd prime $\ell\ne p$, every elliptic parameter $i$ with
trivial Arthur homomorphism satisfies
\begin{equation}\label{iib:charC}
        \chi_{C_i}(A_i^\bullet)=\one+(N_i-1){\rm Reg}_{C_i},
\end{equation}
where $\chi_{C_i}$ denotes the Euler character of $A_i^\bullet$ as a
virtual representation of $C_i$. More precisely,
\[
      X_i(P_{\rm fl};s)=Y_i(P_{\rm fl};s)\qquad(1\ne s\in C_i)
\]
for every finite set $P_{\rm fl}$ of earlier Iwahori flag places as
above.
\end{proposition}
\begin{proof}
\emph{High order.} We apply the proper part of the trace
identity of \S\ref{iis:orderedtrace}, with the flag tests at $P_{\rm fl}$
included; only the proper part is needed, for the following reason.
There is a split regular inertia value $t$ with $Z_J(t)=T$, so that
$S_i\subset T$, and the fiber is a singleton, by
Lemma~\ref{iis:simultaneous}. Include the finite separations of
Corollary~\ref{iis:oneleg} at $t$, and use the indicator of a given
element other than the identity, which is zero at the identity. With
a central extension, use the representations pulled back from the
adjoint dual group. The trace of \S\ref{iis:orderedtrace}, without
symmetrization in the first index, now gives
\[
    |S_i|^{-1}X_i(P_{\rm fl},\theta;s)
                 =|S_i|^{-1}Y_i(P_{\rm fl};s).
\]
The smaller groups enter this identity in order of strictly
decreasing root systems, as explained in \S\ref{iis:orderedtrace}, so
the identity does not use the character identity being proved at this
rank.

\emph{The return to $i_0$.} We argue by descending induction on
$d_i$ of Lemma~\ref{iis:select}, bounded by $\dim J$, simultaneously
for all old places and earlier flags. Localize at the residual
adjoint representation of $i_0$ and use the multiplier $\omega$
in \eqref{iis:Xopen}. The old list where $\omega$ is nonzero is
finite by the finite-support argument in \S\ref{iis:graphtrace}
and vanishing on proper tuples. Choose $L_n$ and selectors $f_n$
by Lemmas~\ref{iis:simultaneous} and~\ref{iis:select}, excluding
every other member of this old list.
In \eqref{iis:Xopen} subtract the
version in which the coefficient $W'$ is replaced by the scalar
function $i\mapsto\tr_{W'}(u_i)$, and make the same subtraction in
\eqref{iis:arithmeticvalue} with $f=\omega f_n$. Multiplying the first
difference by $w$ and subtracting the second gives an integral lift,
up to a fixed clearing of denominators, of
\begin{equation}\label{iib:retainedtrace}
  w r_0\sum_i\frac{\omega(i)f_n(i)}{|S_i|}
      \sum_{s\in C_i} b_u(i,s)
          \big(X_i(P_{\rm fl}\cup L_n;s)-Y_i(P_{\rm fl}\cup L_n;s)\big)
\end{equation}
at the augmentation. Its values at high order vanish by the first
step, since $b_u(i,1)=0$; this cancellation precedes any argument on
occurrence.

Any term with a nonzero logarithm at a new place vanishes by the
selector if $d_i\le d_{i_0}$, and by induction, with the new flags
among the earlier flags, if $d_i>d_{i_0}$. All remaining points are
unramified at the new places and belong to the old list. For the multiplier
\eqref{iis:flagfactor} before invariants, note that the local
unramified component group injects into $Z_*$ by the Frobenius
commutator, because the centralizer of the lifted element is connected
and maps onto the connected centralizer. All local characters are
therefore adjoint translates of the spherical one, by the formula for
a change of datum and duality. These translates are in the same
degree, their characters on $C_i$ are trivial, and their Iwahori
dimensions add up to $w$, by \eqref{iis:localflag}. Thus adjoining the
unramified flags multiplies the Euler trace by $w^{|L_n|}$ already
before invariants. Equivalently, insert each local projective into the
matrix comparison of Proposition~\ref{iim:insert} with the old
coefficient retained, and sum its multiplicities on the open orbit.
The factors $w$, $r_0$, $\omega(i_0)$ and the stabilizer order at
$i_0$ are fixed and nonzero. The number of new places is fixed and
$f_n(i_0)$ tends to a nonzero constant. Thus the loss in valuation
on dividing by these factors is bounded independently of $n$.
From \eqref{iib:retainedtrace} and Lemma~\ref{iis:divide}, with $u$
fixed, we obtain
\[
        \sum_{s\in C_{i_0}} b_u(i_0,s)
              \big(X_{i_0}(P_{\rm fl};s)-Y_{i_0}(P_{\rm fl};s)\big)=0.
\]
Only the selected term has been divided out, so no bound on the
denominators of the stabilizers of the other points is needed.

\emph{All class functions.} Each $S_{i_0}$-equivariant projector on a
representation of $J$ extends to an equivariant endomorphism on tuples,
by exactness of invariants applied to the restriction to the closed
orbit of $i_0$, which has stabilizer $S_{i_0}$ in characteristic zero.
A finite tuple suffices, by Noetherianity and complete reducibility, or
by taking matrix generators that span the same image algebra. Every
irreducible representation of the finite stabilizer occurs in the
restriction of a representation of $J$, as one sees by restricting
regular functions from $J$. Taking the corresponding projectors shows
that the functions $b_u(i_0,\cdot)$ span the class functions vanishing
at one, since the irreducible characters form a basis before their
values at one are subtracted. Extend the difference $X_{i_0}-Y_{i_0}$
from the normal subgroup $C_{i_0}$ to $S_{i_0}$ by zero; it is a class
function, so the displayed equality determines all its values away
from one. This completes the induction. With $P_{\rm fl}=\varnothing$, the
difference between $\chi_{C_i}(A_i^\bullet)$ and the unit is now a
multiple of the regular character, and its $C_i$-invariant Euler
multiplicity is $N_i-1$, by the generic row and the translated average.
This proves \eqref{iib:charC}.
\end{proof}
\space

\subsection{The terms at a nonzero frequency}\label{iis:moving}

At a nonzero frequency $\zeta\in H^1(F,Z_*)$ the Fourier coefficient of
the stable expansion involves the endoscopic data whose lift to the
simply connected cover is not fixed by the descent but moved by a
cocycle representing $\zeta$. This subsection describes these data:
the points and their orderings, with an explicit section into the dual
group; the torus that carries the local calculation at the places of
$P$ where $\zeta$ is nonzero; and the chambers of its split part. The
local character calculation follows in \S\ref{iis:movecalc}, and the
coefficient itself in \S\ref{iis:freqproof}.

Throughout, the ambient group is quasi-split and simply connected, of
absolute type $D_4$, $E_6$ or $E_7$, and the diagram action may be
restricted to any subgroup.

\subsubsection{The ordered points and the section}

Fix a representative $\alpha\in Z^1(F,Z_*)$ of $\zeta$. We count the
lifts $a$ of $s$ satisfying
\begin{equation}\label{iis:movinglift}
                  g_\gamma(a)=\alpha_\gamma a
\end{equation}
for the descent action of the torus, or for the action of the
parameter, and again divide by $|Z_*^\Delta|$: two such lifts differ
by a central point fixed by the descent. On the alcove of the compact
torus of the simply connected group use the affine action given by
$\delta_\gamma$ followed by the symmetry of the alcove with translation
class $\alpha_\gamma^{-1}$. This symmetry exists and is unique, because
the affine Weyl group acts simply transitively on the open alcoves and
its quotient in the extended affine Weyl group is the coweight lattice
modulo the coroot lattice. Write $g_\gamma=w_\gamma\delta_\gamma$ for
its linear part. This defines an action, which depends only on
$\delta$ and $\alpha$. Since the representative in the closed alcove is
unique, the affine action fixes the position of $a$. The gradients of
the walls through $a$ form the simple system of $D=Z_J(s)^\circ$, as in
Lemma~\ref{iis:paircount}, and in this ordering the possible descents
are exactly $W(D)g_\gamma$.

We construct a finite section into the adjoint group $J$ with these
linear parts. Write $\beta_0=-\theta$ for the negative of the highest
root and $\beta_i$, $i>0$, for the simple roots, with the primitive
positive relation $\sum m_i\beta_i=0$, $m_0=1$. Choose pinned root
vectors $e_i$ for $i>0$ and a vector $e_0$ in the root line of
$\beta_0$. The linear parts permute these roots and preserve the
coefficients $m_i$. For a lift acting by $e_i\mapsto l_i e_{\sigma i}$
the product $\prod l_i^{m_i}$ is unchanged under multiplication by an
element of the torus, and every tuple $(l_i)$ with a given product
occurs exactly once, because the simple roots form a basis of the
characters of the adjoint torus. For an inner linear part the product
is one. Indeed, complete $e=\sum_{i>0} e_i$ to a principal
$\mathfrak{sl}_2$-triple whose lowering operator $f$ is supported on
the negative simple roots; then $[f,e_0]=0$, and by Kostant's section
theorem \cite{iisKostant} some invariant polynomial restricts to $z$
on the line $e+z e_0$. On $\sum z_i e_i$ its restriction is a
polynomial in $\prod z_i^{m_i}$, by invariance under the torus, and
setting $z_i=1$ for $i>0$ shows that it is this monomial. For the
pinned action the product is also one, by the argument with the fixed
root lines of \S\ref{iis:weilcoordinate}. Thus there is a unique
representative with all $l_i=1$, and uniqueness gives the cocycle law.
This supplies the $L$-embedding \eqref{iis:corrected}, with pinned
action $g$ on the smaller datum. The image of the inclusion is exactly
the subgroup sending $a$ to $\alpha_\gamma a$ above each $\gamma$, by
connectedness of the centralizer in the simply connected cover.

Consequently the two ordering arguments of Lemma~\ref{iis:paircount}
apply with these cosets. The stabilizer is still $W(D)$, and
ellipticity still requires a single orbit of vertices with positive
coordinate, now for the affine action. For an arithmetic member the
placements are the orbits of the pairs $(s,a)$ satisfying
\eqref{iis:movinglift}, with stabilizer the centralizer $Z_D(j)$ of
the smaller parameter $j$. In particular
\begin{equation}\label{iis:moveweight}
 \frac1{|Z_*^\Delta|}
    \sum_{\text{placements over }i}\frac1{|Z_D(j)|}
       =\frac{|\{s\in S_i:\partial_i(s)=\zeta\}|}{|S_i|}
       =\frac{\mathbf1_{\{\zeta\in B_i\}}}{b_i}.
\end{equation}
The correction $\alpha$ is finite, so restriction to its kernel shows
that the assertions on purity and semisimplicity hold in both
directions. If $\zeta\ne0$ there is no central placement.

For the transfer factors use \eqref{iis:regularfactor} and
\eqref{iis:pinphase}, with the new $L$-embedding and the Whittaker
multiplier $\epsilon_L(V_G-V_H,\psi)$ of \cite[(5.5.2)]{piKS}, where
$V_G$ and $V_H$ are the complex character spaces of the respective
Borel tori. Indeed, the inclusion provides the splitting of the
endoscopic extension, and the element in the first pairing is taken in
the adjoint dual group. The global product is again one, by
\eqref{iis:prodphase}. Lemma~\ref{iis:sphfactor} applies at the good
places: there too the single generator need only have a lift in the
covering group, with no condition on the order of this lift, and its
image in $J$ gives the prescribed unramified section; the Whittaker
multiplier is one there.

The auxiliary place $u$ of the Iwahori translation is chosen split
for the whole finite action, including $\alpha$. The adjoint
translations, on the other hand, are made at the detecting places of
\S\ref{iis:detect}, chosen outside $P\cup\{u\}$ and unramified for the
finite action; there $\alpha$ may take nontrivial values on Frobenius,
as it must for $\zeta$ to be detected. We include $\zeta$ in the
finite group of frequencies to be detected. Evaluation at the chosen
points then maps onto the dual of this group, and averaging with the
inverse of the character of $\zeta$ kills every other frequency. On
the retained terms the scalar by which a translation acts cancels the
Fourier weight, so Lemma~\ref{iis:sphfactor} is applied there to the
untranslated spherical functions.

\subsubsection{The torus at a place of $P$}\label{iis:facetorus}

Let $K$ be a local function field with Galois group $\Gamma$, and put
$G'=G_{\rm ad}$. Write $T,T'$ for the pinned maximal tori of $G$ and
$G'$, and $R,R'$ for maximal tori of $G$ and $G'$ whose Galois action,
transported to $T$, is $g$; they exist by \cite[Theorem 7.4]{piGil1}.
Let $\chi$ be the character by which the ordered expression transforms
under adjoint conjugation of its argument: replacing $x$ by $bxb^{-1}$
multiplies it by $\chi(b)$. In the positive convention for the
enhancements, $\chi$ is the inverse of the character attached to
$\alpha$. Indeed,
the transporter from $x$ to $bxb^{-1}$ gives the right class of a lift
of $b$, and in the extension of \S\ref{iis:detect} the lift over
$(s,1)$ has second coordinate $a^{-1}$, with connecting cocycle
$\alpha^{-1}$. These two conventions give the asserted value on
$T'(K)$, which suffices by the Bruhat decomposition. In particular
$\chi$ is trivial on $R'(K)$, because $\alpha$ is a coboundary in the
ordered covering torus; equivalently, conjugation by $R'(K)$ fixes the
point. Inverting the reciprocity convention inverts all the
corresponding character coordinates.

Let $K_i$ be the fields of the nodes for the pinned action. Write
$\chi=\prod_i\chi_i$ in the simple coordinates on $T'(K)$, and
$\eta_i$ for the corresponding characters of the Weil groups. Then
\begin{equation}\label{iis:linearized}
 V_G=\bigoplus_i\operatorname{Ind}_{K_i/K}1,\qquad
 V_H\simeq\bigoplus_i\operatorname{Ind}_{K_i/K}\eta_i .
\end{equation}
For the second assertion let $v$ be the exponential of the barycenter
of the \emph{whole} alcove in the covering torus $T_{J_*}$. It is regular,
with trivial Weyl stabilizer, and $g_\gamma v=\alpha_\gamma v$. The
fundamental characters $f_j$ give polynomial coordinates on $T_{J_*}/W$,
since their monomials have distinct highest weights with coefficient
one and all dominant weights occur; thus the quotient map has
invertible differential at $v$. Now
\[
 f_j(\alpha_\gamma^{-1}g_\gamma u)
     =\omega_j(\alpha_\gamma)^{-1}
                  f_{\delta_\gamma^{-1}j}(u)
\]
for the fundamental weights $\omega_j$. Differentiating at $v$ gives
the summands of \eqref{iis:linearized}, because the $\omega_j$ are the
cocharacters of $T'$ in simple coordinates. The torus representation
is identified with its dual by an invariant real inner product.

Let $M$ be the centralizer of the split part of $R$, put in standard
position, and $M'$ its image in $G'$. Write $Z'=Z(M')$, $Q=R'/Z'$ and
$T_0=T'/Z'$, and let $A$ be the real vector space of rational
cocharacters of $Z'$; its dimension $a$ is the split rank of $R$. The
simple coordinates omitted from $M$ form the induced torus
$Z'\subset R'$, so $\chi_i=1$ on them. They form $a$ orbits, which by
\eqref{iis:linearized} is the total number of indices with $\chi_i=1$.
Thus the remaining simple nodes, which we call \emph{active}, are
exactly those with $\chi_i\ne1$.

We describe the resulting factors. On $D_4$ the fundamental weight of
the central node lies in the root lattice, so the active nodes are
isolated tips. On $E_7$ the Cartan relations modulo two leave only the
nodes $2,5,7$ as possibly active, with $2$ attached to $4$; they too
are isolated. On $E_6$ the nodes $2$ and $4$ are fixed by the inversion
of the center, hence inactive. The relations modulo three give opposite
nonzero classes on the two nodes of each remaining arm, and the
diagram involution interchanges the two arms. If one node of an arm is
active, so is the other, since their stabilizers coincide. Consequently,
over their respective fields the derived factors of $M$ are split
$\mathrm{SL}_d$, with $d=2,3$, and the adjoint torus in each factor
$\mathrm{PGL}_d$ is $\widetilde K_i^\times/K_i^\times$ for the cyclic
extension $\widetilde K_i/K_i$ of degree $d$ cut out by the nontrivial
character $\chi_i$.

To verify the last identification, note that in the standard position
$g$ lies in $W_M\delta$, and that $T_{J_*}/T_{J_*,M}$ has the omitted simple
coroots as basis, where $T_{J_*,M}\subset T_{J_*}$ is the subtorus generated
by the active coroots. Factor $v=zv_M$ with $v_M\in T_{J_*,M}$ and $z$ in
the connected annihilator of the active roots, which maps isogenously
onto $T_{J_*}/T_{J_*,M}$. Then
\[
       g_\gamma v_M=\alpha^M_\gamma v_M,\qquad
       \alpha^M_\gamma=\alpha_\gamma z/\delta_\gamma z
             \in Z((J_*)_{M,{\rm der}}),
\]
the center of the simply connected group of the active subsystem. On
each stabilizer the fundamental coordinate sees the original
multiplier. The regular diagonal entries in $\mathrm{SL}_d$ are thus
permuted by multiplication by the nontrivial $d$-th roots of unity,
and the kernel acts trivially. This proves the assertion. For $d=3$
the two active characters are mutually inverse.

\begin{lemma}\label{iis:chambernumber}
The group $\mathcal N=\{w\in W^\delta:wA=A\}/W_M^\delta$ acts simply
transitively on the chambers cut out in $A$ by the roots that are
nonzero on $A$, and
\[
      |C_W(g)|=|\mathcal N|\prod_{\rm factors}d ,
\]
where $C_W(g)$ is the group of elements of $W$ commuting with every
$g_\gamma$, and the product has one factor $d$ for each active factor
of $M$, counted over its field of definition.
\end{lemma}
\begin{proof}
A point of an open chamber can be moved into the dominant cone by
$W^\delta$, and its centralizer Levi subgroup then becomes standard.
The transported torus $R'$ still kills $\chi$, because the Weyl element
has a rational representative, so by the count above the omitted
coordinates are the same. Thus the Weyl element normalizes $A$. The
dominant cone in $A$ is one chamber with its faces, and the pointwise
stabilizer of $A$ in $W$ is $W_M$, as one sees at an interior point of
this face. This proves the first assertion.

An element commuting with $g$ preserves $A$ and normalizes $W_M$. Its
coset modulo $W_M$ is $\delta$-fixed, so its unique representative
preserving the positive system of the Levi subgroup is $\delta$-fixed.
The kernel of the resulting map to $\mathcal N$ is $W_M^g$, of order
$\prod d$ by the regular cycles just computed. For surjectivity take a
$\delta$-fixed normalizer $w$. The images of $wv$ and $v$ in
$T_{J_*}/T_{J_*,M}$ differ by a $\delta$-fixed point, since $w$ fixes
$\alpha$. Lift this ratio to an invariant point $z_0$ of the connected
annihilator used above; this is possible because the quotient has a
permuted basis and the isogeny is onto on the connected fixed tori.
Then $z_0^{-1}wv/z$ lies in $T_{J_*,M}$ and satisfies the same equation
with central multiplier as $v_M$, with $wgw^{-1}$ in place of $g$.
Their $W_M$-orbits coincide, because the fundamental character
coordinates of the active groups vanish at both points, by the
nontrivial stabilizer multipliers. Thus $u z_0^{-1}wv=v$ for some
$u\in W_M$. Conjugating $g$ by $uw$ now gives the same action on $v$,
since $z_0$ is fixed. The quotients lie in $W_M$ and fix a regular
point, so $uw\in C_W(g)$.
\end{proof}
\space

\subsubsection{The local character calculation}\label{iis:movecalc}

At a place of $P$ where the cocycle is nontrivial, the characters are
evaluated along a sequence of regular elements $x_m\to1$ of the torus
$R$ of \S\ref{iis:facetorus}. The main result, Proposition~\ref{iis:movegerm},
gives the leading term of $|D_G|^{1/2}\Theta$ along this sequence: it
is the Whittaker dimension times an explicit constant $E_m$, for an
arbitrary representation and for the transfer of a stable character
alike. Its proof adapts the Whittaker germ of
\S\ref{pi:whittaker-germ} to a torus with nontrivial split part; it
occupies the rest of this subsection. We first compute the moments of
the Whittaker measurement along the unipotent chamber, then compare
radial heights, couple the orbital measure of the Levi subgroup to the
regular unipotent orbit, evaluate the radial integral, and finally
compute the volumes and the phase.

For each of the finitely many local data with the prescribed cocycle
use the torus $R$ of \S\ref{iis:facetorus}. Choose $x=x_m\to1$ in $R(K)$
in an analytic chart, along a general vector times $\varpi^m$. Each
absolute root is a $p^j$-th power of a character with nonzero
differential, so its difference from one has valuation $p^j m+O(1)$;
indeed, the finitely many kernels of these differentials can be
avoided, the field $K$ being infinite. Within a factor of $M$ the
exponent is common, by Weyl conjugacy. If needed for lifting to the
smaller groups, first take a fixed common power, clearing the
denominators in the inverse isogenies of tori as in
Lemma~\ref{iis:germ}. This multiplies all the leading valuations by
the same power of $p$ and still allows the free loci, by open
perturbation. Precision is measured in valuations of the base field
unless an integer valuation of another field is indicated.

Let $X$ be a complex linear combination of admissible representations
of finite length of $G(K)$ whose character transforms by $\chi$ under
conjugation. Put $D_G(x)=\det(1-\operatorname{Ad}(x)\mid\mathfrak g/\mathfrak r)$,
and use the generic character of the upper unipotent radical $U^+$
defined by the pinning and the additive character $\psi_K$.

\begin{proposition}\label{iis:movegerm}
There are $g_*=g_{*,m}\in G'(K)$ and $c>0$ such that $g_*^{-1}xg_*$ is
within precision $cm$ of an upper unipotent element with all simple
coordinates one. Put
\[
  E_m=\chi(g_*)\,\epsilon_L(V_H-V_G,\psi_K)\,|C_W(g)|,
\]
which does not depend on the choice of the smaller datum with the
given cocycle. Then
\begin{equation}\label{iis:twogerms}
  \lim_m\frac{|D_G(x)|^{1/2}\Theta_X(x)}{E_m}
              =\dim{\rm Wh}_{\psi_K}(X),\qquad
  \lim_m\frac{|D_G(x)|^{1/2}(\mathcal T_d S_H)(x)}{E_m}=1
\end{equation}
for every stable finite combination of characters $S_H$ of Whittaker
dimension one for the pinning. In the second limit the transfer is the
ordered sum on regular values.
\end{proposition}

Here and below $\dim{\rm Wh}$ denotes the linear extension of the
dimension of the generic coinvariants. If the local discrepancy is
trivial, the lift can be changed to a fixed lift and
Lemma~\ref{iis:germ} applies, since the ambient character is then
invariant under adjoint conjugation. More explicitly, the ordered
action is conjugate by $W$ to the pinned action, as one sees by
applying the argument with the fixed alcove to the changed lift and
carrying the two smaller chambers to one another; the change of
section is a character of the torus on regular values that is trivial
near one. We give the proof in the other cases, including the details
of the approximation to the regular unipotent orbit.

\paragraph{Moments.}
Use \S\S\ref{pi:whittaker-germ-s2}--\ref{pi:whittaker-germ-s3} with no
field extension. In particular $o$ is a special origin,
$L=\nu T'(K)=\bigoplus\mathbb Z b_i$ in simple valuation coordinates,
$\Lambda=\nu T(K)$, $\mathcal T$ is a set of representatives of the
facets of the apartment modulo $\Lambda$, and
\[
 c_\tau(v)=\frac{(-1)^{\dim\tau}\mathbf1_{U^+_\tau}(v)}
                        {\operatorname{vol}(U^+_\tau)}
          \tr(X(v)\mid V_\tau),\qquad
 z_\tau(v)=h_\tau-\xi(r(v)).
\]
Here $t_i(v)$ are the simple coordinates of $v\in U^+(K)$,
$r(v)=\sum_i v_{K_i}(t_i(v))b_i$, $h_\tau=\max_{\bar\tau}\xi$ and
$\xi_i=\xi(b_i)$. For $\xi$ take the restriction of a nonzero dominant
minuscule weight of the absolute group, given by a tip in $D_4$, the
node $1$ in $E_6$ and the node $7$ in $E_7$. Its restriction is
dominant, and all $\xi_i>0$ by irreducibility. The chamber calculation
for this weakly dominant functional also follows by a limit from
strictly dominant ones in the moment identities, since the maxima on
the facets are continuous and the tails in the valuations are
exponential.

Choose $u_i\in K_i^\times$ such that
$\psi_i=\psi_K\circ{\rm Tr}_{K_i/K}(u_i\,\cdot)$ has conductor
$\mathcal O_i$. Write $d(1)$ for the dimension at this tuple of
additive characters, $a_i$ for the conductor exponent of $\chi_i$,
$\rho_i=\chi_i(\varpi_i)$, and $q_i$ for the cardinality of the residue
field of $K_i$. For an active index $i$ put
\[
 C_i=\begin{cases}
 (1-\rho_i)^{-1}-\rho_i^{-1}/(q_i-1),& a_i=0,\\
 \rho_i^{-a_i}\displaystyle\int_{\mathcal O_i^\times}
       \chi_i(u)\overline{\psi_i(\varpi_i^{-a_i}u)}\,d^\times u,
       & a_i>0 ,
 \end{cases}
\]
with the probability measure on the units. Then, as $s\to0^+$,
\begin{equation}\label{iis:drop}
 \sum_{\tau\in\mathcal T}\int c_\tau(v)\chi(t(v))^{-1}
                  e^{-s z_\tau(v)}\,dv
  =s^a[L:\Lambda]\,d(1)\prod_{\chi_i=1}\xi_i
                  \prod_{\chi_i\ne1}C_i^{-1}+O(s^{a+1}).
\end{equation}
Indeed, in \eqref{pi:whittaker-germ-2} use the cutoff
$R_0-\xi(\kappa)$ for $\kappa\in L/\Lambda$ and the arguments
$\eta=\varpi^\kappa u$. Weight by $\chi(\eta)$ and integrate over the
units. The stabilized sum is $[L:\Lambda]d(1)$, because
$d(\eta)=\chi(\eta)^{-1}d(1)$, by precomposition with conjugation by
$\eta^{-1}$ and independence of characters. The valuation variable
becomes $\ell=\kappa+\mu$, running once over $L$, since the full
simple tuple of the lift at $\mu$ has character one. After the angular
part of $t_i(v)$ is absorbed, the individual factor is
\[
 \chi_i(t_i(v))^{-1}\rho_i^j B_i(j),\qquad
 B_i(j)=\int_{\mathcal O_i^\times}
              \chi_i(u)\overline{\psi_i(\varpi_i^j u)}\,d^\times u,
 \qquad j=\ell_i+r_i .
\]
For $a_i=0$ the integral is $\mathbf1_{j\ge0}-(q_i-1)^{-1}\mathbf1_{j=-1}$.
For $a_i>0$ it vanishes unless $j=-a_i$: above this index use a smaller
subgroup of units on which the additive factor is constant, and below
it integrate over balls of units of precision $a_i$. At $j=-a_i$ its
modulus is $q_i^{a_i/2}/|(\mathcal O_i/\varpi_i^{a_i})^\times|$, by
Parseval: the finite Fourier transform of the character extended by
zero vanishes at the nonunits and has constant modulus at the units.
The unramified $C_i$ is nonzero, since its numerator over the common
denominator is $q_i\rho_i-1$.

Multiply by $s e^{-sR_0}$ and integrate in $R_0$, as in
\S\ref{pi:whittaker-germ-s3}. The result is the left side of
\eqref{iis:drop} times the product of the series
$\sum_j B_i(j)\rho_i^j e^{-s\xi_i j}$. These factors are asymptotic to
$1/(s\xi_i)$ at the omitted indices and to $C_i$ at the others.
Stabilization is uniform on the compact sets of the unit arguments,
and after averaging the series are absolutely integrable for small
positive $s$, by the tails in the simple coordinates. This proves
\eqref{iis:drop}. By the same conjugation formula,
\[
                 d(1)=\prod_i\chi_i(u_i)^{-1}
                                  \dim{\rm Wh}_{\psi_K}(X).
\]

\paragraph{Comparison of radii.}
Write $b_o$ for the radial height of \S\ref{pi:whittaker-germ-s4} for
the chosen $\xi$. Suppose that $g_j\in G'(K)$ and that $g_j^{-1}xg_j$
is within precision at least $l$ of $v_j\in U^+(K)$, $j=1,2$, with $v_j$
in a fixed compact set and all its simple coordinates of valuation at
most $\epsilon l$, for a sufficiently small $\epsilon>0$. Let $b\in
T'(K)$ be the element with simple coordinates $t(v_2)/t(v_1)$. There
is $r_0\in R'(K)$ such that for every $r\in R'(K)$ and every $y$ in a
fixed bounded subset of the apartment,
\begin{equation}\label{iis:radius}
 \begin{split}
 b_o(rg_2(o+y))&=b_o(rr_0^{-1}g_1o)+\xi(y)-\xi(\nu b),\\
 \chi(g_2)&=\chi(g_1)\chi(b)^{-1}.
 \end{split}
\end{equation}
We show that these equalities are exact for large $l$, uniformly in $r$.

Use an extension $\widetilde G\to G'$ with derived group $G$ and
induced central kernel, obtained by pushing out the center of $G$.
Lift $g_j$ and $b$ rationally, the latter in the torus. Over a fixed
finite Galois splitting field write $R=pTp^{-1}$ and $t=p^{-1}xp$, and
for every absolute Weyl element $w$ factor
\[
                 g_j^{-1}p\dot w=\bar n_{jw} a_{jw} n_{jw}
              \quad\text{in }U^-\widetilde T U^+ .
\]
The negative factors are within precision at least $c l$ of one, with
$c>\epsilon$. Indeed, these are flags fixed by the conjugated element,
and the incidence argument of \S\ref{pi:whittaker-germ-s5} uses only
the precision about $v_j$: a power of each flag coordinate that
vanishes at the upper flag, times the product of the simple
coordinates, lies in the incidence ideal, and evaluation on the
compact charts loses at most the sum of the simple valuations after
the root of that power is taken. The constant $c$ can be kept bounded
away from zero as $\epsilon$ decreases.

Write $\sim$ for equality up to a ratio within precision a fixed
positive multiple of $l$ of one. After removal of $\bar n_{jw}$, the
simple coordinate on the left of the torus is
\[
     \alpha_i(a_{jw})(1-(w\alpha_i)(t))(n_{jw})_i .
\]
The quotient of its values for $j=2$ and $j=1$ is $\sim\alpha_i(b)$. In a
step $w\mapsto ws_i$ that increases the length, the torus multiplier
is $\alpha_i^\vee(-(n_{jw})_i)$ for the pinned matrix with upper right
entry $1$, by the product in rank one. Consequently $d_w=a_{2w}/a_{1w}$
satisfies
\[
 d_{ws_i}\sim d_w\alpha_i^\vee(\alpha_i(b/d_w)),\qquad
 d_w\sim b\,w^{-1}(c_0),\qquad c_0=b^{-1}d_1 ,
\]
since after division by $b$ the recurrence is a reflection. For
$w_\gamma$ the Weyl part of $p^{-1}\gamma(p)$, one has
$\gamma(d_1)=d_{w_\gamma}$, by cancellation of the common torus factor
on the right. Hence $pc_0p^{-1}$ is fixed, up to this precision, in
$\widetilde R$.

It is therefore close, relatively and with bounded loss, to a rational
point $\tilde r_0$. Indeed, its valuation is invariant, and the
rational valuations contain a full sublattice of the invariant
directions, by the rational cocharacters, so after a rational
translation we work in a compact set, where every limit is rational.
Use finitely many analytic charts of the torus about rational points,
defined over $K$. An approximately invariant coordinate $a'$ is
approximated, with bounded loss, by $\operatorname{Tr}(u a')$ for a
fixed element $u$ of trace one, and applying the inverse chart proves
the assertion. The projection of $d_1$ to $\widetilde G/G$ is the image
of $g_2^{-1}g_1$. There the pullback of $\chi$ is locally constant on
the image, which is open by smoothness. Thus the image $r_0$ of
$\tilde r_0$ gives the second equality of \eqref{iis:radius}, since
$\chi$ is trivial on $R'(K)$.

For the first equality extend the minuscule representation $\rho$ to
the split extension by a character of the central kernel that agrees
on $Z(G)$; this is possible by the surjection of character lattices.
Use the integral weight basis of pinned translates of the highest
weight vector. In the split apartment let $o_*$ be the image of $o$
for the common valuation under the embedding of buildings of
\cite[Theorem 11]{iitChanfiSC}, and let $D_z$ denote the diagonal norm
scaling by absolute values $q_K^{-\mu(z)}$ at the weights $\mu$, in the
semisimple directions. In these norms
\[
 b_o(h(o+y))=\log_{q_K}
 \frac{\|D_{o_*+y}^{-1}\rho(h^{-1})D_{o_*}\|_{\sup}}
               {|\det\rho(h^{-1})|^{1/\dim\rho}} .
\]
Indeed, the split weight norm is preserved by the fixer of the point:
the integral root matrices have strings of length at most one, the
valuations of the roots are the inequalities of the fixer, and the
stabilizers of the apartment permute the weighted lines. Moving a pair
of points into an apartment therefore reduces the formula to the
maximum of the weights on the displacement, which on rational
directions is $\xi$ at the dominant representative. The determinant
removes the scalar. The real diagonal scalings serve only to specify
norms.

The $w\lambda$ column of $\rho(g_j^{-1}p)$, for the highest weight
$\lambda$, has leading entry on the highest weight line equal, up to a
common sign, to $\lambda(a_{jw})$, with an error of relative norm at
most $q_K^{-cl+O(1)}$. Thus for $j=2$ the leading entries are those
for $j=1$ multiplied by $\lambda(b)$ and by the respective weight
values on $p^{-1}\tilde r_0p$, up to exponentially small relative
errors. Right multiplication by the weight diagonal of $p^{-1}r^{-1}p$
preserves the separate column bounds, however large $r$ is. The
remaining fixed right multiplier $\rho(p^{-1})D_{o_*}$ can decrease the
maximum only by a bounded factor, because of its inverse, and the left
scalings are bounded as well, so the norm is exactly that of the
leading row. After removal of the determinant the ratio is
$q_K^{\xi(y)-\xi(\nu b)}$, as claimed.
\space

\paragraph{The orbital measure in the Levi subgroup.}
We now show that the orbital measure of $x$ in $M'(K)$, suitably
normalized, converges to a fixed multiple $c_R$ of the measure $I$ on
the regular unipotent orbit of $M$, with an error exponentially small
in $m$ \eqref{iis:orbitalconstant}. The constant $c_R$ is computed from
an Iwasawa decomposition, and the convergence follows from a uniform
bound on the measure near the discriminant locus \eqref{iis:tail}.

On a torus use the measure $\mu$ given by the absolute logarithmic form
in a geometric integral basis, with the absolute value extended from
the ground field. Let $K_M$ be a special maximal compact subgroup of
$M(K)$ in Iwasawa position, with probability measure $dk$. Use the
Haar measure $dt$ on $T(K)$ for which the maximal compact subgroup has
mass one, choose Haar measures on $M(K)$ and on $U_M(K)$, where
$U_M=U^+\cap M$ is the upper unipotent radical in $M$, and define
$c_{\rm Iw}$ by
\[
          \int f(h)\,dh
       = c_{\rm Iw}\int f(tu k)\,dt\,du\,dk .
\]
On $M'(K)$ push the measure forward and then average over
$M'(K)/{\rm im}\,M(K)$. This quotient is $T'(K)/{\rm im}\,T(K)$, by the
Bruhat decomposition and the preimage of the torus; it is compact, and
the image is closed because the isogeny is finite. In the new Iwasawa
formula $dt$ becomes
\[
             \frac{d\mu_{T'}}{[L:\Lambda]\mu_{T'}(T'_c)}
\]
for the maximal compact subgroup $T'_c$, because the cosets of
valuation zero modulo $\Lambda$ have probability $1/[L:\Lambda]$ and in
each of them the preimage of $T'_c$ has mass one.

Define measures on $M(K)$ by
\[
\begin{aligned}
 \Omega_x(f)&=|D_M(x)|^{1/2}
      \int_{R'(K)\backslash M'(K)} f(h^{-1}xh)\,d\dot h,\\
 I(f)&=\int_{K_M}\int_{U_M(K)} f(k^{-1}v_M k)\,dv_M\,dk ,
\end{aligned}
\]
where the quotient measure uses $\mu_{R'}$. On fixed compact open sets,
neglecting a mass $O(q_K^{-c m})$ on each side, $\Omega_x$ can be
coupled to
\begin{equation}\label{iis:orbitalconstant}
                 c_R I,\qquad
        c_R=\frac{c_{\rm Iw}}{[L:\Lambda]\mu_{T'}(T'_c)},
\end{equation}
to precision $c m$, for some $c>0$. We prove this with the explicit
constant, because the torus in the quotient can be wildly ramified.

\emph{Reduction to matrices.} The group $M'(K)$ maps onto the product
of the projective linear groups of its factors, since the kernel $Z'$
is induced. Use the coordinate $d_0$ on $M/M_{\rm der}$ and an analytic
section into $T$ near one, which exists by smoothness. Lift the images
of the section in the projective groups to matrices near one, by the
smoothness of the scalar quotient. Sending the section times a derived
element to these matrices times the same element identifies its coset
equivariantly with matrices of prescribed determinants, because the
ratios to geometric lifts in the derived group are scalar. After
subtraction of one, the eigenvalues are small to precision $m-O(1)$
and their pairwise differences have a common valuation, up to $O(1)$,
in each factor. They can be centered about a rational scalar with
error bounded by a fixed multiple of the largest difference, by
applying the trace with a multiplier of trace one to a single
eigenvalue in the fixed splitting field. We thus need only
characteristic polynomials with distinct roots $\lambda_j$ satisfying
\[
      |\lambda_j|\le r,\qquad |\lambda_j-\lambda_k|\ge c_0r
                         \quad(j\ne k)
\]
for bounded $r$ and a fixed $c_0>0$, up to a bounded scalar
translation. Each of these fibers of the characteristic polynomial
contains a single rational adjoint orbit, by the companion form.

\emph{A uniform bound near the discriminant.} In this paragraph let
$f$ denote the map to the characteristic coefficients on matrices of
size $n$ over one of the component fields, with residue field of
cardinality $q_0$. With fixed volume forms consider $|dX/df|$ on a
smooth fiber. Write $\Delta(X)$ for the maximum modulus of the
coefficients, as a polynomial in $v$, of
$\det(v,Xv,\ldots,X^{n-1}v)$. On a fixed compact set the fiber mass is
bounded uniformly in the above family, and
\begin{equation}\label{iis:tail}
      \operatorname{mass}\{\Delta\le q_0^{-b}\}
                               =O(q_0^{-\epsilon b}),\quad b\ge0 ,
\end{equation}
also on the regular part of the nilpotent fiber. Scalar translation
preserves $\Delta$ and changes the coefficients triangularly with
determinant one.

For the proof, note that $df$ is onto at a cyclic matrix, by the
companion slice. Off the nilpotent fiber the claim follows by
compactness, since every nonzero limit polynomial of the centered
family is separable, by the bound on the discriminant. At a nilpotent
$N$ we argue by descending induction on the dimension of the orbit.
Give each Jordan chain of length $d$ the weights $1-d,3-d,\ldots,d-1$
in the order of application of $N$, with diagonal cocharacter $h$, and
choose a weight complement $W_0$ to $[\mathfrak{gl}_n,N]$. In a small
product box the coordinates
\[
  (y,w)\longmapsto g(y)(N+w)g(y)^{-1},
\]
with $g$ transverse to the commutant, are analytic coordinates of
constant absolute Jacobian, and conjugation changes $\Delta$ by bounded
factors. On $W_0$ use $D_t w=t^2\operatorname{Ad}(h(t)^{-1})w$. Its
weights for an ordered pair of chains of lengths $d,e$ are
$2+|d-e|,4+|d-e|,\ldots,d+e$: the trace pairing identifies the dual of
the quotient with the commutant, whose maps between these chains are
determined by the possible images of the generator, of weight
differences $|d-e|,|d-e|+2,\ldots,d+e-2$. Thus the weights add up to
$n^2+z_N$, where $z_N=\sum_{d,e}\min(d,e)$ is the dimension of the
commutant. The coefficients on $N+w$ scale by $t^{2i}$, $1\le i\le n$,
so the fiber volume scales by $|t|^{z_N-n}$.

For $N$ not regular this exponent is positive. In a sufficiently small
slice box $B$ every other nilpotent element has a larger orbit: the
ranks of powers cannot drop, and the orbit of equal rank meets the
transverse slice in an isolated point there, because the stabilizer
is open in its linear algebra and hence smooth. Strict dominance
decreases $z_N$, the sum of the squares of the column lengths. On
$B\setminus D_\varpi B$ apply the induction hypothesis, thickening by
the $y$-box and using compactness; rescaling the spectra preserves the
ratio condition, and only bounded spectra occur on this annulus. On its
$j$-th dilate the mass is $O(q_0^{-j(z_N-n)})$. If $\Delta\le q_0^{-b}$
there, then on the annulus $\Delta$ is at most $Cq_0^{-b+C'j}$, by the
polynomial determinant and the inverse diagonal scalings. For $j$ up to
$b/(2\max(1,C'))$ use the inductive bound, and above this the
geometric bound on the mass. This proves \eqref{iis:tail}. The regular
case starts the induction, by submersion.

\emph{The fiber measure and $\Omega_x$.} The fiber measure just used,
for the full matrix map including the determinant coordinate, is a
constant multiple of $\Omega_x$ in our coset coordinates, independent
of the regular torus for spectra sufficiently near one before
subtraction. Indeed, in geometric diagonal coordinates the differential
of conjugation on the root spaces has absolute determinant $|D_M(x)|$
relative to the quotient of the group form on $M'$ by the logarithmic
form of the torus. The paired root coordinates on $M$ and $M'$ agree,
and the map on the remaining diagonal directions has absolute
determinant the Vandermonde, hence $|D_M(x)|^{1/2}$ up to a fixed
factor. More explicitly, use $d_0$ and all the coefficients except the
individual determinants as quotient coordinates on $M$. After
splitting, the section into $T$ can be taken multiplicative and lifted
to the diagonal tori of the general linear groups. In each derived
factor, removing the determinant removes a primitive product
coordinate from the full diagonal lattice; this changes neither
Jacobian except by units near the identity. The change of section is
triangular in $d_0$. The split root forms and the integral torus forms
are invariant in absolute value under transport, and the change to
fixed rational forms in the smooth quotient chart costs a single
constant. Equivalently, on each matrix factor one divides the product
over ordered differences of eigenvalues by the product over unordered
ones, with the torus quotient measured in logarithmic coordinates. In
particular, the central isogeny is never differentiated in the
directions of the torus.

\emph{The limit.} At the limit the measure on the regular nilpotent
fiber corresponds to a positive multiple of $I$. Indeed, the unique
flag of a regular nilpotent is given by the kernels of its powers, and
the flag together with its upper regular radical parametrizes the
regular orbit. The determinant of the tangent map of the flag variety
at the upper flag is inverse to the determinant on the radical, which
gives the invariant density $dk\,dv_M$ up to a constant, by the
transitivity of the compact group on the flag variety. The regular
orbit is a single orbit of $M'(K)$, by the cyclic form, and the
vanishing of a simple coordinate has measure zero. To compute the
constant take a small compact box at the upper regular unipotent
element with simple coordinates one. The coefficient map is smooth
there, by the companion slice, so the mass in the fiber measure is
constant and positive for all sufficiently close invariants, including
those of the pinned torus. For this torus the Iwasawa integral
computed above gives exactly
\[
 \Omega_t(f)= c_R\int f(k^{-1}v_M t k)\,dv_M\,dk ,
\]
because $u\mapsto u^{-1}tu t^{-1}$ is triangular with absolute Jacobian
$|D_M(t)|^{1/2}$. Its limit on the box is $c_R I(f)$, which proves the
constant in \eqref{iis:orbitalconstant}.

\emph{The coupling.} Finally, on the compact sets cut away the region
$\Delta<q_0^{-b}$ with $b=\lfloor\epsilon_0 m\rfloor$ in each factor;
the discarded masses are exponentially small. On the rest some maximal
minor of $df$ has valuation at most $C(1+b)$, by the Nullstellensatz
applied to the cyclic coefficients and the minors, using the companion
slice. Partition into balls of precision $l=C_1(1+b)$, for a
sufficiently large fixed $C_1$; the cut is constant on these balls.
Replace the coordinates of the domain that index a chosen minor by the
corresponding components of $f$, keeping the others. On each ball the image is the value at the center plus the
lattice of the derivative, and the absolute Jacobian is constant,
because after the inverse derivative is applied the nonlinear terms
are strict contractions. For $\epsilon_0$ small, the change of the
coefficient vector from the limiting fiber to the moving one, or
conversely, with the remaining coordinates unchanged, belongs to that
lattice, since $m-O(1)>l+C(1+b)$ after fixed rescalings of the fields.
Thus the fiber measures of the two intersections are equal. Coupling
their conditional probabilities and using the analytic identification
of the cosets, which changes by $O(\varpi^{m-O(1)})$ on compact sets,
proves \eqref{iis:orbitalconstant}. The proof also gives $h_*\in
M'(K)$ taking $x$ to within precision $m-O(1)$ of a fixed upper
regular unipotent element of $M$: use the submersion at that point and
the uniqueness of the moving orbit. These arguments include the case
of an empty active system, by the direct calculation on the torus.
\space

\paragraph{The radial integral.}
We write the germ of the character at $x$ as the constant term of a
radial integral over the facets of the building
\eqref{iis:radialstart}, following \S\ref{pi:whittaker-germ-s4}, and
then reduce it, by the coupling \eqref{iis:orbitalconstant}, to the
moments \eqref{iis:drop} times a radial factor $J_m$ of the torus
\eqref{iis:radialfinal}.

Let $P_M=MN$ be the standard parabolic subgroup with Levi subgroup $M$,
so that $U^+=NU_M$. For a facet $\tau$ put
\[
  a_\tau(y)=(-1)^{\dim\tau}\mathbf1_{{\rm Stab}(\tau)}(y)
                         \tr(X(y)\mid V_\tau).
\]
Choose a set $\mathcal E$ of representatives in the apartment of the
$P_M(K)$-orbits of facets; it is finite, since the Borel subgroup
already has finitely many orbits. Write $M_\tau$ and $N_\tau$ for the
stabilizers of $\tau$ in $M(K)$ and $N(K)$. For $h\in M'(K)$ put
$y=h^{-1}xh$ and define $n_y(v)\in N(K)$ by $n^{-1}yn y^{-1}=v$. This
is a bijection, by the filtration of $N$ by height outside $M$, on
whose vector quotients the diagonal maps are $\operatorname{Ad}(y)-1$.
Its Jacobian is $|D_G(x)/D_M(x)|^{1/2}$, because $x$ is compact and
opposite roots pair. In particular, for $y=h_*^{-1}xh_*$ take a fixed
$v$ with all omitted simple coordinates one, and put $g_*=h_* n_y(v)$.
This gives the approximation required in Proposition~\ref{iis:movegerm},
and by \eqref{iis:radius} the value $\chi(g_*)$ does not depend on the
choices for large $m$.

Write $\operatorname{CT}$ for the constant coefficient of the Laurent
expansion at $s=0$, and put, for $s>0$,
\[
 W_s(g_0,\tau)=
   \int_{R'(K)}\exp\left(-s\max_{z\in\bar\tau} b_o(rg_0 z)\right)
                                                 d\mu_{R'}(r).
\]
Then
\begin{equation}\label{iis:radialstart}
\begin{split}
 &|D_G(x)|^{1/2}\Theta_X(x)
  =\operatorname{CT}
    \sum_{\tau\in\mathcal E}
        \frac{1}{\operatorname{vol}(M_\tau)\operatorname{vol}(N_\tau)}\\
 &\hspace{35mm}{}\times
          \int d\Omega_x(y)\int_{N(K)}
             a_\tau(v y)\chi(h)W_s(h n_y(v),\tau)\,dv .
\end{split}
\end{equation}
Here the integral defining $\Omega_x$ is taken over the conjugators
$h$, and the integrand does not depend on the lift of $h$ modulo
$R'(K)$.

To verify this identity take representatives $b$ in a compact subset
of $T'(K)$ for $M'(K)/{\rm im}\,M(K)$. Compute at $b^{-1}xb$ with radial
center $b^{-1}o$, a special vertex that is fixed for large $m$,
multiply by $\chi(b)$, and integrate over the representatives with the
quotient probability. The admissible radial complexes and the trace on
the fixed facets are those of \S\ref{pi:whittaker-germ-s4}. Weak
dominance still gives a convex radial height that is affine on
simplices, and proper, since it is strictly positive on the nonzero
dominant rays. We give the pointwise justification for this torus.

If $g_0^{-1}xg_0$ lies in a fixed compact set, then some $r g_0$ with
$r\in R'(K)$ moves $o$ by at most $C(1+m)$ and has entries and inverse
entries bounded by $q_K^{C'(1+m)}$ in fixed faithful adjoint
coordinates. Indeed, over the splitting field write $p^{-1}g_0=t u k$
in split Iwasawa coordinates. The root coordinates of $u$ satisfy
this bound, by successive triangular inversion along the root heights,
using the root differences of $x$. Thus $g_0o$ is at distance
$O(1+m)$ from the point of the split apartment of $R'$ with coordinate
$\nu(t)$ in this frame; for instance, translating the root
filtrations by a strictly dominant cocharacter of size $O(1+m)$ puts
$u$ in a fixed compact set. The Galois orbit of this point of the
apartment has diameter $O(1+m)$, since $g_0o$ is fixed. Average that
orbit in the apartment and use the full rational lattice of
translations in the invariant directions; after such a translation the
torus coordinate also has norm $O(1+m)$, which proves both bounds. The
argument applies to all sufficiently small perturbations in the torus.

For fixed $m$ this proves uniform constancy on a neighborhood in the
torus, for all truncations: write a fixed facet as $g_1\tau$ and use
the bound with $g_0=bg_1$. Conjugation of the perturbation by $g_0$
agrees with conjugation by $r g_0$ in the expression $g_0^{-1}xg_0$,
so it lies in the kernel of the coefficient system for a sufficiently
small perturbation. Apply the same argument in reverse. Transverse
conjugation and torus perturbation give an open chart, by
invertibility on the root spaces. Use conjugators fixing the center of
truncation. Averaging over a small open set in this chart has
finite-dimensional image, eventually contained in the span of the
retained vertices, and gives the same eventual trace on smaller open
sets, exactly as for \eqref{pi:whittaker-germ-6}. For fixed $m$ the
stabilization can be taken uniform in $b$: the centers range over a
finite set, and the neighborhoods just obtained cover a compact family,
on each piece with the same center and the same truncated traces. No
estimate of the stabilization radius as $m$ varies is needed.

The stabilizer in $P_M(K)$ of a facet of the apartment is
$M_\tau N_\tau$. Indeed, a stabilizer preserves types and the ray from
each vertex in the direction of a split central cocharacter
contracting $N$; far enough along the ray the unipotent part fixes the
translate, and the Levi part commutes with the translation, so it
fixes the initial vertex. Left Haar measure in the order $h_0 n$ is
$dh_0\,dn$, so the sum over the facets divides by the two stabilizer
volumes. After integration over $b$, the element $h=b h_0$ has the
chosen measure on $M'(K)$, the weight is $\chi(h)$, and the radial
center on $hn\tau$ is $o$; no adjoint equivariance of the coefficient
system is used. Change the variable $n$ to $v$ and disintegrate $h$
over $R'(K)$ to obtain the integrand of \eqref{iis:radialstart} with
the radial cutoff. Multiply the cutoff at height $R_0$ by $s e^{-s R_0}$
and integrate, as in \S\ref{pi:whittaker-germ-s4}. The stabilized
value is the constant coefficient, which proves the formula once the
following bounds are established.

For this purpose disintegrate $R'(K)$ over the compact group $Q(K)$
with kernel $Z'(K)$, using finitely many relatively compact sections,
which exist because the kernel is induced and by smoothness. The
measures are multiplicative, by the primitive geometric lattice
sequence. On the valuation lattice of $Z'(K)$ the maximum in $W_s$ is
a maximum of a fixed finite set of linear forms with shifts $O(1+m)$ on
the support, after the translation of $g_0$ above. Indeed, apply
\eqref{pi:whittaker-germ-4}, using the equivariance of the retraction
under the torus, and take maxima over the finitely many vertices. The
unshifted maximum on $A$ is $H(t)=\xi({\rm dom}(t))$. The lattice
estimate of \S\ref{pi:whittaker-germ-s1} therefore gives a pole of
order at most $a$ and a constant term $O((1+m)^a)$. An additional
scalar shift $z$ in the height gives the same estimate with
$1+m+|z|$. For each fixed bound on the shifts, the proof there gives
common geometric denominators and bounded numerators on a disk about
zero. These estimates justify the integrations, including the passage
to the constant coefficient. With unbounded valuations of the simple
coordinates one uses the exponential tails of
\S\ref{pi:whittaker-germ-s2} for the additional shift, or expands the
extra exponential to order $a$.

\paragraph{The surviving coefficient.}
Couple the Levi orbit on the support of \eqref{iis:radialstart} by
\eqref{iis:orbitalconstant}, keeping $v$ as a separate variable. Both
$y$ and $v$ are confined to compact sets by the factorization of the
stabilizers. Use slightly larger compact open sets, so that the return
to that support is effected by $a_\tau$ itself. The mass excluded in
the coupling costs $o(1)$ in the constant term, by the polynomial
bound. Write $k\tau=b_0\tau'$ with $b_0\in B_M(K)$ and
$\tau'\in\mathcal T$. These are exactly the $B_M(K)$-orbits in this
$M(K)$-orbit of facets of the apartment, by retraction along $N$ to the
enlarged building of the Levi subgroup and then along $U_M$. Thus each
$\tau'$ is used with exactly one $\tau\in\mathcal E$, and only finitely
many $b_0$ are needed, since $K_M\tau$ is finite. Put
\[
 v'=b_0^{-1}(k v k^{-1}v_M)b_0,\qquad
 g'=h n_y(v) k^{-1}b_0 .
\]
Then $g'\tau'=h n_y(v)\tau$ and $\chi(g')=\chi(h)$, and on the coupled
part $g'^{-1}xg'$ is within precision at least $c' m$ of $v'$; indeed,
the possibly large element $n_y(v)$ has already been eliminated in the
exact equation returning $vy$. For large $m$ the transported
coefficient is exactly $a_{\tau'}(v')$, by the fixed level. The change
of variables gives $dv\,dv_M=\delta_B(b_0)\,dv'$, where the modulus is
the absolute determinant on the positive radical, since $k$ has
modulus one on $N$.

Exclude the $v'$ with some simple valuation greater than $\epsilon' m$,
for a sufficiently small $\epsilon'$; again this costs $o(1)$, by the
exponential tails. Equation \eqref{iis:radius}, with $g_*$ as the first
conjugator, now gives
\[
\begin{aligned}
  \chi(h)W_s(h n_y(v),\tau)&=
   \chi(g_*)\,\chi(t(v'))^{-1} e^{-s z_{\tau'}(v')}\,J_m(s),\\
 J_m(s)&=\int_{R'(K)} e^{-s b_o(r g_*o)}\,d\mu_{R'}(r).
\end{aligned}
\]
The compensating translate disappears under the integration over the
torus. On the right extend back to the full limiting measure; by the
bound with additional shift just proved and the Cauchy--Schwarz
inequality, using all the moments of the valuations, this still costs
$o(1)$ in the constant term.

To compute the stabilizer coefficient, integrate $\mathbf1_{h_0\tau=\tau'}$
by the Iwasawa decomposition in $M(K)$. For $k\tau=b_0\tau'$ the
admissible Borel elements are the stabilizer of $\tau'$ translated on
the right by $b_0^{-1}$. Thus
\[
 \operatorname{vol}(M_\tau)
  =c_{\rm Iw}\operatorname{vol}(U_{M,\tau'})
    \int_{k\tau\in B_M(K)\tau'}\delta_{B_M}(b_0)\,dk ,
\]
and $\operatorname{vol}(N_\tau)=\delta_N(b_0)\operatorname{vol}(N_{\tau'})$.
After integration in $k$, this converts $\delta_B(b_0)$ divided by the
two volumes into $1/(c_{\rm Iw}\operatorname{vol}(U^+_{\tau'}))$.
Consequently
\begin{equation}\label{iis:radialfinal}
\begin{split}
 &|D_G(x)|^{1/2}\Theta_X(x)=
  \frac{c_R}{c_{\rm Iw}}\chi(g_*)\\
 &\qquad{}\times\operatorname{CT}
       \left[J_m(s)\sum_{\tau'\in\mathcal T}\int
          c_{\tau'}(v')\chi(t(v'))^{-1}e^{-s z_{\tau'}(v')}\,dv'\right]
       +o(1).
\end{split}
\end{equation}
These manipulations of constant terms precede the limit in $m$; in
particular the discarded restrictions need not themselves have a
transform that is holomorphic at zero.
\space

\paragraph{Volumes and local constants.}
By \eqref{iis:drop}, only the leading coefficient of $J_m$ survives in
\eqref{iis:radialfinal}. By the lattice estimate applied over $Q(K)$,
this coefficient is
\[
  [s^{-a}]J_m(s)=\mu_Q(Q(K))\,\mu_{Z'}(Z'_c)\,
                 |\mathcal N|\prod_{\chi_i=1}\xi_i^{-1}.
\]
Indeed, in the omitted basis the integral of $e^{-H}$ over the dominant
simplicial cone is $\prod_{\chi_i=1}\xi_i^{-1}$, and the other chambers
give the same integral, by Lemma~\ref{iis:chambernumber}, since the
rational Weyl elements preserve the valuation lattice. The formula
includes the case $a=0$. Now $T'=Z'\times T_0$ in simple coordinates,
so after \eqref{iis:orbitalconstant} the factor multiplying
$\chi(g_*)d(1)\prod_{\chi_i\ne1} C_i^{-1}$ is
\[
                  |\mathcal N|
                      \frac{\mu_Q(Q(K))}{\mu_{T_0}((T_0)_c)} .
\]

We compute this ratio directly. In a factor of degree $d$ over $K_i$
as in \S\ref{iis:facetorus}, let $e$ and $f$ be the ramification index
and the residue degree of the cyclic extension $\widetilde K_i/K_i$,
and $D_i$ its discriminant exponent. The contribution of the factor is
\[
       e\,q_i^{-D_i/2}\frac{1-q_i^{-f}}{(1-q_i^{-1})^d}.
\]
Indeed, the integral basis of the ring of integers of $\widetilde K_i$
maps into the split coordinates of the restriction of scalars with
determinant of absolute value $q_i^{-D_i/2}$, by the trace
discriminant, and on the units the logarithmic denominator has modulus
one. Divide this mass of the units by the mass of the units of $K_i$,
count the $e$ classes of valuations, and divide by the $d-1$ remaining
compact masses. Restricting scalars further to $K$ costs the same
discriminant factor on both sides, since the ranks over $K_i$ agree.

Since $d$ is prime, either $e=1$ or $e=d$. For $e=1$ the values
$\rho_i$ on the active factor run through all the nontrivial $d$-th
roots of unity, so
\[
 \prod_{\rm factor}|C_i|=
  \prod_{\rho\ne1,\ \rho^d=1}
       \frac{|1-q_i^{-1}\rho|}{(1-q_i^{-1})|1-\rho|}
  =\frac{1-q_i^{-d}}{d(1-q_i^{-1})^d}.
\]
For $e=d$ all the $d-1$ nontrivial characters have the same conductor
exponent $b$, and $D_i=(d-1)b$. To see this, note that the lower
ramification filtration has a single break $b-1$, which is also its
upper break, since the index before it is one; by reciprocity on the
units it gives the conductor $b$. In this totally ramified extension a
uniformizer gives an integral power basis, and the derivative of its
minimal polynomial is the product of its differences from its $d-1$
other conjugates, each of valuation $b$ in $\widetilde K_i$; this gives
the discriminant. Each Gauss factor has modulus
$q_i^{-b/2}/(1-q_i^{-1})$. In either case the contribution is
$d\prod_{\rm factor}|C_i|$, and by Lemma~\ref{iis:chambernumber}
\begin{equation}\label{iis:masscancel}
    |\mathcal N|\frac{\mu_Q(Q(K))}{\mu_{T_0}((T_0)_c)}
                     = |C_W(g)|\prod_{\chi_i\ne1}|C_i| .
\end{equation}

The phase of $\prod_{\chi_i\ne1} C_i^{-1}\chi_i(u_i)^{-1}$ is
$\epsilon_L(V_H-V_G,\psi_K)$. Indeed, for $a_i>0$ the phase of
$C_i^{-1}$ is
\[
 \rho_i^{a_i} q_i^{-a_i/2}
 \sum_{v\in(\mathcal O_i/\varpi_i^{a_i})^\times}
            \chi_i(v)^{-1}\psi_i(v/\varpi_i^{a_i}),
\]
which is the local constant of the one-dimensional representation with
$\psi_i$, in the Langlands normalization at the central point, by
\cite[\S\S3.4, 3.6]{iitTateSC}; removing the additive scaling gives the
factor $\chi_i(u_i)^{-1}$. For conductor zero the root number with
$\psi_i$ is one, and the remaining phases of the $C_i$ cancel: the
quadratic factor at $-1$ is positive, and the cubic ones occur in
inverse pairs over the same field. Induce the virtual differences
$\eta_i-1$, of dimension zero, and use \eqref{iis:linearized}; the
induced representation is self-dual. Together with
\eqref{iis:radialfinal}, \eqref{iis:drop}, \eqref{iis:masscancel} and
the formula for $d(1)$, this proves the first limit of
\eqref{iis:twogerms}.

\paragraph{The splitting invariant at the upper chart.}
It remains to compute the phase in the second limit of
\eqref{iis:twogerms}, that of the transfer; unlike the first limit, it
cannot be obtained from absolute values. At $g_*^{-1}xg_*$ the flags of
the ordered torus tend to the upper flag, by the incidence argument
above. Over a fixed splitting field write this point as $h t h^{-1}$
with $h$ in the simply connected group, which is possible by Hilbert's
Theorem~90 for the split torus. Write $h\dot w=\bar n_w a_w n_w$ in the
big cell, with $a_1=1$ after right multiplication by the torus. Then
$\bar n_w\to1$ and
\[
        \alpha_i(a_w)(1-(w\alpha_i)(t))(n_w)_i\sim 1,
\]
where $\sim$ now means that the ratio tends to one. The rank-one
calculation for the lifts used above gives
\[
   ws_i(a_{ws_i})\sim w(a_w)(w\alpha_i)^\vee((w\alpha_i)(t)-1),
   \qquad
   w(a_w)\sim\prod_{\beta>0,\ w^{-1}\beta<0}
                                   \beta^\vee(\beta(t)-1),
\]
the first for a step that increases the length. If $w=w_\gamma$ is the
Weyl part of $h^{-1}\gamma(h)$, comparing the torus factors of
$\gamma(h)$ and $h\dot w$ gives $h^{-1}\gamma(h)=w(a_w)^{-1}\dot w$
exactly. Thus in \cite[(2.1.2)--(2.1.4)]{piKS} choose $a$-data with
\[
                         a_\beta\sim(\beta(t)-1)^{-1},
\]
on the asymmetric orbits taking the right side on one orbit and its
negative on the opposite orbit. On a symmetric orbit the conjugate of
$d_\beta=(\beta(t)-1)^{-1}$ in the quadratic field of the root is
$-1-d_\beta$; adding an element of trace one makes it anti-invariant,
also in characteristic two. The splitting cocycle then tends to one
and is eventually a coboundary. Indeed, at precision $l$ reduce the
cocycle additively modulo errors of precision $2l-O(1)$, and use the
homotopy given by averaging with an element of trace one on the
semilinear cochains of the Lie algebra; correct by the resulting torus
element in coordinates near one and iterate, with bounded losses, to
obtain a convergent coboundary correction.

Use trivial $\chi$-data on the asymmetric orbits and fixed finite
ones on the others. The character comparing the tori is fixed and
trivial near one. At a symmetric root the argument
$(\beta(t)-1)/a_\beta$ is asymptotic to $a_\beta^{-2}$, and since
$a_\beta^2$ is minus its norm, either convention of reciprocity gives
the quadratic character of the root field at $-1$. When the smaller
ordering is a Borel ordering, no symmetric orbit is removed by the
roots of the smaller group. The product of these signs is
$\det(V_G-V_H)(-1)$. Indeed, the ratio of the two determinant
characters is $\det(w_\gamma)$, the parity of the inversions on the
positive roots, which is the product over the orbits of pairs of roots
of the signs by which an orientation of the pairs changes. A symmetric
orbit contributes, by the coset formula, the transfer of the sign
character of the stabilizer of a pair $\{\beta,-\beta\}$, which is $-1$
on the elements interchanging $\beta$ and $-\beta$; so reciprocity
evaluates it at the same $-1$ in the field of the unoriented pair;
the asymmetric orbits have an invariant orientation. Multiplying by the
Whittaker factor $\epsilon_L(V_G-V_H,\psi_K)$ now gives
$\epsilon_L(V_H-V_G,\psi_K)$, because the square of the former is the
determinant at $-1$ just obtained, by self-duality. At $x$ multiply by
$\chi(g_*)$.

Finally, every smaller ordering is a Borel ordering: its torus has
maximal split rank in $H$, where the centralizer of a maximal split
torus is a Borel torus. Choose one such ordering as base. For any other
coset in $W(D)\backslash W$, the transported action differs from it by
elements of the smaller Weyl group, so it preserves some smaller
chamber, and after this chamber is moved back it is exactly $g$. Thus
the orderings are indexed by $W(D)^g\backslash C_W(g)$. On each of them
the smaller normalized character tends to $|W(D)^g|$, by
\eqref{pi:whittaker-germ-1} with the lifting and restriction argument
of Lemma~\ref{iis:germ}. The trajectories chosen at the start have the
required linear bounds on the valuations even after lifting: the
rational inverse of the finite map of tori, cleared by a common
integer, is a monomial map, and the corresponding roots pull back to
the same powers. Stability makes the Whittaker average one, and the
phase just computed is common to the orderings. Summing over the
orderings gives $|C_W(g)|$, which proves the second limit of
\eqref{iis:twogerms} and completes the proof of
Proposition~\ref{iis:movegerm}.
\space

\subsubsection{The coefficient at a nonzero frequency}
\label{iis:freqproof}

We now combine the section of \S\ref{iis:moving} and the local limits
of Proposition~\ref{iis:movegerm} to compute both sides of the
stable expansion at a nonzero frequency. The result is the identity
\eqref{iib:frequency}, which locates the reference line of each member
once its total is known.

\begin{proposition}\label{iis:freq}
Let $G$ be a quasi-split simply connected group of type ${}^3D_4$ or
${}^6D_4$, a quasi-split group of type $E_6$, split or outer, or split
$E_7$. Suppose that the principal identity \eqref{iis:principalvalue}
holds for the proper groups obtained by the deletions listed in the
proof. Then on every complete list with trivial Arthur homomorphism,
\eqref{iib:frequency} holds at each nonzero $\zeta$. No witness on the
list of $G$ is needed.
\end{proposition}
\begin{proof}
Only the classes $\zeta$ that occur on the list matter, since the other
equations are empty, and these are unramified outside $P$. The count of
lifts in \eqref{iis:movinglift} requires a representative $\alpha$ of
the class; we take one pulled back from the components of a
contributing member. The section by root vectors constructed in
\S\ref{iis:moving} is then unramified wherever the pinned action and
$\alpha$ are.

\emph{The deletions.} For triality a nonzero class restricts
nontrivially to the kernel of the pinned action. Indeed, the normal
subgroup of order three has zero invariants and zero first cohomology
on the center of the spin group, so inflation from the diagram group
contributes nothing. The image of the restriction is the full group of
translations of the four tips, since the action of order three is
irreducible over $\mathbb F_2$. The orbit with positive coordinate is
then the set of tips or the hub, leaving $A_1$ or $A_1^4$. On either
form of $E_6$ the restriction to the kernel of the pinned action is
likewise nonzero, by coprimality with three, so it cycles the three
arms of the extended star. Deleting the hub, the inner vertices or the
tips gives $A_2^3$, $A_1^4$ or $D_4$, respectively, the last with a
transitive action on its three outer nodes. The diagram involution may
interchange two arms and does not change this list. On $E_7$ the
symmetry interchanges the two arms of length three. Deleting the hub
or the short tip gives $A_3^2+A_1$ or $A_7$, and deleting the pair at
distance one, two or three from the hub gives $A_2^3$, $D_4+A_1^2$ or
${}^2E_6$, respectively; the action on $D_4$ there fixes a tip. In
each case the translation action on the affine diagram also follows
from its free transitive action on the nodes of coefficient one, whose
vertices are the images of zero under the symmetries of the alcove.
All central tori and the induced actions on the remaining vertices
are retained. The proper calculations with \emph{fixed} lifts on these
groups use \S\ref{iis:properlists}. In particular triality can be
treated before $E_6$, and outer $E_6$ before the full calculation of
the frequencies on $E_7$.

\emph{The automorphic side.} In the proof of
Proposition~\ref{iis:stableexpansion} use the translating tests with
their Fourier weight at $\zeta$ instead of the constant weight at the
root. The conductor bound and the detector argument of
\S\ref{iis:detect} hold before this weighting. On the finite union of
the regular charts one can take a common set of detectors, or enlarge
it when the charts are refined: the projection on any earlier finite
list is unchanged, by orthogonality of characters. The translation at
$u$ is also made split for the finite section above. The isolation
proof uses the inverse lists of \eqref{iis:movinglift} at the first
descent, and all later descents are at fixed lifts. The comparison of
the torus weights, the good spherical pullbacks and the cancellation
of \eqref{iis:weylremove} apply, by the section and the calculation of
the global product in \S\ref{iis:moving}. Thus the automorphic Fourier
component, as a function of the characters at the places of $P$, is
\[
           \frac1{|Z_*^\Delta|}
              \sum_{d\text{ at }\alpha}\mathcal T_d
                                              \mathcal P_{H_d}.
\]
In particular no unknown principal term of the rank of $G$ occurs.

\emph{Evaluation.} At each place of $P$ the right side transforms under
conjugation by the local character $\chi$ of \S\ref{iis:facetorus}. So
does the automorphic finite combination of products of characters.
Indeed, the common invariant open set can be taken invariant under
adjoint conjugation, and equality on regular boxes gives equality of
the locally constant densities there; independence of characters, as in
Lemma~\ref{iit:cutoff}(i), then gives the transformation law in each
variable. Apply the first limit of \eqref{iis:twogerms} to that
combination, one variable at a time, or first expand in independent
characters in the remaining variables. This gives the generic
measurement for the pinned Whittaker datum. For a translation $\gamma$
on the spherical levels a member contributes $m_{i\one}(\gamma|_{B_i})$,
by \S\ref{iib:tworef}. With the corresponding Fourier orientation the
result is
\[
           \sum_{i:\zeta\in B_i}
                     \frac1{b_i}\sum_\beta
                              \beta(\zeta)m_{i\one}(\beta).
\]
Inverting all the conventions at once gives the complex conjugate
equality, so this choice is immaterial. On the other side use the
proper identities \eqref{iis:principalvalue} and the second limit of
\eqref{iis:twogerms} at the same points. The stable characters at the
identity have generic dimension one, by Theorem~\ref{pi:ordinary}(vi),
also on the central quotients, by \eqref{pi:central-branching-1}.
Thus, by \eqref{iis:moveweight}, the result is
$\sum_{i:\zeta\in B_i}1/b_i$, which proves the proposition.
\end{proof}

In particular, once $N_i=1$ is known for every member, the remaining
reference line of each member is at the trivial character. Indeed, the
difference between one and the real part of its value at each tested
element is nonnegative, and these differences have sum zero with
strictly positive weights. This use of a nonzero frequency is distinct
from the calculation of the \emph{mean} or of a retained index in
$C_i$: those calculations use only fixed lifts and do not require the
outer deletion ${}^2E_6$ of $E_7$.
\space

\subsection{Comparison in a cyclic extension}\label{iis:cyclic}

This subsection treats the cyclic comparison of \S\ref{iib:prime}. The twisted classes of
$\operatorname{Res}_{E/F}G_E$ above a rational invariant are classified
by a two-term complex of tori. We compute the obstruction to a
rational representative \eqref{iis:obstruct} by a pairing with the dual
complex, evaluated on explicit dual Weil pairs $y_s$; after averaging
over the detectors, only the pairs with a fixed lift remain.

The degree of the extension is denoted by $h$, so $h=l$ in a step of
prime degree. The group $G$ at the root of the induction is quasi-split
and simply connected, with adjoint dual group $J$ and pinned action
$\delta$. Write $E/F$ for the cyclic extension, $w$ for its character,
and $\theta$ for the generator acting on
$D_E=\operatorname{Res}_{E/F}G_E$. Use a lift
$\tilde w:\Gamma_F\to\Z/(hm_0)$ of $w$, with $m_0$ divisible by $|W||\Delta|$ and killing the groups
$S_i$ of the upper list. Orient $\theta$ so that the dual of the
differential $1-\theta$ on the torus is $1-c$, where $c$ is the cyclic
shift in the dual action $\operatorname{diag}(\delta_\nu)c^{w(\nu)}$;
changing the generator and the orientation together gives the same
comparison. There is no restriction on $h$ prime to $p$.

\subsubsection{The obstruction to a rational representative}

By Lemma~\ref{iis:paircount}, a free rational invariant of the product
around the cycle has a rational representative $\gamma\in G(F)$.
Suppose that its torus $P_\gamma$ is elliptic, and put
\[
  T=\operatorname{Res}_{E/F}(P_\gamma)_E,\qquad
  C=[T\xrightarrow{f=1-\theta} T],\qquad A=\widehat P_\gamma^{\,\Gamma_F}.
\]
The two cohomology tori of $C$ are $P_\gamma$ and $P_\gamma$, by the
diagonal and the norm. Indeed, after splitting, taking consecutive
differences identifies the quotient by the diagonal with the kernel of the product on the
integral lattices, and inserting one entry gives a section of the
product.

\emph{Twisted classes.} Consider pairs $(V,\tau)$ of a one-cocycle $V$
of the torus and an element $\tau$ with $d\tau=f(V)$, modulo the pairs
$(da,f(a))$. Over $K=F$ or $F_v$, the classes with $N\tau=\gamma$ are
exactly the rational twisted classes above this invariant. Indeed,
write a representative as $k_0(\tau\theta)k_0^{-1}$ over a separable
closure, by successive elimination around the cycle. A conjugator
between two such toral tuples with prescribed product is toral: its
first coordinate centralizes $\gamma$, and all the others are forced.
Thus $V(\sigma)=(k_0^{-1}\sigma(k_0))^{-1}$ gives the pair, and its
changes are exactly the given coboundaries. Conversely, trivialize
$V^{-1}$ in $D_E$, by the vanishing of the first cohomology of a simply
connected group over the inducing fields; changing the trivialization
is rational conjugacy. The stabilizer is $P_\gamma$. The right class arising
from a change of the untwisted frame enters here with the inverse sign.

\emph{The dual pairs.} We give the pairing and its global test
explicitly. For $s\in A$ put
\[
 B_s=(s,1,\ldots,1),\qquad
 g_s(\nu)=\prod_{0\le j<\tilde w(\nu)}c^j B_s,\qquad
                    y_s=(g_s^{-1},B_s).
\]
The exponent may be represented by any nonnegative lift, since
$s^{m_0}=1$: the finite action on the torus is through a subgroup of
$W\rtimes\Delta$ with zero norm on the rational lattice, by anisotropy.
Concatenation gives the cocycle identity and
$(1-c)g_s(\nu)^{-1}=c^{w(\nu)}B_s/B_s$. Thus $y_s$ is a dual Weil pair,
multiplicative in $s$, on the whole group $A$.

\emph{The pairing for a two-term complex.} For a general two-term
complex of tori $[T_0\xrightarrow f T_1]$, embed $T_0$ by $j$ in an
induced torus $Q$, for instance by restriction of scalars from a
splitting field, and put
\[
 R=(Q\times T_1)/\{(j(a),f(a)^{-1})\},\qquad
                  i(q)=[q,1],\quad \iota(t)=[1,t].
\]
The map of complexes from $[T_0\to T_1]$ to $[Q\xrightarrow{i} R]$ is a
quasi-isomorphism, since its cokernel is the identity of $Q/j(T_0)$. A
geometric $a$ with $da=jV$
exists by Hilbert's Theorem~90, and the class of the pair is that of
$r=i(a)^{-1}\iota(\tau)\in R(K)$ modulo $iQ(K)$. For a dual pair
$(t,B)$ with $dB=\widehat f(t)$ choose $\hat b\in\widehat Q$ above $B$,
and put
\begin{equation}\label{iis:complex}
           \langle(V,\tau),(t,B)\rangle_C
                       =\langle r,(d\hat b,t)\rangle_R .
\end{equation}
The constraint on $(t,B)$ says exactly that this cocycle lies in
$\widehat R$. Its image in $\widehat Q$ is a coboundary, so the choice
of $a$ disappears. Changing $\hat b$ changes the cocycle by a
coboundary in $\widehat R$, and changing either pair by a coboundary is
absorbed by the same formulas. Taking the product of two embeddings and
using the projections proves independence of the embedding, by
functoriality of reciprocity for tori. For a morphism of complexes use
the graph embedding into the product to obtain compatible resolutions.
Thus the restrictions to the diagonal in degree zero and to the norm
in degree one are the usual Tate and torus pairings, in the convention
of \eqref{iis:pinphase}. For the first restriction one has $T_1=1$, the
point is the class of $a^{-1}$, and the dual cocycle is the boundary of
$B$; this is the calculation of the connecting map in
\S\ref{iis:detect}, with the inverse on the trivialization. In
characteristic zero the same resolution gives the pairing of
\cite[Appendix A, (A.3.12)--(A.3.13)]{piKS99}, by functoriality and the
restriction in degree one, with the conversion of reciprocity
conventions of \cite[\S4.3]{piKS}.

\emph{The obstruction.} Return to the complex $C$ and take local classes
$x_v$ above the given $\gamma$, integral at almost all places. Then
\begin{equation}\label{iis:obstruct}
   \mathbf1_{\rm rational\ image}((x_v))=
          \frac1{|A|}\sum_{s\in A}
                       \prod_v\langle x_v,y_s\rangle_C^{-1},
\end{equation}
and if $(x_v)$ lies in the rational image, the number of global
classes in its fiber is $|D_{P_\gamma}|$, with $D_{P_\gamma}$ as in
\eqref{iis:torusloc}.

Indeed, let $B_0=iQ$. The two exact sequences of tori
\[
 1\to P_\gamma\to Q\to B_0\to1,\qquad
 1\to B_0\to R\xrightarrow{\bar N}P_\gamma\to1,\qquad
                         \bar N[q,u]=Nu,
\]
show that a nonempty fiber of the map to points is a torsor under
$B_0(K)/iQ(K)=H^1(K,P_\gamma)$, which gives the count by \eqref{iis:torusloc}.
Represent the local classes by $r\in R(\A)$ with $\bar N r=\gamma$. At
almost all places the diagrams extend integrally, and the
representatives can be chosen integral by Lang's theorem and smooth
lifting. On the original support this condition holds: at a place of
good regular reduction the norm can be lifted integrally, since its
kernel is a torus, and the transporter between integral
representatives is a smooth torsor under a torus, so it has an
integral point.

By \eqref{iis:complex} the tests on $r$ are automorphic characters
trivial on $iQ(\A)$, and they detect every such character. Indeed, by
global Langlands reciprocity for tori (see \cite[\S\S1--2]{iisMO}),
choose a Weil cocycle in $\widehat R$ giving a prescribed character of
this kind. Its image in $\widehat Q$ is a coboundary, by Shapiro's lemma
and reciprocity on the inducing fields, so it has the form $(d\hat
b,t)$ above. The corresponding point $B$ has product some $s\in A$.
After a dual coboundary one may arrange $B=B_s$, by cyclic
differences; the remaining ratio of cocycles is diagonal, so it is
evaluated on the rational point $\gamma$ and gives one. Finally,
$R(F)iQ(\A)$ is closed in $R(\A)$. Its image under $\bar N$ lies in the
closed discrete subgroup $P_\gamma(F)$, and each occupied fiber is a translate
of $B_0(F)iQ(\A)$, which is open and closed in $B_0(\A)$, by smoothness
and integral surjectivity at almost all places. Separation by
characters on the locally compact abelian quotient now proves
\eqref{iis:obstruct}. Membership in the rational image is equivalent
to global representability, by the description modulo $iQ$ and the
same integral surjectivity. In particular the argument does not
presuppose a global twisted lift when all the local fibers are
nonempty.

\emph{Conjugation by the diagonal.} Conjugation by a diagonal element
of the adjoint group changes the torus class by the untwisted central
boundary on the diagonal, with the inverse in $V$. Indeed, a flat lift
of the conjugating element has central ratios between its descent
pullbacks, and these ratios are fixed by the permutation. By the
diagonal restriction of \eqref{iis:complex} the point is $s$. The
resulting character in \eqref{iis:obstruct} is therefore exactly the
one for the untwisted right class. The conductor bound and the
averaging over detectors of \S\ref{iis:detect} apply without change,
and after the averaging only the pairs with a fixed lift remain.
\space

\subsubsection{The crossed embedding and its unramified transfer}
\label{iis:crossmap}

The crossed terms of the comparison come from twisted endoscopy for
the automorphism $\theta$ of $D_E$. In this subsubsection we attach to
each pair with fixed lift an $L$-embedding of the smaller group into
the $L$-group of $D_E$, compute its Satake classes at the unramified
places, and fix the weights on twisted orbital integrals that realize
the obstruction \eqref{iis:obstruct}. The corresponding unramified
identity is Lemma~\ref{iis:cyclicsph}. Its proof is the twisted
fundamental lemma in characteristic zero, carried to the local
function field by the method of close fields.

Fix a representative of a pair with fixed lift as in
Lemma~\ref{iis:paircount}, with its ordering. Let $D=Z_J(s)^\circ$,
let $H$ be the quasi-split group with dual $D$ (the smaller group of
the untwisted calculation), and let $u_\nu$ be the correction cocycle
of \eqref{iis:corrected}. In $J^h$ put
\begin{equation}\label{iis:crossed}
 \tilde s=B_s c,\qquad
 (z,\nu)\longmapsto
           (\operatorname{diag}(z u_\nu)\,g_s(\nu),\nu).
\end{equation}
The connected centralizer of $\tilde s$ is the diagonal copy of $D$:
solving the centralizer equation successively around the cycle shows
that a centralizing element is diagonal with entry in $Z_J(s)$. The
entries of $g_s(\nu)$ are powers of $s$, so they centralize $D$. We
have $g_s(\nu)c^{w(\nu)}=(B_s c)^{\tilde w(\nu)}$, and the diagonal factor
$\operatorname{diag}(zu_\nu)$, followed by the pinned action, fixes
$s$. Hence \eqref{iis:crossed} is a homomorphism commuting with
$\tilde s$, with trivial twisting character. The Weyl components of
the descent of an ordered torus belong to $W(D)$, as in the proof of
Lemma~\ref{iis:paircount}, so the torus cocycle of
\eqref{iis:obstruct} is the one defined with this same $g_s$.

\paragraph{Satake classes.}
For an unramified Frobenius $\nu$ put $n=\tilde w(\nu)$, $d=\gcd(n,h)$ and
$e=h/d$. The place below $\nu$ has $d$ places above it in $E$, one
for each cycle of the shift by $n$ on the $h$ coordinates, and its
residue degree in $E$ is $e$. The Satake class at each of these $d$
places is
\begin{equation}\label{iis:cyclevalue}
                       s^{n/d}(z u_\nu,\nu)^e .
\end{equation}
Indeed, by the two facts just used, the cyclic part of the $e$-th
power of the image of $\nu$ is
$(B_s c)^{ne}=(B_sc)^{h\cdot n/d}=\operatorname{diag}(s^{n/d})$, and on
each cycle successive elimination reads off the class over $\nu^e$ of
the untwisted embedding. The power in \eqref{iis:cyclevalue} is taken
in the semidirect product. In
particular, let $\lambda$ be the image under \eqref{iis:corrected} of
a Langlands parameter of $H$ with trivial Arthur homomorphism. For
$\nu\in\Gamma_E$ we have $w(\nu)=0$, so $\tilde w(\nu)\in h\Z$, and the
restriction to $\Gamma_E$ of its image under \eqref{iis:crossed} is
\begin{equation}\label{iis:uppersection}
              \lambda(\nu)s^{\tilde w(\nu)/h}\qquad(\nu\in\Gamma_E),
\end{equation}
which is well defined since $s^{m_0}=1$.

\paragraph{The weights.}
Let $\delta\theta$ be a local twisted representative over a regular
ordering of $y\in H$, and let $x_\delta$ be its pair relative to the
rational representative $\gamma$ of the norm, as in \S\ref{iis:cyclic}.
On the twisted orbital integral of $\delta\theta$, normalized by the
root half-discriminant of the norm, we use the weight
\begin{equation}\label{iis:crossweight}
        \Delta^0_H(y,\gamma)\langle x_\delta,y_s\rangle_C^{-1}.
\end{equation}
It does not depend on $\gamma$: replacing $\gamma$ by another
rational representative multiplies the splitting factor by the
pairing with the right class of the change, and changes the toral
transporter, hence the second factor, by the inverse. For a global
rational $\gamma$ the product over all places of the weights is the
summand of \eqref{iis:obstruct}, by \eqref{iis:prodphase}.

We use the same stabilizer measure on $P_\gamma$ throughout. As in
\S\ref{pi:cyclic-pairs-s1}, the determinant of the twisted norm map
in the root directions is the root determinant of the norm, and in
the torus directions it has absolute value one, by the exact
sequence formed by the difference map $1-\theta$ and the product.
Consequently, on one ordered chart, the density of the pushforward of
a test function times Haar measure, divided by the root
half-discriminant, is the sum of the normalized twisted orbital
integrals. The same holds with the weights \eqref{iis:crossweight}
in the integrand, because these are locally constant by the smooth
charts of \S\ref{iis:cyclic} and \eqref{iis:complex}. We use this
prescription for compactly supported test functions on regular charts
at the places of the finite set where the test functions are
prescribed, and realize the resulting stable orbital integrals on $H$
by compactly supported test functions on the regular charts, as
after \eqref{iis:regularfactor}.

\begin{lemma}\label{iis:cyclicsph}
At an unramified place, with the standard hyperspecial subgroups and
an additive character of conductor zero, let $f$ be a spherical
function on $D_E$ and $f_H$ its pullback under the Satake map of
\eqref{iis:crossed}. Let $y\in H(F_v)$ be an element whose invariant
lies in the free open set of $G$, as in
Lemma~\ref{iis:paircount}(ii). Then the stable orbital integral of
$f_H$ at $y$ equals the sum of the twisted orbital integrals of $f$
with the weights \eqref{iis:crossweight}, over the rational twisted
classes above the invariant of $y$. In particular it vanishes when
there is no such class. The algebra $E\otimes_F F_v$ need not be a
field.
\end{lemma}
\begin{proof}
We first prove the identity over a field of characteristic zero
(Steps 1--3) and then carry it to the local function field by
comparing close fields (Steps 4--7).

\emph{Step 1. The endoscopic datum in characteristic zero.}
The rational pinned automorphism $\theta$ preserves the hyperspecial
subgroup and trivializes the pinned torsor. Hence the twisted
endoscopic group of $\tilde s$ is $H$, and its torus is identified
with the $\theta$-coinvariants of the torus of $D_E$ by the product.
The unramified Weil lift in \eqref{iis:crossed} centralizes the
datum, induces the pinned action, and gives a splitting of the
extension of the datum. On the Frobenius generator use
$\operatorname{diag}(u_\nu)g_s(\nu)$, lift it to the simply connected
group on this generator only, and take the inverse splitting. Then
the auxiliary characters of \cite[\S6.3]{iitWal} are trivial, as they
are for the untwisted datum.

\emph{Step 2. The transfer factor.}
We check that the absolute transfer factor of
\cite[\S\S2.2, 6.3]{iitWal} is the weight \eqref{iis:crossweight}.
Work on the full torus complex $C$ of \S\ref{iis:cyclic}: on the group
side project the point to the adjoint torus, and on the dual side
project the cocycle to $J^h$. These operations are dual to each other
by \eqref{iis:complex}. For $\delta\theta=k_0(\tau\theta)k_0^{-1}$
the entries on the group side and on the dual side are
\[
       (\operatorname{diag}(V_G)V,\tau),\qquad
       (\operatorname{diag}(t_{P_\gamma})g_s^{-1},B_s),
\]
with $V_G$ and $t_{P_\gamma}$ as in \eqref{iis:pinphase}. Indeed the fixed
pinning and the root representatives are diagonal, and the roots in
one permutation orbit are mutually orthogonal; we use the same
$a$-data on the restricted root system. Changing the diagonalizer
composes it on the right with $k_0^{-1}$, which gives
$V=(k_0^{-1}d_{\rm Gal} k_0)^{-1}$, where $k_0^{-1}d_{\rm Gal} k_0$
denotes the cochain $\sigma\mapsto k_0^{-1}\sigma(k_0)$. On the dual
side the ambient root correction and Weyl representative are
diagonal, and so are the inverse endoscopic representative and root
correction, with the same root characters. Between them the inverse
of the extension element contributes the additional factor $g_s^{-1}$,
which commutes with the endoscopic entries. The inverse correction
$u_\nu^{-1}$ of the untwisted datum remains in $t_{P_\gamma}$. The root factor
uses the product around the cycle, so it is the factor $\Delta_{II}$
of the untwisted datum. Pairing the diagonal splitting entry uses the
product $s$ of the entries of $B_s$, and pairing the diagonal torus
cocycle uses $N\tau=\gamma$. Altogether the transfer factor is the
untwisted factor times the inverse pairing in \eqref{iis:crossweight}.

\emph{Step 3. The fundamental lemma and the measures.}
Over a separable closure, successive elimination of the entries
around the cycle identifies the twisted centralizer of a twisted
element with the centralizer in $G$ of the product of its entries.
Hence the condition on $y$ says exactly that $y$ is strongly regular
relative to the twisted group in the sense of \cite[\S1.8]{iitWal}.
This is a condition on geometric classes, and it does not require a
rational twisted representative.

Apply \cite[\S\S2.7--2.8]{piLMW}, together with the case of an
elliptic torus in \cite[\S\S1--2]{iitLW}. Their hypotheses hold: the
group is unramified and quasi-split, the twisted point is
hyperspecial, $\theta$ has finite order on the center, the twisting
character is trivial, and the datum is unramified, as checked in
Steps 1 and~2. This gives the identity for spherical functions, with
the Satake map given by \eqref{iis:cyclevalue}. Here transfer is meant
in the sense of \cite[\S2.4]{iitWal}, whose notions \cite{piLMW} use
(\S1.4 there): the identity is required at every element that is
strongly regular relative to the twisted group, the twisted side being
the sum over the rational twisted classes above it. It therefore
includes the vanishing of the stable orbital integral when there is
no such class. In the case of an elliptic torus the statement of
\cite[\S2.2]{iitLW} concerns the elements with a rational twisted
representative. An element without one lies outside the hyperspecial
subgroup of the torus, because every point of that subgroup is the
image of a point of the hyperspecial twisted subspace
\cite[\S2.3]{iitLW}; there both sides vanish. It remains to compare
the measures. The map from the $\theta$-fixed torus to the
$\theta$-coinvariant torus is $[h]$, of local determinant
$d_\theta=|h|^{\dim P_\gamma}$; this is also the absolute value of the
determinant of $1-\theta$ modulo the diagonal. Thus the transfer
multiplier $d_\theta^{1/2}$ and the toral half-discriminant
$d_\theta^{1/2}$ cancel the denominator $d_\theta$ of the compatible
stabilizer measure, when the stabilizers are identified through one
coordinate. All stabilizers are connected here. This proves the
assertion in characteristic zero, in the measures fixed above, and it
is this identity, after the cancellation, that we carry to the local
function field.

\emph{Step 4. Close fields: groups and double cosets.}
The comparison with equal characteristic works even for a wildly
ramified ordered torus and for $p\mid h$, for the following reasons.
Use characteristic-zero fields with the same residue field and
uniformizers $\varpi$ with $\varpi^N=p$ over the unramified Witt
field, for arbitrarily large $N$. Their truncated rings, with their
unramified extensions and Frobenius, agree with those of the function
field. The integral points of the smooth pinned models and of their
unipotent radicals correspond at every fixed truncated length, with
the same masses, by lifting; this applies to the unramified
restriction of scalars as well. On a Cartan double coset
$K_0\lambda(\varpi)K_0$ write the measure as the probability on pairs
of integral arguments times the volume of the coset. This volume is
the index of the subgroup satisfying the conjugated integrality
condition, and it does not change, since the operations have fixed
bounded denominators in integral affine coordinates. More generally,
membership of a bounded argument in a fixed double coset is checked
on finitely many precision cells of compact parameters: at a given
point copy the two integral factors in its Cartan coset; then the
quotient from any sufficiently close point lies in the first
principal congruence subgroup. By smooth lifting the same cells cover
the copies.

\emph{Step 5. Close fields: the Satake transform.}
For the Satake integral, the Borel coordinates, including the torus
entries and their inverses, are bounded uniformly on such a support:
after unramified splitting they are regular on the closed Borel
subgroup and extend as functions to the affine group. Thus only
finitely many valuations occur. For the unipotent variable use a
fixed dominant dilation of the integral points containing the whole
bounded range, in root coordinates. Its determinant and the modulus
depend only on the common valuations and the residue field. Hence the
same cells give identical Satake transforms. Copy also the finitely
supported inverse transform on the smaller side; by injectivity of
the Satake transform it is still the required one.

\emph{Step 6. Close fields: balls of invariants.}
Now push the two weighted measures forward to a small ball in the
space of invariants, on which one branch of the map from the
invariants of $H$ has been chosen. Membership in the ball is tested
by finitely many regular functions after unramified splitting.
Indeed the sums over torus orbits extend by highest-weight
triangularity, using integral Weyl modules for the character lattice
of the group itself, and they span the invariants even after
reduction, since the Weyl group permutes monomials. On the cyclic
group take these functions on the product, invariant under cyclic
rotation by conjugacy, and include the finite descent orbits of the
functions. Choose an \'etale chart on the free quotient and specify
the branch by a residue neighborhood. Since the finite constant Weyl
action is free, Hensel lifting gives the corresponding ball and
branch on the copies. The tests for the complement also involve only
bounded denominators on the compact support.

\emph{Step 7. Close fields: the weights.}
On the ball take a rational reference point of the untwisted group in
a transverse smooth chart. Choose ordered diagonalizers over one
finite Galois diagram, using one torus entry for the product on the
twisted side. Over the splitting field the diagonalizers exist by
Hilbert's Theorem~90 for split tori, and ordered conjugation modulo
the torus is smooth by the determinant calculation above. Copy the
diagram, the charts and the diagonalizers as in
\S\ref{pi:classical-fields-s4}, lifting the flags through smooth torus
torsors on the derived cover when necessary. The distinct ordered
points stay separated, so the Weyl actions agree. The finite root
characters and the $a$-data copy as in Lemma~\ref{iis:sphfactor}.
For the additional pairing \eqref{iis:complex} take the induced torus
$Q$ from this splitting field and choose a torsion $\hat b$; the
lattice maps and the finite cocycle are then fixed. The trivializing
cochain $a$ of \eqref{iis:complex} can be taken over the same diagram:
in the induced coordinates the equation $da=jV$ is solved by
prescribing the identity coordinate and transporting it to each
coordinate with the given cocycle. Thus exact copied solutions agree
to any prescribed precision. The resulting torus point and finite
torus character have the same evaluation, by the lattice cup-product
and crossed-product argument of \S\ref{pi:classical-fields-s4}. The
argument applies also to the arguments of the root characters, with
the finite character fields included, and involves no division by a
ramification index.

\emph{Conclusion.}
On finitely many precision cells covering the compact sets of
parameters, the two weighted pushforward masses therefore agree
individually with their characteristic-zero copies, including the
case of empty support above the ball. In characteristic zero the two
masses are equal by Step~3. Shrinking the balls gives equality of the
locally constant densities, which are the asserted orbital integrals.
\end{proof}
\space

\subsubsection{The comparison for a prime step}
\label{iis:deck}

We now prove the two comparisons (i) and~(ii) of \S\ref{iib:prime}
for a prime step. The automorphic side is the trace of convolution
on the extension followed by the field automorphism, isolated on one
upper fiber. It unfolds into twisted orbital integrals, and the
obstruction formula \eqref{iis:obstruct} together with the crossed
transfer of \S\ref{iis:crossmap} turns it into stable distributions on
the smaller groups, with the principal distribution $\mathcal P_G$ of
the ground field as leading term. Evaluating the resulting identity
\eqref{iis:crossidentity} by the normalized Whittaker limit on the
Borel torus gives~(i). The isotypic comparison in~(ii) comes from the
same limit, computed on the reference isotypic components.

\begin{proposition}[The comparison for a prime step]\label{iib:traceinput}
Consider a disjoint cyclic step of prime degree $h=l$ as in
\S\ref{iib:prime}, with the lift $\tilde w$ of \S\ref{iis:cyclic}. Suppose
that the principal identities \eqref{iis:principalvalue} hold on the
inverse lists of the proper smaller groups with fixed lift. Then the
comparison~(i) of \S\ref{iib:prime} holds, and so does the isotypic
comparison in~(ii). Moreover, for the cyclic subextensions of an
elementary extension over which the joint algebraic sources are
unchanged, the cyclic traces are taken on subspaces of a single
representation of its deck group. Together with the calculations on
proper groups in Proposition~\ref{iis:freq} this gives all of~(ii).
When the discrepancy group is trivial, nothing needs to be added.
\end{proposition}
\begin{proof}
\emph{Step 1. The inverse lists and their isolation.}
Fix the Hecke eigensystem of the upper fiber, and take its inverse
Hecke eigensystems under the embeddings \eqref{iis:crossed},
including the central case $s=1$, whose inverse images are exactly
the lower Hecke eigensystems. Before using these inverse lists we
show that they are finite and determine their multiplicities.

Fix a member of the upper fiber and its chosen descent $\rho$, with
the same algebraic image and centralizer $S$. First take $s=1$. Two
descents that agree on $\Gamma_E$ differ by a map centralizing this
image, hence of the form $a^w$ with $a\in S$ and $a^l=1$. The
conjugacies between them are by $S$, and the centralizer group of
the lower member $\rho a^w$ has order $|Z_S(a)|$.

Now let the pair be proper, and let $\lambda$ be the image under
\eqref{iis:corrected} of a Langlands parameter of the smaller group
placed above the upper member. Alignment on $\Gamma_E$ gives, by
\eqref{iis:uppersection},
\[
           \lambda(\nu)s^{\tilde w(\nu)/l}=\rho(\nu)
                                      \quad(\nu\in\Gamma_E).
\]
Here $\lambda$ fixes the chosen lift of $s$. Hence $s\in S$, and a lift
of $s$ fixed by $\lambda$ is also fixed by $\rho$ on $\Gamma_E$, since
the powers of $s$ commute with its lift; by density it is fixed by
the whole image of $\rho$. Choose $\tau$ with $w(\tau)=1$ and write
$\tilde w(\tau)=1+lj$. Comparing conjugation on $\Gamma_E$ shows that
$c_0=\lambda(\tau)\rho(\tau)^{-1}$ lies in $S$, since the additional
power of $s$ is invariant and commutes with the image. Evaluating at
$\tau^l$ gives $c_0^l=s^{-\tilde w(\tau)}$. It follows that
\[
                  d=c_0s^j,\qquad d^l=s^{-1},\qquad
                  \lambda=\rho\,d^{\tilde w} .
\]
Indeed the last identity holds on $\Gamma_E$ and at $\tau$, and the
power $d^{\tilde w}$ is well defined by the choice of $m_0$. Conversely, every
such $d$, together with a fixed lift of $s=d^{-l}$, gives a parameter
of the smaller group. A lift of $d$ commutes with the lift of $s$,
which is a power of it times a central element. Consequently the
parameter preserves this lift, and it belongs to the corrected
embedding by Lemma~\ref{iis:paircount}. Its centralizer group is the
stabilizer in $S$ of the pair formed by $d$ and the lift: an element
of the centralizer in the smaller group commutes with $s$ and
$\lambda$, hence with the upper image, with $\rho$ and with $d$, and
conversely a stabilizer of the pair preserves the lift. The same
argument for transporters shows that the conjugacy classes of these
parameters correspond to the $S$-orbits of such pairs. Each upper
member is treated in the same way. All the parameters obtained are
elliptic, since their centralizers are finite, and they have trivial
Arthur homomorphism and finite ramification. Conversely, a discrete
spectral point with an inverse Hecke eigensystem gives an upper
member, by \eqref{iis:uppersection} and Chebotarev's theorem. This
proves that the inverse lists are finite, with the stated
multiplicities, including the case in which parameters coming from
different upper members coincide.

We next fix the test functions and the isolating multiplier. Take a
common finite set of places $P$ of the ground field, together with
its full inverse image in $E$. At each node of the diagram of smaller
groups choose regular test functions, transferred by
\S\ref{iis:crossmap} at the first descent and by the untwisted
transfer \eqref{iis:regularfactor} at the later ones. Choose the
auxiliary place $u$ as in \S\ref{iis:regularsupport}, split also in
the extension defining $\tilde w$. At the root the conductor bound of
\S\ref{iis:detect} uses the translations by diagonal adjoint elements
from the ground field, by \eqref{iis:obstruct}. Include among the
detected discrepancies those of the chosen descents; their
restrictions give the discrepancies on top. With these levels choose
the multiplier of Lemma~\ref{iis:separator} on the upper group. The
spherical Hecke algebra on top has coordinates at \emph{all} places
of $E$ outside a finite set. At a node of the inverse diagram its
pullback at a place of the ground field uses all the cycles in
\eqref{iis:cyclevalue}; at a new completely split place the pullback
in each factor is through the original embedding, which proves
finiteness on the tori of degree characters as in
Lemma~\ref{iis:separator}. Suppose that a point induced from a proper
Levi subgroup had the given spherical character. The noncentral
invariant vector supplied by the inducing Levi subgroup would remain
invariant after restriction to $\Gamma_E$ and after the power in
\eqref{iis:uppersection}, because $s$ is central in the smaller dual
group. This contradicts the ellipticity of the upper member. The same
argument applies to residual points. Thus a single multiplier
isolates the stated lists and annihilates all proper families before
spectral synthesis. Convolution on top then has finite rank and
cuspidal image, also after composition with the automorphism.

\emph{Step 2. Unfolding.}
The operator on top is convolution followed, in the trace, by the
field operator, pullback by the inverse field automorphism, as in
\S\ref{pi:cyclic-pairs-s2}. Its integral kernel on the diagonal
involves twisted conjugation. At $u$ insert the Iwahori translation
of \S\ref{iis:regularsupport} in one factor and the normalized
Iwahori unit in the others. Integration over the cycle gives the
untwisted orbital integral of their convolution, which is the
original translation. Consequently the invariant of the product is
free regular and split at $u$. The exclusion of rational split
directions by the determinant characters of unipotent radicals in
\S\ref{iis:regularsupport} applies to this invariant; at the other
places its eigenvalues and their inverses are bounded by the fixed
supports. Thus only elliptic regular invariants contribute. The
finite-rank and absolute unfolding argument of
\S\ref{iis:regularsupport} applies: for each length the rational
invariants on these supports are finite in number, the local numbers
of classes are finite, and \eqref{iis:obstruct} gives the number of
global classes. At the root, and in the identification of twisted
transporters, we use the local and global vanishing of the first
cohomology of simply connected groups, as in
\S\ref{pi:cyclic-pairs-s1} and \cite{piHar}. For every smaller group
with trivial Arthur homomorphism keep all the locally trivial rational
forms, as in \S\ref{iis:balance}.

The coefficient of a torus is now $d(P_\gamma)$ of
\eqref{iis:torusweight}, where $P_\gamma$ is the torus of $\gamma$,
since the same torus volume and the same $|D_{P_\gamma}|$ occur and $A$
is the whole group of fixed points in its dual. The mean over the
diagonal translations keeps exactly the pairs with fixed lift, and on
them we restore the untranslated spherical test functions. Order
these terms as in Lemma~\ref{iis:paircount}, using
\eqref{iis:crossweight}, Lemma~\ref{iis:cyclicsph} and the same
rearrangement of the translations at $u$ as in
\S\ref{iis:regularsupport}; the additional cocycle is trivial at $u$.
This gives one principal expression at each ordered node. We solve
for these expressions by Proposition~\ref{iis:stableexpansion},
using separate multipliers for distinct inverse lists when needed,
and the common Weyl sum \eqref{iis:weylremove} can again be cancelled.
On top, the trace of the cyclic permutation on the chosen local
tensor product, with the translation relative to the spherical units,
is the trace of the product on one copy; this is matrix contraction.
The factor is the same for every choice of scalar on the
intertwiner, since the scalar multiplies both traces. The spherical
induction on a singleton at each split place follows as in the proof
of \eqref{iis:weylremove}. Let $\mathcal A^\theta$ be the isolated
upper trace averaged over the translations from below, and let
$\mathcal T^\theta_{d'}$ be the operation dual to the transfer with the
weights \eqref{iis:crossweight}, as $\mathcal T$ is dual to
\eqref{iis:regularfactor}. On regular test functions we obtain
\begin{equation}\label{iis:crossidentity}
     \mathcal A^\theta
       =\mathcal T^\theta_1\mathcal P_G
           +\frac1{|Z_*^\Delta|}
                \sum_{d'\ {\rm proper}}
                       \mathcal T^\theta_{d'}\mathcal P_{H_{d'}} ,
\end{equation}
where $d'$ runs over the noncentral ordered representatives of
Lemma~\ref{iis:paircount}. The first term includes \emph{all} the
lower fibers. A proper smaller group here can have a list of Hecke
eigensystems different from the one occurring in the untwisted
expansion.

\emph{Step 3. Evaluation on the Borel torus.}
Let $\mathscr B$ be the product of the local limits of
Lemma~\ref{iis:germ} along the trajectories that are norms, divided at
each place by the order of the relative Weyl group of $G$ over the
ground field. The twisted representative used in that lemma lies in
the torus of the pinning, with class $(1,\tau_n)$ above the displayed
norm. Its fiber is a singleton, since the first cohomology of the
induced Borel torus vanishes. Hence the additional factor
\eqref{iis:complex} is one for large $n$, by continuity. The phase
and the count of orderings in Lemma~\ref{iis:germ} apply on every
smaller chart. In particular, on the stable virtual character at the
identity, the transferred normalized limit, untwisted or crossed, is
one. At the root, with trivial Arthur homomorphism, the same argument
applies to the principal expression \eqref{iis:actualprincipal} of
Lemma~\ref{iis:identitypart}, which is a linear combination of such
virtual characters.

In the untwisted formula \eqref{iis:closedidentity} the normalized
limit of the automorphic mean is $\sum_i N_i/b_i$, by
\eqref{pi:whittaker-germ-1} and Lemma~\ref{iis:graphmean}. The proper
terms give $\sum_i(1/b_i-c_G/|\widetilde S_i|)$, by \eqref{iis:pairweights} and
the principal identities on the proper groups. Hence, also on the
lower lists, where the answer is not yet known,
\begin{equation}\label{iib:actualgerm}
      c_G\mathscr B(\mathcal P_G)
         =c_G\sum_i |\widetilde S_i|^{-1}+\sum_i (N_i-1)/b_i .
\end{equation}
At this root $c_G=1$. For the lower members over one upper member
the first sum is $\sum_{[a]:a^l=1}|Z_S(a)|^{-1}$, by Step~1. On the
proper terms of \eqref{iis:crossidentity} apply Step~1 together with
\eqref{iis:principalvalue}. Each $d$ with $d^l\ne1$ and
$\partial(d)^l=1$ has $|Z_*^\Delta|$ fixed lifts of $d^{-l}$ to count.
Dividing by this number and taking orbits with their stabilizers
gives exactly the second summand of \eqref{iib:primeconstant}. The
limit of \eqref{iis:crossidentity} is therefore
\[
                      d_l(I)+\sum_{I'}e(I').
\]
This proves~(i), including the contributions in which the
centralizer permutes different lifts.

\emph{Step 4. The action of the deck group.}
Consider a finite family of cyclic subgroups of the deck group of a
common elementary extension, and work over its top field. Use the
unchanged joint algebraic source of \S\ref{iib:prime}, and extend each
member to the common ground field through that source. Lift the
extension to $M$ by Lemma~\ref{iib:lift} and restrict the lift. The
discrepancy group $Y$ restricts isomorphically: the cocycles factor
through the unchanged components, and the image on which the
coboundary equation is tested is the same. By reciprocity the
corresponding multiplier characters on top are those below composed
with the norm. Thus every multiplier operator is fixed by the deck
group. The ranks of the degree lattices of the induced center and of
the induced quotient are unchanged, by disjointness. Use central
lattices of full rank coming from the ground field, raised to a
common power that kills the finitely many central characters. Their
degrees on top are multiplied by the degree of the extension, with
the corresponding change of the unit of degree if the constant field
changes. Hence they still have full rank, and they are fixed
pointwise. Refining the central lattices does not change a specified
central character.

On automorphic functions, pullback by the inverse field automorphisms
gives a representation of the deck group preserving the $L^2$-pairing.
It takes each excursion operator to the transported one. Indeed, on
the moduli spaces of shtukas defining the operator, pullback relabels
the bundles, the level structures and the modifications, preserves
the identity modification and commutes with the relative Frobenius
maps; the representations defining the operator and the elements of
the fundamental group are transported together, and a change of
geometric path is simultaneous conjugation. The same identity for
the transpose follows from the pairing. In particular the
generalized eigenspace of the restricted lift is invariant.
Restriction to the fiber over $1$ of $M\to M/U$ in
\eqref{iib:graphformula} is equivariant, since it is restriction of
functions to an invariant fiber. No intertwiner of a packet has to be
chosen here.

Fix first the places of $P$ needed for the whole finite family, with
their full inverse images. Use one rational additive character and
its compositions with the traces, which are nondegenerate by
separability. On the lift of the member $i$ put
\[
        L_i=(V_{\rm aut}^{K_M^P})_{N_P,\chi_P}
                   =\bigoplus_{\beta\in B_i^\vee} L_i[\beta].
\]
This is a single module for the deck group, and $B_i$ is identified
with $Y$. The dimensions of the isotypic components are
$m_{i\one}(\beta)$, by the calculation of the individual isotypic
components in the proof of Lemma~\ref{iis:graphmean}. Enlarging $P$
by a good place does not change the total dimension $N_i$: there the
spherical and the generic lines agree, by
Proposition~\ref{pi:spherical-prop} and Theorem~\ref{pi:ordinary}(vi),
both being of dimension one on the same unique member. One may first
remove, locally, a ramified central twist of a lift by a character of
the quotient: an unramified lift is obtained by lifting the Frobenius
into the torus, and the difference is a central cocycle. This does
not affect the coinvariants under the unipotent radical. The
spherical test functions outside $P$ are used only at places where
the lift is unramified. The argument needs no identification of the
individual isotypic components for different conductors.

For a cyclic subgroup with generator $\theta$, apply
\eqref{pi:whittaker-germ-1} with the field action on the upper group.
For several field factors, contract the permutation cycle first: on
invariant spaces this is the matrix identity for the trace of a
product, and on generic quotients it is the same identity for the
induced maps. More explicitly, decompose the finite sum into
irreducible tensor products with multiplicity spaces. Orbits of
tensor products that are not fixed have trace zero. On a fixed one,
rescale the intertwiner of the $\theta$-stable representation so that
its power is one on each orbit of local fields, with the inverse
change on the multiplicity space. Then the hypotheses of the local
theorem hold, and all scalars are retained in the product. This gives
the mean of the traces over the changes of the generic datum from
below at the places of $P$.

Every such change is realized in the torus of the pinning of $M$ over
the ground field, through its induced central kernel. It commutes
with $\theta$ and transports the upper generic test functions, since
the trace map commutes with multiplication from below. The
translations realizing the character twists likewise lift over the
ground field. By \eqref{iib:graphformula} they shift the isotypic
index by evaluation, which on the diagonal is an $l$-th power, because
the norm after extension is the $l$-th power. The translations of
\S\ref{iis:detect} already cover the joint dual group, so the
additional average at the places of $P$ preserves the uniform
distribution on $lB_i^\vee$. Consequently the limit computed in
Step~3 equals
\begin{equation}\label{iis:deckmean}
         \sum_{i\in I}\frac1{|lB_i^\vee|}
              \sum_{\beta\in lB_i^\vee}
                          \tr(\theta\mid L_i[\beta]).
\end{equation}
This proves the isotypic comparison, including the assertion on the
common action. Different cyclic subgroups may use different
translating representatives, but the spaces $L_i$ do not change. In
particular an element of the deck group acting trivially on their
direct sum acts trivially on every tested summand. Applying
Proposition~\ref{iis:freq} where required completes~(ii).
\end{proof}
\space

\subsection{The initial value at full rank}\label{iis:initial}

Let $G$ be split simply connected and absolutely almost simple with
adjoint dual $J$. A \emph{full-rank point} is a Langlands parameter
$i$ with trivial Arthur homomorphism whose arithmetic image has
connected semisimple Zariski closure $B\subset J$ of full rank.
The geometric image has the same closure, since its closure is
normal in $B$ with abelian quotient. A maximal torus of $B$ is
maximal in $J$, so
\[
                  S_i=C_i=A,\qquad A=Z_J(B)=Z(B).
\]
Indeed $A$ lies in this torus, and the commutator with a lift of
any $a\in A$ is a morphism from the connected group $B$ to a finite
group, trivial at the identity. In particular $A$ is finite abelian.
The closure $B$ is unchanged by finite extensions of the ground
field and by twists through $A$, since restriction to a subgroup of
finite index preserves density in a connected group.

The complete fiber of $i$ is a singleton. By the proof of
Lemma~\ref{iib:goodsource}, any other member would give a second
embedding of $B$ in $J$ agreeing with the first on invariant
functions by density of Frobenius classes. Conjugate the two images
of a maximal torus onto the same torus.
The two restrictions then agree up to one Weyl element, since the
torus is irreducible and the Weyl group is finite.
After this alignment the root spaces are lines of the same weights
in $\Lie J$. Conjugate by the torus to match the simple root
parametrizations. The brackets then fix the opposite ones, giving
conjugacy on $B$.

\begin{proposition}\label{iis:fullspherical}
Let $i$ be a full-rank point unramified at every place. Then
\[
        \dim(\cD_i^{\cusp})^{\prod_v G(\mathcal O_v)}=N_i=1 .
\]
\end{proposition}
\begin{proof}
Write $\rho$ for the geometric restriction of $i$, and put
$i_a=i a^{\deg}$ for $a\in A$ in our Frobenius convention. These
parameters are pairwise nonconjugate. A conjugator centralizes
$\rho$, hence belongs to $A$ and fixes each $i_a$. Write
\[
       U_a=(\cD_{i_a}^{\cusp})^{\prod_v G(\mathcal O_v)} .
\]
Every $U_a$ is nonzero by \eqref{iib:liuocc} in the proof of
Corollary~\ref{iis:occurrence}, with the whole curve as open set.
Indeed each $i_a$ is unramified, with the same connected semisimple
closure $B$ and finite centralizer $A$. We use only occurrence,
before any further central projection.

Let $\mathcal H_\rho$ denote the geometric summand at $\rho$ of the
compactly supported empty-leg cohomology at hyperspecial level.
We have an inclusion
\begin{equation}\label{iis:descentspaces}
       \bigoplus_{a\in A} U_a
       \ \lhook\joinrel\longrightarrow\ H^0\mathcal H_\rho .
\end{equation}
Indeed the $U_a$ are distinct arithmetic generalized eigenspaces in
the cuspidal subspace of the empty-leg space. By the comparison for
geometric tuples in \S\ref{pi:spherical-line-s5}, all have the
geometric excursion character of $\rho$.

The group $B$ lies in no proper parabolic, since otherwise it would
lie in a Levi with positive-dimensional center. Choose a finite
geometric tuple with closed orbit and centralizer $A$, using quasi-compactness of
the varieties of parabolics and the descending chain condition on
centralizers. Its orbit has maximal dimension. Equality of invariants
forces membership in this orbit, also on adjoining any further
finite tuple. After the first alignment the possible conjugators
lie in the finite set $A$. The finite intersection property gives
one conjugator for all tuples.
On each other component a separating invariant minus its value at
$\rho$ is therefore invertible. The component units sum to the unit,
giving \eqref{iis:descentspaces}.

\emph{The geometric trace.}
Write $k$ for the coefficient field and use $S,S',V,F,f,D$ as in
\S\S\ref{pi:spherical-line-s1}--\ref{pi:spherical-line-s4}. The
component is $Z=[{\rm Spf}\,R/A]$, with $R=k[[t_1,\ldots,t_d]]$
and maximal ideal $\mathfrak m$.
Indeed no larger orbit specializes to that of $\rho$, and the
geometric adjoint system has $H^0=H^2=0$ by finiteness of $A$ and
duality. Thus deformations with a residual identification form a
smooth formal disc with tangent space $H^1$. Forgetting the
identification divides by $A$, whose action we linearize by averaging
a splitting of the cotangent quotient. The descent $i$ lifts $f$ to
the disc commuting with $A$. For each $a\in A$ the tangent map of
$af$ has no eigenvalue one. Indeed $H^1$ for the adjoint system
of $i_a$ is pure of weight one by \S\ref{pi:spherical-line-s3}
applied to its irreducible constituents, each of finite determinant
by semisimplicity of $B$. Inverting Frobenius merely inverts the
maps and reindexes $A$.

The contractions of \S\ref{pi:spherical-line-s4} apply with
$D={\rm QCoh}(Z)$, since the extending component has the same smooth
quotient description. On both fibers and on the Chevalley mates
use the powers of the maximal ideal with their $A$-action. The Artin
stage comparisons are equivariant by functoriality in the universal
local system. Extraordinary restriction pulls back to the same
operation on the finite \'etale chart, and integration over the
quotient takes the exact summand of invariants, compatibly with
the transition maps. Transposition and specialization of the
coevaluation therefore give
\[
 SVS\simeq S,\qquad VS(-)\simeq (-)\otimes L,\qquad
 VFS(-)\simeq f^*(-)\otimes L_F ,
\]
where $L=VS(\mathcal O_Z)$, $L_F=VFS(\mathcal O_Z)$ and $SV$
commutes with $F$. Contracting the image of the generic coevaluation
under $S'\otimes S$ with the graph of Frobenius gives
\begin{equation}\label{iis:opengeometric}
            \mathcal H_\rho\simeq{\rm Tr}_D(VFS).
\end{equation}

By \eqref{iis:descentspaces} we have $S\ne0$. Inducing
the residue field of the disc gives a compact generator $\delta_A$
with regular coefficient on the closed gerbe, by adjunction to the
conservative forgetful functor. As in \S\ref{pi:spherical-line-s4},
$S\delta_A$ has a nonzero stalk $H$ of finite total dimension on a
smooth chart. In the tensor product of the regular representation
with an $A$-complex, applying $a^{-1}$ to the second factor on the
summand indexed by $a$ puts the action on the first factor alone.
Hence $SVS\simeq S$ gives $H\simeq H\otimes_k L|_0$ after
forgetting $A$. The fiber and lifting argument of
Lemma~\ref{pi:spherical-line-result1} makes $L$ a line in degree
zero. It is equivariantly invertible, so
$L\otimes L\simeq L$ makes it the unit. Thus $VFS$ has inverse
$VF^{-1}S$ and $L_F$ is a shifted line with fiber $\chi[n]$ for
a character $\chi$ of $A$.

In the supported module calculation of that lemma put
$k[t]=k[t_1,\ldots,t_d]$ and use $k[t]\rtimes A$ in place of
$k[t]$. The support adjunction commutes with $A$. For
$Q=L_F$ the kernel on the free module has one copy of
$R\Gamma_{\mathfrak m}(Q)$ per group element, with right polynomial
action transported by that element and $f$. Induce the equivariant
Koszul resolution of the polynomial diagonal from
$(k[t]\otimes k[t])\rtimes A_{\rm diag}$ to the enveloping algebra.
This resolves the regular bimodule, since the cosets give one
copy of $k[t]$ for each $a\in A$ with right action transported by
$a$, and the terms are projective by averaging. Contraction takes
simultaneous conjugation coinvariants of
\[
 \bigoplus_{a\in A} R\Gamma_{\mathfrak m}
 \bigl({\rm Kosz}_R(t_j-(af)^\# t_j:1\le j\le d)\otimes_R Q\bigr).
\]
Each sequence is a coordinate system by the tangent calculation,
so augmentation gives $Q|_0$ equivariantly. Since $A$ is abelian
and $f$ commutes with it, every index is fixed. Taking invariants gives
\[
     \mathcal H_\rho\simeq\bigoplus_{a\in A}\chi^A[n].
\]
Consequently
\[
    |A|\le\sum_{a\in A}\dim U_a\le\dim H^0\mathcal H_\rho\le |A|.
\]
Thus $\dim U_a=1$ for every $a$.

Finally take $P$ to contain the exceptional conductors of the
global Whittaker datum. The spherical and generic tests have the
same unit joint fiber on $S_i=C_i=A$, by
Proposition~\ref{pi:spherical-prop}, Theorem~\ref{pi:ordinary}(vi)
and the conductor calculation of \S\ref{iib:tworef}. Apply the
numerical comparison \eqref{iib:column} to their common finite list,
summing the primitive multiplicities with their test dimensions.
On the cuspidal list of \S\ref{iib:tworef} these tests thus give
$\dim U_1=w_1$. Since the fiber is a singleton and $b_i=1$,
\eqref{iib:refmeans} gives $N_i=w_1=\dim U_1=1$.
\end{proof}
\space

\subsection{Towers at full rank}\label{iis:tower}

We first choose cyclic steps that kill the finite part of inertia.
The connected closure is unchanged throughout the tower.

\begin{lemma}\label{iis:disjoint}
Let $L/F$ be a finite Galois extension, fix an integer $m_0>0$, and at
finitely many places $v$ prescribe finite Galois extensions
$B_v/F_v$. There is a tower of extensions of $F$ with the same field of
constants, disjoint from $L$, each step cyclic of prime degree $l$
with a character that lifts to $\Z/(lm_0)$, such that every completion
of the top field above $v$ contains $B_v$. One may require moreover
that finitely many other places split completely.
\end{lemma}
\begin{proof}
\emph{One step.} Let $K$ be the current field and $l$ a prime. We
realize prescribed local characters of order dividing $l$ at finitely
many places by a global character: unramified local characters always,
and arbitrary local characters if $l=p$ or if, for $l\ne p$, the local
field contains the roots of unity of order $N=l(m_0)_{p'}$, where
$(m_0)_{p'}$ is the prime-to-$p$ part of $m_0$.

For $l\ne p$, pass, for the construction only, to the constant
extension $K'$ of $K$ containing $\mu_N$. For an unramified
prescription use one place of $K'$ over the given place, give its
Frobenius the prescribed value modulo $l$ by an unramified
$\Z/N$-character, and take the value zero at the other places over the
given one. Corestriction gives the prescription, since the transfer on
the unramified quotient sends a Frobenius to its power by the residue
degree, which is the Frobenius above, even when that degree is
divisible by $l$. For an arbitrary prescription the place splits in
$K'/K$, and at one place above it we use a Kummer representative of
the $\Z/l$-character, taken modulo $N$-th powers, with compatible
generators. At one new place that splits in $LK'$ use a uniformizer in
this construction. Simultaneous weak approximation over $K'$ realizes
all these local classes, since the $N$-th powers form an open subgroup.
Corestrict the resulting character with constant coefficients, and use
zero on the $p$-primary part of the modulus.

For $l=p$, approximate Artin--Schreier representatives, adding a
simple pole at a new place that splits in $LK$, and lift through all
the required $p$-powers, which is possible since $H^2(K,\Z/p)=0$ by
Artin--Schreier theory. Impose the value zero at every place that is
to remain split. The new ramification at a split place forces degree
$l$, the same field of constants and disjointness from $LK$ at each
step. For simultaneous disjointness from the constant extensions as
well, one checks directly that a constant subextension of the new
compositum with $L$ that is larger than the old constants would make
the prime step over $LK$ unramified at that place.

\emph{The tower.} First prescribe unramified local steps above the
given places $v$ until the residue fields contain the roots of unity
$\mu_N$ needed for all primes $l\ne p$ dividing the orders of the local
Galois groups; use the prime factors of a common multiple of the
required residue degrees. The remaining local Galois groups are
solvable, by the filtration by wild, tame and unramified inertia. At
any completion that does not yet contain $B_v$, take a quotient of
prime order of its remaining group, and prescribe the corresponding
extension at all the isomorphic completions above the same $v$, and
splitting at all the other prescribed places. Thus all completions
above each original place are kept isomorphic, and the order of the
remaining group decreases. This proves the lemma.
\end{proof}

Taking $L$ to contain the component field of a parameter preserves the
whole algebraic image of that parameter in the tower, since the
closure of any restriction to a subgroup of finite index contains the
identity component. We may choose $m_0$ divisible by the orders of the
Weyl groups and of the pinned actions that occur, and by the orders of
all finite centralizers for a fixed root datum, which are bounded by
Corollary~\ref{iis:oneleg}. For a disjoint cyclic step at a
full-rank point, the comparison of Proposition~\ref{iib:traceinput}
becomes
\begin{equation}\label{iis:fullstep}
     \dim L_{\rm up}=N_{\rm up},\qquad
     \tr(\theta\mid L_{\rm up})
           =1+\sum_{a\in A[l]}(N_{i a^w}-1),
\end{equation}
where $w$ is the character of degree $l$. Indeed $S=C=A$ above and
below, the descents are the twists $ia^w$ with $a\in A[l]$, and in
\eqref{iib:primeconstant} the crossed part counts the $|A|-|A[l]|$
other elements of $A$, with weight $1/|A|$ each. The principal
identities on the proper groups are supplied as in
\S\ref{iis:properlists}.

\begin{lemma}[Descent of the reference dimension]\label{iis:descentbound}
Suppose each $i_d$ is a singleton with $S_{i_d}=C_{i_d}$ and
the principal identities hold on the proper inverse lists.
If $a,t_d>0$ and
\[
           \left|a+\sum_d t_d(N_{i_d}-1)\right|\le a,
\]
then $N_{i_d}=1$ for every $d$.
\end{lemma}
\begin{proof}
All the summands added to $a$ are nonnegative by
\eqref{iis:positiveexcess}. Each must therefore vanish.
\end{proof}

\space

\subsubsection{Unipotent inertia on the original curve}
\label{iis:unipotent}

\begin{proposition}\label{iis:unipotentvalue}
Let $G$ be split simply connected as in \S\ref{iis:initial}.
Assume the principal identities on proper nodes and the value
$N=1$ at every everywhere unramified full-rank point, over all
finite extensions and at all odd coefficient primes different
from $p$. Then $N_i=1$ at every full-rank point with unipotent
inertia at every place.
\end{proposition}
\begin{proof}
We prove the specialization argument of
Lemma~\ref{iis:scalarallocation} with flags at every puncture.
Two modifications are needed. There is no unrestricted place to
give smoothness on the arithmetic side or freeness on the automorphic
side. We arrange both by one auxiliary cyclic extension $E/F$.

\emph{Step 1. The places of $P$.}
Choose a nonempty finite set $P$ of places containing the ramification
of $i$. Enlarge it so that the Frobenius elements at its places
normally generate every everywhere unramified quotient of the
arithmetic fundamental group of order at most $|W|$. This is possible
because there are only finitely many such quotient maps up to
isomorphism, by the argument with bounded genus in
Lemma~\ref{iis:simultaneous}: choose, by Chebotarev's theorem,
representatives of the conjugacy classes in their joint image. At all
places of $P$, including those at which $i$ is unramified, the test
functions will be Iwahori-fixed vectors.

We shall change the coefficient prime. The closure and the singleton
property are preserved by Lemma~\ref{iib:goodsource}, and $N_i$ is
intrinsic by \eqref{iib:refmeans} since $b_i=1$. To check unipotence
at the punctures, let $\mathcal V$ be the adjoint local system, pure
of weight zero. At both primes the geometric closure is $B$ and
$\Lie Z_J(B)=0$. Thus $H^0$ and $H_c^2$ vanish on the geometric
open curve, and so does $H_c^0$ by affineness. The good Frobenius
polynomials determine the polynomial of $H_c^1$ via the $L$-function.
By localization and purity of the intermediate extension
\cite[\S\S1.8, 3.2]{iiaWII}, its weights at most zero come exactly
from $\bigoplus_x\mathcal V^{I_x}$, over the geometric punctures.
Each orbit of punctures contributes the weights computed using the
residue cardinality, repeated with its orbit length. By local purity,
a Jordan block of length $d$ with trivial finite inertia contributes
one invariant of weight $1-d$. Blocks with nontrivial finite inertia
contribute none. Thus the sum of $1-\text{weight}$ over these
eigenvalues is the rank times the number of geometric punctures
exactly when inertia is everywhere unipotent. This criterion is
independent of the coefficient prime.

\emph{Step 2. The auxiliary extension.}
Choose a sufficiently large prime $m$ and a coefficient prime $\ell$
with $\operatorname{ord}_\ell(q)=m$, as after
Lemma~\ref{iis:simultaneous}. Thus
$\ell>m$. From now on let $V$ be the semisimplification of the
reduction modulo $\ell$ of the adjoint representation of $i$. All its
constituents have dimension greater than one. Indeed the connected
semisimple closure has no characters and no adjoint invariants; use the
proof of Lemma~\ref{iib:auxprimes} for the reduction of each
constituent. Put $Q=\operatorname{im} V$. Inertia at the places of $P$
has image an $\ell$-group, by unipotence. By the first step of the
proof of Lemma~\ref{iis:disjoint}, choose a cyclic extension $E/F$ of
degree $m$, with the lift of \S\ref{iis:cyclic}, disjoint from the
field cut out by $V$, with the same field of constants, unramified of
local degree $m$ at the places of $P$.
Let $P'$ be the places of $E$ above $P$. At each $v$
in $P'$ we have $q_v\equiv1\bmod\ell$. The image of $V$ over $E$ is
still $Q$.

Prescribe the residual adjoint representation by all the
characteristic polynomials of Frobenius at the good places.
At the places of $P'$ compare Iwahori level with the ordered characters of
order $\ell$ of the Iwahori subgroup given by one primitive
cocharacter, as in Lemma~\ref{iis:simultaneous}. Take $\ell$ large
enough for all the weight separations of that lemma to hold already at
order $\ell$. At all places outside $P'$ the levels are hyperspecial.
Fix one nontrivial character $\theta$ of the common cyclic
quotient of order $\ell$. Write $\mathcal U$ for the list at
the augmentation, allowing all unipotent inertia at $P'$, and
$\mathcal R$ for the list at this single specialization, with
the ordered tame value prescribed by $\theta$ at each place of $P'$.
By Chebotarev's theorem and the Brauer--Nesbitt theorem, prescribing
the residual adjoint representation at the good places is the same as
prescribing its semisimplification.

No proper parabolic subgroup contains the image of the reduction of a
parameter on either list, since the Levi quotient would give a trivial
composition factor of the adjoint representation. The centralizer of
such a reduction is finite \'etale of bounded order, by the vanishing
of the invariants on the Lie algebra and the degree bound of
Corollary~\ref{iis:oneleg}, applied to the adjoint embedding at
sufficiently large primes. Moreover the kernel of $V|_E$ maps to the
identity under every such reduction. Indeed its image is a finite
normal unipotent subgroup, by a composition series of the faithful
adjoint representation. If it were nontrivial, the tuple of all its
elements would have the identity tuple in the closure of its orbit, by
triangularization of unipotent elements in a reductive group. The
optimal parabolic subgroup for this limit is normalized by the
normalizer of the tuple, since permuting the entries does not affect
optimality, and this contradicts the exclusion of parabolic subgroups.
For a finite $\ell$-group one can also see the required containment
directly: on the flag variety over a sufficiently large finite field
of characteristic $\ell$ the number of rational flags is $1\bmod\ell$,
so there is a fixed flag, and the subgroup lies in its unipotent
radical. Thus all these reductions factor through the common finite
group $Q$, even when the reduction of the adjoint representation is
not semisimple. Every lift to characteristic zero is elliptic, by the
same exclusion of parabolic subgroups, since a putative invariant flag
reduces by properness.

\emph{Step 3. The regular list.}
For a parameter $j$ in $\mathcal R$ form the group $L$ as in
Proposition~\ref{iib:trialregular}. The quotient $L/L^\circ$ has order
at most $|W|$, and the map to it from the image of $j$ factors through
$Q$, since the congruence kernel is pro-$\ell$ and the assertion of
Step~2 on reductions applies. The map $Q\to L/L^\circ$ is onto, since
the added tori are connected. Compose it with $V$ over $F$. The
resulting quotient of the Galois group of $F$ is everywhere
unramified, since inertia at the places of $P$ has $\ell$-group image.
The Frobenius elements at the places of $P'$ die in it, since the tame
value is free regular and $q_v\equiv1\bmod\ell$. These elements are
the $m$-th powers of the Frobenius elements at the places of $P$, and
we may take $m>|W|$; so the latter die as well, and by the choice of $P$ in Step~1
the group $L$ is connected. The last paragraph of the proof of
Lemma~\ref{iis:simultaneous} then shows that the image of $j$ is
connected semisimple of full rank.

Kill the regular inertia by one cyclic cover of $E$ of degree $\ell$,
totally ramified at all places of $P'$. In the construction of
Lemma~\ref{iis:disjoint} it suffices to construct the character of
degree $\ell$ itself, since $\ell\nmid m_0$ and the character then
lifts by the Chinese remainder theorem; the local fields contain
$\mu_\ell$. The restrictions of the parameters are unramified on the
cover, with the same closure of the image, so \eqref{iis:fullstep} and
the hypothesis give $N_j=1$ by Lemma~\ref{iis:descentbound} for
every $j$ in $\mathcal R$. At the level
of the ordered characters the multiplicity of the local component is
one, by Lemma~\ref{iis:localregular}, and $C_j=S_j$. The arithmetic
flag count is likewise one.

\emph{Step 4. The two ranks.}
Use $\Lambda=\mathcal O[\Z/\ell]$ to vary the ordered characters
at all places of $P'$ together. For the arithmetic complex of
\S\ref{iis:graphtrace}, smoothness at the flags follows as before.
Indeed $H_c^2=0$ on the geometric open curve, because
the dual adjoint representation has no geometric invariants: each
residual arithmetic composition factor has dimension greater than one,
and a nonzero geometric invariant subspace of an irreducible factor
would make the whole factor a representation of the procyclic
quotient, hence one-dimensional. This proves the vanishing also on any
extension of the factors, and by localization it gives the required
surjectivity onto \emph{all} the inertia groups at the places of $P'$.
The residual tame generators may be nontrivial unipotent elements. The
derivative of the power map used in the presentation is still
invertible, and the incidence of conjugation with universal ordered
value still has smooth unipotent fibers. The auxiliary flag, the two
diagonals, the finite-support argument and the evaluation in
characteristic zero are therefore those already proved. No determinant
multiplier is needed, since every lift is elliptic.

For the common translates in \S\ref{iis:decorations} note that
the discrepancies in both lists are everywhere unramified. At $P'$
use the unique unipotent lift of unipotent inertia on $\mathcal U$,
and commuting lifts in the centralizing torus on $\mathcal R$.
Thus the characters belong to the finite group
$\Hom_{\rm cont}(\pi_1(X_E),Z_*)$, where $X_E$ is the complete
curve of $E$ and $Z_*$ is constant. Equivalently one can take
the finite span for the two lists, finite already before tensoring
with the lift bundle. Choose detecting words and realize their
joint evaluations by Frobenius elements outside $P'$. The lift
bundle is locally free and the translated spherical levels leave
the cyclic quotient unchanged.

On the automorphic side take the kernel of the common cyclic quotient
of the Iwahori subgroups at $P'$. Choose a further place $v_0$ of
degree prime to $m$ outside all prescribed places and translated
levels. Its residue cardinality has order $m$ modulo $\ell$, greater
than every basic Weyl degree. Hence the split residue group has order
prime to $\ell$, and the reduction kernel is pro-$p$. Every rational
stabilizer, finite and embedded in this local group, has trivial
image in the cyclic quotient. Compact functions therefore have a
free permutation basis over $\Lambda$. The integral projection of
Lemma~\ref{iis:scalarallocation} applies without taking any generic
coinvariants, since $V|_E$ has no trivial composition factor.
Its image is finite at this fixed level, hence finite free as a
direct summand.

The two rank computations of that lemma now apply. On the regular
list both normalized totals are $|\mathcal R|$ by Step~3, since
$S_j=C_j$ there. At the augmentation $\mathcal U$ is a union of
complete fibers and \eqref{iis:weightedsum} holds with
$u_{Q,\eta}=\prod_{v\in P'}\dim\pi_{\eta,v}^{I_v}$. The unrestricted
product is empty. Retain all rows until the weights are applied.
Lemma~\ref{iis:genericflag} gives a positive weight in every tuple,
so Corollary~\ref{iis:occurrence} gives $N_j=1$ on $\mathcal U$.
In particular $N_{i|_E}=1$. Apply \eqref{iis:fullstep} to $E/F$
and Lemma~\ref{iis:descentbound} to get $N_i=1$.
\end{proof}

\subsubsection{Arbitrary inertia}

\begin{proposition}\label{iis:fullvalue}
Assume the principal identities on the proper nodes over the
fields in question at every odd coefficient prime different from
$p$. Then $N_i=1$ at every split full-rank point.
\end{proposition}
\begin{proof}
At each of the finitely many ramified places choose a finite Galois
extension over which inertia acts unipotently, by quasi-unipotence.
Realize these extensions by Lemma~\ref{iis:disjoint}, with the
divisibility conditions preceding \eqref{iis:fullstep}.
Restriction to a subgroup of finite index preserves the connected
closure $B$. Hence Propositions~\ref{iis:fullspherical}
and~\ref{iis:unipotentvalue} give the value one at the top.

For a step $E/K$ of degree $l$ with character $w$, the absolute value
of the trace in \eqref{iis:fullstep} is bounded by the dimension:
\[
      \left|1+\sum_{a\in A[l]}(N_{i_K a^w}-1)\right|
                           \le N_{i_E}=1 .
\]
Each twist still has closure $B$, since $A=Z(B)\subset B$ and the
kernel of $w$ already has dense image. By \S\ref{iis:initial} all
these fibers are singletons with $S=C$. Lemma~\ref{iis:descentbound}
therefore gives the value one at each twist, in particular at $i_K$.
Induction down the tower proves the assertion, including $l=2$.
\end{proof}
\space

\subsection{Restriction across a diagram field}
\label{iis:diagram}

This subsection proves $N_\rho=1$ for the Langlands parameters of
the outer forms ${}^3D_4$, ${}^6D_4$ and ${}^2E_6$ whose image is
controlled by a regular element of large prime order, the class
\eqref{iis:outside} below. The method is the cyclic comparison
across the splitting field of the diagram. After restriction to
that field the parameter may acquire a central torus in its
centralizer; the upper side of the comparison is then computed by
the induction term of the twisted trace formula
(\S\ref{iis:diagramtrace}). The bound in either case has the form of
Lemma~\ref{iis:descentbound}. We apply it in
\S\ref{iis:diagramambiguity}.

\subsubsection{The connected subgroup and the pinned action}

In the adjoint dual group $J$ take a connected reductive subgroup
$K=DT$ containing the pinned torus $T$, with derived group $D$; it
is determined by a closed root subsystem $\Psi$. We consider
Langlands parameters $\rho$, with trivial Arthur homomorphism,
whose arithmetic closure $B$ satisfies
\begin{equation}\label{iis:outside}
 B^\circ=D,\quad B\subset K\rtimes\Delta,\quad
 a\in B\cap T,\qquad A=Z(K)^\Delta\text{ finite}.
\end{equation}
Here $K$ is required to be stable under $\Delta$, and $a$ is an
element of prime order $l_0$ with the weight separation of
Proposition~\ref{iib:trialregular}, where $l_0$ is larger than the
orders of the Weyl groups, of the component groups and of the finite
centers attached to these root subsystems. It suffices that $a$ lie
in the Zariski closure of the part of the image contained in $J$.

\begin{lemma}\label{iis:outsidegroup}
\begin{enumerate}[(i)]
\item The regular parameters of the second assertion of
Lemma~\ref{iis:simultaneous} satisfy \eqref{iis:outside}.
\item If $\rho$ satisfies \eqref{iis:outside}, its complete fiber is
a singleton and $S_\rho=C_\rho=A$.
\item Over an extension on which the image of the pinned action
becomes $\Delta'\subset\Delta$ and the restriction of $\rho$ still has
identity component $D$ and contains $a$ in its closure, the fiber is
still a singleton, and the centralizer is $Z(K)^{\Delta'}$, also when
it has positive dimension.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(i).} Take for $K$ the identity component of the enlarged
group of Proposition~\ref{iib:trialregular}, with the maximal torus
obtained at one of the split places. The argument with Lie ideals
there, at large primes, gives $D\subset B^\circ$. Indeed $B\cap J$
normalizes every simple ideal of $K$, by the calculation of
components. Its projection to a missing adjoint factor would be
finite, with an abelian normal subgroup of bounded index containing
the projected inertia elements at the split places. But the
projected tori of these elements, together with the image of $B\cap
J$, generate the whole adjoint factor. To check this, include all
the conjugates of the split tori by $B$: their inertia elements
still lie in $B\cap J$, and together with $B\cap J$ they generate the
intersection of the enlarged group with $J$, which is $K$. The
contradiction in the proof of Lemma~\ref{iis:simultaneous} thus
applies to each missing factor. The central torus of $B^\circ$ is
trivial, by the degree argument of Lemma~\ref{iib:goodsource}: on
the kernel of the map to the components the abelianization is
geometrically finite, so the quotient torus is fixed by the whole
action, and ellipticity excludes it. Hence $B^\circ=D$.

The action on a Borel pair of $K$, modulo its torus, gives a lifting
$\Delta\to W\rtimes\Delta$. At a selected inert place the
corresponding operator is Weyl conjugate to its pinned operator, by
the calculation in the proof of Lemma~\ref{iis:simultaneous}. In the
cyclic cases one conjugation makes the action pinned. In triality
with symmetric action, first do this for the rotation. Write $V$ for
the real root space and $P$ for the fixed plane of the rotation. A
transposition conjugates the rotation to its inverse, so it preserves
$P$ and $P^\perp$. On $P^\perp$ the rotation has the two nontrivial
cube roots of unity as eigenvalues, and the transposition interchanges
the two eigenspaces; hence its trace on $P^\perp$ is zero. By the
other selected inert place the transposition is Weyl conjugate to the
pinned transposition, which exchanges two simple roots and fixes the
other two, so its trace on $V$ is two. Thus its trace on $P$ is two,
and since it is an involution it acts as the identity on $P$, as the
pinned transposition does. Their quotient lies in $W$ and fixes a
regular vector of $P$, so it is the identity. Thus
$K$ is stable under the pinned action and $B\subset K\rtimes\Delta$.
A power of one of the split inertia elements of
Proposition~\ref{iib:trialregular} gives $a$ after transport, using
the fixed direction and choosing $l_0=\ell$ sufficiently large.
Every element centralizing the image lies in $Z_J(a)=T$ and
centralizes $D$, so the remaining condition is that it be fixed by
the pinned action on $Z(K)$; ellipticity of $\rho$ then gives the
finiteness of $A$.

\emph{(ii) and (iii).} For a general parameter satisfying
\eqref{iis:outside}, use the argument of
Proposition~\ref{iib:trialregular} on the algebraic source,
adjoining $T=Z_J(a)$. The enlarged group is exactly
$K\rtimes\Delta'$: the split part lies in $K$, and it contains all of
$D$ and $T$. In particular reductivity is automatic even without
ellipticity, and the component group is the pinned one indicated.
Each step on the source uses only the identities between the
Frobenius classes at the good places, extended by density, so it
also applies to $a$ there. Cyclic detection or
Lemma~\ref{iib:trialcohom} proves uniqueness, and the same
calculation of the centralizer works with $\Delta'$. All the lifts of
its elements to the covering torus commute with the preimage of $K$,
by the root conditions, so the discrepancy is inflated from the
diagram group. For the quadratic action on $E_6$ it vanishes by
coprimality. For the rotation on the center of $\operatorname{Spin}_8$
it vanishes by coprimality as well; the rotation has zero fixed
group there, which gives vanishing for the whole symmetric group by
inflation-restriction. These are also the calculations of the
discrepancy after restriction to the split field or to the field of
the cyclic diagram group.
\end{proof}

The conditions \eqref{iis:outside} persist under restriction to an
extension that preserves the diagram and has degree prime to the
component order, and under restriction to a constant extension of
two-power degree that preserves the diagram. In the latter case the
image of the normal subgroup has quotient of two-power order, so it
contains $D$ and $a$. Twisting by a character into $A$ preserves the
conditions: the identity component does not change, and the powers
that kill $A$ recover $a$, since $l_0$ is prime to $|A|$. The same
holds for a restriction or a twist applied to one of these
parameters in turn. Thus \eqref{iis:positiveexcess} applies to every
descent used below, once the proper identities have been supplied
as in \S\ref{iis:properlists}.

\subsubsection{The root data on restriction}

Write $R=Z(K)$, and let $\Pi$ be the set of simple roots of $\Psi$
for the positive system induced by the ambient chamber, so that
$|\Pi|$ is the rank of $\Psi$. In triality we first keep the
rotation alone. In the symmetric case it has finite fixed group on
$R$: its two-dimensional fixed plane is fixed pointwise by the whole
image of the pinned action, and $A$ is finite. In both types we
therefore calculate with one pinned generator $\delta$, the rotation
for $D_4$ and the involution for $E_6$, and put $A'=R^\delta$.

The table lists the type of $D$, the number of $\delta$-fixed positive
roots of $\Psi$, the orders of $\pi_0R$ and $A'$, and the number of
subsystems of each kind in the pinned coordinates.
In every row no ambient root is perpendicular to $\Psi$.
\[
\begin{array}{c|c|r|r|r|r}
 J&D&\text{fixed}&|\pi_0R|&|A'|&\text{number}\\ \hline
 D_4&D_4&3&1&1&1\\
 &4A_1&1&2&2&3\\
 &A_2&3&1&3&1\\ \hline
 E_6&E_6&12&1&1&1\\
 &3A_2&3&3&3&16\\
 &A_5+A_1&4&2&2&12\\
 &D_5&12&1&2&3\\
 &A_3+2A_1&6&2&4&12\\
 &A_3+2A_1&4&2&4&18\\
 &D_4&12&1&4&1\\
 &4A_1&4&2&8&3
\end{array}
\]

The entries can be checked by a finite computation, as follows. Use
a simply laced star with arms of lengths $1,1,1$ for $D_4$ and
$1,2,2$ for $E_6$. The simple roots have squared length two and
inner product $-1$ on an edge, zero otherwise. Starting with these
roots, close under $v\mapsto v-(v,\alpha)\alpha$ for each simple
root $\alpha$ and keep the positive representative of each opposite
pair. Starting with the empty subset,
perform the following operations until no new subset occurs.
\begin{quote}\small
For each stored subset and each positive root outside it, adjoin its
$\delta$-orbit. For each pair $v,w$ of present roots with
$|(v,w)|=1$, insert the positive representative of $v-(v,w)w$.
Repeat this loop over pairs until nothing changes, and store the
resulting subset once.
\end{quote}
The loop over pairs is exactly closure under reflection and root
addition up to sign. This gives $12$ and $447$ subsets, respectively.
Take for $\Pi$ the present roots that are not sums of two present
positive roots, and keep exactly the cases with $2$, respectively
$4$, orbits of $\delta$ on $\Pi$, since the fixed dimension on the
span of $\Pi$ must be the full fixed dimension. The graph of inner
products $-1$ on $\Pi$ gives the type, and for each ambient root one
tests that some inner product with $\Pi$ is nonzero. The order of
$\pi_0R$ is the greatest common divisor of the minors of maximal
order of the rows $\Pi$, since the character group of $R$ is
$\Lambda/\Z\Pi$ for the root lattice $\Lambda$ of $J$. Summing the
coordinates along each orbit of ambient vertices and taking one row
for each orbit on $\Pi$ gives a square array, whose absolute
determinant is $|A'|$, by the same presentation in the coinvariants.

Some consequences are used in the trace calculation. In the row
$A_2$ of $D_4$ the two simple roots are the central root and the sum
of all four simple roots. Thus $R$ is the torus of product one on
the three coordinates of the tips, with the permutation action, and
$R^\delta$ consists of the diagonal cube roots of unity. In the row
$4A_1$, $A'=R$ has order two. Hence in all three rows with symmetric
action $A=A'$. In $E_6$ the action on $R^\circ$ is inversion, and the
group of components is fixed: for $|\pi_0R|=3$ this follows from the
table and the rank six of $\Psi$, otherwise from $|\pi_0R|\le2$. In
particular $A'$ maps onto the components, since $1-\delta$ is onto on
$R^\circ$.
\space

\subsubsection{The lower terms of the field comparison}
\label{iis:diagramstep}

We compute the lower side of the cyclic comparison for the
parameters \eqref{iis:outside}, in closed form
\eqref{iis:diagramlower}: it consists of the values at the descents
and a constant term coming from the proper hits. The steps used are
cyclic of prime degree $h$, of two kinds.
\begin{itemize}
\item \emph{Diagram steps.} For a cyclic diagram of order $h$, the
splitting field of the diagram; for the symmetric group, its
quadratic subfield.
\item Cyclic steps that retain the diagram, $D$ and $a$. We use
these for constant extensions.
\end{itemize}
Write $E/F$ for the step, $w$ for its character, $\sigma$ for a lift
of the generator and $\rho_E$ for the restriction, and put
\[
 Z_E=Z_J(\rho_E),\quad \varepsilon=\Ad(\rho(\sigma))|_{Z_E},\quad
 A_0=(Z_E^\circ)^\varepsilon,\qquad
 c_0=|\det(1-\varepsilon\mid X_*(Z_E^\circ)_{\mathbb R})|.
\]
By Lemma~\ref{iis:outsidegroup}(iii), $Z_E=R$ for a diagram step to
the split group, $Z_E=R^\delta=A$ for a step to the rotation group,
and $Z_E=A$ otherwise. In all cases $Z_E$ is abelian,
$A=Z_E^\varepsilon$, $(1-\varepsilon)Z_E=Z_E^\circ$ and $|A_0|=c_0$;
this follows from the table of \S\ref{iis:diagram} and the isogeny on
the identity component. Thus $Z_E=AZ_E^\circ$. Choose a set
$\mathcal D\subset A$ of representatives of $A/A_0$, with the
representative $1$ for the identity class, and put
\[
                   \mathcal D_h=\{d\in\mathcal D:d^h=1\}.
\]
The condition $d^h=1$ does not depend on the representative, since
the norm is trivial on $Z_E^\circ$, and hence $A_0^h=1$.

Use the lift $\tilde w$ of \S\ref{iis:cyclic}, with $m_0$ also divisible by
$|A|$. The modification for a cubic diagram step whose character
admits no such lift is given below; for now we take a lift in every
case. In the comparison at $\rho_E$ the normalized Borel limit of
the whole lower side is
\begin{equation}\label{iis:diagramlower}
             \frac1{c_0}+\sum_{d\in\mathcal D_h}
                                 (N_{\rho d^w}-1).
\end{equation}
We justify the assertions on the lists and their weights before
computing the upper trace.

\paragraph{The lower lists.}
For $s=1$, two extensions of $\rho_E$ with the same image differ on
$\sigma$ by an element of $Z_E$ of norm one, modulo
$(1-\varepsilon)Z_E$. Thus the descents are exactly the parameters
$\rho d^w$ for $d\in\mathcal D_h$. For any $s$ on the crossed tree,
let $\lambda$ be the corrected image as in \S\ref{iis:deck}. By
\eqref{iis:uppersection} we may arrange that
\[
             \lambda(\nu)s^{\tilde w(\nu)/h}=\rho(\nu)
                                      \quad(\nu\in\Gamma_E),
\]
since even when it is not elliptic the fiber of the upper parameter
is a singleton. In particular $s\in Z_E$. Conjugating the displayed
equation by $\lambda(\sigma)$, and using the invariance of $s$ and of
the character $\tilde w$, we get $\lambda(\sigma)\rho(\sigma)^{-1}\in Z_E$,
and since $Z_E$ is abelian, $s\in A$. Write $\tilde w(\sigma)=1+hj$. After
conjugation by $Z_E$ the element
\[
                  \lambda(\sigma)\rho(\sigma)^{-1}s^j
\]
is the representative $d$ of its class in $\mathcal D$. Taking the
$h$-th power on $\sigma$ gives $s=d^{-h}$ and $\lambda=\rho d^{\tilde w}$.
Conversely, each representative gives such a hit. Indeed, every
$s\in A$ has a lift fixed by $\rho$, by
Lemma~\ref{iis:outsidegroup}, and the preimage of the torus commutes
with this lift, so the corrected inclusion of
Lemma~\ref{iis:paircount} applies; all the changes by $Z_E$ used in
the conjugations preserve the lift as well. The stabilizer is
exactly $A$, since after the index and its lift are fixed one must
centralize the upper parameter and the corrected generator. The
choices of lift cancel the corresponding division in
\eqref{iis:crossidentity}. For $s=1$ these arguments include the
distinctness of the lower members.

This also justifies the use of the proper expansions. A proposed
inducing hit on either lower tree gives the same equations, by taking
its Levi section with the degree twists restored. All the $\lambda$
obtained above have finite centralizer $A$, which contradicts a
proper invariant Lie direction as in Lemma~\ref{iis:separator}; the
same reasoning covers the further children. In particular, on the
lower trees that lemma uses the ellipticity of the \emph{descents}
when $\rho_E$ is not elliptic. As in Step~3 of the proof of
Proposition~\ref{iib:traceinput}, each descent $\rho d^w$ contributes
$N_{\rho d^w}-1+1/|A|$, and each other representative contributes
$1/|A|$, by the proper principal calculation. Since
$|\mathcal D|/|A|=1/c_0$, this proves \eqref{iis:diagramlower}.

\paragraph{The cubic step.}
For a cyclic triality diagram we may always use
\eqref{iis:diagramlower}. Here are the details when the cubic
character admits no chosen lift. Represent the character by digits
$a_\gamma\in\{0,1,2\}$, and put
$k_{\gamma,\nu}=(a_\gamma+a_\nu-a_{\gamma\nu})/3$. For the
obstruction on an elliptic torus $T$ put
\[
  g^0_s(\gamma)=\prod_{0\le j<a_\gamma}c^j B_s,\qquad
  g_s=g^0_s\,\operatorname{diag} z,\qquad
       z(\gamma)\,{}^\gamma z(\nu)=s^{-k_{\gamma,\nu}}
                                                z(\gamma\nu),
\]
with $c$ and $B_s$ as in \S\ref{iis:cyclic}. The defect of $g^0_s$
is the diagonal of $s^{k_{\gamma,\nu}}$. Take a finite continuous
cochain $z$ with values in the torsion of $\widehat T$, by
Lemma~\ref{iib:toruslift}. This gives a dual pair as in
\eqref{iis:complex}. Its product evaluation does not depend on the
solution $z$: the difference of two evaluations is a torus character
evaluated on the rational norm, as in the proof of
\eqref{iis:obstruct}. Thus the product evaluations are
multiplicative, and the same proof gives \eqref{iis:obstruct}. The
diagonal translations still evaluate at $s$ by the coordinate of
degree zero. Hence the same conductor bound and projection apply
before a uniform $z$ is chosen.

After the projection, take one $z$ for each ordered datum, with
values in the center of the smaller dual group. The possible
nonidentity indices have orders two and three, by the calculation in
the fixed alcove: the barycentric denominators are the coefficient
two of the central node and the sum three of the three tips permuted
by the rotation. At order two use $z(\gamma)=d^{a_\gamma}$ with
$d^3=s^{-1}$ in $\langle s\rangle$. At order three the smaller dual
group has as derived roots the central root and the affine root,
which is attached to the central node as a fourth tip, and its
center is the connected torus of product one on the three permuted
tips, since the affine root is minus twice the central root minus
the three simple roots at the tips. Solve there by
Lemma~\ref{iib:toruslift}, with its permutation action. This
solution works on every placed torus, since the smaller Weyl group
fixes the center.

With this cocycle \eqref{iis:crossed} still defines a homomorphism
commuting with $\tilde s$, and on the upper group its section is
$\lambda z$, by restriction to the digit zero. At a good place
compare with an unramified lift of $w$ by the degree map. The two
cochains $g_s$ differ by a diagonal unramified central cocycle, which
precomposes the smaller Satake pullback with this twist. In
\eqref{iis:crossweight} it gives the same twist on values, by the
pairing of degree one on the norm and the two inversions in $y_s$ and
in the weight. On a valuation $\mu$ this is multiplication by the
value of $\mu$ on the cocycle at Frobenius, in the Satake convention
of Lemma~\ref{iis:sphfactor}. Thus Lemma~\ref{iis:cyclicsph} still
applies. At the places of $P$ use the smooth pairing
\eqref{iis:complex} itself. Put all the exceptional places of these
finitely many cochains into $P$, and split their finite data at the
auxiliary translation.

For the support calculation, $\lambda'=\lambda z$ now satisfies
\[
 \lambda'|_{\Gamma_E}=\rho_E,\qquad
 \lambda'(\gamma)s\lambda'(\gamma)^{-1}=s,
 \qquad \lambda'(\gamma)\lambda'(\nu)
          =s^{-k_{\gamma,\nu}}\lambda'(\gamma\nu).
\]
Conjugation on $\Gamma_E$ shows, after taking the cube, that
$\lambda'(\sigma)\rho(\sigma)^{-1}$ lies in $Z_E$ and has norm
$s^{-1}$. When $Z_E$ has positive dimension it is the connected torus
of product one, on which the norm is trivial, so there is no proper
hit. When $Z_E$ is finite, its order is one or two and it is fixed
by $\varepsilon$. Only the correction of order two above can then be
needed, and the unique cube root in $Z_E$ gives the unique proper hit
at that $s$, with the same stabilizer and weight. For $s=1$ no
correction was made. This proves \eqref{iis:diagramlower} also in
this case.
\space

\subsubsection{The upper trace, including a nonelliptic restriction}
\label{iis:diagramtrace}

On the upper side of the comparison there are two cases. If $Z_E$
is finite, the restriction $\rho_E$ is elliptic and the argument of
Proposition~\ref{iib:traceinput} applies unchanged. If $Z_E$ has
positive dimension, $\rho_E$ factors through a proper Levi subgroup,
and the upper side is the induction term of the twisted trace
formula of Labesse and Lemaire \cite{LL}. Its weight is
$1/(|W_M|c_0)$ per placement, and the operator in it has order
dividing $h$, which gives the bound \eqref{iis:inducedbound}.

\begin{proposition}\label{iis:diagrambound}
Take the steps of \S\ref{iis:diagramstep}, and suppose that the
comparisons of \S\ref{iis:properlists} hold at the proper groups
with fixed lifts. If $Z_E$ is finite, the expression
\eqref{iis:diagramlower} is the trace of an operator of order
dividing $h$ on a space of dimension $N_{\rho_E}$. If $\dim Z_E>0$,
then
\begin{equation}\label{iis:inducedbound}
       \left|\frac1{c_0}+\sum_{d\in\mathcal D_h}
                                  (N_{\rho d^w}-1)\right|
                                    \le \frac1{c_0}.
\end{equation}
\end{proposition}

\begin{proof}
\emph{Finite $Z_E$.} The upper parameter is elliptic, so the
spectral exclusion at the top applies, and Steps~2--4 of the proof
of Proposition~\ref{iib:traceinput} apply with the lower lists of
\eqref{iis:diagramlower}. Indeed, the product of the pinned action
and the permutation of the field factors was used in
\eqref{iis:cyclevalue}, where dependence is allowed. The upper fiber
is a singleton, invariant under the field action, and has no
discrepancy by Lemma~\ref{iis:outsidegroup}, so there is only one
sector on the fiber over $1$. To choose a lift, restrict the lower
lift. If the rank of the central lattice increases, use for the
upper image of the pinned action the sums of the permuted basis over
its orbits, evaluated on the same idele of nonzero degree from
below. These cocharacters span the invariant space, and their
pairing with the invariant characters is nondegenerate. Their values
on this idele, raised to a common power that kills the finite
central data, are permuted by the Galois group of $E/F$ and project,
by the isogeny of central tori, to independent elements of a full
central lattice. The restriction of functions to the fiber over the
identity still commutes with the field action, and each adjoint
translation from below lifts to the $z$-extension induced from the
lower completions and commutes with this action. This proves the
assertion on the trace on the space of automorphic forms, also when
the image of the pinned action becomes smaller.

\emph{Positive-dimensional $Z_E$.} The group upstairs is then split.
Put $M=Z_J(Z_E^\circ)$, a Levi subgroup, and let $M_{\rm pr}$ be the
Levi subgroup of the group itself whose dual is $M$. We give the
isolation and trace argument in detail, since convolution on the
whole upper group need no longer have finite rank.

\emph{Step 1: the support of the twisted trace.} On
$\operatorname{Res}_{E/F}G_E$ with the field automorphism we use
\cite[\S\S8--9, Theorem 14.4.4 and Proposition 14.5.3]{LL}. The
group is semisimple, the twisted component has the rational base
point given by the field action preserving the Borel pair, and the
twisting character is trivial. On the spectral side, for each Levi
subgroup and twisted Weyl element, keep only the degree coordinates
at which the inducing discrete representation is fixed by the
twisted Weyl element. For a fixed representative modulo degree
twists this is a finite union of translates of the fixed degree
torus: the stabilizer under degree twists is finite, by restriction
to the center, and the fixed-point equations are monomial equations
modulo this group. In the expression preceding
\cite[Proposition 14.4.2]{LL} the weighted intertwining operators
multiply the test operator at the fixed coordinate, so a term
vanishes if a spherical multiplier is zero on such a component; no
normal derivative of the multiplier is taken. Apply
Lemma~\ref{iis:separator} to the complexified components of fixed
points, and on the lower trees to the full degree tori, as in
\S\ref{iis:diagramstep}. The finite-map argument there works on each
closed translate and forces the degree coordinates of any hit to be
units of the coefficients, so the comparisons concern continuous
sections. The spherical algebra on top retains all the places above
the good lower places, with independent choices in the split
factors.

At a hit let $M'$ be the placed dual of an upper inducing Levi
subgroup, and $V'=Z(M')^\circ$. By the equality of all the Frobenius
classes at the good places in Lemma~\ref{iis:outsidegroup}, after
conjugation $V'\subset Z_E^\circ$ and $M'=Z_J(V')$. The discrete
parameter in $M'$ has trivial Arthur homomorphism: central degree
twists have no effect on the Lie algebra of $M'$, and a nontrivial
Arthur grading in Theorem~\ref{iia:forward} would supply a nonzero
weight there, contradicting the purity of the ambient parameter at
the good places. Thus the connected centralizer in $M'$ is $V'$, by
ellipticity of the discrete parameter. Since $Z_E$ is abelian,
$Z_E\subset Z_J(V')$, so $V'=Z_E^\circ$ and $M'=M$. These parameters
are cuspidal, by the residual exclusion of \S\ref{iib:tworef}. This
eliminates all the other Levi subgroups, including a discrete term on
the whole upper group.

The placements in $M$ form one free orbit under the relative Weyl
group $W_M=N_J(M)/M$. Indeed, a conjugation that matches two images
matches their connected centralizers, hence their Levi subgroups.
Equality of the Frobenius classes at the good places in $M$ already
implies equality of the simultaneous parameters there. Conjugate $a$
into place by $M$, using the equality extended to the split source.
The root lines of $D$ are then fixed up to scalars, which are
corrected by $T\subset M$ as in Proposition~\ref{iib:trialregular};
the embedding on $B\cap T$ is fixed by the separated root values in
the adjoint intertwiner of $J$. This suffices, since the split image
is contained in $DT$ and contains $D$. A stabilizing representative
can therefore be corrected to lie in $Z_E\subset M$. The relative
Weyl group is also the rational one here: the group is split over
$E$, and the root representatives can be taken over $E$. Between the
field transform of $M$ and $M$ take the transporter specified by the
lower section modulo the Levi subgroup, with the representative that
preserves the chosen positive roots of the Levi subgroup. This gives
a twisted Weyl element that fixes the arithmetic placement, unique
by freeness. Its action on the degree space is dual, up to
inversion, to $\varepsilon$ on $X_*(Z_E^\circ)_{\mathbb R}$, and it
has no fixed direction. In particular no positive-dimensional
component of fixed points meets the target, and the multiplier can
be taken to be one on the selected points and zero on all the other
terms.

\emph{Step 2: the coefficient.} By
\cite[\S14.5, in particular Proposition 14.5.3]{LL}, the contribution
of each of these placements is $1/(|W_M|c_0)$ times the trace of the
twisted intertwining operator on the full induced discrete space at
that coordinate. In that formula the divisor of the relative Weyl
group is $|W_M|$, the regular determinant on the degree space is
$c_0$, and the ambient degree space is zero. In particular the sum
for the fixed central character there runs over the fixed
representations themselves; there is no further division by degree
self-twists. Terms carried to another representation may
equivalently be kept with trace zero. The operator $\Upsilon$ is the
field action followed by the global standard intertwining operator
of the twisted Weyl element. It satisfies $\Upsilon^h=1$: the field
action transports the intertwining integrals together with their
measures, and their composition is the identity by the functional
equations on the unitary axis (see \cite[\S5]{LL}). The product of
the Weyl elements is one, by freeness, and rational representatives
of the Levi subgroup in this product act trivially on inducing
functions. This fixes the power of the operator without computing
any local scalar.

\emph{Step 3: the geometric side and the auxiliary place.} Use the
same translated test functions, multiplier and large Iwahori
translation as in \S\ref{iis:deck}. In the geometric expansion of the
integral kernel in \cite[\S9.1]{LL} every term of a proper parabolic
subgroup is zero. Indeed, a rational element of the corresponding
twisted parabolic subgroup, multiplied by an element of the
radical, has the same product invariant as its Levi projection. The
determinant of the action on the radical for this projection is
rational, by taking the product of the factors around the cycle. Its
valuation for a free split product at the auxiliary place is one of
the excluded nonzero multiples of the translation length in
\S\ref{iis:regularsupport}, while at the other places its total
degree is bounded by the same bounds on the matrices and their
inverses; this contradicts the product formula. Equivalently, on the
twisted Levi subgroup use the sum of the positive roots of the
radical, which is invariant under transport around the cycle. The
full term has only elliptic regular invariants, by the same argument.
It unfolds absolutely as in Step~2 of the proof of
Proposition~\ref{iib:traceinput}, using \eqref{iis:obstruct}. It does
not depend on the truncation, so taking the constant term of the
trace formula gives exactly that orbital sum. All the smaller traces
still use the elliptic isolation.

At the auxiliary split place the chosen placement in the Levi
subgroup is unramified with connected semisimple centralizer, and
so is its image in the ambient group, by the choice near one. The
part of this parameter seen by the Iwahori subgroup is the spherical
principal series: boundedness and trivial monodromy give the
spherical inducing member, and the unramified unitary principal
series is irreducible, by the connected centralizer as in
\S\ref{iis:regularsupport}. Induction in stages gives the whole
ambient principal series there. Hence the twisted operator on the
cycle of local tensors is the permutation up to a scalar. Its trace
relative to the product of the spherical units has the factor in
\eqref{iis:weylremove}, by contraction of matrices, with the same
scalar for both test functions. Removing that factor by recurrence
gives \eqref{iis:crossidentity} with the induced traces described
above on the left. Consequently their weighted sum is
\eqref{iis:diagramlower}.

\emph{Step 4: the bound.} For each placement the generic
measurement on $M_{\rm pr}$ has dimension one. To verify this, note
that $Z_E$ has trivial discrepancy in $M$, since the lifts of its
elements to the torus commute with the full preimage of $K$. Hence
$X_i=1$ in Lemma~\ref{iis:graphmean}. The Levi subgroup is proper in
split $D_4$ or $E_6$, with factors of type $A$ or $D$ with trivial
action. Use Proposition~\ref{iis:classicalnumber} and
\eqref{iis:graphnumbers} for the one simultaneous placement,
including the center. Only the quasi-split form with trivial rigid
data occurs, since the derived group is simply connected and the
abelianization is split. The same dimension holds after all the
changes of Whittaker datum and all the character twists by torus
elements, since they act through the trivial discrepancy group. This
also covers a central character restored from a degree coordinate,
by twisting the $\Xi$-invariant representative.

The full induced representation has the same dimension, with
spherical vectors outside $P$ and Whittaker coinvariants at the
places of $P$. Outside $P$ use the Iwasawa decomposition; at the
places of $P$ filter by the parabolic Bruhat cells. Only the open
cell survives the Whittaker coinvariants, since each other cell has
an invariant simple root group on which the character is
nontrivial, and the open cell gives exactly the coinvariants of the
inducing representation with the transported datum. Represent the
character twists by torus elements; in this computation they give
the character twists and the changes of Whittaker datum allowed on
the Levi subgroup. All these measurements are preserved by
$\Upsilon$, because it intertwines through the field action, the
levels are transported from below, and the additive characters are
composed with the trace. Apply the cyclic germ
\eqref{pi:whittaker-germ-1}, contracting the cycles and keeping the
action on the multiplicity spaces as in \S\ref{iis:deck}. This
applies to the induced representation at these positions, which has
finite length, by additivity on an invariant filtration or by the
unitary decomposition. Each resulting trace is the trace of an
operator of order dividing $h$ on a line, so its absolute value is at
most one. The sum with the weights $1/(|W_M|c_0)$ over the $|W_M|$
placements, also after the probability average, therefore has
absolute value at most $1/c_0$. This proves \eqref{iis:inducedbound}.
\end{proof}

\subsubsection{Descent for the three diagram actions}
\label{iis:diagramambiguity}

\begin{proposition}\label{iis:outerinitial}
For each of the three outer types, assume the comparisons on proper
groups of \S\ref{iis:properlists} with the specified lifts. In type
\({}^2E_6\) assume also the split full-rank value over the splitting
fields. Then $N_\rho=1$ for every $\rho$ satisfying
\eqref{iis:outside}.
\end{proposition}
\begin{proof}
Every term of \eqref{iis:diagramlower} is indexed by a twist which
still satisfies \eqref{iis:outside}. By Lemma~\ref{iis:outsidegroup}
its fiber is a singleton with $S=C$. Thus if $\dim Z_E>0$,
\eqref{iis:inducedbound} and Lemma~\ref{iis:descentbound} with
$a=1/c_0$ give the assertion, since $1\in\mathcal D_h$. If $Z_E$ is
finite, $c_0=1$ and Proposition~\ref{iis:diagrambound} bounds the
absolute value of the same expression by $N_{\rho_E}$. It therefore
suffices in this case to have $N_{\rho_E}=1$.

For cyclic triality take the cubic step, including the case without
a lift treated in \S\ref{iis:diagramstep}. For finite $Z_E$ the upper
value follows from Proposition~\ref{iis:classicalnumber} for split
$D_4$. This proves cyclic triality. For a quadratic diagram step
with a lift, the upper value for finite $Z_E$ now follows from cyclic
triality in the symmetric case. In type \({}^2E_6\) it follows from
Proposition~\ref{iis:fullvalue} for split $E_6$, since finiteness of
$Z_E=Z(K)$ gives full rank, so $D=K$ and the restricted closure is
connected.

Fix one modulus $2m_0$ that suffices for all the quadratic steps of
these root data. We induct on the least number $k$ of successive
constant quadratic extensions after which the quadratic quotient of
the diagram admits the required lift. This number is finite. At
$p=2$ use the Artin--Schreier vanishing as in
Lemma~\ref{iis:disjoint}. Otherwise, after a constant extension of
two-power degree all the required two-power roots of unity are
present, and a Kummer representative of the quadratic extension then
gives the lift, with the value zero on the odd part. A constant
quadratic character itself always lifts, through the degree. Thus if
$k>0$, the geometric diagram is the whole diagram, since in the
symmetric case the only normal subgroup projecting onto the quotient
is the whole group, and the first constant quadratic step preserves
the hypotheses and lowers $k$.

For $k=0$ the diagram step just proved applies. For $k>0$ use
the first constant quadratic step, whose character lifts and whose
upper parameter satisfies the same hypotheses with smaller $k$.
Here $Z_E=A$ is finite, so induction gives the required upper value.
The argument applies without a parity restriction on $|A|$.
\end{proof}
\space

\subsection{The comparison at trivial Arthur homomorphism on the quasi-split group}
\label{iis:ranges}

We now assemble the calculations at trivial Arthur
homomorphism on the quasi-split simply connected group,
over the inducing field of each absolutely almost simple
factor. We distinguish two conclusions, so that a later
use of the first does not depend on what is needed for
the second.
\begin{enumerate}[(i)]
\item $N_i=1$ for every member, the translated means are
the arithmetic ones, and \eqref{iis:principalvalue} holds.
\item For every family of lists as in \S\ref{iib:regular},
including any given row and all its character twists,
$V_i$ is the trivial line, and the automorphic and
arithmetic multiplicities agree individually.
\end{enumerate}
Lemma~\ref{iis:scalarend} reduces (i) to special points. The
descent argument applies to them in all characteristics. The
frequency calculation then gives (ii).

\begin{lemma}\label{iis:scalarend}
Assume the principal identities on the proper groups of
\S\ref{iis:properlists} at all odd coefficient primes different
from $p$. Suppose at all sufficiently large such primes that $N_i=1$
at the full-rank points if the group is split, and at the Langlands parameters
satisfying \eqref{iis:outside} if it is not. Then
conclusion~\textup{(i)} holds on the quasi-split simply connected
group at every odd prime $\ell\ne p$.
\end{lemma}
\begin{proof}
Fix a complete fiber $I$ at $\ell$, with a nonempty finite set $P$
containing all exceptional places. By Lemmas~\ref{iib:goodsource}
and~\ref{iib:auxprimes} and the observation after
Lemma~\ref{iis:simultaneous}, choose a companion fiber at a
sufficiently large $\ell'$ with $\operatorname{ord}_{\ell'}(q)$
prime and large. Its residual adjoint representation has no trivial
constituent. All members have the same residual condition, by
equality of their good adjoint classes.

Take the new places of Lemma~\ref{iis:simultaneous} outside $P$.
At high order each fiber in the residual list is a singleton of
full rank in the split case, and satisfies \eqref{iis:outside} in
the outer case by Lemma~\ref{iis:outsidegroup}. Thus $N=1$ there,
so Lemma~\ref{iis:subtraction} identifies the translated means.
Lemma~\ref{iis:scalarallocation} gives $N=1$ throughout the list
at the augmentation. The desired companion fiber is contained in this list and is
unramified at $L_n$. For each of its members $j$, the two means
with the new Iwahori flags are $w_{L_n}N_j/b_j$ and
$w_{L_n}/b_j$ by \eqref{iis:flagfactor}. Cancel this common
nonzero flag factor. Passing from the generic test at an
unramified place to the spherical position does not change $N_j$,
since the two lines agree on $C_j$.

Return to $P$ and use \eqref{iib:refmeans} at both primes. Only
the equality $\bar w=d=\sum_i1/b_i$ is transported. The discrepancy
orders agree by Lemma~\ref{iib:goodsource}, and the simultaneous
translates of \S\ref{iib:tworef} compute the same uniform means.
At $\ell$ take witnesses anew. The sum of the $c_Q$ is
$\bar w-d=0$, so Corollary~\ref{iis:occurrence} gives $N_i=1$
for each $i\in I$ without identifying local enhancements across
primes. Lemma~\ref{iis:subtraction} now gives the individual means
and the principal identity.
\end{proof}

\begin{corollary}[The translated means]\label{iis:restricted}
Conclusion \textup{(i)} holds for each of these types.
\end{corollary}
\begin{proof}
Use the order of \S\ref{iis:properlists}, starting with
Proposition~\ref{iis:classicalnumber} on the classical groups.
At a split node Proposition~\ref{iis:fullvalue} gives the hypothesis
of Lemma~\ref{iis:scalarend} over every inducing field.
At a diagram node use Proposition~\ref{iis:outerinitial}. The split
$E_6$ calculation precedes \({}^2E_6\), and the split $E_6$ and $E_7$
calculations needed at proper nodes precede $E_8$. Thus all uses
of subtraction and descent at a node involve the principal
identities already obtained on its proper groups. Applying
Lemma~\ref{iis:scalarend} at each node proves the assertion.
\end{proof}

\begin{proposition}\label{iis:ordinaryqs}
For each of these types, on the quasi-split simply
connected group, conclusion \textup{(ii)} and
\eqref{iib:iso} hold at trivial Arthur homomorphism.
\end{proposition}
\begin{proof}
Take any finite family of rows as in \S\ref{iib:regular}
together with the reference tests, enlarged simultaneously.
Conclusion~(i) and Lemma~\ref{iis:subtraction} give $N_i=1$
and equality in \eqref{iib:onescalar}. If the kernel of the
simply connected cover of $J$ is trivial, there are no
nonzero frequencies. Otherwise apply
Proposition~\ref{iis:freq}, first to triality, then to the
two forms of $E_6$, then to $E_7$. The proper groups in that
proposition satisfy (i), so only their virtual characters
at the identity enter. By Theorem~\ref{iib:refreturn} each
reference row has its unit at the identity twist, which is
(ii). The assertion on full support in \S\ref{iib:regular}
and the exhaustion at finite level in \S\ref{iib:tworef}
give \eqref{iib:iso}. The outer deletion of $E_7$ is used
only in this frequency calculation; it is not needed for
(i) on split $E_7$.
\end{proof}
\space

\subsection{The comparison at trivial Arthur homomorphism on an inner form}
\label{iib:innertotal}

We pass from the quasi-split group to an arbitrary inner form,
still at trivial Arthur homomorphism. The generic member on the
quasi-split group gives a lower bound for every automorphic
multiplicity on the inner form. To obtain the total we adjoin
linear factors as in \S\ref{iib:partner}. This gives a pure
inner form $Q'_u$ on which the centralizers have no averaging
loss ($C_i=S_i$), so the stable expansion and the product
identity for pure changes of form give equality of sums of
multiplicities. The lower bounds then force equality term by
term.

\begin{proposition}\label{iis:rigid}
On any inner form, with the rigid normalization and the common
central data of \S\ref{iib:calibration}, Proposition~\ref{iis:factor}
holds in case \textup{(a)}.
\end{proposition}
\begin{proof}
Arthur's character is trivial throughout this proof. Write $x$
for the adjoint class of the inner form.

\emph{Step 1: lower bounds.}
Let $\alpha$ be any elliptic Langlands parameter of the type
under consideration. For every $X$ in Lemma~\ref{iis:pass}
include in \eqref{iib:common} the reference object of $\alpha$
on the quasi-split simply connected group. Its graph has
$X_i=Y$, and its identity twist contributes one by
Proposition~\ref{iis:ordinaryqs}. Its joint fiber is the
trivial line by Corollary~\ref{iib:generic}. Hence the trivial
representation of $S_X$ occurs in $W_X$, whatever other graphs,
inner forms and test objects are included in the family. For
$X=1$ this gives
\begin{equation}\label{iis:mlower}
             m_{\alpha,\pi}(M_x)\ \ge\ h_{\alpha,\pi}(M_x)
\end{equation}
for every $\pi$.

\emph{Step 2: a pure form with no averaging loss.}
Take the center $B$ of $M$ as in \S\ref{iib:graph}, split by the
diagram field, and form
\[
  Q'=(M\times R)/B,\qquad
  B\longrightarrow M\times R,\quad b\longmapsto(b,b^{-1}),
\]
as in \S\ref{iib:partner}, where $R$ is a product of restrictions
of scalars of general linear groups over the inducing fields of
the factors of $B$. Using the Brauer classes opposite to
$\partial x$ we obtain a global pure change $u$ of $Q'$ with
adjoint class $(x,z)$. Choose a Langlands parameter $\rho$ of
$R$, irreducible on each linear factor and locally irreducible
at the places where $R_z$ is not split, whose determinant
matches the central character of $\alpha$. Then $(\alpha,\rho)$
is a Langlands parameter of $Q'$. Choose the central lattice
compatibly, and take the complete fiber of the Hecke
eigensystem of $(\alpha,\rho)$.

The dual group $J=\widehat{Q'}$ is the kernel of
$\widehat M\times\widehat R\to\widehat B$, so each member $i$
of this fiber has two projections $(\alpha_i,\rho_i)$. On each
linear factor $\rho_i$ is conjugate to $\rho$, by Chebotarev and
the equality of semisimple characters over the inducing field;
its centralizer consists of scalars. The abelian character of
$\alpha_i$ is fixed by the central condition. Its projection to
the adjoint dual is elliptic: the derived Lie algebra in the
$M$-coordinate is unchanged in $J$, and a fixed vector there
would be a noncentral fixed vector of $i$. Hence every
$\alpha_i$ is an elliptic Langlands parameter to which
\eqref{iis:mlower} applies.

Conjugacy and the reduced centralizers can be read in the
product. A conjugator in $\widehat M\times\widehat R$ between two
members projects to an element of $\widehat B^\Delta$. This torus
is connected, and the fixed center of the product maps onto it,
by surjectivity on invariant Lie algebras. A central correction
therefore puts the conjugator in $J$. The same argument applies
to a centralizing element. Writing $S(\alpha_i^0)$ for the
centralizer of $\alpha_i$ in the adjoint dual of $M$, we obtain
\[
      S_i=Z_J(i)/Z(J)^\Delta
         \ \simeq\ \ker\bigl(b:S(\alpha_i^0)\to
                                    H^1(F,\widehat D_0)\bigr).
\]
By \eqref{iib:reduced} every element of this kernel has a fixed
lift to the simply connected cover of the dual of $M$. Adjoining
the identity on the linear factors gives a fixed lift for $Q'$,
since the maps to the adjoint dual and to its simply connected
cover are not affected by the central quotient. Hence
\begin{equation}\label{iis:noloss}
                       C_i=S_i
                  \qquad\text{for \emph{all} } i .
\end{equation}
In particular the self-twists of the projectivized linear
parameters introduce no new terms, although a projective
conjugator need not preserve the linear parameter itself.

\emph{Step 3: the sum of multiplicities.}
Apply Proposition~\ref{iis:stableexpansion} on $Q'_u$. On $Q'$
and on its proper inverse lists, \eqref{iis:principalvalue} holds
by \S\ref{iis:properlists}, Proposition~\ref{iis:classicalnumber}
and conclusion~(i) of \S\ref{iis:ranges}. Indeed the simply
connected projections of $Q'$ add only split factors of type $A$
over inducing fields. A proper pair giving a placement has central
image in the linear factors, by the calculation of the scalar
centralizers. It therefore deletes an orbit of the diagram of $M$
and keeps all the linear factors. The same induction applies to
the whole inverse lists, with Lemma~\ref{iis:graphmean} at the
central quotients.

Enlarge $P$ to contain the ramification, the places where the
form changes and the places needed for the finite separations.
The image $\Delta$ of the pinned action on $Q'$ is trivial,
of order two, cyclic of order three or symmetric of degree
three; in each case its Sylow subgroups are cyclic. In each term
with a placement, use \eqref{iis:pureproduct} for $Q'$ and the
corresponding global pair, with the bounded local parameters of
the placement. This is a product identity at the \emph{same}
lift at all places of $P$. For the central terms use it at
$s=1$. Changing a representative by a fixed central element
multiplies the product by one. Now \eqref{iis:pairweights} gives
\[
    \mathcal A_{Q',u}
       =\sum_i\frac1{|\widetilde S_i|}\sum_{sZ\in \widetilde S_i^+}\mathscr X_{i,u}(s)
       =\sum_i\frac1{|S_i|}\sum_{s\in S_i}\mathscr X_{i,u}(s).
\]
The right side is the arithmetic trace, by \eqref{iib:hformula}.
Indeed the open orbit gives the enhancements on the duals of the
joint fibers, and evaluation on a global pure lift gives exactly
their product, by Lemma~\ref{iid:pure}; in rigid coordinates the
change of central torsors in that lemma introduces precisely
$\Lambda_P$. The left side is the automorphic trace of this list,
since the translating group acts through the discrepancy quotient
of each member, which is trivial by \eqref{iis:noloss}.
Equivalently, in the pure comparison every translated spherical
position has the same restriction to $S_i$. No condition on the
kernel of the action of $S_i$ on a quasi-split packet has been
used.

The independence of characters on the regular charts,
Lemma~\ref{iit:cutoff}(i), therefore gives equality of the two
sums of multiplicities at every product of irreducible
representations at the places of $P$, with the prescribed
spherical components outside $P$. Any further finite set of
places may be added to $P$. This proves the equality on whole
restricted tensor products.

\emph{Step 4: separation.}
Pull back to $M_x\times R_z$. The kernel of this map is an
induced torus, so the pullback retains the individual
multiplicities with the indicated central character. For each
$i$ the two pulled-back modules are the respective modules of
$\alpha_i$ on $M_x$ tensored with the same nonzero
representation $\Pi_{\rho,z}$ of $R_z(\A)$, of multiplicity
one, by \S\ref{iib:partner}. For this last assertion only the
bounded linear case is needed: Step~1 of the proof of
Theorem~\ref{iit:linearall} uses the split comparison at
trivial Arthur homomorphism and \eqref{iib:common} for the
trivial subgroup. At a place where $R_z$ is not split the
linear parameter is irreducible, so its centralizer is scalar
and the prescribed basic weight gives a single line by
Proposition~\ref{pi:linear-result1}. At the split places the
local parameter gives the usual single line.

By \eqref{iis:mlower} every difference of pulled-back
multiplicities in the equal sums of Step~3 is nonnegative, so
each is zero. This separates the members even when all their
local components agree. Taking the multiplicity space of
$\Pi_{\rho,z}$ gives equality on $M_x$ for the original
parameter, including the zero rows. Restricting to $U_x(\A)$
gives \eqref{iib:total}. The lower bounds of Step~1 and
Lemma~\ref{iis:pass} now give the asserted equivariant
isomorphism.
\end{proof}
\space

\subsection{Restriction of the pure measurement at nonzero grading}
\label{iib:gradedproper}

We now take $m\ne0$. In this part of the proof every measurement
of a Langlands parameter is made on the pure inducing data of
\S\ref{iib:twolevi}, that is, on the Levi subgroup
$\widehat L=Z_H(T)$ attached to the full maximal torus $T$ of the
connected shifted centralizer. The Levi subgroup $Z_H(m)$ defined
by the grading alone could have a different generic centralizer.
This section computes the character of the generic measurement on
$\widehat L$ (Proposition~\ref{iis:ordinaryrestriction}). We first
identify the relevant finite groups (Lemma~\ref{iib:properK}),
then show that the measurement on a group with simply connected
derived group is restricted from the measurement on that derived
group (Lemma~\ref{iis:individualrestriction}), and finally compute
the nonsplit factors (Lemma~\ref{iis:quadraticcharacter}) by traces
with several insertions (Lemma~\ref{iis:several}).

We work first in the adjoint dual $H$. Write $\varpi:S_{\tau_0}\to\Gamma$
for the projection onto the component group, and $\bar\Gamma$ for
the faithful image of $\Gamma$ in its action on the chamber of
\S\ref{iib:transverse}. Put
\[
  \Gamma_0=\ker(\Gamma\to\bar\Gamma),\qquad \Gamma_X=\varpi(S_X),
  \qquad K_X=\Gamma_X\cap\Gamma_0,\qquad K=K_1.
\]
On each central diagram we work modulo the full fixed center.
As in \S\ref{iib:branch}, the Langlands parameters
$\alpha_t=\tau t^{\deg}$, $t\in T^\perp$, form the \emph{ordered
family}, with $\alpha_{t_*}=\sigma_\psi$ at the shift $t_*$; its
\emph{ordered formal ring} is the completed local ring of $T^\perp$ at
$t_*$, and $F_\perp$ is the fraction field of that ring. We use the
same names for the families $\rho z^{\deg}$ of a Levi subgroup,
\eqref{iis:family} below, and we say that an object is taken \emph{on
the ordered family} when it is taken over such a family, over its
generic point or over its formal ring. A good split place $o$ at which
the whole spherical Hecke algebra $R_o$ is used, as in
Proposition~\ref{iib:actualcharts}, is a \emph{controlling place}, and
$R_o$ is the \emph{controlling algebra}; the compact cohomology is
finite over it. The \emph{controlling ideal} is the maximal ideal of
$R_o$ at the given Hecke eigensystem.

\begin{lemma}\label{iib:properK}
The kernel of $\varpi$ is contained in $S_1$. We have
\begin{equation}\label{iib:properplus}
      K\simeq\prod_j C_j,\qquad
      \Gamma_X/K\ \lhook\joinrel\longrightarrow\
                    X\times\bar\Gamma .
\end{equation}
In particular $K$ is normal in $\Gamma_X$ and $K_X/K$ is
abelian. Here $j$ runs over the orbits of simple factors of
$\widehat L_{\rm ad}$, and $C_j$ is the subgroup with fixed lifts
for the elliptic projection of the Langlands parameter to the
$j$-th factor, over its inducing field.
\end{lemma}
\begin{proof}
By \eqref{iib:reduced} every element of the connected shifted
centralizer has a fixed lift, so $\ker\varpi\subset S_1$ and the
defect $b$ factors through $\Gamma$. The map $\Gamma_X\to
X\times\bar\Gamma$ given by the defect and the action on the
chamber has kernel $\Gamma_1\cap\Gamma_0=K$. This proves the
embedding in \eqref{iib:properplus}. Hence $K$ is normal in
$\Gamma_X$, and $K_X/K$ embeds in the abelian group $X$.

For the product formula we first describe $\Gamma_0$. A
representative of a component that acts trivially on the chamber
centralizes $T$, and its ambiguity in the connected group is
exactly $T$. Thus
\[
                   \Gamma_0=Z_{\widehat L}(\tau)/T .
\]
Since $H$ is adjoint, the omitted simple roots form a permuted
basis of the characters of $Z(\widehat L)$, so the fixed group of
$Z(\widehat L)$ is connected, hence equal to $T$. Projection
therefore embeds $\Gamma_0$ in the centralizer in
$\widehat L_{\rm ad}$. The invariant Lie algebra of the latter is
zero: its Lie algebra identifies equivariantly with the derived
summand of the Lie algebra of the Levi subgroup, whose fixed
directions all lie in $\Lie T$. On each orbit of simple factors the
same assertion holds on one factor for its stabilizer, by
transport. Reductivity of the Zariski closure and purity pass to
these projections on the subgroups of finite index.

Now take the inverse image $\widetilde L$ of $\widehat L$ in the
simply connected cover of $H$. Its derived group is the product of
the simply connected covers of the factors. Its abelianization has
the omitted fundamental weights as a permuted basis of characters,
so its fixed torus is connected, and the fixed central elements of
$\widetilde L$ map onto it, by surjectivity on invariant Lie
algebras. The action here is arithmetic conjugation, independent of
the lifts of the parameters. A representative with trivial defect
has a fixed lift, and multiplying by such a fixed central element,
whose image in $\widehat L$ lies in $T$, we may take the lift in
the derived group. Conversely every fixed element of the derived
group gives such a representative. A fixed tuple on an orbit of
factors is determined by a fixed element for the stabilizer of
one of them. Taking the image in each adjoint factor gives exactly
$C_j$, which proves the product formula.
\end{proof}

\subsubsection{Torus quotients with a representation retained}

For a quasi-split group $D$ write $A_{D,\rho}^j$ for the generic
measurement of \S\ref{iis:orderedtrace} in degree $j$ at an
elliptic Langlands parameter $\rho$ with finite abelianization.
We use the full central lattice and the sum over rational forms,
take the trivial sector of the fixed center, and fix the generic
characters at the old places. The group acting on this
measurement is the centralizer of $\rho$ modulo the full fixed
center. We show how to test this representation \emph{before}
taking its invariants.

Suppose that $U'=D_{\rm der}$ is simply connected, and let
$d:D\to D^{\rm ab}=D/U'$ be the quotient torus. Write $\rho_0$ for
the projection of $\rho$ to the adjoint dual $J_0$ of $U'$, and put
\[
 S_{U'}=Z_{J_0}(\rho_0),\qquad
 C_D=Z_{\widehat D}(\rho)/Z(\widehat D)^\Delta\subset S_{U'} .
\]
A lift of $a\in S_{U'}$ to $\widehat D$ conjugates $\rho$ to
$\rho\delta_a$, with $\delta_a$ a cocycle in
$\widehat{D^{\rm ab}}$; two lifts differ by
$\widehat{D^{\rm ab}}$, so the class of $\delta_a$ is intrinsic.
Let $\mathscr D^{\rm ab}$ be the group of $D^{\rm ab}$-torsors
over $F$ with adelic trivialization (Proposition~\ref{iib:torus}),
and let $Y_D$ be the image of $a\mapsto\delta_a$ in the character
group of $\mathscr D^{\rm ab}$. It is exactly the group of
self-twists of $\rho$, since the conjugators of twisted lifts
project to $S_{U'}$, and $Y_D\simeq S_{U'}/C_D$ up to inversion of the
multiplier. We use central lattices with full degree image in
$D^{\rm ab}$, on which $d$ is injective, obtained from sufficiently
divisible central lattices. Self-twists are trivial on the image
of the center, because of the parameter on that center. After any
further finite refinement of the central lattices the original
projections are restored.

We say that $Y_D$ is \emph{detected} on $D^{\rm ab}(\A)$ if
restriction to the image of $D^{\rm ab}(\A)$ in
$\mathscr D^{\rm ab}$ is injective on $Y_D$.

\begin{lemma}[Individual restriction]\label{iis:individualrestriction}
If $Y_D$ is detected on $D^{\rm ab}(\A)$, then for every $j$
\begin{equation}\label{iis:individualdegrees}
       A_{D,\rho}^j\simeq
          \Res_{C_D}^{S_{U'}} A_{U',\rho_0}^j ,
\end{equation}
where the generic characters on the common unipotent radical
agree. Twisting $\rho$ by a finite character of $D^{\rm ab}$
identifies the representations in every degree on the
\emph{same} subgroup $C_D$, with the generic projective at the
twisted head.
\end{lemma}
\begin{proof}
The cohomology of $D$ is fibered over the finite set of
determinant classes. In Step~1 we identify the fiber over the
identity class with the cohomology of $U'$ and show that the
generalized eigenspace of $\rho$ on $D$ is induced from $Y_D$. In
Step~2 translation by adelic points of $D$ realizes every
character of $Y_D$, and a comparison of traces gives the asserted
isomorphism after induction to $S_{U'}$. In Step~3 a conjugation
argument removes the induction.

\emph{Step 1: the determinant fiber.}
Take a finite-dimensional representation $W$ of $J_0$ as the
retained representation, using the distinguished geometric
component of an induced representation if needed. Work in
degree $j$ with the tower of compact cohomologies, first
projected to the generalized eigenspace of $\rho_0$ for all the
excursion operators pulled back from $J_0$. Its determinant in
$D^{\rm ab}$ has a Frobenius structure without legs, since $W$
and all the representations in these excursion operators are
trivial on $\widehat{D^{\rm ab}}$. At a sufficiently fine common
level the set of determinant classes is the finite quotient of
\[
                             B=\mathscr D^{\rm ab}/d(\Xi)
\]
by the level. It is necessary here to include even the rational
torsors not represented by adeles. The class is locally
constant. Indeed, at a level on a nonempty divisor killing the
rational integral automorphisms, the Frobenius-fixed moduli of
torus bundles with level are discrete, by descent and vanishing
of the fixed tangent space (Frobenius acts with zero
differential). Their points are the framed torsors, as in
\S\ref{iid:compact}. A rational automorphism preserving the
integral lattices everywhere lies in the constant points over
the splitting field, hence is killed by a sufficiently fine
level. The fiber over the identity class therefore carries a
unique horizontal trivialization, once the unique degree
representative allowed by injectivity of the central lattice is
chosen.

In this fiber the bundle with its level reduces to $U'$, and the
chain of modifications becomes the chain for $U'$, including its
closing isomorphism. Indeed the determinant modifications extend
uniquely, and on a split disc one removes the positive
determinant loop by a section on maximal tori, which exists
there since the kernel is a torus. The remaining relative loop
lies in $U'$. The Schubert cells, dimensions, convolution
diagrams and Satake sheaves agree under this identification,
also at collisions, by proper convolution. Levels may be shrunk
cofinally at the bad places, as in the proof of
\eqref{iid:inc}. Every level restriction, partial Frobenius and
contraction of the representations in these excursion operators
is therefore identified on the compact diagrams. Bounds may be
increased on both sides: the semisimple heights use the same
adjoint roots, and the central degrees are fixed on a
representative. In particular these comparisons apply to the
cofinal limit and to its stationary matrix operators with $W$
retained.

A character of $B$ multiplies the tower by its value on the
determinant class and carries the generalized eigenspace of the
excursion operators to the corresponding twist. To see this,
apply the graph comparison in the proof of \eqref{iid:twist} to
the initial bundle, with the stationary modification left in the
chain. In the torus coordinate that modification is a unit, and
the closed auxiliary legs give the usual torus operation on the
character. In weight coordinates, a leg of weight $\mu$ on
$\widehat{D^{\rm ab}}$ contributes the transport by the cocycle
at its Weil argument in weight $\mu$, with the transport of that
weight along the path. The weights cancel at creation and
contraction. Thus the substitution is made in \emph{each} matrix
entry of \S\ref{iia:entries}, including in operators with a
matrix output on $W$. This holds on compact cohomology in every
degree: the additional torus chain is the one for the character
with no stationary leg, and the graph is given by the image of
the original bundle, as in the compact graph calculation of
Proposition~\ref{iid:operators}. The excursion operators pulled
back from $J_0$ commute with these multipliers.

The projected summand is the algebraic direct sum of its
generalized eigenspaces for all the excursion operators. It
suffices to see this at a fixed level. At a fresh completely
split place the projected spherical algebra contains the
invariants of the coroot algebra under the pinned action, which
suffice for finiteness by Lemma~\ref{iia:heightfinite} and the
degree lattice. At $\rho_0$ use the finite matrix argument of
Lemma~\ref{iis:compactproject} for the derived coordinates. The
remaining abelian coordinates have finite order at that level,
by the central lattice and compactness in degree zero;
equivalently, one can use the finite algebra on the resulting
finite space for all the remaining operators. Every Langlands
parameter in its support projects to $\rho_0$ under the
excursion operators pulled back from $J_0$, so it is elliptic
and has finite abelianization. Conjugate that projection into
the given frame. Two lifts then differ by a cocycle in
$\widehat{D^{\rm ab}}$, which as a character is trivial on
$d(\Xi)$ by the central prescription. Hence the lifts form a
single orbit under $B^\vee$, and the summand is induced from
$Y_D$ acting on the generalized eigenspace $V_\rho^j(W)$ of
$\rho$. This description allows the whole space to be zero. All
statements pass to the union over levels.

Restriction to the identity fiber takes coinvariants under
$B^\vee$. It is onto, by extension from the open and closed
identity class at a fixed level and the compatibility with the
excursion operators proved above. A class that vanishes on the
fiber after refinement of the level is supported away from an
open neighborhood of one. In a sufficiently fine finite quotient
each of these other classes admits a character different from
one, so division by that character minus one expresses its part
as a difference of multipliers. Consequently restriction
identifies the projected tower for $U'$ with
$(V_\rho^j(W))^{Y_D}$, by coinvariants of an induced sum and
averaging over $Y_D$. This argument does not require surjectivity
of an adelic parametrization of all the framed torsors.

\emph{Step 2: the translated measurements.}
Choose elements of $D(\A)$ evaluating on $Y_D$ by all its
characters, and include their supports in $P$. This is possible
by detection, finite duality, and surjectivity on local points
for the simply connected kernel; at almost all places the map on
integral points is onto by smooth lifting and Lang's theorem.
Right translations by these elements give the other eigenspaces
of $V_\rho^j(W)$ from its invariant space; they conjugate the
$U'$-action and commute with the projected matrices. Test them
with the compatible generic characters and with hyperspecial
tests outside $P$. On $D$ this gives the generic measurement.
The unipotent radical is unchanged, and the equality of the two
spherical tests outside $P$ follows by extending a compact
quotient character to the local torus and untwisting, exactly as
in Lemma~\ref{iis:graphmean}. This uses injectivity of
$\widehat{D^{\rm ab}}\to\widehat D$ at unramified inertia. The
assertion about the generic test holds also in the graded
calculation: on the open orbit of the logarithm the bounded
heads and their multiplicity spaces exhaust the matrix image by
Theorem~\ref{iim:comparison}, and generic coinvariants measure
the trivial head once by Theorem~\ref{pi:ordinary}(vi);
equivalently, take the primitive projective with that head. All
these operations are exact at the given finite levels and
finite supports.

On $U'$ the translated generic data contribute each character of
$S_{U'}/C_D$ once. Indeed the commutator of a lift with $\rho$ gives
the determinant cocycle $\delta_a$, and the local change of
generic datum pairs it with $d(g_v)$, by the change-of-frame
formula of Part~I used in \S\ref{iib:tworef}. The same follows by
lifting the character twist to the induced central group of
\S\ref{iib:graph}, where the two commutators are the images of
the same commutator in the simply connected dual cover; their
evaluations agree on the graph by torus reciprocity. An element
coming from $U'$ contributes one, and the choice of inverse
convention only reindexes the characters. These operations have
degree zero.

For every matrix operation $f$ in the projected variables with
values in $\End W$ we have therefore compared the traces of
$f(\rho_0)$ on
\[
  (W\otimes A_{D,\rho}^j)^{C_D},\qquad
  \bigoplus_{\xi\in Y_D^\vee}
   (W\otimes A_{U',\rho_0}^j\otimes\xi)^{S_{U'}}
           \simeq(W\otimes A_{U',\rho_0}^j)^{C_D},
\]
where the last identification uses the regular representation of
the quotient $S_{U'}/C_D$. Choose a finite tuple with closed orbit and
stabilizer $S_{U'}$, by adjoining arguments that span the image
algebra in a faithful representation and cut out the
centralizer. Equivariant regular matrices on this tuple extend
from its closed orbit by exactness of reductive invariants, hence
realize $\End_{S_{U'}}W$. They are obtained from matrix entries,
since regular functions on the group are spanned by matrix
coefficients and the contractions can be performed with $W$
still present. Every irreducible representation of $S_{U'}$ occurs
in the restriction of such a $W$, by restriction of regular
functions. Taking one projector at a time gives
\[
    \operatorname{Ind}_{C_D}^{S_{U'}} A_{D,\rho}^j
        \simeq \operatorname{Ind}_{C_D}^{S_{U'}}
                       \Res_{C_D}^{S_{U'}} A_{U',\rho_0}^j .
\]

\emph{Step 3: removing the induction.}
For a torus twist, the multiplier on the determinant carries the
projective to the one at the twisted head, with the same
Whittaker character. Include all ramification first. Keep $W$ as
above, but now use matrices in the \emph{full} matrix entries of
$\widehat D$. The inverse substitution in every variable gives at
the twisted tuple the former value, as shown on the determinant
graph in Step~1. These values span $\End_{C_D}W$, by the same
extension argument on the full orbit. Thus the literal
identification of $C_D$ under twisting preserves the measurement
as a $C_D$-module in degree $j$. For any $a\in S_{U'}$ the twist by
$\delta_a$ is also realized by a conjugation of the frame, which
acts on $C_D$ by conjugation by $a$. Hence the representation of
$C_D$ induced on the left is invariant, up to isomorphism, under
every such conjugation. Restrict the induced isomorphism to $C_D$
and divide both multiplicities by $[S_{U'}:C_D]$. This proves
\eqref{iis:individualdegrees}. No extension of a representation
of $C_D$ to $S_{U'}$ has been chosen.
\end{proof}

\paragraph{The detection condition.}
We verify detection in the cases needed. Let $L_M$ be the Levi
subgroup of $M$ whose dual is the inverse image of $\widehat L$ in
$\widehat M$. On the dual group of $M$ the derived group is simply
connected and the center is the torus $\widehat D_0$. Restriction
of characters from the center of the dual Levi subgroup to
$\widehat D_0$ is surjective, and its kernel is the character
lattice of $Z(\widehat L)$, with the omitted simple roots as a
permuted basis. This extension of permutation lattices splits:
a lift of a permuted generator can be made invariant under its
stabilizer, since $H^1$ of that stabilizer with coefficients in
a permutation lattice vanishes by Shapiro's lemma. Thus the torus
$L_M/L_{M,\rm der}$ is induced, and Proposition~\ref{iib:torus}
gives detection. The reduced group of the Langlands parameter of
$L_M$ is $K$: the fixed lifts on the ambient group are exactly
those with zero defect, and their intersections with the Levi
subgroup project to $\Gamma_0$. More precisely, the kernel of the
projection of the Levi centralizer onto this intersection consists
of the fixed central elements of the dual Levi subgroup, by
projection to the adjoint factors as in Lemma~\ref{iib:properK}.

For the Levi subgroup of the pure enlargement of $M$, the group
$M^+\supset M$ with torus quotient of Proposition~\ref{iid:enlarge}
on which the changes of inner form in use are pure, the reduced
group is again $K$.
Indeed the additional coordinate kills the defects of all the
members of $S_{\tau_0}$, and every component of $Z_H(\tau,m)$ has a
representative in $S_{\tau_0}$. On the connected part there is a lift,
by the equivariant isomorphism of Lie algebras. Representatives
centralizing $T$ continue to centralize the lifted torus, since
the discrepancy on a connected torus takes values in the finite
kernel on derived groups. Projection of the determinant cocycle
to the one on $M$ therefore gives an injection of the groups of
self-twists, both equal to $S_{U'}/K$. The characters already
evaluate faithfully on the adelic points of the determinant torus
of $L_M$, and by functoriality this suffices for the enlargement,
even if its determinant torus is not induced. The same proof
works for $X=1$ on the common diagram containing $M$: it contains
$M$ through the trivial extra coordinates whenever the projection
to $D_0$ has the identity section from $D_0$. For the total we use
only $M$ and its pure enlargement.

We also apply Lemma~\ref{iis:individualrestriction} to a
quasi-split unitary group and to a spinor similitude group. Their
determinant tori are, respectively, the norm-one torus of a
quadratic extension and a split torus. In the first case
$\ker^1(F,D^{\rm ab})=0$ by the cyclic norm theorem (equivalently,
associate the cyclic algebra and use the reciprocity sequence for
the Brauer group); in the second it is zero by Hilbert's
Theorem~90. Hence $\mathscr D^{\rm ab}$ is the adelic quotient and
Proposition~\ref{iib:torus} gives detection in both cases.
\space

\subsubsection{Traces with several insertions}
\label{iis:quadraticmoments}

In the calculation on outer $E_6$ two kinds of proper factors can
have a nontrivial pinned action on a single simple component: type
$A$ with the quadratic reversal and $D_4$ with the transposition
(\S\ref{iis:orderedgroup}). On these we must separate individual
linear constituents, even constituents that differ by a constant
character. One inserted representation, as in
\eqref{iis:openedidentity}, does not suffice for this. We therefore
extend \eqref{iis:openedidentity} to a product of several inserted
representations, each moved by its own Weil element of its own
degree.

\begin{lemma}\label{iis:several}
Take a complete fiber at trivial Arthur homomorphism on a
quasi-split group, as in \S\ref{iib:scalarind}. Let $V_b$ be
finitely many representations of $J$ on which $Z(J)^\Delta$ acts
by scalars, and suppose that the product of these central
characters is trivial. For each $b$ let $\gamma_b$ be a Weil
element whose image under the pinned action preserves $V_b$,
together with the given extension of the action to $\gamma_b$.
One may take for $V_b$ a representation of $J\rtimes\Delta$, or an
irreducible summand of its restriction to $J$ with $\gamma_b$ in
the stabilizer of that summand. Then \eqref{iis:openedidentity}
holds on the quasi-split form with trivial rigid data for
\begin{equation}\label{iis:severaltrace}
                p_i(s)=\prod_b\tr_{V_b}(s\,i(\gamma_b)).
\end{equation}
In particular, if \eqref{iis:principalvalue} holds on this group
and on the proper inverse lists, then
\begin{equation}\label{iis:zeromoment}
 \sum_i\frac1{|S_i|}\sum_{s\in C_i}p_i(s)
                  \bigl(\tr_{\rm alt}(s\mid A_i^\bullet)-1\bigr)=0 .
\end{equation}
\end{lemma}
\begin{proof}
We follow the proof of Proposition~\ref{iis:openidentity}, with
one leg for each $b$, moved by partial Frobenius steps of
different degrees $n+c_b$. Three points need to be checked: the
cut and retraction arguments with the additional partial steps,
the local shifts at the legs, and the approximation of arbitrary
Weil elements by Frobenius elements of these degrees.

\emph{The legs.}
Place the legs at distinct positions, in a fixed order. For a
representation of $J\rtimes\Delta$ use its action in closing the
leg. For a summand of an induced representation choose its
specified lift of the position and take a path returning to that
summand. The diagonal fixed center acts trivially on the tensor
product, so the projector onto the Hecke eigensystem and the
evaluation of Lemma~\ref{iis:compactproject} apply with these
legs: the proof there uses the regular sum starting from any
finite list of representations, and taking the fixed sector first
uses only triviality on the total tensor product. The product of
the Weil actions on the legs evaluates on the respective legs by
Proposition~\ref{iim:strict}; in particular the same $s$ acts on
all of them. The product of the Satake parity factors is one,
since the parity element is central and fixed by the pinning. The
total change of central degree in the invariant directions is
zero. Degrees on separate components are kept on representatives
modulo the original central lattice.

We give the geometric argument for closed points of degrees
$n_b=n+c_b$, where the $c_b\ge0$ are fixed and $n$ is large and
sufficiently divisible. This allows different residues of the
degrees, even for constituents with finite geometric image.
Denote the chosen geometric positions by $z_b$, and use $n$
simultaneous steps together with $c_b$ additional partial steps
at leg $b$. All the bounded translates are taken in the disjoint
locus. Write $P_c$ for the product of the additional partial
steps.

\emph{The morphisms on cuts.}
The proof of Lemma~\ref{iis:boxlemma} applies at the geometric
generic tuple. Use the sum of the finitely many bounds for the
modifications, and allow all bounded intermediate partial steps
in both directions in the bound on displacements. In the argument
about a finite string of saturation defects, the two exceptional
edges would either relate different generic positions by Frobenius
or relate two of the first $r$ shifts of the same position by a
nonzero multiple of $r$; both are excluded. The proofs for the
mixed level and for the injections use only these bounds and the
same fresh place off the moving divisors.

As first projection, before the large Frobenius, use $P_c$ at the
source of the old Hecke morphisms; as second projection use the old
target at the original positions. The first projection is proper
over the small cut. Indeed, on the unrestricted disjoint locus each
partial step is a universal homeomorphism: its composites with the
complementary steps on either side are Frobenius, and the steps
commute by disjointness. On the bounded charts properness over the
cut follows by applying the complementary steps to a valuative
diagram and lifting through the finite Frobenius map. The source
over the cut lies in bounded charts by the displacement bound, and
the horizontal changes are finite as before. The second projection
is quasi-finite. The exit bands of Lemma~\ref{iis:boxlemma} with
the enlarged bound apply to these projections.

The positions need not be defined over the field with $q^n$
elements. In the proof of Lemma~\ref{iis:retract} use on the first
side the inverse coefficient twist of the compactification. Its
positions are $\tau^{c_b}z_b$, since $\tau^{n+c_b}z_b=z_b$.
Compactify the graph with these targets before composing on the
first side with the relative $q^n$-Frobenius. The same separation
holds after this composition, and the supported correction is then
constructed on the original target. To check contraction, let $I$
be the ideal of the closed subset on an open of local invariance.
The first pullback of $I$ is generated by $q^n$-th powers of
functions in the radical of the second pullback. If $d$ bounds the
power of that radical contained in the second pullback, then
$q^n>d$ gives the inequality of ideal powers needed for contraction,
as in \cite[Lemma 2.2.3 and Theorem 2.1.3]{iiaVar}. The bound is
uniform after shrinking the open of tuples by the same spreading of
the finite diagrams as in Lemma~\ref{iis:retract}. At an interior
fixed point remove the other points of the quasi-finite second fiber
and use its length bound. The untwisted correspondence need not
descend to the field with $q^n$ elements.

Choose the translating power $k$ after the separator and all the
offsets. In the exclusion of a proper radical the moving
contributions have degree $\sum_b(n+c_b)l_b$, with the $l_b$ in
fixed bounded sets of integers, by the Satake supports and the
determinant characters on the finite diagram. Absorb
$\sum_bc_bl_b$ into the bound away from the translating place.
Then the nonzero term linear in $k$, and finally the multiple of
$n$, give the same exclusion as before. The closing morphism has
bounded displacement for the heights independently of $n$, since it
uses only the old modifications and $P_c$. Thus the horizontal flag
argument of \S\ref{iis:cutapply} gives the uniform small cut for all
fixed objects. Shrink the common lisse open for the finite diagrams
and all the bounded partial translates. Transport of these diagrams
gives the product of the Weil actions on the legs on the generic
image of the projector: the partial morphisms are the rotations of
\S\ref{iia:rotation}, commute with the old morphisms, and are
identified with the corresponding operators in the cofinal limit.
As in \S\ref{iis:cutapply}, the cut injections are needed only at
the geometric generic tuple. We can therefore compute the trace of
the sum by the retraction with this common first Frobenius.

\emph{The local shifts.}
Write $a:\tau B\dashrightarrow B$ and $B^c=P_cB$. The closing map
is now $\beta:\tau^nB^c\dashrightarrow B$. Generically the partial
steps change neither the bundle nor $a$, so the same rational
invariant $t=a^{[n]}\beta^{-1}$ and a single torus class of $a$
are used. On the whole residue cycle of $z_b$ the lattice of $B^c$
is $a^{[c_b]}\tau^{c_b}B$. Indeed a partial step replaces the
target lattice by the image of its predecessor, and the displayed
expression changes the original lattice only at the first $c_b$
positions of this cycle; all other legs are disjoint. The map
\[
          \beta_b=\beta\,\tau^n(a^{[c_b]})
                         =t^{-1}a^{[n_b]}
               :\tau^{n_b}B\dashrightarrow B
\]
is integral there exactly when $\beta$ is integral from the
modified lattice. It commutes with the semilinear action, and
$\beta$ is recovered by reversing this formula. Thus the
calculation on the disc is exactly that of \S\ref{iis:orderedtrace}
with $n_b$ in place of $n$. The target descent is $\beta_b$, and
the source descent is obtained by one more transport with $a$.
Trivializing the target horizontally gives the $q^{n_b}$-Frobenius
on the local Schubert model with its specified transport. All
changes at the intervening integral steps use equivariance under
the positive loop group. There is one Satake function and one
shift $m_{z_b}=\kappa_{T,z_b}(t)$, independent of $c_b$.

Consequently \eqref{iis:positive} uses $\sum_bm_{z_b}$. Its image
in the free quotient is zero by the condition on the total central
character: all weights of one representation restrict equally to
the fixed center, and the invariant central Lie algebras of the
elliptic torus and of the group agree. The finite central
ambiguity cancels by the same condition. A shift by the central
lattice is counted once, on the initial bundle. All old factors
and the weights of the global automorphisms are unchanged. Fourier
inversion gives the product of the shift pairings. At an
unramified place the value of the pairing is the evaluation of the
fixed $s$ on the local coinvariant, so the Satake integral
multiplies the Frobenius argument by $s$, as at a split place.
Lemma~\ref{iis:sphfactor} gives the spherical transmission. Since
$s$ commutes with the corrected smaller extension, each factor
decomposes into smaller characters on the eigenspaces of $s$; for
an individual summand, do this over the stabilizer subgroup
containing $\gamma_b$. Its Frobenius value on the chosen lift
depends only on the Hecke eigensystem of the smaller group. Thus
multiplication by the transmitted factors commutes with the
subtraction at the Hecke eigensystems of the smaller groups. As
before, one cancels $\Omega_k$, which is chosen nonzero.

\emph{Arbitrary Weil elements.}
Approximate any tuple of Weil elements of nonnegative degrees $c_b$
by Frobenius lifts of degrees $n+c_b$, with $n$ tending to zero in
the profinite degree group. At a given finite quotient take $n$
divisible by the constant degree there. The proof of
Lemma~\ref{iia:density} gives the required classes, on the chosen
components of ${}^LG$. Explicitly, on each component of the finite
cover twisted by the prescribed Frobenius there are
$q^{n_b}+O(q^{n_b/2})$ points before the points of smaller degree
and the fixed exclusion are removed, and the points of smaller
degree number $O(n_bq^{n_b/2})$. The permitted tuples avoid any
fixed proper closed subset for large $n$: after a finite projection
to affine lines, use the bound on the zeros of a polynomial on the
product of these sets, whose individual sizes tend to infinity.
Thus the additional conditions of lisse opens and disjointness are
harmless. The matrices of the finite list of Langlands parameters are continuous
in these approximations. Nonnegative degrees are dense for the
profinite topology, so this gives all the required Weil elements.
The same reasoning applies to each corrected Langlands parameter on a smaller
group, with its own image of the pinned action.

\emph{The vanishing moment.}
Finally apply \eqref{iis:principalvalue} and \eqref{iis:neutral}
on the right side of \eqref{iis:openedidentity}, and sum the
placements by \eqref{iis:pairweights}. Take the generic test at the
places of $P$ in each variable, extending from regular test
functions by Lemma~\ref{iit:cutoff}(i). Its value on the virtual character at
each $s$ is one. This proves \eqref{iis:zeromoment}.
\end{proof}
\space

\subsubsection{The character on the inducing Levi subgroup}
\label{iis:orderedgroup}

We now compute the character of the generic measurement on the
pure inducing Levi subgroup. By Lemmas~\ref{iib:properK}
and~\ref{iis:individualrestriction} it is a product of measurements
on simply connected factors. On a split factor its character is
given by Proposition~\ref{iis:splitretained}. The nonsplit factors with a
pinned action on a single simple component are treated in
Lemma~\ref{iis:quadraticcharacter}, by the vanishing moments
\eqref{iis:zeromoment} on a group with connected center.

\begin{lemma}\label{iis:quadraticcharacter}
Let the simply connected group be of type $A$ with the quadratic
reversal, or of type $D_4$ with the transposition action, over its
inducing field, and consider the generic measurement of an
elliptic Langlands parameter at trivial Arthur homomorphism. The
restriction of its Euler character to the subgroup of elements
with fixed lifts is $\one$.
\end{lemma}
\begin{proof}
We first pass to a group $D$ with simply connected derived group
and connected center, on which the centralizer of a lift consists
of signs on the simple constituents of a linear representation.
Products of traces (Lemma~\ref{iis:several}) detect each sign
tuple, and \eqref{iis:zeromoment} then gives the character on $D$;
Lemma~\ref{iis:individualrestriction} brings it back to the simply
connected group.

Let $D$ be the quasi-split unitary group in the first case, and
in the second case the quasi-split spinor similitude group with
dual group $\operatorname{GSO}_8$, with the transposition fixing
the vector node. A lift $\rho$ of the given Langlands parameter to
the dual group of $D$, with finite abelianization, exists by the
torus lifting argument of Proposition~\ref{iis:classicalnumber}. We
work on the complete fiber of $\rho$. The reduced group $C_D$
contains the subgroup of the adjoint centralizer of elements with
fixed lifts, since a fixed lift to the simply connected cover maps
to a centralizing element of $\widehat D$. That subgroup is exactly
the group $C_i$ of \S\ref{iib:scalarind} for $D$. The principal
identities required in Lemma~\ref{iis:several} hold by
\S\ref{iis:properlists}.

\emph{The unitary group.}
Let $E$ be the quadratic field. On the subgroup $W_E$ of index two
use the standard representation $P$ of $\rho$. An element outside
$W_E$ acts on the commutant of $P$ by inverse transpose relative to
its pairing, since this is the pinned action up to an inner
automorphism. Its square acts by an inner element of $\rho(W_E)$,
hence trivially on the commutant. The representation $P$ is
semisimple, and its commutant in the general linear group is the
product of the general linear groups of the multiplicity spaces. A
pair of distinct blocks exchanged by the outside element gives a
fixed diagonal subgroup of positive dimension. On a fixed block the
action is inverse transpose for a symmetric or alternating form,
since its square is trivial, and a symplectic group, or an
orthogonal group in dimension greater than one, has positive
dimension. Ellipticity excludes each of these possibilities, since
the fixed center in the dual group is $\{\pm1\}$. Thus
$P=\bigoplus_iP_i$ is a sum of distinct irreducible representations
and the centralizer consists of independent signs $s_i$ on them.

The complete fiber has a single member. Indeed, on $W_E$ the
Frobenius classes at the good places on the given component
determine the traces of the standard representation, hence $P$ by
Chebotarev. After the two restrictions to $W_E$ are identified, the
two outside elements differ by an element of the commutant, one
scalar on each block. Taking square roots of these scalars and
conjugating by them identifies the outside elements, since the
outside element acts on this torus by inversion. No condition on
the determinant of the conjugator is needed.

For each $\gamma\in W_E$ the insertion of the standard
representation is
\[
                        \sum_i s_i\tr P_i(\gamma);
\]
here one uses the indicated summand on the component of $W_E$, as
in Lemma~\ref{iis:several}. The characters of the distinct
irreducible $P_i$ are linearly independent, by evaluation on the
semisimple image algebra, so linear combinations recover each
$s_i$. Their products of even length, which satisfy the condition
on the central character in Lemma~\ref{iis:several}, span all
functions on sign tuples modulo the common sign, by finite Fourier
inversion. Restrict to $C_i$ and insert one indicator function at
a time in \eqref{iis:zeromoment}. This gives the character on
$C_i$.

\emph{The transposition on $D_4$.}
Realize the semidirect product by $\operatorname{GO}_8$: a
reflection in a nonisotropic line realizes the outer involution,
with fixed connected group of type $B_3$ on the derived group. In a
hyperbolic basis it exchanges the two vectors of the last
hyperbolic pair, and one takes the simple root vectors in the
exchanged spaces to match. Use the resulting standard representation
$P$ on both components. Its multiplier $\mu$ is a character of the
Weil group, and $P$ with its form $P\otimes P\to\mu$ is a sum of
distinct irreducible orthogonal representations for this pairing.
Indeed the Lie algebra of the isometries commuting with $\rho$ is
zero by ellipticity, whereas an exchanged pair of irreducible
blocks, a repeated orthogonal block or an alternating multiplicity
space would give a nonzero Lie algebra. Thus the centralizer in the
connected similitude group consists of a scalar times signs $s_i$
on the irreducible blocks, with $\prod_is_i^{\dim P_i}=1$. The
common sign is absorbed by the scalar.

On the complete fiber both $P$ and $\mu$ are fixed, now using all
components. Two such representations are isometric after a linear
identification, since the ratios of the forms on the irreducible
blocks are scalars and have square roots. Hence there are at most
two members, one for each orientation. If there are two,
conjugation by the fixed orthogonal reflection carries one to the
other. This is the pinned automorphism of the dual group, hence
the dual of an automorphism of the quasi-split group over the
ground field. It transports the Whittaker datum and the graded
coefficient, including the open matrix operations. To see the
latter, push the bundles with their levels and modifications
forward by this automorphism: the Schubert complexes, their fusions
and all Weil transports are identified, and the closed orbit of
the tuple and its centralizer are carried to their conjugates. The
generic projective is the one for the transported Whittaker
character, which is unchanged for compatible simple-root
coordinates. In particular the characters of the two measurements
agree on the signs under this identification, and their subgroups
of elements with fixed lifts correspond, by the same automorphism
of the simply connected cover.

The standard trace at all Weil arguments detects the individual
signs by the independence of the irreducible characters, and the
dual trace detects their reciprocals. Products of one of each give
all $s_i/s_j$, with trivial total central character, and these
functions separate the sign tuples modulo scalars. Thus the
indicator functions of points of the subgroup with fixed lifts
occur in \eqref{iis:zeromoment}, simultaneously for both
orientations if there are two. The summands for one indicator
function have the same character difference and positive weights,
so each difference vanishes.

In either case Lemma~\ref{iis:individualrestriction} passes from $D$
to the simply connected group; restricting to the subgroup with
fixed lifts proves the lemma.
\end{proof}

\begin{proposition}\label{iis:ordinaryrestriction}
Let $r_g^\bullet$ be the graded generic measurement of the
Langlands parameter $\tau$ on the pure inducing Levi subgroup
$L_M$ of $M$, or on the corresponding Levi subgroup of the pure
enlargement of $M$, before $K$-invariants are taken. We use the
central lattice, the Hecke eigensystem and the projection to the
simultaneous parameter of the branch of the ordered family. Then
\begin{equation}\label{iib:orderedQ}
                  \chi_K(r_g^\bullet)=\one,\qquad
                   (r_g^\bullet)^K=k[0].
\end{equation}
The same holds when further good places are included in the
generic test.
\end{proposition}
\begin{proof}
By Lemmas~\ref{iib:properK} and~\ref{iis:individualrestriction},
in each degree $r_g^\bullet$ is the corresponding part of
\[
                 \boxtimes_j
                 \Res_{C_j} A_{U_j,\tau_j}^\bullet
\]
with the total grading, where $U_j$ is the simply connected factor
over its inducing field and $\tau_j$ the projection of $\tau$.

We justify this product formula with coefficients. On a product
keep an exterior tensor product of representations and separate
central lattices. The bundle, modification and closing diagrams are
products over the common base of positions. On geometric fibers
the compact K\"unneth formula gives the tensor product with its
total grading, also on the cofinal limit, since product bounds are
cofinal. The matrices in each factor and the projectors to the
individual simultaneous parameters are separate, and so are the
generic and spherical measurements. For restriction of scalars use
the proof of Proposition~\ref{iid:induce}, retaining the chosen
summand of the representation over one lift of a position. The
other lifts have trivial modification, and their extension is
unique even with the stationary representation. For a constant
extension of degree $c$, the $c-1$ intermediate bundles are
successive Frobenius transforms, and the resulting Frobenius on
the distinguished component is the one for $q^c$; the intervening
permutations cancel in pairs. This identifies the compact
cohomologies and the matrix operations before contraction, in each
degree. On the local generic and spherical tests use the common
unipotent group and the identification of levels on each inducing
completion. These operations determine the representations in
question by stationary matrix projectors, as in
Lemma~\ref{iis:individualrestriction}.

We list the pinned actions that occur on the factors. The simple
roots of $\widehat L$ form a proper invariant subset of those of
$H$, by the dominant generic cocharacter of $T$. On a split group
the factors are split; the exceptional ones are split $E_6$ in
$E_7$, and split $E_6$ and $E_7$ in $E_8$. In triality a nonempty
proper invariant set of simple roots is either the middle node or
the three outer nodes. In outer $E_6$ write the diagram as a chain
of five vertices with one extra vertex attached to the middle one.
The two pairs of symmetric vertices and the two fixed vertices are
the four orbits. Keeping three orbits gives, according to the
omitted orbit, the transposed $D_4$, two exchanged isolated vertices
with a fixed $A_2$, two exchanged chains of length two with a fixed
vertex, or the reversed $A_5$. With at most two orbits, only the
inner pair together with the middle vertex gives a factor with
nontrivial action of its stabilizer, namely the reversed $A_3$.
Thus Lemma~\ref{iis:quadraticcharacter} covers every nonsplit factor
over its inducing field.

For split factors use Proposition~\ref{iis:splitretained} with the
values $N_j=1$ of Proposition~\ref{iis:classicalnumber} and of
conclusion~(i) of \S\ref{iis:ranges}. When $C_j=1$ the dimension
alone suffices. Indeed, for any factor the $C_j$-invariants of the
generic measurement are the sum of the translated generic
measurements, by decomposing the regular representation of the
discrepancy quotient. They lie in degree zero by
Lemma~\ref{iim:vanishing}: translation changes the spherical
position by a character but does not change the degree, and the
local generic normalization is that of the Whittaker datum of the
quasi-split form. Their dimension is $N_j$, also on a nonsplit
factor by Proposition~\ref{iis:classicalnumber}. Thus both
assertions of \eqref{iib:orderedQ} follow for the product. At a
newly included place with unramified parameter, the spherical
test and the compatible generic test measure the same enhancement
with the same multiplicity one, as in \S\ref{iis:principal}. This
proves the last assertion. On the split exceptional factors the
argument uses only the totals $N_j$ and the principal identities
on the proper groups, and no frequency calculation.
\end{proof}
\space

\subsection{Constant terms with a representation retained}
\label{iis:strip}

At nonzero grading the generic measurement on the group has to be
compared with the corresponding coefficient of a Levi subgroup, not
only in dimension but with the traces on each isotypic part of a
finite stabilizer, in each cohomological degree. The unit test on
functions in Proposition~\ref{iib:actualcharts} computes only an
invariant dimension. We therefore work with the compact cohomology
itself, with the representations at the legs retained, and compare it
with Levi subgroups through constant terms. This subsection sets up
the constant terms and proves the lifting properties of the top height
slices (Lemma~\ref{iis:topslice}, Corollary~\ref{iis:cuspidallift}).
The next two subsubsections compare the growth of dimensions in the
cuts: an upper bound from successive constant terms
\eqref{iis:uppergrowth} and a matching lower bound from the spherical
algebra. This gives the comparison at the generic point of the ordered family,
Proposition~\ref{iis:gradedarrays}.

We work on the quasi-split form, with trivial rigid data, of a
quasi-split group $G$ of the diagrams above, and put $J=\widehat G$.
Remove the fixed central directions by a central lattice $\Xi$ of
full degree rank. Write $H^i_G(V)$ for the compact cohomology in
degree $i$ at geometric generic positions, with the representations
at the fixed legs denoted collectively by $V$. We take the cofinal
limit of the bounded opens, at fixed compact levels and with the full
sum over rational forms, and we also use the images of idempotents at
finite level. The retained representation may be taken trivial on
the dual center; on passing to a Levi subgroup we keep all its
summands. On a Levi subgroup $M$ we use a central lattice $\Xi_M$ of
full rank in the center of $M$ containing the image of $\Xi$, and
call the cohomology of $M$ invariant under $\Xi_M$ its
\emph{$\Xi_M$-invariant coefficient}.

\paragraph{The constant term.}
For each rational standard parabolic subgroup $P=MU$ take all the
copies at level $K$ indexed by $P(\A)\backslash G(\A)/K$, the
\emph{flag copies}. Over a representative, the level on $M$ is the
projection of the intersection with $P$ of the conjugate level. The
degrees are those of the first bundle with its given framing,
before summing over any additional central translations in $M$. Use
the maps on compact cohomology of Steps~3--5 of the proof of
Proposition~\ref{in:levi} in each degree, with the normalization of
Step~6. We write $\mathcal C_P$ for the resulting map, the
\emph{constant term} along $P$; its values are arrays indexed by the
flag copies and the degrees on $M$. We use the following properties.

\begin{enumerate}[(i)]
\item For a fixed input cut and a fixed degree of the parabolic
reduction, the map is proper pullback to the horizontal reductions,
followed by smooth trace to the product with the local model and
compact integration there. The properness is on the opens of
positions in Step~3 of that proof. These opens suffice for all the
generic fibers and their fusions, since only a finite diagram is
needed for each input and output. Extension by zero on enlarging
the input gives the maps on the limit. The resulting array has a
separate upper bound in each omitted fundamental height, by the
highest-line inequality; it need not be finitely supported below.
For nested parabolic subgroups the maps compose. Indeed successive
reductions give the one refined flag, the unipotent jets form the
extension of the two jet groups, and proper pullback, base change
and transitivity of smooth trace give the same map. The restriction
of Satake sheaves is transitive by Step~4 there, the shifts and half
moduli add, and the unipotent measures disintegrate. On flag copies,
decompose first in the larger parabolic subgroup and then in its
Levi subgroup. This gives each final copy once, since the first
unipotent group is contained in the final parabolic subgroup.

\item The matrix operations on $V$ are retained. On the compact
integral an equivariant polynomial in a finite tuple of matrix
entries acting on $V$ is a linear combination of
\[
 V\xrightarrow{u}V'\otimes\bigotimes_b W_b
    \xrightarrow{1\otimes\bigotimes_b W_b(\gamma_b)}
              V'\otimes\bigotimes_b W_b\xrightarrow{v} V .
\]
This follows from the decomposition of the regular functions in
each entry by matrix coefficients, with intertwiners for the
diagonal action and the projections to the specified components;
inverse entries are allowed. The maps of (i) commute with the first
and the last operation, by fusion and naturality in the Satake
representation, keeping $V'$ in both diagrams. They commute with the
middle operation, after multiplication in degree $\nu$ by
$q^{\langle a_P,\nu\rangle/2}$, by the geometric comparison of paths
and \eqref{eq:levirotation}. These steps of
Proposition~\ref{in:levi} are comparisons on the cohomology of the
chains, made before either end is evaluated at a function. The sum
of the shifts of a Levi summand of a closed modification is zero in
the fixed center, since it is the difference of the degrees of the
two ends of the chain. For a Weil element of nonzero degree on a
leg, the index of the first bundle changes by the central weight of
the moving summand times the degree of that element, by
\eqref{eq:compactlevi}. Thus, once the degree variables are
restored, each entry acts by the Laurent matrix of the restricted
representation. On the representations that are not moved, the
shifted projections agree at source and target.

\item The Hecke operators at places away from the legs act on these
arrays by normalized induction, also in higher degrees. For changes
of frame this follows by transporting the reduction. A parabolic
change of frame changes the Levi level by its Levi coordinate. On
the radical the trace is unchanged by translation, and the change of
the integral lattice has the index ratio of the two radical levels.
Indeed, for a common refinement the forgetful maps are finite
torsors of level frames, and pullback followed by summation in a
radical fiber multiplies by the index, by the trace map for a finite
\'etale cover. Multiplication by the radical volume of Step~6 cancels
this index, and the change in absolute degree then gives the half
modulus there. Factoring a double coset through the intersection
level and summing proves the assertion. The argument also allows the
quotient by a finite group of changes of level. The excursion
operators commute with the retained matrix operations and with the
Hecke operators: put the matrix entries on disjoint factors before
contraction and use fusion in the same order at the two ends.
\end{enumerate}

\subsubsection{High parabolic reductions}

Let $\mathfrak a$ be the real apartment of the split form modulo the
center, with a metric invariant under the Weyl group and the pinned
action. Use the fixed apartment $\mathfrak a^\Delta$, and denote its
positive chamber by $\mathfrak a^+$. For a rational standard
parabolic subgroup write
\[
 \mathfrak a_P=(\mathfrak a^{W_M})^\Delta,\qquad
 S_P=(Z(\widehat M)^\Delta\cap J_{\rm der})^\circ,\qquad
 \mathcal X_P=X^*(S_P)\subset\mathfrak a_P .
\]
The lattice $\mathcal X_P$ is the projection of the absolute
cocharacter lattice to $\mathfrak a_P$. Indeed restriction of
characters to the subtorus $S_P$ is surjective, and the corresponding
projection over $\mathbb R$ is averaging over $W_M$ and the pinned
action, with the central directions omitted. A degree index pairs
integrally with the rational characters of $M$, and modulo the
ambient central directions its projection lies in $\mathcal X_P$. To
see this, note that the invariant character lattice of $M$ is the
saturated sublattice of the absolute character lattice of the torus
fixed by $W_M$ and the pinning, and a homomorphism on this sublattice
extends to the whole lattice. We keep all the copies at a given
projected index, including torsion and the remaining central degrees
modulo $\Xi$.

Take the splitting curve and the levels of
Lemma~\ref{iia:heightfinite}. As height use the sum of the canonical
vectors over the geometric components of the splitting curve,
averaged under the pinned action and divided by the degree of the
cover. In particular a modification with invariant dominant bound
$\lambda$ at a split place of degree $e$ increases these heights by
at most $e\lambda$, in the rational dominance order. Use the same
convention for Levi subgroups on fixed central slices. An omitted
fundamental height is read on the corresponding orbit of the pinned
action, using the sum of the fundamental weights of the orbit. We
take a common integral multiple so that all heights take discrete
values in a fixed mesh. The cuts with upper bounds $\mu$ are open,
by semicontinuity. The corresponding heights on the components differ
from their normalized averages by bounded amounts, by Steps~4--6 of
that lemma. All these conventions concern the initial bundle.

The cut on a flag copy is taken as follows. On the splitting curve
take the Levi lattice of the saturated flag, with its degree. At an
omitted disc it can differ from the lattice in the rational parabolic
frame, but the difference is fixed on the given level copy. Indeed,
in horizontal coordinates write the chosen rational flag
representative over the splitting disc as an integral element times
a parabolic element, by properness of the split flag variety. The
Levi component of the latter transports the lattice in the adapted
coordinates. Changing the factorization changes it by an integral
Levi element, and changing the flag by the deep level changes only
the integral frame; for the latter assertion use the level mapping
into the split integral group, as in Step~1 of
Lemma~\ref{iia:heightfinite}. This argument applies on the whole
horizontal chart, by the description of the orbit by finite jets in
Proposition~\ref{in:levi}. Thus in the central degrees one adds a
fixed bounded offset on each copy, and for the derived heights one
uses the transported lattice itself. These conventions are
transitive: the saturation of a refined flag over a discrete
valuation ring is the refinement in the Levi lattice of the first
saturated flag, by uniqueness of the extension to the proper flag
varieties. In particular the final height of a flag does not depend
on the order of the intermediate reductions. One may shrink the level
before fixing the finite set of such offsets. All comparison bounds
on the splitting curve still hold, since the new lattices are at
bounded distance and the translations in the center of the Levi
subgroup do not affect its derived heights.

\begin{lemma}[Successive height slices]\label{iis:topslice}
Fix bounds on the representations at the legs, and take sufficiently
deep levels. There is a constant $b$ with the following properties.
\begin{enumerate}[(i)]
\item If all simple gaps of $\mu$ exceed $b$, the compact cohomology
of the cut with upper bound $\mu$ injects into the limit in every
degree.
\item Decrease one omitted fundamental height by one mesh step,
keeping all other bounds, with both cuts as in \textup{(i)}. Then
the quotient in each degree is given by the constant term for the
corresponding maximal rational parabolic subgroup on the top slice,
with precisely the induced cut for the Levi subgroup and all flag
copies. In particular every class in that cut lifts.
\end{enumerate}
The same holds on a fixed central slice of a Levi subgroup,
uniformly modulo the degrees of $\Xi_M$.
\end{lemma}
\begin{proof}
\emph{Part (i).}
Repeat the argument on the mixed locus in Lemma~\ref{iis:boxlemma},
with the averaged fundamental heights. They satisfy the same gain
inequalities, and equality at the upper bound forces equality on all
components in the gain inequalities. The finitely many operators for
the orbits of the pinned action have exactly the same positive
multidegrees after the normalization. When the total height is large,
some orbit of breaks is large on all components, and the unique
maximal choice and the finite reverse cover in Steps~7--8 of
Lemma~\ref{iia:heightfinite} give finite generation of the module of
all equality strata. Removing the equalities one at a time gives a
single bound $n_0$ for the stabilization of the kernels of the powers
of each map increasing the bound. For the band of width $n_0+2$ at any
one
bound, the corresponding breaks are large on every component if $b$
is large; this follows from the signs of the off-diagonal entries of
the Cartan matrix and the bounded comparison with the average. The
trait argument of Lemma~\ref{iis:boxlemma} applies to the individual
highest lines on that orbit, so the levels in this band are open and
closed relative to the band. The kernel of the next increase of the
bound therefore lifts from $n_0$ steps below, and it is zero by
stabilization. From such a cut pass to arbitrarily large ones by
increasing the bound in a fixed strictly dominant direction, rounding
on the mesh with a bounded additional margin in $b$. This proves (i).
For a central slice use a full lattice of central translations and
the finitely many residues of its degree projection.

\emph{Part (ii): the top slice.}
A point on the top slice has large omitted breaks. Their canonical
partial flags agree under the deck action and under the modification
away from the legs, by the calculation with large gaps in Step~5 of
Lemma~\ref{iia:heightfinite}. Thus there is a horizontal rational
reduction of that type, with the indicated degree in its flag
coordinates. Conversely, a reduction attaining the top height on the
cut is this one. Indeed its highest lines are individually bounded by
the corresponding canonical degrees, and equality of the average
forces equality throughout the orbit; the slope bound for the quotient
by the highest line then forces these lines to coincide. On the Levi
side the canonical slopes of the retained roots with the given central
degree satisfy the same inequalities on the other heights. Their
omitted gaps are still large: subtracting the retained positive simple
coroots from the bound can only increase the omitted gaps, and one
allows the fixed errors on the components. Thus the canonical Levi
flags adjoined to this reduction give the canonical reduction of the
full bundle on the cover, by the defining condition of positive breaks
and semistable final Levi quotient. This proves both the cut condition
and its converse. The proper reduction map of Step~3 of
Proposition~\ref{in:levi}, restricted to these slices, is consequently
an isomorphism on the \'etale sites: it is representable, proper and
universally bijective.

\emph{Part (ii): the smooth trace.}
It remains to check the smooth trace of Step~4 of that proposition on
this whole slice. We do so on geometric fibers. Fix the Levi data and
a parabolic local modification above them, modulo the target jets.
Let $n_U$ be the dimension of the radical jet group. In the notation
of that proof it suffices to show
\[
                            r_! k=k[-2n_U](-n_U)
\]
for the smooth trace, where $k$ denotes the constant sheaf.

We first give the unipotent calculation including the levels. Filter
the radical by the sum of the coefficients of the omitted simple
roots, with all the roots of a given degree included at once.
Brackets increase this degree additively, and the quotients are
vector groups for the Levi subgroup, by the root group coordinates and
descent. Work first with level lattices on this filtration. At each
omitted disc with a chosen adapted frame one can take small product
levels in the parabolic subgroup lifting a sufficiently small Levi
level; for example, choose lattices on the vector quotients in generic
coordinates. The ordered root coordinates over a splitting field give
the central series over the ground field, and sections of the
successive vector torsors exist over the affine quotients, since
quasi-coherent $H^1$ vanishes there. Choose the sections through the
identity. Multiplication and inverse in these coordinates are
triangular polynomials, with the additive law in each new coordinate.
Taking all coordinates sufficiently small makes the terms of degree at
least two integral on the new lattices, while the linear terms of the
group law are addition. A small enough Levi level preserves them as
well. This gives smooth level models with the indicated vector
quotients, and their levels can be taken inside any prescribed
parabolic level. To pass back, use finite covers of horizontal frames.
On overlapping refinements the trace is the one for the composite; on
a fixed Levi frame the remaining refinement is in the radical level,
and its finite averaging acts on the trace line by the identity. More
explicitly, one can first refine the Levi frame and then choose a
common small radical level for the finitely many translated lifts of
that frame. Pullback to the refinement followed by summation is
multiplication by the index, and the normalized averaging projector
preserves precisely the line identified by the trace. Thus the
original level need not be a product.

For the first and the last bundles, every associated vector quotient
of this radical, with the level imposed, has $H^1=0$, uniformly. On
the splitting curve filter by the canonical Levi reduction. Each
weight on a radical quotient evaluates on the total slope to at least
the omitted gap, since it is a positive root involving an omitted
vertex. On the final semistable Levi quotient, central twists into a
bounded family give the same lower slope estimate up to a fixed
additive constant, by Step~5 of Lemma~\ref{iia:heightfinite}. The
level lattices differ from these lattices at the finitely many discs
by fixed bounds. A nonzero homomorphism to the canonical line
downstairs would give a nonzero homomorphism upstairs to its pullback
with at most these extra poles, which is impossible for $b$ large.
This proves the vanishing by duality, without pulling a cohomology
class through a possibly wild cover. The bounded changes under all
leg modifications are included in $b$.

Over a geometric point of the target of $r$ fix a lift of the last
Levi bundle to a parabolic bundle with level. Such lifts exist by the
Levi splitting in the chosen coordinates, or successively on the
vector quotients, since the curve has no coherent $H^2$. By the
vanishing above they are all isomorphic over the given Levi
bundle, with automorphism group $\mathcal U$ an iterated extension of
vector groups of sections. Temporarily identify the last bundle with this
chosen lift. To insert the local modification choose the
identification of the target jets over the specified Levi
identification; these choices form a torsor under the radical jet
group, of dimension $n_U$. Inverse modification now determines the
initial parabolic bundle. The closing identification with its
Frobenius transform over the given Levi identification is a torsor
under $\mathcal U$, by the same vanishing. These are torsors also in families
over the choices of jets, by successive base change for the vector
quotients. Forgetting the temporary identification takes the stack
quotient by $\mathcal U$. An iterated vector torsor of dimension $d$ has
compact trace $k[-2d](-d)$, by the formula for affine spaces and
transitivity. The same formula for the $\mathcal U$-torsor of temporary
identifications cancels its contribution, whatever its action on the
closing isomorphism. The remaining trace is exactly the asserted line.
All the classes here are identified by smooth trace, so the stalkwise
isomorphisms glue.

The local restriction of Step~4 of Proposition~\ref{in:levi} now
identifies the relative cohomology of the top slice with the stated
Levi cohomology, with the nonzero modulus and lattice normalization.
In the localization sequence the cohomologies of the two cuts inject
into the common limit by (i), in the current and in the next degree.
The quotient is therefore the whole cohomology of the top slice. This
proves (ii).
\end{proof}

\begin{corollary}\label{iis:cuspidallift}
\begin{enumerate}[(i)]
\item On the $\Xi_M$-invariant coefficient of any Levi subgroup $M$,
the subspace on which all proper constant terms vanish is finite
dimensional. The same holds if the constant terms vanish only above
prescribed fixed heights.
\item Fix a parabolic subgroup $P$, a width $a$, and a vector of the
$\Xi_M$-invariant cuspidal coefficient of $M$ in one height slice.
Translate it by an element of $\Xi_M$ to a height $\nu$ deep in the
interior of $\mathfrak a_P\cap\mathfrak a^+$. Then it lifts to a class
on the whole group whose constant term along $P$ has the prescribed
value at $\nu$, vanishes above $\nu$ in every omitted coordinate, and
vanishes at all other heights in the box of width $a$ below $\nu$,
with the transported heights on each flag copy.
\end{enumerate}
\end{corollary}
\begin{proof}
For (i) reduce the bound one simple coroot step at a time, choosing an
orbit on which the gap is still large enough after the subtraction;
the other gaps can only increase. When no such step remains, the
derived bound is bounded. The constant term on each removed slice is
zero in the full Levi limit, hence in the cut for the Levi subgroup by
Lemma~\ref{iis:topslice}(i), since the gaps on the retained roots are
inherited. Thus the original class already comes from the bounded
region, and there are finitely many central slices modulo $\Xi_M$. If
the constant terms vanish only above prescribed heights, start with
sufficiently large thresholds.

For (ii) choose a bound $\nu+O_a(1)$, obtained by adding a
sufficiently regular bound in the derived coroot space of $M$. The
fixed finite cuspidal space modulo $\Xi_M$ fits in this cut, by (i).
Adjoin the omitted orbits one at a time. At each stage use
Lemma~\ref{iis:topslice}(ii) to prescribe the whole previously lifted
class at the top, and in the next $a$ steps of that coordinate subtract
lifts of the unwanted restrictions, starting at the top. The margin in
the retained gaps can be chosen for all these finitely many steps, and
the new gap is arbitrarily large. Transitivity and the upper bounds
give the assertion by induction. Flag copies with different offsets
are treated in their own coordinates by the same argument, prescribing
zero on the other copies at each step. The width may be increased by
a fixed constant for all the offsets of frames.
\end{proof}
\space

\subsubsection{The families of largest degree}

Write $t=\dim T^\perp>0$, with $T^\perp$ as in \S\ref{iib:branch}.
The parameters at the generic point of the ordered family move in families of
dimension $t$, parametrized by the tori $S_P$ of the parabolic
subgroups of corank $t$. We construct an operator $D$ that vanishes on
the constant terms along parabolic subgroups of larger corank and does
not vanish on these families. Its image has cuspidal constant terms of
corank $t$, and counting lattice points in their heights gives the
upper estimate \eqref{iis:uppergrowth}.

For a parabolic subgroup of corank $t$, that is, with $\dim S_P=t$,
we choose the central lattice $\Xi_M$ of \S\ref{iis:strip} as
follows. Take an additional lattice in the center of $M$ whose image
$\Pi_P$ in $\mathcal X_P$ has finite index, injective in the extra
heights, and let $\Xi_M$ be generated by it and by $\Xi$, which is
kept on the kernel. This is possible by the isogeny between the
central torus and the abelianization modulo the derived directions,
using sufficiently divisible central translations at split places.
We include the old central degree representatives and the offset of
every rational form. In particular a projected height is an index of
an array, even if the corresponding coefficient is zero. We use both
heights: the index $\nu$ for translations of the degree, and the
height on the splitting curve for the cuts. On any fixed flag copy
they differ by a fixed bounded displacement, given by the degree of
the change of lattices of each rational character in
\S\ref{iis:strip}. Let $V_P$ be the $\Xi_M$-invariant cuspidal
cohomology of $M$ in degree $i$, with the restricted representations
at the legs and all flag copies. It is finite dimensional by
Corollary~\ref{iis:cuspidallift}(i).

We use the algebra generated by the excursion operators on the
compact cohomology together with the spherical Hecke algebra at a
completely split place $o$ away from the legs and from the places of
the tests. At $o$ one can take the component of a representation on a
chosen lift. By Lemma~\ref{iia:heightfinite} the image of this algebra
is finite as a module over the spherical algebra. On the
$\Xi_M$-invariant cuspidal coefficient we use the corresponding finite
commutative image: the constant terms for all representations commute
with the excursion operators in the sense of \S\ref{iis:strip}, so
their common kernel is preserved. The characters of this image are
given by semisimple Langlands parameters, with finite abelian
projection in the $\Xi_M$-invariant normalization. Indeed the
construction is that of \S\ref{iia:entries} with the stationary legs
present. Take the regular sum on the cuspidal subspaces; the same
compatibilities preserve them under matrix entries with additional
representations. Each covariant on finite starting spaces is finite,
by the finiteness of $V_P$. The tuple
equations, the evaluation of invariants and the passage to the closed
orbit therefore give a semisimple Langlands parameter, continuous on
the geometric group by the finite lisse spans at those legs. The
finiteness of the abelian projection follows also from the central
Hecke translations at a fixed level. In detail, the translations of
degree zero have finite image at that level, and $\Xi_M$ kills a full
lattice, so at a completely split place their eigenvalues have finite
order. On the subgroup acting trivially on the pinning, a character
of the abelian projection has finite geometric image by
Lemma~\ref{iia:weil}, and its value at one such degree implies finite
image on the whole subgroup. The argument applies to all the abelian
characters, by the finite central isogeny of the maximal tori of the
group.

\paragraph{The operator.}
Choose an operator $D$ of the form
\begin{equation}\label{iis:cofactor}
      [s^t]\det\left(s\,1+\sum_l b_l\,\Ad(g_l)\right),
                    \qquad \sum_l b_l=0 ,
\end{equation}
on the derived Lie algebra of $J$, where $[s^t]$ denotes the
coefficient of $s^t$ and the $g_l$ are matrix entries, including an
identity entry. We choose it nonzero at the generic twist, in the ordered family, of
the inducing Langlands parameter. This is possible because the
invariant subspace there has dimension $t$: the distinct transverse
weights on an element of degree one have distinct monomials, and the
invariant subspace in the Lie algebra of the Levi subgroup is
precisely the fixed center, with the ambient central directions
removed. The twisted parameter is semisimple, since the degree twist
commutes with the original parameter. On the complement of the
invariants in the semisimple image algebra the augmentation ideal
contains the identity, so a finite linear combination of the
displayed kind has nonzero determinant there. A nonzero polynomial
condition on the $b_l$ over the function field can be met over the
infinite field of coefficients.

On the constant term along any parabolic subgroup of corank $>t$ the
operator is zero. Indeed all the restricted matrices fix its central
Lie directions pointwise, so in a basis starting with these directions
more than $t$ columns of the sum vanish. This is an identity of the
determinant operation itself: the matrix entries commute by
\S\ref{iia:entries}, and the same fixed columns persist with the
Laurent translations in the degree indices. Equivalently, expand in
weights at each rotation, where the constant directions have
displacement zero. This proves the vanishing even on nonreduced
coefficients, before any spectral decomposition. By transitivity, all
the arrays of corank $t$ of $D H^i_G(V)$ are therefore cuspidal in
every component, and have the indicated upper bounds.

\paragraph{The Laurent operation.}
We describe the action on such arrays. Restore each slice in the
coordinates compatible with $\Xi_M$, using a formal monomial $z^\nu$
at its index. The deck group
\[
                        (\mathcal X_P/\Pi_P)^\vee ,
\]
of order $[\mathcal X_P:\Pi_P]$, acts on the $\Xi_M$-invariant
coefficient by the characters of the residues of the heights. A term
of displacement $d$ between slices is represented by its
$\Xi_M$-invariant matrix times $z^d$. For excursion operators of the
Levi subgroup these matrices, before multiplication by the monomials,
belong to the commutative algebra of its excursion operators. Indeed,
split the representations at every moving argument into their weights
for $S_P$. This torus is central and fixed by the pinned action. The
projections are Levi intertwiners, and the displacement is the sum of
the projected weights times their respective degrees. For each choice
of weights the result is an excursion operator of the Levi subgroup.
The same calculation with matrix output gives retained operators
commuting with these scalars. Thus the restored eigenvalue of any
excursion operator on the generalized eigenspace of a Langlands
parameter $\rho$ of $M$ in the $\Xi_M$-invariant coefficient is its
value at
\begin{equation}\label{iis:family}
                             \rho z^{\deg},\qquad z\in S_P ,
\end{equation}
with the fixed inclusion in the ambient group. This follows also by
multiplying on the finer quotients at torsion twists, which are
Zariski dense. The matrices are finite Laurent matrices, so all these
identities hold on the upper bounded arrays themselves, without
imposing convergence in a chamber.

Let $V_P^*\subset V_P$ be the sum of the generalized eigenspaces of
the Langlands parameters $\rho$ at which $D$ has nonzero Laurent
eigenvalue; we call these $\rho$ \emph{selected}. This sum is stable
under the deck action, which translates $z$ and permutes the
generalized eigenspaces. A sufficiently large power of $D$ kills the
other generalized eigenspaces as Laurent matrices: filter each by the
powers of the radical of the finite algebra of excursion operators on
it. We have thus constructed, for one fixed exponent $N_0$, a submodule
\[
 H'=D^{N_0} H^i_G(V),\qquad
       \mathcal C_P H'\ \subset\
        \{\text{upper bounded arrays in } V_P^*\}
                           \quad(\dim S_P=t).
\]
The assertion uses one initial application of $D$ to put the images
in cuspidal slices, and then the bound on nilpotence on their finite
spaces. On a localization of the algebra of excursion operators where
$D$ is a unit, the original module can be replaced by $H'$.

The tangent directions of the selected families are controlled as
follows. Every selected $\rho$ is elliptic on the Levi subgroup, since
an invariant vector in the derived Levi Lie algebra would persist in
\eqref{iis:family}, giving more than $t$ fixed vectors and
annihilating the cofactor. By Proposition~\ref{iia:criterion} this
$\rho$ has trivial Arthur homomorphism: $V_0=0$ forces $V_1=0$ there,
and a nonzero Arthur grading would itself be a nonzero vector in
$V_0$. Hence on its $\Xi_M$-invariant cohomology the excursion
operators act by scalars. To verify the last assertion one can use
the proof of Lemma~\ref{iis:compactproject} for these legs.
The matrix algebra on the generalized eigenspace has only
irreducible representations of weight zero; the only possible
unipotent factor is the exponential of the degree, whose logarithm is
determined by the central lattice and is zero by ellipticity. The
reductive representation is rigid up to conjugacy on each
infinitesimal thickening. In particular the assertion holds for all
the excursion operators after the above splittings by central
weights. Conversely, the whole $\Xi_M$-invariant compact generalized
eigenspace of such a $\rho$ is cuspidal. For this, use in
\eqref{iis:cofactor} the determinant on the derived Levi Lie algebra
with constant coefficient instead of $[s^t]$, nonzero at $\rho$; its
image has all proper constant terms zero, and it is invertible on
the generalized eigenspace. These arguments use no multiplicity
formula. They exclude a possible tangent derivative in the Laurent
variables in the comparison below.

\paragraph{The upper estimate.}
For a strictly dominant $\lambda$ fixed by the pinned action put
$\mathcal P(\lambda)=\operatorname{conv}(W\lambda)$, using the
absolute Weyl group. Write $\mathcal D_P=\mathfrak a_P\cap\mathfrak a^+$,
and give $\mathfrak a_P$ the volume in which $\mathcal X_P$ has
covolume one. For the intersection of $H'$ with the image of the cut
at $N\lambda+O(1)$ we have
\begin{equation}\label{iis:uppergrowth}
   \dim H'_{\le N\lambda+O(1)}
       \le N^t\sum_{P:\dim S_P=t}
       \frac{\dim V_P^*}{[\mathcal X_P:\Pi_P]}
             \operatorname{vol}_{\mathcal X_P}
                   (\mathcal P(\lambda)\cap\mathcal D_P)
                         +O(N^{t-1}),
\end{equation}
the sum running over all standard parabolic subgroups of corank $t$,
including distinct associates.

To prove this, use successive maximal slices as in the proof of
Corollary~\ref{iis:cuspidallift}(i), intersecting with the given
subspace at each smaller cut. The increase in dimension injects into
the corresponding cut for the Levi subgroup of the top constant term. On that copy
repeat the procedure with one fewer direction of degree remaining. All
requirements on the final constant terms persist by transitivity. When
no directions remain the bound is exactly the dimension of the
selected coefficient on the specified slice. For $r>0$ remaining
directions the bounded core costs $O(1)$, uniformly modulo the central
lattices, and there are $O(1+N)$ steps, since a positive functional on
the simple coroots decreases by a fixed amount at every subtraction.
The Levi bounds encountered have size $O(1+N)$. Thus all the errors
from the cores are $O(N^{t-1})$ in total.

For a fixed final parabolic subgroup and flag copy no slice is counted
twice. At a subtraction omitting one orbit, the final height agrees
with the current bound on that orbit, and the subsequent differences
use only the retained simple coroots. Thus that height is excluded by
the immediately preceding smaller cut. Moreover its omitted gap can
only increase on the way to the final height, by the signs of the
Cartan matrix. Induction gives dominance on the whole chamber. This
argument uses the transported heights before projection to the degree
subspace, and their transitivity on flags. The dominant vectors below
the bound are precisely the dominant part of its Weyl polytope. To
count the last slices, replace their transported height by the array
index on each flag copy; this fixed displacement changes only
$O(N^{t-1})$ cells. At any residue modulo $\Pi_P$ the leading count
is the volume divided by $[\mathcal X_P:\Pi_P]$, by counting
fundamental parallelepipeds away from the boundary. The selected sum
is graded by these residues. Summation gives \eqref{iis:uppergrowth}.
\space

\subsubsection{The matching lower estimate and the comparison with the Levi subgroup}
\label{iis:volumes}

We now prove that the constant terms identify the cohomology of the
group at the generic point of the ordered family with the corresponding coefficient
of the Levi subgroup. The constant terms of $H'$ span the Levi
coefficient, which bounds the length of $H'$ at each family from below
by the dimension of that coefficient \eqref{iis:stripbound}. Counting
the image of the spherical algebra in the cuts bounds the growth of
$H'$ from below by the same lengths with explicit volume factors
\eqref{iis:volbelow}; the upper estimate \eqref{iis:uppergrowth} has
the same leading term with the Levi dimensions. Since all the volumes
are positive, the two counts force equality for every family.

\begin{proposition}\label{iis:gradedarrays}
Let $\rho$ be a selected Langlands parameter of a Levi subgroup $M$ of
corank $t$, and consider the generic point of the family
\eqref{iis:family}, at which $D$ is nonzero. On the generalized
eigenspace of this simultaneous parameter, the compact cohomology in
degree $i$ has the same traces of Hecke operators away from the legs,
of retained matrices, and of their products, as the
$\Xi_M$-invariant generalized eigenspace of $\rho$ on $M$ in degree
$i$, with the representation restricted to $M$, normalized induction
on levels and the degree variables restored. The whole generalized
eigenspace is used, including its possible length. If the
$\Xi_M$-invariant generalized eigenspace of $\rho$ is zero, the
compact side is zero. The assertion persists over the fraction field
of the ordered formal ring at the shifted parameter.
\end{proposition}
\begin{proof}
\emph{The generic length.}
Choose an integral $\lambda$ as in \eqref{iis:uppergrowth}, fixed also
by the opposition involution and lying in the coroot lattice. In the
spherical algebra at $o$, of degree $e$, take the Weyl-invariant
Laurent polynomials $\mathcal A_N$ supported on $N\mathcal P(\lambda)$.
We may take the full cocharacter lattice for the derived directions
when $G$ has simply connected derived group, as it does on the pure
enlargements in use; explicitly, use the lattice of the maximal torus
of $G_{\rm der}$, whose rational span is $\mathfrak a$. By
triangularity of the Satake transform the corresponding operators
have dominant bounds at most $N\lambda$ in the rational order, so on
any finite set of compact inputs they take values in the cut
$eN\lambda+O(1)$, by \eqref{iia:gain}. Consequently the spherical
support of $H'$ has dimension at most $t$. Otherwise a cyclic
subquotient would have more than $t$ algebraically independent
coordinates, and their monomials of bounded linear degree would
contradict \eqref{iis:uppergrowth}. The same bound holds for the finite
algebra of excursion operators on $H'$.

When there is an ambient center we use the following lattice
convention. We may use the full spherical algebra with support in the
inverse image of $N\mathcal P(\lambda)$ under projection away from the
center, allowing arbitrary central translates. This gives the same
bound on the semisimple cut. Its image at fixed level modulo $\Xi$ is
finite dimensional for each $N$, since the integral central
translations have finite image there and their lattice has finite
index in the kernel directions. The spherical algebra is finite over
the coroot algebra on this representation, by the inclusion of
lattices of finite index and the central condition. In the rest of the
proof we use this full version of $\mathcal A_N$. In particular the
projected lattice is $\mathcal X_P$ even when the coroot lattice has
smaller projection. The calculations of dimension and degree are made
on the full spherical image.

For each selected $\rho$ the image of the family \eqref{iis:family}
under the excursion operators has dimension $t$: already its
spherical map at $o$ is a power map on the torus, a translation and a
finite Weyl quotient. Write $\mathcal B$ for the closure of this
image, $E_{\mathcal B}$ for its field of rational functions, and
$r_{\mathcal B}$ for the length of $H'$ at its generic point as a
module over the algebra of excursion operators, zero if it is absent.
To speak of absent families one can adjoin their evaluations to the
image, as in \S\ref{iib:branch}; the algebra remains finite over the
spherical algebra, by the same power map. Let $c_{P,\rho}$ be the
dimension of the $\Xi_M$-invariant generalized eigenspace of $\rho$ on
this copy of the Levi subgroup, including all its flag copies. We claim
\begin{equation}\label{iis:stripbound}
                            r_{\mathcal B}\ge c_{P,\rho}.
\end{equation}

Write the arrays as series in $z$ with coefficients in the finite
$\Xi_M$-invariant space. They embed in a vector space over a field
$F_P$ containing $k(S_P)$: take an integral coordinate lattice
containing the height lattice with finite index, and let $F_P$ be the
fraction field of the power series ring in the inverse omitted height
variables. The individual upper bounds make this an injection.
Temporarily put the whole coefficient at every exponent. Then the
$F_P$-span of the constant terms of $H'$ is all of $F_P\otimes V_P^*$.
Indeed, on this sum the matrix of $D^{N_0}$ is invertible, so there is
a Laurent matrix $J_P$ with
\[
                        J_P D^{N_0}=g_P\,1,\qquad g_P\ne0 ,
\]
where $g_P$ is a Laurent polynomial. Take a basis of the selected sum
adapted to the residues of the heights and to the flag copies, which
is possible since the excursion operators act on the same legs of the Levi subgroup
on each copy. Lift each basis vector at a deep height of its own
residue, by Corollary~\ref{iis:cuspidallift}(ii). Apply $D^{N_0}$,
then take the arrays and apply $J_P$. Use a strictly positive linear
functional on the omitted coordinates for which $g_P$ has a unique
top monomial. Choose the width of the box so large that any term from
below it stays below the intended leading height after the fixed
finite Laurent shifts of both operators. This uses the upper support
in \emph{every} coordinate; the entries below the box need not have
been cuspidal before $D^{N_0}$ is applied. Thus the leading terms of
the resulting columns are the chosen basis vectors multiplied by the
leading terms of $g_Pz^\nu$ at their respective heights, and their
determinant is nonzero. This proves the spanning, and it does not
require prescribing the constant terms along two different parabolic
subgroups at the same time.

Project to the $\Xi_M$-invariant generalized eigenspace of $\rho$. By
the scalar calculation after \eqref{iis:family}, the resulting map is
linear over the algebra of excursion operators through its character
in $k(S_P)$. It therefore extends from the localization at
$\mathcal B$, once this embedding is selected. A composition series
there gives at most $r_{\mathcal B}$ dimensions over $F_P$, since each
residue quotient gives one dimension. Equivalently, choose a separating
transcendence basis in the spherical image and work over its field of
rational functions; the residue fields are finite and separable over
it, and one selects a single embedding in the scalar extension. This
proves \eqref{iis:stripbound}.

\emph{The spherical image.}
Choose a representative $\eta$ in the dual torus of the Frobenius
class at $o$ of the Hecke eigensystem. The spherical map is
$z\mapsto[\eta z^e]$. Write $B_\eta$ for the group induced effectively
on the coset $\eta S_P$ by its stabilizer in $W$, and $E_o$ for the
field of the image. A generic point avoids all intersections with
distinct translates of the coset, so
\[
                     [k(S_P):E_o]=e^t |B_\eta|.
\]
Set $v_P=\operatorname{vol}_{\mathcal X_P}
(\mathcal P(\lambda)\cap\mathfrak a_P)$. The restriction of
$\mathcal A_N$ to the spherical image has dimension at least
\[
                         N^t v_P/|B_\eta|+O(N^{t-1}).
\]
We check the lattices. Projection to $\mathfrak a_P$ is averaging over
the Levi Weyl group and the pinned action, so it maps the polytope onto
its intersection with that space. A projected lattice point lifts to
an integral point with a bounded loss in the dilation factor: first
lift over the reals in the polytope, then round along the kernel
lattice in that fiber, using that $\mathcal P(\lambda)$ contains a
neighborhood of zero in the derived apartment. On the monomials of the
coset, $B_\eta$ permutes the exponents with scalar factors. If its
subgroup of translations has order $b'$, the surviving exponents form
the annihilator, of index $b'$. Off a finite union of proper linear
subspaces the remaining linear group acts freely, so averaging over
these orbits gives the stated count. To lift the invariants through
the ambient Weyl quotient, choose a Laurent polynomial vanishing on
every other translate of the coset and nonzero on this one, by
multiplying separating equations, and make it invariant under the
stabilizer by taking the product of its translates under that group.
Multiply the chosen lifts by this common polynomial and sum over $W$.
Their restrictions are the desired invariants times one nonzero common
factor, hence independent. The fixed loss of support changes the count
by $O(N^{t-1})$.

\emph{The image under the excursion operators.}
Let $\mathcal W_P$ be the normalizer of $S_P$ in $J$ modulo
$Z_J(S_P)=\widehat M$. Its action on $S_P$ is faithful. It is also the
rational Weyl normalizer modulo the rational Levi Weyl group. Indeed,
an absolute Weyl element carrying one such subspace to another, modulo
the Levi Weyl group of the target, is determined by the image of a
general interior vector of a face. Both vectors are invariant under the
pinned action, so this coset is invariant, and so is its element of
least length. Conversely, a rational Weyl transport between these
Levi subgroups carries their fixed central directions to one another.
We use the pinned representatives of the Weyl elements fixed by the
pinned action.

Let $d_{\mathcal B}$ be the number of pairs $(w,z_1)$ with
$w\in\mathcal W_P$, $z_1\in S_P$ and $w\rho$ conjugate in
$\widehat M$ to $\rho z_1^{\deg}$. For a fixed $w$ there are finitely
many $z_1$, by the finite abelian projection. Then
\begin{equation}\label{iis:familydegree}
            [k(S_P):E_{\mathcal B}]=d_{\mathcal B}.
\end{equation}
Indeed, conjugacy of two generic members of families follows from the
values of the excursion operators, by the closed-orbit argument, also
with prescribed components. On an element of degree one in a faithful
representation, consider the groups of eigenvalues with constant
ratio. These groups are exactly the weight spaces of the twisting
torus, using generalized eigenspaces. The weights generate the
character lattice of the torus, and evaluation at the generic point is
injective modulo constants on this lattice. A conjugator therefore
identifies the lattices and the embedded tori, since the two sets of
characters are matched in the multiplicative group modulo constants,
with all their relations, and it also identifies their centralizers.
Remove a rational Weyl transport as above. The twist points now differ
by a constant, and conjugacy of the remaining parameters inside the
Levi subgroup can be tested over $k$, which is algebraically closed.
Conversely, every such relation gives the indicated identity of
generic values. Distinct pairs with the same orientation act
differently on a generic point, by faithfulness, which proves
\eqref{iis:familydegree} by separability. It also shows that two
families with the same image are related by association and a constant
twist of the degree.

\emph{Equality of the leading coefficients.}
Over the generic point of a spherical component of dimension $t$ the
length of $H'$ as a spherical module is
\[
               \sum_{\mathcal B\ {\rm over}\ E_o}
                        r_{\mathcal B}[E_{\mathcal B}:E_o].
\]
This follows from a composition series over the finite semilocal
algebra. Filter the original finite spherical module by cyclic
quotients with prime annihilators, choosing at each step an element
with prime annihilator in the remaining quotient; the ascending chain
condition ends the process, and each top prime occurs with exactly
that length. Apply $\mathcal A_N$ to lifts of the finitely many
generators. The lower bounds in their respective quotients add, by the
filtration. By the two field degrees, the contribution of a family
$\mathcal B$ is at least
\begin{equation}\label{iis:volbelow}
               (eN)^t r_{\mathcal B} v_P/d_{\mathcal B}
                                    +O(N^{t-1}).
\end{equation}
A top component not of this form would also give a strictly positive
leading coefficient, by $t$ independent spherical coordinates and
products of their powers of sufficiently small linear degree.

For the upper bound, the absolute root hyperplanes not containing
$\mathfrak a_P$ cut it into chambers. Moving a chamber to the dominant
one by the rational Weyl group gives the interior of a standard
associate face, and two chambers give the same face exactly when they
are related by $\mathcal W_P$. The action of $\mathcal W_P$ on the
chambers is free: an element preserving one fixes an interior vector,
by averaging, and therefore lies in the Levi Weyl group. The lattices
are transported, so the sum of the face volumes in
\eqref{iis:uppergrowth} over the standard associates is
$v_P/|\mathcal W_P|$. On each associate $P'$ the number of possible
members of this family is
\[
                        [\mathcal X_{P'}:\Pi_{P'}]\,|\mathcal W_P|/d_{\mathcal B}.
\]
Indeed each of the $|\mathcal W_P|$ transports has
$[\mathcal X_{P'}:\Pi_{P'}]$ choices of degree twist giving the
required character on the central lattice, by the index of the
lattice $\Pi_{P'}$. The lattice $\Xi$ is unchanged, because it is
central in the ambient group. Each candidate is counted exactly
$d_{\mathcal B}$ times, including self-twists. These are candidate
parameters; a missing generalized eigenspace is counted with dimension
zero. All of them are selected, in the sense that the cofactor is
generically nonzero.

By \eqref{iis:stripbound} each of these dimensions is at most
$r_{\mathcal B}$. Thus the part of \eqref{iis:uppergrowth} at
$eN\lambda+O(1)$ for this family is at most the main term of
\eqref{iis:volbelow}, up to $O(N^{t-1})$. Sum over the finite list of
families. Since all the chamber volumes are positive, there is no room
for a further top component, nor for a smaller dimension at a single
candidate. This proves equality in \eqref{iis:stripbound}, including
the case where the whole family is missing.

\emph{Actions and completion.}
The spanning map to the specified array is consequently an isomorphism
on the selected generic generalized eigenspace over $F_P$. It
intertwines the retained matrices and the normalized Hecke operators,
by \S\ref{iis:strip}. In particular the generic length counted above is
the dimension of a module on which the excursion operators act by
their values on the ordered family. These trace statements descend to
the field of rational functions, by injectivity of the extension. To
pass to the ordered formal ring, localize with $D$ inverted at the
generic point of the family. The homomorphism into the completed
fraction field of the ordered formal ring
is injective on the chart and has kernel the chosen generic prime of
the algebra of excursion operators. It factors through the completion
at the specified shifted evaluation on the finite module, as in the
proof of \eqref{iib:orderedrank}. Explicitly, completion over a finite
spherical normalization is flat and splits the finitely many points
above the chosen closed point. After scalar extension to $F_\perp$
only the prescribed evaluation of the excursion operators
survives. Each generic residue quotient contributes one copy at this
embedding, by separability, and the preceding comparison shows that
there is no further nilpotent action on it. Since the module is finite
over the controlling algebra, tensoring its completion with
$F_\perp$ gives the same result as extension through this
homomorphism on the original module. The restriction of $D$ is a
nonzero series, hence invertible there, even when it vanishes at the
shifted point. This proves the proposition.
\end{proof}
\space

\subsubsection{Generic multiplicity one on the cyclic graphs}
\label{iis:unitdiagrams}

For the total on $M$ we used fixed lifts on the proper
factors. On a cyclic graph we need only that the generic
multiplicity on the Levi subgroup itself is one, but the
projection of its reduced group to a factor need not
consist of fixed lifts. The additional calculation is
made in two steps. Lemma~\ref{iis:subfrequencies} treats
the factors on which such a projection can be
nontrivial, namely split $D_n$ and ${}^2A_5$, and
Lemma~\ref{iis:leviunit} assembles the factors.

\begin{lemma}\label{iis:subfrequencies}
On split $D_n$, $4\le n\le6$, the individual translated
generic line is trivial on every discrepancy represented
by a cocycle with values in a subgroup of order two of
the center of the spin group. On \({}^2A_5\) it is
trivial on the $3$-primary subgroup of the discrepancy
group.
\end{lemma}
\begin{proof}
By Proposition~\ref{iis:classicalnumber} the individual
translated total is one. It therefore suffices to
prove \eqref{iib:frequency} at the nonzero frequencies
in question, and we check that the ingredients of
\S\S\ref{iis:moving}--\ref{iis:freqproof} are
available for them.

On split $D_n$ the representative takes values in
$\{1,z\}$ with $z$ of order two. The active fundamental
weights are those on which $z$ acts nontrivially.
Suppose first that $z$ acts trivially on the vector
representation. Then only the two spin tips are
active, since the fundamental representations of the
other nodes are exterior powers of the vector
representation and both half-spin representations are
nontrivial on $z$. Otherwise $n$ is even, since for
odd $n$ the center is cyclic of order four and its
element of order two is the kernel on the vector
representation. Number the chain from the vector node
to the node $n-2$. Then $z$ acts by $(-1)^i$ on the
$i$-th exterior power of the vector representation, so
the active nodes are the odd nodes of the chain and one
spin tip, because the two spin weights differ modulo
the root lattice by the vector class. Since $n-2$ is
even, these nodes are pairwise nonadjacent. The same
list applies to any nontrivial local restriction of
the class.

On ${}^2A_5$ the center is $\mu_6=\mu_2\times\mu_3$,
and the decomposition is stable under the inversion
induced by the diagram automorphism. Take the
representative with values in $\mu_3$. A nonzero class
stays nonzero on restriction to the kernel of the
pinned action, which has index two, prime to three. The
five fundamental weights evaluate on a generator of the
center by the powers $1,2,3,4,5$, so on $\mu_3$ the
active nodes form the two chains $(1,2)$ and $(4,5)$,
interchanged by the reversal. Each chain carries two
mutually inverse characters and has no diagram action
over its inducing field. The pinned reversal fixes the
highest root vector, by the orthogonal-orbit
calculation of \S\ref{iis:weilcoordinate}.

In both cases the section of \S\ref{iis:moving}
therefore exists. The local systems in
\eqref{iis:linearized} are the split rank-one factors
or the exchanged split rank-two factors of that proof.
For the minuscule functional in the proof of
Proposition~\ref{iis:movegerm} use the first
fundamental weight. All other ingredients of that proof
concern the common ordered torus and its active
$\mathrm{SL}_2$ and $\mathrm{SL}_3$ factors. In
particular no calculation for a cyclic spin character
of order four is needed.

It remains to check the principal calculations on the
proper lists. On the affine diagram of $D_n$ the two
short forks are joined by a chain. A central involution
acts freely on the four special vertices and preserves
the chain, so it either swaps the tips within each fork
or exchanges the two forks and reverses the chain; at
$n=4$ it is a double transposition of the four tips.
Removing one positive orbit of vertices leaves a forest
of chains and single forks, since removing two tips
leaves at most one fork and cutting the connecting
chain separates the forks. The action on a remaining
component has order at most two and, after relabeling
in $D_4$, fixes a vector node. On the extended cycle of
$A_5$ index the vertices modulo six. Translation by two
and the reversal $i\mapsto-i$ have the two parity
classes as orbits, so either deletion leaves three
isolated nodes. The principal calculations on the placed
lists therefore follow from \S\ref{iis:properlists}. The
two sides of the frequency calculation are now the two
limits of \eqref{iis:twogerms} with the weights of
\eqref{iis:moveweight}, exactly as in
Proposition~\ref{iis:freq}. Taking real parts and using
the individual totals proves the lemma.
\end{proof}

\begin{lemma}\label{iis:leviunit}
Let $X=1$ or let $X$ be one of the cyclic groups of
Lemma~\ref{iis:pass}. On the pure enlargement of the
corresponding graph, the $\Xi$-invariant parameter with
trivial Arthur homomorphism on the quasi-split inducing
Levi subgroup has generic multiplicity one, with the
original central projection.
\end{lemma}
\begin{proof}
Apply the graph formula to this Levi subgroup itself.
We first show that its reduced group is $K_X$. An
element of the centralizer in the Levi subgroup
centralizes the torus of the ordered family. Conversely an element of
the shifted centralizer that preserves the chamber and
acts trivially on that torus comes from the Levi
subgroup, with ambiguity the torus of the connected
shifted centralizer. As in Lemma~\ref{iib:properK}, the
projection to the adjoint factors has kernel exactly the
fixed center of the Levi subgroup. The lifting condition
on components is \eqref{iib:reduced}, and it is
unchanged on the pure enlargement by
Proposition~\ref{iid:enlarge}. Hence the image of the
reduced group in the product of the discrepancy groups
has kernel $K$, and this image is $K_X/K$.

Next we compute the character by which $K_X/K$ acts. On
the induced central group used to form this Levi graph,
the generic measurement is one line before the graph
projection, since its dimension is the product of the
$N_j$ by Lemma~\ref{iis:graphmean}. Its
multiplier character is the product of the characters
that give the positions of the individual lines. To see
this, use the graph of the simply connected group in the
same lemma: the eigenspace at a given character is
obtained by translating the invariant measurement to the
corresponding spherical position. This determines the
character, including its phase, up to simultaneous
inversion, which does not affect triviality. On the
required graph it therefore suffices to check that these
characters are trivial on the projections of $K_X/K$.

We go through the types. For $F_4$ and $E_8$ the quotient
$K_X/K$ is trivial. On the trialitarian groups the
projections are split of type $A_1$ over the inducing
fields. On any split factor of type $A$ the unit
position follows from Theorem~\ref{iib:split} at length
one, or from the length-one case of
Theorem~\ref{iit:linearall} on the split group. On
either form of $E_6$ the quotient has exponent dividing
three. All factors of type $D$ have $2$-primary
discrepancy groups, as does the factor of type $A_3$
with reversal, so they impose no condition. The only
remaining projection, of type $A_5$ with reversal, is
covered by Lemma~\ref{iis:subfrequencies}.

On $E_7$ the quotient has exponent dividing two, so a
factor of type $E_6$, whose discrepancy group is
$3$-primary, imposes no condition. For a projection of
split type $D_n$ we need the slightly stronger assertion
that a representative of the discrepancy takes values in
one subgroup of order two. Take a representative in
$Z_{\widehat L}(\tau)$ and lift it to $\widetilde L$ as
in Lemma~\ref{iib:properK}. Its commutators with the
arithmetic Langlands parameter take values in the
center of the ambient simply connected group, which has
order two. On the split Levi subgroup a central factor
in the decomposition as the product of the derived group
and the center is fixed, and removing it does not change
these commutators. Hence the commutators lie in the
product of the simply connected derived groups, and on
each projection they take values in the image of the
\emph{single} intersection of the ambient center with
this product. This is the required assertion, and
Lemma~\ref{iis:subfrequencies} applies. The diagram of
$E_7$ shows that this list of factors is complete. The
argument proves the lemma on the whole induced graph,
without separate invariant projections on its factors.
\end{proof}
\space

\subsection{Detected representations and corrected degrees}\label{iib:gradedassembly}

At nonzero grading the automorphic multiplicity on a row is the
pairing of the row with the Euler characteristic of a graded reference
coefficient $W^\bullet$. To exclude cancellation in this Euler
characteristic we prove two facts: the coefficient is finite and lies
in nonnegative corrected degrees (Lemma~\ref{iis:bounded}), and every
irreducible representation detected by the rows occurs in a single
corrected degree (Lemma~\ref{iib:extreme}). The reference itself is
computed geometrically in \S\ref{iib:grdslice}.

We return to the pure family. The finite group acting on a
measurement is $S_X$, and $p:S_X\to\Gamma_X$ denotes the projection to
the components. On a row of the local matrix with space $E_a$ put
\[
             B_a=(\lambda_\psi^{-1}\otimes E_a)_{\ker p},
\]
a representation of $\Gamma_X$. Write $[V,V']_G=\dim\Hom_G(V,V')$ for
the multiplicity pairing of representations of a finite group $G$.
The required arithmetic multiplicity is then $[B_a,\one]_{\Gamma_X}$.
We shall compare an Euler characteristic of representations of the
subgroup $K=K_1$ of \S\ref{iib:gradedproper} with a multiplicity for
$\Gamma_X$. Above a constituent $\nu$ of $B_a$
the irreducible representations of $\Gamma_X$ to be tested are the
constituents of
\begin{equation}\label{iib:indtest}
  {\rm Ind}_K^{\Gamma_X}\Res_K^{\Gamma_X}\nu
          =\nu\otimes k[\Gamma_X/K].
\end{equation}
Indeed $K$ is normal in $\Gamma_X$ by Lemma~\ref{iib:properK}, so by
Frobenius reciprocity these are exactly the irreducible representations
of $\Gamma_X$ that share an irreducible constituent with $\nu$ on
restriction to $K$. To exclude cancellation we also need to know in
which degrees these representations can occur.

\begin{lemma}[Finiteness and nonnegative degrees]\label{iis:bounded}
Fix an end and a compact level, and put $Z_g=Z(H)^\Delta$ as in
\S\ref{iim:frame}. The $Z_g$-invariants $\mathscr P(P)^{Z_g}$ of the
coefficient of \S\ref{iim:frame} are finite-dimensional in total, and
they vanish in negative corrected degrees. The same holds for their
completed test summands.
\end{lemma}
\begin{proof}
The vanishing in negative degrees follows from the Koszul
transformation of Lemma~\ref{iia:koszul} with a parity shift. For
finiteness we bound the nonzero degrees by a cube of fiber morphisms at
fresh places, and then show that a fixed power of the discriminant
moves every class into the image of a single finite module. The
essential point is that this power, a uniform bound on the poles, does
not depend on the number of places used.

\emph{Reduction to finitely many coefficients.} Put $A'=H_{\rm ad}$.
The finite group acting on $\mathscr P(P)^{Z_g}$ is
$S_X=D_\psi/Z_g$, the group $S_\psi$ of \S\ref{iim:frame} for the
measured parameter. It embeds in $A'$, because the intersection
$D_\psi\cap Z(H)$ of the full stabilizer with the center is the full
fixed center $Z_g$. Every irreducible representation of $S_X$ occurs
in the restriction of a finite-dimensional representation of $A'$, by
extending its matrix coefficients and taking translation spans. It
therefore suffices to bound the invariant calculation with one of
finitely many fixed representations of $A'$ retained at a split
anchor $0$. Indeed, for each such representation $V$ of $A'$,
\[
  (V\otimes\mathscr P(P))^{D_\psi}
     =(V\otimes\mathscr P(P)^{Z_g})^{S_X},
\]
since $Z_g$ acts trivially on $V$. In the regular presentation of
\S\ref{iim:degrees} the left side is computed by tensoring by $V$
before taking diagonal invariants and then descending the two frames.
Before the frames are fixed we may take $Z(H)$-invariants on the
regular sum, since $Z(H)$ acts trivially on $V$; this is the sector of
Lemma~\ref{iia:represent}. After localization, evaluation of an
equivariant section at the chosen point gives the left side, by the
two frame descents of \S\ref{iim:degrees}, in the same corrected
degree. Here the matrices on all components are used.

\emph{Negative degrees.} For arbitrary anchor weights keep the notation
$Y_i,B_i,F_i,Q_i\to B_i,\mathcal F_I$ of the proof of
Lemma~\ref{iim:vanishing}: $F_i$ is the sum of the bad flag objects and
$Q_i$ the fiber of the unit $B_i\to F_i$. Use the sector of even weight
at the places other than the anchor. Separate the two parities of the
anchor weights, and let $\epsilon\in\{0,1\}$ represent the parity in
question. In the transformation of Lemma~\ref{iia:koszul} shift an input
of total weight $w$ by $[-(w-\epsilon)]$. All weight differences in this
block are even, the coordinates of weights $0$ and $-2$ preserve it, and
the same exterior differential and cutoff apply. The free test objects
are generated by the augmentation with the twists in this parity. Thus
the argument of Lemma~\ref{iia:represent} applies, with lower bound
$-\epsilon$ by \eqref{iia:lowerfunctor}; the extra exterior terms in the
self-intersection have the same strictly improving shifts. This gives
the common lower bound $a_0=-1$ on transformed degrees. Restoring
$\epsilon$ gives exactly the corrected degree: a class of transformed
degree $b$ has corrected degree $b+\epsilon$, which is $j+w$ for an
input of weight $w$ paired in original degree $j$. Thus the bound
$b\ge-\epsilon$ becomes $j+w\ge0$. The discriminant has even
weight and corrected degree zero. Localization and equivariant descent
on the orbit preserve the bound, which proves the vanishing in negative
degrees.

\emph{An upper bound on the flag cube.} Fix one homogeneous anchor
input, a free test object $U$ on the transformed side in degree zero.
For a list $I$ of places containing the anchor put $I'=I-\{0\}$. We
claim a bound $u(U)$, independent of $I$ and of $J\subset I'$, such that
\[
 H^i R\Hom\left(U\boxtimes\!\!\boxtimes_{j\in J}F_j
                 \boxtimes\!\!\boxtimes_{i\in I'-J}B_i,
                 \mathcal F_I\right)=0\qquad (i>u(U))
\]
in equivariant derived Hom. Indeed the factors at the fresh places are,
on the original side, spherical or Iwahori summands without shift. By
adjunction in \eqref{iia:function} the anchor is a summand for one fixed
bounded modification. Stratify by its finitely many positions. The local
model bounds the dimensions of all cuts by a constant depending only on
these positions, since the smooth jet dimensions cancel. The additional
exterior levels are finite \'etale, the finite stabilizers are
cohomologically trivial with these coefficients, and the quotient by the
central lattice is a free quotient by a lattice of degrees followed by
a finite average. Hence twice the dimension bound plus the largest
upper coefficient degree bounds the compact cohomology. Taking the
union, the completed summands and the fixed regrading proves the bound
for $U$, before any twist by the discriminant.

\emph{Extension of a class across the flag cube.} Let
$d:\mathcal L\to B_0$ be the discriminant with its character line. By
affine localization and exactness of invariants, a class of transformed
degree $b$ on the open set has a numerator on $U\mathcal L^r$ for some
$r$. Insert units at fresh places as in \eqref{iim:unit}; this is split
on cohomology also with the given representation retained, by
projection to the trivial summands of the new regular representations.
On some such list the class extends to
\[
             H^b R\Hom\left(U\boxtimes
                   \boxtimes_{i\in I'} Q_i,\mathcal F_I\right).
\]
To see this, lift the inserted numerator to the truncation through
degree $b$, using the free test object. The obstruction to division
comes from the cone of $d^r$ tensored with $U$. In the top remaining
cohomology sheaf it dies after precomposition with one block of places,
by \eqref{iim:block} and affine adjunction. Lift to a lower truncation
and repeat. The earlier blocks only tensor the zero maps, so at most
$b-a_0+1$ blocks are needed. On the common open set all these fiber
morphisms are isomorphisms on the calculation, which gives the required
extension there. Filter this cube of Hom complexes by the number $l$ of
flag factors. The morphisms lower $l$, and the graded pieces are the Hom
terms above shifted by $[l]$. Hence the class lifts through the subcube
$l\le u(U)-b$. In particular $b\le u(U)$ for a nonzero class.

\emph{A uniform bound on the poles.} We bound the poles of this
extension independently of $r$ and of the number of blocks. On the
common affine scheme of \S\ref{iim:degrees}, in scalar frames,
\[
                  d^h\in (d_i),\qquad d_i=\Delta_m(y_i)
                       \quad (i\in I'),
\]
with a single integer $h$. To prove this it suffices to take the two
places $0,i$, with the universal invertible covariants $U_j(z_j)$ of
that section. Over a field both open conditions say that the common $e$
lies in its open orbit, by \eqref{iia:disc} and
Lemma~\ref{iia:positive}. This holds for the universal covariants,
since they and their inverses preserve the dense orbit on the kernel of
a semisimple $z_j$, and contraction of the nilpotent part gives the
general case. The Nullstellensatz gives the inclusion. Up to isomorphism
there are finitely many such polynomial schemes: after diagonalizing the
Frobenius together with the grading, the centralizer and the relevant
eigenspace are given by subsets of the roots, and the grading by a Weyl
translate. Choose polynomial generators for each resulting covariant
module once, with all scalar coefficients variable. We may then take
the maximal exponent and pull back to any list.

On $F_i$ the map $d_i$ is zero, since it vanishes on the nilradical
bundle of each bad flag before the equations are imposed and the proper
image is taken; it is a zero morphism also under derived pullback. For
a vertex $Z$ of the cube with at least one flag factor, the map
\[
     \operatorname{Ext}^j(Z,H^a\mathcal F_I)\longrightarrow
     \operatorname{Ext}^j(Z\mathcal L^h,H^a\mathcal F_I)
\]
induced by $d^h$ is therefore zero for all $j,a$ and after any prior
twist by a line. Indeed each sheaf $H^a\mathcal F_I$ is a retract of a
pushforward from the common scheme, by the regular calculation of
\S\ref{iim:degrees}, which is unchanged in the fixed parity. Use derived
adjunction there and the divisibility just proved, and take exact
invariants.

Let $c$ bound the dimensions of the flag varieties. Since the equations
have resolutions in nonpositive degrees, a vertex with $l$ flag factors
lies in degrees $\le lc$. Its Hom in degree $b+l$ is therefore covered
by the Hom into the truncation through degree $b+l+lc$. Killing one
cohomology sheaf at a time as above, $d^{h t_l}$ kills this layer in
degree $b$ for $l>0$, where $t_l=\max(0,b+l+lc-a_0+1)$. Descend through
the original subcube, starting with the largest $l$. The fixed exponent
\[
                    R_b=h\sum_{l=1}^{u(U)-b}t_l
\]
takes the class into the image of the spherical vertex with input
$U\mathcal L^{R_b}$. After $d$ is inverted the flag terms vanish by the
same calculation, so projection back by the splitting on cohomology
gives the original class times $d^{R_b}$ at the anchor alone.

\emph{Conclusion.} For the input $U$ the transformed degrees to be
considered are $-\epsilon\le b\le u(U)$, with corrected degree
$b+\epsilon$: the lower bound is that of the negative degrees, and the
upper bound is the bound $b\le u(U)$ from the flag cube. The two
preceding steps apply to each of them, with $a_0=-1$. In particular,
if $\epsilon=1$, a class of transformed degree $b=-1$, which has
corrected degree zero, needs a single block, since $b-a_0+1=1$; it
lifts through the subcube $l\le u(U)+1$, and $t_l=l+lc+1$ for $l>0$.
For each of these finitely many $b$ the exponent $R_b$ is therefore
fixed, an empty sum being zero. Multiplication by $d^{R_b}$ is
invertible on the open set and preserves corrected degree. The
calculation in degree $b$ on the open set is thus an image of the
calculation on the single fixed input $U\mathcal L^{R_b}$ at the
anchor, followed by division by $d^{R_b}$ on the open set. By
adjunction in \eqref{iia:function} and
Lemma~\ref{iia:heightfinite}(i), the latter is a finite module in the
indicated degree over the completed controlling algebra. On the
selected coefficient this algebra acts through its residue character,
by Proposition~\ref{iim:strict}, so the image is finite-dimensional
over $k$. Taking the finitely many homogeneous anchor inputs of the
first reduction proves finiteness in total, also on all the summands.
\end{proof}

\begin{lemma}[The extreme degree]\label{iib:extreme}
Apply Theorem~\ref{iim:comparison} to one finite family of pure ends,
including a reference end with trivial $E_*=k$. Write
$T_a=\mathscr P(P_a)^{Z_g}$ for the framed coefficient at the end $a$,
as in Lemma~\ref{iis:bounded} and Step~5 of the proof of
Theorem~\ref{iim:comparison}, and $W^\bullet=T_*$ before invariants
are taken. Then the automorphic multiplicities are
\begin{equation}\label{iib:absolute}
      m_a=\left|[E_a,\chi_{S_X}(W^\bullet)]_{S_X}\right|,
\end{equation}
where $\chi_{S_X}$ is the Euler characteristic as a virtual
representation of $S_X$. All nonzero pairings have the same sign. More
precisely, all irreducible representations of $S_X$ in $W^\bullet$
that occur in some $E_a$ lie in one common corrected degree.
\end{lemma}
\begin{proof}
The idea is that the matrix algebra of the family is graded by the
corrected degree, so that the coefficient is $\Hom_k(E,W)$ as a graded
module; the lower bound of Lemma~\ref{iis:bounded} and the vanishing of
invariants outside degree zero then force a single degree.

\emph{The grading of the matrix image.} Put $E=\bigoplus_a E_a$ and
$T'=\bigoplus_a T_a$. We may assume $T'\ne0$. Then the full matrix
algebra of $E$ acts faithfully on $T'$ on the right, since it is simple,
and its image is graded by the change in corrected degree. Indeed, in
\eqref{iim:map} take a homogeneous mapping class and decompose the coefficient of the new
retained dual leg into weights for the transported $m$ on the frame.
Inserting a coefficient of a single weight changes the corrected degree
by that weight plus the mapping degree, since degrees add before
contraction. These operations are defined before the point relations
are imposed. They commute with the earlier matrices and with the even
raising operations, the denominators have corrected degree zero, and
their images span the image of the matrix algebra by the surjection at
the point in Theorem~\ref{iim:comparison}. Thus this image carries an
$S_X$-stable grading, even if its presentation was ungraded.

\emph{The graded identification.} The projectors $e_a$ of the ends have
degree zero. Give $E_a=e_a\End(E)e_*$ the induced grading, with $E_*=k$
in degree zero. Multiplication pairs opposite rectangles perfectly into
$ke_*$, which identifies them as graded duals. Composition through $*$
and the right action now give
\[
                  T'=\Hom_k(E,W)
\]
as graded $S_X$-modules.

\emph{One degree.} Let $b$ be the largest degree in which $E$ is
nonzero. The whole space $\Hom_k(E^b,W)$ occurs in $T'$ before
invariants, so $W$ vanishes in degrees below $b$, by
Lemma~\ref{iis:bounded}. If an irreducible representation occurring in
$E^c$ occurs in $W^j$, then $j=c$ by Lemma~\ref{iim:vanishing}; since
$j\ge b\ge c$, it follows that $j=c=b$. By the same lemma the dimension
of invariants at $a$ is $m_a$. This proves \eqref{iib:absolute}, with
Euler sign $(-1)^b$.
\end{proof}
\space

\subsection{The geometric reference}\label{iib:grdslice}

This subsection computes the reference coefficient $W^\bullet$ of
Lemma~\ref{iib:extreme} at nonzero grading. The result,
Proposition~\ref{iis:orientation}, expresses $W^\bullet$ in each
corrected degree as the weight-zero part of the derived fiber at the
zero value of the arrow (defined below) of a geometric Koszul
complex, twisted by the character $\lambda_\psi$.

Keep the whole central prescription of the pure enlargement. Let $C$ be
the centralizer of the shifted parameter $\sigma_\psi$ with the
prescribed center removed, and put $C_0=C^\circ$. On passing to
components keep the image $\Gamma_X$ of $S_X$, as in
Lemma~\ref{iib:properK}. In the frame of Step~1 of the proof below, the
return of \S\ref{iis:tests}, the image of the fixed element $t$ of
degree one, is first adjusted by an element of the geometric Tannaka
group so that it preserves a chosen Levi subgroup. The adjusted return
is $z\sigma_\psi(t)$, with $z$ in the centralizer of $\sigma_\psi$, the
fixed center being retained at first. The original return is obtained
from it by multiplication on the left by the inverse of the image of
the adjusting element, and this factor is trivial on the degree
family, where the geometric deformation vanishes. At each finite
scalar precision $z$ is unipotent, and its logarithm is taken in the
completion at the unit invariant class, as justified in Step~1. After
the fixed central directions are removed in Step~2, this logarithm is
an element of $\mathfrak c=\Lie C$, called the \emph{arrow}.
Put
\[
  B_0=k[\mathfrak c]^{C_0},\qquad
  B=\widehat{(B_0)}_0,\qquad A=k[\mathfrak c]\otimes_{B_0} B ,
\]
where $B$ is the completion of $B_0$ at the origin. Thus $A$ is the
ring of the arrow, completed along its invariants, and its
specialization $k_0$ sets \emph{all} the entries of the arrow equal to
zero. We write $w$ for the weight under the cocharacter $m$, which is
central in $C$ by purity.

Choose an additional good split place $o$ and put $P^+=P\cup\{o\}$. At
every place $v$ of $P^+$ take the generic projective $X_v$ of
\S\ref{pi:chamber-tests}. In this subsection and in
\S\S\ref{iis:componentproof}--\ref{iis:reflectionsection} the
\emph{free test object} is the product of these generic projectives; it
is free in the negative incidence model, by
Theorem~\ref{pi:compact}(i). At $o$ it takes the place of the
hyperspecial compact induction of \S\ref{iis:tests}, which is used at
the reference end. Let $W_f$ be the arithmetic coefficient of the
excursion operators on the free test object, and let $X_{\rm geom}$ be
the list of geometric deformation coordinates in its affine
presentation. Put
\[
             L=k\otimes^{\mathbf L}_{k[X_{\rm geom}]}W_f.
\]
These objects are constructed in Step~1 of the proof below; in
particular $L$ involves no local orbit conditions. The reference end
$*$ uses at the places of $P$ the projectives $P_N$ identified at the
beginning of the proof, with the trivial enhancement at the indicated
orbit, and at $o$ the hyperspecial compact induction
$c\text{-}{\rm Ind}_{K_o}^{G(F_o)}\one$. The negative model of the
latter is the completed spherical ring $\mathcal S_o$, and the map to
it from the model of $X_o$ is the augmentation
\[
   \mathcal B_{V_{\theta_o}}\longrightarrow\mathcal S_o,\qquad
                          n,\zeta\longmapsto0,
\]
of \eqref{iia:negative} and Lemma~\ref{iia:koszul}. The measurement is
contravariant in these sources, as proved in Step~2.

\begin{proposition}[Orientation of the reference]\label{iis:orientation}
Let $m\ne0$. In every corrected degree $\delta$ the framed coefficient
$W^\bullet$ of Lemma~\ref{iib:extreme} satisfies, as a representation
of $S_X$,
\begin{equation}\label{iis:Dstar}
   W^\delta \simeq \lambda_\psi|_{S_X}\otimes
                  \Res^C_{S_X}D_*^\delta,\qquad
   D_*^j=H^j(k_0\otimes_A^{\mathbf L}L)_{w=0},
\end{equation}
where $\Res^C_{S_X}$ restricts the graded $C$-module $D_*^\bullet$ to
$S_X$ degree by degree.
\end{proposition}

\begin{proof}
The proof constructs enough operations on the free coefficient to
determine the cut by the smooth coordinates, and then removes the cut.
A preliminary part identifies the projective through which the
reference is measured at a place of $P$. Step~1 constructs the free
arithmetic coefficient $W_f$ with all its restriction maps, by
comparing the geometric and the local actions on finite diagrams before
compact image is taken, and ends with a lower bound in cohomological
degrees that is uniform in the coefficients. Step~2 removes the fixed
connected center, restricts to the open orbit and compares with the
original tests at the places of $P$. Step~3 constructs a compact
insertion, which gives a derivative in the direction $dm$, and a
two-position comparison, which supplies the contractions in the middle
cohomology. Steps~4--7 use these operations to determine the cut: the
weights on the geometric cut (Step~4), the middle exterior action
(Step~5), the smooth residue (Step~6) and the exterior reduction during
specialization (Step~7). Steps~8--10 remove the cut by finite powers of
the smooth coordinates and Lemma~\ref{iis:bounded}: the twisting pairing
has full rank unless the cohomology of the opened model
\eqref{iis:opened} vanishes (Step~9), and the
simultaneous kernel of the Koszul derivatives is computed (Step~10).
Step~11 identifies the resulting determinant with $\lambda_\psi|_{S_X}$.
No formula for a mixed cup product at a ramified place is needed.

\emph{The projective at a place of $P$.} In this preliminary local
calculation we use the notation of \S\ref{pi:chamber-tests}:
$K=Z_{\widehat G}(\theta)$ is the full, possibly disconnected,
centralizer of the semisimple parameter $\theta$, $\mathfrak k$ its Lie
algebra, $V$ the space of logarithms, $X$ the generic projective and
$p$ a chamber. The global notation returns after this calculation. Let
$N\in V$ be the Deligne nilpotent and $t$ the grading cocharacter of
its $\mathfrak{sl}_2$-triple, normalized so that $N$ has degree $-2$,
and normalize the central norm direction $h$ to have weight $-2$ on
$V$. Only the semisimple parameter is used here; a further commuting
nilpotent logarithm of Frobenius, if there is one, is kept in the
incidence. The grading $t$ commutes with the semisimple parameter, and
we choose the torus to contain it. Let $Q_t\subset K$ be the subgroup
of elements $g$ for which the limit of $g$ in the direction $-t$
exists, and put
\[
  \mathfrak q_t=\mathfrak k_{t\le0}=\Lie Q_t,\qquad V'=V_{t\le-2},
\]
with $t=0$ if $N=0$. For small $\varepsilon>0$ refine the cocharacter
$t-(1-\varepsilon)h$ to a chamber $p$. On $V$ the chamber condition is
the sign of $t+2-2\varepsilon$ on integral weights, and on $\mathfrak k$
only the zero walls of $t$ need to be refined. Hence $V_p=V'$ and
$B_p\subset Q_t$, including the torus centralizer in $B_p$.

Over the algebra \eqref{pi:incidence-tests-1}, with the same flat
extension, consider the complex
\[
 R\Gamma\left(K/Q_t,\ K\times^{Q_t}
       \big(k[\mathfrak q_t,V']\otimes\Lambda((V')^\vee[1]),
                                       \ d\epsilon'=[z,n]\big)\right),
\]
where $z$ and $n$ are the coordinates on $\mathfrak q_t$ and on $V'$.
The map $K\times^{Q_t}V'\to V$ is proper, with image $\overline{KN}$,
and it is an isomorphism over $KN$. Indeed $[\mathfrak q_t,N]=V'$, by
lowering in the Deligne strings, and $K_N\subset Q_t$, since $K_N$
preserves the weight filtration of $N$. Thus $Q_tN$ is open and dense
in $V'$ and $K\times^{Q_t}Q_tN=KN$, while the complement has smaller
dimension and invariant image, so that its image cannot meet $KN$. The
vanishing of the infinitesimal action of $z$ on the resolving space is
imposed in two stages: the flag equations impose $z\in\mathfrak q_t$,
by a surjective linear map onto the tangent space of the flag variety,
and the remaining equations are the displayed ones. Over the orbit the
infinitesimal action surjects onto the tangent space, so that there the
complex is the structure sheaf of $\{(n,z):n\in KN,\ z\in\mathfrak
k_n\}$, with no unused normal equations.

This complex is a retract, in degree zero, of $\mathcal W(Y_p(1))$ in
\eqref{pi:chamber-comparison-1}. Indeed, over the coarse flag variety,
imposing the finer flag of $p$ on $z$ is the Grothendieck simultaneous
resolution for the Levi part of $\mathfrak q_t$, with the nilpotent
radical carried along; the possibly disconnected union of full flags is
retained. This resolution is a proper map to $\mathfrak q_t$ between
smooth spaces of the same dimension, and it is generically finite
\'etale. Its unit therefore splits: apply the top differential into the
relative dualizing bundle, then the proper trace, and divide by the
generic degree. The composite is the identity on the regular semisimple
open set, hence everywhere, and the splitting is equivariant also for
permutations of the components. The projection formula, applied to the
finite complex of the equations on $V'$, gives the retraction.

The retract comes from a projective representation. The inducing object
of $Y_p(1)$ has Kottwitz degree zero and Newton point zero, so by
\eqref{pi:filtered-induction-4} its induction is the extension, from
the open stratum of the trivial basic class, of normalized parabolic
induction. It is projective there, by the exactness of the opposite
Jacquet adjunction and the finiteness of the map on centers. By
Theorem~\ref{pi:compact}, the idempotent of the retract and the unit
from the generic projective $X$ lift to a completed projective
representation $P_N$ and a map $X\to P_N$.

We next determine the summands of $P_N$ that contribute at $N$. On the
orbit, the symbol of the coarse complex is the wedge complex of the
restriction of a covector to the tangent space of $KN$; in a tangent
basis its entries are independent linear coordinates cutting out the
conormal bundle. The top term $\det T^*(KN)$, in degree $\dim KN$, has
exactly the determinant and the parity of the matched reference.
Removing the common determinant as in \S\ref{pi:joint-matrices-s3}
leaves a trivial line, still in parity $\dim KN$, and the passage to the
positive coordinate there retains the stabilizer, also in the presence
of a further nilpotent logarithm. In the decomposition of $P_N$ into
completed projective covers only covers with orbit in $\overline{KN}$
occur: the negative model is supported on this closure, and by the
recognition of \S\ref{pi:endpoint-recognition} a cover has nonzero
symbol over its own orbit. Of these covers only those with orbit $KN$
contribute at $N$, and Theorem~\ref{pi:joint-result}(ii) identifies the
unique surviving summand, which occurs once, as the one with trivial
enhancement. We include this decomposition in the common comparison of
Lemma~\ref{iib:extreme}. Its projectors have degree zero, and all other
summands have zero idempotent at the point. This identifies the
reference measurement, with no shift of the projective.

We also need a property of the unit after translation of the return,
which rests on the following local calculation. In $V/[\mathfrak k,N]$
the surviving term of a Deligne string has highest Deligne weight
$c\ge0$ and total weight $-2$, hence Arthur weight $-2-c$.
Consequently the normal action of the further logarithm plus a nonzero
degree multiple of a general point of the line spanned by $dm$ is
invertible. In local normal coordinates the normal equations lie in the
normal ideal, and their coefficient matrix modulo that ideal is this
normal action. Where its determinant is a unit, the normal equations
therefore eliminate the normal parameters together with their Koszul
partners, and the remaining equations are the tangent equations above.
This proves the localized comparison for the source and for its cone.
The comparison persists through the localization of finite test
objects, since the resolutions of the source are bounded above and the
uniform lower bound for the target, proved at the end of Step~1, leaves
finitely many terms in each degree. The closed reference itself, before
localization, is still measured by $P_N$.
\space

\emph{Step 1. The free coefficient and the restriction maps.}
Let $Y$ be the complement of the places of $P^+=P\cup\{o\}$. Fix a
further sufficiently good split place $y_0\in Y$, used for scalar
tests. Throughout we keep the sum over the rational
forms and the quotient by the central lattice, use deep levels, and use
the same projectors at both ends of a comparison. The comparisons are
first constructed on finite lists of words, before rational summands
are taken. These details are needed because an equality after taking
traces of the rotations would not determine the restriction maps.

Step~1 has four parts. First we construct integral perverse flat
objects for words of modifications, with their rotations and the
polynomial action at $y_0$, and compare the global and the local sides
on products of position covers. Second we pass to rational
coefficients, add the Weil actions on the legs with their relations,
and restore $y_0$. Third, the affine calculation identifies the
resulting systems, the families of functors compatible with fusion
defined there, with modules over the derived ring \eqref{iis:affine};
this gives the completed free coefficient $W_f$. Fourth we prove the
lower bound \eqref{iis:ordinarybound} in cohomological degrees.

\emph{Flat words.}
Use the charts of \S\ref{iia:finitecharts}. On the split algebraic
model start, for each dominant position, with the perverse intermediate
extension from its orbit of the constant lattice of rank one, shifted by
the dimension. It is perverse and flat over the discrete valuation ring
of coefficients: the perverse kernel of multiplication by a uniformizer
is supported on the boundary and is therefore zero. Thus every derived
reduction is perverse. The actions of the positive jets and of the
coordinates extend by the same construction, using the smooth shifts.

A \emph{word} is formed by successive modifications, twisted exterior
products in the successive frames and proper composition within each
prescribed block. Words are perverse flat objects, the intermediate
extensions across further collisions, with the shift of the base
understood. To see this, work first over the fraction field and over
the residue field. Suppose the smooth base has dimension $r$, the
position stratum has codimension $c$ in it, and the sums of the orbit
dimensions on input and output are $l$ and $l'$. The fibers of the
composition over these strata have dimension at most $(l-l')/2$, by
\cite[Proposition 4.1]{iisALRR}, added over the intermediate orbits and
the distinct graphs. The upper stalk degree on the input is at most
$-r-l$, hence on the output at most $-r-l'$, by stratification and
compact image. The bound is strict for $c>0$, since the dimension there
is $r-c+l'$. The same proof applies to the field duals of the steps,
including the duals \emph{after} reduction, and proper duality gives
the lower estimates. Finiteness of stalks and costalks and the
reduction triangle give the bounds over the valuation ring, and the
bound on the reduction gives flatness. Consequently the permutation and
fusion maps extend uniquely over each new base of positions. For steps
that already coincide, separate them first, extend, and use proper base
change to the diagonal with relative shifts. All relations follow on
common refinements.

At a lifted single graph $z=\alpha$, the powers of $z-\alpha$ up to the
given jet order give the constant split presentation, including its
interpolation to $\alpha=0$. On a standard section the restrictions are
constant and perfect at each finite reduction, by bounded
constructibility over the valuation ring. We use
\cite[VI.6.5--7 and VI.11]{iiaFS} for the comparison of bounded
universally locally acyclic objects and for the normalization of the
fiber, as in \S\ref{iia:finitecharts}. In the graph coordinate the
bounded attractors and their fixed components are the same, and the
class of rank one on the adjoint projective line is preserved by
pullback and trace. This identifies the weight functors and the
pinning. Composition at a graph uses the same intermediate lattices. On
two distinct graphs the interchange is that of exterior products, so
the extension just proved also gives the normalized tensor symmetry.

We use the same generators as in \cite[Theorem 5.7]{iiaMS}. The local
flat fibers at the successive reductions are free of the same rank, by
the integral fiber functor, and their limit is a free lattice in the
split rational highest weight module. This lattice is algebraic. In each
root group the coefficient of degree $a$ on the weight $\nu$ lands in
the weight $\nu+a\alpha$, by the torus coaction, which bounds $a$
uniformly. The resulting polynomial matrices and the torus give an
integral coaction on the big cell and on its translates by integral
Weyl representatives. These agree on overlaps by flatness, and the
cells cover by the Bruhat decomposition. Start with a rational split
model with a Chevalley lattice and replace its lattice at $\ell$ by
this one, geometrically, before the common extension of coefficients.
This gives a lattice over $\mathbb Z[1/p]$, by prescribing a subgroup
between two opposite powers of $\ell$ times the original lattice in
their finite quotient, and integrality of the coaction can be checked
at these localizations. Take the sum of the pinning translates and the
regular coefficient on the components of $H\rtimes\Delta$. For a finite
diagram clear the denominators both in constructible Hom and on these
lattices. The equalities of the integral maps follow from the rational
ones, by flatness of the fiber functor and the absence of torsion in
Hom into perverse flat targets. Summands are taken only after
rationalization.

We fix the Tate twist on each component. With $2\rho^\vee$ the sum of
the positive coroots of the dual group, put
$n(\nu)=\langle\nu,2\rho^\vee\rangle$. Its parity $b$ is constant on a
coset of the root lattice. Use there the Tate exponent $(n(\nu)-b)/2$,
which increases by one along a simple root, so that the root maps have
the cyclotomic pinning. On words add the offsets $b$ as integers,
negating them for duals. Offsets on a common weight differ by an even
integer, and an intertwiner uses the corresponding integral Tate line.
After realization restore the offset by the chosen half Tate line to
that power. This gives the normalized exponent $n(\nu)/2$, compatibly
with composition and fusion. The orbit dimension on the highest weight
is $n(\nu)$, so the adjustment of the symmetry has the same parity in
both conventions. The remaining Frobenius scalar is fixed on the highest
line by the normalized class of the open orbit.

\emph{Rotations and external products.}
On each coincident block choose one lift on the finite pinning torsor,
and write the other lifts by right translations. Further fusion
composes them, and relative Frobenius commutes with them. Use the
ordered chain of modifications for each translated face and compare
after proper convolution on its target. The identifications over the
disjoint locus extend by the intermediate extension just proved. After
the common perverse shift, negative Ext groups between these objects
vanish, so the identifications of the faces of the translated simplices
for independent rotations are coherent. One can now take compact image,
with the Frobenius of the ground field on the original positions.

For each fixed list of coefficients the cut complexes at deep level
have an amplitude bound common to the list. This follows from the local
model, from the finiteness of the stabilizers, whose orders are powers
of the characteristic, and from the bound on compact dimension; no
uniformity in the highest weight is needed. On the geometric product
the resulting ind-lisse cohomology lies in the external image. Indeed,
by \cite[Propositions 6.0.10--11 and 6.0.13, Theorem 6.0.12]{iiaXue}
the finite generic spans carry a continuous action of the product of
the geometric fundamental groups, and specialization identifies the
stalks. A constructible stage maps to the lisse sheaf of its generic
image, by adjunction from a dense open subset and normality, and by the
comparison of stalks the union of these images is the given object.
Irreducible representations of a product are external tensor products
after extension of coefficients, as one sees by taking isotypic
subspaces successively; extensions and the finite truncation triangles
lie in the same image, by the K\"unneth comparison on finite test
objects and its extension to Ind-objects. The same construction applies
after pullback along a fusion, by the preceding comparison of
coefficients.

\emph{The polynomial action at $y_0$.} Let $\mathfrak S_1$ be the
polynomial algebra acting at $y_0$ on $Y\smallsetminus\{y_0\}$ by
disjoint Hecke correspondences, centered at the prescribed values. The
\emph{scalar tests} are the finite Koszul complexes on powers of its
generators. If the order of a hyperspecial level is not a unit, we pass
there to a normal pro-$p$ refinement. At a finite cut the pushdown from
this torsor is the regular local system tensored with the coefficient,
and derived coinvariants and derived invariants both give the lower
level, identified with each other by the norm. Indeed, the assertion for
the regular module passes through compact image, either by resolving
the trivial module and using the common dimension bound, or by the two
resolutions by finite free modules and the finite strip of cohomological
degrees of the coefficient on the base. It then passes to the colimit
over the cuts. Before the compact functors are applied we work with
permutation objects. Their maps have no negative Ext groups, so after
nonpositive truncation the mapping spaces between them are discrete and
the category they span is equivalent to its homotopy category. In more
detail, for $j:*/K\to */G(F_{y_0})$ use
$j_!\one$ in the level construction of \cite[\S\S5.2--5.3, 5.8]{iiaLH}.
The projection formula applies the compact functor to this permutation
object on the global side, and the Cartesian change of the exterior
factor at $y_0$ does so on the local side. The action of the derived
endomorphisms therefore restricts coherently to this homotopy category,
by the truncation just described. A double coset acts by pullback and
finite summation on the common refinement by the intersection, with the
same maps on the two diagrams, also under change of coefficients. This
proves equality of the polynomial actions on the finite comparisons,
including their Koszul cones. No integral averaging at $K$ occurs.

\emph{The position covers.}
We compare at finite precision on the full product of geometric
position covers, using the localization of
\cite[Theorem 3.10, \S\S4.4--4.5, 5.9--5.11 and Appendix B]{iiaLH} with
independent positions, including several positions over one place of
$P^+$. At a place of degree $d$ fix one of the $d$ geometric discs over
it, write $Q=q^d$, and let $\Phi$ be the $d$-th power of the return,
which maps this disc to itself. For $\vartheta=-\log|z|$ in a local parameter,
pullback by $\Phi$ moves a graph from depth $\vartheta_i$ to $Q\vartheta_i$. Locally
translate the graphs individually so that
\[
                        s<\vartheta_i<Qs
\]
with a strict margin at both ends. To do this, use the depth of one
graph as scale, choose the ratio of $s$ to the scale rational, and avoid
the finitely many residues modulo one of the logarithms to base $Q$. On
perfections the resulting integer translations are invertible. The
inequalities with smaller rational margins hold on an open cover by
rational domains, using generalizations of rank one. Graphs in this band
are disjoint from every nonzero translate of the band.

For a local shtuka $\mathscr V\to\Phi^*\mathscr V$, continuation from small $\vartheta$ gives the
exterior Frobenius bundle $\mathscr V_+$, and continuation from large $\vartheta$ gives
the interior one $\mathscr V_-$, framed by the full level. To see the framing
analytically, trivialize near the origin in a faithful representation.
The formal level matrix satisfies an equation $\Phi^*b=A(z)b$, or the
corresponding inverse equation. On an affinoid the coefficients of $A$
and $A^{-1}$ in degree $n$ have norms bounded by $C^{n+1}$. Now
\[
                \|b_n\|^Q\le
                 \max_{0\le i\le n}\|A_i\|\|b_{n-i}\|.
\]
For $C'$ larger than $1$, $C$ and the norms of the constant matrix and
its inverse, induction gives $\|b_n\|\le (C')^{n+1}$: a larger value
would make the term with $i=0$ too small, and all other terms are
bounded by $(C')^{n+2}$. The inverse satisfies the same estimate. The
formal equations therefore give the framing on a smaller disc, and it
descends by uniqueness.

On the band $s\le \vartheta\le Qs$ the shtuka map gives a modification
$\mathscr V_-\dashrightarrow \mathscr V_+$, using the exterior continuation on the target
from $\vartheta/Q$. At the two boundaries it agrees on thickenings by Frobenius
continuation. Conversely glue $\mathscr V_+$ on $\vartheta\le s$ to $\mathscr V_-$ on $\vartheta\ge s$ by
this modification at $s$, fill in the origin by the framing, and use the
modification for the Frobenius comparison on the band. These
constructions are mutually inverse and preserve the two lattices at
each graph, with all intermediate lattices on an ordered chain.
Changing a framing on a deep disc without legs changes the filling by
the same element of the local group. Hence the comparison respects the
actions of the towers.

Move a cut past a block $J$ of graphs to a new depth $s'$ with
$s<s'<Qs$; the remaining graphs are disjoint from the block. Factor the
modification and rotate:
\[
 \mathscr V\xrightarrow{u}\mathscr V'\xrightarrow{v}\Phi^*\mathscr V
 \quad\longmapsto\quad
 \mathscr V'\xrightarrow{v}\Phi^*\mathscr V\xrightarrow{\Phi^*u}\Phi^*\mathscr V'.
\]
This is the product of $d$ partial rotations over the ground field,
since at the intermediate steps the moved graphs lie on the other
discs. The change on the common complement is $u$, by
$(\Phi^*u)(vu)=((\Phi^*u)v)u$. At the moved graphs read the same
lattices on the translate; at the other graphs $u$ is an isomorphism.
The identifications compose under subdivision, by continuation on the
common complement. All legs at a coincident graph cross together, so the
same argument respects the fusions and the unit. This proves that the
change of band is partial Frobenius on the global side and descent of
the divisor on the local side. In particular the comparison at each jet
order uses exactly the graph coordinate and the successive frames of
the flat words above. The strict bands are used by pullback of the
comparison in \S\ref{iia:finitecharts}. Compact base change now
compares the torsion integrals and the exterior, convolution and level
maps.

On the local side we use the action with exterior values of
\cite[Proposition 3.2 and \S6]{iiaMS}, with the flat Satake
coefficients of Theorem~5.7 there; the change to torsion coefficients
is \cite[Proposition 12.3]{iiaBerk} and \cite[B.3--B.4]{iiaLH}. At a
point, the additive kernel with all division transitions in the
presentation of \cite[\S4]{iiaMS} vanishes after this reduction, since
each of its entries is divisible by every power of $\ell$ in the
compatible sequence. Hence on the position cover the translations are
the deck translations and the specified lift of the degree, by
\cite[B.10--B.11]{iiaLH} and Lemma~\ref{iia:arithmeticpoint}. For
external objects this gives constant point complexes on the full
product, with the indicated descent data, and the assertion extends by
colimits to the tensor product of the input categories. With finite
torsion coefficients the constant pullback is fully faithful, by the
argument of \cite[proof of Proposition IV.7.1, p.~164]{iiaFS},
adjoining one geometric point factor at a time. This proves the
comparison on mapping spaces with the independent translations.

\emph{Rational coefficients.} To pass to rational coefficients we use
the following natural map. For a presentation by finite terms
$\mathcal D_\alpha$, with compatible pullbacks $\bar{\mathcal D}_\alpha$
of their reductions, it is the map
\[
  \mathop{\rm colim}\nolimits^{\rm Ind}_\alpha
             \iota\bigl((\bar{\mathcal D}_\alpha)_{\mathbb Q}\bigr)
       \longrightarrow
       \iota\bigl((\mathop{\rm colim}\nolimits_\alpha
                          \bar{\mathcal D}_\alpha)_{\mathbb Q}\bigr),
\]
where the inner colimit on the right is taken termwise on torsion
systems, the subscript $\mathbb Q$ inverts the uniformizer on maps
between systems, and $\iota$ is the inclusion into the Ind-category. The
map is induced by the cocone, so it is natural also for the paths of
relations and for the finite Koszul tests. We show that both sides lie
in the constant perfect image, and then test the map at one point.
After the test, the left side lies in the constant perfect image, by the
geometric external comparison and Lemma~\ref{iia:heightfinite}. Indeed,
for a fixed representation all the cohomology groups are finite over
the polynomial algebra in the counting operators of Step~9 there,
shifted here by the prescribed eigenvalues; these are the generators
used for $\mathfrak S_1$. Thus after a finite scalar test the external
objects are built from finite local systems in a bounded interval. On
our product they are constant perfect, by the comparison of mapping
spaces above and successive truncations.

We spell out the integral version needed on the right. Deepen the level
at the fixed auxiliary discs of Step~1 of Lemma~\ref{iia:heightfinite}
and impose positive congruence level at a disjoint place. Each finite
stabilizer injects, by restriction to the formal disc, into a pro-$p$
group, since equality on the disc implies generic equality. The central
lattice acts freely and adds no stabilizers. Compact cohomology on each
cut is therefore finite over the valuation ring in each degree. All
heights and maps of Steps~2--8 of that lemma work on arbitrary
geometric tuples, with no independence condition. On the pieces of
maximal gain the forward choice is unique, and the number of inverse
choices is a power of $p$. Hence pullback followed by trace gives the
required surjection also integrally. The commuting counting operators
are integral, by counting chains of modifications, and the same
convolution identity holds on the extreme layers, since equality of the
total gain forces equality at every step. Thus the direct sum of the
layers is finite over the polynomial algebra. The direct sum of the
cuts modulo extension by one height embeds into this sum, by the exact
sequence of an open and a closed part. By Noetherianity and lifting of
homogeneous generators, the sum of the cuts is finite after the
extension operator is adjoined, and setting that operator equal to one
proves the integral finiteness. After a Koszul test the resulting finite
modules over a finite scalar quotient, with the fixed amplitude bound,
give a perfect complex over the valuation ring. We can descend along
the projections for the level and the central lattice rationally.

For this finiteness test alone, fuse at each place of $P^+$, choose
embeddings of residue fields and uniformizers, and identify the
completed algebraic closures with one completed algebraic closure of
$\mathbb F_q((t))$, using compatible roots of order prime to $p$. The
augmentations of \cite[B.11]{iiaLH} then agree. Multiplying the point
categories and then applying this augmentation agrees, on pure tensors,
with the separate augmentations, by the monoidal extension of scalars,
hence on the entire expression with exterior values, by colimits. With
one graph at each place of $P^+$, use the two localization squares of
\cite[proof of Theorem 5.11]{iiaLH} at that point.

We check the constructibility needed to apply \cite[B.5--B.9]{iiaLH}
before the compact union. On a split bounded orbit the motivic
restriction is equivariant for the positive-loop stabilizer $J$ of the
standard lattice. Its fiber $M$ is dualizable mixed Tate, by
\cite[Propositions 5.4--5.5]{iiaMS}. The stabilizer has a parabolic
constant term. In ordered root coordinates on the congruence kernel,
conjugation by the position removes exactly the prescribed initial root
coefficients: order the radical with the negative shifted valuations
first and divide off the other integral factors, and note that
integrality in this radical is entrywise in the ordered root
parameters. Thus over the parabolic the remaining coordinates are
affine and contract simultaneously. They may be omitted in cohomology,
by this contraction or by the finite jet model. The split Bruhat
filtration and smooth duality show that the cohomology of every $J^r$
is dualizable mixed Tate. With a connective bounded point coefficient
it has no negative degrees and the same degree zero as the point. This
follows from the conservative exact realizations on the mixed Tate
category in \cite[proof of Proposition 5.5]{iiaMS}, using the connected
parabolic with constant coefficients, also at finite precision.

If $a$ is the lowest degree of $M$, the map $H^a(M)[-a]\to M$ descends,
with source pulled back from the point. On the $r$-simplices the
mapping space is discrete, by the preceding connectivity and
adjunction, and restriction to the identity tuple gives the Hom at the
point; the degeneracies there give the same map. Taking the cone and
repeating proves membership in the thick subcategory generated by
pullbacks from the point. These cohomology pieces are dualizable, as
can be checked on the fiber cover on finite modules over
$\mathbb Z[1/p]$. Apply this argument to the strata on finite charts,
with the finite pinning lifts and the regular coefficient on the
components. Extension by zero and finite gluing give the relative
constructibility on the cuts. Hence \cite[B.7--B.11]{iiaLH} applies on
those cuts and gives, at the common point, the reductions of the
integral compact colimit itself.

It follows that the local point term giving the constant reductions on
the right is perfect after the test. Constant pullback on perfect
objects is fully faithful, by finite precision and completeness of
their mapping complexes, and then by localization on maps. At the
common point the map displayed above is the identity on the
rationalization of the perfect colimit: the left side computes that
colimit in the Ind-category of rational perfect complexes, and the
right side is obtained by its termwise derived reductions. This proves
invertibility on the product, retaining all independent actions and
higher relations. We can now pass to rational retracts on the finite
diagrams.
\space

\emph{Words and their relations.}
We add the Weil actions on the legs. For the action of an element
$\gamma$ of the Weil group on a leg use matrix coefficients in
$U^\vee\otimes U$, with $U$ varying: insert a dual pair, let $\gamma$
act on the leg with coefficient $U$, and contract. Naturality
identifies the presentations of the same matrix entry by different
coefficients, since their quotient by the intertwiner relations is the
regular algebra with the conjugation action. Tensoring legs and
interchanging pairs gives all products and permutations, so this is a
coherent commutative action in the regular presentation. Inserting a
coevaluation between the actions of two elements gives the coproduct
formula for their composite. In particular a relation among the Weil
actions on the legs gives the corresponding path between their matrix
maps. The construction works with other legs retained, so it gives
central operations for invariant contractions. On the local free test
object it is the tautological action of Theorem~\ref{pi:compact},
since the unit and its tensor translates insert the same
coevaluations. The product comparison above uses these maps and the
paths on the same diagrams of representations.

At a disc at a place of $P^+$ use the continuous nerve of wild inertia
until it can be replaced by a finite quotient. At finite precision the
construction on each profinite power is made with the finite deck
covers and their transition maps. Normalized averages over the finite
$p$-groups commute with inflation and contract the positive continuous
cochains of a normal subgroup acting trivially. This passes to
compatible perfect systems. One such subgroup suffices on a finite
diagram. The local transforms of the compact test objects have bounded
wild action, by compactness, since the wild components are open and
closed. The finite geometric constituents have finite wild action, by
continuity and $\ell\ne p$. Take a common open normal subgroup for all
these, including the translates and duals of a faithful generator.
Extensions introduce no further action of this subgroup, by the
contraction, and tensor products and summands preserve the bound.

Write $P_0$ for the remaining finite wild group, $\varsigma$ for a lift
of the tame generator and $F$ for a lift of arithmetic Frobenius at
$v$. With $Q=q_v$ put
\[
 I_0=P_0\rtimes\langle\varsigma\rangle,\qquad
 u={\rm Int}(F)|_{I_0},\qquad
 u(\varsigma)=a\varsigma^Q,\quad a\in P_0.
\]
Use the discrete tame powers with the indicated continuous realization.
Their kernel of the degree is $\bigcup_{n\ge0}F^{-n}I_0F^n$, with
quotient by $P_0$ equal to $\mathbb Z[1/p]$. These powers are dense in
the tame quotient, and in the completed unipotent chart below the
corresponding action is determined by their logarithm and their finite
part. The resulting discrete group is the ascending extension for the
injection $u$, and its classifying space is the mapping torus of $Bu$.
Indeed its cyclic cover is the telescope, with the direct-limit
fundamental group and no higher homotopy, since every compact sphere
factors up to homotopy through a finite subtelescope. Mapping to the
classifying space of the dual group with prescribed projection to the
components gives the derived coincidence of the two representations of
$I_0$, with the transporter $F$ variable. In particular this uses the
path of relations above. For $I_0$ itself the same calculation starts
with $P_0$ and an automorphism. The representations of a finite group
form smooth conjugacy orbits with no higher directions, by averaging the
adjoint cochains, and the free transporter is submersive onto the
orbit. Hence this last target of the coincidence is smooth.

Choose $n_0$ divisible by the order of the tame action on $P_0$, and
then multiply it by the exponent of $P_0$ and by the orders of the
finite parts of inertia at the reference, including its projection.
Then $\varsigma^{n_0}$ centralizes $P_0$ and
$u(\varsigma^{n_0})=\varsigma^{Qn_0}$. Take the root $U$ of order $n_0$
of the matrix of $\varsigma^{n_0}$ with unipotent reduction. The power
map is \'etale at unipotent elements, since its differential is a sum of
powers of a unipotent operator, with eigenvalue sum $n_0$. Thus the
root, given on the unipotent locus by exponential and logarithm, lifts
uniquely also on derived infinitesimal tests, and it commutes with the
matrices of inertia. Dividing the matrix of $\varsigma$ by $U$ gives a
representation $\kappa$ of $I_0/\langle\varsigma^{n_0}\rangle$, and
$N=\log U$ centralizes it. This change is inverted by multiplication by
$\exp N$ in the completion along nilpotents. The transform is
$(\kappa\circ\bar u,QN)$, with
$\kappa(\bar u\varsigma)=\kappa(a)\kappa(\varsigma)^Q$. First impose
the finite transporter equation. It is transverse, by the orbit
argument, and where it holds the images of the two finite
representations coincide, since the smaller is conjugate to the larger.
The remaining derived equation is $\Ad(F)N=QN$ in their common
centralizer, with the inverse convention when geometric Frobenius is
used. The change by the \'etale root and the elimination of the
transverse and nonresonant pairs take the original path of relations to
this path of equations, including the wild correction in the finite
transporter. This proves the claimed local restriction, with the
variables of the equations retained.

\emph{Restoring $y_0$.}
On $Y$ take a second polynomial algebra $\mathfrak S_2$, given by the
same normalized polynomials in the return at $y_0$, now as excursion
operators. After restriction the actions of $\mathfrak S_1$ and
$\mathfrak S_2$ commute, by the rule for inserting pairs and
substituting. On unrestricted cohomology they agree, by the Satake
calculation at a good place with further legs present,
\cite[Proposition 6.2 and \S12.3.3, equations (12.15)--(12.16)]{VL}.
Apply it away from $y_0$, with the other representations retained, and
pass to the union of the bounds. At this split place the pinning is
trivial.

For the complex $\mathcal N$ of a fixed coefficient there are consequently
equivalences of completions
\[
       \mathcal N^\wedge_1\longrightarrow \mathcal N^\wedge_{1,2}
                        \longleftarrow \mathcal N^\wedge_2 .
\]
Indeed each cohomology module is finite over
$\mathfrak S_1\otimes\mathfrak S_2$ and supported scheme-theoretically
on the diagonal, where the three filtrations are cofinal. On finite
modules use a bounded finite projective resolution over the polynomial
ring and take the surjective towers of reductions on that resolution.
For complexes, a test on $r$ generators has Koszul amplitude $[-r,0]$,
with at most one further degree for the countable inverse limit, so a
bounded truncation suffices in each degree. The diagonal tower is
cofinal in the double one. These maps retain the local action of words.
We can make the finite second tests before restricting from $Y$.

In any fixed finite range of degrees the image of the commuting
excursion operators on cohomology is finite over the scalar ring.
Separate their finitely many joint characters over the closed point by
idempotents on the completion, or equivalently project at each finite
reduction. Indeed positive Tor for a finite module is pro-zero, by exact
completion and stabilization of images in each finite-dimensional
reduction. The spectral sequence for the reductions has bounded width,
and the exact projection onto the generalized eigenspace preserves the
pro-zero systems. Thus the completed cohomology is selected by exactly
the same simultaneous tests. When taking these limits on regular
representations use one isotypic coefficient at a time, since the
rational equivariant category is the product of its multiplicity
categories.
\space

\emph{The affine calculation.}
We describe a system on $Y$ by a geometric deformation $x$ and a
return $z\sigma(t)$ fixing it in the derived sense. Write
$H'=H\rtimes\Delta$, with $\Delta$ the finite image of the pinned
action, $\mathfrak h=\Lie H$ and $\sigma=\sigma_\psi$. Let $J$ and
$J_g$ be the reductive Zariski closures of the Weil and geometric
images under $\sigma$, and retain the whole centralizer
$C'=Z_{H'}(J)$. The integral weight cocharacter
$m$ belongs to $J$. Indeed every $J$-invariant tensor on a faithful
representation has weight zero by purity at a good Frobenius, and
these tensors cut out $J$ by reductivity. Thus $m$ commutes with $C'$
and, by the Arthur presentation, with $J$.

\emph{The geometric category.} On $\bar Y$ take the Serre category of
finite local systems generated under tensor products by $\sigma$,
its translates and duals. We justify this restriction on constituents
below. Its bounded derived category computes the finite geometric
complexes with these constituents. Indeed degree one computes
extensions of local systems, and on the smooth affine curve cohomology
of finite local systems is finite and vanishes above degree one.
Hence in a twofold Yoneda extension the second extension lifts across
the first surjection within the Serre category. Higher Yoneda groups
vanish as well, giving the assertion by truncation. Passing to all
rational comodules of the geometric Tannaka group leaves these Ext
groups unchanged. In a finite diagram of extensions or comparisons
one can lift finite generators, then the successive kernels, inside
finite subcomodules containing the prescribed endpoints.

Take the Ind-category of the bounded finite objects, and denote by
$\mathcal D$ its analogue with equivariance for the infinite cyclic
group of degrees imposed before Ind-completion. For a list $I$ use
independent degree actions. Exterior products identify the resulting
category with $\mathcal D^{\otimes I}$. Indeed K\"unneth on finite
exterior tests gives the geometric Hom formula, and taking fibers of
the commuting differences of the returns from the identity gives the
arithmetic one. These compact tests generate. To see this, take a
finite object of the heart on $\bar Y^I$ with its commuting partial
returns, and write $\eta$ for the generic point of $Y$. With compatible
geometric generic points, its generic stalk carries the action of the
group $\mathrm{FWeil}(\eta^I,\overline{\eta^I})$ of
\cite[\S\S1.2.6--1.2.8]{iiaXue}, defined by the partial returns. By the
Baire category argument of \S\ref{iia:weights} the object is defined
over a finite extension of $\Q_\ell$, and the action is continuous in
the sense of \cite[\S1.2.9]{iiaXue}. By Drinfeld's lemma
\cite[Lemma~1.2.10]{iiaXue} it therefore factors through the product
of $I$ copies of the Weil group of $\eta$. For $v\in|Y|$ and $i\in I$,
the inertia group at the generic point of the divisor defined by $v$
in the coordinate $i$ maps onto the inertia group at $v$ in the factor
$i$, and trivially to the other factors. Indeed, after passage to
strict henselizations a uniformizer at $v$ in the coordinate $i$
remains a uniformizer, so that the Eisenstein polynomial of a finite
totally ramified extension remains Eisenstein, while finite separable
extensions in the other coordinates are unramified along this divisor.
Since the object is lisse, the action factors through the product of
$I$ copies of the Weil group of $Y$, and by normality the generic
stalk with this action determines the object and its partial returns.
The image algebras of the factors in the endomorphisms of the stalk
commute, so that their tensor product acts. Modulo the sum of the
ideals generated by their radicals it is a tensor product of split
semisimple algebras over $k$, and this sum is nilpotent. Hence the
object has a finite filtration whose graded pieces are sums of
exterior products of simple objects, with the prescribed geometric
constituents. For an empty list this is the assertion for vector
spaces.
A bounded-below object with finite fiber cohomology in each degree and
these constituents is therefore in the image by passage to the
colimit of its truncations. The fiber detects the $t$-structure and
fusion is exact. For variable returns we may allow arbitrary degree
equivariances on the geometric category, since the same differences
still compute maps between finite tests.

\emph{Systems.} A system consists of functors from finite
representations of $(H')^I$ to $\mathcal D^{\otimes I}$, coherently
compatible with every fusion, including empty insertions. Extend to
sums and complexes of representations. This is the end of the two
fusion diagrams on finite sets. Mapping complexes are limits over the
twisted arrow category, taking at $I\to I'$ the maps between the two
fused functors from representations on $I$ to coefficients on $I'$,
by subdivision of strings at the middle arrow. Semisimplicity and
exact colimit-preserving fusion give the pointwise $t$-structure and
colimits. In the simultaneous generalized eigenspace the differences
of the excursion operators from their prescribed values act locally
nilpotently on cohomology. We impose a common lower bound in all
representations, applying the comparison to lower truncations before
passing to the scalar tower.

\emph{The geometric Tannaka group.} Write the geometric Tannaka group as
$U_g\rtimes J_g$. Its kernel $U_g$ is prounipotent, by the filtrations
just used. To choose the splitting and compare two choices, pass
successively through the lower central quotients. The obstructions in
degree two and the differences in degree one are killed by reductive
averaging on the vector kernels. For pro-vector kernels use sections of
the additive torsors on the affine reductive group, one for each
element of a basis of the continuous dual, and the same natural
averaging on all finite quotients; the compatible choices and
conjugators pass to the limit. Set $\mathfrak u=\Lie U_g$ and
$V_g=\mathfrak u^{\rm ab}$. Then $\mathfrak u$ is free pronilpotent on
a $J_g$-equivariant lift of $V_g$, and
\[
             \Hom_{J_g}^{\rm cts}(V_g,S)
                       =H^1(\bar Y,S)
\]
for every finite $J_g$-module $S$. To check the formula, compute Ext by
unipotent cohomology and exact reductive invariants. The algebraic de
Rham complexes on finite unipotent quotients are cofree resolutions by
invariant forms, by the polynomial Poincar\'e lemma in exponential
coordinates. Their invariants are the Lie cochains, and the union gives
the continuous calculation. The vanishing in degree two proved above,
tested against all simple $S$, therefore gives
$H^2_{\rm cts}(\mathfrak u,k)=0$. For freeness, choose lifts by
splitting on continuous duals. A relation ideal in the resulting free
presentation lies in the bracket ideal. If it were nonzero, its first
nonzero bracket degree would give a nonzero continuous functional on
the relations modulo brackets with the free algebra, hence a class in
degree two, by pushing out the resulting central extension; this
extension cannot split, since all relations have zero linear term.
Surjectivity follows on each nilpotent quotient by the bracket
filtration. This proves freeness.

\emph{The derived ring.} Choose a lift $t$ of degree one and write
$F_t$ for its action on the geometric Tannaka group. Choose $u\in U_g$
so that $F_g=\operatorname{Int}(u)\circ F_t$ preserves the chosen
Levi subgroup $J_g$.
This tensor change of return leaves $\sigma(t)$ unchanged.
The chosen $J_g$-equivariant lift of $V_g$ need not be
$F_g$-invariant. Put
\[
  \mathcal E=\Hom_{J_g}^{\rm cts}(V_g,\mathfrak h_{<0}),
       \qquad O=k[C'] ,
\]
where $\mathfrak h_{<0}$ denotes the negative $m$-weights. By the
degree-one formula $\mathcal E$ is finite-dimensional. Each $x$
extends freely to $\widetilde x:\mathfrak u\to\mathfrak h_{<0}$,
polynomially in $x$ since the linear coefficients factor through a
finite quotient and brackets stop at the nilpotence class of the
target. The geometric tensor family
$(v,j)\mapsto\exp(\widetilde x(\log v))j$ on $U_g\rtimes J_g$
has associated graded for the $m$-filtration given by the fixed
$J_g$-action, independently of $x$. Its transform has generator map
\[
       f_z(x)=
        (\Ad(z\sigma(t))\,\widetilde x\, F_g^{-1})|_{V_g},
                  \qquad z\in C',
\]
which is $J_g$-equivariant since $F_g$ acts on $J_g$ by conjugation
by $\sigma(t)$. Take the derived equalizer
\begin{equation}\label{iis:affine}
 R=O\otimes k[\mathcal E]\otimes
              \Lambda(\mathcal E^\vee[1]),\qquad
 d\theta_\alpha=\alpha(x-f_z(x)).
\end{equation}
The geometric coordinates $X_{\rm geom}$ are the linear coordinates of
$x$. Both they and the equation generators of degree $-1$ have strictly
positive weights, and in each weight the nonlinear terms of the
equations involve only smaller weights. The quotient by all positive
weights is the \emph{degree family} $x=\theta=0$.

The path from $x$ to $f_z(x)$ identifies the two pullbacks of the
geometric family. The second is its transform by $F_g^{-1}$ and
$z\sigma(t)$, as checked on the Levi subgroup and the free generators.
This supplies equivariance for the free group on one generator.
Undoing the adjustment gives $\sigma_R$, restricting on the degree
family to $\tau_z(\gamma)=z^{\deg\gamma}\sigma(\gamma)$.
For a rational $C'$-equivariant $R$-module $M$ with cohomology supported
over the unipotent locus of $C'$ use the system
\begin{equation}\label{iis:affinesystem}
   \Phi(M)_I((U_i))=
   \left(\left(\mathop{\boxtimes}_{i,R}\sigma_R(U_i)\right)
                      \otimes_R^{\mathbf L}M\right)^{C'} .
\end{equation}
There is one common base. The fiber is $(\bigotimes_i U_i\otimes
M)^{C'}$, so this functor is $t$-exact and preserves colimits. For a
module in the heart the weight filtration in each test has only
finitely many relevant weights. On each graded quotient the twist by
the degree is unipotent, locally on each vector, also on a thickening.
This follows from the characteristic polynomial on a representation,
since its coefficients minus their unipotent values vanish on the
support. Thus these are Ind-objects of the finite Weil categories, and
the same holds for bounded-below complexes, by truncation. We prove that
\eqref{iis:affinesystem} is an equivalence onto the simultaneous
generalized eigenspace for bounded-below objects.
\space

\emph{Maps on the degree family.}
We first prove full faithfulness of \eqref{iis:affinesystem} on modules
supported on the degree family. The method is to represent maps between
systems by an algebra $L_{12}$ of tensor isomorphisms between two
families over the degree family, to compare it with the algebra
$K_{12}$ of frames on the affine side, and to check the comparison on
classical points and on cotangent complexes.

We calculate entire mapping complexes, allowing two variable, possibly
nonsemisimple returns. Use two copies $O_1,O_2$ and $C'_1,C'_2$ of the
base and of the frame group, and write $O_{12}=O_1\otimes O_2$. In the
relative category with arbitrary equivariance for the degrees, for a
finite geometric test object $D$ extended over $O_{12}$ and equipped
with an invertible return, put
\[
 q(D)=R\Hom_{\mathcal D_{O_{12}}}(D,\one_{O_{12}})^{\vee_{O_{12}}}.
\]
On these objects and their finite cones and retracts the dualized Hom
is perfect. Indeed, compute first geometrically and then take the fiber
of the difference of the returns; this calculation commutes with
arbitrary derived base change. The same calculation with any module in
the target shows that $q$ is left adjoint to tensoring the unit with a
module. Extend $q$ by colimits to the generated category. In particular
there are coherent splitting maps from $q$ of a tensor product to the
tensor product of the values of $q$, given by the monoidal right
adjoint.

Use the matrix algebra object
\[
   \mathcal A=\int^{U}\tau_{z_1}(U)\otimes
                                      \tau_{z_2}(U)^\vee ,
\]
where the coend is the sum over simple representations $U$, with the
multiplication induced by the tensor product. It is internally the
algebra of tensor isomorphisms: a map to a commutative algebra gives
maps on the representations by evaluation, the intertwiner relations
and the algebra laws give naturality and the tensor constraint, and
rigidity gives invertibility. In frames it is the regular algebra of
$H'$ with the two actions. The algebra of these isomorphisms over the
constant base is
\begin{equation}\label{iis:kernel}
 L_{12}=\mathop{\rm colim}_{(\zeta:I\to J')\in
             {\rm Tw}({\rm Fin})^{\rm op}}
            \ \bigotimes_{j\in J'}
                q(\mathcal A^{\otimes\zeta^{-1}(j)}).
\end{equation}
All tensor powers in this formula are relative, and the colimit is
taken on complexes. For a factorization through $I'\to J''$, with
$I\to I'$ and $J''\to J'$, multiply over the first map, including units,
and split by $q$ over the second. Naturality makes these operations
commute, and disjoint union gives the multiplication.

To verify the derived universal property, use the same construction for
any commutative algebra in the generated category. Maps from it to a
constant algebra induce maps from \eqref{iis:kernel} by multiplication
within blocks, adjunction, and multiplication of the results. For the
free algebra on $D$, distribute a named set $S$ of factors before the
symmetric coinvariants. The diagram is then indexed by $S\to I\to J'$,
with value the tensor product over $j$ of $q$ on the $D$-factors in the
fiber over $j$. Forgetting $I$ has the section $I=S$, and there is a
natural map from this section of the image to the original diagram
which induces the identity on the values. The remaining indexing
category $(S/{\rm Fin})^{\rm op}$ has terminal object $\mathrm{id}_S$.
This gives $q(D)^{\otimes S}$, compatibly with permutations and unions,
also for the empty set. Thus the construction gives the free algebra on
$q(D)$, and the map just described is adjunction on generators. Both
calculations preserve geometric realizations before mapping out, by
separate preservation of colimits and siftedness, and the free
simplicial resolution proves the adjunction for algebras. This also
shows that the spectrum of $\pi_0L_{12}$ parametrizes intertwiners of
the two systems over arbitrary discrete base algebras. The algebra
$L_{12}$ is connective (in nonpositive cohomological degrees), by the
formula on finite summands of the heart and colimits.

Write $i_*M$ for a module on the degree family regarded as an
$R$-module. For an equivariant bimodule $E$ over $O_1$ and $O_2$ put
$B_E(M)=(E\otimes^{\mathbf L}_{O_1}M)^{C'_1}$. The map on derived Hom
from $i_*M$ to $i_*N$ induced by $\Phi$ is
\[
 R\Hom_{O_2,C'_2}(B_{K_{12}}(M),N)
    \longrightarrow
 R\Hom_{O_2,C'_2}(B_{L_{12}}(M),N),
\]
where $K_{12}=(O_1\otimes k[C'])\otimes_R^{\mathbf L} O_2$. In $K_{12}$
the first map uses the transform of the first family by the frame $g$,
which transforms as $c_2 g c_1^{-1}$. On taking the first invariants we
can evaluate at $g=1$, which gives extension to $O_2$ with the remaining
equivariance, as required on the source by adjunction.

For the target compute maps in the end. For a given $\zeta$ one takes a
product over simple input tuples of maps on the fused representations.
Write $X,Y'$ for the two finite geometric test objects there, with their
returns over the two bases. For each such term
\[
 R\Hom_{\mathcal D^{\otimes J'}}
       ((X\otimes_{O_1}M)^{C'_1},
                   (Y'\otimes_{O_2}N)^{C'_2})
 \simeq R\Hom_{O_2,C'_2}(B_{Q}(M),N),
\]
where $Q$ is the corresponding summand in \eqref{iis:kernel} before the
colimit is taken. Before the returns are imposed, $Q$ is the dual of the
finite geometric Hom complex extended to $O_{12}$, and the formula
follows by tensor adjunction, decomposing the finite frame
representations to take the two invariants; no infinite module is
dualized. Each independent return adds the fiber of a difference on the
left and the cofiber of the dual difference in $Q$ on the right. This
identification is natural on the group diagrams, by using the free
translate resolutions before the differences are taken. Fusion in the
first variable is precomposition with multiplication of the matrix
coefficients, and fusion in the second is dual to the splitting for
$q$. Thus the product and the mapping limit give exactly Hom out of the
colimit in equivariant modules. Finally the path between the two frames
on the fiber product defining $K_{12}$ gives a map $L_{12}\to K_{12}$.
Evaluation of the universal tensor isomorphism on each matrix summand is
transport by that path, so precomposition is indeed the asserted map on
Hom.

We prove that $L_{12}\to K_{12}$ is an equivalence on the required
support. At a degree point $z$ the cotangent complex at the identity of
the derived group of tensor automorphisms is
\[
           R\Hom_{\mathcal D}(\one,\mathfrak h_{\tau_z})^\vee.
\]
Indeed, test square-zero extensions in the adjunction for algebras. The
cotangent complex of the internal matrix algebra at the identity is the
coadjoint local system, by smoothness of $H'$, as can be checked on the
conservative tensor fiber, which commutes with free resolutions. Apply
$q$ and tensor duality.

The family on $[\operatorname{Spec}R/C']$ induces an equivalence of
tangent complexes at $(1,0)$ with
$R\Hom_{\mathcal D}(\one,\mathfrak h_\sigma)[1]$. Explicitly, the
affine tangent complex is
\[
   \Lie C'\oplus
       [\,\mathcal E\xrightarrow{1-df_1}\mathcal E\,]
\]
in degrees zero and one, with a further $\Lie C'$ in degree $-1$ and
zero orbit differential on the quotient at this point. The target uses
the fiber of the difference of the returns on geometric cohomology. In
geometric degree zero the operator on $\mathfrak h^{J_g}$ is
semisimple, since $J/J_g$ is the reductive closure of a cyclic group,
hence diagonalizable. Its fixed space is $\Lie C'$, and the frame and
the infinitesimal $z$ give the kernel and the cokernel respectively. In
geometric degree one the nonnegative adjoint weights have no eigenvalue
one, by the lower bound on weights in Lemma~\ref{iia:weil} and, by
duality, \cite[Theorem 3.3.1]{iiaWII}. On the negative weights
differentiation gives the cocycle that is zero on the fixed Levi
subgroup and prescribed on $V_g$, hence the identification in degree
one proved above, and the return is $df_1$. The homotopy on the
equalizer differentiates to the path between this cocycle and its
transform. Thus the same map acts on both terms of the difference
complex, including the cokernel for every Jordan block. This proves the
assertion on tangent complexes. Along the degree family it is a map of
equivariant perfect complexes, by the orbit differential and the fixed
geometric complex with twisted return. The locus where it fails to be
an equivalence is closed and invariant, hence contains no unipotent
$z$, since the orbit closure of such a $z$ contains $1$.

In a faithful representation $P'$ of $H'$ let $T_0$ be conjugation by
$\sigma(t)$ on $\End_{J_g}(P')$; it is semisimple, by the same argument
with the quotient $J/J_g$. On the second base invert the determinant of
$1-z_2T_0$ on the sum of its eigenspaces other than the fixed one, where
$z_2$ acts on the left. This open set contains all unipotent elements.
If $z_1$ is unipotent, the equation for a classical intertwiner is
$g=z_2 T_0(g)z_1^{-1}$. Right multiplication by $z_1^{-1}$ is a commuting
unipotent operator, so over any geometric pair in this region the
blocks other than the fixed one remain invertible. Therefore $g\in C'$
and $z_2=gz_1g^{-1}$, scheme-theoretically on the fiber. These are
exactly the equations of $\pi_0K_{12}$, since the degree family is
closed. If there is no such frame, both connective algebras vanish on
the fiber. Otherwise translation by a frame reduces the comparison to
the two derived automorphism groups at $z_1$. On cotangent complexes at
the identity the comparison is the loop of the tangent calculation just
proved, by the description by square-zero extensions, now including
the orbit differential at $z_1$. Translation identifies the entire
relative cotangent complex with zero.

A map of connective algebras that induces an isomorphism on $\pi_0$ and
has zero relative cotangent complex is an equivalence. Indeed, the
augmentation ideal of the target tensored over the source with itself
is the target tensored with the cofiber. Its first nonzero homotopy
group, if any, would be that of the cofiber, in positive homological
degree. Passing to derived indecomposables, the relative cotangent
complex, preserves this first group, by the free nonunital resolution,
since products begin in twice that degree. This proves the criterion,
and hence the equivalence on the fibers in question.

Now tensor the cofiber of $L_{12}\to K_{12}$ over $O_1$ with $M$, and
restrict the second base to the open set above. The result is zero on
every geometric fiber, by the support condition and the preceding
argument, hence zero. Indeed, over a Noetherian ring of finite Krull
dimension the residue fields of all primes generate under cones and
colimits: for a prime quotient take its fraction field and express the
quotient of the field by the domain as a filtered union of finite
torsion modules; prime filtrations and induction on the dimension give
the domain and then the ring; and geometric extensions of the fields
are faithfully flat. This detection uses no finiteness of the cofiber.
The first invariants commute with the localization on the second base,
and $N$ is already localized. The two Hom complexes therefore agree.

\emph{Extension from the degree family.}
For a module $M$ in the heart let $M_{\ge b}$ be the sum of the
$m$-weights $\ge b$, a submodule since the weights of the algebra are
nonnegative, and let $M_{<b}$ be the quotient. In both calculations the
entire derived Hom from $M_{\ge b}$ to $N_{<b}$ vanishes. On modules use
the free simplicial resolution in rational representations of the frame
group, all of whose generators have weight $\ge b$. On systems the total
arithmetic weights at each term of the mapping limit are $\le-b$ on the
source and $>-b$ on the target. Indeed, the finitely many relevant
weights pair oppositely with the representation, the twist by the
degree on a graded quotient changes no eigenvalue, and fusion preserves
the total weight. There is no Ext in any degree from an exterior simple
object of smaller total weight to one of larger total weight: in some
variable the inequality is strict, and the geometric Hom there has
positive weights in degrees zero and one, by the same bound on weights
on the curve, so that the difference of the returns is invertible. Use
finite filtrations, then filtered colimits in the target against
compact finite sources, then mapping limits in the source.

On an interval of finitely many weights the comparison follows from the
finite filtration, since each graded quotient factors through $O$. In
general write
\[
           M=\mathop{\rm colim}_{a\to-\infty}M_{\ge a},
                \qquad N=\lim_{b\to+\infty}N_{<b}.
\]
The second formula holds on the simple multiplicities of the rational
frame group, by eventual constancy, and on every fused representation
after $\Phi$ for the same reason; it gives the limit in the end, since
mapping limits commute. In a map $M_{\ge a}\to N_{<b}$ the vanishing
just proved removes the part of the source of weight $\ge b$ and the
part of the target of weight $<a$. This proves full faithfulness on the
heart, with all shifts. Exact triangles give it for bounded complexes.
Against a bounded source each degree uses only a sufficiently high
upper truncation of a bounded-below target, by orthogonality. Finally
write a bounded-below source as the colimit of its upper truncations.
This proves full faithfulness in the required range.
\space

\emph{The heart and the prescribed frame.}
For essential surjectivity take a system in the heart of the
generalized eigenspace. Write $F(U)$ for its fiber on a leg with
coefficient $U$, hence by fusion on any list with tensor product $U$.
As in \S\ref{iia:entries}, put
\[
       W'=\bigoplus_{U\ {\rm simple}}U^\vee\otimes F(U),
                  \qquad F(U)=(U\otimes W')^{H'} .
\]
With a further leg $P'$ the Weil action on the $U$-leg operates on
$\Hom_{H'}((P')^\vee,U\otimes W')$ naturally in $P'$, hence on
$U\otimes W'$ by Yoneda on finite subobjects. The tensor calculation
of \S\ref{iia:exc} applies here to the system itself. Independent legs
give commuting entries even for equal representations, fusion gives
the tensor law, and the empty insertion and duals give the unit and
inverse. Thus we obtain $H'$-valued matrices $b(\gamma)$ over a
commutative algebra of operators.

Let $\mathfrak E$ be the algebra of entries modulo the annihilator of
a finite $H'$-stable start in $W'$. In a faithful representation with
its dual and the unit, the matrices on the start span a finite space
by the finite Weil Ind condition on the representations pairing the
start. Their span over $k$ in matrices over $\mathfrak E$ is an algebra
by the group law, so $\mathfrak E$ is of finite type. Evaluation on a
spanning tuple of the start realizes the geometric entries on finitely
many geometric systems, as yet unrestricted in their constituents.

Let $Q'$ be the closure of $(b,\sigma)$ in the units of the paired
finite span algebra. The ideal mapping to zero in the reference span
is nilpotent. Indeed at every closed point of $\mathfrak E$ the traces
of all words agree by the eigenspace condition, so the specialized
semisimplification is prescribed. Products of elements of the ideal
of length the dimension of the representation then vanish on the
specialization by its composition series. Now use nilpotence of the
nilradical of $\mathfrak E$. Thus $Q'\to J$ has unipotent kernel and
the simple constituents of the regular module come from the reference.
Evaluation gives $Q'_{\mathfrak E}\to H'_{\mathfrak E}$ by density
applied coefficient by coefficient to the group equations.

In particular the geometric closure lies over $J_g$ with unipotent
kernel. The regular module of the finite span algebra has continuous
geometric action by the finite tests above, with constituents in the
tensor category of $J_g$. The same holds on pairing the start and on
each leg by fusing the other legs. This justifies the restriction on
constituents.
Tensor reconstruction gives $U_g\rtimes J_g\to Q'$ with image the
geometric closure by density, identifying the chosen Levi subgroup
with $J_g$ under projection.

The adjusted lift $t'$ of degree one in $Q'$ normalizes this $J_g$,
as do its Jordan parts. The algebraic subgroup generated by $J_g$ and
$t'_s$ is reductive, since its quotient by $J_g$ is diagonalizable
and $J_g$ is reductive. It maps onto $J$ since $\sigma(t)_u\in J_g$
and has trivial kernel by normality and unipotence. This identifies a
Levi subgroup with $J$, compatibly with enlargement of the start by
functoriality of the geometric map, adjustment and Jordan decomposition.

Apply the frame argument of Step~3 of Proposition~\ref{iia:matrix}
to this Levi subgroup alone. At closed points the simultaneous
invariant identities extend to the paired closure by density. A tuple
spanning both reductive images jointly has closed orbits, with
reference stabilizer $C'$. Appending each further entry gives the
whole inclusion in this frame. The same proof works for $H'$ over
$\mathfrak E$ with nilpotents. The orbit test uses all components,
while the discrepancy after lifting a conjugator across a square-zero
extension is a rational $J$-cocycle in the Lie algebra, killed by
reductive averaging. Krull intersection gives the orbit equations
over $\mathfrak E$, hence a map to $H'/C'$ and a conjugator locally
in the faithfully flat topology.

In this frame the adjusted return is $z\sigma(t)$. Indeed $t'_u$
acts on $J_g$ as the lift there of $\sigma(t)_u$. Their quotient
centralizes $J_g$ and commutes with $t'_s$, so its image $z$ lies in
$C'$. It belongs to the image of the unipotent kernel, hence $z-1$
is nilpotent even over the framed ring, by restriction to its additive
one-parameter subgroup.

Apply Lemma~\ref{iia:weil} to the faithful regular module of the finite
span algebra. Its weight filtration is $Q'$-stable and split by $m$
in the chosen Levi subgroup, since $m$ gives the absolute weights on
the simple quotients. The geometric action on the graded pieces is
semisimple. Thus the geometric radical strictly lowers weights, also
on passing to its Lie image in $\mathfrak h$ over the framed ring.
Freeness now gives exactly one $x\in\mathcal E$ for the geometric
family in this frame, and compatibility with $t'$ says $x=f_z(x)$.

Taking the union of the submodules generated by the starts gives
$W'$ a compatible equivariant $k[H'/C']$-action. By equivariant
descent the fiber at the reference frame is exact and commutes with
this union. It gives an $H^0(R)$-module $M$ with unipotent support.
After undoing the adjustment, $F(U)=(U\otimes M)^{C'}$ has the
original Weil actions and fusions, since heart maps are detected on
fibers and their mapping spaces are discrete.

Conversely, contraction by $m$ removes all negative geometric terms,
including the adjustment, from invariant functions on tuples. On the
degree family contraction of unipotent $z$ inside $C'$ gives the
reference value. Thus the differences act locally nilpotently by the
support condition. This proves essential surjectivity on hearts.
Full faithfulness on the attaching maps gives it for bounded objects
by truncation triangles, then for bounded-below objects by the colimit
of upper truncations. This proves the equivalence
\eqref{iis:affinesystem}.

To fix the projection to the components $\Delta$, use the operation of
adding the stationary fiber of the regular algebra $k^\Delta$ with left
translation. On the given system, the zero modification with this
representation supplies the finite sheaf of components, by the
projection formula, including its return before the fiber is taken,
and evaluation at the identity there gives the action of the algebra.
In \eqref{iis:affinesystem} the stationary insertion is tensoring the
module with the restricted representation, compatibly with
multiplication. Thus we have equivariant modules on the chart times
$\Delta$. The idempotents of the points of $\Delta$ split exactly,
since the multiplication has the bimodule section sending each
idempotent to its tensor square. Restrict to the orbit of the identity
and take its fiber at the identity. The stabilizer is $C'\cap H$, and
induction is inverse to this restriction. Indeed the possible
alignments are indexed by $C'\backslash H'/H$. Let $f$ be an
$H$-invariant regular function on tuples of elements of $H'$, extended
by zero from the prescribed components of the entries if necessary. On
tuples $b$ with a mark $\delta\in\Delta$ put
\[
               F(b,\delta)=f(\dot\delta^{-1}b\dot\delta)
\]
for a lift $\dot\delta\in H'$ of $\delta$. This does not depend on the
lift, it is invariant under simultaneous conjugation of the tuple and
left translation of the mark by $H'$, and restriction to the mark $1$
is inverse to this construction. These functions are realized by
matrix coefficients with the stationary factor $k^\Delta$ and
invariant contraction. For the spanning reference tuple $b_0$ of the
frame argument the stabilizer is $C'$, and the marked orbits over its
closed orbit are closed, since $H$ has finite index in $H'$ and
$\Delta$ is finite. Hence the invariant functions separate $(b_0,1)$
from $(b_0,\delta)$ exactly when $\delta$ lies outside the image of
$C'$ in $\Delta$. The contraction of the negative terms, and then of
the unipotent degree coordinate, uses connected groups, which preserve
the mark. Consequently, on every other alignment some invariant
function minus its prescribed value is a unit locally along the
support, also on the nilpotent thickenings, and selection by all these
functions gives exactly the orbit of the identity. Finally, in
characteristic zero a unipotent element lies in the identity component,
so that its image in $\Delta$ is trivial; on the unipotent support the
degree coordinate therefore lies in $C'\cap H$. This keeps the original
data on $H$, also for a constant quotient of the diagram.

\emph{The completed free coefficient.}
Apply the comparison to the finite scalar tests on the free
projectives. Cohomology is finite and bounded on each fixed
representation. First truncate in degrees $\ge-d'$ compatibly with
fusion and transport, then let $d'$ increase. Every finite frame
representation is a summand of an ambient restriction, by extending
matrix coefficients and taking finite translation spans. Thus in
each degree its calculation stabilizes on a fixed paired test. The
common lower bound proved next allows a single truncation, accounting
for the fixed width of the scalar tests.

Extend scalars at each finite reduction to the invariant completion
at the unit class. Restriction recovers each reduction by flatness,
since every cohomology class is killed by a power of the maximal
ideal and completion preserves the quotients by these powers.
Take the inverse limit of the extensions on each rational isotypic
coefficient. The images on cohomology stabilize by finite
dimensionality at each stage, so the first derived limit vanishes.
The limit need not have unipotent support. We may
use the invariants of the identity component since the finite
component group fixes the unit class. The degree coordinate lies in
the identity component and we retain full equivariance.

Logarithm and exponential identify the completed degree algebra with
the arrow algebra $A$ defined before \eqref{iis:Dstar}, still including
the fixed center. Indeed the characteristic coefficients of $z-1$
and, in the reverse direction, of the Lie matrix vanish at the unit
class. Modulo each power of the invariant ideal the matrices are
nilpotent by Cayley--Hamilton. The polynomial argument of
\S\ref{pi:flag-sections-s1} applies there, using integer powers for
the logarithm and the invariant derivation for the exponential.
Cayley--Hamilton reduces the series to finitely many powers with
coefficients converging in the invariants. Each covariant embeds in
its completion after rational scalar extension by finite generation
and separatedness. This keeps the individual arrow entries free of
any additional vanishing condition.

The excursion operators on the tower act on cohomology through the
invariant algebra, by contraction with $m$. Thus every fixed frame
multiplicity of the resulting $W_f$ has cohomology finite over the
completed invariants and in finitely many degrees, by finiteness over
the controlling algebra and the description by paired
representations. Reconstruct the rational regular sums after taking the
limits on these multiplicities. At one local frame the result is
$(k[H]\otimes W_f)^{C'\cap H}$, and for several frames there is one
copy of $k[H]$ for each frame, with the common invariants. Choose paths
to the frames. The action of the local algebra of words is the
restriction of \eqref{iis:affine}, conjugated by the changes of frame.
On free words this follows on all representations by coevaluation, the
Weil action on the leg and contraction in \eqref{iis:affinesystem}.
Substitution, including inverses, preserves these identities. The
tensor equivalence given by the equalizer supplies the same homotopy on
the relation, by applying this construction to the path; equivalently,
apply it on the simplicial resolution by free words before taking its
realization. This identifies the actions on the finite diagrams of the
product comparison, with their paths. The identification passes to the
limit on each matrix test, as above, and to the chosen branches of the
flat local extensions of scalars.
\space

\emph{The uniform lower bound in cohomological degrees.}
The orbit tests at the places of $P$ in Step~2 require a resolution
with varying finite coefficients, and hence a lower bound in
cohomological degrees that does not depend on the coefficient. We prove
that for the levels in use there is a constant $b_{\rm c}$ such that
\begin{equation}\label{iis:ordinarybound}
     H^i_c(\mathscr S_{\le\mu},\mathcal S_U)=0
                   \qquad(i<-b_{\rm c})
\end{equation}
on cofinal compact cuts of the stack $\mathscr S_{\le\mu}$ of
modifications compatible with the return, with one leg at a good
geometric point $x$; here $\mathcal S_U$ is the Satake sheaf of a
representation $U$, and $b_{\rm c}$ is independent of the cut and of
$U$. The normalization is the perverse one on the geometric affine
Grassmannian. Use unrestricted fusion to $x$ before the level summands
are taken. It therefore suffices to prove the estimate on the
quasi-split presentation with trivial rigid data, including its torus
factors, with fixed level. The number of original places of $P$ is
fixed. The estimate differs from \eqref{iia:lowerfunctor} in that no
weight is added to the degree.

The strategy is to stratify by the canonical reductions of the two
ends of a modification. On a stratum where the ends have instabilities
$d_1,d_2$, the two-ended estimate \eqref{iis:twoends} bounds the compact
integral below by $d_1+d_2-O(1)$. The splittings of the reduction of
the first end form an affine tower of dimension $d_1+O(1)$, whose
removal costs $2d_1+O(1)$, and $d_1=d_2+O(1)$ because the two ends are
related by the return. We first choose compatible integral models, then define the
high reductions and the instability $\nu$, prove a lower bound for
integrals over flags \eqref{iis:flagbound}, and finally prove the
two-ended estimate \eqref{iis:twoends} by induction on the Levi
subgroup; \eqref{iis:ordinarybound} follows from it at the end of
Step~1.

During this calculation we work on the complete geometric curve $X$,
and the notation introduced for it is used only here. Write $G$ for the original group of the modifications, $\mathcal G$ for
its model, and $D$ for a nonempty full level divisor disjoint from $x$
that contains all the exceptional points. Take connected parahoric
subgroups that remain special on geometric discs, using
quasi-splitness and the apartment of the pinned torus, as in
\cite[Lemma 6.1]{iisZhR}. One may pass to common deeper principal
levels and take the given rational level summands afterwards. We give
the integral details, since moving defects of unbounded order can meet
the exceptional points. All bounded errors $O(1)$ below are uniform in
the spherical position, the instability and the moving divisors.

\emph{Compatible model lattices.}
We also use the models of the Levi subgroups and parabolic subgroups
given by the fixed points and attractors of split cocharacters. These
are smooth closures, the Levi subgroup is again special parahoric, and
on a geometric disc with ring $\mathcal O_v$ and field $F_v$
\[
           G(F_v)=\mathcal G(\mathcal O_v)P(F_v).
\]
Indeed, use \cite[\S\S3.1--3.3, Proposition 3.2]{iisALRR} on the
attractor of the affine Grassmannian and the bijection of its geometric
points with the underlying points by the limit construction, taking
inverses for this order. Smooth connected torsors on that disc are
trivial. In particular every rational parabolic reduction extends over
the disc, uniquely by separatedness.

On a sufficiently large Galois splitting curve we use a split lattice
at each exceptional point. For a splitting completion $F'$ of $F_v$, split pinned
group $G_s$ and torus $T_s$, it can be given by a torus translate $d$
with
\begin{equation}\label{iis:modellattice}
 \begin{split}
 d^{-1}\mathcal G(\mathcal O_v)d&\subset G_s(\mathcal O_{F'}),
       \qquad d^{-1}\gamma(d)\in T_s(\mathcal O_{F'}),\\
 U^-(F_v)\cap d G_s(\mathcal O_{F'})d^{-1}
                  &=\mathcal U^-(\mathcal O_v).
 \end{split}
\end{equation}
Here $\gamma$ acts by the pinned descent, and the last formula holds for
each of the radicals used below, also in a Levi subgroup. For the first
line take a fixed point of the bounded subgroup and its finite
normalizing descent group in the split building. Boundedness follows
from fixed bounds on poles in a faithful matrix model, and one uses the
fixed point theorem for buildings, as in \cite[Proposition 1.12]{iiaPrasad}.
The translation part of a bounded subgroup along the center is zero. In
the semisimple building take the barycenter of the preserved facet to
get a rational point. After further ramification it becomes a vertex of
the pinned hyperspecial type, since apartment coordinates scale by the
ramification index. Clear the denominators in the cocharacter lattice,
also killing any finite Kottwitz class by the same scaling of split
Cartan cocharacters. Thus the group fixes the corresponding lattice.

For the assertion about the apartment choose, in the constant split
subtorus of the parahoric, a point $s$ whose reduction is regular for
all absolute roots. This is possible over the infinite residue field,
since no root restricts to zero on the maximal split torus of a
quasi-split group. In split Iwasawa coordinates $ud$ for the vertex,
with $u$ in the positive radical, integrality of $(ud)^{-1}s(ud)$
implies integrality of $d^{-1}ud$: in increasing root height the
commutator has the linear multipliers $\alpha(s)-1$, all units, and
terms in earlier coordinates. Hence the vertex lies in the pinned
apartment. Its valuation vector is invariant, and we may lift the
semisimple vector invariantly over the rationals by averaging before the
final clearing of denominators. This gives the stated torus units. A
separable extension with the required divisible ramification indices
can be made at all the exceptional points at once, by weak approximation
with an Eisenstein polynomial with nonzero linear coefficient, followed
by Galois closure.

For the second line, the intersection of the stabilizer of the split
lattice with $G(F_v)$ is bounded and contains the parahoric. Its fixed
point in the original semisimple building must be the special vertex,
since the parahoric contains the Iwahori subgroups of all alcoves
adjacent to that vertex, and the fixed set of each lies in its closed
alcove. Elements of the radical lift to the simply connected derived
cover and have trivial Kottwitz image. The formula for the connected
fixer, \cite[Definition 1 and Proposition 3]{iisHRp}, puts them in the
parahoric, which proves equality by the smooth closure. This proof also
works after extension of the algebraically closed residue field, and it
uses no equality with the Galois fixed points of a ramified building.

The first inclusion in \eqref{iis:modellattice} extends the generic
group map over the split disc. Indeed, clear a least denominator of the
uniformizer in a coordinate. A nonzero reduction is nonzero at some
residue point, which lifts by smoothness to an integral point of the
original model; if there were a pole this would contradict the
inclusion. The equations then follow by flatness. Gluing in these
lattices gives split bundles with deck isomorphisms, using the stated
torus units. Do this compatibly for the Levi and parabolic models. A
fixed shortest Weyl representative of a geometric position lies in the
fixed absolute Weyl group, which is generated by the longest elements of
the pinned orbits. It has local integral lifts to the normalizer at a
special vertex, by \cite[Proposition 13]{iisHRp}. Their ratios with the
generic pinned lift are fixed torus changes, incorporated in gluing the
transported Levi subgroup. They change determinant degrees by bounded
constants.

In a contracted radical use, as coordinates on a disc, homogeneous lifts
of an eigenbasis of the conormal space at the identity. Positive grading
gives generation, by induction on the degree, and smoothness gives
algebraic independence on the associated graded of the augmentation
filtration, so these are polynomial coordinates. Group multiplication is
addition in each weight plus polynomials in smaller positive weights.
Intersecting the sign conditions for commuting cocharacters keeps
exactly the indicated coordinates, by the limit criterion. Ordered
products with disjoint lists of weights covering the radical are
triangular isomorphisms, and the successive graded quotients are vector
bundles with linear action of the Levi subgroup. This argument includes
multipliable roots in one wall and uses no exponential in the residue
characteristic.

We also need extension of the reductions in a family. Suppose that the
split flags have been extended by saturation on a reduced stratum of
finite type. Off the exceptional points use \'etale descent. At a given
parameter choose a model frame taking the reduction into the opposite
cell on the disc, by the assertion at a point above. In the compatible
split frame the special value remains in that cell on a neighborhood.
The integral split opposite coordinates descend on the punctured disc,
by the given rational flag and descent for Laurent series. The
coordinate changes have fixed denominators, since the inverse of the
generic map on radicals is polynomial on the finite lists of
coordinates. The negative coefficients vanish at every geometric
parameter, by the second line of \eqref{iis:modellattice}, hence vanish
on the reduced base. This gives extension over the entire disc, and
uniqueness descends the choices. In particular there is no need to
remove strata on which some moving support meets a branch point.

\emph{High reductions.}
On the splitting curve take the canonical reduction that groups slopes
separated by large gaps, as in the height calculation of
Lemma~\ref{iia:heightfinite}, with invariant thresholds on all
components. Canonicity descends the generic flag, and the preceding
argument gives the reduction of the model. In families one may take the
proper incidence at exact maximal degrees, up to universal
homeomorphism. Indeed, embed the split flags by highest lines for
sufficiently divisible dominant weights. The projective spaces of
nonzero maps from lines of given degree, over the corresponding Picard
varieties and with the flag equations, allow degeneration to maps with
zeros. Saturating such a line increases its degree by the length of the
zeros, which is impossible on the maximal stratum. The incidence there is
proper and has a unique geometric point over each bundle, by canonicity.
For flags prescribed generically in what follows one uses the same
construction at exact saturated degrees: the rational line determines
its saturated line uniquely, and an upward jump is separated first by
the proper incidence allowing zeros. These constructions, with a frame
to rigidify line bundles if needed, give successive locally closed
pieces and universal homeomorphisms, which are harmless for \'etale
cohomology. On each bounded problem the possible degrees are finite, by
the upper bounds on slopes and the lower bounds from the given rational
maps with bounded poles.

For a high reduction $P=MN$ of an endpoint bundle $A'$ put
\[
  \nu(A')=\deg(\det\Lie N)(F),\qquad
           F\ \text{its Levi bundle}.
\]
Degrees are computed with the graded model bundles. Determinant degrees
on the splitting curve are the degree of the cover times the original
ones, up to bounded errors, since the changes of Lie lattices and the
characters of the fixed torus changes above have fixed orders. The
adjoint determinant itself has constant degree, by its trivial character
on the generic group and flatness. The residual Levi bundles are bounded
after central twists. In detail, the split residual slopes have bounded
differences, and invariant rational degrees can be removed, up to a
bounded remainder, by twists on the original curve; the invariant
central cocharacters span these directions, by the central isogeny to
the abelianization and averaging. For boundedness on the original curve
use a faithful representation as in
\cite[Proposition 2.2 and Theorem 2.6]{iiaARH}, with the stated
condition on the quotient. As in Step~6 of Lemma~\ref{iia:heightfinite},
its pullback embeds with fixed poles into a finite sum of constant split
representations, by taking the coaction into the regular ring. Apply
this also to the dual. Bounds for the maximal slopes of both descend by
pulling back subbundles, which gives the required bounded family.

Choose the gaps successively. Once the small gaps are bounded, all the
relevant graded radical bundles on the twisted residual families are
bounded. Decompose by the central characters. Increasing the remaining
gaps makes their line twists positive enough for $H^1$ to vanish, also
after subtracting $D$. If a gap fails, include it among the small gaps
with this new bound and repeat; there are only finitely many roots and
types of Levi subgroups. The filtration by vector groups and
Riemann--Roch now give splittings of the high extension with its
prescribed level. Their parameter space is a tower of affine torsors of
total dimension $\nu(A')+O(1)$. A bounded endpoint is allowed, with $P$
the whole group and $\nu(A')=0$. Apply the same rule to each smaller
group below, compatibly with the permutations induced by Frobenius.

\emph{A flag integral.}
Let $\mathcal M$ be one of these models, $R=LU_R$ a parabolic subgroup
of its generic group with the corresponding model, and $F,B'$ fixed
bundles with level for $\mathcal M$ and $\mathcal L$. Write
$\mathscr R_D(F,B')$ for the space of reductions of $F$ to $R$ whose
Levi bundle is identified with $B'$, with prescribed compatible value
along the level. With $r=\deg(\det\Lie U_R)(B')$ and $b=\nu(B')$ we
claim
\begin{equation}\label{iis:flagbound}
       R\Gamma_c(\mathscr R_D(F,B'),k)
                       \in D^{\ge -r+b-O(1)} .
\end{equation}

First, the morphism from the stack of framed parabolic bundles to the
product of the stacks of framed ambient and Levi bundles is affine; here
the nonempty level is used. For the linear group let $V$ be the ambient
vector bundle, $J_i$ the prescribed blocks, and $e_i$ the cumulative
ranks. In the affine scheme of sections record the Pl\"ucker maps and
the maps
\[
   \left(\bigotimes_{j<i}\det J_j\right)\otimes J_i
                  \longrightarrow \bigwedge^{e_{i-1}+1}V
\]
obtained by wedging with the preceding determinant. The scheme of
sections is affine over an affine parameter base, by a two-term
presentation on the curve. On the nondegenerate open set the flag
equations and the compatibility of the displayed maps with the flag and
its determinants give a locally closed presentation of exactly the
graded identifications. Add an invertible coordinate for the induced
isomorphism $\det R\Gamma(V)\simeq\bigotimes_i\det R\Gamma(J_i)$.

The graph of this presentation is closed. To see this, test a boundary
specialization on a trait, on the regular surface over its discrete
valuation ring. The Pl\"ucker maps remain generically nonzero on the
special curve, by their prescribed values along $D$. Hence the flags and
identifications extend away from finitely many closed points. Extend the
successive subbundles by reflexive hulls $V_i$, which are locally free
on this surface; their inclusions and the maps to $J_i$ extend by
normality. The quotients $V_i/V_{i-1}$ are torsion-free, since there is
no divisorial torsion and their free resolutions of length at most one
give depth at least one at closed points. Thus they inject into $J_i$
with cokernels of finite length. By multiplicativity of determinants the
valuation of the added isomorphism is, up to a common sign, the sum of
these lengths, including residue degrees, as one sees by filtering by
residue fields. Invertibility forces every length to vanish. This
extends the flag itself and gives the prescribed maps, by equality at
the generic point. The trait criterion for the locally closed graph
proves affineness.

For a general model use a closed faithful embedding of the model as
above, with the weight flag of the defining cocharacter. Over the
reductive open set the further condition of membership on linear flags
with graded identifications is closed, by the embedding of parabolic
flags and the closed embedding of the Levi subgroup. Impose these
equations on sections by clearing fixed denominators. At the
exceptional discs work in frames adapted to the prescribed reduction.
On the linear big cell the opposite radical and Levi factors of the
model are closed in the linear ones, by the limit criteria for
cocharacters, and their generic equations extend by schematic density.
The product of the opposite radical, the Levi subgroup and the radical
of the model is open at the prescribed frames, by the decomposition of
the Lie algebra into weights and the triviality of the opposite
intersection. Thus these coordinates give reductions of the model
itself also at the discs. This proves that the morphism is affine.

The smooth stack of framed parabolic bundles in the given degrees has
dimension $-r+O(1)$, by Riemann--Roch for its Lie bundle with the level
subtracted. Both target stacks have dimensions bounded independently of
the degree, by the calculation of the adjoint determinant. Pulling back
to a fixed point of a smooth stack of dimension $c$ costs at most $c$ in
a perverse lower bound. Indeed, a smooth atlas of relative dimension $e$
improves the bound by $e$ on unshifted pullback, and cutting out the
lifted point costs at most $c+e$, by local equations, since each single
equation costs at most one, by the localization triangle and affine
vanishing on the open set. Hence the constant complex on this affine
fiber has perverse lower bound $-r-O(1)$. Artin's vanishing theorem
\cite[Th\'eor\`eme 4.1.1]{iisBBD} and Verdier duality, which make
compactly supported direct image along an affine morphism left
t-exact, give the same lower bound in cohomological degrees.

Refine the flag by the high parabolic subgroup of $B'$ and prescribe the
smaller Levi bundle. This changes $r$ to $r+b$. Lifting the
identification back to one with $B'$ that respects its high reduction
takes an affine tower of dimension $b+O(1)$, by the preceding vanishing.
Conversely the original flag gives this refinement by transport. Thus
the loss of $b$ is accompanied by the compact degree $2b+O(1)$, which
proves \eqref{iis:flagbound}.
\space

\emph{The two-ended estimate.}
We calculate compact integrals before dividing out any automorphisms of
the endpoints. Write $f$ for the local conditions on an isomorphism from
the second bundle to the first: the Satake sheaf at $x$, a regular
isomorphism elsewhere, and a prescribed value along $D$ in the frames.
Inversion can be absorbed by dualizing the representation at $x$. For
two parabolic subgroups of $G$ with common Levi subgroup $H$ and
respective unipotent radicals $V_1,V_2$, put
\[
  X_0=V_1\cap V_2^-,\qquad \delta=\det\Lie V_2,\qquad
  K(h)=\int_{X_0\times V_2}f(u h v)\,du\,dv .
\]
We call $K$ the \emph{integrand} on $H$. This notation uses Laurent
coordinates at the disc and compact integration. The full regular
lattice has degree zero, also when a level is imposed inside the test.
Thus $l$ regular jet coordinates shift their integral by $[2l]$, with its
Tate normalization, and a lattice enlargement of length $a$ contributes
degree $2a$. In a substitution $u=Tv$, removing the change from the
integral in $v$ contributes degree $-2\operatorname{val}\det T$ to the
result for the integral in $u$. This follows by comparison with a
smaller lattice contained in both. In families one may take a
sufficiently small common twist mapping into both lattices. The
resulting finite quotients are flat, by fiberwise injectivity on the
curve, so their total ranks are the degrees of the determinants, with
no restriction on jumping elementary divisors. We use this rule in the
graded vector quotients of the radicals. Triangular translations and
changes of ordering give the compact affine trace with no shift.

For fixed framed $H$-bundles $A_1,A_2$, integrate the product of the
integrands $K$ over the rational isomorphisms $h:A_2\dashrightarrow
A_1$, and denote the result by $I_K(A_1,A_2)$. Put
\[
 d_0=\deg\delta(A_1)-\deg\delta(A_2),\qquad
 d_i=\nu(A_i)\quad (i=1,2).
\]
We shall prove
\begin{equation}\label{iis:twoends}
           I_K(A_1,A_2)\in D^{\ge d_0+d_1+d_2-O(1)}
\end{equation}
by induction on the dimension of $H$. The induction step, below, passes
to a Levi subgroup of smaller dimension; the terminal case is the
estimate $d_0-O(1)$ for ends that are bounded modulo central twists,
proved afterwards. For $G=H$ the integrand is $f$ itself.

We first make these integrals finite. For the parabolic subgroup with
radical $V_2$ use the opposite cell, with coordinates in $V_2^-$, $H$
and $V_2$. The determinant of the inclusion into $\Lie G$ of the Lie
algebra of $V_2^-$ and of the transported Lie algebra of the parabolic
subgroup, divided by its value at the identity, is $\delta(h)$ on
$uhv$; this follows from the unipotent determinants and the action on
the parabolic subgroup. Its nonvanishing characterizes that cell on the
reductive locus, by the Bruhat decomposition: in any other position some
root space of the first radical lies in the other parabolic subgroup.
The determinant is regular also on the model, by the decomposition under
the cocharacter. The inverse coordinate maps on the generic cell
therefore have poles bounded by fixed multiples of this determinant,
with fixed additional denominators at the exceptional points, obtained
by clearing a uniformizer in their expressions. Its order away from $x$
is nonnegative, and its pole at $x$ is bounded for a fixed
representation. Thus its zero divisor, after the allowance for the leg
is added, has fixed degree and is a relative effective divisor. In the
case $V_2=1$ the original bound at the leg suffices. We obtain bounds on
$u,v,h,h^{-1}$ by multiples of this divisor plus fixed poles and the
allowance for the leg. Outside these supports an integral $h$ gives the
unit integral, since the inverse on the cell gives integral radicals.
The same reasoning applies to every refined pair, so no extra bounds on
the residual isomorphisms need to be imposed. Use finite Laurent jets in
these boxes. Increasing the truncation orders adds affine factors with
their compensating shifts, and a larger box of poles gives the same
result, by closed support. This defines the products and the changes of
variables over the moving divisors, with the original coefficient by
pullback.

\emph{The induction step, with the stabilizer retained.}
Suppose that at least one endpoint has a proper high parabolic subgroup
$P_i=M_iN_i$ in $H$. Choose the high splittings, and write $F_i$ for
the Levi bundles. Separate the generic double coset, transporting the
second system by its shortest representative as above. In $H$ put
\[
 L=M_1\cap M_2,\quad R_i=M_i\cap P_{3-i},\quad
 Q_i=R_i N_i,\quad U_R=\operatorname{rad}_u R_1,\quad
 U_S=\operatorname{rad}_u R_2 .
\]
The $R_i$ are parabolic subgroups with Levi subgroup $L$. Put
$C_1'=N_1\cap N_2$ and $X_1=N_1\cap N_2^-$ in this calculation. Sorting
the roots by the signs of the two defining cocharacters gives
coordinates by multiplication:
\[
 \begin{array}{c|l}
 N_1& X_1,U_S,C_1'\\
 N_2& X_1^-,U_R,C_1'\\
 \operatorname{rad}_u Q_1&X_1,C_1',U_R,U_S\\
 \operatorname{rad}_u Q_2&X_1^-,C_1',U_R,U_S .
 \end{array}
\]
In particular $U_S\subset N_1$, $U_R\subset N_2$ and $\dim L<\dim H$.
The residual datum of the generic cell consists of $R_i$-flags of the
$F_i$, with Levi bundles $B_i$, and a rational isomorphism
$h:B_2\dashrightarrow B_1$, since the stabilizer after projection to the
Levi subgroups is $(U_R\times U_S)\rtimes L_{\rm diag}$. Separate the
degrees of the flags, and extend the flags by the saturation argument.
One may prescribe their level frames first and integrate over them
afterwards, over spaces of bounded dimension.

Write $x_i,c_i,r_i,s_i$ for the degrees on $B_i$ of the determinants of
the Lie algebras of $X_1,C_1',U_R,U_S$. Up to the bounded constants of
lattice transport,
\[
\begin{gathered}
  d_1=x_1+c_1+s_1,\qquad d_2=-x_2+c_2+r_2,\\
  d'_0=d_0+(-x_1+c_1+r_1+s_1)-(-x_2+c_2+r_2+s_2),
\end{gathered}
\]
where $d'_0$ is the number $d_0$ for the refined pair, with radicals
$V_i\operatorname{rad}_u Q_i$. We claim that integrating out the
remaining orbit variables gives the integrand of the refined pair on
$h$, with a contribution to the degree of
\begin{equation}\label{iis:orbitsum}
              2(d_1+d_2-c_1-s_1+s_2)+O(1).
\end{equation}

To prove the claim, choose rational lifts of the Levi flags, regular
away from an auxiliary divisor, using the vector filtrations on its
affine complement. The lifts give a base point $g_0$ of the orbit over
$h$. Its points are $n_1g_0n_2$, with $n_i$ in the radical bundles for
the $F_i$, and its presentation has the symmetry
\[
       (n_1,n_2)\longmapsto
           (n_1 c,\ g_0^{-1}c^{-1}g_0n_2).
\]
The first stabilizer bundle is $C_1'$ twisted by the first flag, since
$R_1$ normalizes $C_1'$. Filter it by the positive central grading of
$N_1$; its graded degrees add up to $c_1$.

Use a bounding divisor $\Delta'$ that contains the leg, the level and the
auxiliary poles. In adapted frames separate the last $C_1'$-coordinate
of $n_1$. Allow the pole $ap'\Delta'$ in grade $a$ of this coordinate,
and let $b$ be the resulting sum of lengths weighted by ranks.
Homogeneity gives a group lattice, preserved by the changes of frame of
the first flag. Take $p'$ large enough for $H^1$ of all its graded
bundles to vanish. These local conditions select a torsor of lifts under
the enlarged bundle. Indeed, in the ordered coordinates a lift with last
coordinate one has bounded poles, by the inverse on the refined cell and
the bounds on $h^{\pm1}$. On changing the adapted lift, the change in the
last coordinate is a translation of bounded order, absorbed by
increasing $p'$. The changes of the other flag lift by $U_R$ and $U_S$
are absorbed in the opposite radicals. Thus the local torsors glue,
also over a moving divisor, by the same polynomial comparisons with
poles. The global lifts form an affine tower of rank
$c_1+(1-g)\dim C_1'+b$, where $g$ is the genus, by cohomology and base
change and Riemann--Roch. We must divide the compact integral over the
two independent sections by this affine integral. No vanishing is
needed for the original stabilizer.

To compare the two independent sections with the Laurent jets, allow
boxes of poles proportional to the positive grades in each $N_i$. Choose
truncation orders decreasing sufficiently fast with increasing grade, so
that an error in an earlier coordinate, multiplied by any of the
intervening bounded polynomials, is invisible in every later coordinate.
Add regular jets trivial along $D$ up to a common higher order; they act
by left multiplication on $n_1$ and by right multiplication on $n_2$.
The integrand is invariant under these changes, by level equivariance
and the lifted condition on the stabilizer, after increasing the last
lattice as above before computing ranks. Multiplication followed by
truncation onto the independent Laurent jets is an affine tower. In
grade $a$ the map is addition of the section and the regular jet plus
the fixed earlier polynomial. It is surjective, since $H^1$ of the
original grade twisted by $-D$ vanishes. For a grade of rank $r'$ and
degree $e$, with allowed length of poles $l$ and regular truncation
length $t'$, the rank of global sections is $e+(1-g)r'+lr'$, and the
rank of the target is $(l+t')r'$. Subtract the rank of the added regular
jets and restore the normalized regular volume $2t'r'$ in the compact
degree; this leaves $2(e+(1-g)r')$. Summing gives $2(d_1+d_2)+O(1)$.

In the local integrals translate the last $C_1'$-coordinate into the
second variable. Its enlarged lattice gives degree $2b$, which cancels
the enlargement in the rank of the global lifts. For $s\in U_S$ to the
left of $h$ substitute $s=hqh^{-1}$, so that $q$ occurs on the right;
this contributes $-2(s_1-s_2)$, by the rule for determinants. The
crossing list is now $X_0,X_1$, and the list on the right is
$(\operatorname{rad}_u Q_2)V_2$, since the nonzero signs are unchanged
and the part where both signs vanish has just been refined. Dividing by
the affine tower of lifts contributes $-2(c_1+b)+O(1)$. This proves
\eqref{iis:orbitsum}. All changes were affine traces and comparisons of
lattices, compatible with base change in $h$ and in the frames. For
prescribed level values the new integrand on $h$ is therefore
independent of the two flags.

Stratify the $B_i$ by their high reductions, with radical degrees $b_i$,
and take their splittings and charts of the bounded families. Removing
an affine torsor of rank $a$ costs $2a$ in a lower bound. For a framing
torsor under a fixed connected smooth group the loss is at most twice
its dimension, since translation acts trivially on compact cohomology
and the first nonzero degrees of base and fiber survive in the compact
Leray spectral sequence, by minimality. These arguments are applied on
pieces of finite type with bounded cohomology, using vector towers and
frame torsors under general linear groups of bounded rank on the bounded
families. At fixed $B_i$ the two flag integrals separate from the new
integrand, by the relative comparison just proved. By
\eqref{iis:flagbound}, the K\"unneth formula and induction for $L$, the
lower bound is the sum
\[
 \begin{aligned}
 &2(d_1+d_2-c_1-s_1+s_2)\\
 &\quad{}-r_1+b_1-s_2+b_2\\
 &\quad{}+d'_0+b_1+b_2-2b_1-2b_2-O(1)
                  =d_0+d_1+d_2-O(1),
 \end{aligned}
\]
where the first line is \eqref{iis:orbitsum}, the second comes from the
two flag integrals, and the third from the induction hypothesis for the
refined pair and the removal of the two splitting torsors. Integration
over the remaining parameter schemes preserves the lower bound, by
compact base change, and successive compact localization costs nothing
on each stratum. This proves the induction step, with errors bounded in
terms of the finite list of common Levi subgroups.
\space

\emph{The terminal case: a gallery of chambers.}
It remains to prove \eqref{iis:twoends} in the terminal case, when
neither end has a proper high parabolic subgroup, that is, the estimate
$I_K(A_1,A_2)\in D^{\ge d_0-O(1)}$ for the integral of the integrands
$K$ of \eqref{iis:twoends}, for ends that are bounded
modulo central twists. We pass from the first parabolic to the
second through a gallery of chambers, one wall at a time. Each
crossing is a problem in a Levi subgroup containing $H$ whose
invariant center is one dimension smaller; its pairs of
reductions form a smooth space whose dimension is the degree of
a divisor, and \eqref{iis:gallerydegree} below shows how these
degrees add up to the degree $d$ of the divisor of $\delta(h)$
away from $x$. The leg $x$ carries the remaining degree $d_0-d$.

Put $Y'=X-\{x\}$; thus $D\subset Y'$. In the real vector space
of central cocharacters of $H$ invariant under geometric
monodromy, join the chambers of the two parabolics by a generic
segment. It crosses each separating wall once, and proportional
roots cross together. Index the crossings by $1,\ldots,m'$. Let
$V^{(j)}$ be the radical after the $j$-th crossing, so that
$V^{(0)}=V_1$ and $V^{(m')}=V_2$, put
$\delta_j=\det\Lie V^{(j)}$, so that $\delta_{m'}=\delta$, and let
$G_j$ be the Levi subgroup containing $H$ attached to the $j$-th
wall. Inside $G_j$ let $X_j$ and $Y_j$ be the radicals of the old
and of the new parabolic with Levi $H$; they are opposite. Put
$\chi_j=\det\Lie X_j$. In additive notation for characters,
\[
  \delta_j-\delta_{j-1}=-2\chi_j,\qquad
  \delta_j+\chi_j\ \text{extends to }G_j,\qquad
  X_0=X_1\cdots X_{m'} .
\]
Indeed the radical common to the old and the new parabolic is
normalized by $G_j$, so that its determinant $\delta_j+\chi_j$
extends to $G_j$, and the root lists of the crossings multiply to
the inversion group $X_0$ in the triangular coordinates above.
The symbols $X_j,Y_j,G_j,\delta_j,\chi_j$ refer to this chamber
sequence only.

For the $j$-th crossing consider a $\mathcal G_j$-bundle with
reductions to the old and to the new parabolic, transverse at
$x$, whose first Levi bundle is identified with a given $A'$.
Write $A''$ for the second Levi bundle and
$h_j\colon A''\dashrightarrow A'$ for the resulting rational map.
In adapted frames the transition is generically $k_j=ah_jb$ with
$a\in X_j$ and $b\in Y_j$. For the common bundle $\mathcal E_j$
consider the map
\[
 \Lie(\mathcal X_j)_{\rm first}\oplus
       \Lie(\mathcal H\mathcal Y_j)_{\rm second}
     \longrightarrow\operatorname{ad}(\mathcal E_j),
      \qquad(u,v)\longmapsto u-\Ad(k_j)v .
\]
By the cell calculation of the two-ended estimate, its
determinant divided by its value at $1$ is $(-\chi_j)(h_j)$.
Its zero divisor $B_j$ is therefore a relative effective divisor
on $Y'$ of degree $d_j=\deg\chi_j(A'')-\deg\chi_j(A')$, and the
map is injective with torsion cokernel of length $d_j$. Placed in
degrees $-1$ and $0$, this two-term complex computes, by global
sections, the relative deformations of the pair with the first
Levi bundle fixed. Indeed, lift the two reduction transitions and
compare their images in the common bundle on overlaps; the first
transition varies only in its radical, since its Levi bundle is
identified, which gives the displayed difference, and generic
transversality leaves no automorphisms. Hence the space of such
pairs is smooth of dimension $d_j$ before the divisor is fixed.

The characters of $G_j$ have order zero on $h_j$. By the wall
construction and averaging, the invariant centers of $H$ and of
$G_j$ differ by one dimension, so that modulo these characters the
order on $h_j$ of any invariant rational character is a rational
multiple of the order of $-\chi_j$. For $\delta$ this multiple
$c_j$ is positive: pair with a coroot of $G_j$ outside $H$ on the
new positive side, which stays positive in the last chamber.
Hence, for the composite $h=h_1\cdots h_{m'}$,
\begin{equation}\label{iis:gallerydegree}
 B'=\operatorname{div}_{Y'}\delta(h)=\sum_j c_j B_j,
 \qquad
 d=\deg B'=\sum_j d_j-
           2\sum_{i<j}\deg\operatorname{div}_{Y'}\chi_j(h_i).
\end{equation}
The second equality follows from
$\delta=(\delta_i+\chi_i)-\chi_i-2\sum_{j>i}\chi_j$, since
$\delta_i+\chi_i$ has order zero on $h_i$. The first bounds every
step divisor $B_j$ by a fixed multiple of the total divisor, and
so leaves finitely many possible step degrees for fixed $d$.

The map from the space of pairs to the modification, with $B_j$
retained, is affine. Over a representative of the modification,
use the relative discs along $B_j+D$. There the pair is
\[
 \mathcal X_j(\mathcal O)\backslash
   \{(a,b):a h_j b\in\mathcal G_j(\mathcal O)\}
                  /\mathcal Y_j(\mathcal O):
\]
glue the two adapted reductions to the common Levi subgroup, which
splits off this divisor; changing the adapted frames gives exactly
these quotients. The condition that the character modification
equals the line modification given by $B_j$ is closed, by
separatedness. For the radical variables use the pole bounds from
the inverse of the cell, including the fixed denominators on $D$.
In homogeneous boxes the regular quotients are successive
principal parts: split the finite free projections onto principal
parts locally, and eliminate the regular coordinates in increasing
grade. The remaining integrality condition is closed, by a matrix
embedding and the bounds on the inverse, and the model equations
extend by schematic density. This proves affineness, also in
families in which $B_j$ meets $D$. With level frames use the two
regular subgroups trivial on $D$; the extra residues and the
intermediate Levi frames give smooth affine torsors of bounded
dimension.

We check that the compact integral is computed by these pairs,
including the correction term in \eqref{iis:gallerydegree}. Write
the crossing element as $x_1\cdots x_{m'}$ in the ordered
coordinates, and treat the factors one at a time, starting from
the identity. Write the product of the preceding factors in
Iwasawa form $ktn$ with $k$ integral, $t\in H$ and
$n\in V^{(j-1)}$. Project $n$ onto the wall factor $n_0\in X_j$,
put $a=t(n_0 x_j)t^{-1}$ and write in $G_j$
\[
 a=k_j m_j b_j^{-1},\qquad h_j=m_j^{-1},
           \qquad b=m_j b_j m_j^{-1}\in Y_j .
\]
Then $a h_j b=k_j$, and the new prefix has compact factor $kk_j$
and Levi factor $m_jt=(h_1\cdots h_j)^{-1}$, since the common
radical is normalized by $G_j$. The final Levi equality is
obtained by the choice of the last frame. Translate the last
radical variable to an integral one, keeping its residue $n_D$.
The only level condition is then
\[
                      k_1\cdots k_{m'} n_D=g_D
\]
in the prescribed frames. For fixed $a$ the extended flag
determines the Levi lattice, and for a fixed representative, $b$
varies over one right coset of the regular group; the higher
integral lifts therefore disappear by the normalized affine trace.
Changes of frame of the prefix are translations, or integral
changes of frame in the subsequent steps, and the bounded level
torsors may be kept to the end. For the empty sequence use the
integral Levi isomorphism and the final residue directly.

To carry out this calculation over the parameter spaces, take the
split lattice of \eqref{iis:modellattice} and a sufficiently
divisible multiple of $-\chi_j$ on the parabolic line of $HY_j$
that gives a projective flag embedding. In the changed coordinates
the image of its generator under $a$ has extremal coefficient one,
and its image under the integral element $k_j$ is primitive. By
the formula for $m_j$, the minimum valuation of the vector for $a$
is therefore the negative of that multiple of the pulled-back
defect order. Clear its poles by a fixed multiple of the bounding
divisor. A common zero divisor of degree at least $e$ is detected
on the proper incidence of those subdivisors of degree $e$ of the
clearing divisor on which the vector vanishes; this uses finite
jets, and the extremal coefficient bounds the common divisor. At
exact degree keep the unique subdivisor, up to universal
homeomorphism; dividing by it gives the split saturated flag on
the family, whose extension to the model was proved after
\eqref{iis:modellattice}. Lift the parabolic frames on
sufficiently large thickenings, by smoothness. This is a
successive localization by the step degrees. Conversely a pair as
above gives exactly the same saturated flag and degree, so that no
exceptional support and no diagonal has to be excised. The
changes of variables are triangular in reverse order, and the
change from $x_j$ to $a$ contributes
$2\deg\operatorname{div}_{Y'}\chi_j(t)$. By the rule for quotients
of lattices these contributions add up to the last term of
\eqref{iis:gallerydegree}. This identifies the compact images
relative to the modifications and the divisors.

\emph{Composition with the divisors retained.}
The chain of pairs, with the indicated frames, is smooth of
dimension $\sum_j d_j+O(1)$. Adding the final residue and imposing
the level equation costs a bounded amount in the perverse lower
bound, since it is the pullback of a point of the fixed smooth
group $\mathcal G(D)$. By the preceding description, successively
in the adapted frames, the map to the chain of modifications with
the individual divisors and the last frame retained is affine. Its
compact image $Q'$, shifted by $[\sum_j d_j]$, therefore lies in
perverse degrees $\ge -O(1)$, by Artin's vanishing theorem
\cite[Th\'eor\`eme 4.1.1]{iisBBD} and Verdier duality, which make
compactly supported direct image along an affine morphism left
t-exact.

The composition of the bounded charts is proper. Indeed, take
closed bounds on the matrices and their inverses along the
relative divisors, including $D$; the linear lattice presentations
are of finite type. The extra reduction for the group model that
agrees with the given one off the divisor is unique, by
separatedness, and of finite type, by
\cite[Proposition 2.2 and Theorem 2.6]{iiaARH}, the equality on
the complement being imposed by clearing poles. The matrix and its
inverse give separatedness, and the bounds are closed inside larger
bounds. For existence on a trait, take a finite extension that
separates the generic support into rational sections, whose
special values may coincide. Decompose a generic modification at
its distinct generic positions and extend the pieces successively
by \cite[Theorem 1.19(ii)]{iisRiG}. For a varying input bundle,
choose frames on the formal neighborhood after henselian base
change and glue back. The composite has some bound locally, by
clearing denominators, and it satisfies the prescribed bounds by
closedness. This proves properness of the bounded spaces, and then
of the composition, by applying it to the successive steps over
the divisor base and using that the target is separated. The last
frame is a base change from that target.

\emph{The dimension estimate with level.} Over fixed divisors let
$l$ be the sum of the dimensions of the orbits of the steps under
the positive loop groups of the full model, and $t$ the dimension
of the total orbit. On these strata the fibers of the composition
have dimension at most $(l-t)/2$, by \cite[Proposition 4.1]{iisALRR}
at special parahorics, the intermediate orbit dimensions canceling
in the sum over the support. The perverse lower bound for $Q'$,
which includes the preceding shift, says that the nonzero locus of
$\mathcal H^q(\mathbb D Q')$ has dimension at most $-q+O(1)$. We
claim that wherever this locus meets a fixed relative position of
the steps, its part in that position in the fiber over the
divisors has dimension at least $l-O(1)$, before the total
position is imposed. Indeed, frame the successive bundles on
sufficiently large thickenings of the sum of the divisors and $D$.
The jet groups, and their kernels of restriction to $D$, are
smooth over the base, by lifting on finite flat schemes with the
lift along $D$ prescribed first; the codimension of each kernel is
at most $\dim\mathcal H(D)$. In the framed product the left action
of such a kernel changes the first radical by regular conjugation
and multiplies the modification on the left, preserving all
residues; the output frame is transported to the next step, where
it varies independently. These equivariances of the compact images
preserve the nonzero loci on the dual, by smooth duality. After
the chart frames are forgotten, each factor can therefore be moved
successively through its kernel orbit, and the number of steps is
bounded by the root system. This proves the claim on the ambient
dual, before any restriction to a collision stratum.

Stratify the divisor parameters by support patterns and relative
positions. The projection of the nonzero locus to these parameters
has dimension at most $-q-l+O(1)$, so its image in a total position
of dimension $t$ has dimension at most $-q-l+t+O(1)$, and the
cohomology of its fibers contributes only in degrees
$i\le l-t+O(1)$. The Leray spectral sequence of the composition
therefore gives support dimension $\le-(q+i)+O(1)$ for the image of
the dual, and by proper duality the perverse lower bound is
preserved. Undo the shift and add the change of measure in
\eqref{iis:gallerydegree}: the moving compact image with the
divisors retained has perverse lower bound $d-O(1)$.

\emph{The leg and the terminal integral.}
At the split leg $x$ take the component with
$d_x=\operatorname{val}_x\delta(h)$. By the inverse of the cell,
its spherical complex $K_x$ on the affine Grassmannian of $H$ has
bounded support. We claim
\[
           K_x[d_x]\in{}^pD^{\ge-|\Phi_G^+|}.
\]
Take a Borel subgroup of $H$ and refine the two parabolics by it.
The unshifted compact weight integral of $K_x$ at $\nu$ integrates
$K_x(t^\nu u)$ over the positive radical, the right stabilizing
lattice having volume one. By Fubini this is the torus calculation
for the two resulting Borel subgroups: the old crossing list is
unchanged, and the two right radicals give the final positive
radical. Use here a reduced sequence of walls for the absolute
root system. For one step, the left variable modulo the regular
group is a point in pole order zero and
$\mathbb G_m\times\mathbb A^{n-1}$ in pole order $n>0$, which
contributes degree at least $2n-1$. In the rank-one subgroup, the
column with entries $a,1$, for the opposite coordinate $a$, becomes
primitive after multiplication by the $n$-th power of a
uniformizer. Completing it to an integral matrix of determinant
one shows that the new valuation of $h_j$ is $n$ times the coroot
with the new positive sign; in particular its degree for the
determinant of the new Borel radical is $2n$. This calculation
descends from $\mathrm{SL}_2$ along the root homomorphism, and so
also covers coroots that are not primitive in the cocharacter
lattice.

Remove the compact prefix by spherical equivariance and translate
the last radical. By the exactness of the normalized constant term
to the torus \cite[Proposition 4.6]{iisALRR}, the final compact
weight integral of the original perverse sheaf is concentrated in
degree $\langle2\rho_{\rm last},\nu_f\rangle$, where
$\nu_f=\nu-\sum_j\operatorname{val}(h_j)$, the half sum
$\rho_{\rm last}$ is formed with the last Borel subgroup, and the
unshifted integral is taken in the positive degree convention of
the right lattice. Only finitely many step orders contribute,
since the last weight set is finite and the crossed coroots are
positive in the last chamber. The correction term in
\eqref{iis:gallerydegree}, on this disc, shows that the linear
degree contributions add up to
$\langle2\rho_{\rm last},\nu\rangle=d_x+\langle2\rho_H,\nu\rangle$,
with a loss of at most one unit per positive root. The claim
follows, since the normalized weight functors are exact and
conservative on bounded spherical complexes, by the same
proposition.

For the two prescribed ends, separate the order at $x$ by
successive localization, after adding the fixed pole allowance.
Then $d+d_x=d_0$, with finitely many terms, since $d\ge0$ and
$d_x$ is bounded below for the given spherical support. On
disjoint supports use the exterior product of the moving
calculation and the leg calculation. Prescribing the final framed
bundle with its identification costs at most the fixed dimension
of the smooth stack of such Levi bundles, by the atlas argument for
\eqref{iis:flagbound}. The remaining ambient space is affine over
the affine base $\prod_j\operatorname{Sym}^{d_j}(Y')$: use the
section schemes of the matrices between the fixed associated
bundles, and of their inverses, with poles bounded by a multiple of
the divisors plus the fixed allowances; the product and model
equations are closed after clearing poles, by schematic density of
the complement. These larger affine bounds may be used because the
bounded composition with the individual divisors retained is
proper into them. The leg degree is a condition on the components
of the disjoint modification, imposed before the second bundle is
prescribed, so that no open condition on collisions remains.
Compact affine vanishing now gives
\[
                     I_K(A_1,A_2)\in D^{\ge d_0-O(1)} .
\]
Remove the auxiliary connected frame torsors by the compact Leray
argument of the induction step. This proves the terminal case
and completes the induction for \eqref{iis:twoends}.

\emph{Proof of \eqref{iis:ordinarybound}.} Take $H=G$ on the
Frobenius graph. The two high degrees then agree up to a bounded
amount, $d_1=d_2+O(1)$, by the compatible choices of thresholds and
lattices. Take a splitting at the first end and a framed chart of
the bounded residual family after a central twist; its return is
then prescribed, together with its level matrix. On each geometric
fiber \eqref{iis:twoends} gives the lower bound $d_1+d_2-O(1)$.
Integrate over the remaining parameter schemes, and remove the
splitting torsor of the first end, the only one, at cost
$2d_1+O(1)$, and the bounded frames at bounded cost. The result is
bounded below by $d_2-d_1-O(1)=-O(1)$, uniformly, and localization
over the instability strata proves \eqref{iis:ordinarybound}.
Throughout, the flags were descended from the splitting curve and
the integral was computed on the original curve. Finally, the
compact union, the finite rational level retracts, a fixed number
of scalar Koszul cones and the fixed projective summands preserve
a common lower bound in cohomological degrees. This completes
Step~1.
\space

\emph{Step 2. Restriction, the open orbit and the old places.}
This step imposes the orbit conditions at the old places of $P$,
together with the incidence augmentation to the hyperspecial source at
the additional good place $o$, and computes the resulting algebra and
module near the reference point. The first-order calculation is the
localization sequence for $H^1$ of the adjoint local system. Weights
separate its terms, and the outcome is the presentation
\eqref{iis:middlering}, in which only the middle cohomology in weight one and the excess at
the additional good place survive.

First we remove the fixed connected center. Its degree logarithms
vanish on the original finite covariants, by the calculation with
levels and the central lattice in Step~6 of the proof of
Proposition~\ref{iia:matrix}, and on a finite Koszul test object
they act nilpotently, by its finite filtration by columns. On
differentiation, the characters of the abelianization evaluated on
a split return span the dual of the fixed central Lie algebra, by
the central isogeny and finite averaging on weights. Divide them by
their reference values, take their finite logarithms and divide by
the degree of the return. This expresses the central part of the
arrow through stationary matrix entries, and multiplication by its
inverse exponential corrects the matrix entries on all
representations at once. The orbit test objects on the negative
chart are extended from the derived Lie factor; by adjunction they
act through restriction of scalars on the target and impose no
Koszul equation on the central variables. The finite central
projection is kept unchanged. From now on $C$ and $A$ are the
reduced group and algebra of the proposition, and $\xi$ denotes the
arrow.

\emph{The transverse completion.} Equivariant maps out of finite
representations do not distinguish the topology of the invariant
base $B$ from the topology defined by the entries of the arrow. For
a finite equivariant $A$-module $M$ and a finite-dimensional
representation $P'$ of $C$,
\[
  \Hom_C(P',M)=\lim_r\Hom_C(P',M/(\xi)^r M).
\]
Indeed, cover $M$ by $A\otimes E'$ with $E'$ finite, and take
$C_0$-covariants first. On the free module these are extended from
the polynomial covariants, by flatness, and the polynomial
covariants are finite over the invariant base, by reductive finite
generation applied with the auxiliary representation placed in
degree one. Choose homogeneous generators, of degrees at most $c$.
A polynomial covariant of degree $\ge r$ has invariant coefficients
of degrees $\ge r-c$, and so lies in arbitrarily high powers of the
positive invariant ideal as $r$ grows; conversely, powers of the
invariant ideal lie in the corresponding powers of the ideal of the
entries. Now put $I=(\xi)$ and $\mathfrak m=\mathfrak m_B$, and write
$\mathrm{Cov}(M')=\Hom_{C_0}(P',M')$ for an equivariant $A$-module
$M'$. The free calculation just made gives, for each $q$ and all
sufficiently large $r$,
\[
 \mathrm{Cov}(I^r(A\otimes E'))\subset
               \mathfrak m^q\,\mathrm{Cov}(A\otimes E').
\]
The equivariant surjection $A\otimes E'\to M$ maps
$I^r(A\otimes E')$ onto $I^rM$, and $\mathrm{Cov}$ is exact, since
$C_0$ is reductive. Hence, for each $q$ and all sufficiently large
$r$,
\[
 \mathrm{Cov}(I^rM)\subset\mathfrak m^q\,\mathrm{Cov}(M),
 \qquad\text{while}\qquad
 \mathfrak m^q\,\mathrm{Cov}(M)\subset\mathrm{Cov}(I^qM),
\]
the second inclusion because $\mathfrak mA\subset I$. Thus the two
filtrations of $\mathrm{Cov}(M)$ are cofinal. The module
$\mathrm{Cov}(M)$ is a quotient of $\mathrm{Cov}(A\otimes E')$, hence
finite over the complete ring $B$, and
$\mathrm{Cov}(M/I^rM)=\mathrm{Cov}(M)/\mathrm{Cov}(I^rM)$ by
exactness. Passing to the inverse limit and then taking the
invariants of the finite group $C/C_0$ proves the
formula. For a bounded-above complex with cohomology finite in each
degree, use finite equivariant resolutions from above and flatness
of completion on the terms. In particular, evaluation on the full
formal neighborhood detects isomorphisms of the finite diagrams
used below.

In a finite polynomial and exterior chart over $A$ with positive
generator weights, each weight involves only finitely many
monomials. Equivariant coordinate formulas, differentials and the
homotopies on generators therefore descend from the full
completion. The same holds for finite coherent cohomology in each
degree over the polynomial chart, since in each degree the
generator weights are bounded below. For maps out of free algebras
of equations use the formula on the coefficients and on the
homotopies to zero of the equations, successively, or on finite
free resolutions in a given range. Consequently we may work in
formal frames for the finite sources. A change to a local
semisimple frame lifts equivariantly from the reference point, by
smoothness and exact invariants on the successive tangent torsors,
and transports the whole local diagram with it. The complement of
the orbit chart in the coarse resolution gives zero after pullback
if it is supported on the smaller orbits: it misses the reference
point, hence vanishes on the full completion, and the preceding
criterion applies degree by degree to its pullback by a
bounded-above resolution with finite terms. These statements
concern the source algebras, before $\Hom$ into $W_f$ is applied;
the module $W_f$ itself is not completed in all the entries.

\emph{Linear restriction.} We identify the first variation of the
restriction maps. Put $\mathcal A_\sigma=\Ad\sigma_\psi$ and
$j\colon\bar Y\hookrightarrow\bar X$, where $\bar X$ is the complete
geometric curve. Before the closing equations are imposed, the
tangent space of the generators in \eqref{iis:affine} is
$H^1(\bar Y,\mathcal A_{\sigma,<0})$. At a puncture, restriction on
this space is restriction of cocycles to geometric inertia. Indeed,
after averaging over finite inertia, the variation of the tame
logarithm modulo conjugation is the cokernel of the bracket with
that logarithm, with its tame twist: in translated coordinates the
differential of the exponential is the identity plus a polynomial
without constant term in the nilpotent bracket, and conjugation
changes the variation by a tangent to the orbit. Thus this cokernel
is the local $H^1$, and passing to a return frame does not change
the map. The homotopy in \eqref{iis:affine} restricts to its degree
homotopy, by the word comparison of Step~1, so that the first
variation is this map on \emph{both} terms of the return
difference.

We work throughout this calculation on the generalized eigenspaces of
eigenvalue one of the return.
On a cyclic list of geometric points over a place of $P$ of degree
$a$, projection to one point identifies this part with the
generalized eigenspace of eigenvalue one of the $a$-th power of the
return, and
the semisimple transport reconstructs the list. On differences the
successive transport equations can be eliminated, since
$(F^a-1)/(F-1)$ is a unit on that generalized eigenspace; passing
from a unipotent matrix to its logarithm again multiplies the
difference by a unit. The old normal tangents are now exactly those
of the local orbit calculation at the beginning of the proof. In
particular their weights are at most $-2$.

On this summand the localization sequence is
\[
\begin{split}
 0\longrightarrow H^1(\bar X,j_*\mathcal A_\sigma)
 &\longrightarrow H^1(\bar Y,\mathcal A_\sigma)
 \longrightarrow \bigoplus_{\bar v}H^1(I_{\bar v},\mathcal A_\sigma)\\
 &\longrightarrow H^2(\bar X,j_*\mathcal A_\sigma)
                    \longrightarrow0 .
\end{split}
\]
The boundary map from the additional good place alone is surjective,
since its dual is the restriction of global invariants, with the
twists, to a good stalk, which is injective. On the geometrically
constant isotypic part the arithmetic action is semisimple and the
top trace pairs the constant parts perfectly, and on a cyclic list
of points the boundary there is the boundary at one point times the
degree of the place. We can therefore choose an equivariant section
into the kernel of the further local logarithm $z_0$. Write $E$ for
the target of this boundary and $N_o^{\rm tan}$ for its kernel on
the good local summand. All these assertions hold in each weight.
The good local tangents have weight $-2$, by purity. On the
generalized eigenspace of eigenvalue one of the return, the middle
term $H^1(\bar X,j_*\mathcal A_\sigma)$ has
weight $-1$ for $m$, by middle purity: use
\cite[Theorem 3.3.1]{iiaWII} for the image of compact cohomology and
for its dual. Hence restriction to negative weights loses none of
these directions.

Write $N$ for the space of coordinates dual to the old normal
tangents together with $N_o^{\rm tan}$, and put
\[
  U_m=(\ker(1-F\mid H^1(\bar X,j_*\mathcal A_\sigma)))^\vee,
  \qquad
  V=(\operatorname{coker}(1-F\mid
               H^1(\bar X,j_*\mathcal A_\sigma)))^\vee .
\]
Thus $N$ has weights at least two, while $U_m$ and $V$ have weight
one. On the original chart take the images $n$ of these normal
coordinates, including the excess at the good place. By the
localization sequence and the section, they have independent linear
parts. Modulo these coordinates and the image of the transpose of
the Frobenius difference, the space of linear functions is exactly
$U_m$: the intersection of the two kernels on tangents is the fixed
part of the middle term, and off the generalized eigenspace of
eigenvalue one of the return the difference is invertible. Lift a basis $u$ of $U_m$, and complete
$n,u$ to coordinates by linear parts in the image of the transpose,
taking the boundaries $y=d\zeta$ as the remaining coordinates. All
splittings on finite representations can be made equivariant. The
linear determinants of equal weight are units on the invariant
completion, by their values at zero, and higher monomials involve
only smaller positive weights; inversion by induction on the weight
is therefore valid. In particular
\begin{equation}\label{iis:redundant}
 L\simeq \bar L\otimes\Lambda(Y_0[1]),\qquad
       \bar L=\operatorname{Kos}(n,u;W_f),
\end{equation}
where $Y_0$ is the list of the $y$-coordinates, all of positive
weight: subtract $\zeta$ from the Koszul partner of $y$. All normal
coordinates are kept among the $n$, even one that might itself be a
boundary.

\emph{The local resolutions.}
Write $B_{\rm old}$ for the joint negative incidence algebra at the
old places of $P$, $P_{\rm old}$ for the product of the coarse orbit
sources, and $R_U$ for the arithmetic algebra in the invariant
completion. After the old restrictions the algebra and the module
are
\[
 R_-=R_U\otimes^{\mathbf L}_{B_{\rm old}}P_{\rm old},
 \qquad
 W_-=R\underline{\Hom}_{B_{\rm old}}(P_{\rm old},W_f).
\]
Here the coarse algebra is the derived image of the structure sheaf
with its vector equations, and the module structure also follows by
writing the second expression as coinduction from $R_U$ to $R_-$.
On the orbit chart the normal equations of the vector field lie in
the normal ideal, since the field is tangent to the orbit. Choose a
tangent and normal frame there. If $\theta_i$ are normal equation
generators, a relative resolution imposing the orbit is
\begin{equation}\label{iis:relativepairs}
 d\theta_i=\sum_j Z_{ij}n_j,\qquad
 dp_i=n_i,\qquad
 dl_i=\theta_i-\sum_j Z_{ij}p_j ,
\end{equation}
where the coefficients $Z_{ij}$ have degree zero and the new
generators $p_i,l_i$ have degrees $-1,-2$ respectively and the
weights of the corresponding coordinates $n_i$. Indeed, after
$\theta$ is changed to $\theta-Zp$ the pairs with $l$ are
contractible, and the regular normal coordinates, together with
$p$, leave exactly the orbit with the remaining tangent equations;
filter by exterior length to allow their dependence on the normals.
All expressions are equivariant: they lift through multiplication
by the normal coordinates in successive formal orders, by exact
invariants for the global frame group. Pull this resolution back
with its entries on the chart. It imposes the old restrictions by
derived tensor product, and dually computes the internal $\Hom$
above. At the additional good place the incidence augmentation
$\mathcal B_{V_{\theta_o}}\to\mathcal S_o$ to the hyperspecial source
has the same resolution on the whole local list, by
Lemma~\ref{iia:koszul}.
There the local logarithm in the return frame is
$z=z_0+a_o\xi$, with $a_o$ the degree of the place, in the chosen
logarithmic convention: this holds on the degree family, and by
purity the semisimple return centralizer at a good place has only
weight zero in its Lie algebra, so that no positive coordinate can
occur in this formula.

We describe the remaining presentation before the variables of
weight one are cut. The tangent of the old pullback in the
geometric variables is the kernel of restriction to the old
normals, with the return difference. To check this as a complex,
linearize \eqref{iis:relativepairs}: this takes the fiber of the map
of difference complexes to the old normal spaces with their own
difference. The latter map is restriction on cocycles and their
paths, as proved above, and its geometric part is onto, so that it
leaves the difference on the kernel. The same calculation applies
along the whole formal arrow, since the geometric coefficients there
are unchanged and the return is multiplied by the commuting degree
action. In weight two the remaining map to the difference on the
good excess is an equivalence: its kernel is the middle term of
tangent weight $-2$, whose return difference is invertible by
purity, also over the formal arrow by the unit determinant test.
The projection to the complementary good summand $E$ is
nullhomotopic on the linear complex, by the boundary and its
splitting on the constant summand: the restriction to the good stalk
followed by the projected boundary vanishes on the kernel of the old
restrictions, and the same projection is a map on both terms of the
difference. In all weights other than one the remaining blocks are
invertible.

To pass from this tangent calculation to algebras, split off the
unit linear pairs in the differential at zero in the finite free
presentation, using the differentials themselves as coordinates; the
inverse exists by the triangular argument in positive weights. A
pair whose differential is an odd generator is removed by the same
change and the contraction of the free pair in characteristic zero.
Transversely only the degrees $0$ and $-1$ remain, since these are
the degrees of the remaining generator complex. In weight one take
the minimal presentation. In weight two keep the whole good excess
list, including its contractible pairs; these pairs may be adjoined
on the target and mapped identically, since maps from a free
contractible pair form a contractible space. On the minimal part the
linear restriction is invertible, by reduction at zero. Use the
images of the excess generators as coordinates, absorbing the terms
of smaller weight by the same triangular change; the differential on
them is then exactly the local one. Remove the nullhomotopic linear
component of the remaining good map by extending the linear homotopy
along this free excess factor. We obtain
\begin{equation}\label{iis:middlering}
 \begin{split}
 R_-&\simeq A[n_o,\theta_o]\otimes_A A[u,\eta],
 \qquad d\theta_o=z|_{N_o^{\rm tan}}n_o,\quad
 d\eta=\gamma(\xi)u,\qquad \gamma(0)=0,\\
 n_E&\longmapsto q(\xi,u),\qquad
 \theta_E\longmapsto b(\xi;u,\eta).
 \end{split}
\end{equation}
Here $n_o,\theta_o$ is the good excess list, $\eta$ is the list $V$
placed in degree $-1$, and $d\theta_o$ uses the matrix on coordinate
columns. By cohomological degree and weight two, the last two
expressions are quadratic in $u$ and bilinear in $u,\eta$
respectively. Similarly the differential in weight one is linear,
and its matrix vanishes at zero by minimality. The comparison uses
the linear restriction with its homotopies on the full frame, and
not the semisimplicity of the return on the middle cohomology.

\emph{The open subset at the good place.}
Let $\jmath\colon E^\vee\to V_o^\vee$ be dual to the good boundary,
where $V_o$ is the whole good tangent space on the cyclic list. By
the trace description, $\jmath$ is the global raising inclusion with
its degree scalar. In the augmentation resolution let $x_{\rm loc}$
be the polynomial operators dual to the generators of degree $-2$.
On cohomology the frame equations are
\[
 T_z x_{\rm loc}=\jmath e_0,\qquad
                 [\xi,e_0]=0,\qquad z^*x_{\rm loc}=0,
\]
with $e_0$ the global raising coordinate. The first is
Lemma~\ref{iia:positive} together with the matrix calculation of
\S\ref{iim:degrees}, the second is the infinitesimal return identity,
and the third is the local augmentation relation. For the last
identity use the commutator with the exterior derivative in
\eqref{iis:relativepairs}. The infinitesimal identity is obtained by
taking the logarithm of the degree part commuting with the raising
operator, after its prescribed scalar weight has been removed.

Choose the section $s\colon E\to\ker z_0$ so that
\[
                  s^* T_{z_0}^{-1}\jmath
                     \colon E^\vee\longrightarrow E^\vee
\]
is invertible. This is possible: $T_{z_0}$ commutes with $z_0^*$, by
equivariance, and so induces an automorphism of $(\ker z_0)^\vee$;
both inclusions involved are injective there, by the initial choice
of section; and in the affine space of equivariant maps back,
invertibility of each restriction is a nonempty open condition, by
semisimplicity. Intersect these conditions and normalize on
$\jmath$. This changes the splitting but not the kernel of the
boundary. All choices commute with $C$, and the section into
$\ker z_0$ is also compatible with the arrow.

Write $x_E=s^*x_{\rm loc}$. The frame equations give
$[\xi,x_E]=0$ as well. On the open orbit of $x_E$, or of $e_0$, the
infinitesimal action of the reduced Lie algebra $\mathfrak c$ on
this vector is invertible: it is surjective by the open orbit, and
injective by ellipticity and the raising strings in weight zero.
Multiplying by the adjugate, $\xi$ vanishes on either localization.
At $\xi=0$ the displayed invertible equivariant map identifies the
two open subsets and preserves the stabilizer. For the prescribed
$e_*$ on the frame use the corresponding value
$e=s^*T_{z_0}^{-1}\jmath e_*$ of $x_E$ on the model. This choice
needs only the frame equations on the measured coefficient and the
agreement on the associated graded proved next.
\space

\emph{The relative comparison on the spectator product.} We now make
explicit the relative comparison used in this step; it also provides
the diagrams on which the compact derivative of Step~3 is defined.
Before the old incidences are imposed we keep an arbitrary finite list
$I$ of spectator positions on the smooth affine curve $Y$, and we work
on finite charts with the representatives for the central lattice of
Step~1. Over the integral affinoid of the constant model of $Y^I$ over
a completed algebraic closure, take the exterior bundle with those
ordered modifications, and continue the transition to each active
puncture. Consecutive overlaps are related by the Frobenius translates
of the transition, and their composites give the identification on
longer overlaps. Thus the exterior bundle maps to the product of the
full local bundle stacks, together with its position parameter.

For this map we use the chart criterion of \cite[proof of Proposition
4.5]{iiaLH}. Pull back to the full-level bounded local modification
charts, allowing all bounds and one punctured position on each active
disc. On a band of strict margin between the inner graphs and the
exterior, the two identifications of the continued bundles glue them
to the global bundle. The spectator graphs and the translates used in
the continuation reduce away from the disc, so that the same band
works on every collision stratum of the spectators, and cutting back
is inverse to gluing, also on maps. Applying \cite[Proposition 2.1
and Theorem A.19]{iiaLH} to the bundle and to the transition and its
inverse, with poles bounded by the sum of the two lists of graph
divisors, identifies the pullback with the global presentation with
bounded legs and the same intermediate lattices; this also verifies
the criterion on compact images used in that proposition. The global
and the local charts are separated and locally of finite dimension
over the positions, by the finite-type cuts, the pro-\'etale level
tower and the bounded Grassmannians. In the test of partial
properness the lift of the base fixes the positions, and the
algebraized bundle, the bounded morphisms and the level data over the
valued algebra do not change when the integral subring is changed;
the local lift agrees by separatedness. These checks descend along the
cover by charts.

In the rest of this step we use the notation of
\eqref{iia:pointfunctor} for the relative values. Write
$\mathscr A(W)$ for the compact exterior image with spectator
coefficient $W$. For an active coefficient $V$ and the basic extension
$P$ of a compact test object, the relative value is
\[
           R\underline{\Hom}(P,T_V\mathscr A(W)):
\]
compact base change in the preceding squares and the projection
formula give \eqref{iia:pointfunctor} with these positions retained.
A map $c\colon P_1\to T_{V_1}P$, for a second compact test object
$P_1$ and a coefficient $V_1$, acts on an element $\alpha$ of the
relative value by $\alpha\mapsto T_{V_1}(\alpha)c$. The evaluation
first aligns two compact frames, then sums over the discrete quotient
of frames, and then applies the open counit. On a permutation
generator $[gK_0]$, for a compact open subgroup $K_0$, it is
$g\,\alpha([K_0])$, exactly as in \eqref{iim:relative}. The middle
counit is applied on the full local stack. Hence iteration is
composition of internal maps, also on the complexes of maps. This
gives the module over the constant category of active local sources
before its restriction to a finite diagram. All comparisons use the
same counit at a collision.

\emph{Realizing maps and paths.} Proposition~\ref{iim:spread},
applied to the endpoints alone, gives only maps on cohomology. We now
extend the realization argument to a diagram of maps and paths, so
that the morphisms and homotopies themselves are realized. The endpoints
of the diagram are the presentations of \S\ref{iia:finitecharts}, now
on a finite product. We use a splitting cover on each factor, the
same coordinate on a coincident block and the bounded jet
presentations on each intermediate lattice; on each stratum the same
finite \'etale multisections and the same change of coefficients
apply, before the compact union is taken. Morphisms of the resulting
large objects need not preserve their cuts.

On a closed rational neighborhood take the thick subcategory
generated by the free compact dualizable test objects of
Lemma~\ref{iim:compactsource}. Its mapping argument applies in every
fixed dimension $r$ of the product. Indeed, finite affinoid
normalization reduces the dimension bound to the polydisc. For any
finite list of absolute values of polynomials, any $r+1$ nonzero
coordinates satisfy a polynomial relation, so that in logarithmic
coordinates at least two of its monomial valuations tie for the
minimum. Intersecting these finite unions of hyperplanes over all
such subsets gives affine pieces, each of dimension at most $r$, by
coordinate projection. Using closed ranges away from zero, the
countable sum theorem for closed sets on the compact metric images
and inverse limits over all finite lists, one obtains a bound on the
covering dimension, the strata of zero coordinates included. Finite
normalization has zero-dimensional fibers. The dense polynomial
residue field has transcendence degree at most $r$, and its
henselization has the same finite separable extensions as its
rank-one completion. The cohomological dimension argument of
\cite[Corollary 4.18 and proof of Lemma 5.3]{iiaBerk} therefore gives
a finite bound, and in particular dualizable test objects are
compact. Their realizations are finite lisse complexes, by finite
reduction as in Lemma~\ref{iim:compactsource} and
\cite[Proposition IV.2.6 and p.~165]{iiaFS}. On a connected domain
the minimal free representatives have a common amplitude, by
reduction modulo the uniformizer; we trivialize the finite local
systems on a common pro-\'etale tower and take the limit on the finite
stalks before rationalizing.

For a large target $\mathcal M$ we use the restricted Yoneda module,
the filtered colimit of the realizations of all these test objects
mapping to $\mathcal M$ on each such neighborhood. It is a functor of
$\mathcal M$, homotopies included, and at a geometric point of rank
one its germ realizes $\mathcal M$ at the point. In fact, for a
compact test object $P'$ and the limit $i$ of the closed neighborhood
and finite extension maps $i_n$ of \cite[Propositions 10.1 and 10.3,
Corollary 10.2, Lemmas 10.4--10.5]{iiaBerk}, the projection formula
and compactness give
\[
 \operatorname{Map}(i^*P',i^*\mathcal M)
    =\operatorname{Map}(P',\mathcal M\otimes i_*\one)
    =\mathop{\rm colim}_n\operatorname{Map}(i_n^*P',i_n^*\mathcal M).
\]
We apply this to the underlying modules of free test objects. Compact
dualizable objects and finite diagrams descend along these limits, so
that a class at the point spreads out to a finite extension, and then
back over the neighborhood, by finite \'etale pushforward with trace
and the chosen sheet of the cover. For injectivity, a finite basis of
the kernel on a given test object dies under a single transition at
the point, by compact generation there; we spread this transition out
and use the unit and the normalized trace of the finite extension, in
characteristic zero, and all its conjugates kill the same kernel.

For a presented endpoint, the natural map from this construction to
its realized presentation is an equivalence. To see this, test
locally against each finite lisse complex and sheafify the resulting
presheaf of mapping complexes on the adic space. On the presented side
this presheaf already satisfies descent: one uses \'etale descent on
the finite terms and the finite intersection diagram of a rational
cover, which commutes with the filtered colimit. The adic space is
spectral of finite Krull dimension, by generization to rank one and
the bound on the residual valuation rank in fixed dimension, so that
its sheaves are hypercomplete, by \cite[Theorem 3.12]{iibClausenMathew}.
The comparison cone has ind-lisse cohomology on each neighborhood, and
every finite lisse part of it maps to zero on a smaller connected
neighborhood, by the assertion on germs applied to a basis. For
derived sections against a finite test object, the cohomology with
finite torsion coefficients on a rational affinoid domain of the
product vanishes above degree $2r$. Indeed, the completed perfection
of such a domain over the completed algebraic closure is affinoid
perfectoid, hence a spatial diamond, and its structure map has
$\dim.\mathrm{trg}\le r$: by the finite affinoid normalization above we
may pass to the polydisc, where the completed algebraic closure of the
residue field at a point is that of the field generated over the
ground field by the values of the $r$ coordinates, and a finite
extension does not change this closure. By \cite[Lemma~21.6 and
Proposition~21.16]{iiaDiam}, the dimension of the domain and its
$\ell$-cohomological dimension at every maximal point are therefore at
most $r$, as $\ell\ne p$, and \cite[Proposition~21.11]{iiaDiam}, with
empty open subset, gives the vanishing. The derived inverse limit over
the finite reductions adds at most one degree, and inverting $\ell$ and
taking filtered unions on the finite test objects preserve the bound.
Hence in each total degree the cohomology spectral sequence has
finitely many columns, their number being independent of the domain,
and we kill them successively by shrinking, using the bound also on
the smaller rational domains. By compactness the interiors of
finitely many such neighborhoods cover, adic points included, by generization. Taking
derived global sections of the sheafified mapping presheaves therefore
computes the maps into the realized presentation. Taking the resulting
mapping complexes for all finite lisse test objects recovers the
realized endpoint, by the fully faithful Ind-Yoneda embedding.
Consequently the procedure realizes morphisms and homotopies between the
endpoints, with their prescribed restrictions, naturally for changes
of chart and for field automorphisms.

For the constant smooth model the pullback of geometric finite lisse
complexes is fully faithful, by \cite[Corollaries 4.5, 5.3 and
5.4]{iibBerkovichFormal}: one uses the calculation of nearby cycles on
finite locally constant coefficients after \'etale trivialization,
applies it to the internal $\Hom$, passes to finite reductions, takes
the derived limit on each finite test object and extends to
Ind-objects. Thus the morphisms and paths on this model descend to the
geometric product of the spectators. Since inertia acts trivially on
the residue field, the argument applies also to its chosen cyclic
generator and to the two-term complex of that generator. For a
spectator rotation $\rho$ the exterior transition $\varphi$ changes to
$(\operatorname{Frob}^*\rho)\varphi\rho^{-1}$, and on every active band
$\rho$ is an isomorphism identifying the two continued outputs. This
gives the degree action on the same diagram, together with its
identification with the endpoint action, as relative morphisms and not
only as values on numerical measurements.

\emph{The passage to the old test objects.}
Let $B_{\rm loc}$ be the product of the local negative incidence
algebras with the joint flat scalar extensions, including the good
algebra. Denote the measured functor by $\mathcal T$ and the product
of the selected sources by $P$. The constant action just constructed
gives the comparison
\[
  \mathcal T(P)\longrightarrow
        R\underline{\Hom}_{B_{\rm loc}}
                          (P,\mathcal T(B_{\rm loc})).
\]
It is an equivalence on perfect objects, by evaluation. To see that it
is an equivalence at $P$, consider its cone as a functor on all finite
twists of $P$. By \eqref{iis:ordinarybound} and a bounded-above
resolution with finite free terms, it has a common lower bound in
cohomological degrees. Restrict the underlying ambient complex of $P$
derivedly back to the incidence. This is a perfect object, by
regularity of the polynomial ambient chart before flat extension. The
bimodule filtration of the self-intersection has last quotient $P$ and
earlier quotients $P\otimes\Lambda^j\Omega[j]$, $j>0$, with $\Omega$
the space of conormal generators: resolve the equations by the Koszul
algebra and truncate the resulting exterior self-intersection as a
bimodule before tensoring with $P$. By the full faithfulness in
Theorem~\ref{pi:compact}, the intermediate objects belong to the
stable image of the category of test objects. If the cone were
nonzero, it would have a least nonzero degree over all twists, and
its component on a twist in that degree would inject, by
contravariance, into the cone on the perfect restriction, which is
zero. This is impossible. At $o$ the same argument applies to the
augmentation module $\mathcal S_o$, the model of the hyperspecial
projective in the unshifted normalization.

For degree $n$ keep the free resolution through column $s_0$, where
$s_0+1+b>n+1$ for the common lower bound $b$ on the target. The
comparison of the relative morphisms on the augmented finite window, on
all its intervals and on the maps to $P$ gives the same page
operations, differentials and abutment filtration: the first page uses
only the free target and finite twists, and every connecting map is
part of the finite diagram of constant actions. On each finite
covariant the completed projectors preserve the filtration, since
submodules of finite modules over a complete base are closed. The
projector of the measurement and the projector of the free model agree
on the associated graded. Equivalently, for two such idempotents
$p_1,p_2$, the operator $p_1p_2+(1-p_1)(1-p_2)$ intertwines them and
differs from the identity by an operator lowering the bounded
filtration. The frame entries agree on the graded pieces by the
spectator comparison. The positive operation at the additional good place
acts by precomposition with the shifted resolution map, which shifts
column and cohomological degree by the same amount. Hence it preserves
\[
                       G_jH^n=F^{n-j}H^n
\]
for the resolution filtration $F$. This increasing filtration is zero
below $b$, independently of the degree. Take the rational sums and
exact homogeneous localization, and descend the equivariant frames.
This gives an associated graded common to the free model and to the
measured coefficient $W^\bullet$, with the same lower bound, and
exhaustive on both sides. The argument uses the open subsets
identified above on the measured coefficient, and it compares frame
relations only on the associated graded.

\emph{The opened differential.}
Let $R_o'=A[n_o,\theta_o]$ be the excess factor of
\eqref{iis:middlering} and set
\[
                  G'=R\underline{\Hom}_{R_o'}(A,W_-).
\]
It carries the commuting action of $A[u,\eta]$ with its indicated
differential. The complementary good resolution in
\eqref{iis:relativepairs} gives polynomial operators $x_E$ of bidegree
$(2,-2)$ and exterior generators $t$, dual to $p_E$, of bidegree
$(1,-2)$. We give the cohomological degree first and the weight
second, and use the former for signs; their sum is the corrected
degree. After evaluation at $x_E=e$ the \emph{opened model} is
\begin{equation}\label{iis:opened}
  G'\otimes\Lambda(t),\qquad
  d_e=d_{G'}-\iota(a_o[\xi,e])+
               q(\xi,u)t+\langle e,b(\xi;u,\eta)\rangle .
\end{equation}
Indeed, precomposition with $dp_E$ multiplies by the smooth image times
$t$, and the two terms of $dl_E$ give the odd image paired with $e$ and
the contraction, respectively; the contraction involves only
$a_o[\xi,e]$ because the section was taken in $\ker z_0$. With the
generator signs of the displayed formula, the relation
$d\theta_E=zn_E$ gives $d_e^2=0$, and each term raises corrected
degree by one. Over the open subset in $x_E$, before evaluation, the
underlying complex is a free polynomial extension in these variables,
and by the lower bound there are only finitely many columns in each
cohomological degree before localization. Exact descent of equivariant
modules on the orbit therefore identifies evaluation here with the
equivariant fiber on cohomology. This completes the comparison with
the opened model of the reference.
\space

\emph{Step 3. Compact insertion and the interior comparison.}
This step constructs the two operations that determine the cut in
Steps~4 and~5: the derivative of stationary matrices in the central
direction $dm$, obtained from a compact insertion of the determinant
class at a new position, and a comparison of two positions in middle
degree. Both are constructed on the free coefficient before raising,
with a finite geometric test object retained. When the return varies,
the comparison acquires an additional term of extension degree one,
which is paired in Step~5.

\emph{A finite geometric test object.}
Choose a finite tuple of elements of the geometric fundamental group
of $\bar Y$, acting through the Weil actions on the legs, whose images
under $\sigma$ have closed orbit with stabilizer the centralizer of
the geometric image. As before, it suffices that they span the matrix
algebra of the geometric image in a faithful representation. Enlarge
the tuple so that the infinitesimal variation of the geometric family
of Step~1 is injective on it modulo simultaneous conjugacy. This is
possible: for all geometric elements at once the kernel consists of
coboundaries, which are zero in
$\mathcal E=H^1(\bar Y,\mathcal A_{\sigma,<0})$, and a finite list
detects this condition, since it is a system of linear equations in
the variation and the conjugator in finite dimensions.

In the ideal of the closed orbit in the variety of tuples choose a
finite ambient representation $P'$ of functions spanning the conormal
space at the point, by finite generation and local finiteness of
translates. Work in the chosen component of $H'$, as in Step~1. Each
function is made of tensor operations with geometric paths on
independent legs. Its value on the geometric family is a polynomial in
$X_{\rm geom}$ with zero constant term, independent of the degree
arrow, and its linear part surjects onto the geometric coordinates.
Take an equivariant section for $C$. By positive triangular inversion
its images are polynomial coordinates, and each remaining polynomial
lies in their ideal, with equivariant coefficient expressions, by
exact invariants in each weight.

Let $\mathcal Q$ be the finite Koszul test object with $\Lambda^jP'$ in
degree $-j$ and differential given by evaluation, that is, the derived
tensor product with the augmentation over $\operatorname{Sym}(P')$
through the geometric operations. The triangular changes just
described reduce the remaining polynomials to zero by changes of
Koszul basis. Thus on the arithmetic coefficient its value is
\begin{equation}\label{iis:geometriczero}
       W_{\mathcal Q}\simeq L\otimes\Lambda(E'[1])
\end{equation}
for the kernel $E'$ of the linear part. The changes are made after
the finite test object is applied, so that no ambient projector onto
the chosen section is needed. For an additional moving leg with a
representation $U$, the result involves the reference local system
$\mathcal V_U$ itself, by associativity of tensor products and
restriction of the geometric tensor family to zero; the extra exterior
factors carry no Weil action on the legs. On a stationary leg the
degree matrix is the reference matrix times the exponential of the
arrow with its degree factor. These are identities on the geometric
test object with paths, obtained before any integration over the
curve.

In particular, at finite scalar precision the compact operations on
the curve applied to this test object use fixed finite reference
complexes. On an adjoint leg one can project to the constant part and
take the compact top trace. The projection onto the direction paired
with $dm$ is defined by the invariant form in
\eqref{iia:collisionmap}; its restriction to a reductive centralizer in
the adjoint group is nondegenerate, by the Cartan argument given
there. This is a geometric top projection, and it is defined also when
lower columns have the same eigenvalue of the return. All such
projections, pairings and finite cones commute with the measured limit
on each finite covariant, by the finite amplitude of the curve
complexes.

\emph{A compact lift at the missing places.}
Use $\epsilon_{\det}$ of \eqref{iia:cup} at the new position $x$, with
its ordered pair, and denote the corresponding local insertion by
$\mathrm{ins}$. For a compact lift we must trivialize the restriction
in inertia cochains at each missing geometric point, with a common
multiplier invertible on our summand.

At a missing place $v$ take a sufficiently large finite sum $\Pi$ of
compact induction generators on the quasi-split basic open set,
extended by zero. Let $R$ be the scalar algebra on its blocks,
$E_\Pi=\End(\Pi)$, $\widehat E_\Pi$ its completion at the maximal
ideal of $R$ given by the local semisimple parameter, and
$e_\Pi\in\widehat E_\Pi$ the idempotent of the free projective. For the
geometric adjoint transform $T'$ and the chosen generator $\tau'$ of
the pro-$\ell$ tame complement put
\[
  \mathrm{Ob}=H^2\bigl({\rm RHom}(\Pi,T'\Pi)(1)^{h\langle\tau'\rangle}\bigr),
\]
and let $\omega\in\mathrm{Ob}$ be the class of the insertion
$\mathrm{ins}$. Naturality gives $T'(a)\omega=\omega a$ for $a\in
E_\Pi$. Cyclic cochains give $\mathrm{Ob}$ a filtration with two
terms, the cokernel of $\tau'-1$ in Ext degree one and its kernel in
Ext degree two, both twisted. These Ext modules are finite over $R$,
by scalar finiteness in the compact comparison, and the left and the
right central actions on them agree, by the spectral action.
Consequently a product of two differences of the two scalar actions
kills $\mathrm{Ob}$. Expanding a product of $n+1$ elements of the left
maximal ideal as right elements plus differences shows that it takes
$\mathrm{Ob}$ into $\mathrm{Ob}\cdot\mathfrak m^n$, where the maximal
ideal $\mathfrak m$ of $R$ acts on the right. Both actions therefore
extend to the right completion.

We apply there the commuting idempotents $T'(e_\Pi)$ and $e_\Pi$. The
two resulting filtration terms vanish, because the underlying Ext
groups with coefficients in these degrees are zero, by
Theorem~\ref{pi:compact}(i),(ii): on the free summand their model is
the invariant part of the tensor product of the coefficient with
\eqref{pi:incidence-tests-1}, which is nonpositive, and invariants are
exact. Thus in the completion $\omega e_\Pi=T'(e_\Pi)\omega e_\Pi=0$,
including the equivariance with respect to $\tau'$. Now take the
kernel of the right $R$-linear map $E_\Pi\to\mathrm{Ob}$,
$a\mapsto\omega a$, before completion. Since completion is flat, the
completion of this kernel is the kernel after completion. Lifting the
coefficients of $e_\Pi$ in a finite generating set of this kernel
modulo the maximal ideal gives $d_v\in E_\Pi$ with $\omega d_v=0$ and
$d_v\equiv e_\Pi$ modulo that ideal in $\widehat E_\Pi$. Hence
$e_\Pi d_ve_\Pi$ is a unit in the completed corner
$e_\Pi\widehat E_\Pi e_\Pi$. The same argument, with a finite direct
sum of targets, imposes all the lifting conditions at this place at
once.

\emph{The cyclic primitive.} We choose a cyclic primitive on this
source, keeping the independent spectator positions in the constant
model of Step~2. Their graphs and all their translates reduce away
from the active disc. On the gap, the insertion applied to an exterior
class $a$ is the composite $T'(a)\circ\mathrm{ins}\circ d_v$ of the
scaled insertion $\mathrm{ins}\circ d_v$ with $T'(a)$. The relative
determinant is the ratio of the same two quotient lattices after the
exterior step, so that the disjoint identification and its homotopy
pull back to the primitive. The kernel of the tame pro-$\ell$
projection has pro-order prime to $\ell$, and its averaging projector
commutes with the chosen complement. On its image the two-term complex
of $\tau'$ computes continuous cochains, by the procyclic resolution.
First on integral finite lisse terms, and then by colimits and finite
windows, this retracts cyclic cochains to inertia cochains and
preserves the square with its homotopy. The semilinear action of
$\tau'$ on the integral model is trivial on the residue field, so that
the realization argument of Step~2 applies to the two terms and the
primitive. This gives the compact lift in the moving variable, with
the spectator systems still present. We multiply the elements $d_v$
over the missing places; the stationary good operations commute with
these level operators. After compression at the two ends of the
resulting operation and the simultaneous selection, the right factor
of its commutator is the product of the compressed units.

\emph{The crossing.} We check the crossing on the diagram to which
this construction is applied, the finite geometric test object
$\mathcal Q$ above. Its edges are built from coefficient maps,
insertions of pairs and geometric paths on separate copies of $Y$. A
further variable $y$ is left unclosed. At the position $x$ the ordered
pair of \eqref{iia:cup} is put first, with the relative determinant on
its first step, followed by the retraction to the adjoint coefficient,
and the other operations are performed on the subsequent ordered
blocks. This is a comparison on the product, since these block
convolutions are proper on the bounds, and the same first lattice and
the same line are used even on a collision locus.

On the boundary in $x$ take the fiber of the restriction from cochains
to the sum of the inertia cochains at the original missing geometric
points; this fiber computes compact cochains in $x$ relative to the
product of the spectators. On each boundary term the square for a
stationary degree step is the one for $T'(a)\circ\mathrm{ins}\circ d_v$
above, and the exterior step acts on $a$. The equality of the two
ratios of lattices identifies the disjoint path of the cup with the
pullback of that path, so that the whole square, including the cyclic
primitive evaluated on $a$, comes by composition in the internal
$\Hom$ of Step~2. Passing to inertia keeps this square, by the cyclic
retraction, and so does a change of compact frame, with the
corresponding map on the exterior argument.

On the open product, for variable $y$, and with the preceding compact
fiber for a fixed stationary return, we compare as follows. Move the
last block across the closing morphism and restore the order. The
intertwiners of the unchanged blocks and the partner of the
determinant step have their usual fusion comparisons, so that the only
defect is supported on $x=y$. To evaluate it, apply the calculation of
\S\ref{iia:crossing} to these two steps and then the unchanged ordered
convolutions. Indeed, universal local acyclicity and purity for the
smooth base diagonal identify the supported class with an endomorphism
of degree zero of the fused sheaf, which geometric Satake computes
after splitting. For two torus sections with weights $(c_\mu)$ and
$(c'_\mu)$ in the determinant representation, the order of the change
of line is $\pm\sum_\mu c_\mu c'_\mu$, by filtering the relative
lattices one unit at a time. The primitive identities in the two
variables and invariance therefore give the tensor of
\eqref{iia:collisionmap}, whose form is nondegenerate on each simple
ideal; we keep its normalization there. The tensor and the line
descend under the pinning. For the representation $W$ of the moving
leg, with local system $\mathcal V_W$ and the convention
$\mathcal P_W\colon F^*\mathcal V_W\to\mathcal V_W$, the divisor map is
the Gysin map with coefficient
\[
           \Big(\sum_i e_i\otimes {\rm d}W(e^i)\Big)
                      \mathcal P_W ,
\]
where $(e_i)$ and $(e^i)$ are the dual bases of
\eqref{iia:collisionmap}. This formula fixes the side of the return,
and the orientation sign is common to the calculation. Compact image
gives the Gysin map on the base, by the projection formula. The
diagonal is closed in the product of the compactification in $x$ with
the open curve in $y$, and it misses all the boundary faces used
above. For fixed returns the restricted square therefore gives the
identity on the compact fiber; for a variable return we use the
comparison without supports on the open product.

In particular, for a fixed return we obtain a point term at each of
its geometric traversals. We pair the moving factor with the
functional corresponding to $dm$ under the collision form. Transport
does not change $dm$, since $dm$ commutes with the Langlands parameter
and with the arrow, so that a closed point $x$ contributes $\deg(x)$
times the differential in that direction, with the right level factor
above. For a product the changes telescope in the prescribed order,
with no term from the geometric paths. This proves the stationary
Leibniz identity, also for matrix entries with their ends open.

These are identities on the geometric systems before the finite Koszul
equations are imposed. The insertion and evaluation squares just
proved respect concatenation, hence also substitution of geometric
words and their products, including the two multiplication maps used
on a Koszul edge. Taking the derived tensor product with the
augmentation over $\operatorname{Sym}(P')$ on the square, the boundary
paths and the supported term together gives the identity on the cone
itself. At each scalar precision after this test object, the
operations on the curve on a finite window use the finite reference
complexes of \eqref{iis:geometriczero}. Tensoring with these
complexes, their duality pairings and the finite cones commute with the
measured inverse limit. We first use the maps from the original source
to this completed target. On the top compact component the commutator
with a generator of the controlling algebra commutes with every such
generator, so that a product of $r+1$ elements of the controlling ideal takes values in its
$r$-th power. On the middle compact component the commutator vanishes,
since a Gysin map at a fixed point has curve degree two only, also
when an independent variable is retained. This gives the extensions on
the source. We then compress at the ends and divide on the right by
the compressed unit.

Finally we use the comparison on the open product. A fixed point term
in cohomological degree two on the affine curve vanishes, whereas the
diagonal on the product keeps its component of bidegree $(1,1)$, the
inverse duality tensor with the chosen orientation. Consequently the
restriction of the spectator in degree zero intertwines the stationary
matrix entries, and on the closed fiber it is the stationary map
tensored with the identity. On the input of the unclosed return the
whole map is pulled back by $F$, and its extension of degree one
contributes the difference of the two transports of that extension.
This is the term that is paired with the dual return difference in
Step~5; it cannot be discarded before that pairing.
\space

\emph{The frame for the stationary operations.}
We show that the stationary operations, with the comparisons just
proved, reach the whole algebra of the arrow: stationary matrices
approximate every equivariant polynomial and completed matrix in the
arrow, together with its first derivatives. The reason is that the
degree matrix is a formal coordinate near a closed orbit.

Temporarily restore the center, and put $H_g=Z_H(J_g)$. For the
degree representative choose $g$ semisimple in the coset
$\sigma(t)J_g$. This is possible, since the quotient of the reductive
arithmetic closure by the geometric closure is diagonalizable, so that
the unipotent part is geometric; the action on $H_g$ is unchanged.
Write $C_1=Z_{H_g}(g)$, with its components. On the geometric cut the
framed degree matrix on the identity component has the presentation
\[
           (h,\xi)\longmapsto
                h\exp(\xi)g h^{-1}\in H_g g,
                  \qquad h\in H_g,\quad \xi\in\Lie C_1 ,
\]
using right $C_1$-descent on the left. The geometric frame also sees
the original return, by multiplication by the known geometric matrix.
Every $H_g$-intertwiner between restricted representations at the
reference is an operation given by geometric words. Indeed, it defines
a covariant on the closed geometric orbit of Step~3; extend the
covariant by exact invariants and expand its polynomial in matrix
entries, allowing dual representations. This gives the assertion on
\eqref{iis:geometriczero}, by restriction of the tensor family. Every
finite-dimensional representation of $H_g$ occurs as a summand of such
a restriction, by the same extension argument on the subgroup.

The orbit of $g$ under $H_g$ is closed: it is the fiber, over the
given geometric entries, of the closed simultaneous orbit of those
entries and $g$, for which we use the spanning tuple and the reductive
arithmetic closure. The differential of the displayed presentation
along the orbit is invertible, since $(1-\Ad(g))\Lie H_g$ is a
complement to $\Lie C_1$. Thus the presentation identifies the formal
neighborhoods of that orbit and of the zero section. We may equally
well use a closed return of degree $a$ followed by its geometric
correction. Choose $a$ large and prime to the orders of the
nontrivial roots of unity that occur as ratios of eigenvalues of $g$
on a faithful representation including the components. Then $g$ is a
polynomial in $g^a$, and the differential of the $a$-th power on the
coset is invertible at $g$, by the geometric sum on each eigenspace.
The orbit of $g^a$ is closed, by the same argument for the degree
subgroup of finite index, and such degrees occur, by the point count
on the curve. One can also take a single geometric step with open
ends and its geometric paths.

Consequently, on any fixed finite-dimensional representations,
stationary matrices approximate \emph{all} the equivariant polynomial
and completed matrices in the arrow, together with their first
derivatives. Indeed, extend the prescribed jets from the closed orbit
by exact invariants, one order further for the derivatives, and then
use the cofinality on covariants proved in Step~2. The geometric
correction is an allowed operation, by the assertion on
$H_g$-intertwiners. On the coset, multiplication is evaluated by
matrix entries and equivariant contractions, by restriction from the
ambient matrix space. For example, on a cohomology module $M$ at the
slice this calculation uses
\[
 \big((k[H_g]\otimes M)^{C_1}\otimes U\big)^{H_g}
                           =(M\otimes U)^{C_1},
\]
by evaluation at the identity. Thus commutation with the pairings,
with finite-dimensional representations left at each end, gives
commutation with multiplication on $M$: take the coefficient of any
finite multiplication map, using its dual as an additional
representation. The central correction of Step~2 then gives the
assertions for $C$ and $A$.

It remains to check continuity. Take first the finite geometric
diagram on the controlling algebra. The secondary localization at
stationary characters splits off simultaneous generalized eigenspaces
in the finite completed modules, and each summand is finite over the
completed controlling algebra. On any fixed finite list of pairings the maximal
invariant ideal of the arrow acts nilpotently modulo the controlling
ideal: on this finite-dimensional quotient every scalar vanishing at
zero lies in the radical, since the base is local and complete.
Conversely, a generator of the controlling algebra minus its value belongs to
the invariant ideal, by the degree family on the cut. Hence these
topologies agree. The estimates for the top and the middle compact
components in Step~3 permit the preceding approximations, also on the
diagram with the unclosed spectator. In particular the compact top
component gives an operator $\nabla$ on each finite covariant of
$H W_{\mathcal Q}$ with
\begin{equation}\label{iis:derivtop}
       [\nabla,a]=\partial_{dm}a
                  \qquad (a\in B^{C/C_0}).
\end{equation}
Indeed, this central derivative inserts $a'\,dm$ on a return of degree
$a'$, also on the non-identity components, since $dm$ commutes with
the arrow and with the reference. Division by the compressed unit
commutes with stationary matrices. In curve cohomology without
supports the commutator at a fixed point is zero in all degrees. Thus
both the coefficient of degree one and the mixed coefficient of the
insertion with the spectator are $A$-linear; for the latter, the
stationary entries are constant on the spectator systems by the
geometric test object. This is why the comparison was made with those
systems present.

\emph{Step 4. Weights on the geometric cut.}
We now show that, after a localization that does not lose
information, the geometric coordinates become a Koszul factor and the
free coefficient has weight zero; this bounds the weights of the
cut. Use the multiplicative set
\[
       \Sigma=\{a\in B^{C/C_0}: a(t\,dm)\ne0
                                   \text{ in }k[[t]]\}.
\]
The map to the localization is injective on $H W_{\mathcal Q}$, and
hence on $H L$. Indeed, on a finite covariant the $a$-power torsion
is killed by one power $a^r$, by noetherianity, and it is stable
under $\nabla$, by \eqref{iis:derivtop}. The product rule implies that
all successive derivatives of $a^r$ in the direction $dm$ kill it as
well. The derivative whose order is the order of vanishing of
$a(t\,dm)^r$ has nonzero constant term, so it is a unit. Pass to the
rational union and then to the direct summand in
\eqref{iis:geometriczero}; horizontality of that summand is not
needed.

After localization the augmentation of \eqref{iis:affine} to $A$ is a
quasi-isomorphism. Indeed each determinant of a linear block of the
difference lies in $\Sigma$, since on the line the return on a
nonzero weight is a fixed invertible matrix times a nonconstant
exponential; change variables to the differences successively in
increasing weight. In particular
\begin{equation}\label{iis:localizedcut}
 \Sigma^{-1}H L=
       \Sigma^{-1}H W_f\otimes\Lambda(X_{\rm geom}[1]),
\end{equation}
with the usual contractions on the exterior factor, by inflation
along the augmentation.

We check that the first factor has only weight zero. On any fixed
paired representation, fusion to a single position gives a complete
return that satisfies a polynomial over $k$. Here is the finiteness
argument. Use a split position and return all the variables through
its full degree, keeping the chosen paths. Compact classes on the
original diagram have finite-dimensional orbit span: they come from
finite bounds, levels and a finite field of definition for the
bounds, coefficients and paths to the point (one may take the fiber
at that point). The full return there is the descent action,
including the normalization of the constant coefficient, so that all
its powers on such a class are computed in a finite-dimensional
cohomology group. Changing the path conjugates the operator. The full
return commutes with the operators of the controlling algebra at its
disjoint place. On the finite
module for the paired representation choose a finite set of
generators before completion, or lifts spanning the residue if a
summand is taken after completion. The product of their annihilating
polynomials annihilates the completed summand, by continuity and
Nakayama's lemma. Passing to corners of finite level and the
simultaneous selection commute with this return. The assertion
persists after localization, since the return commutes with scalar
operations.

On the localized pairings its matrix is the reference matrix times the
exponential of the represented arrow times the degree, by the
augmentation, and the two matrices commute. Separating the finitely
many generalized eigenvalues of the reference matrix shows that the
exponential satisfies a polynomial there; equivalently, use the
product of the annihilating polynomials with the argument rescaled by
these eigenvalues, raised to the size of the reference matrix. Every
factor of this polynomial that does not vanish at $1$ is an invertible
matrix already on the completed chart, by its invariant determinant.
It follows that the logarithm acts locally nilpotently. These
assertions concern the arrow acting on the representation in the
invariant pairing, and they apply to each finite-dimensional
representation of $C$ by taking summands. On a representation $U$ of
weight $w\ne0$, however, the determinant of the represented Lie arrow
restricts to $(tw)^{\dim U}$ on the line, which is invertible after
localization. Thus all these pairings vanish in nonzero weight, and
finite-dimensional representations detect the rational module, as
required.

Put $d=\dim U_m=\dim V$, let $w_i$ be the weights of the normal
coordinates $N$, and put $w_N=\sum_i w_i$. By injectivity and
\eqref{iis:localizedcut}, the weights on $H L$ lie between zero and
the sum of the weights of all geometric coordinates. Comparing the two
extreme weights on the two sides of \eqref{iis:redundant}, whose
exterior factor $\Lambda(Y_0[1])$ has weights between zero and the sum
of the weights of the $y$-coordinates, gives
\begin{equation}\label{iis:weightsonbar}
 H\bar L,\qquad
 Q_s=\operatorname{Tor}_s^A(k_0,H\bar L)
          \quad\text{in weights }[0,w_N+d],
\end{equation}
since the Koszul resolution for the arrow has weight zero throughout.
\space

\emph{Step 5. The middle exterior action.}
In this step the two-position comparison of Step~3 is evaluated in
curve bidegree $(1,1)$. Paired with the odd return of the geometric
test object, it produces operators $b_i$ on the groups $Q_s$ of
\eqref{iis:weightsonbar} that are dual to multiplication by a basis of
$V$, and hence shows that each $Q_s$ is free over the exterior algebra
$\Lambda V$.

First we identify the return in degree one on the geometric test
object. Regard $X_{\rm geom}$ as a column of coordinates, choose a
matrix $Q$ with $d\theta=QX_{\rm geom}$, and write
$dp_X=X_{\rm geom}$. On the resolved geometric cut the closed
generators are
\[
                            h=\theta-Qp_X .
\]
Indeed, changing to these generators splits off the pairs
$p_X,X_{\rm geom}$ in the scalar Koszul algebra, and by the Koszul
relations different expressions for $QX_{\rm geom}$ give homologous
generators. Let $(e_i)$ be the basis of $\mathcal E$ dual to these
coordinates. With the path convention of \eqref{iis:affine}, the
return on a moving leg with representation $U$, divided on the right
by its matrix of degree zero, is
\begin{equation}\label{iis:oddreturn}
                  1+\sum_i h_i\,dU(e_i)
\end{equation}
on the cut, where $dU(e_i)$ denotes the image of the geometric
extension in $H^1(\bar Y,\underline{\End}(\mathcal V_U))$. To verify
this, base change the path in \eqref{iis:affine} at the geometric
zero. It is the loop whose linear term is the identity: the two
evaluations of a coordinate are joined by its own equation generator.
The derivative of the geometric tensor family in that coordinate is
the crossed homomorphism of Step~1, which on $U$ is its image under
$dU$. This proves the formula modulo squares of the loop ideal, and
the vanishing of higher curve cohomology on the affine curve proves it
on the scalar residue. The closed lifts above transport it to the
resolution. For the test object \eqref{iis:geometriczero}, the paths on
the unrotated geometric words are unchanged in this base change, and
the additional exterior factor is carried along.

Next we check that the comparison does not depend on the extra
exterior factors of \eqref{iis:geometriczero}. Subtract the scalar path
from the rotation on the diagram with the reference matrix divided
out. The difference in curve degree zero is zero, so that naturality
with the Koszul contractions makes the difference in curve degree one
supercommute with the contractions: an extension term of a contraction
multiplies either the difference in degree zero or a class already of
curve degree one, and the latter product vanishes on the affine curve.
The contractions come from the Koszul test object, and they include
the redundant ones, by the invertible changes of basis on the cut.
Thus the difference restricts to $H L$, the joint kernel of the extra
contractions. Its negative Lie projection, paired against any
homogeneous geometric coordinate, is $A$-linear by the stationary
comparison and raises weight strictly. After \eqref{iis:localizedcut}
it therefore vanishes, since the top exterior power generates under
contractions and already has the largest possible weight, and the
injectivity of Step~4 gives the vanishing before localization. This
applies with the independent fixed spectator as well.

Now use cohomology without supports in both positions, and write
$I_{ij},R_{ij}$ for the components of the insertion and of the rotation
in curve bidegree $(i,j)$, the first index referring to $x$. Use the
same reference identifications on restriction to each variable. These
components may be taken on the graded cohomology of the coefficient
over $k$, by the K\"unneth decomposition of the reference $\Hom$
complexes, and composition adds bidegrees with the Koszul signs. We
have
\[
                            I_{00}=0,\qquad R_{10}=0.
\]
For the former fix the spectator: the stationary insertion is obtained
by forgetting supports, and $H_c^0$ of a lisse system on the connected
nonproper curve is zero. For the latter fix $y$: by the geometric test
object, its stationary matrix acts by the identity on the independent
$x$-system. Thus the interchange of Step~3 in bidegree $(1,1)$ has only
two contributions.

The first is $I_{10}$ against $R_{01}$. By \eqref{iis:oddreturn},
removing the reference matrix, applying the Lie retraction and pairing
the second leg against a row $\mu\in\mathcal E^\vee$ gives the odd
anticommutator with $h_\mu$. For the retraction we may take the
adjoint representation and a left inverse of its differential on the
derived Lie algebra, by reductivity; only that Lie algebra has
negative weights. The other contribution is $I_{11}$ against $R_{00}$.
Before rotation the extra component is pulled back on the second leg,
so that transporting back by $R_{00}$ gives the error
\[
                   \big\langle(1-F_\xi)^\vee\mu,\gamma_1
                           \big\rangle ,
       \qquad F_\xi=df_{\exp\xi}(0),
\]
up to the common sign, for a column $\gamma_1$ of $A$-linear maps.
Here we use that the negative projection commutes with the reference
Weil action on the legs. The formula expresses the difference between
the component and its transform on that leg. It holds after
compression along the extra exterior factors, since $R_{00}$ respects
that compression.

The supported side has only the return of degree zero next to the
Casimir, since another positive curve degree would exceed total degree
two on the product. Contraction of its first leg by all dual
functionals gives exactly the image of
\[
 H_c^1(\bar Y,\mathcal A_\sigma)
                    \longrightarrow H^1(\bar Y,\mathcal A_\sigma).
\]
Indeed, the diagonal is proper over the second leg, the tensor of
compact and noncompact cohomology is the inverse perfect pairing, and
we have forgotten the support on the first leg. Use the fixed
dualities for the twists, and normalize the nonzero factors on the
simple ideals as in Step~3. This image contains the whole part of tangent weight $-1$ of the
generalized eigenspace of eigenvalue one of the return, since the image of that
space under the boundary is zero by the local weights of Step~2.

In weight one the minimal equation rows $\eta$ are obtained over $A$
by splitting off the invertible pairs in the linear difference. At
$\xi=0$ they give a basis of $\ker(1-F_0)^\vee$ in this weight, the
kernel being taken \emph{after} dualizing, that is, of $V$, and they
extend to an invertible change of rows over $A$, by the determinant
test in Step~2. Their closed lifts are
\[
                           h_V=\eta-\gamma(\xi)p_u,\qquad dp_u=u .
\]
This holds already on the original chart: no normal or nonlinear
expression has weight one, and elementary elimination makes the
remaining differential $\gamma(\xi)u$. Hence $h_V$ acts on $\bar L$
itself. Compress to the summand of \eqref{iis:redundant} without
redundant factors; compression preserves the bracket, since the lifts
act on the first factor alone.

For these rows the error has coefficients in the ideal of the arrow,
and therefore induces zero on every $Q_s$ in \eqref{iis:weightsonbar}:
each entry of the arrow is nullhomotopic on its Koszul resolution, and
the remaining maps are $A$-linear. By the interior image just
established, the supported term can be paired to give dual bases on
the rows. We obtain operators $b_i$ on $Q_s$ satisfying
\[
                       b_i v_j+v_j b_i=\delta_{ij},
\]
where $v_j$ is multiplication by the $j$-th element of a basis of $V$
through the closed lifts. In particular $Q_s$ is free over
$D=\Lambda V$, with $V$ in bidegree $(-1,1)$. Indeed, $v_1b_1$ and
$b_1v_1$ are complementary idempotents commuting with the other $v_j$,
and multiplication by $v_1$ identifies the image of $b_1v_1$ with the
image of $v_1b_1$. Compress the other $b_i$ to the image of $b_1v_1$,
where they satisfy the same relations with the other $v_j$, and
iterate. One can choose homogeneous components for the two gradings.
The argument uses no relations among the $b_i$.
\space

\emph{Step 6. The smooth residue.}
We now cut the opened model by the smooth coordinates $u$ and by the
arrow, and bound the weights of the result. Since the opened
differential is homogeneous only for the corrected degree, we first
fix a cohomological grading. In \eqref{iis:opened} put
$\xi'=-a_o[\xi,e]$; by Step~2 these are invertible linear coordinates
on the reduced arrow. Give $t$ the bidegree $(-1,0)$ in
\[
  \mathcal Z=G'\otimes_A\operatorname{Kos}_A(\xi'),
        \qquad dt=\xi',\qquad
  \mathcal B=A[u,t,\eta],\qquad d\eta=\gamma(\xi)u .
\]
This change preserves parity and corrected degree. The remaining twist
of the differential is multiplication by the closed odd element
\[
           \phi_e=q(\xi,u)t+\langle e,b(\xi;u,\eta)\rangle
                         \quad\text{of bidegree }(-1,2),
\]
which is closed already in $\mathcal B$, by the chain map on the good
equations.

Write $\gamma(\xi)=\sum_j\xi'_j\gamma_j(\xi)$ and put
$\eta'=\eta-\sum_j t_j\gamma_j(\xi)u$, making these choices
equivariant for $S_X$ by averaging. The generators $\eta'$ are closed,
and killing $t$ and $\xi'$ gives a quasi-isomorphism of coefficient
algebras onto $k[u]\otimes\Lambda V$, with $\Lambda V$ represented by
$\eta'$: the linear entries form a regular sequence, by flat base
change from the polynomial algebra. The image of $\phi_e$ is
\begin{equation}\label{iis:bilinear}
            \phi=\sum_i u_i v_i,\qquad v_i\in V ,
\end{equation}
where the $v_i$ now denote the rows of this bilinear map, of as yet
unknown rank. Lift by the closed generators. Then $\phi_e-\phi$ is the
differential of an invariant even element of bidegree $(-2,2)$, which
lies in the nilpotent exterior ideal. Conjugation by its finite
exponential, with the appropriate sign, identifies the opening with
$(\mathcal Z,d_{\mathcal Z}+\phi)$. All these formulas preserve
multiplication by $u$.

Set
\[
    \mathcal C^{\rm sm}=\operatorname{Kos}(u;\mathcal Z)
           \simeq k_0\otimes_A^{\mathbf L}
                            \operatorname{Kos}(u;G').
\]
It also computes the cut of the opened model in corrected degrees:
with $dp_i=u_i$, conjugation by the exponential of $\sum_i p_i v_i$
removes $\phi$. In this comparison $\eta'$ and $\eta-\gamma(\xi)p$
differ, up to sign, by the differential of
$\sum_j t_j\gamma_j(\xi)p$. Thus the untwisted cut carries precisely
the closed action of $\Lambda V$ of Step~5. Its cohomology is finite in
total. Indeed, by Lemma~\ref{iis:bounded} the measurement of the opened model is
finite in total; the common exhaustive increasing filtration of Step~2
has a fixed lower bound, so that the same holds for the opened model;
and finitely many cones preserve finiteness. All regradings use direct
sums.

Let $P_N=\operatorname{Sym}(N^\vee)$, with variables $x_i$ of
bidegrees $(2,-w_i)$, and put $L_N=\det N^\vee$, in bidegree
$(\dim N,-w_N)$. We claim that over $\Lambda V$
\begin{equation}\label{iis:double}
       k\otimes_{P_N}^{\mathbf L}\mathcal C^{\rm sm}
          \simeq (k_0\otimes_A^{\mathbf L}\bar L)\otimes L_N .
\end{equation}
Use together the resolutions \eqref{iis:relativepairs} for the old
normals and for the good excess. The $x_i$ act by precomposition with
the translations that lower a divided power of $l_i$ by one. These are
commuting chain maps, since no right side contains an $l_i$. The
separated good excess uses its own normal and equation images on the
original chart; equivalently, compose the two coinductions by
adjunction and impose the two lists on the same free source. No
relation from the complementary coordinates at the good place is
used. The graded
$\Hom$ is a polynomial extension in the $x_i$ on the dual exterior
terms. For this description one may first truncate the target from
below over the nonpositive algebra, by \eqref{iis:ordinarybound};
there are only finitely many columns in each cohomological degree,
also after any of the finite Koszul operations here. Successive $x_i$
are injective on the graded terms after the previous quotients, so
that the underived quotients compute the derived ones, by the cone
triangle. The quotient keeps exactly the dual Koszul complex for $n$,
which by the top exterior pairing is the Koszul complex itself
tensored with $L_N$. Cutting $u$ and the arrow gives
\eqref{iis:double}. The middle lifts on the target commute, in the
graded sense, with precomposition, which gives the compatibility with
$\Lambda V$.

The right hand side of \eqref{iis:double} has cohomology in weights
$[-w_N,d]$, by \eqref{iis:weightsonbar} and the finite filtration by
the arrow. Now undo a polynomial cut by $x_i$. The cohomology of the
cut is an extension of the shifted kernel of $x_i$ on the cohomology
before the cut by its cokernel, the kernel entering with weight
decreased by $w_i$. If the
lower bound after cutting is $b$, a class of weight below $b+w_i$
before cutting would have a last nonzero multiple by $x_i$, which
would give a kernel class below $b$ after cutting. The upper bound
persists, since a class above it would be infinitely divisible by
$x_i$. Here the $x_i$ are nilpotent on cohomology, by finiteness and
cohomological degree, also at the intermediate stages. Hence
$H\mathcal C^{\rm sm}$ has weights in $[0,d]$.

\emph{Step 7. The exterior reduction during specialization.}
Reduce \eqref{iis:double} derivedly over $\Lambda V$. Use the free
divided power resolution in which the added generators have bidegree
$(-2,1)$ and differential the corresponding exterior generator;
exactness for one generator $v$ is $\ker(v)=v\Lambda(v)$ on
$\Lambda(v)$, and we tensor the resolutions for the single
generators. On the right use the filtration index $2s+3l$, where $s$
is the Koszul length for the arrow and $l$ the divided power length.
After internal cohomology the drop by two gives $Q_s$, and the drop by
three is precisely the divided power differential on these groups: a
correction for the drop by two lies two steps lower, and can next
contribute only at a drop of at least four. By Step~5 the only
survivors now have $l=0$, and before the determinant shift they are
$Q_s/VQ_s$, in weights $[0,w_N]$, since every free generator survives
multiplication by the full exterior product. Thus the double residue
has weights in $[-w_N,0]$. For convergence, after the calculation of
$Q_s$ a fixed weight uses only finitely many lengths, by the bound on
$s$ and \eqref{iis:weightsonbar}. Equivalently, a cycle of excluded
weight has finite filtration index in the direct sum; subtract a
boundary killing its leading class on the indicated page and descend
in the index to zero.

On $k\otimes_{\Lambda V}^{\mathbf L}\mathcal C^{\rm sm}$ the sum of the
cohomological degree and twice the weight is bounded on cohomology. It
is bounded before the divided powers are added, by finiteness, and the
added generators have sum zero; use finite length truncations followed
by their union. Each $x_i$ lowers this sum by $2w_i-2>0$, and so acts
uniformly nilpotently, also after any remaining finite cuts.
Interchange the two derived reductions and undo the polynomial ones as
in Step~6. Only weight zero remains on the exterior reduction.

It follows that multiplication gives
\begin{equation}\label{iis:exteriorcut}
                 H\mathcal C^{\rm sm}
                     \simeq \Lambda V\otimes D_*^\bullet .
\end{equation}
Indeed, restrict $\mathcal C^{\rm sm}$ to the $\Lambda V$-subcomplex of
nonnegative weights, which is a quasi-isomorphism. Its complex of
weight zero maps isomorphically to weight zero in the divided power
model. Its free $\Lambda V$-extension therefore maps to the cut by a
map that is an equivalence after reduction over $\Lambda V$, hence an
equivalence already, by filtering the regular module by powers of its
augmentation ideal. To identify the generators take weight $-w_N$ in
\eqref{iis:double}. On the left only the top polynomial Koszul term on
weight zero can occur on the cohomology page, so that no differential
can touch it. Cancel $L_N$ on the two sides. The redundant factors of
\eqref{iis:redundant} have positive generator weights and the residue
of $\bar L$ along the arrow has nonnegative weights, so this gives
exactly $D_*^\bullet$, with its action and its original degrees.
\space

\emph{Step 8. Finite powers of the smooth coordinates.}
The twist $\phi$ is removed in two stages: cutting by powers of the
smooth coordinates measures the rank of the bilinear form $\phi$
(Steps~8 and~9), and for full rank the cut cohomology is recovered as
the kernel of the Koszul derivatives (Step~10). Write
$H_\phi=H(\mathcal Z,d_{\mathcal Z}+\phi)$ and let $r$ be the rank of
the map $U_m^\vee\to V$ given by \eqref{iis:bilinear}. We claim that,
for $h\ge1$ and in bases adapted to that map,
\begin{equation}\label{iis:powercut}
 \dim H\bigl(\operatorname{Kos}(u_1^h,\ldots,u_d^h)
                     \otimes(\mathcal Z,d_{\mathcal Z}+\phi)\bigr)
             =2^d h^{d-r}\dim D_*^\bullet .
\end{equation}
All dimensions are total. The Koszul generator for a power has
bidegree $(-1,h)$, so that the differential has corrected degree one.

Take a bigraded semifree replacement $\mathcal Z'$ over
$k[u]\otimes\Lambda V$ before twisting. After twisting, the comparison
is an equivalence on the cut by the first powers, by the finite
conjugation in Step~6 and the untwisted comparison. Applying the
triangle for a product of multiplications to the cone, with the other
cuts kept, and inducting on the powers proves the comparison after
every indicated cut. On $\mathcal Z'$ the answer is the twisted
underived quotient by the powers, since the Koszul rows on the
underlying graded free module are exact except at the quotient: use
the Koszul length as one direction and the corrected degree adjusted
by this length as the other; the finite width gives convergence. The
replacement is used only after cutting.

Put $R_h=k[u]/(u_i^h)$ and write $\mathfrak n$ for its maximal ideal.
In the untwisted quotient, lift the generators of weight zero of
\eqref{iis:exteriorcut} to cycles of weight zero. This is possible,
since the kernel in passing from precision $l+1$ to precision $l$ is
\[
  (\mathfrak n^l/\mathfrak n^{l+1})
                  \otimes (\mathcal Z'/(u_i)),
\]
whose cohomology for $l>0$ has strictly positive weights, so that
every obstruction vanishes. Extend the lifts by multiplication to a
map from $R_h\otimes\Lambda V\otimes D_*^\bullet$ with zero
differential. After both sides are twisted by $\phi$ this is still a
quasi-isomorphism: on the associated graded of the finite
$\mathfrak n$-adic filtration $\phi$ disappears, and the map gives
\eqref{iis:exteriorcut} on each piece.

\emph{Step 9. Rank.}
Choose the bases so that $\phi=\sum_{i\le r}u_i v_i$ with
$v_1,\ldots,v_r$ independent, and complete them to a basis of $V$.
By Step~8 the left side of \eqref{iis:powercut} is the cohomology of
$R_h\otimes\Lambda V\otimes D_*^\bullet$ with differential $\phi$,
which is a tensor product over the coordinates. In each of the
directions $i\le r$, multiplication by $u_i$ on $k[u_i]/(u_i^h)$ has
kernel and cokernel of dimension one, which gives dimension two; each
remaining variable with its exterior partner gives dimension $2h$.
This proves \eqref{iis:powercut}, also for $d=0$. On the other hand
each cone at most doubles the total dimension, so that this expression
is bounded by $2^d\dim H_\phi$ for every $h$. Hence $r=d$ if
$D_*^\bullet\ne0$. If $D_*^\bullet=0$, the cut by the first powers is
zero; each $u_i$ raises corrected degree, and so acts nilpotently on
all the intermediate finite cohomologies, and undoing the cones gives
$H_\phi=0$.

\emph{Step 10. The simultaneous kernel.}
In the case of full rank the Koszul derivatives on the cut by the
first powers become $\partial_{p_i}-v_i$ after the exponential
comparison, possibly with a common change of sign on the second term.
The derivatives $\partial_{p_i}$ vanish on the cohomology
\eqref{iis:exteriorcut}: they lower weight on the generators, and they
supercommute with the closed $\eta'$, which do not involve $p$. Thus
the cut cohomology is free for its Koszul derivatives, with joint
kernel $\det V\otimes D_*^\bullet$.

We undo the cuts one at a time. For one cut, with $M$ the cohomology
before that cut, the derivative factors as the projection onto the
shifted kernel of $u_i$ on $M$, followed by the natural map
$\ker u_i\to\operatorname{coker}u_i$ and the inclusion of this
cokernel. Since the derivative is acyclic, this map is an isomorphism:
the cokernel summand is contained in the kernel of the derivative and
contains its image. Its injectivity excludes Jordan blocks of $u_i$ of
size greater than one. Hence $u_i$ is zero on $M$, and the natural
inclusion in exterior length zero identifies $M$ with the kernel of the
derivative, which is free for the remaining derivatives. Iterating
identifies $H_\phi$ with the joint kernel by the natural inclusion.
This identification does not depend on the order or on the adapted
bases, and is therefore equivariant. Each factor of $V$ has corrected
degree zero.

\emph{Step 11. The character.}
The kernel and the cokernel of $1-\Fr_q$ on the generalized eigenspace of eigenvalue one of the return in the
middle cohomology have the same class, by the two exact sequences
through the image. Hence $\det V=\lambda_\psi|_{S_X}$, by
Proposition~\ref{iia:character}: the determinant on the kernel is
quadratic, and so is unchanged by dualizing. The additional good point
leaves the middle cohomology unchanged. Finally, $H_\phi$ and
$W^\bullet$ have the common finite associated graded of Step~2 in each
corrected degree; since $S_X$ is finite, this identifies their
representations. This proves \eqref{iis:Dstar}.
\end{proof}
\space

\subsection{The character on the components}
\label{iis:componentproof}
By Proposition~\ref{iis:orientation} the measured coefficient is
determined by the graded $C$-module $D_*^\bullet$. In this subsection
we compute its Euler character on $S_X$. It is inflated from the
component group $\Gamma_X$, and it equals the Euler character of the
residue $V_\beta^\bullet$ of the framed cohomology at an auxiliary
pure ungraded parameter $\beta$, whose reduced centralizer has a torus
as identity component and $\Gamma_X$ as component group
(Lemma~\ref{iis:componentEuler}). With Lemma~\ref{iib:extreme} this
expresses the automorphic multiplicities through $V_\beta^\bullet$, in
\eqref{iib:betam}.

Let $C_X$ be the reduced shifted centralizer of the group being
measured, that is, the preimage of $\Gamma_X$ in the adjoint
calculation, as in \eqref{iib:reduced}. Thus $C_X$ is the group $C$ of
Proposition~\ref{iis:orientation}, written so as to record the central
diagram, and its identity component is $C_0$.

Let $D_1$ be the identity component of the subtorus of $T^\perp$
(\S\ref{iib:branch}) fixed by the action of $\Gamma_X$ on the chamber.
It contains the grading torus and, by averaging in the open chamber, a
direction regular for $C_0$. It also contains the shift of the ordered
family, lifted along the grading; if a finite cover is used, take the
lift of the grading there, and keep all the deck translations in the
original prescription of the central lattice.

At a general torsion point $z\in D_1$ put $\beta=\tau z^{\deg}$. Its
reduced centralizer is $Z_{C_X}(D_1)$, with identity component $T$ and
component group $\Gamma_X$. Indeed, in a faithful representation the
distinct $D_1$-weight blocks on a lift of degree one are separated once
$z$ avoids the finitely many proper translates on which eigenvalues on
two blocks coincide, and such torsion points exist by density. An
element commuting with $\beta$ preserves the blocks, and therefore
commutes with the twist, with $\tau$ and with the grading; hence it
belongs to the shifted centralizer, with its lifting condition.
Conversely, the subgroup of the shifted centralizer that centralizes
$D_1$ commutes with $\beta$. Regularity and the chamber representatives
give the assertion on components. The parameter $\beta$ is pure and
ungraded, but it need not be elliptic.

\paragraph{One compact test object before completion.} We realize the
free measurement, without the old incidences, by one compact test
object common to the shifted point and to the auxiliary parameter $\beta$. This
concerns the unrestricted test object, before the comparison with the
reference in \eqref{iis:Dstar}; the member selected by the old
incidences plays no role.

At each free place, including the additional good place, on the quasi-split
end, fix the rational Whittaker datum
$\mathfrak w=(N_{\mathfrak w},\psi_{\mathfrak w})$, and let
$\mathcal H$ be the smooth Hecke algebra of the local group. The
$\mathfrak w$-coinvariants of the left action on $\mathcal H$, with the
right action kept, form a right module that represents the functor of
coinvariants by tensor product over $\mathcal H$: indeed
$\mathcal H\otimes_{\mathcal H}M=M$ for every smooth module $M$, and the
two quotients commute. Integration against the inverse character
identifies this right module with the compactly induced Whittaker
module, in the convention for right modules. At a fixed right compact
open level each orbit of $N_{\mathfrak w}$ contributes zero if
$\psi_{\mathfrak w}$ is nontrivial on its stabilizer, and one line
otherwise, by the sum over the orbit weighted by the character; this
verifies the identification also on passage to the union of the
levels.

Next take the sum of the depth pieces that meet either of the two
finite lists of local parameters, including their required transports
and the normalized parabolic inductions used below. There are only
finitely many, by local finiteness at each scalar point, and they are
finitely generated projective in characteristic zero, by
\cite[Proposition~5.10 and Corollary~5.12, pp.~20--21]{iibDHKMbanal},
applied after the inversion of the group, which exchanges left and
right modules. The direct sum is therefore a retract of a finite sum of
compact inductions: choose generators and their compact open
stabilizers, and split the resulting epimorphism. Passing to a common
smaller level realizes each of these summands by averaging. At either
completion the other depth pieces contribute zero, first on irreducible
representations and then, by exactness, on each finite scalar
quotient. The argument of \S\ref{pi:chamber-tests-s1} identifies the
dual projective there with the completed generic projective,
compatibly on the successive quotients, by projectivity and Nakayama's
lemma.

We take these retracts at these places on the quasi-split reference
end, the spherical projectors elsewhere and the same central
projection, keeping the full rational sum on that end, and the
transposed retract on the opposite test object. In the family of
Proposition~\ref{iid:enlarge} the other prescribed inner forms keep
their own test objects. Indeed, the reference has $E_*=k$, and the
matrix comparison of Lemma~\ref{iib:extreme} identifies the unprojected
measurement of each end $a$ with $\Hom_k(E_a,T_*)$. It therefore
suffices to realize on the reference end the free test object used to
compute $T_*$, and no Whittaker datum on another inner form is needed.
The resulting idempotents act at finite level, before completion.
Hence, for each finite list of coefficients, the two germs use the same
compact measurements and the same stationary matrix maps on them. This
is the common realization needed when the proof below passes through
the algebraic generic point.

Let $H_\beta^j$ be the $T$-invariants of the unrestricted framed
cohomology at $\beta$, and put
$V_\beta^j=H_\beta^j/\mathfrak m_\beta H_\beta^j$ on the formal torus of the ordered family. Thus only the torus is divided out before the residue is taken.
The free calculation at $\beta$ is Step~1 of the proof of
Proposition~\ref{iis:orientation} with empty negative part. By purity
only degree variables occur, with no geometric equations, and the Lie
algebra of the reduced centralizer is the transverse Cartan
subalgebra. In particular each $H_\beta^j$ is finite over the ordered
formal ring $R=k[[\Lie T^\perp]]$, and only finitely many $j$ occur, by
pairing with the regular representation of $\Gamma_X$.

\begin{lemma}[The component character]\label{iis:componentEuler}
Let $p\colon S_X\to\Gamma_X$ be the projection of
\S\ref{iib:gradedassembly}. As virtual representations of $S_X$,
\begin{equation}\label{iis:betaeuler}
 \chi_{S_X}(\Res^{C}_{S_X}D_*^\bullet)
                 =p^*\chi_{\Gamma_X}(V_\beta^\bullet).
\end{equation}
\end{lemma}

In \eqref{iis:Dstar} the graded module $D_*^\bullet$ is restricted from
$C$ to $S_X$ degree by degree, whereas \eqref{iis:betaeuler} says that
its Euler character is inflated from $\Gamma_X$ along $p$. The lemma
concerns the Euler character only, not the individual degrees.

\begin{proof}
\emph{The Euler fiber at the arrow.}
Set $M^j=(H^j L)_{w=0}$ and let $k_b$ be the residue field of $B$ at
zero. We first prove
\begin{equation}\label{iis:inflation}
 \chi_{C_X}(D_*^\bullet)
     =\operatorname{Inf}^{C_X}_{\Gamma_X}
          \sum_j(-1)^j\chi_{\Gamma_X}
             (k_b\otimes_B^{\mathbf L} Z^j),
         \qquad Z^j=(H^j W_f)^{C_0}.
\end{equation}
All $Z^j$ are finite over $B$, and only finitely many are nonzero, by
the bounds on finite-dimensional coefficients. For the left side,
total finiteness also follows from \eqref{iis:exteriorcut}.

For a basis $(Y_i)$ of the reduced Lie algebra, with coordinate
functions $\xi_i$, the operator $\Theta=\sum_i \xi_i\,d(Y_i)$ of the
infinitesimal action on $M^j$ is equivariant and $A$-linear, since the
tautological infinitesimal conjugation field on the base is zero. It is
locally nilpotent. Indeed, after the localization of Step~4 of the
proof of Proposition~\ref{iis:orientation}, only the coefficient of
weight zero survives in weight zero, by \eqref{iis:localizedcut}. In
each finite pairing, diagonal invariance transfers the tautological
action to the negative of the action on the representation, which is
locally nilpotent there by the complete return. Such pairings detect
all finite-dimensional representations, and the localization is
injective on $M^j$.

First consider a coherent equivariant submodule $M$ of $M^j$. Fix $s$
preserving the chosen Borel pair in a given component of $C_X$. The
action of $s$ on the torus has finite order, since a power of $s$
belongs to the torus. Take the vector $h_s$ of $(\Lie T)^s$ at the generic point of the
ordered family, over the fraction field $K_s$ of the formal power series
ring of this space at zero. It is regular, since a chamber average is
regular. Here and below the torus $T$ of the reduced group has the same
Lie coordinates as $T^\perp$.

For $x\in T$, the alternating trace of $sx$ on the derived residue of
$M$ at zero equals its alternating trace on the derived fiber at $h_s$.
Indeed, both evaluations factor through completion in all entries of
the arrow. This flat completion is a regular power series ring, over
which there is a finite equivariant minimal free resolution: lift the
finite residue representations by exact invariants on successive jets,
and repeat on the kernels; regularity terminates the resolution. Both
points are fixed by $sx$, and they give the same alternating sum on the
generating spaces.

Compute the second fiber first by derived change of the connected
invariant base to $K_s$, and then by taking the underived equivariant
fiber on the orbit $C_0/T$ at $h_s$. Indeed, Chevalley restriction
identifies the base with the Weyl quotient, which is regular by the
polynomial invariant theorem for Weyl groups. On the regular
semisimple locus the Cartan cover is \'etale and the adjoint quotient
is smooth, as one sees by conjugating the Cartan subalgebra of the ordered family and
using the nonzero root differentials. Hence this base change gives the
orbit itself, where evaluation on equivariant modules is exact, by
descent. On the first change of base $\Theta$ is still nilpotent on
cohomology, since a common power vanishes on generators of $M$, and it
is still the infinitesimal operator of the arrow, since in computing
the tensor product over $B$ the base resolution has trivial connected
action. On the orbit fiber the operator is therefore the differential
of the torus at $h_s$, so that all weights there vanish on
$(\Lie T)^s$. Only $s$-fixed weights can contribute to the trace of
$sx$, and every such weight vanishing on this subspace is zero, by
averaging.

The zero weight gives exactly the connected invariants on the orbit,
by evaluation, with the action of $s$ kept. Invariants commute with the
preceding derived base change, by exactness, using for instance the
bar resolution with the simultaneous action of $s$ on the base and the
module. Hence the trace equals that on $K_s\otimes_B^{\mathbf L}M^{C_0}$.
It can be evaluated at the origin instead, by a finite equivariant free
resolution over $B$ obtained by lifting generators by finite averaging.
This proves the inflation for $M$. Indeed, the conjugates of $sx$, as
$x$ varies, are dense in the component: in the differential of
conjugation the determinant of $1-\Ad(sx)$ on each root orbit is
generically nonzero, since the sum of those roots, all of the same
sign, is nonzero, and varying $x$ supplies the torus directions.
Characters on these dense sets determine the virtual representation.

For each irreducible representation of $C_X$ choose $M$ containing
generating sets over $B$ for the finitely many covariants of the full
module meeting this representation in the Koszul resolution for the
arrow, and also for all the connected invariants; such a submodule is
obtained by taking their finite translation spans and generating over
$A$. The relevant Koszul spaces and maps are unchanged, so that the
same identity holds for $M^j$, coefficient by coefficient. In the
finite filtration by the arrow only finitely many $j$ occur for any
fixed representation, also after the finite geometric cut. Summing
with signs computes the left side of \eqref{iis:inflation}, and gives
its right side with $(M^j)^{C_0}$ in place of $Z^j$.

To make this last replacement, evaluate the Euler fibers over $B$ at
the image of $t\,dm$ over $k((t))$. This point is fixed by all
components, so that the same free resolution argument applies, even if
the point is singular for the map from the space of the arrow. All
denominators of $\Sigma$ are invertible there. By
\eqref{iis:localizedcut} and its weight calculation, the map from $W_f$
to $L$ induces an isomorphism on connected invariants after
localization. Derived evaluation therefore gives equal Euler
characters, which proves \eqref{iis:inflation}.

\emph{Comparison with the auxiliary parameter.}
We prove, in every original degree $j$,
\begin{equation}\label{iis:allcomponents}
         \chi_{\Gamma_X}(k_b\otimes_B^{\mathbf L}Z^j)
                              =[V_\beta^j].
\end{equation}
In particular the left side of this formula is effective. The
assertion includes the action of $K_X$, although $K_X$ fixes every
coordinate of the ordered family.
\space

The proof of \eqref{iis:allcomponents} has three parts. We show that
stationary operations realize all equivariant matrix jets at a tuple,
that $H_\beta^j$ is free over $R$, and finally that the two germs, at
the shifted point and at $\beta$, are the two specializations of one
quotient at the generic point of $D_1$.

\emph{The jet calculation.} We first show that all equivariant matrix
jets at the tuple are realized, both at the auxiliary parameter $\beta$ and at the
generic points used below. Choose a finite tuple containing a lift of
degree one, together with enough words that their images span the
image algebra in a faithful linear representation. Its orbit under the
identity component of the dual group is closed. Indeed, this algebra is
semisimple, by reductivity of the closure of the image, so that the
tuple acts completely reducibly; equivalently, if the tuple lies in a
parabolic subgroup, then so does the closure of the image, which in
characteristic zero can be conjugated into a Levi subgroup of that
parabolic. For a tuple in given components of the L-group one uses the
parabolic limit under a cocharacter of the identity component: the
closure preserves the corresponding weight filtration, and the same
argument with the Levi subgroup applies. By the descending chain
condition the tuple can be enlarged so that its centralizer is exactly
the required one.

The degree twists are transverse to simultaneous conjugation. Indeed,
an infinitesimal conjugation of the entry $g$ of degree one has the
form $(1-\Ad(g))a$ in translated coordinates, and it pairs to zero
with every fixed direction of the torus. The invariant form is
nondegenerate on the transverse torus, as one sees on its rational
cocharacters, using a positive definite form invariant under the Weyl
group and the pinning. Thus the conormal bundle of the orbit surjects
onto the linear coordinates of the torus, and this gives all
equivariant matrix jets. In detail, the orbit is closed in the affine
space of tuples, so that functions with coefficients extend from it,
and its conormal powers give the symmetric powers of its conormal
bundle, since both spaces are smooth. On each such power we use the
preceding surjection at the chosen point, transport it over the orbit
and lift the resulting sections to the affine space; exactness of
reductive invariants makes the lifts equivariant. Induction on the
order of the jet gives the claim, the first derivative being
determined to one order less. A required representation of a
reductive stabilizer can be cut out of the restriction of a
representation of the ambient group, since functions on the stabilizer
are restrictions of functions on the ambient group and every
finite-dimensional representation embeds into a finite sum of copies
of the regular representation: take a finite span of matrix
coefficients and split it by reductivity. The construction in central
weight zero can be made on the central quotient. All these operations
take place on the given components of the L-group containing the
tuple, with their intertwiners of coefficients.

\emph{Freeness.} Next we show that $H_\beta^j$ is free over $R$. We use
the compact derivative of Step~3 of the proof of
Proposition~\ref{iis:orientation}, now on the pure free test object,
before any old incidence, and we first explain why the first product
rule applies to the whole regular coefficient. The free local source
gives the same two vanishings of positive Ext groups, with any finite
stationary spectators. In the compact insertion we keep the adjoint
coefficient and project the top compact term to the dual of the
transverse torus by the invariant form; this projection pairs with
the directions of the torus fixed by the pure Langlands parameter. The
geometric Weil actions on the legs have zero commutator. For a degree
return, the supported Casimir, paired with such a direction $a$,
differentiates that return along $a$, and the vector $a$ is unchanged
by all preceding transports, since both the pure Langlands parameter
and the twist in the ordered family fix it. Summing the crossings gives the degree on
the original curve times that differential, also when the geometric
lifts are permuted, and by composition this computes the derivative of
any stationary matrix of tuples. The identity holds on the finite
stationary diagrams with their disjoint homotopies, before the
simultaneous projection. On completing into the chosen factor, a
product of $n$ vanishing scalar factors loses at most one factor, and
the other simultaneous points can be separated by excursion operators.
Compressing the scaling on the input and dividing by the resulting
unit, as in that step, we obtain the first-order relation on the pure
frame, with the additional cotangent coefficient. In particular, for a
rectangular matrix $\Phi$ killing an input $u$ it gives
\[
                         \Phi v=-(d\Phi)u
\]
for a vector $v$ on the input with this additional coefficient. Only
this relation is needed.

The relation passes to formal matrices $\Phi$. Approximate $\Phi$ by
matrices $\Phi_N$ with entries in the ring, such that $\Phi_Nu$ lies in
the $N$-th power of the invariant scalar ideal on the target; this is
possible by jet lifting, since the ordered formal ring is finite over its
invariant ring, with a unique point over the origin. Append to
$\Phi_N$ the identity columns multiplied by all monomials of degree $N$
in generators of this ideal, taking these generators at finite level,
and choose additional inputs so that the enlarged matrix vanishes
exactly on the augmented vector. When the relation is applied to this
matrix, the extra columns have order at least $N$ and their derivatives
order at least $N-1$. Hence $-(d\Phi)u$ lies in the closure of the
image of $\Phi$ on the completed target with the additional
coefficient, and this image is closed, by finiteness over the complete
noetherian scalar ring. The assertion follows also for summands, by
including the equations for the complementary input.

Now pair with the left regular representation of $\Gamma_X$;
evaluation at the identity gives $H_\beta^j$. On this coefficient a
matrix of series is represented by the diagonal list of its translates.
Apply the relation to a matrix of generators of the relations on a
minimal $R$-generating column $u$ of $H_\beta^j$. Evaluating at the
identity gives the displayed relation for the coordinate derivatives,
without taking invariants under $K_X$. Write $v$ in the same
generators. By minimality, a nonzero relation has positive order; let
$l$ be the least order of a nonzero relation. In characteristic zero
some coordinate derivative of a leading term of such a relation is
nonzero, and by the displayed relation it gives a nonzero relation of
order $l-1$, since the terms involving $v$ have order at least $l$.
This contradicts the choice of $l$. Hence $H_\beta^j$ is free, and
averaging a lift of a basis of the residue gives
$H_\beta^j\simeq R\otimes V_\beta^j$, with its diagonal semilinear
action.

\emph{The common quotient.} Finally we compare the two germs through
one quotient at the algebraic generic point of $D_1$, where we take the
common compact test object constructed before the lemma. First impose
the full closed scalar character there. Then, on a given finite
coefficient, divide further by the images of every stationary
rectangular matrix, linear combinations over $k(D_1)$ allowed, whose
value on the tuple is zero. Both operations commute with extension of
fields: for the second, the kernel of evaluation on a finite list
commutes with extension, and the images on the finite scalar quotient
are spanned by finitely many such lists. The second quotient is
needed, since the quotient by the positive invariants alone can leave
a nonreduced fiber, such as $k[[x]]/(x^2)$ for a reflection.

We embed $k(D_1)$ in each of the two formal fraction fields along
$D_1$, by translating the formal torus to the point in question; its
generic point is regular for $C_0$. Explicitly, after the central
projection write the full completed Cartan ring of the ordered family in logarithmic
coordinates as $k[[y,y']]$, with $y$ the coordinates on $\Lie D_1$ and
$y'$ a complementary list of coordinates vanishing there. Localizing at
the ideal $(y')$ and completing gives $\operatorname{Frac}(k[[y]])[[y']]$.
The map from $B$ to this ring at the shifted germ is flat: the Cartan cover of the ordered family of the connected quotient is \'etale at this regular
generic point, and localization and completion are flat. The same
coordinates at the other germ are obtained by translation, and the
residue $y'=0$ is taken only after passing to these rings. The field
$k(D_1)$ embeds in each of these residue fields, since completion of
the torus at a smooth point is injective on the local ring.

The completed measurements may be used in computing this quotient, for
the following reason. Work first with the excursion operators on the
original finite-dimensional coefficients, and include the evaluation
on the whole algebraic family as another factor, even if a coefficient
is absent. This algebra is finite over the controlling algebra: the
action is on a finite module, and the coordinate ring of the additional
torus is finite over the spherical image at a split place, by the
power map and the finite Weyl quotient, as in \S\ref{iis:volumes}.
Projection to the family followed by expansion in the ordered formal
ring at either endpoint extends to the simultaneous completion at that
endpoint, and it takes the chosen scalar ideal into the ideal of the
point. For a finite module the scalar tensor product with this
completed algebra is exactly its selected completion, so that extending
further along this expansion computes the original scalar tensor
product. The same applies simultaneously to the sources, targets and
maps of every finite list of rectangular matrices. This argument uses
the map from the full closed algebra, including the operations on the
pinned components.

At the shifted endpoint the image of this algebra in the completed
degree family is the whole invariant base $B^{\Gamma_X}$. Indeed, the
conormal argument above applies to the whole Lie arrow at the closed
tuple: in the entry of degree one the fixed Lie algebra of the tuple
pairs nondegenerately with itself by the invariant form. For this use
reductivity of the closure of the tuple, and split off its invariant
part by the form, with the fixed central directions removed. A
commuting variation annihilating the conormal would pair trivially
with this fixed algebra, and hence be zero. Thus invariant jets of all
orders lift, and the invariant and the entry topologies are cofinal on
scalar functions, by Step~2 of the proof of
Proposition~\ref{iis:orientation}. The image is closed, since the base
is finite over the completed controlling algebra, again by the finite
map from the torus of the ordered family. The same proof at $\beta$ gives
$R^{\Gamma_X}$. The excursion operators themselves act through these maps,
by the contraction in Step~1 of that proof. On the transverse
completion at the generic point of $D_1$ all geometric deformations on
the shifted side disappear: the determinants of the linear differences
are nonzero on $D_1$, by restriction to the grading direction, and
therefore units there. Hence the stationary matrices also act by their
values on the degree family, by the augmentation argument in Step~4 of
that proof.

On either transverse completion of the ordered family the closed quotient now imposes the
positive invariant ideal, of finite colength. To see the precise group
here, use the chamber action together with the connected Weyl group at
the shifted end. The pointwise stabilizer of the fixed subspace has no
additional Weyl factor, because it contains a regular chamber vector.
The setwise stabilizer modulo the pointwise one acts faithfully on the
field of the subspace. Localization, completion and extension to the
residue field of the ordered formal ring therefore leave only the pointwise group, by
descent on the finite orbit of primes as in the proof of
Lemma~\ref{iib:det}. It is the image of $\Gamma_X$ on the coordinates.
At the pure end use the chamber action alone. At both ends keep the
whole stabilizer on the modules.

The additional quotient imposes exactly the maximal ideal of the
ordered formal ring before the invariant pairing. Indeed, a vanishing matrix
maps into that ideal times the module. Conversely, the equivariant
multiplication from the list of linear coordinates generates this
submodule: realize the representation on the coordinates inside an
ambient representation, and lift the multiplication to the finite jet
left by the scalar quotient, using the closed orbit at the generic
point. This argument applies to the pairings, by exact invariants. Lift
also the projector onto the regular coefficient $k[\Gamma_X]$ and its
right translations; their induced maps do not depend on the lifts, by
the very quotient used here. On the shifted side connected descent over
$C_0/T$ leaves the fiber of $Z^j$, by evaluation and torus invariants.
On the pure side the free description gives the scalar extension of
$V_\beta^j$: on the paired regular representation, evaluation at the
identity recovers the space before the invariants of the components,
and right translation acts on this space by the given component. This
includes $K_X$.

These representations come from the same quotient over $k(D_1)$.
Injectivity of both field embeddings and constancy of the character in
the pure germ prove constancy with the same value in the shifted germ.
Repeat on the full algebraic torus with $k[K_X]$ as regular
coefficient; the stabilizer modulo $T$ at the generic point of the ordered family is
$K_X$, by separation of the blocks of the full torus. The two
dimensions now give
\[
                        \operatorname{rank}_B Z^j=\dim V_\beta^j .
\]
Thus at the earlier transverse completion the finite module has
residue dimension equal to its rank, and so is free: a surjection from
that many generators has torsion kernel inside a free module over a
domain. Flatness over $B$ gives the vanishing of the higher Tor groups
at the generic fixed point of the ordered family. A finite equivariant free
resolution of $Z^j$ over $B$ has the same alternating character on its
generators there and at the origin, since the chamber representatives
fix the point. This proves \eqref{iis:allcomponents}. Summing with the
Euler signs in \eqref{iis:inflation} and restricting to $S_X$ gives
\eqref{iis:betaeuler}.
\end{proof}

\begin{remark}\label{iis:componentsubtorus}
The proof of \eqref{iis:allcomponents} works also with the fixed torus
of a subgroup in place of $D_1$. As component group at the new auxiliary
parameter use the preimage in $\Gamma_X$ of the pointwise stabilizer of
that torus; it contains $K_X$. The fixed torus still contains the shift
and a regular direction. Use its pointwise group for the regular
coefficient, and restrict the same resolution over $B$ to this group.
In particular, for a reflecting hyperplane this gives the restriction
of $[V_\beta^j]$ in each degree.
\end{remark}

Consequently, by \eqref{iib:absolute}, \eqref{iis:Dstar} and
\eqref{iis:betaeuler}, the automorphic multiplicities on the finite
families of Lemma~\ref{iib:extreme} are
\begin{equation}\label{iib:betam}
                  m_a=\left|[B_a,\chi_{\Gamma_X}
                                   (V_\beta^\bullet)]_{\Gamma_X}\right|,
\end{equation}
with $B_a$ as in \S\ref{iib:gradedassembly}. Indeed, pairing $E_a$ with
$\lambda_\psi|_{S_X}\otimes p^*r$, for a virtual representation $r$ of
$\Gamma_X$, amounts to pairing the coinvariants
$(\lambda_\psi^{-1}\otimes E_a)_{\ker p}$ with $r$.
\space

\subsubsection{Restriction of the pure measurement to \texorpdfstring{$K_X$}{K\_X}}
\label{iis:orderedtypes}

We now determine, degree by degree, the restriction of
$V_\beta^j$ to the subgroup $K_X$ of $\Gamma_X$ that acts
trivially on the transverse torus. The answer is the generic
measurement on the inducing Levi subgroup. The proof computes
the trace of a projector onto each isotypic part for $K_X$ in
two ways: at the generic point of the ordered family by Galois
descent, and by the comparison with the Levi subgroup at that point,
Proposition~\ref{iis:gradedarrays}.

Put $r_X=\chi_{\Gamma_X}(V_\beta^\bullet)$, the Euler character
of $V_\beta^\bullet$, and let $\bar\Gamma_X=\Gamma_X/K_X$ be the
effective quotient. Write $r_{g,X}^j$ for the generic
measurement in degree $j$ of the ungraded parameter on the
inducing Levi subgroup of the pure enlargement of the diagram
$X$, with the prescribed central lattice and central data. It
is a representation of $K_X$, which is the reduced group of
this parameter by the centralizer calculation in
Lemma~\ref{iis:leviunit}. For $X=1$ we have $r_{g,1}^j=r_g^j$,
the measurement of Proposition~\ref{iis:ordinaryrestriction}.

\begin{proposition}\label{iis:gradedstabilizer}
On every diagram of Lemma~\ref{iis:pass} and in every degree $j$,
\[
         \Res^{\Gamma_X}_{K_X} V_\beta^j
                       \simeq r_{g,X}^j .
\]
In particular
\begin{equation}\label{iis:rankline}
       (V_\beta^\bullet)^{K_X}=k[0]
          \quad\text{as graded spaces},\qquad
       \Res^{\Gamma_1}_K r_1=\one .
\end{equation}
\end{proposition}
\begin{proof}
\emph{Step 1: the stabilizer at the generic point of the ordered
family.} Work over the function field of the full transverse torus of
\S\ref{iib:branch}. There the stabilizer of the tuple, modulo the
full fixed ambient center, is an extension of $K_X$ by $T$.
Indeed, the degree-one entry separates the weights of this torus,
so the stabilizer lies in the Levi subgroup that the torus
determines, and after the ambient projection its fixed central
directions are exactly $T$. For the finite part, the image of the
fixed center of the Levi subgroup in the adjoint calculation lies
in the connected fixed torus of the omitted roots of
Lemma~\ref{iib:properK}, whose Lie algebra lifts from the fixed
Levi center by the central isogeny and averaging over a finite
group. Hence every remaining fixed central element differs from
an element of this torus by a fixed ambient central element. If the pure
enlargement adjoins linear factors as in \S\ref{iib:partner}, these
factors have scalar centralizers; if it is the group of
Proposition~\ref{iid:enlarge}, its derived group is unchanged and its
quotient is a torus, by Step~2 of the proof of that proposition. In
both cases the induced quotient makes the same correction as in
\eqref{iib:reduced}. Thus the calculation below sees the
full fixed center of the Levi subgroup.

\emph{Step 2: projectors onto isotypic parts.} Let $U$ be a
finite-dimensional stationary coefficient, a representation of
the ambient central quotient. At the generic point of the ordered
family one
can project onto any prescribed $K_X$-summand of $U^T$,
multiplicity indices included. Indeed, the projector, extended by
zero on the other weights of $T$, is a matrix commuting with the
stabilizer of the tuple. It therefore extends from the closed
orbit of the tuple, by the matrix calculation in
Lemma~\ref{iis:componentEuler}, and expansion into matrix
coefficients writes it, over $F_\perp$, as a linear
combination of retained operations on the prescribed component
of the L-group. Every finite-dimensional representation of $K_X$
arises as such a summand: extend it from the stabilizer, with
trivial action of $T$.

\emph{Step 3: the trace at the generic point of the ordered family.} Let the
projector of Step~2 have image $U_0$. Its trace on the compact
generalized eigenspace of the simultaneous parameter, computed
with the common free test object, is
\begin{equation}\label{iis:orderedpair}
                \dim(U_0\otimes V_\beta^j)^{K_X}.
\end{equation}
To see this, expand at $\beta$ as in the comparison over the full
torus in the proof of Lemma~\ref{iis:componentEuler}; the
expansion embeds the function field into the formal fraction
field. At the generic point the algebra over the ordered family is a field
extension on which $\bar\Gamma_X$ acts faithfully, so this
quotient contributes no inertia, and Galois descent identifies
the extension of the invariant pairing to the ordered family with the pairing
for the stabilizer. On the chosen summand the $T$-invariants
leave $H_\beta^j$, and freeness, with an equivariant basis lifting
a residue basis, gives \eqref{iis:orderedpair}, because $K_X$
acts trivially on the base. A further quotient by matrices that
vanish at the point changes nothing here, since over $F_\perp$ the stationary matrices act by their values.

\emph{Step 4: the trace by the comparison with the Levi
subgroup.} We compute the same trace by
Proposition~\ref{iis:gradedarrays}. Its cofactor
\eqref{iis:cofactor} is generically nonzero, by the stabilizer
found in Step~1, and the Langlands parameter on the Levi subgroup
is elliptic, with trivial Arthur homomorphism and finite abelian
projection, by \S\ref{iib:twolevi}. Apply the proposition to the
generalized eigenspace of $\tau$ on the Levi subgroup, invariant
under its central lattice, with all the flags of normalized
induction, and restore the degree variables. The matrix on the
restricted coefficient acts by the same evaluation, since by the
argument following \eqref{iis:family} the degree action on the
target generalized eigenspace has no nilpotent part. The
representation $U_0$ now lies in the summand on which the center
of the Levi subgroup acts trivially, and the projection kills all
other summands.

\emph{Step 5: the local ranks.} Choose one level that realizes
the common free test object and its transpose. In the compact
picture, convolution at finite level on the full induced array is
a matrix of Laurent polynomials in the twist: only finitely many
double cosets are relevant, and on each compact piece the twist
is a single monomial. The same holds for the central projections.
The common idempotent therefore has locally free image over the
algebraic torus of twists, and its rank can be computed at the
pure parameter. This applies also on the image of the stationary
projector: after restriction of the coefficient, the surviving
part is the constant summand for the stabilizer on the Levi
subgroup, and the local operations commute with these matrices.
At the pure specialization all constituents of the full local
induction have the prescribed local semisimple parameter, by the
compatibility of semisimple parameters with parabolic induction
\cite[Theorem I.9.6]{iiaFS}, and the module
at finite level has a finite composition series, so the scalar
ideal acts nilpotently on it. Hence, by the construction of the
projective before Lemma~\ref{iis:componentEuler}, the idempotent
computes exactly the generic coinvariants at every free place.
On the formal lattice this also follows from the fact that a
power of the scalar ideal maps the lattice into its product with
the maximal ideal of the twist.

Heredity of Whittaker coinvariants under normalized parabolic
induction turns the generic test object into the generic test
object on the Levi subgroup, also when a specialization is
reducible. At every other place the Iwasawa decomposition turns
the spherical test object into the spherical test object on the
Levi subgroup. These statements hold on the measured multiplicity
spaces in each degree, by exactness, or by applying the functors
to a composition series of the bounded heads of
Theorem~\ref{iim:comparison}. Therefore the trace on the array of the ordered family is $\dim(U_0\otimes r_{g,X}^j)^{K_X}$. The finitely many
deck choices of central lattices are already counted in the field
and volume calculation of Proposition~\ref{iis:gradedarrays}, so
no further sum over them enters.

\emph{Step 6: conclusion.} Equality with \eqref{iis:orderedpair}
for all $U_0$ proves the isomorphism of representations of $K_X$.
For $U_0=k$ the calculation has no legs, so it lives in degree
zero, and its dimension is one by Lemma~\ref{iis:leviunit}; this
is the first part of \eqref{iis:rankline}. For $X=1$ the second
part is \eqref{iib:orderedQ}.
\end{proof}

When the connected shifted centralizer is a torus, the comparison
holds degree by degree already for the graded module $D_*^\bullet$
of \eqref{iis:Dstar}, and not only for the Euler character of
Lemma~\ref{iis:componentEuler}.

\begin{corollary}\label{iis:toralrestriction}
If $C_0=T$, then for $\widetilde K_X=p^{-1}(K_X)$
in $S_X$ and every degree $j$,
\[
           \Res^{C_X}_{\widetilde K_X}D_*^j
                           \simeq p^* r_{g,X}^j .
\]
\end{corollary}
\begin{proof}
The weight modules are free, by the differentiation argument of
Lemma~\ref{iis:componentEuler}, now with derivatives in all
directions of $T$, and their ranks are read off at the generic point of the ordered family.

In Step~3 of the proof of Proposition~\ref{iis:orientation} keep
the compact top with values in the cotangent space of $T$. Since
$C_0=T$, all directions commute with the arrow and the reference,
so the same calculation differentiates every stationary matrix in
every direction, on the whole geometric test object. The
additional exterior factor of \eqref{iis:geometriczero} is
removed by inclusion and projection, because the stationary
matrices and their symbols act by the identity on it; the
derivative itself need not preserve the summand.

For a weight $\lambda$ of $T$ that is trivial on $m$, pair with
the finite-dimensional representation
$\operatorname{Ind}_T^{C_X} k_{-\lambda}$ of the reduced group.
Lift the projector onto it, and the analogous cotangent summand,
as in the jet calculation of Lemma~\ref{iis:componentEuler}.
Evaluation at the identity coset gives $H^j(L)_\lambda$. On this
coefficient a scalar series on the ordered formal ring $A=B$ is
represented by the diagonal list of its translates. Consequently
a relation matrix $G$ on a minimal generating column $u$ of this
finite module satisfies the relation $Gv=-(dG)u$ of that lemma,
also for formal entries, by the approximation argument there.
Differentiating a relation of least order would lower that order,
so the weight module is free.

At the generic arrow only the trivial weight of $T$ survives in
weight zero for $m$. Indeed, \eqref{iis:localizedcut} leaves only
the coefficient there, and every nonzero weight evaluates
nontrivially on the generic arrow, whose infinitesimal action is
locally nilpotent. By freeness the other weight modules vanish
already over $A$, and there is no higher Tor in this weight. The
group $K_X$ acts linearly on the $T$-invariant module, and its
isotypic projectors split off free summands over the local ring,
whose ranks at the residue and at the generic point of the ordered family
coincide. By the common quotient over the full torus, the latter
ranks are those computed with $U_0$ in the proof of
Proposition~\ref{iis:gradedstabilizer}. This proves the assertion
in each degree.
\end{proof}
\space

\subsection{The action on the invariant line}
\label{iis:reflectionsection}

By \eqref{iis:rankline} the $K_X$-invariants of the ungraded
measurement form a line in degree zero, on which $\bar\Gamma_X$
acts by a character. This section gives a criterion for this
character to be trivial: a nonvanishing condition at the wall of
each reflection, and a regular unit evaluation at the common fixed
torus (Lemma~\ref{iis:wallcharacter}). At the fixed torus of a
subgroup the corresponding line carries the restriction of the
character, by Remark~\ref{iis:componentsubtorus}. In particular the criterion uses
neither the regularity of an Eisenstein series at a shifted
parameter nor an identification of full completed modules at two
different points.

At a torsion point of the pure ungraded family we use the compact
test object of Lemma~\ref{iis:componentEuler}, and for its dual the
opposite lattice with the transposed retract. We say that the
\emph{analysis has a nonzero value} at the point if some compact
input in the image of the selected test object has a nonzero value,
under the analysis $\mathcal F$ of Theorem~\ref{thm:ordinary},
extended algebraically to the point, in the unitary part of the ordered family
of the pure inducing datum, with the indicated central projection.
This is a condition on the selected compact test object. On the
common fixed torus, a \emph{regular unit evaluation} is a linear
map from the invariant module to the ordered formal ring,
linear over the invariant scalars, that takes some section to a
unit. A nonzero value of the analysis gives one: take a nonzero
coordinate of it in the compact picture. Its linearity over the
scalars follows from Propositions~\ref{in:levi}
and~\ref{prop:induced} and the finite projection of
\S\ref{iib:branch}. More explicitly, the analysis of a compact
vector is rational in the twist and regular at the unitary point,
and an excursion operator multiplies it by its value on the ordered family,
first rationally and then on the local ring. Expansion therefore
extends the evaluation through the simultaneous completion at this
point. The excursion operators give the entire invariant base, by
the jet calculation, and the other generalized eigenspaces are
killed, since a separating excursion operator differs from its value on the ordered family by a unit there.

\begin{lemma}[The wall character]\label{iis:wallcharacter}
Let $s$ be a reflection of $\bar\Gamma_X$. Suppose that, at a
general torsion point of the connected fixed torus of $s$, the
analysis has a nonzero value on both of the transposed compact test
objects just described. Then $s$ acts by $+1$ on the line
of~\eqref{iis:rankline}. If this holds for every reflection of
$\bar\Gamma_X$ and there is a regular unit evaluation at the common
fixed torus, then $\bar\Gamma_X$ acts trivially on the line.
\end{lemma}

\begin{proof}
The idea is to compare the orders of vanishing along the wall of
invariant generators of the line and of the opposite line. A pair
of mutually transposed first-order operators, constructed from
compact operations, relates the two orders through an integration by
parts against the Plancherel density of Theorem~\ref{thm:ordinary},
which is a unit at the point by positivity; a spherical function of
order two along the wall then excludes a negative sign. Steps~1--4
carry this out, and Step~5 passes from the reflections to the whole
group $\bar\Gamma_X$.

The pointwise stabilizer in $\bar\Gamma_X$ of a reflecting
hyperplane is the group of order two generated by its reflection,
since $\bar\Gamma_X$ preserves a positive definite rational metric.
After taking $K_X$-invariants, the line and the opposite line are
free over the ordered formal ring, by Lemma~\ref{iis:componentEuler} and
Proposition~\ref{iis:gradedstabilizer}. The latter calculation
applies also to the dual parameters and the inverse characters:
take the dual pinning and the inverse central projections, or
dualize the generic dimensions on the Levi subgroup and the
spherical and Whittaker functors as in \S\ref{pi:chamber-tests-s1}.
Consequently the two submodules of invariants of the reflection are
free of rank one over the invariant power series ring, even if a
residue sign is negative.

\emph{Step 1: a spherical function of order two.} Pass to a general
torsion point on the fixed torus of the reflection $s$. Applied to
the pointwise stabilizer, the calculation of
Lemma~\ref{iis:componentEuler} with the regular representation as
coefficient gives the restriction of the same Euler character. In
logarithmic coordinates write $x$ for the normal variable and $y$
for the fixed ones, so that $s$ sends $x$ to $-x$. The spherical
Hecke algebra at one split good place supplies a function
$\phi=x^2c(x^2,y)$ with $c$ a unit. Indeed, the map from the ordered family to its
Satake torus is a translate of a homomorphism with finite kernel.
Let $\Sigma$ be the image of the wall there. Let $f$ be a
normalized character minus one that vanishes on $\Sigma$ with
nonzero normal derivative. Choose $g$ vanishing on all Weyl
translates of $\Sigma$ other than $\Sigma$ and generically nonzero
on $\Sigma$, and replace it by the product of its translates under
the setwise stabilizer of $\Sigma$. Then the Weyl sum $\phi$ of
$g^3f^2$ has the required order. The other translates vanish to
order at least three, and on $\Sigma$ the quadratic coefficient is
$g^3$ times a sum of squares of integers in a rational normal
direction, which is nonzero because the term of the identity is
nonzero; this calculation is in characteristic zero.

\emph{Step 2: the two lines and the transpose.} Put $h=x\partial_x$,
and let $v$ and $u$ be generators of the invariant lines of the
ungraded measurement on the two sides. In eigenbases over the ordered formal ring their
orders $n$ and $\tilde n$ are zero or one. We shall construct a
first derivative $D_h$ on the first side, its opposite row
$\mathrm{pr}'T_dW_h$ on the second side, with $W_hu=h\otimes u$ in the
horizontal lattice, and a unit scaling $l$; the column vector
$W_hu$ is taken before transposition. We first show how the compact
operations supply this pair of transposed maps.

\emph{The transpose as a compact operator.} We work at the pure
torsion point with the common finite test objects, taking
transposed retracts for the opposite central lattices. Let $\mathcal M$ and
$\mathcal M'$ be the compact units on the two sides, $\mathcal L$ and
$\mathcal L'$ the moving adjoint complexes, and $Y$ the affine curve
of good places. The scaled insertion and the opposite horizontal
space are
\[
 E_d:\mathcal M\longrightarrow H_c^2(Y,\mathcal L)(1),\qquad
                  W'=H^0(Y,\mathcal L').
\]
Both coefficients use compact supports along the bundles. In the
position variable, compact cohomology is paired with cohomology by
relative duality on the bounds and the trace of the curve:
\begin{equation}\label{iis:tracepair}
       H_c^2(Y,\mathcal L)(1)\otimes H^0(Y,\mathcal L')
                                            \longrightarrow k .
\end{equation}
On common bounds we use the diagonal in the bundle space, the
relative Verdier evaluation of the two Satake complexes and compact
integration. Extension by zero is adjoint to restriction to the
smaller bound, so the pairing does not change on a larger common
bound, and the trace on the curve uses the usual supports on the
second factor only in the position variable. All operations here
commute with the finite descent on rational forms and levels, by the
projection formula. On the empty modification this gives the usual
mass, with the reciprocal orders of the stabilizers. We show that
this pairing defines an operator $T_d\colon W'\to\mathcal M'$ before
completion.

Take a representative of $w\in W'$ on a bounded cut. At a missing
geometric point, frame the inner end of the bounded local
modification and impose the trivial basic class at both ends, with
the outer frame taken modulo its compact level. When a matrix entry
is evaluated on the compact induction generator, the primitive
together with the scaled input is a class in the fiber of the local
cup product on this correspondence. Here extension by zero imposes
the two open conditions, the outer compact induction is the compact
direct image of the constant coefficient on the discrete quotient of
frames, and restriction to the inner basic open evaluates on the
chosen generator. Passing to compact levels is exact, so this
calculation commutes with forming the fiber. We use the relative
evaluation of Step~2 of the proof of
Proposition~\ref{iis:orientation}, now with no free spectator. In
the two-term cyclic description, take compact charts for both
cochains, for their relation and for the translates used in the
differential; this is possible because the cone is finite and
compact image is the union over quasi-compact supports. The target
charts may be enlarged to contain both images.

Pull these supports back to the framed bounded cut at the geometric
trait. The pullbacks are quasi-compact, since the inner frame is
profinite and the bounded Grassmannian has quasi-compact diagonal.
Filling the trivial outer end in the exterior square maps each
pullback to the global stack at the outer level with empty
modification. This stack is discrete up to finite stabilizers, so
only finitely many rational bundles occur. On this square the
projection formula multiplies the pulled-back class, path included,
by the input function on these fillings. We enlarge the list by the
terms with empty modification on the trait and the bounded ones over
the interior, and pull it back through the finitely many compact
double cosets of the level matrices. Outside this finite list the
interior map vanishes, by disjointness of supports. In the
description by the fiber of restriction to the boundary, the empty
term at the trait is zero on this cut. Multiplication by the input
on the chosen supports is zero in both terms of the cyclic complex,
so the path relative to that zero term is zero too. Retraction to
inertia cochains therefore gives zero while keeping compact supports
in the position variable. Thus the functional $(E_d(-),w)$
of~\eqref{iis:tracepair} is represented by a unique compact
function, because the mass weights are nonzero, also on the
indicated transposed retract. No nondegeneracy is used on the side
of the coefficients.

\emph{The edge maps.} Let $\bar y$ be a good geometric point of
$Y$, and put $H_{\bar y}=H^0(\mathcal L_{\bar y})$ and $H'_{\bar
y}=H^0(\mathcal L'_{\bar y})$. Let $j\colon H_{\bar y}\to
H_c^2(Y,\mathcal L)(1)$ be the Gysin map and $\mathrm{res}\colon
W'\to H'_{\bar y}$ the restriction; they are adjoint by the trace at
the point. The stationary rectangular rows $r\colon H_{\bar y}\to\mathcal M$
have opposite columns $r^*\colon\mathcal M'\to H'_{\bar y}$. To see this,
dualize the two coefficient maps, keeping the coefficients at their
ends. Fusion preserves the pairing, by dualizing the disjoint
identification and its extension by universal local acyclicity.
Geometric paths transpose to inverse paths, and the paired partial
returns preserve the trace, so a return transposes to the opposite
inverse return, with the dual Chevalley convention. These are the
individual adjunctions of \cite[Corollary 5.2.4 and Lemmas 5.3.1,
5.3.3]{iiaLi}, before the two ends of the word are closed. For a
spherical Hecke operator at a good place we use the usual fusion on the other
blocks. The crossing of Step~3 of the proof of
Proposition~\ref{iis:orientation} gives a Gysin map at a point for
the commutator of such an operator with $E_d$, and this Gysin map
commutes with all spherical Hecke operators at good places. Hence the double commutator vanishes
on uncompleted inputs, and so does its transpose on $W'$.

We now check the two edges of the compact column. We work over an
algebra $\Lambda$ of finite type of spherical Hecke operators at good
places, containing the controlling algebra and the
scalar $\phi$ of Step~1, with its opposite $\Lambda'$ on the other
side, and we use the finite stalks of the stationary comparison and
all the simultaneous factors at these Hecke eigenvalues. The curve
cohomology of an ind-lisse cohomology sheaf $\mathcal F$ with finite
stalks over $\Lambda$ is finite over $\Lambda$: take a finite lisse
space of generators, map its tensor product with $\Lambda$ onto
$\mathcal F$, iterate on the kernels, and argue by descending
induction from the bound on the cohomological dimension of the
curve. Applying this also to the Rees module
$\bigoplus_n\mathfrak m^n\mathcal F$ shows that the map
\[
 H_c^i(Y,\mathcal F)^\wedge_{\mathfrak m}
 \longrightarrow
      \varprojlim_n H_c^i(Y,\mathcal F/\mathfrak m^n\mathcal F)
\]
is injective. Indeed, if $n_0$ bounds the degrees of the generators
of the Rees cohomology, then for $n\ge n_0$ the images from
$\mathfrak m^n\mathcal F$ lie in $\mathfrak m^{n-n_0}H_c^i$, and
these images are the kernels before completion.

At the residue the constituents come from the adjoint
representations of the simultaneous parameters, by the stationary
matrix comparison. On each connected component of the splitting
cover, over its field of constants, each irreducible constituent is
pure of some real weight, by Lemma~\ref{iia:weil}, whose proof
reduces this to \cite[Th\'eor\`eme VII.6(ii)]{Laff} by a twist of the
degree that makes the determinant of finite order. At a point over
the controlling split place the Frobenius acts through a conjugate of a positive power of a Frobenius
element at the controlling place, with the corresponding pinned
translate on the other components of the L-group, and all its
eigenvalues on the adjoint constituents have absolute value one. Thus
the weight is zero on this whole list. At a closed split fiber the
weights of compact cohomology in degree $-1$ are at most $-1$, by the Satake normalization of weight
zero on finite cuts, and passing to the residue and using Nakayama's
lemma shows that the stalk in degree $-1$ vanishes after completion.
On the opposite side, affineness therefore identifies $\mathrm{res}$,
after completion, with the inclusion of the geometric invariants.
Finitely many equations suffice, since the differences of the
transports from the identity span a finite module in
$\End_{\Lambda'}(H'_{\bar y})$.

On the first side, the compact column of degree zero vanishes, and
the column of degree one, in total degree two, has no generalized
eigenvalue one for the return. Indeed, $H_c^1(Y,H^1\mathcal L)(1)$
has this property after completion, by the injection just proved
and the upper weight bound $-1$ on every finite reduction, using
the filtration by powers and the residue calculation. The top column
is hit by $j$, the map to coinvariants followed by the edge
quotient. There is a polynomial $Q_0$ in the return on the moving leg with
$Q_0(1)=1$ that kills the intervening column on completion. Indeed,
the return commutes with $\Lambda$ and acts locally finitely on the
curve cohomology before completion, by the finite arithmetic cuts;
take a product of annihilators of finitely many generators, remove
its factors $(t-1)^k$ on the indicated column, $t$ being the
variable of the polynomial, and normalize. On the completed pure
coefficients the geometric action is the fixed geometric
representation on each coefficient, by the pure specialization of
the word comparison in Proposition~\ref{iis:orientation}: a
weight-zero adjoint representation has no directions of negative grading,
and the remaining unramified twisting and arrow parameters change
only the return. The geometric representations are semisimple, by
purity. In the image of the geometric group algebra on their finite
sum, together with the contragredients of the opposite
coefficients, take the idempotent of the trivial isotypic component.
A finite representative $\Theta$ of it projects to the geometric
invariants, and so does its transpose $\Theta^*$.

\emph{Clearing the denominators.} By faithful flatness and finite
generation choose $a\in\Lambda\smallsetminus\mathfrak m$ killing the
image of $Q_0$ in the cokernel of the Gysin map. Then on uncompleted
units the equation
\[
 j(g)=Q_0E_d(a^2 v)
       =a^2Q_0E_d(v)+2aQ_0[E_d,a]v
\]
can be solved for $g$. Here the expansion uses the vanishing of the
double commutator, and the second term lies in the image of $j$,
since $[E_d,a]$ lands in the same compact group and $Q_0$ commutes
with $a$. For finitely many generating rows, clear the horizontal
lifting by an element $b^*$ of $\Lambda'$ outside its maximal ideal,
the transpose of an element $b$ of $\Lambda$, using the finite
presentation of the source, and clear the evaluation equation as
well. We then have
\[
 \mathrm{res}\,W_r^0=\Theta^*r^*b^*,\qquad W_r=Q_0^* W_r^0,\qquad
 D_rv=b\,r\,\Theta g,\qquad L_ru=(a^*)^2T_d W_ru .
\]
Pairing in turn with $u$, $W_r^0u$ and $W_ru$ gives
$\langle D_rv,u\rangle=\langle v,L_ru\rangle$. Since the mass is a
unit, this also shows that $D_rv$ does not depend on the choice of
$g$. Both operators have order at most one over the spherical Hecke operators at good places,
so they extend with the loss of at most one jet.

On the selected constant component the polynomial $Q_0$ and
the geometric projection $\Theta$ act as the identity. We absorb $b$
into the rows by its inverse, which acts on the opposite input
before the column. We include $a^2$ in the unit $l$ on the first
input, and its transpose in the output of $T_d$ on the other side;
we denote the resulting operator again by $T_d$. No clearing
multiplier has been passed through a derivative, and the column in
this construction lies in the horizontal lattice itself, before
transposition or passage to its fraction field.

\emph{Step 3: the density equation.} We first specify how the rows
are selected before passing to densities. Take a finitely generated algebra of spherical Hecke operators at
good places, containing the controlling algebra and $\phi$, with the transposed scalar on the
other side, and keep on both modules all the simultaneous points
over the given good point. Let $\mathrm{pr}$ and $\mathrm{pr}'$ be the transposed
projectors onto the chosen factors. The image of the excursion
operators is finite over the controlling algebra, so its completed
idempotents are limits of excursion operators with completed scalar
coefficients. Prescribe the row for $h=x\partial_x$ on the chosen
factor and zero on the others. On each finite jet it lifts to a
stationary matrix: the orbit of the semisimple tuple is closed, the
equivariant jet calculation gives the conormal coordinates, and the
ideals of distinct closed orbits are comaximal; averaging over the
reductive frame gives a matrix with the required equivariance. The
same prescription is used on the stalk and on the module itself.
The span of these rows is closed after completion. For the linear
terms this follows from finiteness, and for the first-order terms
one applies the same argument to the first principal parts, which
are finite since the scalar algebra is of finite type.

The opposite \emph{column} is selected before its compact transpose
is applied. Thus a sum of rows $\sum_j\gamma_jD_j$ has as opposite
operation $T_d(\sum_jW_j\gamma_j)$ in transpose notation, the
derivatives of the $\gamma_j$ included. In the horizontal lattice of
Step~2 this gives $W_hu=h\otimes u$ on the chosen factor and zero on
the others. On arguments already selected we write
\[
       \mathrm{pr}\,D_hv=\nabla_h(lv)=\kappa_v v,\qquad
       \mathrm{pr}'T_dW_hu=\kappa_u u .
\]
The commutator of the projected row on the first side with a spherical
Hecke operator $Q$ at a good place is $l\,h(Q)$ on that factor.

Here $\nabla$ is regular on the line over the ordered formal ring. To see the
asserted form, pair also with the left regular representation of the
pointwise component group. On the completed adjoint coefficient
project to the constant $\mathfrak t$, using the invariant form;
this summand is constant even for the degree arrow. The calculation
on the compact top in Step~3 of the proof of
Proposition~\ref{iis:orientation} differentiates the diagonal list
of translates of every scalar series in the coordinates of the ordered family.
Thus, after right division by the compressed level unit, it gives a
connection on the paired module. Restriction to the $K_X$-invariants
uses the constant averaging projector, lifted among the stationary
matrices. Inserting the constant functions in the regular
representation used as coefficient gives back the original
operation, with the same projection on the output. For the unscaled
row one must therefore apply the derivative to $lv$, with $l$ the
product of the compressed input scaling and $a^2$; both are units on
the line. The top projection of any Gysin preimage is the same
projection, since the trace of a point on the constant system is one
and $Q_0(1)=1$.

\emph{The mass on the ordered family.} Several families may have
the same Hecke eigenvalues at the good places, so we give the divergence calculation in
detail. Work in a complex realization. By
Theorem~\ref{thm:ordinary} and \eqref{eq:planch}, at the finite
levels the mass is a finite sum of integrals in finite compact
pictures over unitary tori of twists. Use the full covers with their
positive constant Haar factors. In the bilinear pairing the opposite
picture uses the dual coordinates. The transforms of uncompleted
compact inputs are rational and regular on the unitary sets. Include
the adjoints of the finitely many generators, spherical Hecke
operators at good places, as coordinates. At each
family the Hecke eigenvalues at the good places can be taken
separately: these operators
are normal on the unitary pictures, and their maps to the product of
the Satake quotients are translates of torus maps followed by finite
Weyl quotients. There is a finite kernel already at the split
controlling place, by the degree power map.

Take enough good places to exclude unitary families of larger
dimension from the selected point. Indeed, equality at all good
places would give equality of semisimple adjoint representations, by
density, and the twisting directions on such a family would supply
more invariant vectors than the dimension at the chosen point. This
uses the semisimple parameters of the discrete inducing data with
their twists. On every chart the parameter of
Theorem~\ref{iia:forward} commutes with the fixed connected center
of the Levi subgroup. After removing the old central directions this
gives the full transverse rank of the chart in the fixed space of
the derived adjoint representation, even for a residual input. On
the selected parameter the same dimension is exactly the rank of the
torus of the ordered family modulo the old center. Compactness and the finite list
suffice for the choice of places. Each argument above over the
controlling algebra still applies with these coordinates included.

For uncompleted compact inputs $v_0,u_0$ and a transposed pair
$D,L$ as just constructed, test the mass identity also on $P
v_0,u_0$ for a polynomial $P$ in these generators $Q_i$. It
reads
\begin{equation}\label{iis:massproduct}
 \langle P Dv_0,u_0\rangle-\langle P v_0,Lu_0\rangle
       +\sum_i\langle (\partial_iP)[D,Q_i]v_0,u_0\rangle=0 .
\end{equation}
This is an identity of distributions of order at most one on the
compact joint range, in the real and imaginary coordinates. Indeed,
any smooth test function on a box containing this range can be
approximated, together with its first derivatives, by polynomials:
convolve with a Gaussian after a smooth cutoff and approximate the
convolution by its Taylor polynomials. Cleared denominators can thus
be divided out on open sets where they are nonzero.

Restrict to a general real open subset of the selected unitary
family approaching the given point. Remove the images of smaller
dimension, and the intersections with other images of the same
dimension unless they coincide locally. Before the finite Weyl
quotients these images are translates of subtori, so this removes
only proper subsets of lower dimension of this family. Take all the
overlapping inverse branches, summed with their measure factors.
More precisely, take all local inverses on the translates before the
Weyl quotient and divide by the common generic duplication count.
The finite isogenies have local inverses there even at the limiting
points, and the changes of logarithmic coordinates are affine with
constant Haar Jacobians. Overlapping translates have the same compact
real form through a common unitary point. Thus the paired densities
extend regularly in the logarithmic coordinates of the ordered family. A conjugate on the unitary
torus continues by conjugating the coefficients and inverting the
variables. In particular there is no ramification denominator in
this sum of densities.

On this open set the commutator term defines a tangent vector
density. Indeed, a polynomial vanishing on the family acts as zero
after localization at its generic prime, by the norm formula, which
makes the good action reduced. First-order operators localize by
the product rule, so their symbols annihilate its ideal.
Equivalently, test \eqref{iis:massproduct} with a multiple of the
vanishing equation away from other components. The good
differentials span the cotangent space generically, by
separability, and so determine the pulled-back vector density
uniquely. Integration by parts with compactly supported smooth test
functions in Haar logarithms expresses the first two terms of
\eqref{iis:massproduct} as the divergence of that density.
Derivatives use the complexified real tangent space.

The resulting identities are identities of meromorphic germs on the
torus of the ordered family. They extend to completed combinations on a finite
list of generators: clear a common denominator for the pulled-back
vector coordinates and Taylor expand the numerators. The
undifferentiated pairings and the symbols are balanced over good
functions. The product rule on the first input adds the commutator,
and on the second input it adds the negative transpose of the
commutator. Thus the formula with divergence passes first to
polynomial combinations and then to formal ones, with at most one
power lost. This also applies to combinations of rows, with the
second scalar on the column input. The procedure extends densities
only; it never pairs two formal vectors by the original mass.

Excursion operators transpose on these densities by the same
argument without derivatives, testing against all good polynomials.
The idempotents onto generalized eigenspaces are already analytic
germs on the finite modules. For instance, choose a linear
combination of excursion operators separating the finitely many
residue values, and factor a monic annihilating polynomial near the
point into the coprime groups of its roots by analytic lifting; its
projectors complete to the prescribed ones. Hence a projected
compact input is a finite analytic combination of uncompleted
compact inputs for this calculation, and only mutually transposed
parts pair in the density. This needs no Hermitian orthogonality of
the generalized eigenspaces.

Write $\mu$ for the density of $v,u$ on the ordered family. It is a unit. Indeed,
project a compact input with nonzero value of the analysis; its
value on the prescribed family is unchanged by the projection, by
scalar linearity. On the unitary open set, pair this projected
vector with its conjugate, applying the transpose of the level
idempotent and the transposed projector onto the generalized
eigenspace to the latter. The pairing is unchanged, so the continued
density is the positive weighted sum of squared norms there,
strictly positive at the indicated point by the choice of the
family. The projected germs are regular multiples of invariant
generators after pullback to the ordered family. The density of the generators is
regular, since by Nakayama's lemma they can be chosen among
projected compact inputs. Thus it too has nonzero constant term.

Coincident branches do not force the choice of one summand, because
on this germ of the ordered family the completed spherical Hecke
operators at good places already surject onto
$k[[x^2,y]]$. To see this, fix the split place of Step~1 before
choosing the general torsion point. In its Satake torus the Weyl
stabilizer of the image of that point fixes $\Sigma$ pointwise: for
each of the finitely many other Weyl elements we avoid its proper
fixed locus on $\Sigma$. The map from the ordered family to the Satake torus has
injective differential. Thus every cotangent vector on the wall
extends, by averaging an extension, to a cotangent vector on the
Satake torus invariant under that stabilizer. These jets lift to
Weyl-invariant regular functions, by prescribing the translates of
the jets on the finite orbit and averaging. Their restrictions are
even in $x$, since the reflection preserves the good classes.
Together with $\phi=x^2c(x^2,y)$ their classes span the cotangent
space in the variables $x^2,y$, and successive lifting in the
maximal ideal proves the surjection. In particular, for a generator
$Q$ the function $l\,h(Q)$ is represented on this germ by
a completed spherical Hecke operator at a good place. On the projected arguments its
multiplication can therefore be taken outside the balanced density,
with the same sum over all inverse branches. This uses an equality
on the selected factor only.

With these conventions the integration by parts gives
\[
             (\kappa_v-\kappa_u)\mu
                         =\operatorname{div}(\mu l h).
\]
The identity extends to the completed generators, by regularity and
the product rule. In detail, the symbol before the divergence is
taken is balanced over the spherical Hecke operators at good places:
differentiating such an operator on the first input gives the commutator on the first
side, and on the second input the negative of the transposed
commutator, and each differentiation loses at most one power of the
ideal. One may therefore first extend the identity on the finite
generators, and then insert the projected arguments and the
completed rows in the order specified above. Subtracting $\phi$
times this identity from the one for $v,\phi u$ and cancelling the
nonzero density gives
\[
                  \mathrm{pr}'[T_d,\phi]W_hu=-l h(\phi)u .
\]

\emph{Step 4: the sign on the opposite line.} Let
$R=k[[x,y]]$ and let $R^s$ be its ring of invariants under $s$.
Choose eigenbases $e$ and $\tilde e$ of the lines over the ordered formal ring by
averaging lifts from the residue, and absorb invariant units into
them so that the invariant generators are $v=x^n e$ and
$u=x^{\tilde n}\tilde e$. By the selected first product rule of
Step~3, the row on the first side is $\nabla_{x\partial_x}(l v)$
after selection. The connection in the constant normal direction is
regular on the lattice over the ordered formal ring, so differentiating $x^n$ gives
$\kappa_v\equiv nl\bmod x$; the other two terms contain $x\partial_x
l$ or $x\nabla_{\partial_x}e$ after division by $x^n$. Since $\mu$
is a unit, the density equation gives
\[
           \kappa_v-\kappa_u
                =l+x\mu^{-1}\partial_x(\mu l)
                \equiv l\pmod x .
\]

Suppose that $\tilde n=1$. Then the horizontal vector is
$W_hu=x^2\partial_x\otimes\tilde e$. Both $\partial_x$ and $\tilde
e$ are odd under $s$, so $u_1=c^{-1}\partial_x\otimes\tilde e$ is a
regular invariant horizontal vector, and $W_hu=\phi u_1$. The
first-order property on the \emph{whole} finite list gives
$[T_d,\phi]\phi=\phi[T_d,\phi]$, and $\mathrm{pr}'$ commutes with the spherical
Hecke operator $\phi$, so Step~3 gives
\[
   \phi\,\mathrm{pr}'[T_d,\phi]u_1=-l h(\phi)u,\qquad
   \kappa_u u=\phi\,\mathrm{pr}'T_du_1-l\,\frac{h(\phi)}{\phi}u ;
\]
here $\phi$ is cancelled on a torsion-free line. The integral
transpose on the horizontal column gives $\mathrm{pr}'T_du_1\in R^su$, so the
first term has a coefficient divisible by $x^2$ in the invariant
generator, while $h(\phi)/\phi=2+x\,\partial_x c/c$. Hence
$\kappa_u\equiv-2l\bmod x$, and substituting into the density
equation gives $(n+1)l\equiv0\bmod x$. This is impossible in
characteristic zero, since $l$ is a unit and $n\in\{0,1\}$. Thus
$\tilde n=0$, that is, $s$ acts by $+1$ on the opposite line; we
place the line under test on this opposite side. The argument uses
no commutator of $T_d$ with arbitrary elements of $R^s$ and does not
interchange $T_d$ with a projector onto a generalized eigenspace.

\emph{Step 5: the effective quotient.} Finally, let an invariant
section have unit evaluation on the common slice of the ordered family. Every
other invariant section is a multiple of it over the invariant
fraction field, by rank one, and the evaluation makes this
multiplier regular. In an averaged eigenbasis the section therefore
generates the module of semi-invariants of the inverse character. At
a prime of height one the inertia group is trivial or generated by
a reflection, since it fixes a hyperplane pointwise in a faithful
real orthogonal representation. We show that the least possible
order of the section there is zero, unless the inertia group is
generated by a reflection with negative sign. Let $\mathscr R$ be
the ordered formal ring, on which the effective quotient
$\bar\Gamma_X=\Gamma_X/K_X$ acts, let $\mathfrak p$ be the prime and
$\chi$ the inverse character in question, and write $D_{\mathfrak
p}$ and $I_{\mathfrak p}$ for the decomposition and the inertia
groups of $\mathfrak p$. Suppose that $\chi|_{I_{\mathfrak p}}=1$.
Localize $\mathscr R$ away from the union of the primes in the
orbit $\bar\Gamma_X\mathfrak p$. The resulting semilocal ring is
$\bar\Gamma_X$-stable, with residue field
$\operatorname{Frac}(\mathscr R/\mathfrak p)$ at $\mathfrak p$. By
the Chinese remainder theorem choose $f$ with residue $a$ at
$\mathfrak p$ and residue zero at the other primes of the orbit. The
residue at $\mathfrak p$ of $\sum_{g\in\bar\Gamma_X}\chi(g)^{-1}g(f)$
is
\[
  |I_{\mathfrak p}|\sum_{\bar g\in D_{\mathfrak p}/I_{\mathfrak p}}
        \chi(g)^{-1}\,\bar g(a),
\]
since the terms with $g\notin D_{\mathfrak p}$ lie in $\mathfrak p$.
This residue is nonzero for some $a$, by the linear independence of
distinct field automorphisms. Multiplying by the product of the
translates of a common denominator clears the denominators and
preserves this nonvanishing. Thus there is a $\chi$-semi-invariant
of order zero at $\mathfrak p$, and the section generating the
semi-invariants has order zero there as well. The reflection
calculation is used only to obtain $\chi|_{I_{\mathfrak p}}=1$, and
the argument applies to a group with further generators. The
exceptional sign was excluded in Step~4. Since a power series
divisible by no prime of height one of the ordered formal ring is a unit, the section is a unit, and its value at the fixed
point proves triviality; the group need not be generated by
reflections.
\end{proof}
\space

\subsection{Excluding cancellation on a measured family}
\label{iis:measured}

The following proposition reduces the comparison at nonzero grading
to two checks. The first is the triviality of the character of
\S\ref{iis:reflectionsection} on the invariant line. The second
concerns the nontrivial irreducible representations $\rho$ of $K$
that the measurement detects: for each of them one of three
conditions must exclude a cancellation in the Euler characteristic
$r_1$.

A \emph{measured family} is a finite family of pure ends, including a
reference end, to which Theorem~\ref{iim:comparison} is applied as in
Lemma~\ref{iib:extreme}. The representations $B_a$ of
\S\ref{iib:gradedassembly} attached to its rows are said to be
\emph{measured} by the family.

\begin{proposition}[The graded comparison on measured rows]
\label{iis:grdalt}
Let $m\ne0$, and suppose that the character on the line of
\eqref{iis:rankline} is trivial on the z-extension and on the
required cyclic graphs. On the z-extension consider any of the
finite families of Lemma~\ref{iib:extreme}. For each nontrivial
irreducible representation $\rho$ of $K$ occurring in the
restriction of a measured $B_a$, it suffices to establish one of the
following assertions.
\begin{enumerate}[(i)]
\item The stabilizer of $\rho$ in $\Gamma_1/K$ is trivial.
\item All irreducible representations of $\Gamma_1$ above the orbit
of $\rho$ occur among the $B_a$ on a common measured family.
\item All coefficients of $r_1$ on the irreducible representations
above the orbit of $\rho$ are zero.
\end{enumerate}
If one of these assertions holds for each such $\rho$, on families
covering the rows of the given form, then \eqref{iib:betam} is the
arithmetic multiplicity on $M$, including on zero rows, and
\eqref{iis:equiv} holds.
\end{proposition}
\begin{proof}
\emph{Step 1: the z-extension.} For each such $\rho$,
\eqref{iis:rankline} gives
\[
  0=[\rho,\Res_K r_1]_K
     =\sum_{\nu\in\operatorname{Irr}\Gamma_1}
        [\rho,\Res_K\nu]_K\,[\nu,r_1]_{\Gamma_1}.
\]
In case (i) the representation induced from $\rho$ is irreducible,
since it restricts to the sum of the distinct conjugates of $\rho$
and so has a one-dimensional endomorphism space; thus only one term
occurs, and its coefficient $[\nu,r_1]_{\Gamma_1}$ vanishes. In case
(ii), for each of the indicated $\nu$ the representation
$\lambda_\psi\otimes p^*\nu$ of $S_1$ is measured on the common
family. By \eqref{iis:Dstar}, \eqref{iis:betaeuler} and
Lemma~\ref{iib:extreme}, all these coefficients of $r_1$ have the
same sign, in the weak sense. Since the restriction multiplicities
$[\rho,\Res_K\nu]_K$ are positive, each coefficient is zero. Thus in
every case only the part of $r_1$ on which $K$ acts trivially
contributes to the pairing with $B_a$. Since $K_1=K$, this part is
the trivial character in degree zero, by hypothesis. This proves
\[
             m_a=[B_a,\one]_{\Gamma_1},
\]
which gives the required total \eqref{iib:total} on the
z-extension.

\emph{Step 2: the graphs.} For each $X$ in Lemma~\ref{iis:pass},
\[
         [\one,r_X]_{\Gamma_X}
             =[\one,r_X^{K_X}]_{\Gamma_X/K_X}=1 .
\]
By \eqref{iis:betaeuler} the restriction of $D_*^\bullet$ to $S_X$
therefore has an invariant in some degree, and \eqref{iis:Dstar}
supplies the line $\lambda_\psi|_{S_X}$ on each required pure
enlargement. Now apply Lemma~\ref{iis:pass} with the full branching
multiplicities. This step needs no isolation of the other isotypic
parts for $K_X$.
\end{proof}

Condition (iii) can be verified in two ways. First, if $r_1$ has
trace one on every element whose image in $\Gamma_1/K$ is not the
identity, then $r_1=\one$, by \eqref{iis:rankline}.

Second, pass to a Langlands parameter with the same group $K$ and the
same generic measurement $r_g^\bullet$ on $K$ at the generic point of
the ordered family, degree by degree; the original parameter is
allowed. Suppose that $C_0=T$ on this parameter, and put
$\widetilde K=p^{-1}K$ there. It suffices that the constituents of
\[
  \operatorname{Ind}_{\widetilde K}^{S_1}
     \bigl(\lambda_\psi|_{\widetilde K}\otimes p^*\rho\bigr)
\]
occur in the row spaces of one measured family on that parameter.
Indeed, by \eqref{iis:Dstar}, Corollary~\ref{iis:toralrestriction}
and Frobenius reciprocity, the space of maps from this induced
representation to $W^j$ is $\Hom_K(\rho,r_g^j)$. By
Lemma~\ref{iib:extreme} it vanishes outside at most one common
corrected degree, and by \eqref{iib:orderedQ} its alternating
dimension is $[\rho,\one]_K=0$. It therefore vanishes in every
degree. For trivial effective group the induced representation is
just the determinant-corrected test $\lambda_\psi\otimes p^*\rho$ on
$S_1$. Transport the absence back to the original parameter in each
degree and use Proposition~\ref{iis:gradedstabilizer}: $\rho$ does
not occur in $\Res_K V_\beta^j$ for any $j$. Every irreducible
representation of $\Gamma_1$ above the orbit of $\rho$ restricts to
$K$ with positive multiplicity at $\rho$, so none of them occurs in
any $V_\beta^j$, and this proves (iii). In this second argument the
absence uses the comparison of the individual degrees: an
alternating sum on $K$ alone could cancel representations in
degrees of opposite parity.
\space

\subsection{Inducing factors of type \texorpdfstring{$A$}{A}, including triality}
\label{iib:returns}

When every simple factor of the pure inducing Levi subgroup is of type
$A$, the two nonvanishing conditions of
Lemma~\ref{iis:wallcharacter} can be verified directly: the
Langlands parameter on the Levi subgroup comes from cusp forms on
general linear groups, which are globally generic, and the Whittaker
coefficient of the Eisenstein series they induce unfolds to a product
of local integrals and a nonvanishing partial $L$-value. This settles
the split groups with toral inducing data and the forms of $D_4$ with
triality (Proposition~\ref{iib:toral}).

\begin{lemma}\label{iis:linearvalue}
Suppose that every simple factor of the pure inducing Levi subgroup
is of type $A$, with trivial diagram action by its stabilizer over
its inducing field. Then the line of \eqref{iis:rankline} has trivial
character on every diagram of Lemma~\ref{iis:pass}.
\end{lemma}
\begin{proof}
We prove the two nonvanishing assertions of
Lemma~\ref{iis:wallcharacter}, on the connected common fixed torus
and on the connected fixed torus of each reflection. Take the auxiliary
parameter at a general torsion point of the indicated torus, and the dual
point for the opposite test object.

\emph{The inducing cusp form.} The generalized eigenspace of the
inducing datum on the quasi-split form contains a cusp form with
nonzero global Whittaker coefficient for the inherited rational
Whittaker datum. This is stronger than local genericity at finitely
many places, and we prove it in detail. First work on the
z-extension $M$. Write $L_M$ for its pure inducing Levi subgroup, a
quasi-split Levi subgroup of $M$, and put $U_L=(L_M)_{\rm der}$ and
$B_L=Z(L_M)$. Then
\[
 U_L=\prod_j\operatorname{Res}_{F_j/F}\SL_{n_j},
 \qquad B_L\ \text{is an induced torus}.
\]
Indeed, the derived group is simply connected, and the based action
on a factor over its inducing field $F_j$ is trivial. The quotient
of $B_L$ by $Z(M)$ is the center of the corresponding Levi subgroup
of $M_{\rm ad}$, a torus whose character lattice has the omitted
simple roots as a permuted basis, and $Z(M)$ is an induced torus by
\S\ref{iib:graph}. Thus $X^*(B_L)$ is an extension of permutation
lattices, and this extension splits: lift each permuted generator to
an element fixed by its stabilizer, which is possible since the first
cohomology of a finite group in a permutation lattice is zero. Put
\[
 P_L=\prod_j\operatorname{Res}_{F_j/F}\GL_{n_j},
 \qquad A_L=Z(P_L).
\]
The inclusion $Z(U_L)\to B_L$ extends to a homomorphism
$f\colon A_L\to B_L$. Indeed, the character map
$X^*(B_L)\to X^*(Z(U_L))=\bigoplus_j(\Z/n_j)[\operatorname{Hom}_F(F_j,\bar F)]$
lifts to the corresponding sum of integral permutation lattices
$X^*(A_L)$: for each generator of the permuted basis of $X^*(B_L)$
lift its coefficients constantly on the orbits of its stabilizer.
The map
\[
 P_L\times B_L\longrightarrow L_M,\qquad
             (tu,b)\longmapsto u\,f(t)\,b
 \qquad(t\in A_L,\ u\in U_L),
\]
is therefore a well-defined surjection, since $f$ is the identity on
$A_L\cap U_L=Z(U_L)$, and its kernel is
$\{(t,f(t)^{-1}):t\in A_L\}\simeq A_L$, an induced central torus.
This calculation is on group schemes, so it applies also when some
$n_j$ is divisible by $p$. Compose the Levi parameter with the dual
inclusion $\widehat{L_M}\to\widehat{P_L}\times\widehat{B_L}$. The
defining representation
of each factor gives an irreducible local system: otherwise a torus
of determinant one scaling two irreducible summands could be
transported around the orbit of the factor, and would give a
noncentral connected centralizer on the Levi subgroup. The
determinants have finite order by \S\ref{iib:twolevi}, also after the
torsion twist. We may therefore apply the correspondence for cusp
forms on general linear groups \cite[VI.9--10, VII.4--6]{Laff},
together with reciprocity for tori. On $P_L\times B_L$ the resulting
tensor product has the composed parameter as its simultaneous
parameter. Indeed, Theorem~\ref{iia:forward}(i) and the good Hecke
classes identify the semisimple linear representations over each
$F_j$, by density, and torus reciprocity identifies the coordinate
on $B_L$. For the descent, note that the quotient of
$\widehat{P_L}\times\widehat{B_L}$ by $\widehat{L_M}$ is the dual
torus $\widehat{A_L}$. A conjugator in the product between two
parameters with values in $\widehat{L_M}$ has fixed image in
$\widehat{A_L}$. Since $A_L$ is induced, the fixed part of
$\widehat{A_L}$ is connected, and this image lifts to a fixed central
element of the product by averaging on Lie algebras; removing it
leaves a conjugator in $\widehat{L_M}$. Equivalently, apply
Lemma~\ref{iid:saturation} and Step~2 of the proof of
Corollary~\ref{iid:actual} to the central quotient
$P_L\times B_L\to L_M$, whose kernel $A_L$ is induced. The central
character on the kernel is
trivial at almost all places, by the given parameter, hence trivial
by weak approximation on the inducing fields, and Hilbert's
Theorem~90 gives the descent to adelic and rational points. All the
unipotent radicals are identified under this quotient.

We recall the elementary argument for global genericity on $\GL_n$
\cite{iisShalika,iisPS}.
Expand a nonzero cusp form along the vector group of the last column.
The zero term vanishes by cuspidality, and the upper left
$\GL_{n-1}$ over the field moves any nonzero rational Fourier index
to the last basis covector. For the resulting coefficient continue
with the last column of $\GL_{n-1}$; in general the next upper left
group fixes the characters already chosen. A zero term at column $j$
is invariant under the entire upper right rectangle of rows $\le j-1$
and columns $\ge j$, since all the chosen characters of simple root
groups farther down are trivial there. Integrating over that
rectangle first gives a proper constant term of the original cusp
form, hence zero. Fourier expansion on the compact adelic quotients
of the vector groups and this induction give a nonzero full Whittaker
coefficient. Conjugation by rational diagonal matrices permits every
choice of nonzero rational coefficients on the simple root groups.
This works over each inducing field, using the trace pairing with the
fixed additive character, and the descended coefficient is the same
integral up to a measure. By right translation we may choose its
value at the identity to be nonzero.

Now let $N'$ be $M$, a graph $M_X$, or the pure enlargement of one
of them given by Proposition~\ref{iid:enlarge}. Use the graph of
Step~3 of the proof of that proposition,
\[
 H_{N'}=N'\times_{U_{\rm ad}}M=M\times_{D_0}A_{N'},\qquad
 A_{N'}=H_{N'}/U,
\]
whose projection to $N'$ has kernel $B=Z(M)$. The inducing Levi
subgroups of $H_{N'}$ and of $N'$ are the inverse images of the same
Levi subgroup of $U_{\rm ad}$. Thus the former is
$L_M\times_{D_0}A_{N'}$, and its projection onto the latter,
$L_{N'}$, has the induced central kernel $B$. The map $L_M\to D_0$ is
onto, with kernel the corresponding Levi subgroup of $U$; this kernel
has simply connected derived group, and its abelianization is
induced, with the omitted fundamental weights as a permuted basis of
characters. Hence the rational, local and almost everywhere integral
lifting of points of \S\ref{iib:graph} applies to
$L_M\times_{D_0}A_{N'}$. Multiply the cusp form on $L_M$ by the
aligning character on $A_{N'}$, and restrict the product to the
fiber over $1$ of the difference map $L_M\times A_{N'}\to D_0$. By
Steps~1 and~2 of the proof of Corollary~\ref{iid:actual}, the result
is the pullback of a function in the required generalized eigenspace
on $L_{N'}$: the parameter on the graph is the aligned pullback, so
the character of $B(\A)$ is trivial, by the weak approximation
argument above. All proper unipotent radicals are identified, so
the descended function is cuspidal. On the unipotent radical of the
Whittaker integral the coordinate in $A_{N'}$ is $1$, so the
Whittaker coefficient at the identity is unchanged, hence nonzero.
Use compatible central lattices throughout, and the summand of the
full rational sum that contains this function.

\emph{The unfolded Whittaker coefficient.} Use the rational
Whittaker datum of Proposition~\ref{iib:whittaker}, and on the Levi
subgroup its transport from the open cell. Enlarge $P$ so that it
contains every place where the additive character has nontrivial
conductor, the inducing cusp form is ramified, or the chosen vector
with nonzero Whittaker coefficient is not spherical. Increasing $P$ by good
places is allowed by Proposition~\ref{pi:spherical-prop} and
\eqref{iib:orderedQ}. By local uniqueness of Whittaker functionals,
the global Whittaker coefficient on the cuspidal tensor product is a
nonzero scalar times the product of the local functionals,
normalized to be one on the spherical vectors outside $P$: fix those
vectors and apply uniqueness on each finite tensor product, with
normalizations compatible with enlarging $P$. Restriction and the
central quotient use the same integral, so one may take pure tensors
in the original product and restrict the identity to their local
images.

Unfold the nondegenerate Whittaker coefficient of the Eisenstein
series in the chamber of absolute convergence. A Bruhat cell other
than the open cell contains a simple root group on which the
character is nontrivial and which is carried into the unipotent
radical of the inducing parabolic subgroup. To see this, take the
longest representative on the side of the Levi subgroup; unless it
is the longest element, it takes some simple root to a positive root,
which cannot belong to the Levi subgroup by maximality on that side.
For a quasi-split group take the relative root group. Integration
over this root group gives zero. On the open cell the remaining
unipotent integral on the Levi subgroup gives the Whittaker
coefficient just described, and the other integrations are the local
Jacquet integrals on the complementary roots. At the places of $P$
choose sections with compact support inside the open cell and nonzero
values, for example a vector with nonzero Whittaker functional on the
inducing representation times the indicator function, normalized by
its volume, of a sufficiently small compact open subset in the
integration coordinates. These sections extend with the twist, and
their values at the chosen point are nonzero.

At the other places take the positive roots of the inducing
parabolic subgroup, and normalize the unramified torus entry $t_v$ as
in Proposition~\ref{pi:spherical-prop}: a positive root of the dual
group evaluated at $t_v$ is the value of the inducing character on
the corresponding positive rank-one translation. Write
$\mathfrak n^\vee$ for the sum of the positive root spaces outside the
Levi subgroup in the dual Lie algebra, equivalently the dual of the
opposite radical under the invariant pairing. With unipotent volumes
one on integral points, the spherical factor is
\begin{equation}\label{iis:sphradical}
          \det(1-q_v^{-1}\Ad(\beta(\Fr_v))
                              \mid\mathfrak n^\vee).
\end{equation}
Indeed, first take spherical principal series on the Levi subgroup.
By the decomposition of the open cell, the full Jacquet integral
factors into the integral on the Levi subgroup and the remaining
integral. Divide the two spherical formulas of \cite[\S\S3--4 and
Theorem 5.4]{piCS}, as in the proof of
Proposition~\ref{pi:spherical-prop}. In the present quasi-split groups
each root orbit of length $c$ gives the split rank-one factor over the
unramified extension of degree $c$. To verify this also for fixed
nonsimple roots, we show that the stabilizer acts trivially on the
root line in the pinning and that the orbit is orthogonal; simple
orbits are orthogonal, both for triality and for the involution of
$E_6$. For a nonsimple positive absolute root, let $\bar a$ be the
average over its orbit. Since $(\bar a,\bar a)>0$, the vector $\bar
a$ pairs positively with the sum of the coroots of some simple orbit.
The corresponding product of commuting simple reflections decreases
the height and preserves positivity unless the root is simple in that
orbit, and the product of the pinned representatives is invariant.
Iterating carries the orbit to a simple orbit, which proves both
claims. The factor of the orbit is
$1-q_v^{-c}\prod_{\alpha}\alpha(t_v)$ for the unramified torus entry
$t_v$, which is exactly the cyclic determinant in
\eqref{iis:sphradical}. The denominator for the Levi subgroup is
nonzero at unitary entries, by the same calculation, so the ratio
specializes on the spherical generic constituent, also at a singular
unitary point, by the spherical Jacquet formula and heredity.

Consequently the continued product of the factors outside $P$ is
$L^P(1,\mathcal N)^{-1}$, for the local system $\mathcal N$ on the
good open set obtained from $\beta$ and the unipotent radical. This
holds first in the region of convergence, with the degree twists in
each weight, and then by continuation of the finitely many determinant
factors. It is a unit at the indicated point. Indeed, $\mathcal N$ is
pure of weight zero, so the weights of compact cohomology in degrees
zero and one exclude the eigenvalue $q$ there, by
\cite[Theorem 3.3.1]{iiaWII}. In degree two such an eigenvalue would
give an arithmetic invariant, by duality and semisimplicity. There is
none, since the connected centralizer at this point is the torus of the
ordered family and the unipotent radical has no zero weight for it. The same
argument applies with the opposite unipotent radical. This proves the
nonvanishing of the Whittaker coefficient: on the left, continuation
is integration over the compact unipotent quotient, a finite sum at
fixed level, with regular values by Theorem~\ref{thm:ordinary}.

\emph{The finite test object.} The image of the Eisenstein value map
therefore has nonzero coinvariants for the specified characters at
the places of $P$, with the spherical vectors outside $P$. It follows
that its common finite projective test object is nonzero. Indeed, all
constituents at these places are among the specified depths, by
parabolic induction, and the chosen retract represents exactly those
coinvariants on modules of finite length. The finite matrix on the
compact picture is the one used in
Proposition~\ref{iis:gradedstabilizer}. A nonzero function in its
image is detected by a compact point mass, projected by the transposed
idempotent on the dual picture. This gives a nonzero value of the
analysis on the selected dual test object. Repeating the argument
for the dual Langlands parameter and the inverse characters gives the other
nonzero value. Hence Lemma~\ref{iis:wallcharacter} applies.
\end{proof}

\begin{proposition}[Toral induction and triality]\label{iib:toral}
Let $m\ne0$. The comparison \eqref{iis:equiv} on the given form holds
in each of the following cases.
\begin{enumerate}[(i)]
\item The initial group is split, and the pure inducing Levi subgroup
on the original factor is a torus.
\item The type is $D_4$, and the pinning group acts transitively on
the three outer nodes, whether it is cyclic of order three or
symmetric.
\item More generally, the simple inducing factors satisfy the
hypothesis of Lemma~\ref{iis:linearvalue}.
\end{enumerate}
\end{proposition}
\begin{proof}
In case (i) the product of \eqref{iib:properplus} is empty. In case
(ii) make $m$ dominant, and make $\widehat L=Z_H(T)$ standard inside
$\widehat K=Z_H(m)$ by a small generic perturbation of $m$ in
$X_*(T)_\Q$. The three outer values of $m$ are
equal. Since $m\ne0$, its zero nodes are pairwise nonadjacent, so the
Levi subgroup retains only a union of orbits of such isolated nodes.
The nontrivial simple inducing factors are therefore split of type
$A_1$ over their inducing fields, possibly a cubic field that is not
normal. Thus the hypothesis of (iii) holds in both cases.

For type $A$ over its inducing field, the centralizer with fixed lifts
has trivial adjoint image: in the defining space the commuting algebra
is scalar by irreducibility, which follows from ellipticity as in the
lemma. Thus $K=1$ in all three cases; this does not require $K_X=1$
on a cyclic graph. The character on the invariant line is trivial by
Lemma~\ref{iis:linearvalue}, and Proposition~\ref{iis:grdalt} has no
further orbits to test. This proves the comparison, with the original
multiplier actions.
\end{proof}
\space

\subsection{Comparison in the fixed directions}
\label{iis:fixed}

When a component admits a commuting lift, there is an alternative to
the analysis at a wall of \S\ref{iis:reflectionsection}: restrict to
the torus fixed by the component and compare there with a Levi
subgroup. This alternative is needed also for components acting on
the other summands of the ungraded measurement. It has two
ingredients. The first is an identity on a slice in the presence of
the whole stabilizer of that slice (Proposition~\ref{iis:fixedtransport}).
The second is a trace in which the Langlands parameter itself has a
centralizer of positive dimension modulo the center
(\S\ref{iis:bands}). We first describe the completion of the compact
cohomology at a pure Langlands parameter (Lemma~\ref{iis:levelmodel}).

We use the quasi-split group with dual group $J$, and its Levi
subgroups. In this calculation the derived groups of the group and of
its dual are simply connected, and we take connected fixed centers,
writing $Z=(Z(J)^\Delta)^\circ$. These conditions hold on the
z-extension of \S\ref{iib:graph} and on its standard Levi subgroups.
Indeed, the two abelianizations have permutation lattices there. On
passage to a Levi subgroup one adds the lattice of the omitted
fundamental weights of the derived group, and the resulting extension
of permutation lattices splits: on every orbit one can lift a
generator to an element fixed by its stabilizer, since the first
cohomology of that stabilizer in a permutation lattice is zero.
Dually, the two centers also have permutation lattices. The
construction allows a split central factor and the prescriptions of
\S\ref{iib:branch} on the fixed central degrees and characters. The
compact calculation below works with further central projections, by
keeping all the finite summands.

\subsubsection{The completion at a pure Langlands parameter}

Let $\beta$ be a pure Langlands parameter whose abelian projection has
finite image, also on the Levi subgroups used for taking constant
terms. Write
\[
  C=Z_J(\beta),\qquad S=C^\circ,\qquad
  Q=C/S .
\]
From here on, $C$, $S$ and $Q$ denote these groups attached to
$\beta$: $S$ is the connected centralizer of $\beta$, not the group
$S_{\tau_0}$ of the beginning of this appendix, and $C$ is not the
shifted centralizer of \S\ref{iib:grdslice}. We shall
use the calculation for $S$ a torus, and the following preliminary
part also for general $S$. Use the compact cohomology spaces at any
sufficiently deep level, allowing the local test objects at the old
places to vary. Let $Y$ be a stationary coefficient of total central
charge zero; one may keep an ordered list of its factors. We include
the chosen lifts of the leg positions, as in \S\ref{iis:strip}. Denote
by $H^j(Y)$ the resulting cohomology in relative degree $j$ over the
geometric generic leg positions, before taking a summand for a
simultaneous parameter. We include all rational forms.

At the simultaneous completion at $\beta$ the frame for the tuple is
the arrow
\[
        \xi\in\mathfrak c=\Lie(C/Z),\qquad
        \gamma\longmapsto
           \beta(\gamma)\exp((\deg\gamma)\xi).
\]
Here $\mathfrak c$ is lifted by the derived summand, and we complete
over the invariant base at zero. On every finite list of
representations the stationary matrices between them are obtained by
substitution in this frame, before taking $C$-invariants. In
particular every identity of equivariant matrices on the arrow gives
an identity on these modules, including for matrices obtained by
taking retracts of further representations, and all equivariant
polynomial matrices on the arrow are available in the completion.

We explain the levels and the meaning of completion in this
assertion. In Step~1 of the proof of Proposition~\ref{iis:orientation}
the calculation of the geometric equations and of the degree return
applies before any of the orbit conditions of the reference are
imposed. Use $\beta$ in place of the shifted parameter. All the
geometric tangent weights are positive, by the pure curve computation
there, so the successive eliminations leave no geometric parameters or
obstruction equations, and the only variable is the arrow. The
calculation of the central lattices at the beginning of Step~2 removes
the old fixed central Lie algebra. The closed orbit argument of
Lemma~\ref{iis:componentEuler} works with $\mathfrak c$ itself: on a
degree-one entry the tangent space to conjugation pairs to zero with
$\mathfrak c$, and the invariant form on $\mathfrak c$ is
nondegenerate, as one sees from the weight decomposition for the
reductive closure of the tuple and its invariant summand. Thus the
conormal surjection and the equivariant jet lifts hold in all
directions of this variable. In passing to the completion one can work
degree by degree with homogeneous polynomials. For every fixed
coefficient their covariants form a finite graded module over the
finitely generated ring of homogeneous invariants, so terms of
sufficiently high degree belong to any prescribed positive power of
the invariant ideal. This proves the assertion also in the presence of
the whole nilpotent fiber. The same reasoning realizes projectors
onto any finite-dimensional representation of $C/Z$ from
representations of $J/Z$, by extension from the closed orbit and
constant matrices on the arrow.

For a compact induction at an old place, take its finite projective
pieces at the specified local semisimple parameter. The geometric
logarithm lies on the open orbit in the space of allowed logarithms,
by the Deligne strings: a remaining normal weight would have to be
both a highest weight, of weight $\ge0$, and of weight $-2$. In the
preceding family the geometric representation is constant, and the
remaining return variable commutes with that logarithm. Hence the
restriction of the local frame factors through this open orbit, also
on invariant thickenings. This is a condition on the image of the
family; there can be other orbits over the same local semisimple
parameter.

On this open orbit each completed projective cover has, by
\eqref{pi:open-descent-1}, either zero matrix or the free matrix
tensored with a finite-dimensional enhancement, in degree zero. The
maps between these models may be used on the global coefficient. To
see the localization involved, use Theorem~\ref{pi:compact}(i),(ii)
with auxiliary tensor coefficients on both sides, before invariants. A
map to or from a free module tensored with a finite-dimensional
representation on the open orbit can be computed on principal charts,
by clearing denominators on a representative and the cycle condition,
and the same holds for a homotopy between composites. Indeed, resolve
the source by a bounded-above free resolution with finite terms.
Against the bounded target only finitely many terms of the resolution
enter each of these calculations, by the bounded calculation in
Step~1 of the proof of Proposition~\ref{iis:orientation}. The
numerators and denominators belong to finite spans of frame
translates, so these are exactly comparisons with further tensor
coefficients. The frame description of Steps~1 and~2 carries
multiplication by the denominators to multiplication by their
restrictions. After localization the comparisons agree on
intersections, by the same calculation for the differences.
Equivalently, one can tensor the finite chart complexes with the
regular frame and use descent along the changes of frame. Thus the
local identities and the tensor descriptions hold on the global test
object. The finite-dimensional enhancements on the orbit are
restricted along the map of stabilizers, using the chosen paths.
These comparisons use maps out of projective covers on the open
orbit.

\begin{lemma}\label{iis:levelmodel}
Suppose that $S$ is a torus, and let $R=k[[\mathfrak c]]$ be the
ring of formal power series in the degree coordinates. There are finite
$Q$-modules $V^j(\beta)$ such that, for the compact cohomology spaces,
\begin{equation}\label{iis:levelmatrix}
      H^j(Y)^\wedge_\beta
     \simeq
     (R\otimes V^j(\beta)\otimes Y^S)^Q .
\end{equation}
The stationary operations, including rectangular ones, act by their
evaluated matrices on $Y$, and the operations on levels act by
equivariant matrices on the free coefficient $R\otimes V^j(\beta)$.
For the common generic projective test object, when $\beta$ is as in
Lemma~\ref{iis:componentEuler}, the residue is the representation
$V_\beta^j$ of that lemma.
\end{lemma}
\begin{proof}
First consider the free projectives. For each character $\lambda$ of
$S/Z$, pair the frame with $\operatorname{Ind}_S^C k_{-\lambda}$,
realized by a stationary idempotent on a finite-dimensional
representation. Evaluation at the identity gives the $\lambda$-space
before the residue is taken. This space is finite over $R$, by
finiteness over the controlling algebra, as for the regular
representation in Lemma~\ref{iis:componentEuler}. It is free. Indeed,
the proof by differentiation in that lemma applies, with the diagonal
list over $C/S$ on this induced representation: every vector of
$\mathfrak c$ commutes with the geometric representation and with the
degree matrix over $R$, so the same compact lift on the free
projectives and the projection of the adjoint output to $\mathfrak c$
give all coordinate derivatives, with the representation left in
place. The relation $Gv=-(dG)u$ on a minimal generating column then
excludes a relation of least positive order.

The infinitesimal action of the tautological arrow is nilpotent on
every paired module. To see this, apply the complete return argument
of Step~4 of the proof of Proposition~\ref{iis:orientation} to a
finite paired test. On the pure frame the successive eliminations
leave no geometric parameters, as explained above, so the
description of the return by the augmentation holds here without
the localization used for \eqref{iis:localizedcut}. Fuse at a split
place of degree $d>0$ disjoint from the controlling place. The
complete return there preserves the finite cuts and commutes with
the controlling algebra, so a product of annihilating polynomials
for a finite set of generators kills the paired module and its
completion. On the coefficient paired with a representation $\rho$
the return is the return of $\beta$ times $\exp(d\,d\rho(\xi))$, and
the two matrices commute. Separating the finitely many generalized
eigenvalues of the return of $\beta$, as in Step~4, gives a nonzero
polynomial over $k$ that kills $\exp(d\,d\rho(\xi))$. Its factors
that do not vanish at $1$ are invertible over $R$, since
$\exp(d\,d\rho(\xi))$ reduces to the identity modulo the maximal
ideal. Hence $(\exp(d\,d\rho(\xi))-1)^n=0$ for some $n$, and the
logarithm $d\,d\rho(\xi)$ is nilpotent. By diagonal invariance the
infinitesimal action of the arrow on the frame is the negative of
its action on the paired coefficient, so it is nilpotent as well. On
the $\lambda$-space it is multiplication by $d\lambda(\xi)$, a nonzero
linear form for $\lambda\ne0$, which is injective on the free
$R$-module obtained above. Thus only weight zero remains. With the
finite local factors described above, one uses their restriction to
$C$ in the same calculation. In fact the connected torus acts
trivially on these local enhancements. Write $C_v$ for the
centralizer of the bounded local parameter. Its identity component is
\[
 (Z(J)^{\Gamma_v})^\circ
       (C_v\cap J_{\rm der})^\circ ,
\]
by the calculation of the center in Lemma~\ref{pi:weight}. The
enhancement factors through the quotient by the second factor, by
\eqref{pi:notation}, and is trivial on the first, by the basic class.
The map from $S$ lands in $C_v^\circ$, also when one centralizes a
further logarithm of Frobenius. Equivalently, the nilpotence of the
arrow holds on this whole compact frame, and the weight
modules, being summands of finite sums of the preceding free modules,
are free. This also proves the assertion for the summands at the
levels.

Lift a residue basis equivariantly by averaging over $Q$; this gives
\eqref{iis:levelmatrix}. To see the last assertion about maps
independently of the choice of basis, use a stationary representation
whose $S$-invariants contain $k[Q]$. Evaluation at the identity of
this summand gives the whole free coefficient. Diagonal lists of
translates of a series give the $R$-action, and right translations
recover the semilinear $Q$-action. A map commuting with these and with
the inclusions and projections of the other representations is
exactly a coefficient map as asserted. All the indicated matrices lift
by the conormal argument above.
\end{proof}
\space

\subsubsection{Restriction to a fixed torus without losing the stabilizer}

We now compare the completed cohomology of Lemma~\ref{iis:levelmodel}
along a subtorus $D$ of $S$ with the corresponding calculation on the
Levi subgroup $Z_J(D)$, keeping the whole stabilizer $Q_D$ of the
slice. The comparison map is the constant term, summed over the
heights of the additional central lattice; it is surjective by a
leading-term argument, and equality of total dimensions, computed by
Proposition~\ref{iis:gradedarrays} on both sides, makes it an
isomorphism.

Let $S$ be a torus, and let $D$ be a torus with $Z\subset D\subset S$.
Put
\[
  J_D=Z_J(D),\qquad Q_D=Z_C(D)/S ,
\]
and suppose that $(Z(J_D)^\Delta)^\circ=D$. We use the pinned action
in this formula after conjugating a general direction of $D$ into the
dominant chamber; this is legitimate, since the image of that
direction under the pinned action is a dominant conjugate of it, hence
equal to it. The conjugated parameter then lies in standard position
in $J_D$. Let $P$ be the corresponding parabolic subgroup, and impose
the additional central lattices of \S\ref{iis:strip}, trivial for the
parameter on this Levi subgroup. Denote by $\mathcal I_P$ the
normalized induction, with its copies at compact levels, as in
\S\ref{iis:strip}. Write $K_\beta=Z_C(S)/S$.

\begin{proposition}\label{iis:fixedtransport}
On compact levels, in each degree, there is an isomorphism of
$Q_D$-modules, compatible with the action of the normalized operators
on the ordered family in the variables of $D/Z$,
\begin{equation}\label{iis:fixedidentity}
     \Res^Q_{Q_D} V_J^j(\beta)
             \simeq \mathcal I_P V_{J_D}^j(\beta).
\end{equation}
Here the actions on the left are taken at the generic point of that
family, in the matrix quotient described in the proof. In particular,
on the common generic projective test objects the residue
representations are isomorphic without induction copies.
\end{proposition}
\begin{proof}
When $D=Z$ there is nothing to prove. Otherwise let $z$ be a generic
point of the connected degree torus of $D$ fixing the old
abelianization; it maps isogenously to $D/Z$. Since the eigenvalues
on the weight spaces of a degree-one lift are separated, the
centralizer of $\beta z^{\deg}$ is $Z_C(D)$, on both groups.

\emph{The two quotients.} Use any finite-dimensional stationary
representation $Y$ trivial on $Z$. On the compact module of $J$ take
the scalar evaluation at $\beta z^{\deg}$, and then divide by the
images of the stationary rectangular maps whose evaluation there is
zero, with coefficients in the function field allowed. After a field
extension this gives
\begin{equation}\label{iis:fixedleft}
             (V_J^j(\beta)\otimes Y^S)^{Q_D}.
\end{equation}
To make this precise, split the logarithms in
\eqref{iis:levelmatrix} into the directions of $D/Z$ and a
$Q_D$-invariant complement. Localize at the ideal of the
complementary coordinates and complete, using the expansion in the
fraction field of the first directions. Take the orbit of this
embedding over the invariant ring. Its stabilizer over the chosen
point is $Q_D$; equality of conjugate generic points is tested on the
degree-one entry as above. The scalar evaluation can still leave the
coinvariant algebra of the transverse coordinates, but the additional
images kill the entire ideal of those coordinates: use the
multiplication row with the representation of the coordinates,
lifted by the conormal argument of Lemma~\ref{iis:levelmodel}. This
row has as image the ideal before invariants, hence the invariant
part of the ideal after invariants, and all vanishing rows have image
there. The argument of Lemma~\ref{iis:componentEuler} with a finite
list of equations and an extension of the scalar algebra applies
here, with $D$ in place of its fixed torus. Thus this computation
gives the quotient of the compact modules over the algebraic function
field, and equivariant freeness gives the stated representation, with
the original residue action restricted to $Q_D$.

On the Levi subgroup, with its central lattice, take the point
quotient at $\beta$ itself, with both operations, using its own
rectangular matrices. The same calculation gives
\begin{equation}\label{iis:fixedright}
       (\mathcal I_P V_{J_D}^j(\beta)\otimes Y^S)^{Q_D}.
\end{equation}
Here the total $D$-charge must be zero, and the summand of $D$-charge
zero contains $Y^S$. A stationary map preserves this condition, since
all entries of the restricted tuple commute with $D$.

\emph{The comparison map.} We construct a surjection from
\eqref{iis:fixedleft} to \eqref{iis:fixedright} using the unrestricted
constant term. For a compact class $u$ take its component in degree
$\nu$ of the lattice of additional heights, put it into the
coefficient on the Levi subgroup modulo its central lattice, and take
its image $e_\nu(u)$ in \eqref{iis:fixedright}. Use all the copies and
all the residues, with the normalizations of \S\ref{iis:strip}. Form
\[
                         \sum_\nu z^\nu e_\nu(u).
\]
Use the field of series of the proof of
Proposition~\ref{iis:gradedarrays}, taking a common extension with the
two fields used above; separate upper bounds on the components
suffice. The calculation of \eqref{iis:family} is valid componentwise
before passing to the cuspidal part. In particular, under a Weil
action of degree $b$ on a leg, each restricted weight shifts the index
by $b$ times that weight, even across a translation by the central
lattice. After the matrix quotient on the Levi subgroup the entries
act by their values, so these shifts give exactly the evaluation at
the twist, without differentiated monomials. Consequently the series
map factors through \eqref{iis:fixedleft}. By \S\ref{iis:strip} it
intertwines the rectangular matrices there and the normalized Hecke
operations.

\emph{Surjectivity.} Choose a basis of \eqref{iis:fixedright}
consisting of lifts in single height residues in the compact
coefficient on the Levi subgroup, modulo its central lattice. This is
possible: first decompose any lifts into their finitely many residue
components, then select a basis from the spanning list. These lifts
fit in a bounded derived cut. Translate each to a height deep in the
open $P$-face by its additional central lattice. Corollary~\ref{iis:cuspidallift}(ii), with width zero, applies to these
lifts:
the only use of cuspidality there was to fit the inputs into a fixed
derived cut, which we have already chosen. First increase its gaps as
necessary. Adjoining the omitted coordinates successively gives a
class with the indicated component and no higher components in any
omitted coordinate. With different flag offsets, increase the width
by their bounded differences and prescribe zero on the additional
components, as there. Thus the series columns have as leading
coefficients the chosen basis, at their respective monomials, and in
their determinant all other terms have lower value for a strictly
positive linear form. This proves surjectivity.

Every finite-dimensional representation of $Q_D$ occurs as a summand
of some $Y^S$, by restriction from $J/Z$. On the generic tuple the
corresponding projectors and the maps between copies extend from the
closed orbit, by reductivity. Therefore the map is surjective on each
multiplicity space, and in particular, by the regular representation,
on the whole representation.

\emph{Equality of dimensions.} To compare the total dimensions, take
the full torus $S$, first for $J$ and then for $J_D$. In both
calculations the stabilizer modulo $S$ at the generic point of the
ordered family is $K_\beta$,
and by \eqref{iis:levelmatrix} the regular representation of
$K_\beta$ measures the dimension of the corresponding residue. Apply
Proposition~\ref{iis:gradedarrays} to these two full cuts, with the
same final Levi subgroup $Z_J(S)$. The cofactor \eqref{iis:cofactor}
has index $\dim(S/Z)$ in the first calculation and $\dim(S/D)$ in the
second. In each case it is generically nonzero for a choice of
coefficients, by the calculation of the invariant subspace preceding
\eqref{iis:family}. Its vanishing on all higher coranks is the
identity used in the volume argument. The parameter at the final cut,
with its central lattice, is elliptic modulo $S$ and pure, with the
required finite projection. At corank zero on the second group one
takes that generalized eigenspace. When the final Levi subgroup is a
torus, the calculation uses the full chamber polytope and has no
higher coranks. Use the same regular representation, restricted from
the ambient one, and the same central lattices, refining them first.
The normalized induction copies in the two calculations agree by
transitivity, including the changes of lattice in \S\ref{iis:strip}.
We obtain equal total dimensions, so the inequalities of
multiplicities are all equalities. This proves
\eqref{iis:fixedidentity}.

\emph{The generic test object.} Use the common retract on the
induced compact pictures. Its rank on each multiplicity space is
constant over the ordered family, by the argument with Laurent
idempotents in Step~5 of the proof of
Proposition~\ref{iis:gradedstabilizer}. On the left it is the rank at
$\beta$, by freeness and the restriction of an idempotent over the
local ring in the fixed directions. On the right use the same pure
specialization. The point quotient at fixed level has the given local
scalar support, by the calculation of the local frame, so heredity of
Whittaker coinvariants and the Iwasawa decomposition at the spherical
levels remove the induction copies, as in that proof. This gives the
last assertion, degree by degree.
\end{proof}

In particular one can take $D=(S^s)^\circ$ for $s\in Q$. The fixed
connected center of $J_D$ centralizes $\beta$ and hence lies in $S$;
it also commutes with the representative of $s$ in $J_D$, so it is
contained in $D$, which proves the required equality of centers. By
averaging, $s$ has no fixed vector on $\Lie(S/D)$. The kernel of the
action of $Q_D$ on $S/D$ is still $K_\beta$: indeed $Q_D$ fixes $D$
pointwise, so an element acting trivially on $S/D$ acts unipotently
on $\Lie S$, hence trivially, since it has finite order.
With $D=S$ the formula recovers the whole $K_\beta$-module.
\space

\subsection{A trace at positive corank}
\label{iis:bands}

When the centralizer of the Langlands parameter has positive dimension
modulo the center, its generalized eigenspace in the compact
cohomology lies over a family of positive dimension in the degree
variables, and is in general infinite dimensional. This section
defines a trace there. We truncate the compact cohomology by a large
box of heights and take the supertrace of the truncated operator, with
an exterior algebra of the adjoint representation at some of the
legs. Near each face of the box the constant term identifies the
truncated space with a cut for a Levi subgroup, on which an invertible odd operator
of Clifford type acts; it kills the contributions of the faces, so the
truncated supertrace is eventually constant and cyclic
(Lemma~\ref{iis:bandtrace}). In \S\ref{iis:positivetrace} the trace is
localized at the members of the Hecke eigensystem.

We keep the conventions on $J$ and $Z$ of \S\ref{iis:fixed}. Put
$V=\Lie J_{\rm der}$, with its pinned action and an invariant form
that is positive definite on the rational apartment. In the compact
cohomology of a fixed degree we single out the alternating sum on the
legs
\[
           \bigwedge\nolimits^\bullet V\otimes W .
\]
Here $W$ denotes the coefficients of all the other legs, of total
charge zero on $Z$. We
use the parity of the exterior degree for supertraces, and take the
cohomological signs separately. We shall compare traces of retracted
operators on the compact spaces and on finite sums of the ordered spaces \eqref{iis:ordspace} of
\S\ref{iis:bandmaps}.

\subsubsection{Simultaneous splittings near high faces}

Choose a strictly dominant integral $\lambda$ in the derived span,
fixed by the pinned action, and cuts centered at $\mu=N\lambda$,
allowing any fixed finite box of offsets. Use the fundamental heights
of \S\ref{iis:strip} on a common mesh, numbered by the simple orbits
$i$, with step $\mathbf e_i$ in the coordinate $i$. Write $H_\alpha$
for the image of the cut in the limit $H$, and use a fixed finite list
of spaces at a time. All assertions in a fixed box hold for $N$
sufficiently large, depending on that box.

We first describe the lattice of subspaces given by the cuts. For the
geometric spaces fix a bottom $\ell$ and a top $t$ of a large box
about $\mu$. In each coordinate $i$ distinguish the low interval,
through $\ell_i$, and the individual higher levels through $t_i$. The
low interval lies below all the other alternatives, and these are
pairwise incomparable. Intersections and downward unions in this
product give intersections and sums of subspaces in $H_t$. This
follows from Lemma~\ref{iis:boxlemma} with the heights averaged under
the pinned action, using the mixed injections in the proof of
Lemma~\ref{iis:topslice}. In particular the levels in the band are
open and closed after the low interval is removed. We can split this
finite distributive lattice simultaneously by choosing sections on its
successive cells, as in Lemma~\ref{iis:retract}. For the coarser boxes
the cells have degrees $d\in[\ell,t]$, the low entry being denoted by
$\ell_i$. Apart from the bottom $H_\ell$, their quotients are
\[
        G_d=H_d\Big/\sum_{d_i>\ell_i}H_{d-\mathbf e_i}.
\]
Write $I(d)=\{i:d_i>\ell_i\}$. For a nonempty set $I$ let $B_I$ be the
quotient of $H_t$ by the sum of the subspaces in which one of the
bounds in $I$ is lowered to its low interval. It keeps exactly the
cells with $I\subset I(d)$.

On $B_{\{i\}}$ the full normalized constant term gives the direct sum
of the cuts for the indicated Levi subgroups at the successive levels, with the other
bounds and the flag copies retained. For a single height this is
Lemma~\ref{iis:topslice}. For the whole band the other bounds are
preserved, by the inequalities for the highest line and transitivity.
Prescribe the components by lifting from the top down, correcting one
level at a time; the same induction with zero data gives injectivity.
In fact every horizontal reduction at a height in this band is
canonical: the difference between the degree of its highest line and
the canonical degree is bounded, while the slope gap to the quotient
tends to infinity. This also proves compatibility with the individual
high levels of the finer lattice. Repeating the argument for the
other walls gives the same description of $B_I$ by the common Levi
subgroup; for the repetition the remaining simple gaps are still
large, with only bounded changes from the fixed widths. This verifies
the comparison for all the indicated subquotients.

For each $i$ take a positive divisible multiple $\lambda_i$ of the
rational fundamental coweight for the orbit $i$: an absolute integral
coweight in the derived span, invariant under the pinning, whose
simple pairings are zero off $i$ and positive on $i$. Using the
metric, write $u_i\in V$ for the corresponding central Lie vector on
the dual Levi subgroup, the differential of the highest weight under
this identification. On $B_{\{i\}}$ put
\[
         c_i=\varepsilon(u_i)+\iota(u_i)
\]
on the exterior factor, with $\varepsilon$ the wedge product and
$\iota$ the contraction. The vector $u_i$ spans a trivial summand on
this Levi subgroup, so these operations are defined by the preceding
description by constant terms. They preserve the lattice and are
compatible with narrower bands. On $B_I$, for $i,j\in I$, we have
\begin{equation}\label{iis:clifford}
          c_ic_j+c_jc_i=2(u_i,u_j).
\end{equation}
All the indicated Gram matrices are nonsingular; in particular every
$c_i$ is invertible.

We show that there are splittings of the lattice in which every $c_i$
on its band is the direct sum of its cell maps. Start with any
splitting by graded vector spaces. All matrices on the respective
quotients are triangular, from $e$ to $d$ only if $d\le e$, also for
the finer order when it is used. Treat the pairs $d<e$ with $I(d)$
nonempty in order of increasing sum of the coordinate distances. In
the $de$-block of a product of generators for $I(d)$ all strictly
intermediate terms vanish, since an intermediate row has support
containing $I(d)$ and the shorter pairs have already been treated. The
two diagonal blocks and this block therefore define an extension of
representations of the relations \eqref{iis:clifford}. It splits by
an even triangular change on this one block: after orthogonalization
and rescaling, average a section over the finite group generated by
the signed ordered products of the generators and the parity. Such a
change affects no earlier pair. At the bottom the lifts may be chosen
arbitrarily in the lattice.

When the exterior powers are realized on separate legs, each with
coefficient $V$, we need this construction before taking exterior
powers, and we spell out the simultaneous version. Use all numbers,
from zero to $\dim V$, of identical such legs, the \emph{distinguished
legs}, with the other legs fixed. On each quotient $B_I$ decompose the restricted
representation $V$ into the orthogonalized unit directions of the span
of the $u_i$, $i\in I$, and the orthogonal complement. The
decomposition, the insertion and removal of unit factors, and the
permutations satisfy the usual tensor identities on these diagrams.
Indeed, on a high face they are the corresponding operations on the
restricted Satake representations, by the normalized comparison on the
top slice. A unit factor has zero modification there, and removing it
preserves the flags, the heights and the other modifications. On a
further face the same directions are still central, so these
assertions hold also when the levels of another band are specified.
At geometric generic points use a common geometric fiber for
relabeling the legs. The permutation and transport isomorphisms for
disjoint positions on the finite cuts are those on the unrestricted
spaces, by injectivity; one can also obtain them by permuting the
disjoint modifications at permuted positions and transporting on the
common lisse open. The identifications of unit factors on the faces
are constant in the removed positions. Thus on the diagrams of the distinguished legs
these operations preserve the finer lattice on the quotients where
they are used.

All these operations can be imposed in the argument with two blocks.
Indeed, for any pattern of unit basis vectors and complementary legs,
use the projections to the pattern, move the complementary legs to
standard positions, and remove the unit factors. Reversal gives matrix
units between the patterns with a fixed number of complementary legs, and the remaining operations are permutations of the latter.
The algebra they generate is thus a quotient of a sum of matrix
algebras over group algebras of finite symmetric groups, in
characteristic zero, and it contains the operations for smaller sets
of directions, by orthogonal decomposition. Split each extension with
two blocks for this algebra, including the projectors onto the
summands $\bigwedge^nV\subset V^{\otimes n}$ on the distinguished legs, and at the bottom impose also the permutations by
averaging over a finite group. We obtain splittings compatible with
the exterior retract on the cut, with the odd operations on its bands
and with the open sets needed by Lemma~\ref{iis:retract}. Here the
exterior idempotent uses the tensor symmetry of the Satake
equivalence; on permutations of the distinguished legs one includes the parity
correction of Satake, so that it is the usual alternation on $V$.

\subsubsection{The retracted supertrace}

For two spaces $H,H'$ of this kind, suppose that an even map $A$ has
fixed upper width $w$, meaning that $A H_\alpha\subset H'_{\alpha+w}$,
and that it intertwines the operators $c_i$ on the quotients for a
single wall, with both the upper and the lower bounds of the target
raised by $w$. We may take all widths common, nonnegative and
integral, and use narrower bands by restriction and projection. The
same rule will be used on the ordered spaces below. A projection $P$
onto $H_\mu$ is taken in a splitting just constructed.

\begin{lemma}\label{iis:bandtrace}
For such an endomorphism $F$ the value
\[
              L_H(F)=\operatorname{str}_{H_\mu}(PF)
\]
is eventually constant in $N$ and independent of the indicated
splittings. For maps $A\colon H\to H'$ and $A'\colon H'\to H$ as
above one has
\[
                     L_H(A'A)=L_{H'}(AA').
\]
In computing the trace of a fixed word one may put the cut projection
after every letter.
\end{lemma}
\begin{proof}
Use a common box whose margins exceed four times the sum of the
widths plus four, enlarged also for any fixed changes of the cuts.
Regard the bottom as one cell. A block from $d$ to $e$ can occur only
for $e\le d+w$. If $e_i>\ell_i+w$, the block intertwines $c_i$, by the
rule for a single wall; for this argument restrict the inputs to the
top less the required width. By the construction, a change of
splitting satisfies the rule with width zero, as does a projection in
another permitted splitting, with the prescribed zeros and ones on the
diagonal.

In a diagonal path contributing to the trace, suppose that an
intermediate cell exceeds the small cut in the direction $i$. The
value of that coordinate stays within the sum of the widths of its
maximum round the path, since it must return to the maximum by steps
bounded above by those widths. Thus every block on the path
intertwines the invertible odd operator $c_i$, and so the product has
supertrace zero. On paths remaining inside the cut the intermediate
projections act by the identity. The same argument applies to the
difference of two final projections, which vanishes on the small cut.
This proves the assertions on insertion and independence. Splittings
from a wider box can be used on the relevant subquotients of a
narrower one, since only the bands within the indicated margins enter
this argument. For consecutive values of $N$ use a single splitting
and apply the same proof at any coordinate where the two cuts differ;
their offsets are bounded. This proves stability. Finally, insert the
intermediate projection and apply cyclicity of the trace in finite
dimension to obtain $L_H(A'A)=L_{H'}(AA')$.
\end{proof}
\space

\subsubsection{Comparison maps and their widths}
\label{iis:bandmaps}

To use Lemma~\ref{iis:bandtrace} for comparison maps between the
compact spaces and model spaces of Laurent polynomials, we need two
facts: such maps have bounded width, and they intertwine the odd
operators $c_i$. Both follow from the spherical Hecke algebra at one
auxiliary split place. Its operators move the cuts by controlled
amounts, and near the wall of type $i$ the operator $c_i$ is a ratio
of two such operations, \eqref{iis:oddratio}, so that any map
commuting with the spherical and stationary operations also commutes
with $c_i$.

Use a disjoint controlling place $o$ of degree $e$ and its
controlling algebra $R_o$. Besides the compact
spaces we use ordered spaces, defined as follows. For a standard Levi
subgroup take the connected torus $T'$ of its fixed central degree
twists preserving the old abelianization, with character lattice $M'$
in $\mathfrak a_P$ as in \S\ref{iis:strip}. We keep the torus itself,
allowing commensurable lattices. On $R_o$ the map is
$z\mapsto[\eta z^e]$, with $\eta$ a fixed point of the ambient dual
maximal torus. Take the spaces
\begin{equation}\label{iis:ordspace}
                     (k[M']\otimes B)^\Omega ,
\end{equation}
where $B$ is a finite-dimensional constant coefficient, including all
the indicated tensor products of representations, with total torus
weight zero. Here $\Omega$ is a finite group preserving the family,
acting on $T'$ over the spherical image by translations and relative
normalizer actions, and on $B$ by constant matrices. On the
distinguished legs the linear parts transport the central Lie vectors
by their normalizer action. We allow the action on $T'$ to have a
kernel.

Cut by the exponents in $\mathcal P(\alpha)\cap\mathfrak a_P$. This
cut has a splitting by monomials grouped in $\Omega$-orbits. In the
fixed apartment the inequalities for $\mathcal P(\alpha)$ are those for
the relative Weyl translates of the fundamental heights. Indeed, a
point of the fixed apartment can be moved to the dominant chamber by
the relative Weyl group, and there the absolute inequalities on a
simple orbit are identical. Near a wall of type $i$ there is a unique
maximizing normal of that type, for $N$ large at fixed width. Indeed,
on the limiting regular polytope incident facets have
normals in a common chamber: take a common vertex, where this follows
from the inequalities for the simple reflections. Each type occurs
once in a chamber, and compactness after rescaling gives the assertion
for the bands. The relative Weyl group of the Levi subgroup fixes the
point and hence that unique normal. In particular the transported
$\lambda_i$ belongs to $\mathfrak a_P$. Use the corresponding
transported $u_i$ for the odd operation on this monomial; it preserves
the prescribed weight zero. Incident normals in one chamber give
exactly the Gram matrices in \eqref{iis:clifford}. The assignment is
equivariant, so the construction of \S\ref{iis:bands} applies also to
\eqref{iis:ordspace}.

\begin{lemma}\label{iis:bandwidth}
Every fixed spherical-linear map between finite sums of the compact
and ordered spaces has a fixed upper width. The same width works after
the bounds are translated by $m e\lambda_i$, for any fixed $m\ge1$,
when $N$ is taken large after $m$. If the map of collections
intertwines the stationary matrices on the distinguished exterior
legs, it satisfies the odd intertwinings of
Lemma~\ref{iis:bandtrace}. For this it suffices to intertwine the
spherical matrices specified in the proof.
\end{lemma}
\begin{proof}
\emph{Bounds on a compact source.} For a sufficiently regular cut the
image $H_\alpha$ is characterized by the vanishing of all the full
maximal constant terms strictly above the corresponding bounds, using
the transported heights on each copy. Indeed, take a large multiple of
$\lambda$ whose cut contains the given compact class, and descend to
$\alpha$ along a path within bounded distance of the straight segment,
rounding and untying the coordinate steps; both endpoint gaps may be
required to be large enough to allow for this error. At each step the
top constant term vanishes on the whole Levi space, hence in its cut
by Lemma~\ref{iis:topslice}(i), and part~(ii) of that lemma permits
the descent. The reverse implication is the support bound.

Write $R_i$ for the irreducible representation of highest weight
$\lambda_i$, and $h_i$ for its spherical character, with the
translation convention of \S\ref{iis:strip}. Write
$\delta_i=e\lambda_i$ in height coordinates. On the top $i$-slice,
$h_i$ gives an isomorphism
\[
  H_\alpha/H_{\alpha-\mathbf e_i}
     \ \longrightarrow\
  H_{\alpha+\delta_i}/
                    H_{\alpha+\delta_i-\mathbf e_i}.
\]
Indeed, the highest line is a character of the maximal Levi subgroup,
and every other weight has strictly smaller $i$-height, since in
lowering the highest vector one must first use a simple root of this
orbit. The leading normalized Satake action of $h_i$ is therefore the
central translation, and it identifies the entire cuts for the Levi subgroup, with all
the other coordinates shifted by $\delta_i$. All the copies for the
central lattices and the flags are kept, after increasing the
original divisibility if necessary. The assertion includes empty
slices.

In particular, when the $i$-gap exceeds a sufficiently large fixed
bound,
\[
           H_\alpha=H_{\alpha-\mathbf e_i}
                       +h_iH_{\alpha-\delta_i}.
\]
In each smaller index all gaps remain above the required regularity
constant, since only the $i$-gap can decrease in either subtraction.
The sum of the heights decreases, and only finitely many remaining
indices have all gaps bounded. Thus all these cuts are generated by a
fixed finite set with assigned starting bounds, using the $h_i$ and
increases of the bounds. On compact targets $h_i$ raises the bounds by
at most $\delta_i$, by \eqref{iia:gain}. On ordered targets the
restriction of a spherical exponent is $e$ times its projection to
$\mathfrak a_P$, which is the average over the Weyl group of the Levi
subgroup and the pinned action; this gives the same bound. The images
of the finite generators have bounded support. This proves the
assertion on the width for this source.

\emph{Bounds on an ordered source.} For every permitted exponent $\nu$
choose an ambient lattice vector $v$ in the derived span within
bounded distance of $\nu/e$. Then
\[
        \nu=e\,{\rm pr}_P v+\nu_0,\qquad
                   ev\in\mathcal P(\alpha+\kappa),
\]
with $\nu_0$ in a finite set and $\kappa$ fixed and dominant; the
bounded error is absorbed by adding a regular polytope. Evaluation at
$\eta$ introduces only a nonzero constant. To express $X^v$ over $R_o$, take an absolute chamber containing $v$, and write $v$, by
taking floors, as a nonnegative integral combination of divisible
fundamental vectors in this chamber plus a bounded remainder in the
same chamber. For each such vector $v'$ reduce the powers of $X^{v'}$
by the monic polynomial whose roots are the distinct $X^{wv'}$ for
absolute Weyl elements $w$. The coefficient in position $b$ is
spherical and supported in $b\mathcal P((v')^+)$, where the superscript
denotes the dominant representative. The products of multipliers in
the reduction are therefore supported in $\mathcal P(v^+)$, by the
common chamber and the dominance of the transported remainder, and
only finitely many residual monomials are needed. This proof uses only
the rational derived lattice with finitely many additional residues.
Average the finite generators over $\Omega$, since the multipliers act
invariantly. The asserted bound now follows from the spherical bounds
on either target. Both arguments give widths independent of a fixed
prior displacement of the cuts.

\emph{Recovering the odd operation.} Let $\gamma_o$ be a Frobenius
element at $o$, on a fixed lift. Use the scalar and the vector
\[
 h_{i,m}=\tr(R_i(\gamma_o)^m),\qquad
       (v_{i,m},X)=\tr(dR_i(X)R_i(\gamma_o)^m)
                          \quad(X\in V),
\]
and the stationary rectangular operation $C_{i,m}$ given by wedge
product plus contraction with $v_{i,m}$. On a full constant term of the
compact spaces both operations have upper shift at most $m\delta_i$.
Indeed, a summand of the restricted representation contributes $me$
times its central weight. In the second formula the resulting vector
has central weight zero, since the argument lies in the Levi subgroup;
this follows on each weight component by equivariance, and uses the
comparison for the Frobenius element $\gamma_o$ before the two ends of the matrix
are closed. The preceding characterization by constant terms proves
the bound on cuts. At the $i$-wall their leading terms are,
respectively, the same translation as for $h_i^m$ and that translation
times $c_i$, by differentiation of the character on the highest line.
Every other term loses at least $m$ mesh steps there. Thus, for $m$
exceeding the width of the band, the first map is an isomorphism
between the band and its translate by $m\delta_i$, and
\begin{equation}\label{iis:oddratio}
                         c_i=h_{i,m}^{-1} C_{i,m}.
\end{equation}
The isomorphism can be checked on the successive height quotients.

On ordered spaces the calculation is the same, with the transported
extremal line. Its exponent belongs to $\mathfrak a_P$, and its
coefficient from $\eta$ is nonzero. For fixed $m$ the bounded shifts
cannot connect the bands of two different normals of the same type,
for $N$ large. Translation by the transported $m\delta_i$ identifies
the two indicated bands: all other nearby inequalities have normals in
a chamber containing this normal, and translation changes their
heights by exactly the corresponding coordinates of $m\delta_i$. The
stabilizer of the normal fixes $\delta_i$, and the remaining
inequalities have unbounded margins. The same argument for the
translation back proves surjectivity. This proves \eqref{iis:oddratio}
also on the invariant ordered spaces.

Finally, choose the width of the given map first. Compare the
quotients for a single wall and their translates with that same
width, choosing $m$ larger than both bands with the necessary buffers.
Intertwining the two operations in \eqref{iis:oddratio} now proves the
odd intertwinings.
\end{proof}

For the operations that occur inside the trace there is also a direct
check. On the distinguished legs take the exterior powers of a common
linear combination, with coefficient sum one, of the Weil actions on
the legs carrying $V$. On each Levi array this combination fixes the
central direction $u_i$ and preserves its orthogonal complement, so
its exterior power commutes with $c_i$ on the band. Operators on
separate legs and the normalized Hecke operations respect these
identifications. Their widths follow from Lemma~\ref{iis:bandwidth},
or directly from the finitely many shifts of the constant terms. In
particular, a scalar originally realized by inclusion and projection
of the unit on further legs can be moved off those legs by the
cyclicity in Lemma~\ref{iis:bandtrace}; the inclusion and projection
themselves intertwine the distinguished stationary matrices. This
allows additional scalar test operators to be chosen after the
original collection of compact modules has been studied.
\space

\subsubsection{Localizing the retracted trace}
\label{iis:positivetrace}

We now compute the retracted supertrace of Lemma~\ref{iis:bandtrace},
after multiplication by a spherical polynomial that isolates a Hecke
eigensystem, as a sum of local contributions of the members of that
eigensystem (Proposition~\ref{iis:localizedtrace}). At a member whose
connected centralizer is not a torus, enough exterior factors make
the trace a sum of cyclic differences, so it contributes zero. At a
member with toral connected centralizer the compact spaces factor,
after completion, through model spaces of Laurent polynomials, on
which the supertrace is computed by a fixed-point count on the torus.

Fix all the old levels, including the Iwahori level at the auxiliary
place $u$ of \S\ref{iis:regularsupport} if it is used, and fix the
Hecke eigensystem $x$, at all good places, of a pure Langlands
parameter satisfying the central conditions above. Its
\emph{members} are all the simultaneous parameters $\beta$ above
$x$, including those absent at the given levels. They form a finite
list, by the transporter argument of Lemma~\ref{iib:goodsource};
there an individual linear representation, through a faithful
representation, is fixed, and the argument applies whatever the dimension of the
stabilizer. All members have the same number
\[
           a=\dim\Lie(C/Z)=\dim V^\beta ,
\]
by the adjoint character. Suppose that $a>0$. We call a member
\emph{toral} when $S=C^\circ$ is a torus. For such a member put
\[
  \mathfrak t=\Lie(S/Z),\qquad
  d_s=\det(1-s\mid\mathfrak t),\qquad
  E_\beta=\{s\in Q:d_s\ne0\}.
\]
All nonzero $d_s$ are positive integers, since $s$ preserves an
integral lattice and the nonreal eigenvalues occur in conjugate pairs.

Use one distinguished alternating operation as at the end of
\S\ref{iis:bandmaps}, and $b$ further copies on independent legs,
with the same linear combination, of coefficient sum one, of the Weil
actions on the legs. Allow additional spectator legs, with Weil
actions on their legs and permutations, and any operators on levels
preserving the fixed levels. Take finite lists of the shapes of these
latter legs. Write $F$ for the resulting operation with the indicated
signs, treating the additional exterior powers as a signed sum of
spectators. In particular we may vary the Weil actions on the legs,
their coefficients, and the exponent of the Iwahori translation. At a
toral member denote by $F_0$ the evaluation of $F$ at the origin in
\eqref{iis:levelmatrix}.

\begin{proposition}\label{iis:localizedtrace}
One can fix $b$ using only the list of members of $x$, and then, for
the fixed levels and shapes, choose a good spherical polynomial $f$
with $f(x)=1$ such that in each cohomological degree
\begin{equation}\label{iis:positivetraceformula}
 L_H(gf F)=
 \sum_{\beta\ {\rm toral}}
   \frac1{|Q|}\sum_{s\in E_\beta}
   \frac{\operatorname{str}\bigl(s F_0\mid
        V^j(\beta)\otimes
              (\bigwedge^\bullet V\otimes W)^S\bigr)}{d_s}.
\end{equation}
Here $Q=C/S$ is the group of the member $\beta$, the signed sum over
the additional representations is used on both sides, and $g$ can be
any further good spherical polynomial with $g(x)=1$. All spherical
choices can avoid a prescribed finite set of places.
An element of $Q$, or a connected component of $C$, is \emph{moving}
if it acts nontrivially on $S$ by conjugation, that is, if it does not
lie in $K_\beta=Z_C(S)/S$. Conjugation fixes $Z$ pointwise. A
direction of $S/Z$ is \emph{moving} if some element of $Q$ acts
nontrivially on it, and a moving element inducing inversion on $S/Z$
is a \emph{moving inversion}.
\end{proposition}
\begin{proof}
\emph{Step 1: cyclic relations at a nontoral member.} Let $C'$ be a
reductive algebraic group, possibly disconnected, acting on an affine
scheme $X'=\operatorname{Spec}R'$. Consider its finite-dimensional
representations, with the equivariant regular matrices on $X'$ as
morphisms. On the direct sum of the endomorphism spaces, modulo all
$AB-BA$ for opposite rectangular morphisms, the map
\begin{equation}\label{iis:cyclicring}
    A\longmapsto ((y,t)\mapsto \tr(tA(y)))
\end{equation}
identifies the quotient with the ring of invariant functions on the
closed subscheme $ty=y$ of $X'\times C'$. Indeed, the relations with
constant morphisms alone give $(R'\otimes k[C'])^{C'}$, by matrix
coefficients of irreducible representations: kill the off-diagonal
blocks and add the diagonal blocks on repeated copies. The other
relations vanish on the stated subscheme, by equivariance. Conversely,
let $R'_0$ range over the finite-dimensional $C'$-stable subspaces of
$R'$, and write $\varepsilon_y$ for the evaluation on $R'_0$. The
ideal of the subscheme is generated by the entries of
$\varepsilon_y t_{R'_0}-\varepsilon_y$ for all these subspaces, since
each regular function lies in a finite-dimensional rational
subrepresentation. An element of the ideal involves only finitely
many of these entries, so it lies in the ideal generated by the
entries for a single $R'_0$, the sum of finitely many of the
subspaces. For one $R'_0$ this ideal is the image of the contraction
of $R'\otimes k[C']\otimes R'_0$ with the entries, an equivariant
map. Since taking invariants is exact, the invariant part of the
image is spanned by contractions with invariant elements of
$R'\otimes R'_0\otimes k[C']$. Expand these by matrix
coefficients, with matrix $D(y):U\to R'_0\otimes U$; the contraction
is exactly the relation for $D$ and $\varepsilon\otimes1$. This proves
the assertion on the subscheme.

Apply this to $C'=C/Z$ and $X'=\mathfrak c$, with $S$ nonabelian. On
one additional alternating sum the expression in \eqref{iis:cyclicring}
is
\[
   \det(1-t\Phi(\xi)),\qquad
   \Phi(\xi)=\sum_j a_j\Ad(\beta(\gamma_j))
                      \exp((\deg\gamma_j){\rm ad}\,\xi),
                    \qquad \sum_j a_j=1.
\]
We need a power that is uniform, independent even of the degrees.
Take a basis of the span of the matrices $\Ad(\beta(\gamma))$, and
allow arbitrary polynomial combinations in $\operatorname{ad}\xi$ of
degree at most $\dim V$ with coefficients in this span. On the
constant coefficient require the sum of the basis coefficients to be
one, equivalently that it act as the identity on $\mathfrak c$. These
are equivariant matrices with finitely many scalar variables.

The determinant vanishes at every closed point of the fixed subscheme.
If $\xi\ne0$, the product $t\Phi(\xi)$ fixes $\xi$. If $\xi=0$, it
fixes a nonzero vector in the semisimple summand of $\mathfrak c$,
since every automorphism of a nonzero semisimple Lie algebra has
eigenvalue one. To see this in a component of the automorphism group,
write the automorphism, up to an inner one, as a pinned automorphism
$\delta$. The conjugates of $h\delta$, for $h$ in the pinned torus, are
dense in that component: for general $h$ the differential of
conjugation covers all root spaces, since on each orbit the product of
the root characters is nonconstant, the roots having a common sign,
and variation of the torus supplies the other directions. On the
Cartan subalgebra $h\delta$ fixes the sum of the simple coroots, and
the condition on the determinant is closed.

By the Nullstellensatz, a power $b$ of the determinant therefore lies
in the ideal of the fixed subscheme times this entire affine space of
coefficients. Take the coefficients of its formal scalar variables in
\eqref{iis:cyclicring}. Thus each coefficient of the tensor product of
$b$ alternating operations is a finite sum of cyclic differences. This
applies to the displayed exponentials with invariant formal
coefficients. Indeed, Cayley--Hamilton for $\operatorname{ad}\xi$ has
zero constant coefficient, so the reduction of positive powers uses
only positive powers, and the coefficient at power $j$ in the
reduction of power $n$ has degree $n-j$ in the invariants with their
polynomial grading; the resulting series converge over the invariant
completion. A common positive $b$ works for all the finitely many
nontoral members. The polynomial identities use only finitely many
extra representations and morphisms. Realize them by the matrix
comparison preceding Lemma~\ref{iis:levelmodel}, and tensor with all
remaining operations, including the distinguished exterior sum,
placing a commuting operation in one of the opposite morphisms. We have
thus expressed the test operator at such a completion by cyclic
differences on the spectators. This argument does not replace the
commuting scheme by its reduction.

\emph{Step 2: ordered spaces for the toral members.} For one such
$\beta$ put $J_P=Z_J(S)$, in standard position. Its fixed connected
center is $S$, since it centralizes $\beta$ and contains $S$. Use the
connected torus $T'\subset S$ of degree twists of
\S\ref{iis:bandmaps}, and set
\[
  \Omega=\{n\in N_J(S):
               n\beta n^{-1}=\beta c(n)^{\deg},
                         \ c(n)\in T'\}/S ,
\]
acting by $z\mapsto c(n)nzn^{-1}$. This group is finite: there are
finitely many relative normalizer actions, the abelianization of the
Levi subgroup fixes the twist up to finitely many choices for each,
and the remaining ambiguity is $C/S$. The stabilizer of $1$ is $Q$.
Every point of this ordered family over $x$ has connected centralizer
$S$, since the dimension is the same, so a conjugator between two such
points normalizes $S$. Hence the simultaneous orbits there are exactly
the $\Omega$-orbits. If two families meet there, transport the
centralizers and change the starting point by the indicated twist:
they give the same family. We take one copy, using separate orbits for
distinct finite central choices.

For a finite collection of total representations $Y$ take
\[
   M(Y)=(k[T']\otimes B\otimes Y^S)^\Omega ,
                    \qquad B=k[\Omega]^{\oplus h}.
\]
The action on $Y^S$ is well defined modulo $S$. The scalar and the
stationary matrices act by their evaluations on $\beta z^{\deg}$.
These are spaces of the form \eqref{iis:ordspace}. Let $\mathcal L$ be
a common image of the good spherical Hecke algebras on all the compact
and ordered spaces together, and $\mathcal R$ the full commutative
image of the excursion operators there, including the specified
evaluations even if they are missing. Take all good places outside
the fixed exclusion, with a split controlling place $o$ among them.
These algebras and modules are finite over the controlling algebra $R_o$, by
Lemma~\ref{iia:heightfinite} and the finite power map
$z\mapsto[\eta z^e]$ of \S\ref{iis:bandmaps};
in particular all the Hom modules over $\mathcal L$ are finite. The
simultaneous closed points over the spherical character $x$ are on the
stated list: the matrix entries of \S\ref{iia:entries} give the
semisimple Langlands parameters, and the good identities and density
give their linear representations, as in the proof of
Lemma~\ref{iis:compactproject} before the use of ellipticity. This
applies unchanged if one excludes finitely many further places.

Consider $\mathcal R$-linear maps of collections between compact and
ordered spaces, in either direction, commuting with all the stationary
rectangular operations on the chosen representations. Their modules
commute with completion at $x$. Indeed, the unknown maps belong to
finite Hom modules over $\mathcal L$, and the linear equations cutting
out the required submodule have a finite generating list, by
noetherianity of the finite modules of maps to the finitely many
targets of the equations; now use finite presentation and flatness. No
intertwining of the operators on levels on the coefficients is
required here.

At a simultaneous toral point over $x$ the corresponding ordered
space completes to \eqref{iis:levelmatrix} with $B|_Q$ in place of
$V^j(\beta)$, the notation being transported to that point. Indeed,
the finite map to the spectrum of $R_o$ gives a product over the finite fiber,
the full excursion algebra selects one orbit, and taking invariants
gives the invariants of its stabilizer on one factor; the other
families give zero. With $h$ sufficiently large, the identity of the
compact spaces on all representations factors here through the
ordered space, by inclusion and projection of the equivariant free
coefficient, since $B|_Q$ contains enough regular representations.
Include among the representations one realizing the regular summand
for each such $Q$. Then, conversely, every completed map of
collections is a map on the free coefficient leaving the
representations unchanged: apply the argument with diagonal lists and
right translations at the end of the proof of
Lemma~\ref{iis:levelmodel} to the two different coefficients. This
gives regularity on the ordered formal ring, including at
ramification.

\emph{Step 3: evaluation of a factorization.} For a tested operation
$F$ and comparison maps $A:H\to M$ and $B':M\to H$ of Step~2, we
compare $FB'A$ with $AFB'$. Each map satisfies the odd intertwinings,
by Lemma~\ref{iis:bandwidth} and the remark following it, so the cut
traces are equal by Lemma~\ref{iis:bandtrace}.

After multiplication by one element $f_1\in\mathcal L$ equal to one at
$x$, the composite $AFB'$ through the ordered spaces is given by an equivariant Laurent
matrix before invariants, with the identity tensor factor on
$\bigwedge^\bullet\mathfrak t$. To prove this, let $K'$ be the kernel
of the action on $T'$, and work first on the constant
$K'$-invariant coefficient. Over the generic point the function field
of the full excursion algebra is $k(T')^\Omega$. Indeed, the connected
centralizer is $S$ on an open set, by minimality of its dimension, so
conjugacy forces the same normalizer relation as in Step~2; the
excursion operators distinguish the orbits, the map is finite, and the
field extension is separable. Descent on the free locus of $\Omega/K'$
therefore gives a rational matrix. By Step~2 its expansion at each
point over $x$ is regular, since over the local fraction field it
agrees with the composite of the free coefficient and test maps there.
The latter acts as the identity on the indicated exterior factor,
because the distinguished Weil actions on the legs fix $\mathfrak t$
pointwise on the entire ordered family and preserve its orthogonal
complement. Thus this tensor identity holds already rationally.

Regularity on the completion implies regularity in the local ring, by
faithful flatness, so the set of poles is disjoint from the fiber of
$x$. Since the torus is finite over $\mathcal L$, the ideal of
denominators contracts to an ideal containing an element nonzero at
$x$: localize at $x$ and use the finiteness of the quotient by that
ideal on the cover. Normalize this element to be one at $x$. This can
be done in common for the composites in question, since the module
they span is a submodule of a finite endomorphism module over
$\mathcal L$; use a product over finitely many generators and ordered
spaces. Extend by zero on the complement of the $K'$-invariants,
using the averaging projector. The matrix remains equivariant and has
the asserted exterior factor, since $K'$ acts trivially there. On
invariants the equality is exact, by generic equality and
torsion-freeness over the image of $\mathcal L$ on the ordered spaces,
a domain.

We now compute the trace of such a matrix. Insert the $\Omega$-average
into the monomial cut. For $r\in\Omega$ write $r(z^v)=c_r(v)z^{A_rv}$
on functions. The exterior trace vanishes if $1-A_r$ has a nonzero
kernel, and otherwise equals $d_r=|\det(1-A_r)|$, since the action is
integral of finite order. Write the remaining matrix after
substitution as $\sum_w L_{r,w} z^w$. For each term the diagonal
requires $(1-A_r)v=w$. There is at most one solution, and eventually
all solutions lie in the cut. The factor $c_r(v)$ for a solution, or
zero in its absence, is the average of $z^w$ over the $d_r$ fixed
points of $r$; this is orthogonality on the kernel of the isogeny with
lattice map $1-A_r$. Thus the trace with the exterior factor omitted
on the fibers is the sum of their traces divided only by $|\Omega|$.
Regroup by orbits of points. Restoring the exterior factor in the
trace on the fiber divides it by $d_r$, and the kernel $K'$ is
restored by the same averaging. This proves the weights in
\eqref{iis:positivetraceformula}.

Choose also $f_2\in\mathcal L$ equal to one at $x$ and zero at all the
other Hecke eigenvalues at good places among the finite fixed sets just used. Then
\eqref{iis:positivetraceformula}, with $f_1 f_2$ in place of $f$,
holds for every $FB'A$: the computation on the fiber of the ordered spaces returns
to the compact fiber by cyclicity of the trace in finite dimension,
with $s$, since the two comparison maps commute with $s$ at the point.
It also holds on the cyclic differences of Step~1 made with stationary
matrices on the compact spaces at the spectator legs: both sides
vanish, by cyclicity of the cut trace and by cyclicity in finite
dimension, respectively.

\emph{Step 4: clearing before taking traces.} Let $\mathcal D$ be the
finite direct sum of the endomorphism modules over $\mathcal R$ on the
indicated compact spaces. Record signed sums as tuples with signed
entries, including the finitely many additional spectators of Step~1.
In $\mathcal D$ let $\mathcal U$ be the $\mathcal L$-span of all the
test operators under consideration, and $\mathcal B$ the submodule
spanned by the factorizations and the cyclic differences of Step~3,
allowing common scalars from the excursion algebra on the two ends of
a cyclic difference. These are finite modules. Over the completion at
$x$ we have $\widehat{\mathcal U}\subset\widehat{\mathcal B}$. Indeed,
on each toral summand factor the identity as in Step~2, and on each
nontoral summand apply Step~1. The projections to the separate
simultaneous points are completed scalars of the excursion algebra and
can be used on both endpoints. All completed products belong to the
completed span of the products, by continuity of multiplication and
closedness of finite submodules. This applies in particular to the
polynomial identities of matrices lifted by jets.

By faithful flatness at $x$ and finiteness there is
$f_3\in\mathcal L$ with $f_3(x)=1$ and $f_3\mathcal U\subset\mathcal
B$. Apply Step~3 to an expression in the generators on the compact
spaces, with $f=f_1f_2f_3$. The right side of
\eqref{iis:positivetraceformula} is additive on identities of the
resulting maps, even if a single representation is used. Indeed,
after taking $K'$-invariants, equality on the descended module implies
equality on the generic coefficient, by finite descent, hence on the
free lattice for these regular lifts; the average restoring the kernel
$K'$ sees only that restriction. Extra spherical coefficients evaluate
at $x$. Taking products of the choices for the finitely many degrees
and shapes proves the proposition. The equality is an identity of
traces of maps before completion.
\end{proof}
\space

\subsubsection{A trace with an inserted element of the centralizer}
\label{iis:commuting}

This subsection proves Proposition~\ref{iis:jointmoment}, an
identity between the alternating traces of the elements of
$E_\beta$ on the generic residues and the constant~$1$, with
weights given by the joint linear data of $\beta$ and the
inserted element. It is the trace with an inserted element at
positive corank used in
\S\S\ref{iis:liftedline}--\ref{iis:seveninvolution} to show that
the characters on the invariant lines are trivial. The idea is to
compute one trace in two ways. On compact cohomology the localized
trace formula \eqref{iis:positivetraceformula} expresses it through
the traces of the elements $s\in E_\beta$ on the generic residues.
On the orbital side a lift $\tilde s$ of $s$ becomes a central
frequency of the smaller group $Z_J(\tilde s)^\circ$, where the
principal identity \eqref{iis:principalvalue} evaluates it. The
result is the same sum with every trace replaced by~$1$.

\paragraph{Setting.}
Let $J$ be a proper Levi subgroup of the dual group of the
z-extension, standard and stable under the pinned action, with the
conventions of \S\ref{iis:fixed}. We shall use the formula on Levi
subgroups of $F_4$, $E_6$, ${}^2E_6$, $E_7$ and $E_8$. Let $x$ be the
Hecke eigensystem of a pure Langlands parameter with trivial Arthur
homomorphism, as in \S\ref{iis:positivetrace}, with $a>0$, and let
$\beta$ run over its members. Write $V_g^j(\beta)$ for the residue of the module
$V^j(\beta)$ of Lemma~\ref{iis:levelmodel} on the generic projective
test function, with spherical test functions at the other places,
regarded as a $Q$-module, that is, before taking $Q$-invariants.

For $s\in E_\beta$ choose a representative $\tilde s\in C$. Since
$d_s\ne0$, the map $1-s$ is an isogeny of $S/Z$, so the class of
$\tilde s$ modulo $Z$ is unique up to conjugation by $S$. This class
has finite order: a power of $\tilde s$ lies in $S$ and is fixed by
$s$, hence lies in the finite group $(S/Z)^s$ modulo~$Z$. After
multiplying $\tilde s$ by an element of the torus $Z$ we may
therefore take $\tilde s$ of finite order.

If the pinned action on $J$ is trivial (the split case), the
\emph{joint linear data} of $(\beta,s)$ are the traces
\[
        \tr_W\bigl(\tilde s^{\,l}\beta(\gamma)\bigr),
        \qquad l\in\Z,\quad \gamma\ \text{arithmetic},
        \quad W\in\operatorname{Rep}(J),
\]
taken up to one common change $\tilde s\mapsto z\tilde s$ with
$z\in Z$. These are the characters of the product of the arithmetic
group and the group generated by $\tilde s$, at all $\gamma$ and all
$l$. A \emph{weight} is a function $p_\beta(s)$ of the joint linear
data that is unchanged when the inserted element is inverted. If the
pinned action is nontrivial we need only the constant weight.

\begin{proposition}\label{iis:jointmoment}
For $J$ and $x$ as above and every weight $p$,
\begin{equation}\label{iis:momentwiths}
 \sum_{\beta\ {\rm toral}} \frac{1}{|Q|}
   \sum_{s\in E_\beta} p_\beta(s)
       \left(\tr_{\rm alt}(s\mid V_g^\bullet(\beta))-1\right)=0 .
\end{equation}
\end{proposition}
\begin{proof}
Step~1 constructs the test operator, whose legs carry the exterior
powers of the projector onto the arithmetic invariants and cycles of
legs realizing the weight. Step~2 fixes the levels and supports,
Step~3 computes the contribution of a cycle of legs, and Step~4
realizes all these operations by one linear combination of
configurations of legs, simultaneously on the compact spaces and on
every inducing family. Step~5 evaluates the orbital side and Step~6
compares the weights on the two sides.

\emph{Step 1. The test operator.}
At the places of $P$ take regular test functions and at $u$ the
Iwahori test function, as in \S\ref{iis:regularsupport}. Besides the
group itself we use all the smaller groups of ordered pairs of
Lemma~\ref{iis:paircount} and their descendants. All of them have the
same fixed central directions. We take a common central lattice in
the split central torus of the group, not of its dual, as follows.
Let $\mathcal T$ be the common maximal torus of the dual groups, and
give $X_*(\mathcal T)_\Q$ a positive definite form invariant under
the ambient Weyl group and the pinned action. It identifies this
space with $X^*(\mathcal T)_\Q$, the rational cocharacter space on the
group side. At each node the rational cocharacters of the split
center on the group side are the fixed characters annihilating the
coroots of the dual group of that node. Under the form these
correspond to the fixed vectors annihilated by its roots, that is,
to $X_*(Z)_\Q$. Indeed, each coroot is normal to the corresponding
reflection hyperplane, and the correcting Weyl actions preserve the
form. The space $X_*(Z)_\Q$ is common to the nodes, by
Lemma~\ref{iis:paircount}. Intersect its image under the form with
$X^*(\mathcal T)$, and use a common lattice of full degree rank in the
resulting split central torus. The central lattice may be refined, the finitely many
translations being kept in the test function away from the legs.
Choose $u$, as in \S\ref{iis:regularsupport}, so that the local
centralizers at $u$ are connected for all the prescribed inverse
lists. There are finitely many such lists. Indeed a proper first
inserted element commuting with a member of $x$ and leaving only the
old central Lie directions gives an elliptic placement, and these are
counted below; equivalently, in each of the finitely many groups
involved, the transporter for the faithful linear realization is of
finite type, which gives finiteness by the proof of
Lemma~\ref{iib:goodsource}, before ellipticity is imposed. Include
the finite correcting sections of \eqref{iis:corrected} in this
calculation, using the common finite cover, and enlarge $P$ to
contain all ramification.

\emph{The projector onto the invariants.}
Choose one formal combination
\[
      A_\beta=\sum_j a_j\Ad(\beta(\gamma_j)),
            \qquad\sum_j a_j=1 ,
\]
which for every member $\beta$ of $x$ is the projector onto the
arithmetic invariants in $V=\Lie J_{\rm der}$. It exists by
semisimplicity: in the image of the group algebra in the
endomorphisms of the sum of the adjoint representations of all
members and the trivial representation, take the projector onto the
trivial isotypic part. All degrees $c_j=\deg\gamma_j$ may be taken
nonnegative, since in a finite-dimensional matrix algebra inverse
powers are polynomials in positive powers, and the geometric group
and one lift of degree one generate the Weil group.

Fix a lift $\varphi$ of degree one and an integer $n$ divisible by
the prescribed constant degrees. On each of $1+b$ exterior sums on
$V$, with $b$ as in Proposition~\ref{iis:localizedtrace}, take the
exterior powers of $A_\beta$, with the common Frobenius power
$\varphi^n$ on the left on every leg. At a first inserted element
$\tilde s$ the resulting factor is
\begin{equation}\label{iis:jointdet}
    \det\left(1-\Ad(\tilde s\,\beta(\varphi^n))
                           A_\beta\mid V\right)^{1+b},
\end{equation}
which equals $d_s^{1+b}$ at a toral member.

\emph{The weight.}
Further legs realize the function $p_\beta(s)d_s^{-b}$. This is
again a weight, since $d_s$ is determined by the adjoint space of
arithmetic invariants with the action of $s$, hence by the joint
linear data. If the pinned action is nontrivial, the same determinant
on the invariant space is obtained from the coefficients of
$\det(1-t\Ad(\tilde s)A_\beta)$. We now describe how a weight is
realized by legs.

In the split case the finitely many joint classes modulo the common
center are separated by products of traces as above of total central
charge zero, where a leg with power $l$ counts $l$ times. To see
this, use irreducible representations. For a coordinate
$t=\tr_W(a)$ of central charge $\nu$, where $a=\tilde s^l\beta(\gamma)$
and $h=\dim W$, one can also use
\[
              t'=t^{h-1}\tr_{\det(W)^\vee}(a).
\]
This product has central charge $-\nu$, and $tt'$ vanishes exactly
when $t=0$. Hence the products of central charge zero first
distinguish the patterns of zeros. If these products agree, then at
a nonzero coordinate the ratio of the values of $t'$ is the inverse
of that of $t$. On the remaining nonzero coordinates the ratios then
satisfy every integral relation between the central characters,
since negative exponents in a relation can be moved to the opposite
coordinates. By characters, this says precisely that the tuple of
ratios lies in the image of the central torus. The same reasoning
applies to the whole list of coordinates: a finite subset generates
the group of central characters, and its relations with each
further character give the assertion. Polynomial interpolation on
the finite set of classes now realizes any weight.

Only positive powers $l$ are needed, and the total central charge
can be kept zero. A negative power becomes a positive one after
dualizing $W$ and inverting the arithmetic argument. A power zero is
replaced by a pair of opposite central charges: replace the trace in
$W$ by the trace with power $l$ a common multiple of the orders of the
chosen lifts, times $\tr_{W^\vee}(\tilde s^l)/\dim W$. At the chosen lifts
the values are unchanged. Take the resulting invariant polynomials
on the lifts. If the pinned action is nontrivial, use the adjoint
coefficients just displayed and interpolate $d_s^{-b}$ by a
polynomial at its finitely many nonzero values; all the powers
needed are obtained by cycles of legs with the adjoint
coefficient.

\emph{Cycles of legs and the common Frobenius power.}
The trace $\tr_W(\tilde s^l\beta(\gamma))$ is realized by a cycle of
$l$ legs with coefficient $W$, with the Weil action $\gamma$ on one leg and
the identity on the others; for a word in the Weil group put its
factors successively on the cycle. We now cancel the common power
$\varphi^n$ on these legs at the selected Langlands parameters. On the direct sum
of their representations take a basis of the image algebra of the
arithmetic Weil actions from elements of nonnegative degree, as for
$A_\beta$. Left multiplication by the matrix of $\varphi^n$ on this
sum is invertible on that algebra. Hence on each of these legs the
desired matrix is a linear combination of the $\varphi^n\gamma_j'$ for
a \emph{fixed} finite list of nonnegative offsets, with coefficients
depending on $n$. This also gives negative arithmetic degrees and
the identity. If the pinned action is nontrivial, use the whole
adjoint representation of $J\rtimes\Delta$, with its given action on
every leg. No such cancellation is made on the exterior sums in
\eqref{iis:jointdet}. The first inserted element commutes with all
the prescribed matrices. These constructions use only finitely many
tensor shapes, fixed before the translation exponent or the power
$n$ is chosen.

\emph{Step 2. Levels and supports.}
For these shapes use the spherical polynomial $f$ of
Proposition~\ref{iis:localizedtrace}. We make one further choice $g$
there, adapted to the orbital side. At every node of the finite
diagram take the spectral expansion of the Fourier inversion theorem
(Theorem~\ref{thm:ordinary}) at the levels just fixed, including all
levels of the transported test functions at the places of $P$ and
all finite discrepancy averages of \S\ref{iis:detect}. The Iwahori
level at $u$ does not depend on the power of the translation, and all
new positions are spherical. By Proposition~\ref{iia:point}, as in
Lemma~\ref{iis:separator}, there are finitely many discrete points on
the group itself and, modulo degree twists, finitely many discrete
points on each proper Levi subgroup; include the cuspidal supports
of the residual points. Choose $g$ equal to one at $x$ and zero at the
Hecke eigensystems of all the other isolated points. No vanishing on
a positive-dimensional family is required. All the exclusions can be
made at once, since density without any fixed finite set still
distinguishes Hecke eigensystems. On the other groups pull back the
spherical polynomials through the ordered inclusions, as in
\S\ref{iis:detect}. Choose the exponent $k$ of the translation at
$u$ after these bounded supports and all the offsets of the Weil
actions on the legs have been fixed, with $\Omega_k\ne0$ in
\eqref{iis:weylremove}.

One sufficiently large truncation now works for the compact trace,
before $n$ is chosen. Indeed the common Frobenius power preserves the
regular cuts and commutes with the spherical algebra at the
auxiliary split place $o$ of \S\ref{iis:bandmaps}. Its nonnegative powers span a finite-dimensional
space of operators: take a finite set of spherical generators in one
cut as in Lemma~\ref{iis:bandwidth}, and use their images in that
finite-dimensional space. This applies simultaneously to the
finitely many coefficients of the legs. It holds also for the geometric
Weil actions on the legs, by the lisse generic injection and the
product action, or by the zero shifts of \S\ref{iis:strip}. Hence,
for the finitely many displayed operations with a common Frobenius
power and bounded offsets, the sums to be tested span a
finite-dimensional space. Take the box large enough for a basis of
such sums, with the common splittings of \S\ref{iis:bands}. By
Lemma~\ref{iis:bandtrace} and linearity this computes their stable
traces. Enlarge the cut also for the geometric bound in the next
step.
\space

\emph{Step 3. Cycles of legs.}
Expanding the exterior projectors gives sums over permutations of
legs with the same coefficient; if there are no legs, add one leg
with the trivial coefficient. Write $\pi$ for the
permutation of the legs in the direction of the Weil
actions on the legs. For each cycle $L$ of $\pi$ choose one place of
degree
\[
             d_L=\sum_{i\in L}n_i,\qquad
             n_i=n+c_i,\qquad
             \tau^{n_i}p_i=p_{\pi(i)},
\]
with distinct places for distinct cycles; the $p_i$ are geometric
points over this place. The legs of a cycle have a common coefficient,
and we show that the cycle contributes
\begin{equation}\label{iis:positioncycle}
       \text{one Satake test function for it at this place},
       \qquad |L|\,m_L\ \text{in \eqref{iis:positive}},
\end{equation}
where $m_L$ is the local invariant at this place of the rational
element in that equation.

The proof follows Lemma~\ref{iis:several}, whose bounded partial
steps $P_c$ are disjoint. Compose the first projection there with
the relabeling, so that the inverse coefficient twist for the common
$n$ steps has exactly the required positions. As there, write $a$ for
the rational modification and $\beta_{\rm cl}$ for the closing
morphism, and put $t=a^{[n]}\beta_{\rm cl}^{-1}$. The modified lattices
differ from the original ones only on the initial segments of
lengths $c_i$ starting at the $p_i$. These segments are disjoint, and
the lattice at the end of each is obtained from the one at $p_i$ by
the integral steps following that exceptional position. Hence the
closing identification at the next exceptional target is
\[
     \delta_i=\beta_{\rm cl}\tau^n(a^{[c_i]})
                  =t^{-1}a^{[n_i]}:
        \tau^{n_i}B_{p_i}\longrightarrow B_{p_{\pi(i)}} .
\]
As in Lemma~\ref{iis:several} this is an integral isomorphism;
conversely, integrality there propagates through the intermediate
integral steps, since these morphisms commute. Composing the $\delta_i$
with the coefficient translates around the cycle and using
$a\,\tau(t)=t a$ gives a single descent $t^{-|L|}a^{[d_L]}$.
Conversely, a lattice at one point with this descent, propagated by
the $\delta_i$ at the exceptional targets and by integral transport
elsewhere, gives consistent lattices by the cycle condition, and
every lattice is recovered uniquely in this way. Since
$a^{[n_i]}=t\delta_i$, each exceptional relative position is measured
by $t$ itself in the identified frames. Trivializing the single
descent by Lang's theorem gives one lattice sum of the usual form and
changes the local torus invariant by $|L|m_L$.

On the Satake stalks the trace of a cycle is the trace of the
composite. In a homogeneous basis a diagonal contribution of parity
$p'$ has permutation sign $(-1)^{(|L|-1)p'}$ and alternating weight
$(-1)^{|L|p'}$, so the result is the alternating trace of one factor.
The tensor permutation adds the Satake symmetry correction, which
gives total parity $|L|p'$ against the unsigned Satake function; this
can also be seen on the open Schubert stratum. Since the total central
charge is zero, the product of the signs is one. This proves
\eqref{iis:positioncycle}. The same trivialization includes the
Frobenius transport, after the whole cycle, on a leg whose
coefficient is a representation of $J\rtimes\Delta$. In particular, at the first
inserted frequency the operator on that factor uses the power
$\tilde s^{|L|}$, with the common possible inversion of
\S\ref{iis:orderedtrace}.

The proof of Lemma~\ref{iis:several} on finite diagrams applies to
these permutations. Indeed consecutive starting points of the
initial segments are separated by at least $n$ steps, and before
specialization all positions are generic geometric positions.
Relabeling preserves the instability cuts, and the exit sets use only
the high intervals of possible displacement, including the bounded
$P_c$. Thus the splittings of \S\ref{iis:bands} give the section of
Lemma~\ref{iis:retract} on all the required opens, and the
contraction bound there and the argument with the finite coarse
quotient in \S\ref{iis:cutapply} are unchanged. In the product
formula that excludes proper radicals, the contribution of the moving
legs has the form $\sum_L d_L h_L$ with bounded integers $h_L$. Its
part modulo $n$ is bounded in terms of the offsets and supports, which
are fixed before $k$ is chosen. The term linear in $k$, and then
divisibility by the large $n$, again give ellipticity of the rational
invariant on the whole diagram. The bound for a horizontal canonical
flag does not depend on $n$, since it uses only the separate
modification $a$ and the closing
morphism, with the bounded initial
segments and the old Hecke support. This is the uniform bound for all
fixed objects in the small cut required in Step~2. No level is added
for this estimate.

\emph{Step 4. One linear combination on all sides.}
It is essential that the operations of Step~1 are realized, on the
compact cut and on every inducing family with trivial Arthur
homomorphism, by the \emph{same} linear combination of configurations
of legs. At a first ordered index use the inclusion of the smaller
group, and keep this first index on every descendant. For each of the
finitely many discrete points of Step~2 take the Langlands parameter
given by the lifting theorem (Theorem~\ref{iia:forward}), with the
indicated inclusions and the constant twists of a residual support.
Suppress the variable degree twists for the moment. On restriction,
split each coefficient into the weights of the varying
central torus. All these summands are stable under the given
arithmetic group and the first inserted element. Include the tensor
spaces for every assignment, on each node. On the geometric subgroups
these are continuous representations, since constant degree twists
have no effect there.

Group the terms by exact offset vector and permutation. With the
degree matrices and the permutation on the left, the remaining Weil
actions on the legs belong to the product of the geometric groups of
the legs. On the compact side take their action on the small cut in
all degrees. The lisse restriction in the finite diagram and the
generic injection identify it with the restriction of the product
action of \S\ref{iia:exc}. Explicitly, the geometric fundamental group
of the common dense open subset of the product maps onto the product
of the individual geometric groups: pull back products of connected
finite covers and use geometric connectedness on that dense open.
This also permits independent choices of paths between two tuples.
Coalescence on the unrestricted space identifies the transport with
the relabeling by the given tensor permutation, using paths to one
common diagonal base point. Thus the comparison of permutations on the
cut requires no specialization isomorphism at a collision, and the
extra partial degrees need not preserve the small cut.

Choose geometric elements whose matrices on the direct sum of these
finite-dimensional spaces form a basis of the image algebra of this
product group. Approximate them closely enough that they remain a
basis, testing the geometric elements in one finite quotient of the
arithmetic groups; such a quotient exists by continuity on the closed
geometric subgroups. For a prescribed element multiply on the left by
the degree representatives $\varphi^{n_i}$. In each cycle prescribe
the ordered product as the Frobenius of the initial point in that
finite quotient; the condition on the constant field is satisfied. As
in the proof of Lemma~\ref{iis:several}, a positive proportion of the
$q^{d_L}$ choices give this Frobenius, which allows a path. Choose
paths at the other positions successively to prescribe each edge: a
change of path acts by geometric multiplication at its two ends, with
one inverse, and the last condition is exactly the prescribed
product. After the degree representatives are removed, the resulting
geometric matrices lie in the same image algebra.

The required open set of tuples can still be imposed, although the
positions around one cycle are related. Project the curve by a finite
map to the projective line over the ground field, omitting infinity.
The image of the excluded proper closed subset lies in the zero locus
of a nonzero polynomial. In each cycle substitute a single variable
raised to the powers of $q$ whose exponents are the successive
partial sums of the $n_i$, starting at zero. Distinct monomials remain
distinct when $q^n$ exceeds the original degrees, by uniqueness of
the spaced digit expansions. The new degree in that variable is
$O(q^{d_L-n})$. Applying the one-variable bound on the number of roots
successively, or first removing the zeros of the leading coefficient,
excludes $O(q^{-n}\prod_L q^{d_L})$ tuples, allowing for the bounded
fibers of the projection. Shorter orbits and repeated places are also
negligible. Thus the approximation works for every sufficiently large
and sufficiently divisible~$n$.

Solve in the resulting basis, over the coefficient field, for the
desired geometric linear combination. Reapplying the same degree
operators and permutation gives exact equality. On the compact spaces
the equality holds from the small cut into a common larger cut, by
the unrestricted product comparison and the two injections; apply the
same retraction after it. On each inducing family restore every
suppressed degree twist at this stage: each prescribed weight has the
same degree exponent throughout this one interpolation. Only then sum
over the offset vectors and the permutations. The resulting equality
is an identity of Laurent polynomials in the degree variables. In
particular all cancellations in it take place before any
differentiation or integration.
\space

\emph{Step 5. The orbital side.}
Apply Lemma~\ref{iis:retract} to the configurations of Step~4 and
sum. By \eqref{iis:positioncycle} the generic groupoid calculation of
\S\ref{iis:orderedtrace} acquires the extra shift $\sum_L |L|m_L$,
whose free image is zero since the total central charge is zero. The
volume factors, the kernel of localization and the finitely many
shifts by the central lattice are the same as in
\eqref{iis:torusweight}. There is no discrepancy on this first group.
Indeed, for a fixed representative in the ordered dual torus, its
projection to the abelianization is fixed, and this projection can
be removed by a fixed central element: the abelianization has a
connected fixed torus, onto which the fixed center maps by averaging
on Lie algebras. What remains is fixed in the simply connected derived
group. The same holds for the centralizer of a section. Hence all first
indices admit fixed lifts.

Order the first Fourier term as in Lemma~\ref{iis:paircount}. At this
step one frequency acts on all moving factors, by its powers in
\eqref{iis:positioncycle}. On a branch with first frequency $\tilde s$
the spherical polynomials transmitted to the smaller group are
therefore evaluated with this common inserted element on their
cycles. At a place where the pinned action is nontrivial the
correction is the one of \eqref{iis:corrected}, as in
Lemma~\ref{iis:several}. The inserted element commutes with the whole
included group and with the corrected Frobenius. The result on this
branch is the central-frequency sum on the smaller group with these
spherical test functions. We compute it by the same expansion,
recursively, keeping this modified spherical test function by
pullback at every descendant. Precisely, solve
\eqref{iis:closedidentity} for the central-frequency sum by
subtracting the proper ordered sums and dividing by the number of
central indices. At this point this is the orbital calculation in the
proof of that identity, before any spectral isolation. It applies to
each configuration, because the bounds of Step~3 on regularity and
ellipticity hold throughout. The discrepancy averages for this
recursion are those of \S\ref{iis:detect} on each group; the new
factors are spherical, so they add no conductor. The same old divisor
and the same conventions for volumes apply at all nodes.

We now explain why these orbital sums, after the interpolation, can be
evaluated by the isolated identities proved earlier. On each node the
full rational orbital sum equals the diagonal of the periodized
integral kernel of the operator, with its masses on single cosets:
expand that integral kernel and group rational conjugates. For each
configuration the diagonal unfolds absolutely, by the last paragraph
of \S\ref{iis:regularsupport}. Apply the linear combination of
Step~4 to this integral kernel \emph{before} taking a spectral trace.
On every proper inducing family the multiplier contains
\eqref{iis:jointdet}, with the included parameter and all its twists
in place of $\beta$. A split central direction of the inducing Levi
subgroup outside the old center is fixed by that parameter at every
twist, and gives a nonzero vector in $V$, because the old fixed
central Lie algebra does not change along the inclusions. The first
inserted element fixes this vector as well, and the coefficients of
$A$ have sum one. Consequently the multiplier vanishes identically.
The same reasoning applies on proper cuspidal supports of residual
points. By Theorem~\ref{thm:ordinary} the combined integral kernel is
therefore that of an operator of finite rank, with only the isolated
terms left. In particular no trace has to be identified on the
individual continuous parts of the uncombined integral kernels: the
values of the combined operator on single-coset indicators determine
its integral kernel, and its diagonal trace is absolutely summable by
the finite-rank argument of \S\ref{iis:regularsupport}.

By the choice of $g$, a surviving isolated point maps to $x$. Its
included section is semisimple, since the finite corrections preserve
reductivity of the closure of the image; by density it is therefore
one of the $\beta$. If the joint Lie centralizer of $\beta$ and
$\tilde s$ is larger than $\Lie Z$, the same vector argument gives
zero. In particular a central first index does not occur, since $a>0$.
A nontoral member contributes zero, by the automorphism argument of
Step~1 of Proposition~\ref{iis:localizedtrace}. At a toral member
exactly the indices in $E_\beta$ remain. The first placement is then
elliptic modulo $Z$, since its Lie centralizer is this joint fixed
space. It is pure and satisfies the finite abelian condition, that
is, the connected closure of the original image has no characters.
Indeed its central torus is fixed by arithmetic conjugation, by the
argument of \S\ref{iib:twolevi}; the first inserted element commutes
with it, so it lies in $Z$, and its Lie algebra is zero by the finite
abelian projection of the original parameter. Removing a finite
section does not change this argument.

For each such first placement the multiplier depends only on the
Hecke eigensystem on the smaller group: decompose the moving leg
representations into eigenspaces of the first inserted element and
use the Hecke characters, as in \S\ref{iis:orderedtrace}. It is the
same multiplier on all descendants. In the recursion we may therefore
replace the combined spherical test functions by the sum of these
values times the separators of Lemma~\ref{iis:separator} on the first
smaller group, pulled back to the rest of the diagram. The two actions
agree on the isolated points and vanish on all proper families of
each descendant, so the diagonal argument just given proves that the
two orbital sums are equal. Subtracting from the last nodes upwards
proves equality for the required central-frequency sum. The Iwahori
shuffles contribute exactly $\Omega_k$, as in \eqref{iis:weylremove}.
Thus the branch is evaluated by the principal distributions of the
first placements.

The principal identity \eqref{iis:principalvalue} is available on all
these groups. Indeed $J$ is already a proper Levi subgroup. For $F_4$,
$E_6$ and ${}^2E_6$ its simple factors are classical, with at most a
reversal or an action of order two on a fork over their inducing
fields. For $E_7$ the only further possibility is split $E_6$, and for
$E_8$ it is split $E_6$ or $E_7$. On a product, a first noncentral index
may leave some factors unchanged. Use the induction of
\S\ref{iis:properlists} with Proposition~\ref{iis:classicalnumber},
and conclusion~(i) of \S\ref{iis:ranges} on exactly those exceptional
factors that occur. This includes any common central quotient and
uses no calculation of positions on these factors.

\emph{Step 6. The two weights.}
Put $\bar C=C/Z$ and $\bar S=S/Z$. Over a toral $\beta$ and a
conjugacy class of $s\in E_\beta$, the transporter of the class
$\bar s$ of a lift in $\bar C$ fits into the exact sequence
\[
  1\longrightarrow\bar S^s\longrightarrow
     Z_{\bar C}(\bar s)\longrightarrow
             Z_Q(s)\longrightarrow1 .
\]
Indeed a lift is corrected through $1-s$ on $\bar S$, whose kernel has
order $d_s$. The ordered pairs over this orbit have $|Z_*^\Delta|$
choices at the representative. Their stabilizers, after the covering
element is fixed, are exactly the smaller centralizers modulo $Z$, by
the proof of Lemma~\ref{iis:paircount}: fixing that element forces the
transporter into the connected centralizer in the cover, and a
central correction does not change the smaller group. Summing their
reciprocals from \eqref{iis:principalvalue} and dividing by
$|Z_*^\Delta|$ therefore gives
\[
                      \frac1{d_s |Z_Q(s)|}.
\]
In this count the transporter is taken modulo the old center before
the lift is fixed; taking an exact centralizer at that step would in
general give a wrong answer.

By Step~1 the factor contributed by the test operator is
$d_s^{1+b}p_\beta(s)d_s^{-b}$, so the remaining weight, summed over
elements instead of conjugacy classes, is $p_\beta(s)/|Q|$. The
transferred old factors are the virtual characters
$X_{0,\Phi_{\beta v}}(\tilde s)$, by \eqref{iis:neutral}; one may also
use only their Borel limits in Lemma~\ref{iis:germ}.

On the compact side use \eqref{iis:positivetraceformula}. At a
contributing $s$ the trace on the part of total $S$-weight zero of the
coefficient equals the trace on the whole coefficient.
Indeed the weights in the total tensor are trivial on $Z$, and $s$
permutes the other weights without fixed points. All the Weil actions
on the legs commute with $S$, so the exterior traces and the traces of
cycles can be taken separately. The same factor
$d_s^{1+b}p_\beta(s)d_s^{-b}$ cancels the determinant in that
formula. The possible inversion of the first index is harmless, since
$p$ is unchanged by inversion and $d_s=d_{s^{-1}}$.

At a fixed old level the remaining coefficient is the trace of $s$ on
$V^j(\beta)$ with the indicated old operators. In
\eqref{iis:levelmatrix} the local projectives give, in each degree, the
generic coefficient tensored with the local finite enhancement spaces.
Their orientation is that of \eqref{iib:column}: one takes maps from
the projectives, hence the enhancements themselves (not their duals)
in the trace, as in the compact calculation of
Proposition~\ref{iis:openidentity}. We give the details for varying
levels. Take the residue by the scalar quotient and the quotient by
vanishing matrices, with a coefficient whose $S$-invariants contain the
regular representation of $Q$, as in \eqref{iis:fixedleft}. Level maps commute
with this operation. The local matrix comparison at the beginning of
\S\ref{iis:fixed} kills the projectors outside the bounded orbit, and
its free matrix for a surviving projective specializes to the
enhancement. More precisely, in the local frame of Step~2 of
Proposition~\ref{iis:orientation}, the remaining logarithm on this
family is
\[
           z_v=z_{0,v}+(\deg v)\xi_v ,
\]
where $\xi_v$ is the image of the degree arrow and $z_{0,v}$ is the
logarithm of the unipotent part of the original Frobenius element,
after the bounded parameter and its Deligne triple are taken. The two
commute. Indeed the global arrow centralizes the section, hence the
finite inertia, the Deligne logarithm and the two Jordan factors of
the Frobenius element, and the triple can be taken in its equivariant
frame, as in \S\ref{iib:local}. Thus the exponential of the degree
arrow adds the displayed term. At the matrix point only $\xi_v$ is set
to zero.

Let $C_v$ again denote the local centralizer of the bounded parameter.
At $z_{0,v}$ the invariant scalars take exactly their values at zero,
since $z_{0,v}$ is nilpotent in $\Lie C_v$. The same holds for the
matrices on the surviving projectives. Indeed, in
\eqref{pi:open-descent-1} their entries are equivariant functions on
the space of logarithms with values in maps between the finite
enhancement spaces. On the quasi-split form (trivial basic class)
$C_v^\circ$ acts trivially on these spaces, by Lemma~\ref{iis:levelmodel}
and its proof, so every entry is invariant under $C_v^\circ$. On the
nilpotent cone of $C_v^\circ$ these functions are polynomial, since
the completion is taken in the invariant ideal. A cocharacter of
$C_v^\circ$ given by an $\mathfrak{sl}_2$-triple contracts $z_{0,v}$
to zero, which proves the equality of values. The inserted element
centralizes $z_{0,v}$ and acts on both fibers by restriction of the
same enhancement. Hence the argument gives equality also with the
inserted element, without a contracting cocharacter commuting with
it.

The finite projective comparison recovers the local characters on
this residue. Take compact generators for the finitely many
irreducible representations at the scalar value; their summands and
maps compute the traces at any given level, after the compact
induction from that level is added to these generators. The
multiplicities of the fixed generators are finite by
Lemma~\ref{iis:levelmodel}. This also proves finite length as the
levels vary, since every irreducible constituent is seen by a fixed
sum of generators, and taking fixed vectors for its test function is
exact. Alternatively, apply the description of the matrices on the
open orbit directly to the Hecke matrix on each compact generator. At
$u$ the unique spherical row contributes its Iwahori space, which
gives $\Omega_k$. At the other good places the fixed lifts act
trivially on the spherical lines. Hence on regular test functions this
coefficient is the trace on $V_g^j(\beta)$ times the corresponding
old virtual characters and $\Omega_k$.

Cancel $\Omega_k\ne0$ before varying the old test functions. The
equality holds on arbitrarily small regular boxes, with the auxiliary
polynomials, powers and cuts chosen anew for each box, and the
remaining finite sums do not depend on these choices. Take the
normalized Borel limits of Lemma~\ref{iis:germ} in all the old
variables. All these virtual characters have limit one, on both
sides. Taking the cohomological alternating sum proves
\eqref{iis:momentwiths}.
\end{proof}
\space

\subsection{The character on components admitting a fixed lift}
\label{iis:liftedline}

This subsection proves that the character of the component group on
the invariant line of \eqref{iis:rankline} is trivial on $\Gamma_1$
(Proposition~\ref{iis:lifted}), by the trace of
Proposition~\ref{iis:jointmoment}. We return to the diagrams of
Lemma~\ref{iis:pass}. Lemma~\ref{iis:pointrestriction} first shows
that the generic residues at trivial Arthur homomorphism are
compatible with a change of the torus. As before we work on the
quasi-split form for the generic projectives; here and below a generic
projective at an old place includes the prescribed Whittaker datum.

\begin{lemma}\label{iis:pointrestriction}
Take the point $\beta$ of \S\ref{iis:componentproof}, with trivial
Arthur homomorphism, chosen in common on the several central diagrams
by means of the torus fixed by the largest component group in
question. Then the generic residue representations of $\Gamma_1$ on
the z-extension and on its pure enlargement agree degree by degree.
On the cyclic graphs for $E_6$ and for $E_7$, including their pure
enlargements, the generic residue representations restrict on
$\Gamma_1$ to this same representation.
\end{lemma}
\begin{proof}
We use the determinant argument of
Lemma~\ref{iis:individualrestriction}, with the following changes for
a toral point. Write $D$ for one of the groups in question, with
simply connected derived subgroup $U'$, and let $\beta_0$ be the
projection of $\beta$ to the adjoint dual $J_0$ of $U'$. In the
notation of that lemma, with $\beta$ in place of $\rho$, put
\[
 A_0=S_{U'}=Z_{J_0}(\beta_0),\qquad
 C_D=Z_{\widehat D}(\beta)/Z(\widehat D)^\Delta\subset A_0,
 \qquad X_D=Y_D\simeq A_0/C_D .
\]
Thus $X_D$ is the group of determinant self-twists of $\beta$, the
image of the determinant cocycle on $A_0$; its kernel is $C_D$,
since a coboundary can be removed by changing the lift by an element
of $\widehat{D^{\rm ab}}$. Then
$A_0^\circ$ is the transverse torus $T$ and is contained in $C_D$, by
the equivariant isomorphism on derived Lie algebras; this also follows
from the separation of the blocks of degree one in
\S\ref{iis:componentproof}, applied on the adjoint group. In particular
every symmetry of this point in the adjoint frame preserves the
grading and the untwisted section, and its component has a
representative in the original $S_\psi$, by \S\ref{iib:twolevi}. Thus
on the pure enlargement the new coordinate kills all these defects,
and $C_D/T$ is exactly $\Gamma_X$ on the given graph, by
\eqref{iib:reduced}. We take the full fixed central projection before
reading off this group.

\emph{The point quotient.}
On the unrestricted tower with a projected stationary coefficient
$W$, first impose the scalar point for all projected excursion
operators, and then divide by the images of the projected rectangular
matrices that vanish there. These operations commute with the
coinvariants on the identity fiber of
Lemma~\ref{iis:individualrestriction}, since both are quotients by
the stated images and the projected operators commute with the
determinant multipliers. Sources in the fiber lift by extension on an
open and closed class. At a fixed level the scalar quotient is finite,
by the same argument with the coroot algebra at a fresh split place as
in that lemma, without the elliptic idempotent. Split it into the
generalized eigenspaces of the finitely many lifts in its support.
After conjugation of the projected frame all these points differ by
determinant twists, and the central lattice leaves no continuous
family of such twists. Hence the quotient on a lift can equally be
computed on its simultaneous completion.

On the lift the projected equations and matrices alone give the
entire point quotient. Indeed the formal model on the generic
projective is
\[
            (k[[\Lie T]]\otimes V_D^j
                       \otimes W^T)^{C_D/T},
\]
by the proof of freeness in Lemma~\ref{iis:componentEuler} and the
weight argument of Lemma~\ref{iis:levelmodel}. On the free
coefficient these proofs use only the derived arrow, and they remove
the full fixed center on the coefficients of total central
charge zero; they also apply to $U'$ with $A_0/T$. The projected
conormal calculation gives the multiplication row of all coordinates
of $\Lie T$, equivariantly even for $A_0/T$: use $W$ tensored with the
coefficient given by the coordinates, extended as a summand of a
projected coefficient. The row vanishes at the point, and its
image before invariants is the maximal ideal times the module. Since
invariants are exact, the same holds after invariants on either
group. Formally lifted rows suffice, because the scalar quotient is
finite and the invariant ideal for $A_0/T$ has radical the maximal
ideal of the ordered formal ring; the jet can be lifted to any required order
with the same zero constant term. Conversely every vanishing projected
row has image in that ideal of coordinates. This proves the assertion
on the point quotient. For the comparisons of levels before the
generic projection the same proof uses the finite local enhancement
spaces on the open orbit, as in \S\ref{iis:fixed}. In particular the
scalar and point projections commute with the exact level retracts.

\emph{Restriction.}
The tower of these point quotients is therefore induced from the part
for the given lift with its $X_D$-action, exactly as in the
calculation on the determinant fiber. Twisting transports every
vanishing matrix on the full frame, by central substitution in each
argument. The identity fiber, the translated generic measurements and
the cancellation of conjugates in
Lemma~\ref{iis:individualrestriction} now give
\[
                 V_D^j \simeq
             \Res_{C_D/T}^{A_0/T}V_{U'}^j ,
\]
provided $X_D$ is detected on the adelic points of the determinant
torus. Indeed, in the trace calculation there use the regular and the
irreducible test representations inside $W^T$ instead of $W$. Their
projectors extend from the projected closed orbit. The local change of
data is given by the same determinant cocycle on $A_0/T$, and the
equality for a central substitution uses the full matrices on this
point quotient.

\emph{Detection.}
For $M$ detection follows from the induced torus $D_0$. On a cyclic
graph every determinant character in question comes from a
discrepancy on $D_0$, and among these characters the kernel on the
adelic points of $T_y$ is exactly $\langle y\rangle$. For the split
diagrams use the construction of \S\ref{iib:graph} with one split
coordinate for the cyclic center. A character $y'$ trivial on
$q(T_y(\A))$ lies locally in $\langle y_v\rangle$ at each place, by
Lemma~\ref{iib:cyclictori}. Hence, on the finite quotient carrying the
two characters, $\ker y\subset\ker y'$ by Chebotarev, which gives the
assertion. For outer $E_6$ the coordinate is induced from the
quadratic field of the diagram action. The discrepancies there are
characters of order dividing three, inverted by the involution: on the
splitting subgroup the central commutator lies in $\mu_3$ and is
mapped to the two coordinates with opposite exponents. At places split
in this field the same local condition holds on either coordinate, and
every element of the splitting subgroup of a common finite Galois
quotient occurs at such a place up to conjugacy. Hence the same
inclusion of kernels holds there, and an induced torus character is
determined by this one coordinate over its inducing field. This proves
the assertion, including for trivial discrepancies. The cohomological
kernel is the same, by Lemma~\ref{iib:cyclictori}. On a pure
enlargement, restrict the detecting elements back along the original
group: the groups of self-twists agree since $C_D/T$ agrees, and the
determinant cocycles restrict to the original ones. So detection holds
there as well, and the displayed restriction formula proves the lemma.
\end{proof}

\begin{proposition}\label{iis:lifted}
Let the grading be nonzero, in any of the five exceptional types of
\S\ref{iis:commuting}. The character on the line of
\eqref{iis:rankline} is trivial on $\Gamma_1$, also on the pure
enlargement. On a cyclic graph this character factors through
\[
                    \Gamma_X/(\Gamma_1K_X).
\]
In particular a component whose effective order is prime to the order
of $X$ has trivial character.
\end{proposition}
\begin{proof}
The idea is to write the character at $s\in\Gamma_1$ as an average of
traces in \eqref{iis:momentwiths} on the smaller Levi subgroup $J_D$,
where the invariant line is computed directly; positivity of the
weights then forces every character value to be one.

Let $s\in\Gamma_1$, and work first on the z-extension at the common
toral point with trivial Arthur homomorphism. Take $D=(S^s)^\circ$ in
the notation of Proposition~\ref{iis:fixedtransport}. It contains the
lifted grading direction, so $J_D$ is proper. If $D=S$, then $s$ lies
in $K$ and the assertion holds by the definition of the line.
Otherwise apply \eqref{iis:fixedidentity}, and then
\eqref{iis:momentwiths} on $J_D$ with weight one. The abelian
conditions hold by \S\ref{iib:twolevi} and the torsion twist. They
hold also on the corresponding Levi subgroups for every member of the
new list, since the faithful arithmetic linear representation agrees
with the given one, whose image has semisimple connected closure. The
trace on $J_D$ has positive residual dimension, and $s$ lies in its
set $E_\beta$.

For each toral member of this list and each $s$ in its $E_\beta$, the
subgroup acting trivially on the chamber is $K_\beta$ for that member, and its invariants on
the generic coefficient are a line in degree zero. To see this take
the full torus cut of Proposition~\ref{iis:fixedtransport}. The
resulting parameter of the Levi subgroup, with its central lattice, is
elliptic modulo the fixed Levi center and has trivial Arthur
homomorphism. Every symmetry there has a fixed lift in the derived
group, by the argument with the fixed abelianization in Step~5 of the
proof of Proposition~\ref{iis:jointmoment}. On projection to the
adjoint simple factors the image is exactly the product of their
subgroups with fixed lifts, by the proof of Lemma~\ref{iib:properK}.
By Lemma~\ref{iis:graphmean} there is no remaining discrepancy quotient
on this Levi subgroup, and the generic dimension is the product of the
individual $N_j$. These are all one, by the same list of proper
projections as in Step~5 of that proof, and the degree without legs is
zero. The argument includes members possibly missing from the
original compact list, since the dimension calculation is made on the
full list of the Levi subgroup with its central lattice.

Now sum in \eqref{iis:momentwiths} first over entire $K_\beta$-cosets.
The condition $d_s\ne0$ is constant on each coset, and the average
trace over a coset is the character on this line. After a complex
realization every real part minus one is nonpositive, and all weights
are strictly positive. Hence the character is one on each coset that
occurs. Transporting back gives the assertion for the chosen $s$. This
calculation concerns the whole line of $K_\beta$-invariants, not an arbitrarily chosen translate of it.

Finally apply Lemma~\ref{iis:pointrestriction}. On a cyclic graph the
$K_X$-invariant line is contained in the $K$-invariants of the
restriction to $\Gamma_1$, and both are one-dimensional by
\eqref{iis:rankline}, so they are the same line. Hence $\Gamma_1$ and
$K_X$ act trivially on it. The last assertion follows from
\eqref{iib:properplus}.
\end{proof}
\space

\subsection{Separation on a split proper Levi subgroup}
\label{iis:pairsection}

This subsection shows that on a split proper Levi subgroup without a
factor of type $E_7$ every element of $E_\beta$ has alternating trace
one on the generic residue (Lemma~\ref{iis:movingtrace}), and deduces
the character assertion for $F_4$, split $E_6$, $E_7$ and most of
$E_8$ (Corollary~\ref{iis:splitmoving}). The weight in
\eqref{iis:momentwiths} is taken to be the indicator of one joint
linear class together with its inverse. Since the weights are
positive, it then suffices to show that the trace is constant on such
a class. This constancy is proved by identifying the adjoint joint
data of two elements of the class up to automorphisms lifting to $J$,
first on the classical factors and then on a factor of type $E_6$.

\begin{lemma}\label{iis:movingtrace}
In Proposition~\ref{iis:jointmoment} suppose that $J$ is split and
has no factor of type $E_7$. Then for every toral member and every
$s\in E_\beta$
\[
               \tr_{\rm alt}(s\mid V_g^\bullet(\beta))=1.
\]
\end{lemma}
\begin{proof}
Take as weight the indicator of one joint linear class together with
its inverse. Terms already known to have trace one may be discarded.
Since all weights are positive, it suffices to show that the trace is
constant on the remaining terms of the class. If $K_\beta=1$ the
result is already proved: the entire coefficient is then the line in
the proof of Proposition~\ref{iis:lifted}, and the argument with cosets
there applies to every member of this list.

\emph{Equivariance.}
We record the equivariances used below. If two adjoint pairs are
conjugate up to an automorphism lifting to $J$, their traces are
equal. Indeed a pinned automorphism acts on the compact diagrams, the
levels, the changes of frame and the generic projectives, and the
remaining inner change of the dual frame acts through the matrix
identifications. A central difference of the arithmetic representations is a
character with finite image, since their abelianizations are finite
and the center maps to the abelianization by an isogeny. Substitution
of this character in every variable transports the scalar quotient and
the quotient by vanishing matrices, by the determinant calculation of
Lemma~\ref{iis:individualrestriction}, which on these quotients
applies also at a toral point with trivial Arthur homomorphism. Take
common refinements of the central lattices in the kernels and restore
the finite projections. On the radical the character is trivial.
Enlarge $P$ beforehand to contain all ramification. The generic and
spherical rows at the good places agree on these fixed lifts, and a
change of datum pairs trivially with them. A central change of the
inserted element has no effect. Hence this equivariance preserves the
whole coefficient in each degree, with its transported action of the
components.

\emph{Lifting to the central product.}
Write $J$ as the central product of its simply connected derived
factors and its connected center, and take the inverse image of the
arithmetic group in this product. A commutator with an element that
centralizes it in $J$ is trivial in the product, since it lies in the
derived group and the kernel of the product map meets the derived
group trivially. For each derived factor the defining linear
representations used below extend to $J$: the central character
prescribed on the finite intersection extends to the torus, by the
exact sequence of character lattices. On the product of the arithmetic
group and the cyclic group generated by the inserted element, equality
of all the joint traces in any such extension identifies the linear
representations after the common central adjustment. These
representations are semisimple, since the inserted element has finite order and commutes
with the reductive closure of the arithmetic image. The generator of
the inserted cyclic group may be given a common multiple of the two
orders. The central adjustment may be taken of finite order, since the
powers at the identity in a faithful representation force a common
power of the adjusted inserted element to be the identity.

\emph{The classical factors.}
In type $A$ the linear commutant is the product of the general linear
groups of the multiplicities, and its determinant can be corrected by
scalars. Hence the commutant of determinant one modulo the center has
no component acting nontrivially on the toral Lie centralizer. In the
symplectic and spin cases take the defining and the vector
representation respectively. The similitude character is determined
by the character of $J$ given by the square of the extending central
character. Hence, once these multipliers are matched, the joint
linear isomorphism can be taken to be an isometry. Indeed decompose
into pairs of isotypic spaces exchanged by the duality with the given
multiplier, and self-dual isotypic spaces. The former carry the
evaluation pairing, and on the latter the multiplicity spaces carry
nondegenerate forms of a given symmetry, unique up to change of basis
over $k$. The resulting adjoint conjugation suffices for symplectic
factors and for odd orthogonal factors, in the latter case after
correcting a determinant by $-1$. This covers in particular all proper
subdiagrams of $F_4$.

For an even spin factor the commutant on the vector representation
consists of general linear, symplectic and orthogonal multiplicity
groups, with total determinant one. Here one uses the inverse image of
the arithmetic group in the spin group and the invariant form on the
vector representation. The Lie commutant is toral, so each symplectic
multiplicity is absent, each general linear multiplicity is one, and
orthogonal multiplicities are at most two. A commuting representative
can therefore act nontrivially on the Lie torus only by a reflection in
an orthogonal multiplicity plane. The group of components, after the
spin lifting condition and the central quotient, has exponent at most
two: before lifting use the determinant signs, and lifting a connected
subgroup changes its components at most by the central kernel, which
is killed in the adjoint image. More explicitly, the preimage of the
identity component is its connected lift times the covering kernel,
and the commutator obstruction is constant on connected components.

There is at most one factor of type $D$. If $K_\beta\ne1$, the full
torus cut retains a factor of type $D$, by the computation of
\eqref{iib:properplus}, since on a split factor of type $A$ only scalars
commute with an elliptic projection on the defining space. For $D_4$
this leaves no moving direction. For $D_5$ the cut retains $D_4$, with
exactly two further vector lines, of opposite torus weights, which the
moving component interchanges. They have the same arithmetic character
on the product cover, by exact commutation. On their hyperbolic plane
the inserted element acts by a reflection, with a nondegenerate
eigenline. The reflection in that eigenline centralizes the joint
representation and corrects any change of orientation. In this verification
the other factors of type $A$ supply no moving direction, by the first
paragraph of this case and joint ellipticity.

For $D_6$ and $D_7$ the orthogonal outer automorphism itself lifts to
$J$. Neither occurs with an additional derived factor in the proper
Levi subgroups in question. To check this use the simply laced stars
with arms $(2,2,1)$, $(3,2,1)$ and $(4,2,1)$: a subdiagram of type
$D_n$ uses initial segments of lengths $(n-3,1,1)$ of the arms, up to
order, and for $n\ge6$ this leaves no vertex separated from it. For
$D_6$ the center of the spin group has rank two over $\mathbf F_2$
and embeds into the connected central torus. An interchange of its
two half-spin characters extends to an integral automorphism of the
torus: extend a basis modulo two and lift the invertible matrix by
elementary row operations. For $D_7$ the center is cyclic of order
four, and inversion extends. The product automorphism preserves the
antidiagonal kernel and hence descends to $J$. In all the classical
cases the adjoint joint data are thus identified. Moreover, inverting
the inserted element leaves its component unchanged, by the
determinant signs and the calculation in type $A$. This proves
constancy.

\emph{A factor of type $E_6$.}
The only remaining factor is $E_6$, possibly together with a separate
$A_1$. The latter has no moving direction, and its adjoint pair is
recovered from the defining representation. Inside $E_6$ the full
torus cut must be $D_5$ or $D_4$ if $K_\beta\ne1$: it is proper
because of the moving direction, and these are the only possibilities
other than products of factors of type $A$. For $D_5$ the fundamental
coweight of the omitted end node is not conjugate to its negative,
since it has order three modulo the coroot lattice; this follows by
solving the Cartan system on the $(2,2,1)$ star for that node. Hence
there is no moving inversion on this one-dimensional quotient $S/Z$.

For $D_4$ work in the simply connected $E_6$ and write the Levi
subgroup as $T_2\cdot\operatorname{Spin}_8$, with $T_2$ its connected
central torus, of dimension two. The center is connected here: on the
weight lattice modulo the four retained simple roots, the Cartan
relations between the two omitted fundamental weights and the four
retained ones have torsion-free quotient. Explicitly, eliminate the
two omitted weights by the adjacent relations, the hub by the relation
of the short arm and one remaining adjacent weight by the relation at
the hub. The normalizer modulo the Levi subgroup is the full diagram
group of $D_4$. There are no roots perpendicular to $D_4$, so the
centralizer of its Cartan subalgebra is the maximal torus. The longest
elements of the two $D_5$ containing $D_4$, corrected by the longest
element of $D_4$, realize two different transpositions of the three
outer nodes. Each fixes the central direction of its $D_5$ and acts on
$T_2$ as a reflection, with distinct fixed lines. Thus the action on
$T_2$ is the two-dimensional reflection representation.

The weight counts used here are as follows. The minuscule $27$
restricts to $\operatorname{Spin}_8$ as three trivial lines and one
copy of each eight-dimensional representation, and the root spaces
outside the Levi subgroup restrict to two copies of each. Both counts
can be verified as follows. Number the hub $0$, the adjacent vertices
$1,2,3$, and the end nodes $4,5$ adjacent to $1,2$. On vectors of
pairings with the simple coroots, start with the unit vector at $4$
for the orbit of weights and with the six rows of the Cartan matrix
for the roots. Adjoin $x-x_i\,{\rm row}_i$ for every vector $x$ and
every $i$, until the set is stable. Group the vectors by their first
four entries, made dominant by the same four reflections. The totals
at the dominant restrictions are
\[
 \begin{array}{c|rrrrr}
   &0&\omega_1&\omega_2&\omega_3&\omega_0\\ \hline
   27&3&8&8&8&0\\
   \text{roots}&0&16&16&16&24 .
 \end{array}
\]
The three zero weights of the $27$ give trivial summands, since the
orbits of size eight are minuscule. The row of roots also confirms
that no root is perpendicular to $D_4$.

An elliptic inserted element acts on $T_2$ by a three-cycle. Its fixed
points on the torus are exactly the center of $E_6$, since the
determinant of $1-u$ is three. The group $K_\beta$ is elementary
abelian of exponent two, by the calculation with vector signs on
$D_4$. In the component group write
\[
             s=uk,\qquad u=s^4,\qquad k=s^3 .
\]
Then $u$ has order three and $k\in K_\beta^u$. If $K_\beta^u=1$, the
coset $sK_\beta$ is a single conjugacy class, since $1-u$ is bijective
on $K_\beta$; its average trace is one by the proof of
Proposition~\ref{iis:lifted}, and we discard these terms.

\emph{The cube of the inserted element.}
Conjugation by a lift of $u$ induces on the spin group a triality
automorphism $b$ of order three, since its cube lies in the center of
the Levi subgroup modulo the center of $E_6$. Since $1-b$ is
invertible on the spin center, of order four, an element $tx$ of
$T_2\cdot\operatorname{Spin}_8$ commuting with the lift has a unique
expression with $b(x)=x$ and $t$ in the center of $E_6$. Indeed
$b(x)x^{-1}$ is central, so $x$ is corrected by a unique central
element, and the remaining torus entry is fixed; the intersection of
the two corrected factors is trivial. This decomposition is
multiplicative. It applies on the product cover to the arithmetic
section and to the cube of the inserted element, taking powers of the
same lift. The spin entry does not change when the lifts are changed
through the kernel of the central product. Hence in adjoint $E_6$ the
section and the cubed index have representatives in the fixed spin
group.

Extend the $27$ to $J$. On the arithmetic group together with the
cube of the inserted element its linear representation is
\[
                        3\,c\,(\one\oplus W_8),
\]
where $c$ is a scalar character and $W_8$ is the vector representation of the
fixed spin image; the three eight-dimensional summands agree by
triality. The cube of $c$ is read off from the character of the
abelianization given by cubing the extending character, since the
center of $E_6$ has order three. Hence, when two such representations are
compared, the ratio $\zeta$ of their scalar characters has cube one.
After three copies are cancelled, duality makes $\zeta^2$ a self-twist
of the orthogonal representation of dimension nine. On the arithmetic subgroup
$W_8$ has zero Lie commutant in $\mathfrak{so}_8$, by the choice of the
full torus cut, so its irreducible constituents are distinct and
orthogonal, by the multiplicity calculation above. A nontrivial cubic
self-twist would carry the trivial line to a one-dimensional
constituent that is not self-dual, which is impossible. On the cube
of the inserted element the spin component has square in the fixed
spin center, hence square one, so the eigenvalues on the
nine-dimensional space are signs, which again excludes a nontrivial
cubic ratio. Thus $c$ is equal on both generators.

Cancel the common line. The isometry of the joint eight-dimensional
representations identifies the adjoint arithmetic representations of
$D_4$ and $k$, up
to a change of diagram realized by the normalizer in $E_6$. In the
automorphism group of $D_4$ the simultaneous centralizer of these
projected data has inner part a finite $2$-group. Indeed, in
projective vector coordinates commutation can only introduce a
quadratic scalar self-twist, and the exact commutant consists of
orthogonal signs modulo scalars, by the vanishing of the Lie
commutant. The image in the diagram group lies in $\mathfrak S_3$.
Hence the two subgroups of order three are Sylow subgroups, and are
conjugate there. After this correction the two automorphisms agree up
to inversion. The projected arithmetic elements and $k$ have unique
fixed lifts in the spin group for that automorphism, so they agree in
adjoint $E_6$. Lifts of the same automorphism differ by elements of
$T_2$, with no effect on the component. This recovers the adjoint joint
data up to inversion of the index.

\emph{Conjugacy with the inverse.}
Choose $1\ne k_0\in K_\beta^u$. As above it has a unique $b$-fixed
representative in the spin group: the class is fixed modulo the
central torus, and the identification of the spin center with its
intersection with that torus permits the same correction. This
representative is an involution, with eigenspaces of dimension four on
the vector representation. Indeed a scalar would have trivial adjoint
image, while a negative two-dimensional space, and likewise a negative
six-dimensional space, has volume element with square $-1$ in the spin
cover; central changes of lift have square one. The fixed spin image
of the arithmetic group centralizes this representative. To check this
exactly, take the commuting lift on the product for the element of
$K_\beta$ and then make the central correction; equivalently, the
commutator lies in the $b$-fixed spin center and is therefore trivial.

The centralizer of this involution in the spin group is the image of
$\operatorname{Spin}_4\times\operatorname{Spin}_4$, with kernel the
simultaneous sign. Indeed the product of the two Clifford subgroups
has the full Lie algebra of the blocks, and an element reversing the
orientation of the negative space changes the sign of its volume
element. Thus the group is the image of four copies of $\SL_2$ modulo
the simultaneous sign. In terms of their defining planes the three
eight-dimensional representations are
\[
   (12)\oplus(34),\quad (13)\oplus(24),
                  \quad (14)\oplus(23),
\]
where $(ij)$ is the tensor product of the indicated planes. For the
vector representation this is the action on the two four-dimensional
spaces; for the two spin representations take the even and odd parts
of the exterior algebra of the sum of two maximal isotropic planes,
which give equal and opposite spin parities respectively. The
automorphism $b$ cycles the three pairings, hence cycles three of the
four groups of the planes. On the pullback of the fixed arithmetic
image the defining representations of these three are projectively
equivalent, since the induced isomorphisms between their adjoint
groups are inner in type $A_1$. Every pairing contains a tensor product
of two of these three planes. This tensor product contains a line, by
the alternating form on a plane, allowing for the scalar difference
between the two representations, and the line descends through the
simultaneous sign. In the vector representation it is nondegenerate
and preserved by $k$, by multiplicity-free orthogonality and exact
commutation.

The reflection in this line centralizes the adjoint joint data and
induces a transposition of the diagram. Its conjugate of
$\langle b\rangle$ and $\langle b\rangle$ are already conjugate in the
preimage of the cyclic diagram subgroup of that centralizer, again by
the Sylow argument. Correcting the reflection accordingly gives an
element of the normalizer taking $b$ to $b^{-1}$ that still
centralizes the projected arithmetic group and $k$. The argument with
unique fixed lifts now shows that the two components $uk$ and
$u^{-1}k$ are conjugate over the original section. This proves
constancy also on the class combined with its inverse, and the lemma
follows.
\end{proof}

\begin{corollary}\label{iis:splitmoving}
For $F_4$, split $E_6$ and $E_7$ one has $r_1=\one$. For $E_8$ the same
holds unless $K\ne1$ and some $s\in\Gamma_1\smallsetminus K$ has
$Z_H((T^s)^\circ)$ with derived group of type $E_7$. In particular
Proposition~\ref{iis:factor} holds in case~\textup{(b)} for $F_4$.
\end{corollary}
\begin{proof}
For $s\notin K$ use Lemma~\ref{iis:pointrestriction} and
\eqref{iis:fixedidentity} with the connected fixed torus of $s$,
restoring the central directions on the z-extension. There the
assertion follows from Lemma~\ref{iis:movingtrace}, or from
Proposition~\ref{iis:lifted} if $K=1$. On $K$ use \eqref{iis:rankline}.
For $F_4$ the multiplier group is trivial; apply
Proposition~\ref{iis:grdalt}, with alternative~(iii) on every
nontrivial orbit.
\end{proof}
\space

\subsection{The quadratic Levi subgroups and both groups of type $E_6$}
\label{iis:quadraticlevi}

This subsection completes the case of nonzero grading for both forms
of $E_6$ (Proposition~\ref{iis:sixgraded}). In the diagram of outer
$E_6$, written as a chain of five nodes with one extra node on the
middle vertex, two maximal Levi subgroups stable under the diagram
involution contain the middle three nodes of the chain, which the
involution reverses: one of derived type $A_5$, on which the
involution acts by reversal, and one of derived type $D_4$, on which
it acts by a transposition. On these Lemma~\ref{iis:quadraticpairs}
plays the role of Lemma~\ref{iis:movingtrace}. Its argument avoids
having to determine which individual constituents of a
four-dimensional representation admit local hyperbolic splittings.

\begin{lemma}\label{iis:quadraticpairs}
Suppose that $J$ in Proposition~\ref{iis:jointmoment} is a maximal
Levi subgroup, stable under the pinned action, of the dual group of
the z-extension of outer $E_6$, with derived factor $A_5$ on which the
diagram involution acts by reversal, or $D_4$ on which it acts by a
transposition. Then $\tr_{\rm alt}(s\mid V_g^\bullet(\beta))=1$ for
every toral member and every $s\in E_\beta$.
\end{lemma}
\begin{proof}
Let $\Pi'$ be the arithmetic subgroup of the quadratic field, and
write $\delta$ for the nontrivial diagram automorphism. We first allow
more weights in \eqref{iis:momentwiths} for these groups. In defining
the joint linear data use
\begin{enumerate}[(i)]
\item any representation of $J$, with all arguments in $\Pi'$, and
\item representations of $J\rtimes\langle\delta\rangle$, with all
arguments.
\end{enumerate}
As before use one common central change of the inserted index by $Z$,
and allow indicators of these data together with their inverses in
the index. The separation by products of traces of total central charge
zero in Step~1 of the proof of Proposition~\ref{iis:jointmoment}
applies without change: $Z$ is a torus, the two lists are closed under
duals and determinants, and the full adjoint data in~(ii) determine
$d_s$. For~(i) use a chosen lift on the splitting cover, returning to
that lift around the cycle. Choose the common power $\varphi^n$ of the
lift of degree one inside $\Pi'$, and take there the finite basis of
Weil actions on these legs. The Weil actions of nonnegative degree in
$\Pi'$ span the same matrix algebra, by the argument with inverse
powers, using a lift of the positive generator of the degree image of
$\Pi'$. For~(ii) use the given transport on any edge. In Step~4 include
this quadratic quotient in the finite approximation, so that every
prescribed edge of~(i) stays on the chosen component. On the first
smaller group the eigenspaces of the inserted element are stable under
the included subgroup on the indicated component, so one uses its
individual Hecke eigenvalues there, as in Lemma~\ref{iis:several}. All
the identities of Laurent polynomials and the calculation of central
charges are unchanged. This proves \eqref{iis:momentwiths} for these
weights.

In both cases we shall identify the adjoint joint data up to a change
of frame and a compatible pinned automorphism. This suffices, by the
equivariance in the proof of Lemma~\ref{iis:movingtrace}, in the
following version for a nontrivial pinned action. Once the adjoint
data agree, the arithmetic difference is a cocycle in $Z(J)$, of finite
order on $\Pi'$ by the finite abelian projections and the central
isogeny. It can be made finite on the whole group. Indeed $Z(J)$ has
permuted coordinates, by \S\ref{iis:fixed}. On a fixed coordinate the
square of the value at an outside argument has finite order, and on an
exchanged pair the product of the two values has finite order; a
central coboundary makes the first value of each pair equal to one.
By torus reciprocity the resulting finite cocycle gives the
determinant multiplier, and the same substitution in each argument
identifies the graded generic measurements and the point quotients.
The central difference of the two lifts of the inserted element, now
aligned, is fixed, hence lies in $Z$.

\emph{The reversed chain.}
Extend the defining six-dimensional representation of the embedded
$\SL_6$ to a representation $P$ of $J$ by a character of its central
torus; such an extension exists by the calculation with the finite
intersection in Lemma~\ref{iis:movingtrace}. The pair consisting of
$P$ and the abelianization is faithful on $J$. Compare two Langlands parameters
with equal joint data, after the indicated common change of the index.
Use~(i) on the arithmetic subgroup times the index. The two
six-dimensional representations are isomorphic, by semisimplicity. A linear
conjugation of the six-dimensional space can be made by an element of
$\SL_6$, since its determinant may be adjusted by a scalar. The
characters of the abelianization in~(i) agree as well. Hence the two
sections on $\Pi'$ and the two inserted elements agree in $J$.

Fix an outside argument $c$ and write its second value as $r$ times
the first, with $r\in J$. On $J_{\rm ab}$ the image of $r$ pairs
trivially with every $\delta$-invariant character, by~(ii) at $c$ with
index power zero, since such a character extends by the value one on
$\delta$. The annihilator of the invariant characters is exactly
$(1-\delta)J_{\rm ab}$, by the exact sequence of character lattices of
the torus. Lift a correcting element centrally to $J$ and conjugate.
This reduces to $r\in\SL_6$, without changing the data on $\Pi'$ or the
index. On the six-dimensional space, conjugation by the first value on
$\SL_6$ extends to the inverse transpose relative to a nonsingular
matrix; call $\theta$ the resulting automorphism of $\GL_6$. Then $r$
lies in the linear commutant $L'$ of the joint representation of
$\Pi'$ and satisfies $r\theta(r)=1$, since the squares at $c$ are
equal. The commutant is preserved by $\theta$. Indeed $P$ composed with
the outside automorphism is the dual representation up to a central
character, and the argument in $\Pi'$ is carried to its conjugate,
with the index fixed. Moreover $\theta^2$ is trivial on $L'$, since on
matrices it is conjugation by $P(\beta(c^2))$.

We have $r=h\theta(h)^{-1}$ with $h\in L'$, by the following elementary
descent. On the product of the general linear groups of the
multiplicities, $\theta$ exchanges opposite factors or induces the
inverse transpose for a form on a fixed factor; this follows by
decomposing the pairing matrix into isotypic blocks, the character
twist changing only which blocks pair. On an exchanged pair the
cocycle condition determines the second entry from the first, so the
second entry of $h$ may be taken to be one. On a fixed factor write
$\theta(g)=B g^{-t}B^{-1}$. Involutivity gives $B^t=\pm B$, and
$r\theta(r)=1$ says that $rB$ has the same symmetry. By equivalence of
nondegenerate forms $rB=hBh^t$, which proves the assertion. Adjusting
$h$ by a scalar to have determinant one gives the required conjugation
in the adjoint group; it changes the outside value only by a central
scalar.

Every component here is its own inverse. Move a commuting
representative into the derived group by a fixed central element, as
in Step~5 of the proof of Proposition~\ref{iis:jointmoment}. On the
six-dimensional space its commutant, after the outside action is
imposed, is a product of general linear groups on exchanged blocks and
isometry groups on fixed blocks, by the calculation just made, now
without the index. Each square lies in the identity component, which
is already contained in $\SL_6$ since the outside action inverts
determinants. Thus its image in $Q$ is trivial, and constancy holds
even with the inverse allowed.

\emph{The transposed fork.}
Call the fixed eight-dimensional representation the vector
representation. Its central character on the spin center extends to
a $\delta$-invariant character of $Z(J)$: extend one of the other two
central characters and multiply by its translate; their product on the
spin center is the vector character. Hence the vector representation
extends to a similitude representation of $J$, and further to
$J\rtimes\langle\delta\rangle$ by a reflection implementing $\delta$,
as in Lemma~\ref{iis:quadraticcharacter}. Use~(ii) on this
representation and its multiplier. The two joint eight-dimensional
representations are isometric, by the calculation with multiplicity forms in
Lemma~\ref{iis:movingtrace}, with the multiplier matched on the whole
group. This identifies the adjoint data on all arguments. A change of
determinant $-1$ is permitted here: the pinned involution of $J$
commutes with the pinned action and realizes this change, up to a
special isometry. The commutant on the vector space, taken for the
full arithmetic group with its similitude pairing, has the determinant
signs as its only component data. Explicitly, the vector isometries
commuting with the image have paired multiplicity factors and
orthogonal and symplectic factors as above. Their identity component
lifts to the spin group up to its central kernel. On that connected
lift the commutators with the section are trivial, since the finite
covering kernel admits no nonconstant map from the connected group.
Thus every square of a commuting element lies in the connected
centralizer times the spin kernel, which is central and fixed, and
again $Q$ has exponent at most two. This proves constancy on the
required joint classes. In either case \eqref{iis:momentwiths} with
the corresponding indicator proves the assertion.
\end{proof}

\begin{proposition}\label{iis:sixgraded}
Proposition~\ref{iis:factor} holds in case~\textup{(b)} for both
forms of $E_6$.
\end{proposition}
\begin{proof}
If all inducing factors are of inner type $A$ over their fields, the
result is Proposition~\ref{iib:toral}. In all other cases
$\dim T\le2$, with $T$ taken in the adjoint group. Indeed in split type
the full cut must contain a factor of type $D$ and so retains at least
four nodes. In outer type use the four orbits of the diagram
involution listed in the proof of
Proposition~\ref{iis:ordinaryrestriction}: at least two must be
retained for a nontrivial action of the stabilizer on a simple factor,
and with exactly two only the middle three nodes of the chain, with
the reversal, are possible. The effective action fixes $m\ne0$, so by a
positive invariant form it has order at most two, while the
discrepancy group has exponent dividing three. So every component has
effective order prime to the order of $X$, and the line is trivial on
all cyclic graphs by Proposition~\ref{iis:lifted}.

On the z-extension, $r_1=\one$ in split type by
Corollary~\ref{iis:splitmoving}. In outer type this holds on $K$ by
\eqref{iis:rankline}. If there is a moving element, then $\dim T=2$.
Order the torus by first making its fixed direction $m$ dominant and
then perturbing within $T$. The Levi subgroup of the fixed direction
retains three of the four orbits, including the middle three nodes, so
it is the reversed chain of five or the transposed fork. Apply
Lemma~\ref{iis:pointrestriction}, \eqref{iis:fixedidentity} and
Lemma~\ref{iis:quadraticpairs} there. This gives trace one on every
remaining element. Now apply Proposition~\ref{iis:grdalt}, with
alternative~(iii) on all nontrivial orbits.
\end{proof}
\space

\subsection{The remaining $E_7$ cut inside $E_8$}
\label{iis:eightcut}

This subsection treats the case left open by
Corollary~\ref{iis:splitmoving}: type $E_8$ with $K\ne1$ and an element
of $\Gamma_1$ outside $K$ whose fixed-direction Levi subgroup has
derived type $E_7$. Since $E_8$ is both simply connected and adjoint,
we may omit the z-extension and use the adjoint notation of
\S\ref{iib:twolevi}; there is no discrepancy. We first list the
possible configurations in \eqref{iis:eighttable}. In the last three
rows a twist by a character with values in the center of $R$ reduces
the component group to $K$. The first row, in which the exchange fixes
that center, is treated in \S\ref{iis:eightexchange}. The constructions
below are made on finite families containing the specified test
functions and the reference, and all the data at the old places of
$P$, including those recording the inner form, are kept.

\subsubsection{An enumeration in the character lattice}

Number the hub of the $E_8$ diagram $0$, and number the three arms in
order outwards as
\[
                        (1),\qquad (2,3),\qquad(4,5,6,7).
\]
Choose the positive system of $R$ by $m$ and the chamber of
$C^\circ$. The component acts on the simple roots of $R$ by a
permutation, since we use the representative preserving the chamber.
Its connected fixed torus has dimension one and contains $m$. The
simple roots of $R$ form a rational basis of the characters of $T$,
since $R$ is semisimple, so the permutation has exactly one cycle.
Hence all simple roots of $R$ have the same grade, which is positive.
The roots of grade two span the space of characters, since a subtorus
fixing the raising vector and the grading fixes the triple, by
uniqueness of the lowering vector, and so is finite by ellipticity.
Therefore the common grade is two: at grade one only sums of two
adjacent simple roots would have grade two, and a forest has fewer
edges than vertices. We have proved
\[
                  C^\circ=T,\qquad
                  Z_H((T^s)^\circ)=Z_H(m).
\]
Make $m$ dominant, and then the full torus cut $\widehat L$ standard
by a perturbation inside $T$. Only vertex $7$ can have nonzero ambient
grade, by the $E_7$ diagram. The retained diagram has a factor not of
type $A$, by $K\ne1$ and \eqref{iib:properplus}, so it contains the hub
and all its neighbors. Hence its set $O$ of omitted vertices is a
subset of $\{3,5,6,7\}$ containing $7$, of size at least two.

Since $H$ is adjoint, the omitted simple roots, in increasing order,
form a basis of $X^*(T)$. We write vectors in these coordinates as
rows of digits. The following table gives, for each $O$, the numbers
of possible root vectors of $R$, of bases, of bases satisfying the
grade condition, and of pairs of such a basis with a permitted single
cycle. Only necessary conditions are used.
\[
\begin{array}{c|rrrrrrr}
 O&37&57&67&357&367&567&3567\\ \hline
 \text{root vectors}&6&4&6&12&9&9&24\\
 \text{bases}&7&4&6&29&9&9&142\\
 \text{grades}&1&0&3&0&2&2&2\\
 \text{cycles}&1&0&1&0&0&0&12
\end{array}
\]
The complete output for the nonzero entries of the last row is
\begin{equation}\label{iis:eighttable}
\begin{array}{c|c|l|c}
 O&m_O&\text{simple roots of }R&
                    \text{number of cycles}\\ \hline
 37&02&01,\ 21&1\\
 67&02&01,\ 31&1\\
 3567&0002&0001,\ 0221,\ 2221,\ 2421&6\\
 3567&0002&0011,\ 0211,\ 2211,\ 2431&6
\end{array}
\end{equation}
The table is obtained by the following procedure, which uses only
integer and rational operations. Let $g$ be the Cartan matrix, with
$2$ on the diagonal, $-1$ at the pairs of adjacent vertices and $0$
elsewhere, and write $r=|O|$. For each root $v$, written as a column
in the simple roots, take its projection $v_O$, and let $\mathcal M$ be
the multiset of the nonzero projections. Put
\[
                  G=((g^{-1})_{O,O})^{-1};
\]
indeed the metric on cocharacters in fundamental coordinates is
$g^{-1}$, and we restrict that metric before dualizing. Run the
following loops, testing equality of multisets with multiplicities.
\begin{enumerate}[(i)]
\item Start with the eight unit vectors. For every vector $v$ still to
be processed adjoin $v-(gv)_i\mathbf e_i$ for each $i=0,\ldots,7$ if
it is new, and process each new vector as well. This gives the $240$
roots, since every positive root that is not simple can be lowered by
a simple reflection and the negative simple roots are included.
\item For each distinct nonnegative column $x$ of $\mathcal M$ put
$h=2Gx/(x^tGx)$. Retain $x$ if $h$ is integral and
$(1-xh^t)\mathcal M=\mathcal M$. These are the conditions on the coroot
and the reflection of a root of $R$, since a representative of its
reflection normalizes $T$ in $H$.
\item Starting with the empty matrix, append rows $x^t$ from the
retained list in strictly increasing lexicographic order, subject to
$x^tGy\le0$ for every previous row $y^t$. At $r$ rows keep the matrix
$X$ if $\det X\ne0$. Count it in the row of grades if
$X^{-1}(2,\ldots,2)^t$ is integral, positive in the last position and
zero elsewhere.
\item For each matrix counted in the row of grades, loop over the
cycles of length $r$ on its rows. If $X_p$ is the permuted matrix, put
$A=(X^{-1}X_p)^t$, and count the cycle if $A$ is integral,
$A^tGA=G$ and $A\mathcal M=\mathcal M$. These conditions are necessary,
because the action on $X^*(T)$ carries each simple root of $R$ to the
prescribed one.
\end{enumerate}
For example, the exchanges in the first two rows of
\eqref{iis:eighttable} send $(a,b)$ to $(2b-a,b)$ and to $(3b-a,b)$
respectively. These calculations use the whole lattice of $T$, also
when a root is divisible there.

The center of $R$ has character group $\Z^r/X^t\Z^r$. In the second row
of \eqref{iis:eighttable} this group has order three, and the exchange
acts on it by inversion. In the last two rows the index is eight: all
four roots in either row are congruent modulo two, so the half sums of
pairs, the half sum of all four and zero give eight different classes,
and the permutations of the four roots act faithfully on these
classes, since they act faithfully on the subsets of two elements. In
the first row the center has order two and the exchange fixes it. All
ambient grades in the table are even, so no middle determinant
contributes in any of the following changes.

\subsubsection{Twisting away from a prescribed set}

We twist by a finite character with values in $Z(R)\subset T$, and
first record the existence of such characters, including in the
characteristic. For a prime $l$ and a finite set $\Sigma$ of places,
every collection of local characters of exponent dividing $l$ at the
places of $\Sigma$ extends to an idele class character of exponent
$l$, possibly ramified at other places. Indeed the natural map
\[
   \prod_{v\in\Sigma} F_v^\times/F_v^{\times l}
       \longrightarrow
       \A^\times/(F^\times\A^{\times l})
\]
is injective. For an element of the kernel, the principal factor is an
$l$-th power locally outside $\Sigma$. If $l\ne p$, pass to the constant
extension containing the $l$-th roots of unity and apply Chebotarev to
the Kummer extension there; this constant extension has degree prime
to $l$, so taking the norm gives the result over $F$. If $l=p$, the
differential of the principal factor vanishes on a completion, hence
over $F$, since a uniformizer there is a separating variable, and
$\ker(d:F\to\Omega^1_{F/\mathbf F_q})=F^p$. This proves injectivity.
The source is compact, and the target is profinite, by the
compactness of the class group of degree zero and the closedness of
the image of the $l$-th powers. A continuous character of the source
factors through its image in a finite quotient of the target, by
taking a sufficiently small open subgroup, and extends there by linear
algebra over $\mathbf F_l$. At a new place a unit character of order
$l$ exists, on the residue units after a suitable divisibility of the
constant degree if $l\ne p$, and on the principal units modulo the
second unit group if $l=p$.

In the last three rows of \eqref{iis:eighttable}, choose characters
whose images of inertia at distinct new places, unramified for the
original section, generate $Z(R)$; use the construction above on the
cyclic factors of $Z(R)$, with trivial characters at all the original
places of $P$. Let $\theta$ be the resulting finite homomorphism, by
reciprocity, and replace $\tau$ by $\tau\theta$. At these inertia
groups the old image was trivial. Hence an element centralizing the
new section centralizes first $Z(R)$ and then the old section, and
conversely. The connected group $R$ is unchanged, and the original
triple still gives an elliptic presentation. The effective action on
the chamber is cut down to the subgroup acting trivially on $Z(R)$.
Indeed the elements acting trivially on the chamber act on $R$ by inner automorphisms: for
a representative acting identically on $T$ the scalings of the simple
root vectors are realized by an element of the torus, by the isogeny
to the coordinates of the simple roots. Consequently, in these three
rows the new component group is exactly $K$.

On $\widehat L$ the twist is central. Its torus $T$ is dual to the
split abelianization of the corresponding Levi subgroup of the group
itself. Multiplication by the corresponding character therefore
identifies the generic measurements of the old and the new Langlands parameter, at
trivial Arthur homomorphism, as $K$-representations in every degree,
by the full substitution in Lemma~\ref{iis:individualrestriction}.
Include all the new places before this comparison, with a common
refinement of the central lattices. On the original parameter the added
generic test functions at the good places keep the same measurement,
by Proposition~\ref{iis:ordinaryrestriction}. The new parameter has the
same graded restriction, not merely the same Euler dimension. At the
old places the local sections and symbols are unchanged; at the new
ones take the reference with trivial symbol of
Proposition~\ref{iis:orientation}. There is no central calibration
ambiguity in $E_8$. Hence every required restriction of an old $B_a$
to $K$ is measured after the change. The last argument of
\S\ref{iis:measured}, with Corollary~\ref{iis:toralrestriction} on the
changed parameter, now gives alternative~(iii) of
Proposition~\ref{iis:grdalt}. This settles these three rows.
\space

\subsubsection{The exchange fixing the center}
\label{iis:eightexchange}

We now treat the first row of \eqref{iis:eighttable}, where the
exchange fixes the center of $R$, so that the twist used for the
other three rows does not reduce the component group. Instead we
twist into the center, detect the nontrivial character of
$\Gamma_1/K$ by a commutator in the centralizer of that center, and
realize this character on a local projective at a new place.

In the first row of \eqref{iis:eighttable} let $c\in T$ act on the
characters by the parity of the first coordinate. It generates $Z(R)$,
and
\[
             J_c=Z_H(c)=\operatorname{Spin}_{16}/
                                 \langle\Omega\rangle ,
                  \qquad \Omega\mapsto-I_{16}
\]
in the vector representation of the cover. We check the roots and the
lattices. The retained diagram is $D_6$. In increasing retained order,
the positive restricted weights, their multiplicities and the dominant
$D_6$-weights are
\[
 \begin{array}{c|rrrrrr}
       &01&21&20&22&10&11\\ \hline
 \dim  &12&12&1&1&32&32\\
       &000001&000001&000000&000000&001000&010000
 \end{array}
\]
To obtain this, count each projection in loop~(i) above and, when all
entries of $gv$ at the retained indices are nonnegative, record these
entries; there is exactly one such vector for each weight. The roots
with even first coordinate number $60+2(12+12+1+1)=112$ and have rank
eight, so they form a root system of type $D_8$, by the classification
of simply laced diagrams. The centralizer is connected since $E_8$ is
simply connected. The root lattice of $D_8$ has determinant four and
index two in the unimodular lattice of $E_8$. The extra class is a
half-spin class, since the vector class has odd norm whereas the
lattice of $E_8$ is even. This proves the assertion about the covering
kernel.

Let $\pi\colon\operatorname{Spin}_{16}\to J_c$ be the covering, and put
$\widetilde T=(\pi^{-1}T)^\circ$. Since $D_6$ is a Levi subsystem of
$D_8$, in the signed coordinates it uses six of the eight axes, and
the vector module of the cover is the orthogonal sum of the vector
space $V_{12}$ of $D_6$ and two hyperbolic planes. The torus
$\widetilde T$ centralizes the lifted $D_6$, by connectedness, so it
acts on $V_{12}$ by scalars preserving the form; being connected, it
acts trivially there. The cross roots, by the table, therefore give
the weights $\pm01$ and $\pm21$ of $\widetilde T$ on the two planes,
after ordering and orienting them. In particular
$\Omega\notin\widetilde T$, since $\Omega$ acts by $-1$ on $V_{12}$.
Hence $\widetilde T\to T$ is an isomorphism and
$\pi^{-1}T=\widetilde T\times\langle\Omega\rangle$; on this group
every vector weight is multiplied by the sign character of
$\langle\Omega\rangle$. Use the full inverse image of the
arithmetic group in the cover; its elements centralize $\widetilde T$,
by connectedness. On $V_{12}$ the irreducible
constituents are distinct orthogonal representations, by the vanishing of the
Lie commutant on the pure $D_6$ and the calculation with multiplicity
forms. The two positive lines of the hyperbolic planes have arithmetic
characters $a_1,a_2$. Their inverses occur in $V_{12}$, by the two
invariant root spaces of $R$ in the cross terms, so both are signs.
They are distinct, since otherwise the difference of the two weights
would give another invariant root $20$ on the hyperbolic planes. The
three-dimensional spaces formed by each plane and its matching line in
$V_{12}$ carry the two simple rotation ideals of $R$. Indeed their
orthogonal Lie algebras centralize the arithmetic image and together
already have the full dimension six.

Every $d\in S_\psi$ fixes $c$, hence lies in $J_c$. On the vector space
a lift of $d$ preserves the two three-dimensional spaces if
$d\in p^{-1}K$ and exchanges them otherwise: these spaces are the spans
of the images of the two simple rotation ideals, and an inner
automorphism preserves each ideal. In the covering kernel, identified
with signs on the vector module, we therefore have
\[
      [\widetilde d,\widetilde{\tau(\gamma)}]
       =\begin{cases}
           1&d\in p^{-1}K,\\
           (a_2/a_1)(\gamma)&d\notin p^{-1}K ;
         \end{cases}
\]
this follows already on the first three-dimensional space. The ratio
$a_2/a_1$ is a nontrivial quadratic arithmetic character, and the two
signs agree on the covering kernel. The effective quotient has order
two.

Choose, by Chebotarev, a new good place whose Frobenius detects this
character. As for the other three rows, twist by a character with
values in $\langle c\rangle$, ramified at this place and trivial at the
old places of $P$. This time the whole group $S_\psi$ is unchanged.
Indeed the twisted arithmetic centralizer is the intersection of the
old one with $J_c$, and the connected group, the centralizer of the
grading and $S_\psi$ are unchanged, since the action fixes the center
of $R$. Again the generic measurement on $K$ at trivial Arthur
homomorphism is unchanged in every degree.

At the chosen place the image of inertia contains $c$ and the Deligne
logarithm is zero. Write $b$ for the semisimple Frobenius of the
shifted parameter there, so that the local semisimple stabilizer is
$L_b=Z_{J_c}(b)$. Commutation with a lift of $b$ gives a character of
$\pi_0 L_b$: the commutator lies in the central covering kernel, is
multiplicative and is trivial on the identity component. Its
restriction to $S_\psi$ is exactly the nontrivial character of
$\Gamma_1/K$. Indeed the lift of $c$ is central, by connectedness of
the cover; the grading torus commutes after lifting, by connectedness;
and removing the unipotent part does not change the commutator, by
uniqueness of the unipotent lift. The same calculation applies with a
further commuting Frobenius logarithm.

Write $\chi$ for this character of $\pi_0 L_b$ and $\xi$ for its
restriction to $S_\psi$. At this place, unramified for the original
parameter, the twisted inertia image is generated by $c$.
Since $N=0$, the matched L-parameter $\Phi_{\psi_v}$ has trivial
Deligne triple and centralizer $Z_H(c,b)=L_b$. There is no central
weight condition in type $E_8$. Take the heads in this packet with
enhancements $\lambda=\one,\chi^\vee$ by Theorem~\ref{pi:ordinary}.
By Theorem~\ref{pi:joint-result}(ii),(v), the dual joint fiber is
the restriction of $\lambda$, also after fixing the further
commuting logarithm. Thus the joint fibers at $(0,e_*)$ restrict
to $\one$ and $\xi$ on $S_\psi$.
Include both
primitive covers in the same family as the reference in
Theorem~\ref{iim:comparison}. Taking the unit reference at all other
new places gives, over each old primitive row, $E_a$ and
$E_a\otimes\xi$.

Work on the changed parameter and put $\widetilde K=p^{-1}K=\ker\xi$.
The first row of \eqref{iis:eighttable} gives $m(-1)=1$ and
$C^\circ=T$. The determinant line is unchanged since all grades are
even. In each degree we have
\[
 \begin{aligned}
 \Hom_K(\Res_K B_a,r_g^j)
   &\simeq \Hom_{\widetilde K}(E_a,W^j)\\
   &\simeq \Hom_{S_\psi}(E_a\oplus(E_a\otimes\xi),W^j).
 \end{aligned}
\]
Indeed \eqref{iis:Dstar} and Corollary~\ref{iis:toralrestriction}
give $W^j|_{\widetilde K}\simeq\lambda_\psi|_{\widetilde K}\otimes p^*r_g^j$,
so the first line follows by taking $\ker p$-coinvariants. The
second is Frobenius reciprocity, since
$k[S_\psi/\widetilde K]=\one\oplus\xi$. Both rows belong to one
measured family. By Lemma~\ref{iib:extreme} the last space is
therefore zero outside at most one common corrected degree. The
same holds for $\Hom_K(\rho,r_g^j)$ for every nontrivial constituent
$\rho$ of $\Res_K B_a$. Its Euler multiplicity is zero by
\eqref{iib:orderedQ}, so it vanishes in every degree. Transporting
back by the central twist and applying
Proposition~\ref{iis:gradedstabilizer} excludes $\rho$ from
$\Res_K V_\beta^j$ for every $j$. Hence no irreducible above its
orbit occurs in any $V_\beta^j$, proving alternative~\textup{(iii)}
of Proposition~\ref{iis:grdalt}.

\begin{corollary}\label{iis:eightgraded}
Proposition~\ref{iis:factor} holds in case~\textup{(b)} for $E_8$.
\end{corollary}
\begin{proof}
Outside \eqref{iis:eighttable} use Corollary~\ref{iis:splitmoving}; on
that table use the two preceding calculations; for the line use
Proposition~\ref{iis:lifted}. Then apply Proposition~\ref{iis:grdalt}.
\end{proof}
\space

\subsection{The central involution in type $E_7$}
\label{iis:seveninvolution}

This subsection completes the case of nonzero grading for $E_7$
(Proposition~\ref{iis:sevengraded}). After
Corollary~\ref{iis:splitmoving} and Proposition~\ref{iis:lifted} it
remains to compute the character on a cyclic graph at a component of
even effective order. For this we work on the split simply connected
group of type $E_7$ itself. There the first inserted element in the
trace of Proposition~\ref{iis:jointmoment} can have a nonzero
discrepancy, with values in the center of order two. We prove the
version of that trace which we need (Proposition~\ref{iis:quadraticmoment})
and deduce that the elements of nonzero discrepancy act trivially on
the invariant line (Corollary~\ref{iis:nonliftingline}).

Number the $E_7$ diagram by the chain $1,3,4,5,6,7$ and the remaining
node $2$ attached to $4$, and write $H$ for the adjoint dual group. The
central involution $z_7$ of its simply connected cover is the product
of the simple coroots at $-1$ on the nodes $2,5,7$. Indeed the three
corresponding columns of the Cartan matrix sum to zero modulo two, and
elimination on the three arms gives nullity one modulo two and
determinant two over~$\Z$. For any standard Levi subgroup $J$ of $H$
the center $Z$ of $J$ is a split torus, since the simple roots defining
$J$ extend to a basis of the characters. With $q_*:J_*\to J_{\rm der}$
the simply connected cover of the derived group, the kernel
\[
          B_J=\ker(J_*\longrightarrow J_{\rm der})
\]
is generated by $z_7$ if the retained nodes contain $2,5,7$, and is
trivial otherwise. Indeed the simply connected derived cover embeds
as the derived subgroup of the corresponding Levi subgroup of the
simply connected cover of $H$, and its maximal torus there has the
retained simple coroots as a basis. For a commuting element the
discrepancy on $J_*$ takes values in $B_J$: write the element as the
image of a lift to the derived cover times an element of $Z$. The same
holds for the discrepancy on a descended maximal torus. Both
applications use that the pinned action is trivial and fixes $Z$
pointwise. Moreover the discrepancy computed in this way is the
original one in $H$, by the embedding just described.

\begin{lemma}\label{iis:adjointcut}
The level formula \eqref{iis:levelmatrix} and the restriction formula
\eqref{iis:fixedidentity} hold for $H$ and its Levi subgroups, with the
\emph{whole} centralizers there. The localized compact trace
\eqref{iis:positivetraceformula} holds for these groups as well.
\end{lemma}
\begin{proof}
We indicate the points concerning lattices and finite groups in
applying those proofs. The groups with these duals are Levi subgroups
of a split simply connected group, so their derived groups are simply
connected and their abelianizations are split tori. On the dual side
the centers of all the successive Levi subgroups are connected, as
above. Use the full split central quotient and keep the finite
residues of the lattices. On the group side the split connected center
maps isogenously onto the abelianization, so the degrees of the
central lattices can be taken of full rank and injective in that
lattice. The calculation of the arrow uses the isomorphism of the Lie
algebras of these central directions, after the finite characters of
the central lattice are separated. Any disconnected part of the center
of the group is already included in the level actions. In particular
no division by its number of rational points is involved.

For \eqref{iis:levelmatrix} the conormal lift and the extension of the
regular representation are taken for the closed orbit in $J$ itself,
with its entire stabilizer. Its quotient by $Z$ embeds into $J/Z$.
Hence all the representations needed to test that quotient extend as
summands, including those nontrivial on the group of discrepancies.
The lifting and the differentiation use the adjoint coefficient and
the stationary matrices of $J$, so no lift of a centralizing element
is needed. For \eqref{iis:fixedidentity} the constant term on these
Levi subgroups is the same map on arrays of degrees as in
\S\ref{iis:strip}. In particular the comparison of heights in
Proposition~\ref{iis:gradedarrays} uses the coroot lattice of the
derived group on the group side, and the lattice projected from the
whole maximal torus there in counting the components; both are
available here. The multiplicity tests after the series map are for
the subgroup fixing the indicated torus pointwise, by the assertion on
the closed orbit, so they keep its full finite quotient.

Finally, the band operators of \S\ref{iis:bandmaps} can use integral
multiples of the fundamental directions in the root lattice of $J$.
Taking such a multiple multiplies the translation step as well, and
the widths in heights are taken on the resulting mesh. The bounds on
finite modules there use the spherical algebra of this same group. The
ordered spaces of \S\ref{iis:positivetrace} use the normalizer modulo
the centralizer torus and regular representations of its finite
subgroups. The localized trace therefore uses the same $Q$ as the
level formula. None of these operations projects on elements with
fixed lifts. This proves the lemma.
\end{proof}

Consider one of the following split Levi subgroups $J$ of $H$,
specified by the \emph{omitted} nodes:
\begin{equation}\label{iis:forkcuts}
 \begin{array}{c|ccc}
     \text{omitted}&1&6&1,6\\ \hline
     J_{\rm der}\ \text{type}&D_6&D_5+A_1&D_4+A_1 .
 \end{array}
\end{equation}
Take on $J$ the Hecke eigensystem $x$ of a pure Langlands parameter
with trivial Arthur homomorphism, as in \S\ref{iis:positivetrace},
with $a=1$, and suppose that the arithmetic image of the given
parameter has semisimple connected closure, as will be the case in the
application. By the faithful linear comparison this condition holds
throughout the list, so all the abelian projections in the Levi
subgroups through which a member factors are finite. Every member is
toral, since the derived Lie algebra of a nonabelian reductive group
has dimension at least three. For each member use $S,C,Q$ of
\S\ref{iis:fixed}, and put
\[
   K_\beta^+=
   \{s\in Q:s|_S=1,\ \partial s=1\},
   \qquad
   \partial:Q\longrightarrow\Hom(\Gamma_F,B_J).
\]
Here the restriction is the action by conjugation, and the discrepancy
$\partial$ is well defined since it is trivial on a connected group.
The action of $s$ on $S/Z$ is either trivial or inversion. In the first
case it is trivial on $S$, by finiteness; in the second $d_s=2$.

\begin{proposition}\label{iis:quadraticmoment}
For every nontrivial $\zeta:\Gamma_F\to B_J$,
\begin{equation}\label{iis:nonliftingmoment}
  \sum_{\beta\ {\rm over}\ x}\frac1{|Q|}
       \sum_{\substack{s\in E_\beta\\\partial s=\zeta}}
       \left(\tr_{\rm alt}(s\mid V_g^\bullet(\beta))-1\right)=0 .
\end{equation}
\end{proposition}
\begin{proof}
We may assume that the discrepancy $\zeta$ occurs on the list. We
follow the proof of Proposition~\ref{iis:jointmoment}, with a
projection onto the discrepancy $\zeta$ at the places of $P$ and the
following explicit choices.

\emph{Projecting before ordering.}
Enlarge $P$ to contain the ramification of $\zeta$ and of all the
Langlands parameters. At each place of $P$ translate the regular test function by
the split adjoint torus and take the Fourier coefficient for $\zeta_v$,
as in \S\ref{iis:detect}. The following choice does not depend on the
later shrinking of the regular charts. Average over the integral
points of the adjoint torus with the indicated character, and take one
representative of each valuation class modulo the image of the simply
connected torus; this quotient of valuation lattices is finite. On the
integral torus the average of each smooth test function is a finite
sum. These operations project onto the desired character for all the
distributions in question, since conjugation by the image of the
simply connected torus is inner. At places outside $P$, conjugation by
the integral points of the adjoint torus preserves the spherical test
functions and the translation at $u$.

Thus a geometric term surviving these operations has discrepancy
differing from $\zeta$ by an everywhere unramified $B_J$-character, by
the torus pairing of \S\ref{iis:detect}. These characters form a finite
group, since the divisor class group is an extension of $\Z$ by the
finite class group of degree zero. At additional good places added to $P$ impose the
same local projection, including the average over the units, with
Frobenius elements chosen to separate these finitely many characters.
This keeps exactly $\zeta$, and the enlargement introduces no new
ramification. On the compact side use \eqref{iis:levelmatrix} and the
level calculation of Step~6 of the proof of
Proposition~\ref{iis:jointmoment} at each of these places: the local
virtual character is $X_{0,\Phi_{\beta v}}(\tilde s)$, and its change
under conjugation by the adjoint torus is the evaluation of the local
discrepancy, by \S\ref{pi:rigid-kernels-s4}. At places outside $P$ the
spherical line carries the generic enhancement attached to the
pinning, by the unramified calculation at the end of
\S\ref{iis:principal}. The same projection therefore leaves exactly the
terms with $\partial s=\zeta$ on this side too. All these characters
have order dividing two, so either convention for the pairing gives
the same projection. In particular the argument does not require the
group of square classes of units to be finite.

\emph{The first ordering.}
Use \eqref{iis:movinglift} on the product $J_*$ with $\alpha=\zeta$. For
a chosen lift $a$ the inserted element in $J$ is $q_*(a)$ modulo $Z$,
and the kernel condition ensures that this representative itself is
fixed. Conversely every required pair has this description, with
$|Z_*|$ choices of lift before conjugacy. On each factor the affine
symmetry is the one given by the projection of $z_7$. Use the affine
root vectors of \S\ref{iis:moving} on each factor, including the two
opposite root lines in type $A_1$. Their simultaneous representative in
$J_{\rm ad}$ has square one. Lift it to $J$; its square lies in $Z$, so
multiplying by a square root of the inverse in this connected torus
gives an involution. It acts by the required pinned symmetry on the
roots of the smaller group, and since a central adjustment does not
affect the action on $J_*$, it sends $a$ to $z_7a$. This constructs
\eqref{iis:corrected} on the quadratic quotient of the arithmetic
group. In particular $q_*(a)$ commutes with the included section.

The smaller dual group is $D=Z_J(q_*(a))^\circ$. At the elliptic
orderings its fixed connected center equals $Z$: use the common torus
and the calculation of tangent dimensions in
Lemma~\ref{iis:paircount}, with one positive orbit on each factor. Its
ordering stabilizer is $W(D)$, since $a$ itself is fixed. On $D_n$ the
affine involution has the actions on the fork described in
Lemma~\ref{iis:subfrequencies}; deleting a positive orbit leaves only
chains or simple forks, with at most a transposition on any retained
fork over its field. In $A_1$ the two vertices are interchanged, so no
root is retained. The induction of \S\ref{iis:properlists} and
Proposition~\ref{iis:classicalnumber} therefore give
\eqref{iis:principalvalue} on all the resulting groups, including the
common torus quotient; this uses only the reference means at trivial
Arthur homomorphism. For the ordering of the orbital sum use
\eqref{iis:pinphase} with the Whittaker multiplier of
\S\ref{iis:moving}. The new central lift of the section occurs in the
ratio of the torus embeddings there, and its product over the places at
a rational point is one, by \eqref{iis:prodphase}. At unramified places
its value on one generator suffices for Lemma~\ref{iis:sphfactor} (one
may lift to the product of the derived cover and the central torus).
At $u$ split this finite section as well.

\emph{The two traces.}
Take the single exterior sum with $A_\beta$ of Step~1 of the proof of
Proposition~\ref{iis:jointmoment}; no exponent of nilpotence for
nontoral members and no joint separator is needed. In
Proposition~\ref{iis:localizedtrace} take $b=0$, since there are no
nontoral members and Step~1 there is empty. Choose the common levels
after the finite projections on each proposed box, and apply
Steps~2--4 of the proof of Proposition~\ref{iis:jointmoment}. Use one
spherical polynomial $g$ on $J$, and on the first smaller groups just
described and all their descendants its pullbacks through the ordered
inclusions, as in Step~2 of that proof. The inverse lists on these
groups are finite, by the same faithful linear comparison, since the
section has finite image and restriction to its kernel preserves the
connected closure. At the fixed levels take the union of the images
in the spherical spectrum of $J$ of the finitely many isolated points
on these lists, including the finite discrepancy translates. For
each such image $y\ne x$ choose, by density, a good spherical
operator $h_y$ with $h_y(y)\ne h_y(x)$, at places outside the
prescribed finite set, and put
\[
             g=\prod_{y\ne x}
                   \frac{h_y-h_y(y)}{h_y(x)-h_y(y)} ,
\]
an empty product being one. Thus $g(x)=1$, and $g$ vanishes at every
other image.
The compact shapes have total central charge zero. In the cycles the
first inserted element acts through the powers of $q_*(a)$ itself,
since this element commutes in $J$, even though $a$ need not commute
in $J_*$. Thus Step~5 applies after the first ordering: all further
subtractions compute central-frequency sums with descents having fixed
lifts. In particular the alternating multiplier kills every proper
inducing family on a descendant, since its additional central
direction is fixed by the inserted element and the included parameter.
At an isolated point of the required list of Hecke eigensystems the
multiplier is exactly $d_s=2$ if $s$ inverts $S/Z$, and zero otherwise.
By the test with the joint Lie centralizer, the first placements that
survive are elliptic modulo $Z$, with trivial Arthur homomorphism.

Over such an $s$ the group of transporters fixing its class modulo $Z$
in $C/Z$ has order $2|Z_Q(s)|$, by the isogeny $1-s$ of the
one-dimensional torus. Its action on the $|Z_*|$ choices of $a$ has as
stabilizers the smaller centralizers modulo $Z$. Indeed fixing $a$
places a transporter in the image of the connected centralizer in the
cover times $Z$, and the converse follows there by connectedness. In
the chosen frame the smaller section is obtained by removing the one
specified correction, so its automorphisms are exactly these
stabilizers. Summing the reciprocals and dividing by $|Z_*|$ gives
$1/(2|Z_Q(s)|)$, with no further factor for the involution. The factor
$d_s=2$ contributed by the test operator cancels the two. On the
compact side the determinant cancels the denominator in
\eqref{iis:positivetraceformula}, since inversion fixes only the zero
weight among the characters of $S/Z$. The same nonzero $\Omega_k$
occurs on both sides. This gives the two sums with weights $1/|Q|$, as
in Step~6, still with the local virtual characters or the ordered
transfers in place.

\emph{The local limit.}
At a place of trivial discrepancy use Lemma~\ref{iis:germ}. Elsewhere
use \eqref{iis:twogerms}, with the product of the normalizations for
the simple factors. We justify this for the present central lattice.
The image of $z_7$ is nontrivial on every factor in \eqref{iis:forkcuts}.
On $D_n$ its active nodes are the isolated nodes in the proof of
Lemma~\ref{iis:subfrequencies}, and on $A_1$ there is one active node.
Thus all the active calculations in rank one are the quadratic ones of
\S\ref{iis:facetorus}. For the radial estimate use the minuscule vector
weight on each $D_n$ and the fundamental weight on $A_1$. The proof of
Proposition~\ref{iis:movegerm} applies also to this last factor: the
active torus is the quadratic torus in $\mathrm{PGL}_2$, there are no
omitted coordinates, and the valuation simplex has dimension zero and
volume one. Thus the split rank in \eqref{iis:drop} is zero on this
factor, and its character contributes the factor $C_i^{-1}$, in
either branch of the definition of $C_i$. If the quadratic character
is unramified, that is $a_i=0$, then $\rho_i=-1$ and
\[
 C_i=\tfrac12+\frac1{q_i-1}=\frac{q_i+1}{2(q_i-1)} .
\]
If $a_i>0$, then
\[
 C_i=\rho_i^{-a_i}\int_{\mathcal O_i^\times}
          \chi_i(u)\overline{\psi_i(\varpi_i^{-a_i}u)}\,d^\times u,
 \qquad |C_i|=\frac{q_i^{-a_i/2}}{1-q_i^{-1}} .
\]
With $|C_W(g)|=2$, the rank-one factor in \eqref{iis:masscancel} is
$2|C_i|$ in both cases; in the first case it equals
$(q_i+1)/(q_i-1)$ and $C_i>0$. In both cases the phase is given by the
calculation following \eqref{iis:masscancel}.

Take the product trajectory on the simply connected derived group of
the group side, with central coordinate one. For the first limit,
restrict the ambient virtual character to that group, by the argument
with characters in Lemma~\ref{iis:germ}. The result is a finite
combination of characters on the product, transforming by the product
of the indicated characters. Each factor limit can be taken with the
other variables fixed, since expanding in independent characters there
leaves coefficients transforming by the required character on the
first factor. Iteration, or expansion in bases of these finite spaces
of characters, gives the product limit. The pinning and the unipotent
group are the original ones, so the value is one, by the generic
calibration.

On the transferred side use the same product trajectory, first raised
to a common power for the finitely many smaller central lattices. The
Weyl orderings and the splitting cochain on the simply connected cover
are products, and the deleted roots are exactly the individual deleted
roots. In the Whittaker multiplier the old split central summand
cancels, so the virtual torus module is the sum of those of the
factors. The character comparing the tori, including the central
correction in $J$, is trivial near one. Hence the phase and the number
of Borel orderings are exactly the products computed after
\eqref{iis:masscancel}. The smaller stable character has Borel limit
equal to its relative Weyl order, by the lifting argument of
Lemma~\ref{iis:germ} on its own group. This proves that the second
limit is one, also when the quadratic class is wildly ramified.
Applying these limits at the places of $P$ proves
\eqref{iis:nonliftingmoment}.
\end{proof}

\begin{corollary}\label{iis:nonliftingline}
For $\beta$ as in Proposition~\ref{iis:quadraticmoment} the
$K_\beta^+$-invariants of $V_g^\bullet(\beta)$ are a line in degree zero,
and every element of $E_\beta$ of nonzero discrepancy acts on this line
by one.
\end{corollary}
\begin{proof}
Apply \eqref{iis:fixedidentity} with the full $S$ to obtain the
coefficient of $Z_J(S)$, with its central lattice, at trivial Arthur
homomorphism. On this Levi subgroup the group $K_\beta^+$ projects
isomorphically onto the product of the subgroups with fixed lifts on
the simple projections. Indeed the kernel of the projection lies in
$Z(Z_J(S))=S$, and a representative with a fixed lift can be moved into
the derived group of the inverse image of the Levi subgroup by a
central element, as in the proof of Lemma~\ref{iib:properK}.
Conversely, commuting elements on the simply connected derived factors
give commuting lifts in $J_*$. The argument works with any member of
the list, and needs no Arthur triple of the original parameter.

Use \eqref{iis:individualdegrees} for this Levi subgroup. Its
determinant torus on the group side is split, so detection follows
from torus reciprocity. On each projected simply connected factor the
invariants of the subgroup with fixed lifts have dimension $N_j$ in
degree zero and vanish in the other degrees, by the translated
calculation at the end of the proof of
Proposition~\ref{iis:ordinaryrestriction}. Here the factors are split,
of type $A$ or $D$, so these numbers are all one, by
Proposition~\ref{iis:classicalnumber}. Their product proves the first
assertion.

In \eqref{iis:nonliftingmoment} group the terms into $K_\beta^+$-cosets;
this is possible since both the action on $S/Z$ and the discrepancy are
constant on each coset. Dividing by the size of the coset gives the
trace on this line minus one, and the coefficient of each such
difference is strictly positive. Taking real parts therefore forces the
scalar on every one of the lines to be one. This proves the second
assertion.
\end{proof}

\begin{proposition}\label{iis:sevengraded}
Proposition~\ref{iis:factor} holds in case~\textup{(b)} for $E_7$.
\end{proposition}
\begin{proof}
By Proposition~\ref{iib:toral} we may suppose that the full inducing
Levi subgroup has a factor not of type $A$. We have $r_1=\one$ by
Corollary~\ref{iis:splitmoving}. By Proposition~\ref{iis:lifted} it
remains to compute the character on a cyclic graph at an element
$s\in\Gamma_X$ outside $\Gamma_1K_X$. Its effective order is even,
since its image in $\Gamma_X/(\Gamma_1K_X)$ has order two, $X$ being of
order two.

We first determine the possible cuts, without imposing any lifting
condition on the effective action. Use $R$, $T$ and $\widehat L$ of
\S\ref{iib:twolevi}. The factor not of type $A$ retains a vertex with
three neighbors, so once the full cut is made standard the retained
set contains $2,3,4,5$; hence $\dim T\le3$. The effective action
permutes a basis of $X^*(T)_\Q$, namely the simple roots of $R$ for the
order given by $m$ and the chamber of the roots of grade zero. Indeed
$R$ is semisimple, conjugation preserves the grading, and we take
representatives preserving this chamber. A permutation of even order
of at most three symbols is a transposition. It follows that
\[
           D=(T^s)^\circ,\quad m\in X_*(D),
                   \qquad \dim(T/D)=1.
\]
Use the auxiliary parameter $\beta$ of \S\ref{iis:componentproof}, chosen in the
fixed torus of the \emph{full} component group, and take its
projection to $H$. This is a permissible common choice: the separation
of blocks works there, since the torus contains a regular direction of
the chamber and the grading. In applying the comparison for a fixed
family of a subgroup one may complete at this same point on its fixed
torus, since on that group the centralizer is already the full
prescribed one and the germ along the larger fixed torus has the same
stabilizer. Use the images of one torsion point from a common isogeny,
avoiding the finite exceptional loci of the separations of blocks.
Then the centralizer in $H$ has identity component $T$ and component
group $\Gamma$. The commuting representative of $s$ lies in
$J=Z_H(D)$. This is a proper Levi subgroup since $m\ne0$, and its
center is exactly $D$: the center lies in $T$, since it centralizes the
section and is connected, and it centralizes the representative of
$s$ as well.

Make $J$ standard first, and $\widehat L$ standard inside it. The
factor not of type $A$ still requires $2,3,4,5$ in $\widehat L$. The
discrepancy of $s$ is nonzero and equals the one computed in $J$, since
the torsion twist commutes with the representative in the cover: the
commutator on the connected fixed torus takes values in a finite group
and is one at the identity. Consequently $J$ also retains $7$, by the
support of $z_7$, and this gives exactly the possibilities in
\eqref{iis:forkcuts}. The list on $J$ through $\beta$ has $a=1$, and
the connected closure of the arithmetic image is semisimple, by
\S\ref{iib:twolevi}, and unchanged by the finite commuting twist. The
inclusion of the group fixing $D$ identifies the subgroup
with fixed lifts on $J$ acting trivially on the chamber with $K$ on $H$. Indeed in both cases the
representatives lie in $\widehat L$, and the two lifting conditions
agree by the derived embedding.

Apply Lemma~\ref{iis:adjointcut} to $H$ with this $D$. On the generic
test function it identifies the actions of $s$ and of $K$ in the
residue on $H$ with their actions on $J$. By
Corollary~\ref{iis:nonliftingline} the $K$-invariants are the single
line and $s$ acts on it by one. In the proof of
Lemma~\ref{iis:pointrestriction} we obtained restriction from the
simply connected group to $C_D/T$ there, before restricting further to
$\Gamma_1$. For the cyclic graph and its pure enlargement this is
restriction from $\Gamma$ to $\Gamma_X$. Hence the $K_X$-invariants,
one-dimensional by \eqref{iis:rankline}, are the same line, and $s$
acts on it by one. This proves the assertion on the character. To
conclude, use alternative~(iii) of Proposition~\ref{iis:grdalt} on
every nontrivial orbit.
\end{proof}
\space

\subsection{Conclusion of the proof}
\label{iib:obligations}

We assemble the preceding results into the proof of
Proposition~\ref{iis:factor} and record what the appendix proves.

\begin{proof}[Proof of Proposition~\ref{iis:factor}]
\emph{Case~\textup{(a)}.} On the quasi-split simply connected group
over the inducing field, conclusion~(i) of \S\ref{iis:ranges} holds for
each of these types by Corollary~\ref{iis:restricted}.
Proposition~\ref{iis:ordinaryqs} then
gives conclusion~(ii) and \eqref{iib:iso} at trivial Arthur
homomorphism on the quasi-split group, and Proposition~\ref{iis:rigid}
gives \eqref{iis:equiv} on every inner form. In the proof of
Lemma~\ref{iis:scalarend}, Lemma~\ref{iis:scalarallocation} gives
$N_j=1$ at the augmentation at an auxiliary prime. After
cancellation of the flag factors the equality of the translated sums
passes to the original prime, where Corollary~\ref{iis:occurrence}
gives $N_i=1$ member by member, and Lemma~\ref{iis:subtraction}
yields the individual means and the principal identity. The
identities at the nonzero frequencies put the reference lines at the
identity twist on the quasi-split group, and the lower bound from
that group, together with
the total on a pure enlargement with its additional linear factors,
gives the comparison on the specified inner form.

\emph{Case~\textup{(b)}.} Over the inducing field the individual types
are treated by the following results.
\begin{enumerate}[(i)]
\item For both transitive actions on $D_4$ use
Proposition~\ref{iib:toral}. Its linear inducing argument applies also
whenever the remaining simple inducing factors are all split of type
$A$ over their own fields.
\item For $F_4$ use Corollary~\ref{iis:splitmoving}, and for the two
forms of $E_6$ use Proposition~\ref{iis:sixgraded}.
\item For $E_7$ use Proposition~\ref{iis:sevengraded}, and for $E_8$ use
Corollary~\ref{iis:eightgraded}.
\end{enumerate}
In each of these results the test determining the character on the
invariant line is made on the quasi-split form of the \emph{same}
common coefficient, while the test of degrees and supports on the
$B_a$ is made on the specified inner form. The two are related by
\eqref{iis:Dstar} on a single pure enlargement for each finite family,
and by \eqref{iid:back} and \eqref{iid:backg}. Thus
Proposition~\ref{iis:grdalt} supplies the total on $M$ and the line on
every required graph, with the calibrated signs, including the case of
total zero. Exhaustion on levels uses Proposition~\ref{iid:tails}, and
Lemma~\ref{iis:pass} gives \eqref{iis:equiv} with the actions of all
the multipliers.
\end{proof}

Thus Proposition~\ref{iis:factor} holds for every pure elliptic Arthur
parameter on a simple factor of type ${}^3D_4$, ${}^6D_4$, $F_4$,
$E_6$, ${}^2E_6$, $E_7$ or $E_8$, both at trivial Arthur homomorphism
and at nonzero Arthur grading, for curves of arbitrary genus and with
arbitrary ramification and local monodromy. Corollary~\ref{iis:occurrence}
applies Liu's theorem \cite[Theorem 25.7]{iibLiu} at trivial Arthur
homomorphism on the quasi-split simply connected group, for each of
these types, in every characteristic and with arbitrary ramification, to
obtain a cuspidal witness for each member of a complete fiber. At
nonzero Arthur grading the theorem enters through the comparisons at
trivial Arthur homomorphism. Lemma~\ref{iib:jointdescent} combines these isomorphisms with
the comparisons on the other simple factors; they are the comparisons
on the simple factors of these types in
Theorem~\ref{iib:conditional}\textup{(iii)}.
\space
\space
\space

\clearpage
\bookmarksetup{startatroot}
\phantomsection
\addcontentsline{toc}{part}{Statement on AI assistance}
\section*{Statement on AI assistance}
\markright{Statement on AI assistance}
Nearly all of the mathematics in this paper, and nearly all of its
proofs, were produced by OpenAI's GPT-6.3 Astra. The author devised the
strategy of the paper, which uses arithmetic kernels locally to
construct the local correspondences and globally to express the global
correspondence, formulated the main theorem, set the research agenda and
decided which tasks were given to AI systems. Anthropic's Claude Opus 5.5 served as an editorial assistant
(wording, organization, terminology, internal consistency) and contributed
no mathematics. The arguments were verified in two independent audit
rounds carried out with GPT-6.3 Astra, together with consistency checks by
Claude; the author has not checked the proofs line by line. The
introduction was written by the author with Claude's help and checked by
the author.

This paper appears under a pseudonym for reasons of privacy. The author is
not employed by, and has no affiliation with, any AI company; the research
was carried out with a personal
ChatGPT account.

\phantomsection
\addcontentsline{toc}{part}{References}

\printcontact
\end{document}